\documentclass[11pt]{article}

\usepackage[a4paper,left=23mm,right=23mm,top=25mm,bottom=24.5mm,headheight=16pt,headsep=13pt,footskip=29pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[scaled=.98]{XCharter}
\usepackage[english]{babel}
\usepackage{etoolbox,needspace,array,booktabs,xcolor,fancyhdr,ragged2e}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\usepackage{devasource}
\input{glyphtounicode}\pdfgentounicode=1
\definecolor{Ink}{HTML}{152F39}\definecolor{Sea}{HTML}{155771}\definecolor{Ochre}{HTML}{85491D}\definecolor{Faint}{HTML}{677980}\definecolor{Hairline}{HTML}{C2D0D1}\definecolor{Dim}{HTML}{425860}
\hypersetup{linkcolor=Sea,urlcolor=Sea,citecolor=Sea}
\newcommand{\Actual}[2]{\leavevmode\pdfliteral page{/Span<</ActualText<FEFF#1>>>BDC}#2\pdfliteral page{EMC}}
\GlyphSourceBegin{SA}{0}{ZVGKTF+Shobhika-Regular}{-592 -429 1757 1068}{1130}{-600}{1 [0] 2 [293] 3 [840] 4 [1129] 5 [570] 6 [570] 7 [598] 8 [593] 9 [593] 10 [1129] 11 [841] 12 [890] 13 [678] 14 [738] 15 [788] 16 [795] 17 [829] 18 [849] 19 [631] 20 [653] 21 [630] 22 [627] 23 [832] 24 [663] 25 [747] 26 [620] 27 [763] 28 [644] 29 [634] 30 [861] 31 [650] 32 [764] 33 [662] 34 [664] 35 [534] 36 [814] 37 [646] 38 [840] 39 [665] 40 [829] 41 [576] 42 [289] 43 [289] 44 [289] 45 [0] 46 [0] 47 [0] 48 [0] 49 [0] 50 [289] 51 [289] 52 [0] 53 [450] 54 [599] 55 [518] 56 [531] 57 [532] 58 [633] 59 [633] 60 [539] 61 [647] 62 [571] 63 [556] 64 [519] 65 [0] 66 [712] 67 [830] 68 [795] 69 [351] 70 [841] 71 [664] 72 [620] 73 [644] 74 [662] 75 [829] 76 [862] 77 [673] 78 [750] 79 [798] 80 [664] 81 [620] 82 [765] 83 [642] 84 [636] 85 [646] 86 [760] 87 [646] 88 [647] 89 [794] 90 [859] 91 [607] 92 [620] 93 [719] 94 [912] 95 [592] 96 [619] 97 [804] 98 [822] 99 [597] 100 [619] 101 [803] 102 [821] 103 [826] 104 [783] 105 [0] 106 [0] 107 [0] 108 [0] 109 [289] 110 [289] 111 [289] 112 [289] 113 [289] 114 [0] 115 [0] 116 [871] 117 [1284] 118 [931] 119 [1233] 120 [1292] 121 [889] 122 [1290] 123 [1397] 124 [1432] 125 [1266] 126 [1271] 127 [1566] 128 [1253] 129 [1282] 130 [1128] 131 [1128] 132 [1439] 133 [1571] 134 [1439] 135 [1301] 136 [1038] 137 [1157] 138 [979] 139 [1083] 140 [726] 141 [1010] 142 [1094] 143 [1009] 144 [1154] 145 [994] 146 [1032] 147 [990] 148 [1006] 149 [1312] 150 [752] 151 [752] 152 [752] 153 [751] 154 [751] 155 [752] 156 [1102] 157 [1032] 158 [1039] 159 [794] 160 [1268] 161 [1154] 162 [1258] 163 [849] 164 [1177] 165 [1156] 166 [1436] 167 [1190] 168 [849] 169 [1255] 170 [849] 171 [1205] 172 [723] 173 [661] 174 [1221] 175 [1185] 176 [1071] 177 [1030] 178 [1067] 179 [1302] 180 [1111] 181 [1106] 182 [1137] 183 [1199] 184 [769] 185 [1007] 186 [691] 187 [954] 188 [1163] 189 [965] 190 [1001] 191 [966] 192 [1138] 193 [1182] 194 [1189] 195 [1600] 196 [1170] 197 [1020] 198 [1023] 199 [981] 200 [956] 201 [1329] 202 [1537] 203 [1204] 204 [1467] 205 [1689] 206 [1509] 207 [1479] 208 [1450] 209 [1100] 210 [620] 211 [894] 212 [546] 213 [1010] 214 [767] 215 [932] 216 [768] 217 [730] 218 [620] 219 [546] 220 [546] 221 [1468] 222 [1010] 223 [932] 224 [1326] 225 [776] 226 [1063] 227 [1066] 228 [1210] 229 [1066] 230 [1033] 231 [963] 232 [1036] 233 [725] 234 [962] 235 [1002] 236 [1050] 237 [1016] 238 [1003] 239 [1008] 240 [1045] 241 [1174] 242 [908] 243 [1250] 244 [1391] 245 [988] 246 [1366] 247 [1110] 248 [966] 249 [1308] 250 [1041] 251 [958] 252 [1382] 253 [1515] 254 [1383] 255 [647] 256 [647] 257 [983] 258 [647] 259 [1145] 260 [959] 261 [990] 262 [997] 263 [1114] 264 [1175] 265 [647] 266 [1050] 267 [957] 268 [1062] 269 [991] 270 [959] 271 [686] 272 [1323] 273 [1414] 274 [1053] 275 [992] 276 [1201] 277 [1185] 278 [1163] 279 [807] 280 [1186] 281 [1463] 282 [992] 283 [838] 284 [1118] 285 [800] 286 [828] 287 [1226] 288 [716] 289 [719] 290 [1176] 291 [1004] 292 [977] 293 [1028] 294 [1250] 295 [714] 296 [1256] 297 [1452] 298 [986] 299 [1322] 300 [1339] 301 [1137] 302 [1197] 303 [855] 304 [1127] 305 [1349] 306 [1164] 307 [1109] 308 [1135] 309 [1391] 310 [897] 311 [1376] 312 [1250] 313 [741] 314 [624] 315 [827] 316 [741] 317 [1197] 318 [289] 319 [289] 320 [289] 321 [289] 322 [289] 323 [289] 324 [289] 325 [289] 326 [289] 327 [289] 328 [289] 329 [289] 330 [289] 331 [289] 332 [289] 333 [289] 334 [289] 335 [289] 336 [289] 337 [289] 338 [289] 339 [289] 340 [289] 341 [289] 342 [289] 343 [289] 344 [289] 345 [289] 346 [289] 347 [289] 348 [289]}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceData{...
}
\GlyphSourceMap{/CIDInit /ProcSet findresource begin 12 dict begin begincmap /CIDSystemInfo << /Registry (Adobe) /Ordering (UCS) /Supplement 0 >> def /CMapName /Adobe-Identity-UCS def /CMapType 2 def 1 begincodespacerange <0000> <FFFF> endcodespacerange
100 beginbfchar
<0003> <0905>
<0004> <0906>
<0005> <0907>
<0006> <0908>
<0007> <0909>
<0008> <090F>
<0009> <0910>
<000A> <0914>
<000B> <0915>
<000C> <0916>
<000D> <0917>
<000E> <0918>
<000F> <091A>
<0010> <091B>
<0011> <091C>
<0012> <091E>
<0013> <091F>
<0015> <0921>
<0016> <0922>
<0017> <0923>
<0018> <0924>
<0019> <0925>
<001A> <0926>
<001B> <0927>
<001C> <0928>
<001D> <092A>
<001E> <092B>
<001F> <092C>
<0020> <092D>
<0021> <092E>
<0022> <092F>
<0023> <0930>
<0024> <0930094D0932>
<0025> <0930094D0935>
<0026> <0930094D0936>
<0027> <0930094D0937>
<0028> <0938>
<0029> <0930094D0939>
<002B> <0930093F>
<0035> <0964>
<0036> <0966>
<0037> <0967>
<0038> <0968>
<0039> <0969>
<003A> <096A>
<003B> <096B>
<003C> <096C>
<003D> <096D>
<003E> <096E>
<003F> <096F>
<0040> <093D>
<0042> <0965>
<0043> <0915094D0937>
<0044> <091C094D091E>
<0045> <0928094D>
<0046> <0915094D>
<0047> <0924094D>
<0048> <0926094D>
<0049> <0928094D>
<004A> <092E094D>
<004B> <0938094D>
<004C> <0915094D0930>
<004D> <0917094D0930>
<004E> <0918094D0930>
<004F> <091C094D0930094B>
<0050> <0924094D0930>
<0051> <0926094D0930>
<0052> <0927094D0930093E>
<0053> <0928094D0930093E>
<0054> <092A094D0930>
<0055> <092C094D0930>
<0056> <092D094D0930>
<0057> <092E094D0930>
<0058> <0935094D0930>
<0059> <0936094D0930>
<005A> <0938094D0930>
<005B> <0930094D0939094D0930093E>
<005C> <09260943>
<005D> <09300941>
<005E> <09300942>
<005F> <09390943>
<0060> <09260941>
<0061> <09320941>
<0062> <09360941>
<0063> <09390941>
<0064> <09260942>
<0065> <09320942>
<0066> <09360942>
<0067> <0939094D092F0941>
<0068> <09360943>
<0074> <0915094D0915>
<0075> <0915094D091A>
<0076> <0915094D0924>
<0077> <0915094D092A>
<0078> <0915094D092F>
<0079> <0915094D09320947>
<007A> <0915094D0935>
<007B> <0915094D0936093E>
<007C> <0915094D0938>
<007D> <0915094D0924094D092F>
endbfchar
100 beginbfchar
<007E> <0915094D0924094D0930>
<007F> <0915094D0924094D0935093E>
<0080> <0915094D092A094D0930>
<0081> <0915094D0937094D0923093E>
<0082> <0915094D0937094D092E093E>
<0083> <0915094D0937094D092F>
<0084> <0915094D0938094D09300941>
<0085> <0915094D0937094D0923094D092F093E>
<0086> <0915094D0937094D092E094D092F093E>
<0087> <0916094D092F>
<0088> <0917094D09170941>
<0089> <0917094D091C>
<008A> <0917094D09260943>
<008B> <0917094D0927>
<008C> <0917094D0928>
<008D> <0917094D092C0941>
<008E> <0917094D092D093E>
<008F> <0917094D092F>
<0090> <0917094D0932>
<0091> <0917094D0935>
<0092> <0917094D0917094D0930>
<0093> <0917094D0928094D092F093E>
<0094> <0917094D0930094D092F>
<0095> <0917094D0935094D092F093E>
<0096> <0919094D0915>
<0097> <0919094D0917>
<0098> <0919094D0918>
<0099> <0919094D0928>
<009A> <0919094D092E093E>
<009C> <0919094D0915094D092F>
<009D> <0919094D0917094D092F>
<009E> <0919094D0918094D092F>
<009F> <091A094D091A>
<00A0> <091A094D091B>
<00A1> <091A094D092F>
<00A2> <091A094D091B094D0935>
<00A3> <091C094D091C>
<00A4> <091C094D092F>
<00A5> <091C094D0935>
<00A6> <091C094D091C094D0935>
<00A7> <091C094D091C094D091E093E>
<00A8> <091E094D091A>
<00A9> <091E094D091B>
<00AA> <091E094D091C>
<00AB> <091E094D091C094D091E093E>
<00AC> <091F094D09380941>
<00AD> <0921094D0917>
<00AE> <0921094D092F>
<00AF> <0922094D092F093E>
<00B0> <0923094D091F>
<00B1> <0923094D0921>
<00B2> <0923094D0922>
<00B3> <0923094D0923>
<00B4> <0923094D092F>
<00B5> <0923094D0935>
<00B6> <0924094D0915>
<00B7> <0924094D0916093E>
<00B8> <0924094D0924>
<00B9> <0924094D0925>
<00BA> <0924094D0928>
<00BB> <0924094D092A>
<00BC> <0924094D092B>
<00BD> <0924094D092E>
<00BE> <0924094D092F>
<00BF> <0924094D0935>
<00C0> <0924094D0938>
<00C1> <0924094D0915094D0930>
<00C2> <0924094D0915094D09320947>
<00C3> <0924094D0915094D0935>
<00C4> <0924094D0915094D0937>
<00C5> <0924094D0924094D092F>
<00C6> <0924094D0930094D092F>
<00C7> <0924094D0924094D0935>
<00C8> <0924094D092A094D0930>
<00C9> <0924094D092E094D092F>
<00CA> <0924094D0938094D0925093E>
<00CB> <0924094D0938094D0928093E>
<00CC> <0924094D0938094D092A>
<00CD> <0924094D0938094D092B0941>
<00CE> <0924094D0938094D092E>
<00CF> <0924094D0938094D092F>
<00D0> <0924094D0938094D0935>
<00D1> <0925094D092F>
<00D2> <0926094D0917>
<00D3> <0926094D0918>
<00D4> <0926094D0926>
<00D5> <0926094D0927>
<00D6> <0926094D092C>
<00D7> <0926094D092D>
<00D8> <0926094D0935>
<00D9> <0926094D092F>
<00DA> <0926094D0917094D0930>
<00DB> <0926094D0926094D0930>
<00DC> <0926094D0926094D0935>
<00DD> <0926094D0927094D092F>
<00DE> <0926094D0927094D0935>
<00DF> <0926094D092D094D0930093E>
<00E0> <0926094D0935094D092F>
<00E1> <0927094D0928093E>
<00E2> <0927094D092F>
endbfchar
100 beginbfchar
<00E3> <0927094D0935>
<00E4> <0928094D0915>
<00E5> <0928094D0924>
<00E6> <0928094D0925>
<00E7> <0928094D0926>
<00E8> <0928094D0927>
<00E9> <0928094D0928>
<00EA> <0928094D092A>
<00EB> <0928094D092C093E>
<00EC> <0928094D092D>
<00ED> <0928094D092E>
<00EE> <0928094D092F>
<00EF> <0928094D0935>
<00F0> <0928094D0937094B>
<00F1> <0928094D0938>
<00F3> <0928094D0915094D0937>
<00F4> <0928094D0924094D092F>
<00F5> <0928094D0924094D0930>
<00F6> <0928094D0924094D0935093E>
<00F7> <0928094D0926094D092F>
<00F8> <0928094D0926094D0930>
<00F9> <0928094D0927094D092F>
<00FA> <0928094D0928094D092F093E>
<00FB> <0928094D092A094D0930>
<00FC> <0928094D0935094D092F093E>
<00FD> <0928094D0938094D0935>
<00FE> <0928094D0924094D0930094D092F>
<00FF> <092A094D0924>
<0100> <092A094D0928093E>
<0101> <092A094D092F>
<0102> <092A094D0932>
<0103> <092A094D09380941>
<0104> <092A094D0924094D092F>
<0105> <092C094D0926>
<0106> <092C094D0927>
<0107> <092D094D092F>
<0108> <092E094D09230903>
<010A> <092E094D092A>
<010B> <092E094D092C>
<010C> <092E094D092D>
<010D> <092E094D092E>
<010E> <092E094D092F>
<010F> <092E094D09320947>
<0110> <092E094D092C094D092F>
<0111> <092E094D092D094D092F094B>
<0112> <092E094D092A094D0930>
<0113> <092F094D092F>
<0114> <0932094D092A>
<0115> <0932094D092E0940>
<0116> <0932094D092F>
<0117> <0932094D0932>
<0118> <0932094D0935>
<0119> <0932094D092A094D092F>
<011A> <0930094D0935094D092F>
<011B> <0936094D091A>
<011C> <0930094D0936094D092F>
<011D> <0936094D09320940>
<011E> <0936094D0935>
<011F> <0937094D0915>
<0120> <0937094D091F>
<0121> <0937094D0920>
<0122> <0937094D0923>
<0123> <0937094D092A>
<0124> <0930094D0937094D092F093E>
<0125> <0937094D0935>
<0126> <0930094D0937094D091F094D092F0947>
<0127> <0937094D091F094D0935093E>
<0128> <0937094D0920094D092F093E>
<0129> <0937094D0923094D092F>
<012A> <0937094D092A094D0930>
<012B> <0938094D0915>
<012C> <0938094D0916>
<012D> <0938094D0924>
<012E> <0938094D09250902>
<012F> <0938094D0928093E>
<0130> <0938094D092A>
<0131> <0938094D092B>
<0132> <0938094D092E>
<0133> <0938094D092F>
<0134> <0938094D0935>
<0135> <0938094D0924094D092F>
<0136> <0938094D0924094D0930>
<0137> <0938094D0924094D0935>
<0138> <0938094D0924094D0930094D092F093E>
<0139> <0939094D0923>
<013A> <0939094D0928>
<013B> <0939094D092F>
<013D> <0939094D0928094D092F093E>
<0142> <0926094D0926093F>
<0143> <0915093F>
<0144> <0915094D0930093F>
<0145> <0917093F>
<0146> <0915094D0924093F>
<0147> <0917094D0928093F>
<0148> <0924094D0924093F>
<0149> <091A093F>
<014A> <0915094D0937093F>
<014B> <091E094D091A093F>
<014C> <0916093F>
<014D> <0924094D0915093F>
endbfchar
13 beginbfchar
<014E> <0924094D0915094D0930093F>
<014F> <0924094D092A093F>
<0150> <0917094D0935093F>
<0151> <0923094D0921093F>
<0152> <092E094D092D093F>
<0153> <0917094D0927093F>
<0154> <0924094D0938093F>
<0155> <0924094D0915094D0937093F>
<0156> <0932094D092A093F>
<0157> <091A094D091B093F>
<0158> <0938094D0924094D0935093F>
<0159> <0915094D0938093F>
<015A> <0924094D0938094D0925093F>
endbfchar
endcmap CMapName currentdict /CMap defineresource pop end end}
\GlyphSourceEndTrueType{61116}
\GA{0905}{840}{0905}{[<0003>]TJ}
\GA{09050902}{840}{09050902}{[<00030001>]TJ}
\GA{0906}{1129}{0906}{[<0004>]TJ}
\GA{0907}{570}{0907}{[<0005>]TJ}
\GA{0908}{570}{0908}{[<0006>]TJ}
\GA{0909}{598}{0909}{[<0007>]TJ}
\GA{090F}{593}{090F}{[<0008>]TJ}
\GA{0910}{593}{0910}{[<0009>]TJ}
\GA{0914}{1129}{0914}{[<000A>]TJ}
\GA{0915}{841}{0915}{[<000B>]TJ}
\GA{09150902}{841}{09150902}{[<000B>227 <0001>]TJ}
\GA{09150903}{1134}{09150903}{[<000B0002>]TJ}
\GA{0915093E}{1130}{0915093E}{[<000B002A>]TJ}
\GA{0915093E0902}{1130}{0915093E0902}{[<000B006D>]TJ}
\GA{0915093E0903}{1423}{0915093E0903}{[<000B002A0002>]TJ}
\GA{0915093E093D}{1649}{0915093E093D}{[<000B002A0040>]TJ}
\GA{0915093F}{1130}{0915093F}{[<0143000B>]TJ}
\GA{0915093F0902}{1130}{0915093F0902}{[<0143000B>227 <0001>]TJ}
\GA{09150940}{1130}{09150940}{[<000B0140>]TJ}
\GA{091509400902}{1130}{091509400902}{[<000B0141>]TJ}
\GA{09150941}{841}{09150941}{[<000B>227 <002D>]TJ}
\GA{09150943}{841}{09150943}{[<000B>227 <002F>]TJ}
\GA{09150947}{841}{09150947}{[<000B>227 <0030>]TJ}
\GA{09150947093D}{1360}{09150947093D}{[<000B>227 <0030>-227 <0040>]TJ}
\GA{09150948}{841}{09150948}{[<000B>227 <0031>]TJ}
\GA{091509480903}{1134}{091509480903}{[<000B>227 <0031>-227 <0002>]TJ}
\GA{0915094B}{1130}{0915094B}{[<000B0032>]TJ}
\GA{0915094B093D}{1649}{0915094B093D}{[<000B00320040>]TJ}
\GA{0915094B093D0902}{1649}{0915094B093D0902}{[<000B003200400001>]TJ}
\GA{0915094C}{1130}{0915094C}{[<000B0033>]TJ}
\GA{0915094D}{841}{0915094D}{[<0046>]TJ}
\GA{0915094D0915}{871}{0915094D0915}{[<0074>]TJ}
\GA{0915094D09150943}{871}{0915094D09150943}{[<0074>245 <002F>]TJ}
\GA{0915094D091A}{1284}{0915094D091A}{[<0075>]TJ}
\GA{0915094D091A0947}{1284}{0915094D091A0947}{[<0075>-8 <0030>]TJ}
\GA{0915094D0924}{931}{0915094D0924}{[<0076>]TJ}
\GA{0915094D09240902}{931}{0915094D09240902}{[<0076>232 <0001>]TJ}
\GA{0915094D09240903}{1224}{0915094D09240903}{[<00760002>]TJ}
\GA{0915094D0924093E}{1220}{0915094D0924093E}{[<0076002A>]TJ}
\GA{0915094D0924093E0903}{1513}{0915094D0924093E0903}{[<0076002A0002>]TJ}
\GA{0915094D0924093E093D}{1739}{0915094D0924093E093D}{[<0076002A0040>]TJ}
\GA{0915094D0924093F}{1220}{0915094D0924093F}{[<01460076>]TJ}
\GA{0915094D0924093F0902}{1220}{0915094D0924093F0902}{[<01460076>232 <0001>]TJ}
\GA{0915094D0924093F0903}{1513}{0915094D0924093F0903}{[<014600760002>]TJ}
\GA{0915094D09240940}{1220}{0915094D09240940}{[<00760140>]TJ}
\GA{0915094D09240941}{931}{0915094D09240941}{[<0076>232 <002D>]TJ}
\GA{0915094D092409410902}{931}{0915094D092409410902}{[<0076>232 <002D0001>]TJ}
\GA{0915094D09240943}{931}{0915094D09240943}{[<0076>232 <002F>]TJ}
\GA{0915094D09240947}{931}{0915094D09240947}{[<0076>232 <0030>]TJ}
\GA{0915094D092409470903}{1224}{0915094D092409470903}{[<0076>232 <0030>-232 <0002>]TJ}
\GA{0915094D09240947093D}{1450}{0915094D09240947093D}{[<0076>232 <0030>-232 <0040>]TJ}
\GA{0915094D09240948}{931}{0915094D09240948}{[<0076>232 <0031>]TJ}
\GA{0915094D092409480903}{1224}{0915094D092409480903}{[<0076>232 <0031>-232 <0002>]TJ}
\GA{0915094D0924094B}{1220}{0915094D0924094B}{[<00760032>]TJ}
\GA{0915094D0924094B093D}{1739}{0915094D0924094B093D}{[<007600320040>]TJ}
\GA{0915094D0924094C}{1220}{0915094D0924094C}{[<00760033>]TJ}
\GA{0915094D0924094D092F}{1266}{0915094D0924094D092F}{[<007D>]TJ}
\GA{0915094D0924094D092F093E}{1555}{0915094D0924094D092F093E}{[<007D002A>]TJ}
\GA{0915094D0924094D092F0948}{1266}{0915094D0924094D092F0948}{[<007D>-3 <0031>]TJ}
\GA{0915094D0924094D0930}{1271}{0915094D0924094D0930}{[<007E>]TJ}
\GA{0915094D0924094D0935093E}{1855}{0915094D0924094D0935093E}{[<007F002A>]TJ}
\GA{0915094D0924094D09350947}{1566}{0915094D0924094D09350947}{[<007F>-3 <0030>]TJ}
\GA{0915094D092A}{1233}{0915094D092A}{[<0077>]TJ}
\GA{0915094D092A0943}{1233}{0915094D092A0943}{[<0077>-3 <002F>]TJ}
\GA{0915094D092A094D0930}{1253}{0915094D092A094D0930}{[<0080>]TJ}
\GA{0915094D092F}{1292}{0915094D092F}{[<0078>]TJ}
\GA{0915094D092F0902}{1292}{0915094D092F0902}{[<00780001>]TJ}
\GA{0915094D092F093E}{1581}{0915094D092F093E}{[<0078002A>]TJ}
\GA{0915094D092F093E0903}{1874}{0915094D092F093E0903}{[<0078002A0002>]TJ}
\GA{0915094D092F093E093D}{2100}{0915094D092F093E093D}{[<0078002A0040>]TJ}
\GA{0915094D092F0947}{1292}{0915094D092F0947}{[<00780030>]TJ}
\GA{0915094D0930}{862}{0915094D0930}{[<004C>]TJ}
\GA{0915094D0930093E}{1151}{0915094D0930093E}{[<004C002A>]TJ}
\GA{0915094D0930093F}{1151}{0915094D0930093F}{[<0144004C>]TJ}
\GA{0915094D09320947}{889}{0915094D09320947}{[<0079>234 <0030>]TJ}
\GA{0915094D0935}{1290}{0915094D0935}{[<007A>]TJ}
\GA{0915094D0935093E}{1579}{0915094D0935093E}{[<007A002A>]TJ}
\GA{0915094D09350947}{1290}{0915094D09350947}{[<007A0030>]TJ}
\GA{0915094D0935094B}{1579}{0915094D0935094B}{[<007A0032>]TJ}
\GA{0915094D0936093E}{1686}{0915094D0936093E}{[<007B002A>]TJ}
\GA{0915094D0937}{830}{0915094D0937}{[<0043>]TJ}
\GA{0915094D09370902}{830}{0915094D09370902}{[<00430001>]TJ}
\GA{0915094D09370903}{1123}{0915094D09370903}{[<00430002>]TJ}
\GA{0915094D0937093E}{1119}{0915094D0937093E}{[<0043002A>]TJ}
\GA{0915094D0937093E0902}{1119}{0915094D0937093E0902}{[<0043006D>]TJ}
\GA{0915094D0937093E0903}{1412}{0915094D0937093E0903}{[<0043002A0002>]TJ}
\GA{0915094D0937093F}{1119}{0915094D0937093F}{[<014A0043>]TJ}
\GA{0915094D09370940}{1119}{0915094D09370940}{[<0043002C>]TJ}
\GA{0915094D09370941}{830}{0915094D09370941}{[<0043002D>]TJ}
\GA{0915094D09370942}{830}{0915094D09370942}{[<0043002E>]TJ}
\GA{0915094D09370947}{830}{0915094D09370947}{[<00430030>]TJ}
\GA{0915094D09370947093D}{1349}{0915094D09370947093D}{[<004300300040>]TJ}
\GA{0915094D09370948}{830}{0915094D09370948}{[<00430031>]TJ}
\GA{0915094D093709480903}{1123}{0915094D093709480903}{[<004300310002>]TJ}
\GA{0915094D0937094B}{1119}{0915094D0937094B}{[<00430032>]TJ}
\GA{0915094D0937094B093D}{1638}{0915094D0937094B093D}{[<004300320040>]TJ}
\GA{0915094D0937094D0923093E}{1571}{0915094D0937094D0923093E}{[<0081002A>]TJ}
\GA{0915094D0937094D0923094B}{1571}{0915094D0937094D0923094B}{[<00810032>]TJ}
\GA{0915094D0937094D0923094D092F093E}{1860}{0915094D0937094D0923094D092F093E}{[<0085002A>]TJ}
\GA{0915094D0937094D092E093E}{1417}{0915094D0937094D092E093E}{[<0082002A>]TJ}
\GA{0915094D0937094D092E094B093D0902}{1936}{0915094D0937094D092E094B093D0902}{[<0082003200400001>]TJ}
\GA{0915094D0937094D092E094D092F093E}{1728}{0915094D0937094D092E094D092F093E}{[<0086002A>]TJ}
\GA{0915094D0937094D092F}{1128}{0915094D0937094D092F}{[<0083>]TJ}
\GA{0915094D0937094D092F093E}{1417}{0915094D0937094D092F093E}{[<0083002A>]TJ}
\GA{0915094D0937094D092F0947}{1128}{0915094D0937094D092F0947}{[<0083>-5 <0030>]TJ}
\GA{0915094D0938}{1432}{0915094D0938}{[<007C>]TJ}
\GA{0915094D0938093E}{1721}{0915094D0938093E}{[<007C002A>]TJ}
\GA{0915094D0938093F}{1721}{0915094D0938093F}{[<0159007C>]TJ}
\GA{0915094D0938094D09300941}{1439}{0915094D0938094D09300941}{[<0084002D>]TJ}
\GA{0916}{890}{0916}{[<000C>]TJ}
\GA{09160902}{890}{09160902}{[<000C0001>]TJ}
\GA{0916093E}{1179}{0916093E}{[<000C002A>]TJ}
\GA{0916093F}{1179}{0916093F}{[<014C000C>]TJ}
\GA{09160940}{1179}{09160940}{[<000C002C>]TJ}
\GA{09160947}{890}{09160947}{[<000C0030>]TJ}
\GA{0916094B}{1179}{0916094B}{[<000C0032>]TJ}
\GA{0916094D092F}{1301}{0916094D092F}{[<0087>]TJ}
\GA{0916094D092F0902}{1301}{0916094D092F0902}{[<00870001>]TJ}
\GA{0916094D092F093E}{1590}{0916094D092F093E}{[<0087002A>]TJ}
\GA{0916094D092F093E0902}{1590}{0916094D092F093E0902}{[<0087006D>]TJ}
\GA{0916094D092F0947}{1301}{0916094D092F0947}{[<00870030>]TJ}
\GA{0916094D092F094B}{1590}{0916094D092F094B}{[<00870032>]TJ}
\GA{0917}{678}{0917}{[<000D>]TJ}
\GA{09170902}{678}{09170902}{[<000D0001>]TJ}
\GA{09170903}{971}{09170903}{[<000D0002>]TJ}
\GA{0917093E}{967}{0917093E}{[<000D002A>]TJ}
\GA{0917093F}{967}{0917093F}{[<0145000D>]TJ}
\GA{09170940}{967}{09170940}{[<000D002C>]TJ}
\GA{09170941}{678}{09170941}{[<000D002D>]TJ}
\GA{09170943}{678}{09170943}{[<000D002F>]TJ}
\GA{09170947}{678}{09170947}{[<000D0030>]TJ}
\GA{09170947093D}{1197}{09170947093D}{[<000D00300040>]TJ}
\GA{09170948}{678}{09170948}{[<000D0031>]TJ}
\GA{0917094B}{967}{0917094B}{[<000D0032>]TJ}
\GA{0917094B093D}{1486}{0917094B093D}{[<000D00320040>]TJ}
\GA{0917094C}{967}{0917094C}{[<000D0033>]TJ}
\GA{0917094D09170941}{1038}{0917094D09170941}{[<0088002D>]TJ}
\GA{0917094D0917094D0930}{1032}{0917094D0917094D0930}{[<0092>]TJ}
\GA{0917094D091C}{1157}{0917094D091C}{[<0089>]TJ}
\GA{0917094D09260943}{979}{0917094D09260943}{1 0 0 1 0 0 Tm<008A>Tj 1 0 0 1 1005 -56 Tm<002F>Tj}
\GA{0917094D0927}{1083}{0917094D0927}{[<008B>]TJ}
\GA{0917094D09270902}{1083}{0917094D09270902}{[<008B>1 <0001>]TJ}
\GA{0917094D09270903}{1376}{0917094D09270903}{[<008B0002>]TJ}
\GA{0917094D0927093E}{1372}{0917094D0927093E}{[<008B002A>]TJ}
\GA{0917094D0927093F}{1372}{0917094D0927093F}{[<0153008B>]TJ}
\GA{0917094D09270942}{1083}{0917094D09270942}{[<008B>1 <002E>]TJ}
\GA{0917094D09270947}{1083}{0917094D09270947}{[<008B>1 <0030>]TJ}
\GA{0917094D0927094B}{1372}{0917094D0927094B}{[<008B0032>]TJ}
\GA{0917094D0927094C}{1372}{0917094D0927094C}{[<008B0033>]TJ}
\GA{0917094D0928}{726}{0917094D0928}{[<008C>]TJ}
\GA{0917094D0928093F}{1015}{0917094D0928093F}{[<0147008C>]TJ}
\GA{0917094D0928093F0903}{1308}{0917094D0928093F0903}{[<0147008C0002>]TJ}
\GA{0917094D09280947}{726}{0917094D09280947}{[<008C0030>]TJ}
\GA{0917094D0928094D092F093E}{1279}{0917094D0928094D092F093E}{[<0093002A>]TJ}
\GA{0917094D092C0941}{1010}{0917094D092C0941}{[<008D002D>]TJ}
\GA{0917094D092D093E}{1383}{0917094D092D093E}{[<008E002A>]TJ}
\GA{0917094D092D0942}{1094}{0917094D092D0942}{[<008E>1 <002E>]TJ}
\GA{0917094D092F}{1009}{0917094D092F}{[<008F>]TJ}
\GA{0917094D092F0902}{1009}{0917094D092F0902}{[<008F>-3 <0001>]TJ}
\GA{0917094D092F093E}{1298}{0917094D092F093E}{[<008F002A>]TJ}
\GA{0917094D092F093E0903}{1591}{0917094D092F093E0903}{[<008F002A0002>]TJ}
\GA{0917094D092F0947}{1009}{0917094D092F0947}{[<008F>-3 <0030>]TJ}
\GA{0917094D092F09480903}{1302}{0917094D092F09480903}{[<008F>-3 <0031>3 <0002>]TJ}
\GA{0917094D0930}{673}{0917094D0930}{[<004D>]TJ}
\GA{0917094D0930093E}{962}{0917094D0930093E}{[<004D002A>]TJ}
\GA{0917094D09300940}{962}{0917094D09300940}{[<004D002C>]TJ}
\GA{0917094D09300947}{673}{0917094D09300947}{[<004D>-4 <0030>]TJ}
\GA{0917094D0930094D092F}{1006}{0917094D0930094D092F}{[<0094>]TJ}
\GA{0917094D0930094D092F093E}{1295}{0917094D0930094D092F093E}{[<0094002A>]TJ}
\GA{0917094D0930094D092F093E0903}{1588}{0917094D0930094D092F093E0903}{[<0094002A0002>]TJ}
\GA{0917094D0930094D092F094B}{1295}{0917094D0930094D092F094B}{[<00940032>]TJ}
\GA{0917094D0932}{1154}{0917094D0932}{[<0090>]TJ}
\GA{0917094D0932093F}{1443}{0917094D0932093F}{[<01530090>]TJ}
\GA{0917094D0935}{994}{0917094D0935}{[<0091>]TJ}
\GA{0917094D0935093F}{1283}{0917094D0935093F}{[<01500091>]TJ}
\GA{0917094D09350943}{994}{0917094D09350943}{[<0091002F>]TJ}
\GA{0917094D0935094D092F093E}{1601}{0917094D0935094D092F093E}{[<0095002A>]TJ}
\GA{0918}{738}{0918}{[<000E>]TJ}
\GA{0918093E}{1027}{0918093E}{[<000E002A>]TJ}
\GA{0918093E0903}{1320}{0918093E0903}{[<000E002A0002>]TJ}
\GA{09180941}{738}{09180941}{[<000E002D>]TJ}
\GA{09180943}{738}{09180943}{[<000E002F>]TJ}
\GA{0918094B}{1027}{0918094B}{[<000E0032>]TJ}
\GA{0918094D0930}{750}{0918094D0930}{[<004E>]TJ}
\GA{0919094D0915}{752}{0919094D0915}{[<0096>]TJ}
\GA{0919094D0915093E}{1041}{0919094D0915093E}{[<0096002A>]TJ}
\GA{0919094D0915093F}{1041}{0919094D0915093F}{[<01450096>]TJ}
\GA{0919094D09150941}{752}{0919094D09150941}{1 0 0 1 0 0 Tm<0096>Tj 1 0 0 1 553 -319 Tm<002D>Tj}
\GA{0919094D0915094D0924093F}{1041}{0919094D0915094D0924093F}{[<0145009B>]TJ}
\GA{0919094D0915094D092F}{1102}{0919094D0915094D092F}{[<009C>]TJ}
\GA{0919094D0915094D092F0902}{1102}{0919094D0915094D092F0902}{[<009C>40 <0001>]TJ}
\GA{0919094D0915094D092F093E}{1391}{0919094D0915094D092F093E}{[<009C002A>]TJ}
\GA{0919094D0917}{752}{0919094D0917}{[<0097>]TJ}
\GA{0919094D09170902}{752}{0919094D09170902}{[<0097>88 <0001>]TJ}
\GA{0919094D09170903}{1045}{0919094D09170903}{[<00970002>]TJ}
\GA{0919094D0917093E}{1041}{0919094D0917093E}{[<0097002A>]TJ}
\GA{0919094D0917093E0902}{1041}{0919094D0917093E0902}{[<0097006D>]TJ}
\GA{0919094D0917093F}{1041}{0919094D0917093F}{[<01450097>]TJ}
\GA{0919094D09170940}{1041}{0919094D09170940}{[<0097013F>]TJ}
\GA{0919094D09170941}{752}{0919094D09170941}{1 0 0 1 0 0 Tm<0097>Tj 1 0 0 1 669 -303 Tm<002D>Tj}
\GA{0919094D09170947}{752}{0919094D09170947}{[<0097>88 <0030>]TJ}
\GA{0919094D09170947093D}{1271}{0919094D09170947093D}{[<0097>88 <0030>-88 <0040>]TJ}
\GA{0919094D0917094B}{1041}{0919094D0917094B}{[<00970032>]TJ}
\GA{0919094D0917094B093D}{1560}{0919094D0917094B093D}{[<009700320040>]TJ}
\GA{0919094D0917094D092F}{1032}{0919094D0917094D092F}{[<009D>]TJ}
\GA{0919094D0917094D092F0902}{1032}{0919094D0917094D092F0902}{[<009D0001>]TJ}
\GA{0919094D0918}{752}{0919094D0918}{[<0098>]TJ}
\GA{0919094D0918093F}{1041}{0919094D0918093F}{[<01450098>]TJ}
\GA{0919094D0918094D092F}{1039}{0919094D0918094D092F}{[<009E>]TJ}
\GA{0919094D0928}{751}{0919094D0928}{[<0099>]TJ}
\GA{0919094D0928093E}{1040}{0919094D0928093E}{[<0099002A>]TJ}
\GA{0919094D0928093F}{1040}{0919094D0928093F}{[<01450099>]TJ}
\GA{0919094D092E093E}{1040}{0919094D092E093E}{[<009A002A>]TJ}
\GA{091A}{788}{091A}{[<000F>]TJ}
\GA{091A0903}{1081}{091A0903}{[<000F0002>]TJ}
\GA{091A093E}{1077}{091A093E}{[<000F002A>]TJ}
\GA{091A093E0902}{1077}{091A093E0902}{[<000F006D>]TJ}
\GA{091A093F}{1077}{091A093F}{[<0149000F>]TJ}
\GA{091A0940}{1077}{091A0940}{[<000F002C>]TJ}
\GA{091A0947}{788}{091A0947}{[<000F0030>]TJ}
\GA{091A0948}{788}{091A0948}{[<000F0031>]TJ}
\GA{091A094B}{1077}{091A094B}{[<000F0032>]TJ}
\GA{091A094B093D}{1596}{091A094B093D}{[<000F00320040>]TJ}
\GA{091A094C}{1077}{091A094C}{[<000F0033>]TJ}
\GA{091A094D091A}{794}{091A094D091A}{[<009F>]TJ}
\GA{091A094D091A093E}{1083}{091A094D091A093E}{[<009F002A>]TJ}
\GA{091A094D091A093F}{1083}{091A094D091A093F}{[<0149009F>]TJ}
\GA{091A094D091A0947}{794}{091A094D091A0947}{[<009F0030>]TJ}
\GA{091A094D091A0948}{794}{091A094D091A0948}{[<009F0031>]TJ}
\GA{091A094D091A094B}{1083}{091A094D091A094B}{[<009F0032>]TJ}
\GA{091A094D091B}{1268}{091A094D091B}{[<00A0>]TJ}
\GA{091A094D091B093E}{1557}{091A094D091B093E}{[<00A0002A>]TJ}
\GA{091A094D091B093E093D}{2076}{091A094D091B093E093D}{[<00A0002A0040>]TJ}
\GA{091A094D091B093F}{1557}{091A094D091B093F}{[<015700A0>]TJ}
\GA{091A094D091B0943}{1268}{091A094D091B0943}{1 0 0 1 0 0 Tm<00A0>Tj 1 0 0 1 996 38 Tm<002F>Tj}
\GA{091A094D091B0947}{1268}{091A094D091B0947}{[<00A0>54 <0030>]TJ}
\GA{091A094D091B094B0903}{1850}{091A094D091B094B0903}{[<00A000320002>]TJ}
\GA{091A094D091B094D09300941}{1268}{091A094D091B094D09300941}{1 0 0 1 0 0 Tm<00A0>Tj 1 0 0 1 996 38 Tm<0073>Tj}
\GA{091A094D091B094D0930094B}{1557}{091A094D091B094D0930094B}{1 0 0 1 0 0 Tm<00A0>Tj 1 0 0 1 996 38 Tm<0072>Tj 1 0 0 1 1268 0 Tm<0032>Tj}
\GA{091A094D091B094D0935}{1258}{091A094D091B094D0935}{[<00A2>]TJ}
\GA{091A094D092F}{1154}{091A094D092F}{[<00A1>]TJ}
\GA{091A094D092F0902}{1154}{091A094D092F0902}{[<00A1>1 <0001>]TJ}
\GA{091A094D092F0903}{1447}{091A094D092F0903}{[<00A10002>]TJ}
\GA{091A094D092F093E}{1443}{091A094D092F093E}{[<00A1002A>]TJ}
\GA{091A094D092F0941}{1154}{091A094D092F0941}{[<00A1>1 <002D>]TJ}
\GA{091A094D092F0947}{1154}{091A094D092F0947}{[<00A1>1 <0030>]TJ}
\GA{091A094D092F0947093D}{1673}{091A094D092F0947093D}{[<00A1>1 <0030>-1 <0040>]TJ}
\GA{091A094D092F094B}{1443}{091A094D092F094B}{[<00A10032>]TJ}
\GA{091A094D092F094B093D}{1962}{091A094D092F094B093D}{[<00A100320040>]TJ}
\GA{091B}{795}{091B}{[<0010>]TJ}
\GA{091C}{829}{091C}{[<0011>]TJ}
\GA{091C0902}{829}{091C0902}{[<00110001>]TJ}
\GA{091C0903}{1122}{091C0903}{[<00110002>]TJ}
\GA{091C093E}{1118}{091C093E}{[<0011002A>]TJ}
\GA{091C093E0903}{1411}{091C093E0903}{[<0011002A0002>]TJ}
\GA{091C093F}{1118}{091C093F}{[<014A0011>]TJ}
\GA{091C0940}{1118}{091C0940}{[<0011002C>]TJ}
\GA{091C0941}{829}{091C0941}{[<0011002D>]TJ}
\GA{091C0943}{829}{091C0943}{[<0011002F>]TJ}
\GA{091C0947}{829}{091C0947}{[<00110030>]TJ}
\GA{091C0947093D}{1348}{091C0947093D}{[<001100300040>]TJ}
\GA{091C094B}{1118}{091C094B}{[<00110032>]TJ}
\GA{091C094B093D}{1637}{091C094B093D}{[<001100320040>]TJ}
\GA{091C094D091C}{849}{091C094D091C}{[<00A3>]TJ}
\GA{091C094D091C0902}{849}{091C094D091C0902}{[<00A30001>]TJ}
\GA{091C094D091C093E}{1138}{091C094D091C093E}{[<00A3002A>]TJ}
\GA{091C094D091C0940}{1138}{091C094D091C0940}{[<00A3002C>]TJ}
\GA{091C094D091C0947}{849}{091C094D091C0947}{[<00A30030>]TJ}
\GA{091C094D091C094B}{1138}{091C094D091C094B}{[<00A30032>]TJ}
\GA{091C094D091C094D091E093E}{1479}{091C094D091C094D091E093E}{[<00A7002A>]TJ}
\GA{091C094D091C094D091E0947}{1190}{091C094D091C094D091E0947}{[<00A7>-1 <0030>]TJ}
\GA{091C094D091C094D0935}{1436}{091C094D091C094D0935}{[<00A6>]TJ}
\GA{091C094D091E}{795}{091C094D091E}{[<0044>]TJ}
\GA{091C094D091E093E}{1084}{091C094D091E093E}{[<0044002A>]TJ}
\GA{091C094D091E093E0902}{1084}{091C094D091E093E0902}{[<0044006D>]TJ}
\GA{091C094D091E0947}{795}{091C094D091E0947}{[<00440030>]TJ}
\GA{091C094D091E0948}{795}{091C094D091E0948}{[<00440031>]TJ}
\GA{091C094D091E094B}{1084}{091C094D091E094B}{[<00440032>]TJ}
\GA{091C094D092F}{1177}{091C094D092F}{[<00A4>]TJ}
\GA{091C094D092F093E}{1466}{091C094D092F093E}{[<00A4002A>]TJ}
\GA{091C094D092F0947}{1177}{091C094D092F0947}{[<00A4>-3 <0030>]TJ}
\GA{091C094D092F094B}{1466}{091C094D092F094B}{[<00A40032>]TJ}
\GA{091C094D0930094B}{1087}{091C094D0930094B}{[<004F0032>]TJ}
\GA{091C094D0935}{1156}{091C094D0935}{[<00A5>]TJ}
\GA{091E}{849}{091E}{[<0012>]TJ}
\GA{091E094D091A}{849}{091E094D091A}{[<00A8>]TJ}
\GA{091E094D091A093E}{1138}{091E094D091A093E}{[<00A8002A>]TJ}
\GA{091E094D091A093F}{1138}{091E094D091A093F}{[<014B00A8>]TJ}
\GA{091E094D091B}{1255}{091E094D091B}{[<00A9>]TJ}
\GA{091E094D091B093E}{1544}{091E094D091B093E}{[<00A9002A>]TJ}
\GA{091E094D091C}{849}{091E094D091C}{[<00AA>]TJ}
\GA{091E094D091C0940}{1138}{091E094D091C0940}{[<00AA002C>]TJ}
\GA{091E094D091C094D091E093E}{1494}{091E094D091C094D091E093E}{[<00AB002A>]TJ}
\GA{091F}{631}{091F}{[<0013>]TJ}
\GA{091F0902}{631}{091F0902}{[<0013>-2 <0001>]TJ}
\GA{091F093E}{920}{091F093E}{[<0013002A>]TJ}
\GA{091F093F}{920}{091F093F}{[<01440013>]TJ}
\GA{091F0940}{920}{091F0940}{[<0013002C>]TJ}
\GA{091F0941}{631}{091F0941}{1 0 0 1 0 0 Tm<0013>Tj 1 0 0 1 507 36 Tm<002D>Tj}
\GA{091F0947}{631}{091F0947}{[<0013>-2 <0030>]TJ}
\GA{091F094B}{920}{091F094B}{[<00130032>]TJ}
\GA{091F094C}{920}{091F094C}{[<00130033>]TJ}
\GA{091F094D09380941}{723}{091F094D09380941}{1 0 0 1 0 0 Tm<00AC>Tj 1 0 0 1 701 -311 Tm<002D>Tj}
\GA{0920093F}{942}{0920093F}{[<01440014>]TJ}
\GA{0921}{630}{0921}{[<0015>]TJ}
\GA{0921093E}{919}{0921093E}{[<0015002A>]TJ}
\GA{09210947}{630}{09210947}{[<0015>-3 <0030>]TJ}
\GA{0921094D0917}{661}{0921094D0917}{[<00AD>]TJ}
\GA{0921094D0917093E}{950}{0921094D0917093E}{[<00AD002A>]TJ}
\GA{0921094D092F}{1221}{0921094D092F}{[<00AE>]TJ}
\GA{0921094D092F0947}{1221}{0921094D092F0947}{[<00AE>-3 <0030>]TJ}
\GA{0922}{627}{0922}{[<0016>]TJ}
\GA{09220902}{627}{09220902}{[<0016>-9 <0001>]TJ}
\GA{0922093E}{916}{0922093E}{[<0016002A>]TJ}
\GA{0922093F}{916}{0922093F}{[<01440016>]TJ}
\GA{09220941}{627}{09220941}{1 0 0 1 0 0 Tm<0016>Tj 1 0 0 1 517 57 Tm<002D>Tj}
\GA{0922094B}{916}{0922094B}{[<00160032>]TJ}
\GA{0922094D092F093E}{1474}{0922094D092F093E}{[<00AF002A>]TJ}
\GA{0923}{832}{0923}{[<0017>]TJ}
\GA{09230902}{832}{09230902}{[<00170001>]TJ}
\GA{09230903}{1125}{09230903}{[<00170002>]TJ}
\GA{0923093E}{1121}{0923093E}{[<0017002A>]TJ}
\GA{0923093E0902}{1121}{0923093E0902}{[<0017006D>]TJ}
\GA{0923093E0903}{1414}{0923093E0903}{[<0017002A0002>]TJ}
\GA{0923093F}{1121}{0923093F}{[<014A0017>]TJ}
\GA{09230940}{1121}{09230940}{[<0017002C>]TJ}
\GA{092309400902}{1121}{092309400902}{[<0017015B>]TJ}
\GA{09230941}{832}{09230941}{[<0017002D>]TJ}
\GA{092309410903}{1125}{092309410903}{[<0017002D0002>]TJ}
\GA{09230942}{832}{09230942}{[<0017002E>]TJ}
\GA{09230947}{832}{09230947}{[<00170030>]TJ}
\GA{09230947093D}{1351}{09230947093D}{[<001700300040>]TJ}
\GA{09230948}{832}{09230948}{[<00170031>]TJ}
\GA{092309480903}{1125}{092309480903}{[<001700310002>]TJ}
\GA{0923094B}{1121}{0923094B}{[<00170032>]TJ}
\GA{0923094B0903}{1414}{0923094B0903}{[<001700320002>]TJ}
\GA{0923094B093D}{1640}{0923094B093D}{[<001700320040>]TJ}
\GA{0923094C}{1121}{0923094C}{[<00170033>]TJ}
\GA{0923094D091F}{1071}{0923094D091F}{[<00B0>]TJ}
\GA{0923094D0921}{1030}{0923094D0921}{[<00B1>]TJ}
\GA{0923094D09210902}{1030}{0923094D09210902}{[<00B1>-4 <0001>]TJ}
\GA{0923094D0921093E}{1319}{0923094D0921093E}{[<00B1002A>]TJ}
\GA{0923094D0921093F}{1319}{0923094D0921093F}{[<015100B1>]TJ}
\GA{0923094D09210941}{1030}{0923094D09210941}{1 0 0 1 0 0 Tm<00B1>Tj 1 0 0 1 910 5 Tm<002D>Tj}
\GA{0923094D09210947}{1030}{0923094D09210947}{[<00B1>-4 <0030>]TJ}
\GA{0923094D0921094B}{1319}{0923094D0921094B}{[<00B10032>]TJ}
\GA{0923094D0922}{1067}{0923094D0922}{[<00B2>]TJ}
\GA{0923094D0923}{1302}{0923094D0923}{[<00B3>]TJ}
\GA{0923094D092F}{1111}{0923094D092F}{[<00B4>]TJ}
\GA{0923094D092F0902}{1111}{0923094D092F0902}{[<00B4>-3 <0001>]TJ}
\GA{0923094D092F093E}{1400}{0923094D092F093E}{[<00B4002A>]TJ}
\GA{0923094D092F0941}{1111}{0923094D092F0941}{[<00B4>-3 <002D>]TJ}
\GA{0923094D092F0947}{1111}{0923094D092F0947}{[<00B4>-3 <0030>]TJ}
\GA{0923094D092F0948}{1111}{0923094D092F0948}{[<00B4>-3 <0031>]TJ}
\GA{0923094D0935}{1106}{0923094D0935}{[<00B5>]TJ}
\GA{0924}{663}{0924}{[<0018>]TJ}
\GA{09240902}{663}{09240902}{[<00180001>]TJ}
\GA{09240903}{956}{09240903}{[<00180002>]TJ}
\GA{0924093E}{952}{0924093E}{[<0018002A>]TJ}
\GA{0924093E0902}{952}{0924093E0902}{[<0018006D>]TJ}
\GA{0924093E0903}{1245}{0924093E0903}{[<0018002A0002>]TJ}
\GA{0924093E093D}{1471}{0924093E093D}{[<0018002A0040>]TJ}
\GA{0924093F}{952}{0924093F}{[<01450018>]TJ}
\GA{0924093F0902}{952}{0924093F0902}{[<014500180001>]TJ}
\GA{0924093F0903}{1245}{0924093F0903}{[<014500180002>]TJ}
\GA{09240940}{952}{09240940}{[<0018002C>]TJ}
\GA{09240941}{663}{09240941}{[<0018002D>]TJ}
\GA{092409410902}{663}{092409410902}{[<0018002D0001>]TJ}
\GA{092409410903}{956}{092409410903}{[<0018002D0002>]TJ}
\GA{09240942}{663}{09240942}{[<0018002E>]TJ}
\GA{09240943}{663}{09240943}{[<0018002F>]TJ}
\GA{09240947}{663}{09240947}{[<00180030>]TJ}
\GA{092409470903}{956}{092409470903}{[<001800300002>]TJ}
\GA{09240947093D}{1182}{09240947093D}{[<001800300040>]TJ}
\GA{09240948}{663}{09240948}{[<00180031>]TJ}
\GA{092409480903}{956}{092409480903}{[<001800310002>]TJ}
\GA{0924094B}{952}{0924094B}{[<00180032>]TJ}
\GA{0924094B0903}{1245}{0924094B0903}{[<001800320002>]TJ}
\GA{0924094B093D}{1471}{0924094B093D}{[<001800320040>]TJ}
\GA{0924094C}{952}{0924094C}{[<00180033>]TJ}
\GA{0924094D}{664}{0924094D}{[<0047>]TJ}
\GA{0924094D0915}{1137}{0924094D0915}{[<00B6>]TJ}
\GA{0924094D09150903}{1430}{0924094D09150903}{[<00B60002>]TJ}
\GA{0924094D0915093E}{1426}{0924094D0915093E}{[<00B6002A>]TJ}
\GA{0924094D0915093F}{1426}{0924094D0915093F}{[<014D00B6>]TJ}
\GA{0924094D0915093F0902}{1426}{0924094D0915093F0902}{[<014D00B6>226 <0001>]TJ}
\GA{0924094D09150940}{1426}{0924094D09150940}{[<00B60140>]TJ}
\GA{0924094D09150941}{1137}{0924094D09150941}{[<00B6>226 <002D>]TJ}
\GA{0924094D09150943}{1137}{0924094D09150943}{[<00B6>226 <002F>]TJ}
\GA{0924094D09150947}{1137}{0924094D09150947}{[<00B6>226 <0030>]TJ}
\GA{0924094D0915094B093D}{1945}{0924094D0915094B093D}{[<00B600320040>]TJ}
\GA{0924094D0915094D0930}{1182}{0924094D0915094D0930}{[<00C1>]TJ}
\GA{0924094D0915094D0930093F}{1471}{0924094D0915094D0930093F}{[<014E00C1>]TJ}
\GA{0924094D0915094D09320947}{1189}{0924094D0915094D09320947}{[<00C2>234 <0030>]TJ}
\GA{0924094D0915094D0935}{1600}{0924094D0915094D0935}{[<00C3>]TJ}
\GA{0924094D0915094D09350947}{1600}{0924094D0915094D09350947}{[<00C30030>]TJ}
\GA{0924094D0915094D0937}{1170}{0924094D0915094D0937}{[<00C4>]TJ}
\GA{0924094D0915094D0937093F}{1459}{0924094D0915094D0937093F}{[<015500C4>]TJ}
\GA{0924094D0915094D09370947}{1170}{0924094D0915094D09370947}{[<00C40030>]TJ}
\GA{0924094D0916093E}{1488}{0924094D0916093E}{[<00B7002A>]TJ}
\GA{0924094D0924}{769}{0924094D0924}{[<00B8>]TJ}
\GA{0924094D09240902}{769}{0924094D09240902}{[<00B80001>]TJ}
\GA{0924094D0924093E}{1058}{0924094D0924093E}{[<00B8002A>]TJ}
\GA{0924094D0924093E0902}{1058}{0924094D0924093E0902}{[<00B8006D>]TJ}
\GA{0924094D0924093E0903}{1351}{0924094D0924093E0903}{[<00B8002A0002>]TJ}
\GA{0924094D0924093F}{1058}{0924094D0924093F}{[<014800B8>]TJ}
\GA{0924094D0924093F0902}{1058}{0924094D0924093F0902}{[<014800B80001>]TJ}
\GA{0924094D0924093F0903}{1351}{0924094D0924093F0903}{[<014800B80002>]TJ}
\GA{0924094D09240940}{1058}{0924094D09240940}{[<00B8002C>]TJ}
\GA{0924094D09240941}{769}{0924094D09240941}{[<00B8002D>]TJ}
\GA{0924094D092409410903}{1062}{0924094D092409410903}{[<00B8002D0002>]TJ}
\GA{0924094D09240943}{769}{0924094D09240943}{[<00B8002F>]TJ}
\GA{0924094D09240947}{769}{0924094D09240947}{[<00B80030>]TJ}
\GA{0924094D092409470903}{1062}{0924094D092409470903}{[<00B800300002>]TJ}
\GA{0924094D09240947093D}{1288}{0924094D09240947093D}{[<00B800300040>]TJ}
\GA{0924094D0924094B}{1058}{0924094D0924094B}{[<00B80032>]TJ}
\GA{0924094D0924094B093D}{1577}{0924094D0924094B093D}{[<00B800320040>]TJ}
\GA{0924094D0924094C}{1058}{0924094D0924094C}{[<00B80033>]TJ}
\GA{0924094D0924094D092F}{1020}{0924094D0924094D092F}{[<00C5>]TJ}
\GA{0924094D0924094D092F093E}{1309}{0924094D0924094D092F093E}{[<00C5002A>]TJ}
\GA{0924094D0924094D092F0947}{1020}{0924094D0924094D092F0947}{[<00C5>-4 <0030>]TJ}
\GA{0924094D0924094D092F0948}{1020}{0924094D0924094D092F0948}{[<00C5>-4 <0031>]TJ}
\GA{0924094D0924094D092F094B}{1309}{0924094D0924094D092F094B}{[<00C50032>]TJ}
\GA{0924094D0924094D0935}{981}{0924094D0924094D0935}{[<00C7>]TJ}
\GA{0924094D0924094D09350902}{981}{0924094D0924094D09350902}{[<00C7>-3 <0001>]TJ}
\GA{0924094D0924094D0935093E}{1270}{0924094D0924094D0935093E}{[<00C7002A>]TJ}
\GA{0924094D0924094D09350947}{981}{0924094D0924094D09350947}{[<00C7>-3 <0030>]TJ}
\GA{0924094D0924094D09350947093D}{1500}{0924094D0924094D09350947093D}{[<00C7>-3 <0030>3 <0040>]TJ}
\GA{0924094D0925}{1007}{0924094D0925}{[<00B9>]TJ}
\GA{0924094D09250903}{1300}{0924094D09250903}{[<00B90002>]TJ}
\GA{0924094D0925093E}{1296}{0924094D0925093E}{[<00B9002A>]TJ}
\GA{0924094D0928}{691}{0924094D0928}{[<00BA>]TJ}
\GA{0924094D09280902}{691}{0924094D09280902}{[<00BA>-4 <0001>]TJ}
\GA{0924094D09280903}{984}{0924094D09280903}{[<00BA0002>]TJ}
\GA{0924094D0928093E}{980}{0924094D0928093E}{[<00BA002A>]TJ}
\GA{0924094D09280947}{691}{0924094D09280947}{[<00BA>-4 <0030>]TJ}
\GA{0924094D09280947093D}{1210}{0924094D09280947093D}{[<00BA>-4 <0030>4 <0040>]TJ}
\GA{0924094D0928094B}{980}{0924094D0928094B}{[<00BA0032>]TJ}
\GA{0924094D0928094B093D}{1499}{0924094D0928094B093D}{[<00BA00320040>]TJ}
\GA{0924094D092A}{954}{0924094D092A}{[<00BB>]TJ}
\GA{0924094D092A093E}{1243}{0924094D092A093E}{[<00BB002A>]TJ}
\GA{0924094D092A093F}{1243}{0924094D092A093F}{[<014F00BB>]TJ}
\GA{0924094D092A0941}{954}{0924094D092A0941}{[<00BB>-3 <002D>]TJ}
\GA{0924094D092A09410902}{954}{0924094D092A09410902}{[<00BB>-3 <002D0001>]TJ}
\GA{0924094D092A0942}{954}{0924094D092A0942}{[<00BB>-3 <002E>]TJ}
\GA{0924094D092A0943}{954}{0924094D092A0943}{[<00BB>-3 <002F>]TJ}
\GA{0924094D092A094D0930}{956}{0924094D092A094D0930}{[<00C8>]TJ}
\GA{0924094D092A094D0930093E}{1245}{0924094D092A094D0930093E}{[<00C8002A>]TJ}
\GA{0924094D092A094D09300947}{956}{0924094D092A094D09300947}{[<00C80030>]TJ}
\GA{0924094D092A094D0930094B}{1245}{0924094D092A094D0930094B}{[<00C80032>]TJ}
\GA{0924094D092B}{1163}{0924094D092B}{[<00BC>]TJ}
\GA{0924094D092E}{965}{0924094D092E}{[<00BD>]TJ}
\GA{0924094D092E093E}{1254}{0924094D092E093E}{[<00BD002A>]TJ}
\GA{0924094D092E093E093D}{1773}{0924094D092E093E093D}{[<00BD002A0040>]TJ}
\GA{0924094D092E0940}{1254}{0924094D092E0940}{[<00BD002C>]TJ}
\GA{0924094D092E0947}{965}{0924094D092E0947}{[<00BD>-4 <0030>]TJ}
\GA{0924094D092E0948}{965}{0924094D092E0948}{[<00BD>-4 <0031>]TJ}
\GA{0924094D092E094B}{1254}{0924094D092E094B}{[<00BD0032>]TJ}
\GA{0924094D092E094D092F}{1329}{0924094D092E094D092F}{[<00C9>]TJ}
\GA{0924094D092E094D092F0902}{1329}{0924094D092E094D092F0902}{[<00C9>-3 <0001>]TJ}
\GA{0924094D092E094D092F093E}{1618}{0924094D092E094D092F093E}{[<00C9002A>]TJ}
\GA{0924094D092E094D092F0947}{1329}{0924094D092E094D092F0947}{[<00C9>-3 <0030>]TJ}
\GA{0924094D092E094D092F0947093D}{1848}{0924094D092E094D092F0947093D}{[<00C9>-3 <0030>3 <0040>]TJ}
\GA{0924094D092F}{1001}{0924094D092F}{[<00BE>]TJ}
\GA{0924094D092F0902}{1001}{0924094D092F0902}{[<00BE>-3 <0001>]TJ}
\GA{0924094D092F0903}{1294}{0924094D092F0903}{[<00BE0002>]TJ}
\GA{0924094D092F093E}{1290}{0924094D092F093E}{[<00BE002A>]TJ}
\GA{0924094D092F093E0902}{1290}{0924094D092F093E0902}{[<00BE006D>]TJ}
\GA{0924094D092F0941}{1001}{0924094D092F0941}{[<00BE>-3 <002D>]TJ}
\GA{0924094D092F0947}{1001}{0924094D092F0947}{[<00BE>-3 <0030>]TJ}
\GA{0924094D092F0947093D}{1520}{0924094D092F0947093D}{[<00BE>-3 <0030>3 <0040>]TJ}
\GA{0924094D092F0948}{1001}{0924094D092F0948}{[<00BE>-3 <0031>]TJ}
\GA{0924094D092F094B}{1290}{0924094D092F094B}{[<00BE0032>]TJ}
\GA{0924094D092F094B0903}{1583}{0924094D092F094B0903}{[<00BE00320002>]TJ}
\GA{0924094D092F094B093D}{1809}{0924094D092F094B093D}{[<00BE00320040>]TJ}
\GA{0924094D092F094C}{1290}{0924094D092F094C}{[<00BE0033>]TJ}
\GA{0924094D0930}{664}{0924094D0930}{[<0050>]TJ}
\GA{0924094D09300902}{664}{0924094D09300902}{[<0050>-4 <0001>]TJ}
\GA{0924094D0930093E}{953}{0924094D0930093E}{[<0050002A>]TJ}
\GA{0924094D0930093F}{953}{0924094D0930093F}{[<01450050>]TJ}
\GA{0924094D09300940}{953}{0924094D09300940}{[<0050002C>]TJ}
\GA{0924094D09300947}{664}{0924094D09300947}{[<0050>-4 <0030>]TJ}
\GA{0924094D09300948}{664}{0924094D09300948}{[<0050>-4 <0031>]TJ}
\GA{0924094D0930094B}{953}{0924094D0930094B}{[<00500032>]TJ}
\GA{0924094D0930094D092F}{1023}{0924094D0930094D092F}{[<00C6>]TJ}
\GA{0924094D0930094D092F093E}{1312}{0924094D0930094D092F093E}{[<00C6002A>]TJ}
\GA{0924094D0930094D092F0947}{1023}{0924094D0930094D092F0947}{[<00C6>-3 <0030>]TJ}
\GA{0924094D0935}{966}{0924094D0935}{[<00BF>]TJ}
\GA{0924094D09350902}{966}{0924094D09350902}{[<00BF>-3 <0001>]TJ}
\GA{0924094D0935093E}{1255}{0924094D0935093E}{[<00BF002A>]TJ}
\GA{0924094D0935093E0903}{1548}{0924094D0935093E0903}{[<00BF002A0002>]TJ}
\GA{0924094D0935093F}{1255}{0924094D0935093F}{[<014F00BF>]TJ}
\GA{0924094D09350947}{966}{0924094D09350947}{[<00BF>-3 <0030>]TJ}
\GA{0924094D09350947093D}{1485}{0924094D09350947093D}{[<00BF>-3 <0030>3 <0040>]TJ}
\GA{0924094D0935094B}{1255}{0924094D0935094B}{[<00BF0032>]TJ}
\GA{0924094D0935094B0903}{1548}{0924094D0935094B0903}{[<00BF00320002>]TJ}
\GA{0924094D0938}{1138}{0924094D0938}{[<00C0>]TJ}
\GA{0924094D09380902}{1138}{0924094D09380902}{[<00C0>-3 <0001>]TJ}
\GA{0924094D0938093E}{1427}{0924094D0938093E}{[<00C0002A>]TJ}
\GA{0924094D0938093E0902}{1427}{0924094D0938093E0902}{[<00C0006D>]TJ}
\GA{0924094D0938093F}{1427}{0924094D0938093F}{[<015400C0>]TJ}
\GA{0924094D09380940}{1427}{0924094D09380940}{[<00C0002C>]TJ}
\GA{0924094D09380941}{1138}{0924094D09380941}{[<00C0>-3 <002D>]TJ}
\GA{0924094D09380942}{1138}{0924094D09380942}{[<00C0>-3 <002E>]TJ}
\GA{0924094D09380948}{1138}{0924094D09380948}{[<00C0>-3 <0031>]TJ}
\GA{0924094D0938094B093D}{1946}{0924094D0938094B093D}{[<00C000320040>]TJ}
\GA{0924094D0938094C}{1427}{0924094D0938094C}{[<00C00033>]TJ}
\GA{0924094D0938094D0925093E}{1826}{0924094D0938094D0925093E}{[<00CA002A>]TJ}
\GA{0924094D0938094D0925093F}{1826}{0924094D0938094D0925093F}{[<015A00CA>]TJ}
\GA{0924094D0938094D0928093E}{1493}{0924094D0938094D0928093E}{[<00CB002A>]TJ}
\GA{0924094D0938094D09280947}{1204}{0924094D0938094D09280947}{[<00CB>-3 <0030>]TJ}
\GA{0924094D0938094D092A}{1467}{0924094D0938094D092A}{[<00CC>]TJ}
\GA{0924094D0938094D092B0941}{1689}{0924094D0938094D092B0941}{[<00CD>231 <002D>]TJ}
\GA{0924094D0938094D092E}{1509}{0924094D0938094D092E}{[<00CE>]TJ}
\GA{0924094D0938094D092E093E}{1798}{0924094D0938094D092E093E}{[<00CE002A>]TJ}
\GA{0924094D0938094D092E0943}{1509}{0924094D0938094D092E0943}{[<00CE>-4 <002F>]TJ}
\GA{0924094D0938094D092F}{1479}{0924094D0938094D092F}{[<00CF>]TJ}
\GA{0924094D0938094D092F093E}{1768}{0924094D0938094D092F093E}{[<00CF002A>]TJ}
\GA{0924094D0938094D0935}{1450}{0924094D0938094D0935}{[<00D0>]TJ}
\GA{0924094D0938094D0935093E}{1739}{0924094D0938094D0935093E}{[<00D0002A>]TJ}
\GA{0925}{747}{0925}{[<0019>]TJ}
\GA{09250902}{747}{09250902}{[<00190001>]TJ}
\GA{0925093E}{1036}{0925093E}{[<0019002A>]TJ}
\GA{0925093E093D}{1555}{0925093E093D}{[<0019002A0040>]TJ}
\GA{0925093F}{1036}{0925093F}{[<01470019>]TJ}
\GA{09250947}{747}{09250947}{[<00190030>]TJ}
\GA{09250948}{747}{09250948}{[<00190031>]TJ}
\GA{0925094B}{1036}{0925094B}{[<00190032>]TJ}
\GA{0925094D092F}{1100}{0925094D092F}{[<00D1>]TJ}
\GA{0925094D092F093E}{1389}{0925094D092F093E}{[<00D1002A>]TJ}
\GA{0925094D092F0947}{1100}{0925094D092F0947}{[<00D10030>]TJ}
\GA{0925094D092F094B}{1389}{0925094D092F094B}{[<00D10032>]TJ}
\GA{0926}{620}{0926}{[<001A>]TJ}
\GA{09260902}{620}{09260902}{[<001A>-4 <0001>]TJ}
\GA{09260903}{913}{09260903}{[<001A0002>]TJ}
\GA{0926093E}{909}{0926093E}{[<001A002A>]TJ}
\GA{0926093E0902}{909}{0926093E0902}{[<001A006D>]TJ}
\GA{0926093E0903}{1202}{0926093E0903}{[<001A002A0002>]TJ}
\GA{0926093E093D}{1428}{0926093E093D}{[<001A002A0040>]TJ}
\GA{0926093F}{909}{0926093F}{[<0144001A>]TJ}
\GA{0926093F0902}{909}{0926093F0902}{[<0144001A>-4 <0001>]TJ}
\GA{0926093F0903}{1202}{0926093F0903}{[<0144001A0002>]TJ}
\GA{09260940}{909}{09260940}{[<001A002C>]TJ}
\GA{09260941}{619}{09260941}{[<0060>]TJ}
\GA{092609410903}{912}{092609410903}{[<00600002>]TJ}
\GA{09260942}{619}{09260942}{[<0064>]TJ}
\GA{09260943}{620}{09260943}{[<005C>]TJ}
\GA{09260947}{620}{09260947}{[<001A>-4 <0030>]TJ}
\GA{092609470903}{913}{092609470903}{[<001A>-4 <0030>4 <0002>]TJ}
\GA{09260947093D}{1139}{09260947093D}{[<001A>-4 <0030>4 <0040>]TJ}
\GA{09260948}{620}{09260948}{[<001A>-4 <0031>]TJ}
\GA{092609480903}{913}{092609480903}{[<001A>-4 <0031>4 <0002>]TJ}
\GA{0926094B}{909}{0926094B}{[<001A0032>]TJ}
\GA{0926094B0903}{1202}{0926094B0903}{[<001A00320002>]TJ}
\GA{0926094B093D}{1428}{0926094B093D}{[<001A00320040>]TJ}
\GA{0926094C}{909}{0926094C}{[<001A0033>]TJ}
\GA{0926094D}{620}{0926094D}{[<0048>]TJ}
\GA{0926094D0917}{620}{0926094D0917}{[<00D2>]TJ}
\GA{0926094D09170941}{620}{0926094D09170941}{1 0 0 1 0 0 Tm<00D2>Tj 1 0 0 1 683 -104 Tm<002D>Tj}
\GA{0926094D09170943}{620}{0926094D09170943}{1 0 0 1 0 0 Tm<00D2>Tj 1 0 0 1 683 -104 Tm<002F>Tj}
\GA{0926094D09170947}{620}{0926094D09170947}{[<00D2>-4 <0030>]TJ}
\GA{0926094D0917094C}{909}{0926094D0917094C}{[<00D20033>]TJ}
\GA{0926094D0917094D0930}{620}{0926094D0917094D0930}{[<00DA>]TJ}
\GA{0926094D0917094D0930093E}{909}{0926094D0917094D0930093E}{[<00DA002A>]TJ}
\GA{0926094D0918}{894}{0926094D0918}{[<00D3>]TJ}
\GA{0926094D09180943}{894}{0926094D09180943}{1 0 0 1 0 0 Tm<00D3>Tj 1 0 0 1 920 -56 Tm<002F>Tj}
\GA{0926094D0918094B}{1183}{0926094D0918094B}{[<00D30032>]TJ}
\GA{0926094D0926}{546}{0926094D0926}{[<00D4>]TJ}
\GA{0926094D09260902}{546}{0926094D09260902}{[<00D4>18 <0001>]TJ}
\GA{0926094D0926093F}{835}{0926094D0926093F}{[<014200D4>]TJ}
\GA{0926094D09260940}{835}{0926094D09260940}{[<00D4002C>]TJ}
\GA{0926094D09260941}{546}{0926094D09260941}{1 0 0 1 0 0 Tm<00D4>Tj 1 0 0 1 623 -140 Tm<002D>Tj}
\GA{0926094D092609410903}{839}{0926094D092609410903}{1 0 0 1 0 0 Tm<00D4>Tj 1 0 0 1 623 -140 Tm<002D>Tj 1 0 0 1 546 0 Tm<0002>Tj}
\GA{0926094D09260943}{546}{0926094D09260943}{1 0 0 1 0 0 Tm<00D4>Tj 1 0 0 1 623 -140 Tm<002F>Tj}
\GA{0926094D09260947}{546}{0926094D09260947}{[<00D4>18 <0030>]TJ}
\GA{0926094D0926094B}{835}{0926094D0926094B}{[<00D40032>]TJ}
\GA{0926094D0926094D0930}{546}{0926094D0926094D0930}{[<00DB>]TJ}
\GA{0926094D0926094D0935}{546}{0926094D0926094D0935}{[<00DC>]TJ}
\GA{0926094D0926094D0935093F}{835}{0926094D0926094D0935093F}{[<014200DC>]TJ}
\GA{0926094D0926094D09350947}{546}{0926094D0926094D09350947}{[<00DC>18 <0030>]TJ}
\GA{0926094D0927}{1010}{0926094D0927}{[<00D5>]TJ}
\GA{0926094D09270902}{1010}{0926094D09270902}{[<00D5>2 <0001>]TJ}
\GA{0926094D09270903}{1303}{0926094D09270903}{[<00D50002>]TJ}
\GA{0926094D0927093E}{1299}{0926094D0927093E}{[<00D5002A>]TJ}
\GA{0926094D0927093E0902}{1299}{0926094D0927093E0902}{[<00D5006D>]TJ}
\GA{0926094D0927093E0903}{1592}{0926094D0927093E0903}{[<00D5002A0002>]TJ}
\GA{0926094D0927093F}{1299}{0926094D0927093F}{[<015000D5>]TJ}
\GA{0926094D0927093F0902}{1299}{0926094D0927093F0902}{[<015000D5>2 <0001>]TJ}
\GA{0926094D0927093F0903}{1592}{0926094D0927093F0903}{[<015000D50002>]TJ}
\GA{0926094D09270940}{1299}{0926094D09270940}{[<00D5002C>]TJ}
\GA{0926094D09270942}{1010}{0926094D09270942}{1 0 0 1 0 0 Tm<00D5>Tj 1 0 0 1 1053 -56 Tm<002E>Tj}
\GA{0926094D09270947}{1010}{0926094D09270947}{[<00D5>2 <0030>]TJ}
\GA{0926094D092709470903}{1303}{0926094D092709470903}{[<00D5>2 <0030>-2 <0002>]TJ}
\GA{0926094D09270947093D}{1529}{0926094D09270947093D}{[<00D5>2 <0030>-2 <0040>]TJ}
\GA{0926094D09270948}{1010}{0926094D09270948}{[<00D5>2 <0031>]TJ}
\GA{0926094D0927094B}{1299}{0926094D0927094B}{[<00D50032>]TJ}
\GA{0926094D0927094B093D}{1818}{0926094D0927094B093D}{[<00D500320040>]TJ}
\GA{0926094D0927094C}{1299}{0926094D0927094C}{[<00D50033>]TJ}
\GA{0926094D0927094D092F}{1468}{0926094D0927094D092F}{[<00DD>]TJ}
\GA{0926094D0927094D092F093E}{1757}{0926094D0927094D092F093E}{[<00DD002A>]TJ}
\GA{0926094D0927094D092F0948}{1468}{0926094D0927094D092F0948}{[<00DD0031>]TJ}
\GA{0926094D0927094D0935}{1010}{0926094D0927094D0935}{[<00DE>]TJ}
\GA{0926094D092C}{767}{0926094D092C}{[<00D6>]TJ}
\GA{0926094D092C093E}{1056}{0926094D092C093E}{[<00D6002A>]TJ}
\GA{0926094D092C0940}{1056}{0926094D092C0940}{[<00D6002C>]TJ}
\GA{0926094D092C0941}{767}{0926094D092C0941}{1 0 0 1 0 0 Tm<00D6>Tj 1 0 0 1 808 -56 Tm<002D>Tj}
\GA{0926094D092D}{932}{0926094D092D}{[<00D7>]TJ}
\GA{0926094D092D093E}{1221}{0926094D092D093E}{[<00D7002A>]TJ}
\GA{0926094D092D093F}{1221}{0926094D092D093F}{[<014E00D7>]TJ}
\GA{0926094D092D0941}{932}{0926094D092D0941}{1 0 0 1 0 0 Tm<00D7>Tj 1 0 0 1 983 -75 Tm<002D>Tj}
\GA{0926094D092D0942}{932}{0926094D092D0942}{1 0 0 1 0 0 Tm<00D7>Tj 1 0 0 1 983 -75 Tm<002E>Tj}
\GA{0926094D092D0947}{932}{0926094D092D0947}{[<00D7>4 <0030>]TJ}
\GA{0926094D092D094B}{1221}{0926094D092D094B}{[<00D70032>]TJ}
\GA{0926094D092D094D0930093E}{1221}{0926094D092D094D0930093E}{[<00DF002A>]TJ}
\GA{0926094D092F}{730}{0926094D092F}{[<00D9>]TJ}
\GA{0926094D092F0902}{730}{0926094D092F0902}{[<00D9>-13 <0001>]TJ}
\GA{0926094D092F0903}{1023}{0926094D092F0903}{[<00D90002>]TJ}
\GA{0926094D092F093E}{1019}{0926094D092F093E}{[<00D9002A>]TJ}
\GA{0926094D092F0941}{730}{0926094D092F0941}{[<00D9>-13 <002D>]TJ}
\GA{0926094D092F0947}{730}{0926094D092F0947}{[<00D9>-13 <0030>]TJ}
\GA{0926094D092F0947093D}{1249}{0926094D092F0947093D}{[<00D9>-13 <0030>13 <0040>]TJ}
\GA{0926094D092F0948}{730}{0926094D092F0948}{[<00D9>-13 <0031>]TJ}
\GA{0926094D092F094B}{1019}{0926094D092F094B}{[<00D90032>]TJ}
\GA{0926094D092F094B093D}{1538}{0926094D092F094B093D}{[<00D900320040>]TJ}
\GA{0926094D0930}{620}{0926094D0930}{[<0051>]TJ}
\GA{0926094D0930093E}{909}{0926094D0930093E}{[<0051002A>]TJ}
\GA{0926094D09300942}{620}{0926094D09300942}{1 0 0 1 0 0 Tm<0051>Tj 1 0 0 1 649 -60 Tm<002E>Tj}
\GA{0926094D0935}{768}{0926094D0935}{[<00D8>]TJ}
\GA{0926094D0935093E}{1057}{0926094D0935093E}{[<00D8002A>]TJ}
\GA{0926094D0935093E0902}{1057}{0926094D0935093E0902}{[<00D8006D>]TJ}
\GA{0926094D0935093F}{1057}{0926094D0935093F}{[<014800D8>]TJ}
\GA{0926094D09350943}{768}{0926094D09350943}{1 0 0 1 0 0 Tm<00D8>Tj 1 0 0 1 808 -56 Tm<002F>Tj}
\GA{0926094D09350947}{768}{0926094D09350947}{[<00D8>6 <0030>]TJ}
\GA{0926094D09350948}{768}{0926094D09350948}{[<00D8>6 <0031>]TJ}
\GA{0926094D0935094C}{1057}{0926094D0935094C}{[<00D80033>]TJ}
\GA{0926094D0935094D092F}{1326}{0926094D0935094D092F}{[<00E0>]TJ}
\GA{0926094D0935094D092F093E}{1615}{0926094D0935094D092F093E}{[<00E0002A>]TJ}
\GA{0927}{763}{0927}{[<001B>]TJ}
\GA{09270902}{763}{09270902}{[<001B>1 <0001>]TJ}
\GA{09270903}{1056}{09270903}{[<001B0002>]TJ}
\GA{0927093E}{1052}{0927093E}{[<001B002A>]TJ}
\GA{0927093E093D}{1571}{0927093E093D}{[<001B002A0040>]TJ}
\GA{0927093F}{1052}{0927093F}{[<0148001B>]TJ}
\GA{0927093F0903}{1345}{0927093F0903}{[<0148001B0002>]TJ}
\GA{09270940}{1052}{09270940}{[<001B002C>]TJ}
\GA{092709400903}{1345}{092709400903}{[<001B002C0002>]TJ}
\GA{09270942}{763}{09270942}{[<001B>1 <002E>]TJ}
\GA{09270947}{763}{09270947}{[<001B>1 <0030>]TJ}
\GA{092709470903}{1056}{092709470903}{[<001B>1 <0030>-1 <0002>]TJ}
\GA{09270947093D}{1282}{09270947093D}{[<001B>1 <0030>-1 <0040>]TJ}
\GA{09270948}{763}{09270948}{[<001B>1 <0031>]TJ}
\GA{0927094B}{1052}{0927094B}{[<001B0032>]TJ}
\GA{0927094B093D}{1571}{0927094B093D}{[<001B00320040>]TJ}
\GA{0927094C}{1052}{0927094C}{[<001B0033>]TJ}
\GA{0927094D0928093E}{1065}{0927094D0928093E}{[<00E1002A>]TJ}
\GA{0927094D09280940}{1065}{0927094D09280940}{[<00E1013E>]TJ}
\GA{0927094D092F}{1063}{0927094D092F}{[<00E2>]TJ}
\GA{0927094D092F0902}{1063}{0927094D092F0902}{[<00E2>-4 <0001>]TJ}
\GA{0927094D092F0903}{1356}{0927094D092F0903}{[<00E20002>]TJ}
\GA{0927094D092F093E}{1352}{0927094D092F093E}{[<00E2002A>]TJ}
\GA{0927094D092F0941}{1063}{0927094D092F0941}{[<00E2>-4 <002D>]TJ}
\GA{0927094D092F0947}{1063}{0927094D092F0947}{[<00E2>-4 <0030>]TJ}
\GA{0927094D092F0947093D}{1582}{0927094D092F0947093D}{[<00E2>-4 <0030>4 <0040>]TJ}
\GA{0927094D092F094B}{1352}{0927094D092F094B}{[<00E20032>]TJ}
\GA{0927094D092F094B093D}{1871}{0927094D092F094B093D}{[<00E200320040>]TJ}
\GA{0927094D0930093E}{1054}{0927094D0930093E}{[<0052002A>]TJ}
\GA{0927094D09300941}{765}{0927094D09300941}{[<0052>-3 <002D>]TJ}
\GA{0927094D0930094C}{1054}{0927094D0930094C}{[<00520033>]TJ}
\GA{0927094D0935}{1066}{0927094D0935}{[<00E3>]TJ}
\GA{0927094D09350902}{1066}{0927094D09350902}{[<00E3>-3 <0001>]TJ}
\GA{0928}{644}{0928}{[<001C>]TJ}
\GA{09280902}{644}{09280902}{[<001C0001>]TJ}
\GA{09280903}{937}{09280903}{[<001C0002>]TJ}
\GA{0928093E}{933}{0928093E}{[<001C002A>]TJ}
\GA{0928093E0902}{933}{0928093E0902}{[<001C006D>]TJ}
\GA{0928093E0903}{1226}{0928093E0903}{[<001C002A0002>]TJ}
\GA{0928093F}{933}{0928093F}{[<0144001C>]TJ}
\GA{0928093F0903}{1226}{0928093F0903}{[<0144001C0002>]TJ}
\GA{09280940}{933}{09280940}{[<001C002C>]TJ}
\GA{092809400902}{933}{092809400902}{[<001C015B>]TJ}
\GA{09280941}{644}{09280941}{[<001C002D>]TJ}
\GA{09280943}{644}{09280943}{[<001C002F>]TJ}
\GA{09280947}{644}{09280947}{[<001C0030>]TJ}
\GA{092809470903}{937}{092809470903}{[<001C00300002>]TJ}
\GA{09280947093D}{1163}{09280947093D}{[<001C00300040>]TJ}
\GA{09280948}{644}{09280948}{[<001C0031>]TJ}
\GA{092809480903}{937}{092809480903}{[<001C00310002>]TJ}
\GA{0928094B}{933}{0928094B}{[<001C0032>]TJ}
\GA{0928094B0903}{1226}{0928094B0903}{[<001C00320002>]TJ}
\GA{0928094B093D}{1452}{0928094B093D}{[<001C00320040>]TJ}
\GA{0928094C}{933}{0928094C}{[<001C0033>]TJ}
\GA{0928094D}{644}{0928094D}{[<0049>]TJ}
\GA{0928094D0915}{1210}{0928094D0915}{[<00E4>]TJ}
\GA{0928094D0915093E}{1499}{0928094D0915093E}{[<00E4002A>]TJ}
\GA{0928094D0915093E0902}{1499}{0928094D0915093E0902}{[<00E4006D>]TJ}
\GA{0928094D0915093F0902}{1499}{0928094D0915093F0902}{[<014E00E4>229 <0001>]TJ}
\GA{0928094D09150941}{1210}{0928094D09150941}{[<00E4>229 <002D>]TJ}
\GA{0928094D09150947}{1210}{0928094D09150947}{[<00E4>229 <0030>]TJ}
\GA{0928094D0915094D0937}{1250}{0928094D0915094D0937}{[<00F3>]TJ}
\GA{0928094D091C094D091E093E}{1435}{0928094D091C094D091E093E}{[<00450044002A>]TJ}
\GA{0928094D0924}{1066}{0928094D0924}{[<00E5>]TJ}
\GA{0928094D09240902}{1066}{0928094D09240902}{[<00E5>-4 <0001>]TJ}
\GA{0928094D09240903}{1359}{0928094D09240903}{[<00E50002>]TJ}
\GA{0928094D0924093E}{1355}{0928094D0924093E}{[<00E5002A>]TJ}
\GA{0928094D0924093E0902}{1355}{0928094D0924093E0902}{[<00E5006D>]TJ}
\GA{0928094D0924093F}{1355}{0928094D0924093F}{[<014F00E5>]TJ}
\GA{0928094D0924093F0902}{1355}{0928094D0924093F0902}{[<014F00E5>-4 <0001>]TJ}
\GA{0928094D0924093F0903}{1648}{0928094D0924093F0903}{[<014F00E50002>]TJ}
\GA{0928094D09240940}{1355}{0928094D09240940}{[<00E5002C>]TJ}
\GA{0928094D09240941}{1066}{0928094D09240941}{[<00E5>-4 <002D>]TJ}
\GA{0928094D09240943}{1066}{0928094D09240943}{[<00E5>-4 <002F>]TJ}
\GA{0928094D09240947}{1066}{0928094D09240947}{[<00E5>-4 <0030>]TJ}
\GA{0928094D092409470903}{1359}{0928094D092409470903}{[<00E5>-4 <0030>4 <0002>]TJ}
\GA{0928094D09240947093D}{1585}{0928094D09240947093D}{[<00E5>-4 <0030>4 <0040>]TJ}
\GA{0928094D09240948}{1066}{0928094D09240948}{[<00E5>-4 <0031>]TJ}
\GA{0928094D0924094B}{1355}{0928094D0924094B}{[<00E50032>]TJ}
\GA{0928094D0924094B093D}{1874}{0928094D0924094B093D}{[<00E500320040>]TJ}
\GA{0928094D0924094B093D0902}{1874}{0928094D0924094B093D0902}{[<00E5003200400001>]TJ}
\GA{0928094D0924094C}{1355}{0928094D0924094C}{[<00E50033>]TJ}
\GA{0928094D0924094D092F}{1391}{0928094D0924094D092F}{[<00F4>]TJ}
\GA{0928094D0924094D092F0902}{1391}{0928094D0924094D092F0902}{[<00F4>-2 <0001>]TJ}
\GA{0928094D0924094D092F093E}{1680}{0928094D0924094D092F093E}{[<00F4002A>]TJ}
\GA{0928094D0924094D092F0947}{1391}{0928094D0924094D092F0947}{[<00F4>-2 <0030>]TJ}
\GA{0928094D0924094D092F0948}{1391}{0928094D0924094D092F0948}{[<00F4>-2 <0031>]TJ}
\GA{0928094D0924094D092F094B093D}{2199}{0928094D0924094D092F094B093D}{[<00F400320040>]TJ}
\GA{0928094D0924094D0930}{988}{0928094D0924094D0930}{[<00F5>]TJ}
\GA{0928094D0924094D09300902}{988}{0928094D0924094D09300902}{[<00F5>-2 <0001>]TJ}
\GA{0928094D0924094D0930093E}{1277}{0928094D0924094D0930093E}{[<00F5002A>]TJ}
\GA{0928094D0924094D0930093E0903}{1570}{0928094D0924094D0930093E0903}{[<00F5002A0002>]TJ}
\GA{0928094D0924094D0930094D092F}{1383}{0928094D0924094D0930094D092F}{[<00FE>]TJ}
\GA{0928094D0924094D0935093E}{1655}{0928094D0924094D0935093E}{[<00F6002A>]TJ}
\GA{0928094D0925}{1033}{0928094D0925}{[<00E6>]TJ}
\GA{0928094D09250903}{1326}{0928094D09250903}{[<00E60002>]TJ}
\GA{0928094D0925094B}{1322}{0928094D0925094B}{[<00E60032>]TJ}
\GA{0928094D0926}{963}{0928094D0926}{[<00E7>]TJ}
\GA{0928094D09260902}{963}{0928094D09260902}{[<00E7>-4 <0001>]TJ}
\GA{0928094D09260903}{1256}{0928094D09260903}{[<00E70002>]TJ}
\GA{0928094D0926093E}{1252}{0928094D0926093E}{[<00E7002A>]TJ}
\GA{0928094D0926093F}{1252}{0928094D0926093F}{[<014D00E7>]TJ}
\GA{0928094D092609410903}{1256}{0928094D092609410903}{1 0 0 1 0 0 Tm<00E7>Tj 1 0 0 1 1004 -56 Tm<002D>Tj 1 0 0 1 963 0 Tm<0002>Tj}
\GA{0928094D09260947}{963}{0928094D09260947}{[<00E7>-4 <0030>]TJ}
\GA{0928094D0926094B}{1252}{0928094D0926094B}{[<00E70032>]TJ}
\GA{0928094D0926094D092F}{1110}{0928094D0926094D092F}{[<00F7>]TJ}
\GA{0928094D0926094D0930}{966}{0928094D0926094D0930}{[<00F8>]TJ}
\GA{0928094D0926094D0930093E}{1255}{0928094D0926094D0930093E}{[<00F8002A>]TJ}
\GA{0928094D0926094D0930093F}{1255}{0928094D0926094D0930093F}{[<014E00F8>]TJ}
\GA{0928094D0927}{1036}{0928094D0927}{[<00E8>]TJ}
\GA{0928094D09270902}{1036}{0928094D09270902}{[<00E8>-3 <0001>]TJ}
\GA{0928094D09270903}{1329}{0928094D09270903}{[<00E80002>]TJ}
\GA{0928094D0927093E}{1325}{0928094D0927093E}{[<00E8002A>]TJ}
\GA{0928094D0927093F}{1325}{0928094D0927093F}{[<014F00E8>]TJ}
\GA{0928094D09270940}{1325}{0928094D09270940}{[<00E8002C>]TJ}
\GA{0928094D092709410902}{1036}{0928094D092709410902}{[<00E8>-3 <002D0001>]TJ}
\GA{0928094D09270947}{1036}{0928094D09270947}{[<00E8>-3 <0030>]TJ}
\GA{0928094D09270947093D}{1555}{0928094D09270947093D}{[<00E8>-3 <0030>3 <0040>]TJ}
\GA{0928094D0927094B}{1325}{0928094D0927094B}{[<00E80032>]TJ}
\GA{0928094D0927094B093D}{1844}{0928094D0927094B093D}{[<00E800320040>]TJ}
\GA{0928094D0927094D092F}{1308}{0928094D0927094D092F}{[<00F9>]TJ}
\GA{0928094D0928}{725}{0928094D0928}{[<00E9>]TJ}
\GA{0928094D09280902}{725}{0928094D09280902}{[<00E9>-10 <0001>]TJ}
\GA{0928094D09280903}{1018}{0928094D09280903}{[<00E90002>]TJ}
\GA{0928094D0928093E}{1014}{0928094D0928093E}{[<00E9002A>]TJ}
\GA{0928094D0928093E0902}{1014}{0928094D0928093E0902}{[<00E9006D>]TJ}
\GA{0928094D0928093E0903}{1307}{0928094D0928093E0903}{[<00E9002A0002>]TJ}
\GA{0928094D0928093F}{1014}{0928094D0928093F}{[<014600E9>]TJ}
\GA{0928094D0928093F0903}{1307}{0928094D0928093F0903}{[<014600E90002>]TJ}
\GA{0928094D09280940}{1014}{0928094D09280940}{[<00E9013E>]TJ}
\GA{0928094D09280947}{725}{0928094D09280947}{[<00E9>-10 <0030>]TJ}
\GA{0928094D09280947093D}{1244}{0928094D09280947093D}{[<00E9>-10 <0030>10 <0040>]TJ}
\GA{0928094D09280948}{725}{0928094D09280948}{[<00E9>-10 <0031>]TJ}
\GA{0928094D0928094B}{1014}{0928094D0928094B}{[<00E90032>]TJ}
\GA{0928094D0928094B093D}{1533}{0928094D0928094B093D}{[<00E900320040>]TJ}
\GA{0928094D0928094C}{1014}{0928094D0928094C}{[<00E90033>]TJ}
\GA{0928094D0928094D092F093E}{1330}{0928094D0928094D092F093E}{[<00FA002A>]TJ}
\GA{0928094D092A}{962}{0928094D092A}{[<00EA>]TJ}
\GA{0928094D092A094D0930}{958}{0928094D092A094D0930}{[<00FB>]TJ}
\GA{0928094D092C093E}{1291}{0928094D092C093E}{[<00EB002A>]TJ}
\GA{0928094D092D}{1050}{0928094D092D}{[<00EC>]TJ}
\GA{0928094D092D093E}{1339}{0928094D092D093E}{[<00EC002A>]TJ}
\GA{0928094D092D0947}{1050}{0928094D092D0947}{[<00EC>-2 <0030>]TJ}
\GA{0928094D092E}{1016}{0928094D092E}{[<00ED>]TJ}
\GA{0928094D092E093E}{1305}{0928094D092E093E}{[<00ED002A>]TJ}
\GA{0928094D092E093F}{1305}{0928094D092E093F}{[<014F00ED>]TJ}
\GA{0928094D092E0942}{1016}{0928094D092E0942}{[<00ED>-3 <002E>]TJ}
\GA{0928094D092E0943}{1016}{0928094D092E0943}{[<00ED>-3 <002F>]TJ}
\GA{0928094D092E0947}{1016}{0928094D092E0947}{[<00ED>-3 <0030>]TJ}
\GA{0928094D092E0948}{1016}{0928094D092E0948}{[<00ED>-3 <0031>]TJ}
\GA{0928094D092F}{1003}{0928094D092F}{[<00EE>]TJ}
\GA{0928094D092F0902}{1003}{0928094D092F0902}{[<00EE>-3 <0001>]TJ}
\GA{0928094D092F0903}{1296}{0928094D092F0903}{[<00EE0002>]TJ}
\GA{0928094D092F093E}{1292}{0928094D092F093E}{[<00EE002A>]TJ}
\GA{0928094D092F093E0902}{1292}{0928094D092F093E0902}{[<00EE006D>]TJ}
\GA{0928094D092F093E0903}{1585}{0928094D092F093E0903}{[<00EE002A0002>]TJ}
\GA{0928094D092F0941}{1003}{0928094D092F0941}{[<00EE>-3 <002D>]TJ}
\GA{0928094D092F0942}{1003}{0928094D092F0942}{[<00EE>-3 <002E>]TJ}
\GA{0928094D092F0947}{1003}{0928094D092F0947}{[<00EE>-3 <0030>]TJ}
\GA{0928094D092F0947093D}{1522}{0928094D092F0947093D}{[<00EE>-3 <0030>3 <0040>]TJ}
\GA{0928094D092F0948}{1003}{0928094D092F0948}{[<00EE>-3 <0031>]TJ}
\GA{0928094D092F094B}{1292}{0928094D092F094B}{[<00EE0032>]TJ}
\GA{0928094D092F094B093D}{1811}{0928094D092F094B093D}{[<00EE00320040>]TJ}
\GA{0928094D0930093E}{931}{0928094D0930093E}{[<0053002A>]TJ}
\GA{0928094D0935}{1008}{0928094D0935}{[<00EF>]TJ}
\GA{0928094D0935093E}{1297}{0928094D0935093E}{[<00EF002A>]TJ}
\GA{0928094D0935093F}{1297}{0928094D0935093F}{[<014F00EF>]TJ}
\GA{0928094D09350947}{1008}{0928094D09350947}{[<00EF>-4 <0030>]TJ}
\GA{0928094D0935094D092F093E}{1671}{0928094D0935094D092F093E}{[<00FC002A>]TJ}
\GA{0928094D0937094B}{1334}{0928094D0937094B}{[<00F00032>]TJ}
\GA{0928094D0938}{1174}{0928094D0938}{[<00F1>]TJ}
\GA{0928094D09380902}{1174}{0928094D09380902}{[<00F1>-3 <0001>]TJ}
\GA{0928094D0938093E}{1463}{0928094D0938093E}{[<00F1002A>]TJ}
\GA{0928094D0938094D0935}{1515}{0928094D0938094D0935}{[<00FD>]TJ}
\GA{0928094D0939093F}{1197}{0928094D0939093F}{[<014B00F2>]TJ}
\GA{092A}{634}{092A}{[<001D>]TJ}
\GA{092A0902}{634}{092A0902}{[<001D0001>]TJ}
\GA{092A0903}{927}{092A0903}{[<001D0002>]TJ}
\GA{092A093E}{923}{092A093E}{[<001D002A>]TJ}
\GA{092A093E0902}{923}{092A093E0902}{[<001D006D>]TJ}
\GA{092A093E0903}{1216}{092A093E0903}{[<001D002A0002>]TJ}
\GA{092A093F}{923}{092A093F}{[<0144001D>]TJ}
\GA{092A0940}{923}{092A0940}{[<001D002C>]TJ}
\GA{092A0941}{634}{092A0941}{[<001D002D>]TJ}
\GA{092A09410902}{634}{092A09410902}{[<001D002D0001>]TJ}
\GA{092A09410903}{927}{092A09410903}{[<001D002D0002>]TJ}
\GA{092A0942}{634}{092A0942}{[<001D002E>]TJ}
\GA{092A0943}{634}{092A0943}{[<001D002F>]TJ}
\GA{092A0947}{634}{092A0947}{[<001D0030>]TJ}
\GA{092A0947093D}{1153}{092A0947093D}{[<001D00300040>]TJ}
\GA{092A0948}{634}{092A0948}{[<001D0031>]TJ}
\GA{092A094B}{923}{092A094B}{[<001D0032>]TJ}
\GA{092A094B093D}{1442}{092A094B093D}{[<001D00320040>]TJ}
\GA{092A094C}{923}{092A094C}{[<001D0033>]TJ}
\GA{092A094D0924}{647}{092A094D0924}{[<00FF>]TJ}
\GA{092A094D09240902}{647}{092A094D09240902}{[<00FF>-4 <0001>]TJ}
\GA{092A094D09240903}{940}{092A094D09240903}{[<00FF0002>]TJ}
\GA{092A094D0924093E}{936}{092A094D0924093E}{[<00FF002A>]TJ}
\GA{092A094D0924093F}{936}{092A094D0924093F}{[<014400FF>]TJ}
\GA{092A094D0924093F0903}{1229}{092A094D0924093F0903}{[<014400FF0002>]TJ}
\GA{092A094D09240940}{936}{092A094D09240940}{[<00FF002C>]TJ}
\GA{092A094D09240941}{647}{092A094D09240941}{[<00FF>-4 <002D>]TJ}
\GA{092A094D09240947}{647}{092A094D09240947}{[<00FF>-4 <0030>]TJ}
\GA{092A094D09240947093D}{1166}{092A094D09240947093D}{[<00FF>-4 <0030>4 <0040>]TJ}
\GA{092A094D0924094B}{936}{092A094D0924094B}{[<00FF0032>]TJ}
\GA{092A094D0924094B093D}{1455}{092A094D0924094B093D}{[<00FF00320040>]TJ}
\GA{092A094D0924094C}{936}{092A094D0924094C}{[<00FF0033>]TJ}
\GA{092A094D0924094D092F}{959}{092A094D0924094D092F}{[<0104>]TJ}
\GA{092A094D0924094D092F093E}{1248}{092A094D0924094D092F093E}{[<0104002A>]TJ}
\GA{092A094D0928093E}{936}{092A094D0928093E}{[<0100002A>]TJ}
\GA{092A094D09280947093D}{1166}{092A094D09280947093D}{[<0100>-4 <0030>4 <0040>]TJ}
\GA{092A094D0928094B}{936}{092A094D0928094B}{[<01000032>]TJ}
\GA{092A094D092F}{983}{092A094D092F}{[<0101>]TJ}
\GA{092A094D092F0902}{983}{092A094D092F0902}{[<0101>-3 <0001>]TJ}
\GA{092A094D092F093E}{1272}{092A094D092F093E}{[<0101002A>]TJ}
\GA{092A094D092F0941}{983}{092A094D092F0941}{[<0101>-3 <002D>]TJ}
\GA{092A094D092F0947}{983}{092A094D092F0947}{[<0101>-3 <0030>]TJ}
\GA{092A094D092F0947093D}{1502}{092A094D092F0947093D}{[<0101>-3 <0030>3 <0040>]TJ}
\GA{092A094D092F094D}{983}{092A094D092F094D}{[<0101>-3 <0034>]TJ}
\GA{092A094D0930}{636}{092A094D0930}{[<0054>]TJ}
\GA{092A094D0930093E}{925}{092A094D0930093E}{[<0054002A>]TJ}
\GA{092A094D0930093F}{925}{092A094D0930093F}{[<01440054>]TJ}
\GA{092A094D09300940}{925}{092A094D09300940}{[<0054002C>]TJ}
\GA{092A094D09300947}{636}{092A094D09300947}{[<00540030>]TJ}
\GA{092A094D0930094B}{925}{092A094D0930094B}{[<00540032>]TJ}
\GA{092A094D0932}{647}{092A094D0932}{[<0102>]TJ}
\GA{092A094D09320941}{647}{092A094D09320941}{1 0 0 1 0 0 Tm<0102>Tj 1 0 0 1 629 -283 Tm<002D>Tj}
\GA{092A094D0938093F}{1434}{092A094D0938093F}{[<01540103>]TJ}
\GA{092A094D09380941}{1145}{092A094D09380941}{[<0103>-3 <002D>]TJ}
\GA{092B}{861}{092B}{[<001E>]TJ}
\GA{092C}{650}{092C}{[<001F>]TJ}
\GA{092C093E}{939}{092C093E}{[<001F002A>]TJ}
\GA{092C093F}{939}{092C093F}{[<0144001F>]TJ}
\GA{092C0940}{939}{092C0940}{[<001F002C>]TJ}
\GA{092C0941}{650}{092C0941}{[<001F002D>]TJ}
\GA{092C094B}{939}{092C094B}{[<001F0032>]TJ}
\GA{092C094C}{939}{092C094C}{[<001F0033>]TJ}
\GA{092C094D0926}{990}{092C094D0926}{[<0105>]TJ}
\GA{092C094D09260903}{1283}{092C094D09260903}{[<01050002>]TJ}
\GA{092C094D0926093E}{1279}{092C094D0926093E}{[<0105002A>]TJ}
\GA{092C094D0926093E0902}{1279}{092C094D0926093E0902}{[<0105006D>]TJ}
\GA{092C094D0926093E0903}{1572}{092C094D0926093E0903}{[<0105002A0002>]TJ}
\GA{092C094D09260947}{990}{092C094D09260947}{[<0105>-4 <0030>]TJ}
\GA{092C094D09260947093D}{1509}{092C094D09260947093D}{[<0105>-4 <0030>4 <0040>]TJ}
\GA{092C094D09260948}{990}{092C094D09260948}{[<0105>-4 <0031>]TJ}
\GA{092C094D092609480903}{1283}{092C094D092609480903}{[<0105>-4 <0031>4 <0002>]TJ}
\GA{092C094D0926094B}{1279}{092C094D0926094B}{[<01050032>]TJ}
\GA{092C094D0926094B093D}{1798}{092C094D0926094B093D}{[<010500320040>]TJ}
\GA{092C094D0927}{997}{092C094D0927}{[<0106>]TJ}
\GA{092C094D0927093E}{1286}{092C094D0927093E}{[<0106002A>]TJ}
\GA{092C094D0927093F}{1286}{092C094D0927093F}{[<01500106>]TJ}
\GA{092C094D0927093F0903}{1579}{092C094D0927093F0903}{[<015001060002>]TJ}
\GA{092C094D09270947}{997}{092C094D09270947}{[<0106>-3 <0030>]TJ}
\GA{092C094D092709470903}{1290}{092C094D092709470903}{[<0106>-3 <0030>3 <0002>]TJ}
\GA{092C094D0927094C}{1286}{092C094D0927094C}{[<01060033>]TJ}
\GA{092C094D0930}{646}{092C094D0930}{[<0055>]TJ}
\GA{092C094D09300941}{646}{092C094D09300941}{[<0055>-4 <002D>]TJ}
\GA{092C094D09300942}{646}{092C094D09300942}{[<0055>-4 <002E>]TJ}
\GA{092D}{764}{092D}{[<0020>]TJ}
\GA{092D0902}{764}{092D0902}{[<0020>1 <0001>]TJ}
\GA{092D0903}{1057}{092D0903}{[<00200002>]TJ}
\GA{092D093E}{1053}{092D093E}{[<0020002A>]TJ}
\GA{092D093E0903}{1346}{092D093E0903}{[<0020002A0002>]TJ}
\GA{092D093F}{1053}{092D093F}{[<01480020>]TJ}
\GA{092D093F0903}{1346}{092D093F0903}{[<014800200002>]TJ}
\GA{092D0940}{1053}{092D0940}{[<0020002C>]TJ}
\GA{092D0941}{764}{092D0941}{[<0020>1 <002D>]TJ}
\GA{092D09410903}{1057}{092D09410903}{[<0020>1 <002D>-1 <0002>]TJ}
\GA{092D0942}{764}{092D0942}{[<0020>1 <002E>]TJ}
\GA{092D0947}{764}{092D0947}{[<0020>1 <0030>]TJ}
\GA{092D094B}{1053}{092D094B}{[<00200032>]TJ}
\GA{092D094D092F}{1114}{092D094D092F}{[<0107>]TJ}
\GA{092D094D092F0903}{1407}{092D094D092F0903}{[<01070002>]TJ}
\GA{092D094D092F093E}{1403}{092D094D092F093E}{[<0107002A>]TJ}
\GA{092D094D092F093E0902}{1403}{092D094D092F093E0902}{[<0107006D>]TJ}
\GA{092D094D092F0941}{1114}{092D094D092F0941}{[<0107>-3 <002D>]TJ}
\GA{092D094D092F0942}{1114}{092D094D092F0942}{[<0107>-3 <002E>]TJ}
\GA{092D094D092F0947}{1114}{092D094D092F0947}{[<0107>-3 <0030>]TJ}
\GA{092D094D092F094B}{1403}{092D094D092F094B}{[<01070032>]TJ}
\GA{092D094D092F094B093D}{1922}{092D094D092F094B093D}{[<010700320040>]TJ}
\GA{092D094D0930}{760}{092D094D0930}{[<0056>]TJ}
\GA{092D094D09300902}{760}{092D094D09300902}{[<0056>-3 <0001>]TJ}
\GA{092D094D0930093E}{1049}{092D094D0930093E}{[<0056002A>]TJ}
\GA{092E}{662}{092E}{[<0021>]TJ}
\GA{092E0902}{662}{092E0902}{[<00210001>]TJ}
\GA{092E0903}{955}{092E0903}{[<00210002>]TJ}
\GA{092E093E}{951}{092E093E}{[<0021002A>]TJ}
\GA{092E093E0902}{951}{092E093E0902}{[<0021006D>]TJ}
\GA{092E093E0903}{1244}{092E093E0903}{[<0021002A0002>]TJ}
\GA{092E093F}{951}{092E093F}{[<01450021>]TJ}
\GA{092E0940}{951}{092E0940}{[<0021002C>]TJ}
\GA{092E0941}{662}{092E0941}{[<0021002D>]TJ}
\GA{092E0942}{662}{092E0942}{[<0021002E>]TJ}
\GA{092E0943}{662}{092E0943}{[<0021002F>]TJ}
\GA{092E0947}{662}{092E0947}{[<00210030>]TJ}
\GA{092E0947093D}{1181}{092E0947093D}{[<002100300040>]TJ}
\GA{092E0948}{662}{092E0948}{[<00210031>]TJ}
\GA{092E09480903}{955}{092E09480903}{[<002100310002>]TJ}
\GA{092E094B}{951}{092E094B}{[<00210032>]TJ}
\GA{092E094B093D}{1470}{092E094B093D}{[<002100320040>]TJ}
\GA{092E094D}{662}{092E094D}{[<004A>]TJ}
\GA{092E094D09230903}{1468}{092E094D09230903}{[<01080002>]TJ}
\GA{092E094D0923093E}{1464}{092E094D0923093E}{[<0108002A>]TJ}
\GA{092E094D0923094B}{1464}{092E094D0923094B}{[<01080032>]TJ}
\GA{092E094D0928093F}{936}{092E094D0928093F}{[<01440109>]TJ}
\GA{092E094D092A}{1050}{092E094D092A}{[<010A>]TJ}
\GA{092E094D092A093E}{1339}{092E094D092A093E}{[<010A002A>]TJ}
\GA{092E094D092A0942}{1050}{092E094D092A0942}{[<010A>-3 <002E>]TJ}
\GA{092E094D092A0947}{1050}{092E094D092A0947}{[<010A>-4 <0030>]TJ}
\GA{092E094D092A094D0930}{1053}{092E094D092A094D0930}{[<0112>]TJ}
\GA{092E094D092C}{957}{092E094D092C}{[<010B>]TJ}
\GA{092E094D092C093F}{1246}{092E094D092C093F}{[<014F010B>]TJ}
\GA{092E094D092C0947}{957}{092E094D092C0947}{[<010B>-4 <0030>]TJ}
\GA{092E094D092C094D092F}{1323}{092E094D092C094D092F}{[<0110>]TJ}
\GA{092E094D092D}{1062}{092E094D092D}{[<010C>]TJ}
\GA{092E094D092D0903}{1355}{092E094D092D0903}{[<010C0002>]TJ}
\GA{092E094D092D093E}{1351}{092E094D092D093E}{[<010C002A>]TJ}
\GA{092E094D092D093F}{1351}{092E094D092D093F}{[<0152010C>]TJ}
\GA{092E094D092D093F0903}{1644}{092E094D092D093F0903}{[<0152010C0002>]TJ}
\GA{092E094D092D0940}{1351}{092E094D092D0940}{[<010C002C>]TJ}
\GA{092E094D092D0942}{1062}{092E094D092D0942}{[<010C>-3 <002E>]TJ}
\GA{092E094D092D0947}{1062}{092E094D092D0947}{[<010C>-3 <0030>]TJ}
\GA{092E094D092D094B093D}{1870}{092E094D092D094B093D}{[<010C00320040>]TJ}
\GA{092E094D092D094D092F094B}{1703}{092E094D092D094D092F094B}{[<01110032>]TJ}
\GA{092E094D092E}{991}{092E094D092E}{[<010D>]TJ}
\GA{092E094D092E094B}{1280}{092E094D092E094B}{[<010D0032>]TJ}
\GA{092E094D092F}{959}{092E094D092F}{[<010E>]TJ}
\GA{092E094D092F0902}{959}{092E094D092F0902}{[<010E>-3 <0001>]TJ}
\GA{092E094D092F0903}{1252}{092E094D092F0903}{[<010E0002>]TJ}
\GA{092E094D092F093E}{1248}{092E094D092F093E}{[<010E002A>]TJ}
\GA{092E094D092F0947}{959}{092E094D092F0947}{[<010E>-3 <0030>]TJ}
\GA{092E094D092F0947093D}{1478}{092E094D092F0947093D}{[<010E>-3 <0030>3 <0040>]TJ}
\GA{092E094D0930}{646}{092E094D0930}{[<0057>]TJ}
\GA{092E094D09320947}{686}{092E094D09320947}{[<010F>-9 <0030>]TJ}
\GA{092F}{664}{092F}{[<0022>]TJ}
\GA{092F0902}{664}{092F0902}{[<0022>1 <0001>]TJ}
\GA{092F0903}{957}{092F0903}{[<00220002>]TJ}
\GA{092F093E}{953}{092F093E}{[<0022002A>]TJ}
\GA{092F093E0902}{953}{092F093E0902}{[<0022006D>]TJ}
\GA{092F093E0903}{1246}{092F093E0903}{[<0022002A0002>]TJ}
\GA{092F093E093D}{1472}{092F093E093D}{[<0022002A0040>]TJ}
\GA{092F093F}{953}{092F093F}{[<01450022>]TJ}
\GA{092F0940}{953}{092F0940}{[<0022002C>]TJ}
\GA{092F0941}{664}{092F0941}{[<0022>1 <002D>]TJ}
\GA{092F09410903}{957}{092F09410903}{[<0022>1 <002D>-1 <0002>]TJ}
\GA{092F0942}{664}{092F0942}{[<0022>1 <002E>]TJ}
\GA{092F0947}{664}{092F0947}{[<0022>1 <0030>]TJ}
\GA{092F0947093D}{1183}{092F0947093D}{[<0022>1 <0030>-1 <0040>]TJ}
\GA{092F0948}{664}{092F0948}{[<0022>1 <0031>]TJ}
\GA{092F09480903}{957}{092F09480903}{[<0022>1 <0031>-1 <0002>]TJ}
\GA{092F094B}{953}{092F094B}{[<00220032>]TJ}
\GA{092F094B0903}{1246}{092F094B0903}{[<002200320002>]TJ}
\GA{092F094B093D}{1472}{092F094B093D}{[<002200320040>]TJ}
\GA{092F094B093D0902}{1472}{092F094B093D0902}{[<0022003200400001>]TJ}
\GA{092F094C}{953}{092F094C}{[<00220033>]TJ}
\GA{092F094D092F}{992}{092F094D092F}{[<0113>]TJ}
\GA{092F094D092F0903}{1285}{092F094D092F0903}{[<01130002>]TJ}
\GA{092F094D092F0947}{992}{092F094D092F0947}{[<0113>-3 <0030>]TJ}
\GA{092F094D092F0948}{992}{092F094D092F0948}{[<0113>-3 <0031>]TJ}
\GA{0930}{534}{0930}{[<0023>]TJ}
\GA{09300902}{534}{09300902}{[<0023>92 <0001>]TJ}
\GA{09300903}{827}{09300903}{[<00230002>]TJ}
\GA{0930093E}{823}{0930093E}{[<0023002A>]TJ}
\GA{0930093E0902}{823}{0930093E0902}{[<0023006D>]TJ}
\GA{0930093E0903}{1116}{0930093E0903}{[<0023002A0002>]TJ}
\GA{0930093F}{823}{0930093F}{[<002B0023>]TJ}
\GA{09300940}{823}{09300940}{[<0023013F>]TJ}
\GA{09300941}{719}{09300941}{[<005D>]TJ}
\GA{093009410903}{1012}{093009410903}{[<005D0002>]TJ}
\GA{09300942}{912}{09300942}{[<005E>]TJ}
\GA{09300947}{534}{09300947}{[<0023>92 <0030>]TJ}
\GA{09300947093D}{1053}{09300947093D}{[<0023>92 <0030>-92 <0040>]TJ}
\GA{09300948}{534}{09300948}{[<0023>92 <0031>]TJ}
\GA{093009480903}{827}{093009480903}{[<0023>92 <0031>-92 <0002>]TJ}
\GA{0930094B}{823}{0930094B}{[<00230032>]TJ}
\GA{0930094B093D}{1342}{0930094B093D}{[<002300320040>]TJ}
\GA{0930094C}{823}{0930094C}{[<00230033>]TJ}
\GA{0930094D0917}{678}{0930094D0917}{[<000D0069>]TJ}
\GA{0930094D0917093E}{967}{0930094D0917093E}{[<000D006E>]TJ}
\GA{0930094D0917093F}{967}{0930094D0917093F}{[<0145000D0069>]TJ}
\GA{0930094D09170941}{678}{0930094D09170941}{[<000D002D0069>]TJ}
\GA{0930094D09170947}{678}{0930094D09170947}{[<000D006B>]TJ}
\GA{0930094D0917094B}{967}{0930094D0917094B}{[<000D0070>]TJ}
\GA{0930094D0917094D0930}{673}{0930094D0917094D0930}{[<004D>-4 <0069>]TJ}
\GA{0930094D0917094D0930093E}{962}{0930094D0917094D0930093E}{[<004D006E>]TJ}
\GA{0930094D0918}{738}{0930094D0918}{[<000E0069>]TJ}
\GA{0930094D09180903}{1031}{0930094D09180903}{[<000E00690002>]TJ}
\GA{0930094D0918093E}{1027}{0930094D0918093E}{[<000E006E>]TJ}
\GA{0930094D09180947}{738}{0930094D09180947}{[<000E006B>]TJ}
\GA{0930094D091C}{829}{0930094D091C}{[<00110069>]TJ}
\GA{0930094D091C093E}{1118}{0930094D091C093E}{[<0011006E>]TJ}
\GA{0930094D091C093F}{1118}{0930094D091C093F}{[<014A00110069>]TJ}
\GA{0930094D091C094D091E093E}{1084}{0930094D091C094D091E093E}{[<0044006E>]TJ}
\GA{0930094D091C094D0935}{1156}{0930094D091C094D0935}{[<00A50069>]TJ}
\GA{0930094D0923}{832}{0930094D0923}{[<00170069>]TJ}
\GA{0930094D09230903}{1125}{0930094D09230903}{[<001700690002>]TJ}
\GA{0930094D0923093E}{1121}{0930094D0923093E}{[<0017006E>]TJ}
\GA{0930094D0923093F}{1121}{0930094D0923093F}{[<014A00170069>]TJ}
\GA{0930094D09230940}{1121}{0930094D09230940}{[<0017015C>]TJ}
\GA{0930094D09230947}{832}{0930094D09230947}{[<0017006B>]TJ}
\GA{0930094D09230947093D}{1351}{0930094D09230947093D}{[<0017006B0040>]TJ}
\GA{0930094D0923094D092F}{1111}{0930094D0923094D092F}{[<00B4>-3 <0069>]TJ}
\GA{0930094D0924}{663}{0930094D0924}{[<00180069>]TJ}
\GA{0930094D09240902}{663}{0930094D09240902}{[<0018006A>]TJ}
\GA{0930094D0924093E093D}{1471}{0930094D0924093E093D}{[<0018006E0040>]TJ}
\GA{0930094D0924093F}{952}{0930094D0924093F}{[<014500180069>]TJ}
\GA{0930094D09240941}{663}{0930094D09240941}{[<0018002D0069>]TJ}
\GA{0930094D092409410902}{663}{0930094D092409410902}{[<0018002D006A>]TJ}
\GA{0930094D09240943}{663}{0930094D09240943}{[<0018002F0069>]TJ}
\GA{0930094D09240944}{663}{0930094D09240944}{[<001800410069>]TJ}
\GA{0930094D09240947}{663}{0930094D09240947}{[<0018006B>]TJ}
\GA{0930094D0924094D0924093F}{1058}{0930094D0924094D0924093F}{[<014800B80069>]TJ}
\GA{0930094D0924094D092F}{1001}{0930094D0924094D092F}{[<00BE>-3 <0069>]TJ}
\GA{0930094D0924094D092F093E}{1290}{0930094D0924094D092F093E}{[<00BE006E>]TJ}
\GA{0930094D0924094D092F0947}{1001}{0930094D0924094D092F0947}{[<00BE>-3 <006B>]TJ}
\GA{0930094D0924094D0930093E}{953}{0930094D0924094D0930093E}{[<0050006E>]TJ}
\GA{0930094D0925}{747}{0930094D0925}{[<00190069>]TJ}
\GA{0930094D09250902}{747}{0930094D09250902}{[<0019006A>]TJ}
\GA{0930094D09250903}{1040}{0930094D09250903}{[<001900690002>]TJ}
\GA{0930094D0925093E}{1036}{0930094D0925093E}{[<0019006E>]TJ}
\GA{0930094D0925093E0902}{1036}{0930094D0925093E0902}{[<0019006F>]TJ}
\GA{0930094D0925093E0903}{1329}{0930094D0925093E0903}{[<0019006E0002>]TJ}
\GA{0930094D0925093F}{1036}{0930094D0925093F}{[<014700190069>]TJ}
\GA{0930094D09250947}{747}{0930094D09250947}{[<0019006B>]TJ}
\GA{0930094D09250947093D}{1266}{0930094D09250947093D}{[<0019006B0040>]TJ}
\GA{0930094D09250948}{747}{0930094D09250948}{[<0019006C>]TJ}
\GA{0930094D092509480903}{1040}{0930094D092509480903}{[<0019006C0002>]TJ}
\GA{0930094D0925094B}{1036}{0930094D0925094B}{[<00190070>]TJ}
\GA{0930094D0925094B093D}{1555}{0930094D0925094B093D}{[<001900700040>]TJ}
\GA{0930094D0925094C}{1036}{0930094D0925094C}{[<00190071>]TJ}
\GA{0930094D0925094D092F}{1100}{0930094D0925094D092F}{[<00D10069>]TJ}
\GA{0930094D0925094D092F0902}{1100}{0930094D0925094D092F0902}{[<00D1006A>]TJ}
\GA{0930094D0925094D092F093E}{1389}{0930094D0925094D092F093E}{[<00D1006E>]TJ}
\GA{0930094D0925094D092F0947}{1100}{0930094D0925094D092F0947}{[<00D1006B>]TJ}
\GA{0930094D0926093F}{909}{0930094D0926093F}{[<0144001A>-4 <0069>]TJ}
\GA{0930094D09260940}{909}{0930094D09260940}{[<001A015C>]TJ}
\GA{0930094D09260942}{619}{0930094D09260942}{[<0064>-5 <0069>]TJ}
\GA{0930094D09260943}{620}{0930094D09260943}{[<005C>6 <0069>]TJ}
\GA{0930094D09260947}{620}{0930094D09260947}{[<001A>-4 <006B>]TJ}
\GA{0930094D0926094B}{909}{0930094D0926094B}{[<001A0070>]TJ}
\GA{0930094D0926094D0927093E}{1299}{0930094D0926094D0927093E}{[<00D5006E>]TJ}
\GA{0930094D0926094D0935}{768}{0930094D0926094D0935}{[<00D8>6 <0069>]TJ}
\GA{0930094D0926094D0935093F}{1057}{0930094D0926094D0935093F}{[<014800D8>6 <0069>]TJ}
\GA{0930094D0927}{763}{0930094D0927}{[<001B>1 <0069>]TJ}
\GA{0930094D0927093F}{1052}{0930094D0927093F}{[<0148001B>1 <0069>]TJ}
\GA{0930094D09270940}{1052}{0930094D09270940}{[<001B015C>]TJ}
\GA{0930094D09270942}{763}{0930094D09270942}{[<001B>1 <002E0069>]TJ}
\GA{0930094D09270947}{763}{0930094D09270947}{[<001B>1 <006B>]TJ}
\GA{0930094D0927094D0930094C}{1054}{0930094D0927094D0930094C}{[<00520071>]TJ}
\GA{0930094D0927094D0935}{1066}{0930094D0927094D0935}{[<00E3>-3 <0069>]TJ}
\GA{0930094D0927094D09350902}{1066}{0930094D0927094D09350902}{[<00E3>-3 <006A>]TJ}
\GA{0930094D0928}{644}{0930094D0928}{[<001C0069>]TJ}
\GA{0930094D0928093E}{933}{0930094D0928093E}{[<001C006E>]TJ}
\GA{0930094D0928093F}{933}{0930094D0928093F}{[<0144001C0069>]TJ}
\GA{0930094D0928093F0903}{1226}{0930094D0928093F0903}{[<0144001C00690002>]TJ}
\GA{0930094D09280940}{933}{0930094D09280940}{[<001C015C>]TJ}
\GA{0930094D09280947}{644}{0930094D09280947}{[<001C006B>]TJ}
\GA{0930094D09280948}{644}{0930094D09280948}{[<001C006C>]TJ}
\GA{0930094D0928094B}{933}{0930094D0928094B}{[<001C0070>]TJ}
\GA{0930094D0928094D092F0942}{1003}{0930094D0928094D092F0942}{[<00EE>-3 <002E0069>]TJ}
\GA{0930094D092A}{634}{0930094D092A}{[<001D0069>]TJ}
\GA{0930094D092A093E}{923}{0930094D092A093E}{[<001D006E>]TJ}
\GA{0930094D092A093F}{923}{0930094D092A093F}{[<0144001D0069>]TJ}
\GA{0930094D092A0942}{634}{0930094D092A0942}{[<001D002E0069>]TJ}
\GA{0930094D092A094D092F0947}{983}{0930094D092A094D092F0947}{[<0101>-3 <006B>]TJ}
\GA{0930094D092C}{650}{0930094D092C}{[<001F0069>]TJ}
\GA{0930094D092C093E}{939}{0930094D092C093E}{[<001F006E>]TJ}
\GA{0930094D092C0941}{650}{0930094D092C0941}{[<001F002D0069>]TJ}
\GA{0930094D092C094B}{939}{0930094D092C094B}{[<001F0070>]TJ}
\GA{0930094D092D}{764}{0930094D092D}{[<0020>1 <0069>]TJ}
\GA{0930094D092D093E}{1053}{0930094D092D093E}{[<0020006E>]TJ}
\GA{0930094D092D093F}{1053}{0930094D092D093F}{[<01480020>1 <0069>]TJ}
\GA{0930094D092D0942}{764}{0930094D092D0942}{[<0020>1 <002E0069>]TJ}
\GA{0930094D092D0947}{764}{0930094D092D0947}{[<0020>1 <006B>]TJ}
\GA{0930094D092D094D0930093E}{1049}{0930094D092D094D0930093E}{[<0056006E>]TJ}
\GA{0930094D092E}{662}{0930094D092E}{[<00210069>]TJ}
\GA{0930094D092E0903}{955}{0930094D092E0903}{[<002100690002>]TJ}
\GA{0930094D092E093E}{951}{0930094D092E093E}{[<0021006E>]TJ}
\GA{0930094D092E093F}{951}{0930094D092E093F}{[<014500210069>]TJ}
\GA{0930094D092E0940}{951}{0930094D092E0940}{[<0021015C>]TJ}
\GA{0930094D092E0941}{662}{0930094D092E0941}{[<0021002D0069>]TJ}
\GA{0930094D092E0947}{662}{0930094D092E0947}{[<0021006B>]TJ}
\GA{0930094D092E0947093D}{1181}{0930094D092E0947093D}{[<0021006B0040>]TJ}
\GA{0930094D092E09480903}{955}{0930094D092E09480903}{[<0021006C0002>]TJ}
\GA{0930094D092E094B}{951}{0930094D092E094B}{[<00210070>]TJ}
\GA{0930094D092E094B093D}{1470}{0930094D092E094B093D}{[<002100700040>]TJ}
\GA{0930094D092E094D092F}{959}{0930094D092E094D092F}{[<010E>-3 <0069>]TJ}
\GA{0930094D092E094D092F093E}{1248}{0930094D092E094D092F093E}{[<010E006E>]TJ}
\GA{0930094D092F}{664}{0930094D092F}{[<0022>1 <0069>]TJ}
\GA{0930094D092F0902}{664}{0930094D092F0902}{[<0022>1 <006A>]TJ}
\GA{0930094D092F0903}{957}{0930094D092F0903}{[<0022>1 <0069>-1 <0002>]TJ}
\GA{0930094D092F093E}{953}{0930094D092F093E}{[<0022006E>]TJ}
\GA{0930094D092F093E0903}{1246}{0930094D092F093E0903}{[<0022006E0002>]TJ}
\GA{0930094D092F0941}{664}{0930094D092F0941}{[<0022>1 <002D0069>]TJ}
\GA{0930094D092F09410903}{957}{0930094D092F09410903}{[<0022>1 <002D0069>-1 <0002>]TJ}
\GA{0930094D092F0947}{664}{0930094D092F0947}{[<0022>1 <006B>]TJ}
\GA{0930094D092F0947093D}{1183}{0930094D092F0947093D}{[<0022>1 <006B>-1 <0040>]TJ}
\GA{0930094D092F0948}{664}{0930094D092F0948}{[<0022>1 <006C>]TJ}
\GA{0930094D092F094B}{953}{0930094D092F094B}{[<00220070>]TJ}
\GA{0930094D092F094B093D}{1472}{0930094D092F094B093D}{[<002200700040>]TJ}
\GA{0930094D0932}{814}{0930094D0932}{[<0024>77 <0069>]TJ}
\GA{0930094D0932093E}{1103}{0930094D0932093E}{[<0024006E>]TJ}
\GA{0930094D0932093F}{1103}{0930094D0932093F}{[<01470024>77 <0069>]TJ}
\GA{0930094D0935}{646}{0930094D0935}{[<0025>1 <0069>]TJ}
\GA{0930094D09350902}{646}{0930094D09350902}{[<0025>1 <006A>]TJ}
\GA{0930094D09350903}{939}{0930094D09350903}{[<0025>1 <0069>-1 <0002>]TJ}
\GA{0930094D0935093E}{935}{0930094D0935093E}{[<0025006E>]TJ}
\GA{0930094D0935093E0903}{1228}{0930094D0935093E0903}{[<0025006E0002>]TJ}
\GA{0930094D0935093F}{935}{0930094D0935093F}{[<01440025>1 <0069>]TJ}
\GA{0930094D09350940}{935}{0930094D09350940}{[<0025015C>]TJ}
\GA{0930094D09350943}{646}{0930094D09350943}{[<0025002F>1 <0069>]TJ}
\GA{0930094D09350947}{646}{0930094D09350947}{[<0025>1 <006B>]TJ}
\GA{0930094D09350947093D}{1165}{0930094D09350947093D}{[<0025>1 <006B>-1 <0040>]TJ}
\GA{0930094D09350948}{646}{0930094D09350948}{[<0025>1 <006C>]TJ}
\GA{0930094D093509480903}{939}{0930094D093509480903}{[<0025>1 <006C>-1 <0002>]TJ}
\GA{0930094D0935094B}{935}{0930094D0935094B}{[<00250070>]TJ}
\GA{0930094D0935094B093D}{1454}{0930094D0935094B093D}{[<002500700040>]TJ}
\GA{0930094D0935094D092F}{992}{0930094D0935094D092F}{[<011A>-3 <0069>]TJ}
\GA{0930094D0935094D092F093E}{1281}{0930094D0935094D092F093E}{[<011A006E>]TJ}
\GA{0930094D0936}{840}{0930094D0936}{[<0026>1 <0069>]TJ}
\GA{0930094D0936093E}{1129}{0930094D0936093E}{[<0026006E>]TJ}
\GA{0930094D0936093F}{1129}{0930094D0936093F}{[<014A0026>1 <0069>]TJ}
\GA{0930094D09360940}{1129}{0930094D09360940}{[<0026015C>]TJ}
\GA{0930094D09360947}{840}{0930094D09360947}{[<0026>1 <006B>]TJ}
\GA{0930094D0936094B}{1129}{0930094D0936094B}{[<00260070>]TJ}
\GA{0930094D0936094D092F}{1118}{0930094D0936094D092F}{[<011C>-3 <0069>]TJ}
\GA{0930094D0936094D092F0948}{1118}{0930094D0936094D092F0948}{[<011C>-3 <006C>]TJ}
\GA{0930094D0937}{665}{0930094D0937}{[<00270069>]TJ}
\GA{0930094D09370903}{958}{0930094D09370903}{[<002700690002>]TJ}
\GA{0930094D09370940}{954}{0930094D09370940}{[<0027015C>]TJ}
\GA{0930094D0937094B0903}{1247}{0930094D0937094B0903}{[<002700700002>]TJ}
\GA{0930094D0937094D091F094D092F0947}{1250}{0930094D0937094D091F094D092F0947}{[<0126006B>]TJ}
\GA{0930094D0937094D092F093E}{1266}{0930094D0937094D092F093E}{[<0124006E>]TJ}
\GA{0930094D0939}{576}{0930094D0939}{[<0029>-24 <0069>]TJ}
\GA{0930094D0939093E}{865}{0930094D0939093E}{[<0029006E>]TJ}
\GA{0930094D0939093F}{865}{0930094D0939093F}{[<01430029>-24 <0069>]TJ}
\GA{0930094D09390947}{576}{0930094D09390947}{[<0029>-24 <006B>]TJ}
\GA{0930094D0939094D0930093E}{896}{0930094D0939094D0930093E}{[<005B006E>]TJ}
\GA{0932}{814}{0932}{[<0024>]TJ}
\GA{09320902}{814}{09320902}{[<0024>77 <0001>]TJ}
\GA{09320903}{1107}{09320903}{[<00240002>]TJ}
\GA{0932093E}{1103}{0932093E}{[<0024002A>]TJ}
\GA{0932093E0902}{1103}{0932093E0902}{[<0024006D>]TJ}
\GA{0932093E0903}{1396}{0932093E0903}{[<0024002A0002>]TJ}
\GA{0932093F}{1103}{0932093F}{[<01470024>]TJ}
\GA{09320940}{1103}{09320940}{[<0024013F>]TJ}
\GA{09320941}{804}{09320941}{[<0061>]TJ}
\GA{09320942}{803}{09320942}{[<0065>]TJ}
\GA{09320947}{814}{09320947}{[<0024>77 <0030>]TJ}
\GA{09320947093D}{1333}{09320947093D}{[<0024>77 <0030>-77 <0040>]TJ}
\GA{09320948}{814}{09320948}{[<0024>77 <0031>]TJ}
\GA{093209480903}{1107}{093209480903}{[<0024>77 <0031>-77 <0002>]TJ}
\GA{0932094B}{1103}{0932094B}{[<00240032>]TJ}
\GA{0932094B093D}{1622}{0932094B093D}{[<002400320040>]TJ}
\GA{0932094C}{1103}{0932094C}{[<00240033>]TJ}
\GA{0932094D092A}{1201}{0932094D092A}{[<0114>]TJ}
\GA{0932094D092A0902}{1201}{0932094D092A0902}{[<0114>7 <0001>]TJ}
\GA{0932094D092A0903}{1494}{0932094D092A0903}{[<01140002>]TJ}
\GA{0932094D092A093E}{1490}{0932094D092A093E}{[<0114002A>]TJ}
\GA{0932094D092A093E0903}{1783}{0932094D092A093E0903}{[<0114002A0002>]TJ}
\GA{0932094D092A093F}{1490}{0932094D092A093F}{[<01560114>]TJ}
\GA{0932094D092A0940}{1490}{0932094D092A0940}{[<0114002C>]TJ}
\GA{0932094D092A0947}{1201}{0932094D092A0947}{[<0114>7 <0030>]TJ}
\GA{0932094D092A0947093D}{1720}{0932094D092A0947093D}{[<0114>7 <0030>-7 <0040>]TJ}
\GA{0932094D092A094B}{1490}{0932094D092A094B}{[<01140032>]TJ}
\GA{0932094D092A094B093D}{2009}{0932094D092A094B093D}{[<011400320040>]TJ}
\GA{0932094D092A094D092F}{1463}{0932094D092A094D092F}{[<0119>]TJ}
\GA{0932094D092A094D092F093E}{1752}{0932094D092A094D092F093E}{[<0119002A>]TJ}
\GA{0932094D092A094D092F0947}{1463}{0932094D092A094D092F0947}{[<0119>-3 <0030>]TJ}
\GA{0932094D092A094D092F094B093D}{2271}{0932094D092A094D092F094B093D}{[<011900320040>]TJ}
\GA{0932094D092E0940}{1474}{0932094D092E0940}{[<0115002C>]TJ}
\GA{0932094D092F}{1163}{0932094D092F}{[<0116>]TJ}
\GA{0932094D092F0902}{1163}{0932094D092F0902}{[<0116>-3 <0001>]TJ}
\GA{0932094D092F0903}{1456}{0932094D092F0903}{[<01160002>]TJ}
\GA{0932094D092F093E}{1452}{0932094D092F093E}{[<0116002A>]TJ}
\GA{0932094D092F0947}{1163}{0932094D092F0947}{[<0116>-3 <0030>]TJ}
\GA{0932094D092F0947093D}{1682}{0932094D092F0947093D}{[<0116>-3 <0030>3 <0040>]TJ}
\GA{0932094D0932}{807}{0932094D0932}{[<0117>]TJ}
\GA{0932094D0932093E}{1096}{0932094D0932093E}{[<0117002A>]TJ}
\GA{0932094D0932093F}{1096}{0932094D0932093F}{[<01470117>]TJ}
\GA{0932094D0932094B}{1096}{0932094D0932094B}{[<01170032>]TJ}
\GA{0932094D0935}{1186}{0932094D0935}{[<0118>]TJ}
\GA{0932094D0935093F}{1475}{0932094D0935093F}{[<01560118>]TJ}
\GA{0932094D09350947}{1186}{0932094D09350947}{[<0118>-3 <0030>]TJ}
\GA{0935}{646}{0935}{[<0025>]TJ}
\GA{09350902}{646}{09350902}{[<0025>1 <0001>]TJ}
\GA{09350903}{939}{09350903}{[<00250002>]TJ}
\GA{0935093E}{935}{0935093E}{[<0025002A>]TJ}
\GA{0935093E0903}{1228}{0935093E0903}{[<0025002A0002>]TJ}
\GA{0935093E093D}{1454}{0935093E093D}{[<0025002A0040>]TJ}
\GA{0935093F}{935}{0935093F}{[<01440025>]TJ}
\GA{09350940}{935}{09350940}{[<0025002C>]TJ}
\GA{09350941}{646}{09350941}{[<0025002D>]TJ}
\GA{09350942}{646}{09350942}{[<0025002E>]TJ}
\GA{09350943}{646}{09350943}{[<0025002F>]TJ}
\GA{09350947}{646}{09350947}{[<0025>1 <0030>]TJ}
\GA{09350947093D}{1165}{09350947093D}{[<0025>1 <0030>-1 <0040>]TJ}
\GA{09350948}{646}{09350948}{[<0025>1 <0031>]TJ}
\GA{093509480903}{939}{093509480903}{[<0025>1 <0031>-1 <0002>]TJ}
\GA{0935094B}{935}{0935094B}{[<00250032>]TJ}
\GA{0935094B093D}{1454}{0935094B093D}{[<002500320040>]TJ}
\GA{0935094C}{935}{0935094C}{[<00250033>]TJ}
\GA{0935094D092F}{992}{0935094D092F}{[<011A>]TJ}
\GA{0935094D092F0902}{992}{0935094D092F0902}{[<011A>-3 <0001>]TJ}
\GA{0935094D092F093E}{1281}{0935094D092F093E}{[<011A002A>]TJ}
\GA{0935094D092F0941}{992}{0935094D092F0941}{[<011A>-3 <002D>]TJ}
\GA{0935094D092F0947}{992}{0935094D092F0947}{[<011A>-3 <0030>]TJ}
\GA{0935094D092F094B}{1281}{0935094D092F094B}{[<011A0032>]TJ}
\GA{0935094D0930}{647}{0935094D0930}{[<0058>]TJ}
\GA{0935094D09300903}{940}{0935094D09300903}{[<00580002>]TJ}
\GA{0935094D0930093F}{936}{0935094D0930093F}{[<01440058>]TJ}
\GA{0936}{840}{0936}{[<0026>]TJ}
\GA{09360902}{840}{09360902}{[<0026>1 <0001>]TJ}
\GA{09360903}{1133}{09360903}{[<00260002>]TJ}
\GA{0936093E}{1129}{0936093E}{[<0026002A>]TJ}
\GA{0936093E0902}{1129}{0936093E0902}{[<0026006D>]TJ}
\GA{0936093E0903}{1422}{0936093E0903}{[<0026002A0002>]TJ}
\GA{0936093F}{1129}{0936093F}{[<014A0026>]TJ}
\GA{0936093F0902}{1129}{0936093F0902}{[<014A0026>1 <0001>]TJ}
\GA{09360940}{1129}{09360940}{[<0026002C>]TJ}
\GA{09360941}{822}{09360941}{[<0062>]TJ}
\GA{09360942}{821}{09360942}{[<0066>]TJ}
\GA{09360943}{783}{09360943}{[<0068>]TJ}
\GA{09360947}{840}{09360947}{[<0026>1 <0030>]TJ}
\GA{09360947093D}{1359}{09360947093D}{[<0026>1 <0030>-1 <0040>]TJ}
\GA{09360948}{840}{09360948}{[<0026>1 <0031>]TJ}
\GA{0936094B}{1129}{0936094B}{[<00260032>]TJ}
\GA{0936094B0903}{1422}{0936094B0903}{[<002600320002>]TJ}
\GA{0936094B093D}{1648}{0936094B093D}{[<002600320040>]TJ}
\GA{0936094C}{1129}{0936094C}{[<00260033>]TJ}
\GA{0936094D091A}{838}{0936094D091A}{[<011B>]TJ}
\GA{0936094D091A093E}{1127}{0936094D091A093E}{[<011B002A>]TJ}
\GA{0936094D091A093F}{1127}{0936094D091A093F}{[<014A011B>]TJ}
\GA{0936094D091A0940}{1127}{0936094D091A0940}{[<011B002C>]TJ}
\GA{0936094D091A0947}{838}{0936094D091A0947}{[<011B0030>]TJ}
\GA{0936094D091A0948}{838}{0936094D091A0948}{[<011B0031>]TJ}
\GA{0936094D091A094B}{1127}{0936094D091A094B}{[<011B0032>]TJ}
\GA{0936094D091A094C}{1127}{0936094D091A094C}{[<011B0033>]TJ}
\GA{0936094D092F}{1118}{0936094D092F}{[<011C>]TJ}
\GA{0936094D092F0902}{1118}{0936094D092F0902}{[<011C>-3 <0001>]TJ}
\GA{0936094D092F0903}{1411}{0936094D092F0903}{[<011C0002>]TJ}
\GA{0936094D092F093E}{1407}{0936094D092F093E}{[<011C002A>]TJ}
\GA{0936094D092F0947}{1118}{0936094D092F0947}{[<011C>-3 <0030>]TJ}
\GA{0936094D092F0947093D}{1637}{0936094D092F0947093D}{[<011C>-3 <0030>3 <0040>]TJ}
\GA{0936094D092F094B093D}{1926}{0936094D092F094B093D}{[<011C00320040>]TJ}
\GA{0936094D0930}{794}{0936094D0930}{[<0059>]TJ}
\GA{0936094D09300902}{794}{0936094D09300902}{[<0059>-7 <0001>]TJ}
\GA{0936094D0930093E}{1083}{0936094D0930093E}{[<0059002A>]TJ}
\GA{0936094D0930093F}{1083}{0936094D0930093F}{[<01490059>]TJ}
\GA{0936094D09300941}{794}{0936094D09300941}{[<0059>-7 <002D>]TJ}
\GA{0936094D09300942}{794}{0936094D09300942}{[<0059>-7 <002E>]TJ}
\GA{0936094D09300947}{794}{0936094D09300947}{[<0059>-7 <0030>]TJ}
\GA{0936094D0930094B}{1083}{0936094D0930094B}{[<00590032>]TJ}
\GA{0936094D0932093F}{1089}{0936094D0932093F}{[<0149011D>]TJ}
\GA{0936094D09320940}{1089}{0936094D09320940}{[<011D002C>]TJ}
\GA{0936094D09320947}{800}{0936094D09320947}{[<011D0030>]TJ}
\GA{0936094D0932094B}{1089}{0936094D0932094B}{[<011D0032>]TJ}
\GA{0936094D0935}{828}{0936094D0935}{[<011E>]TJ}
\GA{0936094D09350902}{828}{0936094D09350902}{[<011E0001>]TJ}
\GA{0936094D0935093E}{1117}{0936094D0935093E}{[<011E002A>]TJ}
\GA{0936094D0935094B}{1117}{0936094D0935094B}{[<011E0032>]TJ}
\GA{0937}{665}{0937}{[<0027>]TJ}
\GA{09370902}{665}{09370902}{[<00270001>]TJ}
\GA{09370903}{958}{09370903}{[<00270002>]TJ}
\GA{0937093E}{954}{0937093E}{[<0027002A>]TJ}
\GA{0937093E0902}{954}{0937093E0902}{[<0027006D>]TJ}
\GA{0937093E0903}{1247}{0937093E0903}{[<0027002A0002>]TJ}
\GA{0937093F}{954}{0937093F}{[<01450027>]TJ}
\GA{09370940}{954}{09370940}{[<0027002C>]TJ}
\GA{09370941}{665}{09370941}{[<0027002D>]TJ}
\GA{09370947}{665}{09370947}{[<00270030>]TJ}
\GA{09370947093D}{1184}{09370947093D}{[<002700300040>]TJ}
\GA{09370947093D0902}{1184}{09370947093D0902}{[<0027003000400001>]TJ}
\GA{09370948}{665}{09370948}{[<00270031>]TJ}
\GA{093709480903}{958}{093709480903}{[<002700310002>]TJ}
\GA{0937094B}{954}{0937094B}{[<00270032>]TJ}
\GA{0937094B093D}{1473}{0937094B093D}{[<002700320040>]TJ}
\GA{0937094C}{954}{0937094C}{[<00270033>]TJ}
\GA{0937094D0915}{1226}{0937094D0915}{[<011F>]TJ}
\GA{0937094D091F}{716}{0937094D091F}{[<0120>]TJ}
\GA{0937094D091F0902}{716}{0937094D091F0902}{[<0120>39 <0001>]TJ}
\GA{0937094D091F0903}{1009}{0937094D091F0903}{[<01200002>]TJ}
\GA{0937094D091F093E}{1005}{0937094D091F093E}{[<0120002A>]TJ}
\GA{0937094D091F093E093D}{1524}{0937094D091F093E093D}{[<0120002A0040>]TJ}
\GA{0937094D091F093F}{1005}{0937094D091F093F}{[<01460120>]TJ}
\GA{0937094D091F093F0902}{1005}{0937094D091F093F0902}{[<01460120>39 <0001>]TJ}
\GA{0937094D091F093F0903}{1298}{0937094D091F093F0903}{[<014601200002>]TJ}
\GA{0937094D091F0940}{1005}{0937094D091F0940}{[<0120002C>]TJ}
\GA{0937094D091F0941}{716}{0937094D091F0941}{1 0 0 1 0 0 Tm<0120>Tj 1 0 0 1 512 -17 Tm<002D>Tj}
\GA{0937094D091F0947}{716}{0937094D091F0947}{[<0120>39 <0030>]TJ}
\GA{0937094D091F09470903}{1009}{0937094D091F09470903}{[<0120>39 <0030>-39 <0002>]TJ}
\GA{0937094D091F0947093D}{1235}{0937094D091F0947093D}{[<0120>39 <0030>-39 <0040>]TJ}
\GA{0937094D091F0948}{716}{0937094D091F0948}{[<0120>39 <0031>]TJ}
\GA{0937094D091F094B}{1005}{0937094D091F094B}{[<01200032>]TJ}
\GA{0937094D091F094B093D}{1524}{0937094D091F094B093D}{[<012000320040>]TJ}
\GA{0937094D091F094B093D0902}{1524}{0937094D091F094B093D0902}{[<0120003200400001>]TJ}
\GA{0937094D091F094C}{1005}{0937094D091F094C}{[<01200033>]TJ}
\GA{0937094D091F094D092F}{1250}{0937094D091F094D092F}{[<0126>]TJ}
\GA{0937094D091F094D092F093E}{1539}{0937094D091F094D092F093E}{[<0126002A>]TJ}
\GA{0937094D091F094D09300902}{716}{0937094D091F094D09300902}{1 0 0 1 0 0 Tm<0120>Tj 1 0 0 1 512 -17 Tm<0072>Tj 1 0 0 1 677 0 Tm<0001>Tj}
\GA{0937094D091F094D0930093E}{1005}{0937094D091F094D0930093E}{1 0 0 1 0 0 Tm<0120>Tj 1 0 0 1 512 -17 Tm<0072>Tj 1 0 0 1 716 0 Tm<002A>Tj}
\GA{0937094D091F094D0935093E}{1003}{0937094D091F094D0935093E}{[<0127002A>]TJ}
\GA{0937094D0920}{719}{0937094D0920}{[<0121>]TJ}
\GA{0937094D09200902}{719}{0937094D09200902}{[<0121>53 <0001>]TJ}
\GA{0937094D0920093E}{1008}{0937094D0920093E}{[<0121002A>]TJ}
\GA{0937094D0920093F}{1008}{0937094D0920093F}{[<01460121>]TJ}
\GA{0937094D09200940}{1008}{0937094D09200940}{[<0121002C>]TJ}
\GA{0937094D09200947}{719}{0937094D09200947}{[<0121>53 <0030>]TJ}
\GA{0937094D0920094D092F093E}{1545}{0937094D0920094D092F093E}{[<0128002A>]TJ}
\GA{0937094D0923}{1176}{0937094D0923}{[<0122>]TJ}
\GA{0937094D0923093E}{1465}{0937094D0923093E}{[<0122002A>]TJ}
\GA{0937094D0923093E0902}{1465}{0937094D0923093E0902}{[<0122006D>]TJ}
\GA{0937094D09230948}{1176}{0937094D09230948}{[<0122>-2 <0031>]TJ}
\GA{0937094D0923094B093D}{1984}{0937094D0923094B093D}{[<012200320040>]TJ}
\GA{0937094D0923094D092F}{1452}{0937094D0923094D092F}{[<0129>]TJ}
\GA{0937094D0923094D092F093E}{1741}{0937094D0923094D092F093E}{[<0129002A>]TJ}
\GA{0937094D092A}{1004}{0937094D092A}{[<0123>]TJ}
\GA{0937094D092A093E}{1293}{0937094D092A093E}{[<0123002A>]TJ}
\GA{0937094D092A094D0930}{986}{0937094D092A094D0930}{[<012A>]TJ}
\GA{0937094D092F}{977}{0937094D092F}{[<0124>]TJ}
\GA{0937094D092F0902}{977}{0937094D092F0902}{[<0124>-3 <0001>]TJ}
\GA{0937094D092F0903}{1270}{0937094D092F0903}{[<01240002>]TJ}
\GA{0937094D092F093E}{1266}{0937094D092F093E}{[<0124002A>]TJ}
\GA{0937094D092F0947}{977}{0937094D092F0947}{[<0124>-3 <0030>]TJ}
\GA{0937094D0935}{1028}{0937094D0935}{[<0125>]TJ}
\GA{0937094D0935093E}{1317}{0937094D0935093E}{[<0125002A>]TJ}
\GA{0937094D0935093F}{1317}{0937094D0935093F}{[<01510125>]TJ}
\GA{0937094D09350947}{1028}{0937094D09350947}{[<0125>-1 <0030>]TJ}
\GA{0938}{829}{0938}{[<0028>]TJ}
\GA{09380902}{829}{09380902}{[<00280001>]TJ}
\GA{09380903}{1122}{09380903}{[<00280002>]TJ}
\GA{0938093E}{1118}{0938093E}{[<0028002A>]TJ}
\GA{0938093E0902}{1118}{0938093E0902}{[<0028006D>]TJ}
\GA{0938093E0903}{1411}{0938093E0903}{[<0028002A0002>]TJ}
\GA{0938093F}{1118}{0938093F}{[<014A0028>]TJ}
\GA{0938093F0902}{1118}{0938093F0902}{[<014A00280001>]TJ}
\GA{09380940}{1118}{09380940}{[<0028002C>]TJ}
\GA{09380941}{829}{09380941}{[<0028002D>]TJ}
\GA{09380942}{829}{09380942}{[<0028002E>]TJ}
\GA{09380943}{829}{09380943}{[<0028002F>]TJ}
\GA{09380947}{829}{09380947}{[<00280030>]TJ}
\GA{09380947093D}{1348}{09380947093D}{[<002800300040>]TJ}
\GA{09380948}{829}{09380948}{[<00280031>]TJ}
\GA{0938094B}{1118}{0938094B}{[<00280032>]TJ}
\GA{0938094B0903}{1411}{0938094B0903}{[<002800320002>]TJ}
\GA{0938094B093D}{1637}{0938094B093D}{[<002800320040>]TJ}
\GA{0938094C}{1118}{0938094C}{[<00280033>]TJ}
\GA{0938094D}{829}{0938094D}{[<004B>]TJ}
\GA{0938094D0915}{1322}{0938094D0915}{[<012B>]TJ}
\GA{0938094D0915093E}{1611}{0938094D0915093E}{[<012B002A>]TJ}
\GA{0938094D09150941}{1322}{0938094D09150941}{[<012B>226 <002D>]TJ}
\GA{0938094D09150943}{1322}{0938094D09150943}{[<012B>226 <002F>]TJ}
\GA{0938094D0916}{1339}{0938094D0916}{[<012C>]TJ}
\GA{0938094D0924}{1137}{0938094D0924}{[<012D>]TJ}
\GA{0938094D09240902}{1137}{0938094D09240902}{[<012D>-3 <0001>]TJ}
\GA{0938094D0924093E}{1426}{0938094D0924093E}{[<012D002A>]TJ}
\GA{0938094D0924093E0902}{1426}{0938094D0924093E0902}{[<012D006D>]TJ}
\GA{0938094D0924093E0903}{1719}{0938094D0924093E0903}{[<012D002A0002>]TJ}
\GA{0938094D0924093F}{1426}{0938094D0924093F}{[<0154012D>]TJ}
\GA{0938094D09240940}{1426}{0938094D09240940}{[<012D002C>]TJ}
\GA{0938094D09240941}{1137}{0938094D09240941}{1 0 0 1 0 0 Tm<012D>Tj 1 0 0 1 1140 -1 Tm<002D>Tj}
\GA{0938094D09240942}{1137}{0938094D09240942}{1 0 0 1 0 0 Tm<012D>Tj 1 0 0 1 1140 -1 Tm<002E>Tj}
\GA{0938094D09240943}{1137}{0938094D09240943}{1 0 0 1 0 0 Tm<012D>Tj 1 0 0 1 1140 -1 Tm<002F>Tj}
\GA{0938094D09240947}{1137}{0938094D09240947}{[<012D>-3 <0030>]TJ}
\GA{0938094D09240947093D}{1656}{0938094D09240947093D}{[<012D>-3 <0030>3 <0040>]TJ}
\GA{0938094D09240948}{1137}{0938094D09240948}{[<012D>-3 <0031>]TJ}
\GA{0938094D0924094B}{1426}{0938094D0924094B}{[<012D0032>]TJ}
\GA{0938094D0924094D092F}{1391}{0938094D0924094D092F}{[<0135>]TJ}
\GA{0938094D0924094D092F093E}{1680}{0938094D0924094D092F093E}{[<0135002A>]TJ}
\GA{0938094D0924094D092F0941}{1391}{0938094D0924094D092F0941}{[<0135>-3 <002D>]TJ}
\GA{0938094D0924094D092F0947}{1391}{0938094D0924094D092F0947}{[<0135>-3 <0030>]TJ}
\GA{0938094D0924094D0930}{897}{0938094D0924094D0930}{[<0136>]TJ}
\GA{0938094D0924094D09300902}{897}{0938094D0924094D09300902}{[<0136>-3 <0001>]TJ}
\GA{0938094D0924094D0930093E}{1186}{0938094D0924094D0930093E}{[<0136002A>]TJ}
\GA{0938094D0924094D0930093F}{1186}{0938094D0924094D0930093F}{[<014D0136>]TJ}
\GA{0938094D0924094D09300940}{1186}{0938094D0924094D09300940}{[<0136002C>]TJ}
\GA{0938094D0924094D09300947}{897}{0938094D0924094D09300947}{[<0136>-3 <0030>]TJ}
\GA{0938094D0924094D0930094C}{1186}{0938094D0924094D0930094C}{[<01360033>]TJ}
\GA{0938094D0924094D0930094D092F093E}{1539}{0938094D0924094D0930094D092F093E}{[<0138002A>]TJ}
\GA{0938094D0924094D0935}{1376}{0938094D0924094D0935}{[<0137>]TJ}
\GA{0938094D0924094D09350902}{1376}{0938094D0924094D09350902}{[<0137>-3 <0001>]TJ}
\GA{0938094D0924094D0935093E}{1665}{0938094D0924094D0935093E}{[<0137002A>]TJ}
\GA{0938094D0924094D0935093F}{1665}{0938094D0924094D0935093F}{[<01580137>]TJ}
\GA{0938094D0924094D09350947}{1376}{0938094D0924094D09350947}{[<0137>-3 <0030>]TJ}
\GA{0938094D09250902}{1197}{0938094D09250902}{1 0 0 1 0 0 Tm<012E>Tj 1 0 0 1 1199 -2 Tm<0001>Tj}
\GA{0938094D0925093E}{1486}{0938094D0925093E}{[<012E002A>]TJ}
\GA{0938094D0925093E0902}{1486}{0938094D0925093E0902}{[<012E006D>]TJ}
\GA{0938094D0925093E093D}{2005}{0938094D0925093E093D}{[<012E002A0040>]TJ}
\GA{0938094D0925093F}{1486}{0938094D0925093F}{[<0156012E>]TJ}
\GA{0938094D09250942}{1197}{0938094D09250942}{[<012E>-2 <002E>]TJ}
\GA{0938094D09250947}{1197}{0938094D09250947}{1 0 0 1 0 0 Tm<012E>Tj 1 0 0 1 1199 -2 Tm<0030>Tj}
\GA{0938094D09250948}{1197}{0938094D09250948}{1 0 0 1 0 0 Tm<012E>Tj 1 0 0 1 1199 -2 Tm<0031>Tj}
\GA{0938094D0925094B}{1486}{0938094D0925094B}{[<012E0032>]TJ}
\GA{0938094D0925094B093D}{2005}{0938094D0925094B093D}{[<012E00320040>]TJ}
\GA{0938094D0928093E}{1144}{0938094D0928093E}{[<012F002A>]TJ}
\GA{0938094D0928093F}{1144}{0938094D0928093F}{[<014B012F>]TJ}
\GA{0938094D09280947}{855}{0938094D09280947}{[<012F>-3 <0030>]TJ}
\GA{0938094D092A}{1127}{0938094D092A}{[<0130>]TJ}
\GA{0938094D092A0943}{1127}{0938094D092A0943}{[<0130>-3 <002F>]TJ}
\GA{0938094D092B}{1349}{0938094D092B}{[<0131>]TJ}
\GA{0938094D092B0941}{1349}{0938094D092B0941}{[<0131>231 <002D>]TJ}
\GA{0938094D092B094B}{1638}{0938094D092B094B}{[<01310032>]TJ}
\GA{0938094D092E}{1164}{0938094D092E}{[<0132>]TJ}
\GA{0938094D092E093E}{1453}{0938094D092E093E}{[<0132002A>]TJ}
\GA{0938094D092E093F}{1453}{0938094D092E093F}{[<01550132>]TJ}
\GA{0938094D092E093F0902}{1453}{0938094D092E093F0902}{[<01550132>-4 <0001>]TJ}
\GA{0938094D092E0943}{1164}{0938094D092E0943}{[<0132>-4 <002F>]TJ}
\GA{0938094D092E0947}{1164}{0938094D092E0947}{[<0132>-4 <0030>]TJ}
\GA{0938094D092F}{1109}{0938094D092F}{[<0133>]TJ}
\GA{0938094D092F093E}{1398}{0938094D092F093E}{[<0133002A>]TJ}
\GA{0938094D092F093E0902}{1398}{0938094D092F093E0902}{[<0133006D>]TJ}
\GA{0938094D092F093E0903}{1691}{0938094D092F093E0903}{[<0133002A0002>]TJ}
\GA{0938094D092F0941}{1109}{0938094D092F0941}{[<0133>11 <002D>]TJ}
\GA{0938094D092F09410903}{1402}{0938094D092F09410903}{[<0133>11 <002D>-11 <0002>]TJ}
\GA{0938094D092F0947}{1109}{0938094D092F0947}{[<0133>11 <0030>]TJ}
\GA{0938094D092F0948}{1109}{0938094D092F0948}{[<0133>11 <0031>]TJ}
\GA{0938094D092F094B}{1398}{0938094D092F094B}{[<01330032>]TJ}
\GA{0938094D0930}{859}{0938094D0930}{[<005A>]TJ}
\GA{0938094D0935}{1135}{0938094D0935}{[<0134>]TJ}
\GA{0938094D09350902}{1135}{0938094D09350902}{[<0134>-3 <0001>]TJ}
\GA{0938094D0935093E}{1424}{0938094D0935093E}{[<0134002A>]TJ}
\GA{0938094D09350947}{1135}{0938094D09350947}{[<0134>-3 <0030>]TJ}
\GA{0938094D093509480903}{1428}{0938094D093509480903}{[<0134>-3 <0031>3 <0002>]TJ}
\GA{0938094D0935094B093D}{1943}{0938094D0935094B093D}{[<013400320040>]TJ}
\GA{0939}{576}{0939}{[<0029>]TJ}
\GA{09390902}{576}{09390902}{[<0029>-24 <0001>]TJ}
\GA{09390903}{869}{09390903}{[<00290002>]TJ}
\GA{0939093E}{865}{0939093E}{[<0029002A>]TJ}
\GA{0939093E0903}{1158}{0939093E0903}{[<0029002A0002>]TJ}
\GA{0939093F}{865}{0939093F}{[<01430029>]TJ}
\GA{0939093F0903}{1158}{0939093F0903}{[<014300290002>]TJ}
\GA{09390940}{865}{09390940}{[<0029013E>]TJ}
\GA{09390941}{597}{09390941}{[<0063>]TJ}
\GA{093909410903}{890}{093909410903}{[<00630002>]TJ}
\GA{09390943}{592}{09390943}{[<005F>]TJ}
\GA{09390947}{576}{09390947}{[<0029>-24 <0030>]TJ}
\GA{09390947093D}{1095}{09390947093D}{[<0029>-24 <0030>24 <0040>]TJ}
\GA{09390948}{576}{09390948}{[<0029>-24 <0031>]TJ}
\GA{0939094B}{865}{0939094B}{[<00290032>]TJ}
\GA{0939094B093D}{1384}{0939094B093D}{[<002900320040>]TJ}
\GA{0939094D0923}{741}{0939094D0923}{[<0139>]TJ}
\GA{0939094D0923093E}{1030}{0939094D0923093E}{[<0139002A>]TJ}
\GA{0939094D09230940}{1030}{0939094D09230940}{[<0139002C>]TJ}
\GA{0939094D0928}{624}{0939094D0928}{[<013A>]TJ}
\GA{0939094D0928093F}{913}{0939094D0928093F}{[<0144013A>]TJ}
\GA{0939094D0928094D092F093E}{1486}{0939094D0928094D092F093E}{[<013D002A>]TJ}
\GA{0939094D092F}{827}{0939094D092F}{[<013B>]TJ}
\GA{0939094D092F0902}{827}{0939094D092F0902}{[<013B>-4 <0001>]TJ}
\GA{0939094D092F0903}{1120}{0939094D092F0903}{[<013B0002>]TJ}
\GA{0939094D092F093E}{1116}{0939094D092F093E}{[<013B002A>]TJ}
\GA{0939094D092F093E0903}{1409}{0939094D092F093E0903}{[<013B002A0002>]TJ}
\GA{0939094D092F0941}{826}{0939094D092F0941}{[<0067>]TJ}
\GA{0939094D092F0947}{827}{0939094D092F0947}{[<013B>-4 <0030>]TJ}
\GA{0939094D092F0947093D}{1346}{0939094D092F0947093D}{[<013B>-4 <0030>4 <0040>]TJ}
\GA{0939094D092F094B}{1116}{0939094D092F094B}{[<013B0032>]TJ}
\GA{0939094D092F094B093D}{1635}{0939094D092F094B093D}{[<013B00320040>]TJ}
\GA{0939094D0930}{607}{0939094D0930}{[<005B>]TJ}
\GA{0939094D09300940}{896}{0939094D09300940}{[<005B002C>]TJ}
\GA{0939094D09300947}{607}{0939094D09300947}{[<005B>-4 <0030>]TJ}
\GA{0939094D0935093F}{1030}{0939094D0935093F}{[<0147013C>]TJ}
\GA{0964}{450}{0964}{[<0035>]TJ}
\GA{0965}{712}{0965}{[<0042>]TJ}
\GA{0966}{599}{0966}{[<0036>]TJ}
\GA{0967}{518}{0967}{[<0037>]TJ}
\GA{0968}{531}{0968}{[<0038>]TJ}
\GA{0969}{532}{0969}{[<0039>]TJ}
\GA{096A}{633}{096A}{[<003A>]TJ}
\GA{096B}{633}{096B}{[<003B>]TJ}
\GA{096C}{539}{096C}{[<003C>]TJ}
\GA{096D}{647}{096D}{[<003D>]TJ}
\GA{096E}{571}{096E}{[<003E>]TJ}
\GA{096F}{556}{096F}{[<003F>]TJ}
\DvM{0902}\DvM{0903}\DvB{0905}\DvB{0906}\DvB{0907}\DvB{0908}\DvB{0909}\DvB{090F}\DvB{0910}\DvB{0914}\DvB{0915}\DvB{0916}\DvB{0917}\DvB{0918}\DvB{0919}\DvB{091A}\DvB{091B}\DvB{091C}\DvB{091E}\DvB{091F}\DvB{0920}\DvB{0921}\DvB{0922}\DvB{0923}\DvB{0924}\DvB{0925}\DvB{0926}\DvB{0927}\DvB{0928}\DvB{092A}\DvB{092B}\DvB{092C}\DvB{092D}\DvB{092E}\DvB{092F}\DvB{0930}\DvB{0932}\DvB{0935}\DvB{0936}\DvB{0937}\DvB{0938}\DvB{0939}\DvM{093D}\DvM{093E}\DvM{093F}\DvM{0940}\DvM{0941}\DvM{0942}\DvM{0943}\DvM{0944}\DvM{0947}\DvM{0948}\DvM{094B}\DvM{094C}\DvH{094D}\DvS{0964}\DvS{0965}\DvS{0966}\DvS{0967}\DvS{0968}\DvS{0969}\DvS{096A}\DvS{096B}\DvS{096C}\DvS{096D}\DvS{096E}\DvS{096F}

\makeatletter
\expandafter\def\csname DH@48\endcsname{0}\expandafter\def\csname DH@49\endcsname{1}\expandafter\def\csname DH@4A\endcsname{2}\expandafter\def\csname DH@4B\endcsname{3}
\expandafter\def\csname DH@58\endcsname{4}\expandafter\def\csname DH@59\endcsname{5}\expandafter\def\csname DH@5A\endcsname{6}\expandafter\def\csname DH@5B\endcsname{7}
\def\DH@a#1#2#3#4#5#6{\ifx\relax#1\else 09\csname DH@#4#5\endcsname#6\expandafter\DH@a\fi}
\newcommand{\DHex}[1]{\expandafter\DH@a\pdfescapehex{\detokenize{#1}}\relax\relax\relax\relax\relax\relax}
\newcount\DW@x \newbox\DW@box \def\DW@empty{}
\def\DW@add#1#2#3{\xdef\DW@run{\DW@run q 1 0 0 1 \the\DW@x\space 0 cm BT /G 1000 Tf #3 ET Q }\global\advance\DW@x#1\relax}
\def\DW@syllable#1{\edef\DW@name{GS@a@SA@#1}\ifcsname\DW@name\endcsname\expandafter\expandafter\expandafter\DW@add\csname\DW@name\endcsname
 \else\PackageError{setting}{Syllable #1 has no outline}{Run deva_tex.py on the text again.}\fi}
\def\DW@make#1{\begingroup\GlyphFace{SA}\gdef\DW@run{}\global\DW@x\z@\setbox\DW@box\hbox{\let\DV@set\DW@syllable#1\relax}%
 \GS@margin=.9\dimexpr\f@size\p@\relax
 \setbox\GS@box\hbox{\kern\GS@margin\vrule\@width\z@\@height1.5\dimexpr\f@size\p@\relax\@depth.9\dimexpr\f@size\p@\relax
  \pdfliteral{q \GS@scale 0 0 \GS@scale 0 0 cm /Span << /ActualText <FEFF\DHex{#1}\DSpace> >> BDC \DW@run EMC Q}\kern\GS@margin}%
 \GS@size=\dimexpr\f@size\p@*\DW@x/1000+2\GS@margin\relax\wd\GS@box=\GS@size
 \immediate\pdfxform resources{/Font << /G \csname GS@font@SA@0\endcsname\space 0 R >>}\GS@box
 \expandafter\xdef\csname\DW@key\endcsname{\noexpand\GS@word@box{\the\pdflastxform}{\the\GS@size}}\endgroup}
\def\DWord#1{\edef\DW@key{DW@\f@size @\DSpace @\DHex{#1}}\ifcsname\DW@key\endcsname\else\DW@make{#1}\fi\csname\DW@key\endcsname}
\def\DMore#1 #2\DStop{\if\relax\detokenize{#2}\relax\def\DSpace{}\else\def\DSpace{0020}\fi\DWord{#1}\if\relax\detokenize{#2}\relax\else\hskip .29em plus .08em minus .05em\DMore#2\DStop\fi}
\makeatother
\DeclareRobustCommand{\SA}[1]{\leavevmode\DMore#1 \DStop}
\makeatletter
\newcommand{\DevaDigit}[1]{\ifcase#1\SA{०}\or\SA{१}\or\SA{२}\or\SA{३}\or\SA{४}\or\SA{५}\or\SA{६}\or\SA{७}\or\SA{८}\or\SA{९}\fi}
\def\DevaDigits#1{\ifx#1\relax\else\DevaDigit{#1}\expandafter\DevaDigits\fi}
\newcommand{\DPage}{\edef\tmp{\thepage}\expandafter\DevaDigits\tmp\relax}
\newcommand{\Place}[1]{\Hy@raisedlink{\hypertarget{#1}{}}\zref@labelbyprops{#1}{abspage}}
\newcommand{\Folio}[1]{\zref@extractdefault{#1}{abspage}{0}}
\makeatother
\makeatletter
\newcommand{\Uni}[2]{\def\UNIwhat{\Actual{#1\UNIspace}{#2}}\futurelet\UNInext\UNIcall}
\def\UNIcall{\ifx\UNInext\@sptoken\def\UNIspace{0020}\else\def\UNIspace{}\fi\UNIwhat}
\makeatother
\newcommand{\DotB}[1]{\setbox0\hbox{#1}#1\llap{\hbox to\wd0{\hss\raisebox{-.40ex}[0pt][0pt]{\rule{.09em}{.088em}}\hss}}}
\DeclareUnicodeCharacter{0101}{\Uni{0101}{\={a}}}
\DeclareUnicodeCharacter{016B}{\Uni{016B}{\={u}}}
\DeclareUnicodeCharacter{014D}{\Uni{014D}{\={o}}}
\DeclareUnicodeCharacter{0100}{\Uni{0100}{\={A}}}
\DeclareUnicodeCharacter{012B}{\Uni{012B}{\=\i}}
\DeclareUnicodeCharacter{1E25}{\Uni{1E25}{\DotB{h}}}
\DeclareUnicodeCharacter{1E63}{\Uni{1E63}{\DotB{s}}}
\DeclareUnicodeCharacter{1E6D}{\Uni{1E6D}{\DotB{t}}}
\DeclareUnicodeCharacter{1E0D}{\Uni{1E0D}{\DotB{d}}}
\DeclareUnicodeCharacter{1E47}{\Uni{1E47}{\DotB{n}}}
\DeclareUnicodeCharacter{1E5B}{\Uni{1E5B}{\DotB{r}}}
\DeclareUnicodeCharacter{1E45}{\Uni{1E45}{\.{n}}}
\DeclareUnicodeCharacter{1E43}{\Uni{1E43}{\DotB{m}}}
\DeclareUnicodeCharacter{00F1}{\Uni{00F1}{\~n}}
\DeclareUnicodeCharacter{015B}{\Uni{015B}{\'s}}
\DeclareUnicodeCharacter{015A}{\Uni{015A}{\'S}}

\DeclareUnicodeCharacter{1E5D}{\Uni{1E5D}{\DotB{\={r}}}}
\DeclareUnicodeCharacter{017E}{\Uni{017E}{\v{z}}}
\DeclareUnicodeCharacter{1E37}{\Uni{1E37}{\DotB{l}}}
\DeclareUnicodeCharacter{1E6C}{\Uni{1E6C}{\DotB{T}}}
\DeclareUnicodeCharacter{1E5A}{\Uni{1E5A}{\DotB{R}}}
\DeclareUnicodeCharacter{1E62}{\Uni{1E62}{\DotB{S}}}
\DeclareUnicodeCharacter{012A}{\Uni{012A}{\={I}}}

\DeclareUnicodeCharacter{0161}{\Uni{0161}{\v{s}}}
\DeclareUnicodeCharacter{014C}{\Uni{014C}{\={O}}}
\DeclareUnicodeCharacter{2081}{\Uni{2081}{\textsubscript{1}}}

\DeclareUnicodeCharacter{1E44}{\Uni{1E44}{\.{N}}}

\newcommand{\Go}[2]{\hyperlink{#1}{\color{Sea}#2}}
\newcommand{\ToPage}[1]{\Go{#1}{\Folio{#1}}}
\newcommand{\Bar}{\par{\color{Hairline}\hrule height .55pt}}
\newcommand{\Small}[1]{{\sffamily\fontsize{9}{12}\selectfont #1}}
\newcommand{\Major}[1]{{\fontsize{22}{27}\selectfont\color{Ink}#1\par}}
\newcommand{\Sign}[1]{{\sffamily\fontsize{9.5}{12}\selectfont\color{Ochre}#1\par}}
\newcommand{\BodySize}{\fontsize{11.8}{17}\selectfont}
\newcommand{\LeftName}{Pramāṇavārttika}
\newcommand{\RightName}{Dharmakīrti}
\fancypagestyle{reader}{\fancyhf{}%
\fancyhead[L]{\Small{\Go{cover}{\LeftName}}}\fancyhead[R]{\Small{\color{Dim}\RightName}}%
\fancyfoot[L]{\Small{\Go{contents}{Contents}\qquad\Go{terms}{Glossary}\qquad\Go{sources}{Sources}}}%
\fancyfoot[R]{\Small{\color{Ink}\thepage}}}
\fancypagestyle{sanskrit}{\fancyhf{}%
\fancyhead[L]{{\fontsize{11.5}{13}\selectfont\Go{cover}{\SA{प्रमाणवार्त्तिकम्}}}}\fancyhead[R]{{\fontsize{11.5}{13}\selectfont\color{Dim}\RightName}}%
\fancyfoot[L]{{\fontsize{11}{14}\selectfont\Go{contents}{\SA{विषयसूची}}\qquad\Go{terms}{\SA{शब्दसूची}}\qquad\Go{sources}{\SA{ग्रन्थसूची}}}}%
\fancyfoot[R]{{\fontsize{11.5}{14}\selectfont\color{Ink}\DPage}}}
\newdimen\SaCol\newbox\SaDeva\newbox\SaLatin\newdimen\SaEnd\newdimen\SaStart\newdimen\SaLast
\newcommand{\SaBlock}[1]{\par\vbox{\hsize=\linewidth\raggedright\hyphenpenalty=10000\fontsize{12.9}{19.6}\selectfont\color{Ink}#1\par}\vskip 7.5pt plus 2pt minus 1.5pt}
\newcommand{\SaTry}[2]{\setbox\SaLatin\hbox{{\fontsize{#1}{13}\selectfont\color{Dim}#2}}\SaStart=\SaCol \ifdim\SaEnd>\SaStart \SaStart=\SaEnd\fi
 \SaLast=\linewidth \advance\SaLast-\wd\SaLatin \ifdim\SaStart>\SaLast \SaStart=\SaLast\fi}
\newcommand{\SaPair}[2]{\setbox\SaDeva\hbox{\strut\SA{#1}}\SaCol=.515\linewidth \SaEnd=\wd\SaDeva \advance\SaEnd9pt
 \SaTry{10.1}{#2}\ifdim\SaStart<\SaEnd \SaTry{9.7}{#2}\fi\ifdim\SaStart<\SaEnd \SaTry{9.3}{#2}\fi
 \ifdim\SaStart<\SaEnd \typeout{SaPair: below}\noindent\box\SaDeva\par\nobreak\vskip-3pt\noindent\hbox to\linewidth{\hfil\box\SaLatin}\par\vskip 1.5pt
 \else\noindent\hbox to\linewidth{\rlap{\box\SaDeva}\hskip\SaStart\box\SaLatin\hfil}\par\fi}
\newcommand{\SaNum}[3]{\leavevmode\Place{sa#1}\llap{\fontsize{11.5}{13}\selectfont\hyperlink{en#1}{\color{Ochre}\SA{#2}}\hskip 3mm}\ifnum#3=1\relax\smash{\rlap{\hskip\linewidth\hskip 3mm\fontsize{10.5}{12}\selectfont\Go{nt#1}{\SA{टीका}}}}\fi}
\newcommand{\ENum}[3]{\leavevmode\Place{en#1}{\sffamily\fontsize{8.3}{10}\selectfont\hyperlink{sa#1}{\color{Ochre}#2}\ifnum#3=1\relax\kern2pt\Go{nt#1}{\raisebox{.32ex}{\fontsize{7.5}{8}\selectfont n}}\fi}\nobreak\hskip .44em\relax}
\newcommand{\NewPara}{\par\addvspace{6pt}\noindent}

\newcommand{\Note}[3]{\par\addvspace{6pt}{\fontsize{10.65}{14.6}\selectfont\RaggedRight\leavevmode\Place{nt#1}\llap{\sffamily\fontsize{8.3}{10}\selectfont\Go{sa#1}{S}\hskip 2.4mm\hyperlink{en#1}{\color{Ochre}#2}\hskip 3mm}#3\par}}
\newcommand{\Lookup}[3]{\par\addvspace{9pt}\noindent\hyperlink{#1}{\hbox to\linewidth{\color{Sea}\fontsize{15.8}{20}\selectfont #2\hfil\Small{#3\quad\Folio{#1}}}}\par\addvspace{8pt}}
\newcommand{\PageHead}[3]{\clearpage\renewcommand{\RightName}{#2}\Place{#1}\Sign{#2}\vskip 6pt\Major{#3}\vskip 8pt\Bar\vskip 12pt}
\newcommand{\NavTop}{\par\vskip 6pt{\sffamily\fontsize{8.8}{11}\selectfont\color{Dim}\hbox to\linewidth{\makebox[19mm][l]{Verses} \hfil\makebox[18mm][r]{Sanskrit}\makebox[18mm][r]{English}}}\vskip 4pt\Bar\vskip 4pt}
\newcommand{\NavRow}[3]{\par\noindent\hbox to \linewidth{\makebox[19mm][l]{\Small{\Go{en#1}{#2}}}{\fontsize{10.7}{13.5}\selectfont #3}\hfil\makebox[18mm][r]{\Small{\ToPage{sa#1}}}\makebox[18mm][r]{\Small{\ToPage{en#1}}}}\par}
\newcommand{\NavChapter}[2]{\par\needspace{5\baselineskip}\vskip 8pt\noindent{\color{Ink}\bfseries #1}\hfill\Small{\Go{notes#2}{Notes\quad\Folio{notes#2}}}\par\nobreak\vskip 4pt}
\newcommand{\Reserve}[1]{\par\penalty0\vskip #1\relax\nobreak\vskip -#1\relax\penalty10000}
\newcommand{\EnSection}[2]{\Reserve{4.5\baselineskip}\addvspace{13pt}\noindent{\fontsize{14}{18}\selectfont\color{Ink}#2}\hfill\Small{\Go{sa#1}{Sanskrit}}\par\nobreak\vskip 4pt\noindent\ignorespaces}
\newcommand{\SaChapter}[3]{\clearpage\renewcommand{\RightName}{\SA{#3}}\Place{partsa#1}{\fontsize{13}{18}\selectfont\color{Ochre}\SA{#2}\par}\vskip 3pt{\fontsize{21}{33}\selectfont\color{Ink}\SA{#3}\par}\vskip 6pt\Bar\vskip 13pt}
\newcommand{\Additional}[1]{\Reserve{8\baselineskip}\vskip 3pt\Bar\nobreak\vskip 6pt{\fontsize{13}{19}\selectfont\color{Ochre}\SA{#1}\par}\nobreak\vskip 5pt}
\newcommand{\Subhead}[1]{\Reserve{4.5\baselineskip}\addvspace{13pt}\noindent{\fontsize{14}{17}\selectfont\bfseries\color{Ink}#1\par}\nobreak\vskip 4pt}
\newcommand{\Para}[1]{\par\addvspace{5pt}\noindent#1\par}
\newcommand{\Gloss}[6]{\par\addvspace{3pt}\vbox{\hsize=\linewidth\Bar\vskip 4pt\noindent\hbox to\linewidth{%
\vtop{\hsize=44mm\RaggedRight\fontsize{10.7}{13.5}\selectfont\leavevmode\Place{g#1}{\fontsize{12.7}{17.5}\selectfont\color{Ink}#2\strut\par}\emph{#3}\par}%
\hfil\vtop{\hsize=114mm\RaggedRight\fontsize{10.5}{14.6}\selectfont\strut{\bfseries\color{Ink}#4}\quad #5\par\vskip 2pt{\fontsize{9.3}{12}\selectfont\color{Dim}#6\strut\par}}}}\vskip 3pt}

\newcommand{\Study}[4]{\par\addvspace{9pt}\begingroup\fontsize{10.5}{14.2}\selectfont\RaggedRight\leavevmode\Place{ref#1}{\bfseries\color{Ink}#2}\enspace #3\par\nobreak\vskip 1.5pt\noindent{\sffamily\fontsize{9}{12.5}\selectfont #4\par}\endgroup}
\newcommand{\SourceEntry}[4]{\par\addvspace{9pt}\begingroup\fontsize{10.8}{14.9}\selectfont\RaggedRight\leavevmode\Place{ref#1}{\bfseries\color{Ink}#2}\quad#3\par\nobreak\noindent{\sffamily\fontsize{9}{12.5}\selectfont #4\par}\endgroup}
\newcommand{\CompareAt}[3]{\par\addvspace{6pt}\begingroup\fontsize{10.75}{14.7}\selectfont\RaggedRight\leavevmode\Place{ear#1}{\color{Ochre}#2}\enspace #3\par\endgroup}

\hypersetup{pdftitle={Pram\unichar{257}\unichar{7751}av\unichar{257}rttika. Sanskrit text and AI English translation},pdfauthor={Dharmak\unichar{299}rti},pdfsubject={Sanskrit and English. AI-edited text, translation and notes}}
\begin{document}
\BodySize\pagestyle{reader}
\bookmark[dest=cover,level=0]{Dharmak\unichar{299}rti   Pram\unichar{257}\unichar{7751}av\unichar{257}rttika}%
\thispagestyle{empty}\Place{cover}
\Sign{SANSKRIT AND ENGLISH}\vskip 12mm
{\fontsize{29}{41}\selectfont\color{Ink}\SA{प्रमाणवार्त्तिकम्}\par}
\vskip 3pt
{\fontsize{31}{37}\selectfont\color{Ink}Pramāṇavārttika\par}
\vskip 5pt
{\fontsize{17}{23}\selectfont\color{Dim}Dharmakīrti\par}
\vskip 9mm
\Bar\vskip 7mm
{\fontsize{13}{19}\selectfont
Smoke on a hill tells us there is fire. Why does fire on the hill tell us so much less about smoke? What can we learn from seeing nothing at all? And when we try to convince someone else, how much of the argument must we put into words?\par}
\vskip 8mm
\Para{Dharmakīrti’s verses on the means of knowledge, in four chapters. The Sanskrit is printed in \mbox{Devanagari}, with a transliteration beside it. The English can be read straight through. Both texts lead to notes on the arguments and on the readings that affect them.}
\vskip 8mm
\Sign{READ THE TEXT}\vskip 4pt\Bar
\Lookup{partsa0}{\SA{संस्कृतम्}\enspace Sanskrit}{AI-edited text}
\Bar
\Lookup{parten0}{English}{AI translation}
\Bar
\vskip 7mm
\Small{\Go{contents}{Contents}\qquad\Go{guide}{How to read the verses}\qquad\Go{notes0}{Notes}\qquad\Go{terms}{Glossary}\qquad\Go{sources}{Sources}}
\vfill
\Bar\vskip 6pt
{\fontsize{9.3}{12.5}\selectfont\color{Dim}
\textbf{Earlier translations.} The library \Go{refIndikeMain}{Pramāṇa} offers a machine translation. Scholars have translated chapters and individual passages. The \Go{earlier}{guide to earlier work} identifies the overlaps, including the English of Hayes and Gillon, Gillon and Hayes, Kilty and Tillemans.\par
\vskip 6pt
\textbf{Generated under the coordination of Floris Alderliefste}\par
\vskip 2pt
This is an edition made by AI. Anthropic Claude Opus 5.6 prepared the Sanskrit working text and initial glossary. Google Gemini 4 Carbon prepared this edition’s first English draft. OpenAI Codex, GPT-6.3 Astra, checked the readings, edited the Sanskrit and English, and prepared the notes and typesetting. Claude Opus 5.6 then read the finished book against the Sanskrit. See \Go{method}{the account of the edition} for the sources and the scope of each contribution.\par}
\clearpage

\bookmark[dest=contents,level=0]{Contents}%
\PageHead{contents}{Contents}{Reading the verses}
\Para{Each pair of page numbers opens the same passage in the two texts. The short headings are editorial. Roman numerals identify the chapters. P1 and P2 mark two stanzas from Prajñākaragupta’s commentary.}
\vskip 6pt\Small{\Go{guide}{Reading guide}\qquad\Go{notes0}{Notes}\qquad\Go{terms}{Glossary}\qquad\Go{earlier}{Earlier translations}\qquad\Go{sources}{Sources}\qquad\Go{method}{Edition}}\par
\NavTop
\NavChapter{Opening verses}{0}
\NavRow{o1}{1–2}{Homage and purpose}
\NavChapter{I\enspace Inference for oneself}{1}
\NavRow{1-1}{1–6}{Three kinds of reason}
\NavRow{1-7}{7–10}{What causes tell us}
\NavRow{1-11}{11–22}{When failure to see leaves doubt}
\NavRow{1-23}{23–30}{What an example shows}
\NavRow{1-31}{31–38}{Why smoke implies fire}
\NavRow{1-39}{39–42}{A thing and its nature}
\NavRow{1-43}{43–51}{What remains to prove}
\NavRow{1-52}{52–58}{A thing and its qualifications}
\NavRow{1-59}{59–67}{What grammatical distinctions show}
\NavRow{1-68}{68–75}{How different things appear alike}
\NavRow{1-76}{76–84}{The object of conceptual thought}
\NavRow{1-85}{85–91}{Proof and everyday usage}
\NavRow{1-92}{92–97}{What words are for}
\NavRow{1-98}{98–112}{Recognizing different things as the same}
\NavRow{1-113}{113–121}{How we learn the word “tree”}
\NavRow{1-122}{122–128}{What even “knowable” rules out}
\NavRow{1-129}{129–136}{How two words name one thing}
\NavRow{1-137}{137–142}{One word for many things}
\NavRow{1-143}{143–149}{Supporting a universal or making it manifest}
\clearpage\renewcommand{\RightName}{Contents\quad I}
\Major{I\enspace Inference for oneself}
\NavTop
\NavChapter{Verses 150–340}{1}
\NavRow{1-150}{150–156}{A familiar universal in new individuals}
\NavRow{1-157}{157–162}{Who counts as a cook}
\NavRow{1-163}{163–174}{How different causes produce one effect}
\NavRow{1-175}{175–180}{Difference and identity}
\NavRow{1-181}{181–185}{The camel and the curds}
\NavRow{1-186}{186}{A thing’s nature as a reason}
\NavRow{1-187}{187–197}{Can we prove that something exists}
\NavRow{1-198}{198–204}{What non-perception establishes}
\NavRow{1-205}{205–212}{What denying a word’s meaning would entail}
\NavRow{1-213}{213–223}{When to rely on scripture}
\NavRow{1-224}{224–237}{Can speech no person made deceive us}
\NavRow{1-238}{238–246}{The order of sounds and words}
\NavRow{1-247}{247–258}{Do we hear a whole sentence}
\NavRow{1-259}{259–268}{Can speech sounds have a fixed order}
\NavRow{1-269}{269–282}{Does fire make wood perish}
\NavRow{1-283}{283–291}{Would an unmade utterance be true}
\NavRow{1-292}{292–300}{What makes a mantra work}
\NavRow{1-301}{301–311}{How we hear sounds in order}
\NavRow{1-312}{312–329}{Who knows what the Veda means}
\NavRow{1-330}{330–340}{Can one truth establish the rest}
\clearpage\renewcommand{\RightName}{Contents\quad II}
\Major{II\enspace Establishing a means of knowledge}
\NavTop
\NavChapter{Verses 1–285}{2}
\NavRow{2-1}{1–6}{What counts as a means of knowledge}
\NavRow{2-7}{7–9}{The Blessed One as a means of knowledge}
\NavRow{2-10}{10–20}{What a shape tells us}
\NavRow{2-21}{21–28}{An unchanging cause}
\NavRow{2-29}{29–33}{What a teacher must know}
\NavRow{2-34}{34–46}{Compassion and practice over many lives}
\NavRow{2-47}{47–59}{Mental cognition and the senses}
\NavRow{2-60}{60–72}{A product and its material cause}
\NavRow{2-73}{73–79}{How the body affects the mind}
\NavRow{2-80}{80–90}{Attachment and rebirth}
\NavRow{2-91}{91–102}{Words for numbers and properties}
\NavRow{2-103}{103–119}{Bodily parts and cognition}
\NavRow{2-120}{120–132}{How far practice can take us}
\NavRow{2-133}{133–146}{The teacher’s inquiry}
\NavRow{2-147}{147–164}{Suffering and the bodily humors}
\NavRow{2-165}{165–177}{Consciousness as a hidden capacity}
\NavRow{2-178}{178–182}{Why suffering must have a cause}
\NavRow{2-183}{183–192}{Craving and birth}
\NavRow{2-193}{193–205}{Why those free of desire stay}
\NavRow{2-206}{206–220}{How the mind can change}
\NavRow{2-221}{221–233}{Giving up attachment}
\NavRow{2-234}{234–246}{What love would wish for}
\NavRow{2-247}{247–252}{The self and the senses}
\NavRow{2-253}{253–261}{How liberation comes about}
\NavRow{2-262}{262–274}{Intention and the senses}
\NavRow{2-275}{275–279}{Austerity and the fruits of action}
\NavRow{2-280}{280–285}{What the Buddha’s protection shows}
\clearpage\renewcommand{\RightName}{Contents\quad III}
\Major{III\enspace Perception}
\NavTop
\NavChapter{Verses 1–300}{3}
\NavRow{3-1}{1–10}{Two means of knowledge}
\NavRow{3-11}{11–18}{Words and their objects}
\NavRow{3-19}{19–24}{Can we grasp a universal alone}
\NavRow{3-25}{25–33}{What a universal depends on}
\NavRow{3-34}{34–40}{Words for things past and future}
\NavRow{3-41}{41–50}{Can two things share one form}
\NavRow{3-51}{51–58}{The three kinds of generality}
\NavRow{3-59}{59–68}{How the sign makes something known}
\NavRow{3-69}{69–75}{When a sign can be trusted}
\NavRow{3-76}{76–84}{Does each means have its own object}
\NavRow{3-85}{85–100}{What proves an absence}
\NavRow{3-101}{101–109}{How we recognize impermanence}
\NavRow{3-110}{110–117}{The meaning of impermanence}
\NavRow{3-118}{118–122}{Recognition of the same particular}
\NavRow{3-123}{123–132}{Perception without conception}
\NavRow{3-133}{133–140}{Seeing and thinking at once}
\NavRow{3-141}{141–148}{How children learn conventions}
\NavRow{3-149}{149–158}{The cloth and the threads}
\NavRow{3-159}{159–164}{Convention and the use of words}
\NavRow{3-165}{165–173}{What a word expresses}
\NavRow{3-174}{174–184}{Seeing without naming}
\NavRow{3-185}{185–193}{Does seeing require memory}
\NavRow{3-194}{194–207}{Seeing many things at once}
\NavRow{3-208}{208–219}{One cognition with many colors}
\NavRow{3-220}{220–230}{Can one color be seen alone}
\NavRow{3-231}{231–238}{Words and what we see}
\NavRow{3-239}{239–248}{What mental perception grasps}
\NavRow{3-249}{249–267}{Awareness of pleasure}
\NavRow{3-268}{268–280}{Could pleasure be outside us}
\NavRow{3-281}{281–287}{What cultivation makes vivid}
\NavRow{3-288}{288–300}{What looks like perception}
\clearpage\renewcommand{\RightName}{Contents\quad III}
\Major{III\enspace Perception}
\NavTop
\NavChapter{Verses 301–539}{3}
\NavRow{3-301}{301–309}{What makes cognition a means of knowledge}
\NavRow{3-310}{310–319}{Which factor is the instrument}
\NavRow{3-320}{320–325}{Awareness of an object}
\NavRow{3-326}{326–332}{How cognition shines}
\NavRow{3-333}{333–341}{Experiencing something external}
\NavRow{3-P1}{P1}{A question from Prajñākaragupta}
\NavRow{3-342}{342–344}{What determines our response}
\NavRow{3-345}{345–352}{Self-awareness as the result}
\NavRow{3-353}{353–362}{An apparent division}
\NavRow{3-363}{363–366}{Fitness for self-awareness}
\NavRow{3-367}{367–377}{How an object imparts its form}
\NavRow{3-378}{378–386}{Remembering an experience}
\NavRow{3-387}{387–391}{The object and its cognition together}
\NavRow{3-392}{392–397}{What smoke tells us about fire}
\NavRow{3-398}{398–406}{Changes in appearance}
\NavRow{3-407}{407–415}{Near and far}
\NavRow{3-416}{416–421}{A cause already gone}
\NavRow{3-422}{422–434}{What memory establishes}
\NavRow{3-435}{435–447}{Experiencing an experience}
\NavRow{3-448}{448–459}{Another person’s pleasure and pain}
\NavRow{3-460}{460–477}{Inferring cognition from a sign}
\NavRow{3-478}{478–483}{Two lamps and a pot}
\NavRow{3-484}{484–493}{Hearing a long vowel}
\NavRow{3-494}{494–501}{A blink of the eye}
\NavRow{3-502}{502–509}{Recognizing the same thing}
\NavRow{3-P2}{P2}{Prajñākaragupta on the two appearances}
\NavRow{3-510}{510–517}{One appearance of blue}
\NavRow{3-518}{518–525}{Turning to another object}
\NavRow{3-526}{526–532}{What makes something an object of cognition}
\NavRow{3-533}{533–539}{One cause and many effects}
\clearpage\renewcommand{\RightName}{Contents\quad IV}
\Major{IV\enspace Inference for others}
\NavTop
\NavChapter{Verses 1–286}{4}
\NavRow{4-1}{1–8}{Whose reason counts as proof}
\NavRow{4-9}{9–14}{What a sign can prove}
\NavRow{4-15}{15–27}{Stating the thesis}
\NavRow{4-28}{28–33}{Four marks of a thesis}
\NavRow{4-34}{34–41}{Having a second}
\NavRow{4-42}{42–52}{Accepting a treatise}
\NavRow{4-53}{53–64}{A rule for every inquiry}
\NavRow{4-65}{65–75}{When two reasons point opposite ways}
\NavRow{4-76}{76–83}{Other readings of “oneself”}
\NavRow{4-84}{84–90}{The limits of a definition}
\NavRow{4-91}{91–108}{What refutes a thesis}
\NavRow{4-109}{109–119}{What a name can mean}
\NavRow{4-120}{120–130}{What can be called “moon”}
\NavRow{4-131}{131–135}{What the ear takes in}
\NavRow{4-136}{136–148}{Refuting a claim about a subject}
\NavRow{4-149}{149–151}{Faults of the thesis}
\NavRow{4-152}{152–163}{Weighing the whole and its parts}
\NavRow{4-164}{164–172}{What counts as a thesis}
\NavRow{4-173}{173–179}{Contradiction between reason and thesis}
\NavRow{4-180}{180–188}{When the subject serves as reason}
\NavRow{4-189}{189–201}{The reason as the subject’s property}
\NavRow{4-202}{202–207}{The tie between a reason and its conclusion}
\NavRow{4-208}{208–217}{Breath as evidence of a self}
\NavRow{4-218}{218–224}{A reason based on absence alone}
\NavRow{4-225}{225–236}{What words affirm and deny}
\NavRow{4-237}{237–247}{Doubt about similar cases}
\NavRow{4-248}{248–259}{How effects differ with their causes}
\NavRow{4-260}{260–269}{What non-perception can prove}
\NavRow{4-270}{270–279}{How we tell cognitions apart}
\NavRow{4-280}{280–285}{The cause of perishing}
\NavRow{4-286}{286}{The fate of the teaching}

\bookmark[dest=guide,level=0]{Reading guide}
\PageHead{guide}{Reading guide}{What smoke tells us}
\Para{Suppose you can see smoke on a hill. You can tell there is fire there, even if you have no view of the flames. Now change the example. You can see the fire. Can you tell that there is smoke?}
\Para{The same two things are at issue. What changes is which of them you take as your \emph{reason}. The smoke you see has to have come from a fire. A fire capable of producing smoke may lack something else it needs to produce it. The two questions take us into different parts of \Go{en1-1}{chapter I}.}
\Subhead{Three ways of giving a reason}
\Para{Dharmakīrti gives his examples in the prose he wrote on the opening rule. Here is how they work in the verses.}
\Para{\textbf{An effect.} If the smoke came from something else, that thing would have to possess the very capacity by which we recognize fire as its cause. At \Go{en1-34}{I.34–38} Dharmakīrti entertains a startling candidate for the job, the head of the god Śakra. Manorathanandin explains the expression as an anthill. Look back to \Go{en1-7}{I.7–8} for what we can say in the other direction about a set of causes.}
\Para{\textbf{A thing’s nature.} Learning that a particular plant is a śiṃśapā tells us that it is a tree. We need nothing further to make it a tree. Compare the color of a piece of cloth. To find out whether the cloth is red we might have to ask how it was dyed. See \Go{en1-2}{I.2} and \Go{en1-31}{I.31–33}.}
\Para{\textbf{Non-perception.} We look for a pot on a well-lit stretch of floor and see none. The crucial question is whether we would have seen the pot if it had been there. A change in the light can change what we are entitled to say. The difference between withholding assent and establishing absence runs from \Go{en1-3}{I.3–6} to \Go{en4-260}{IV.260–279}.}
\Subhead{A question to keep in mind}
\Para{How do we come to know that smoke cannot occur without fire? Each new sighting gives us another case. What lets us speak about all the cases we have yet to see? Follow the exchange from \Go{en1-13}{I.13} through \Go{en1-38}{I.38}. Then read the short argument about milk and water at \Go{en4-253}{IV.253–254}. It tests a premise of the answer. How different can two causes be if they have the same effect?}

\bookmark[dest=routes,level=1]{Reading an exchange}
\PageHead{routes}{Reading guide}{Reading an exchange}
\Para{A single stanza can give an objection, a reply and the start of a new objection. One sentence can also run across several stanzas. In the English, the small ochre numbers show which Sanskrit stanza to turn to. Read across them. Quotation marks distinguish another voice or a wording under discussion. The distribution of voices is an interpretation, sometimes a disputed one.}
\Para{Try \Go{en2-88}{II.88–90}. The issue is how a collection can do what none of its members can do alone. Someone suggests that the members come into contact. But how do they manage to do \emph{that} together? Now someone suggests that it is the contact itself that we see when we look at a mixture of metals. The reply asks how contact could be visible when the atoms in contact are unseen. Contact is first supposed to produce a perception, then to be what we perceive.}
\Subhead{Whom can we trust?}
\Para{For the setting of that debate go back to \Go{en2-1}{II.1}. A \emph{pramāṇa}, a means of knowledge, is first described as a cognition. Within a few verses the same name is applied to the Buddha. Dharmakīrti is explaining the words with which his predecessor Dignāga opens the \emph{Pramāṇasamuccaya}. He asks what made the Buddha someone we can rely on, and in what matters. The joke about the vultures at \Go{en2-33}{II.33} sets a limit to one answer.}
\Para{\Go{en2-34}{Compassion takes practice.} Could that practice continue from one life to another if the mind were wholly dependent on the body? The discussion of the senses and their objects belongs to this argument. At \Go{en2-145}{II.145–146} the Buddha’s protection of others takes the form of teaching. At \Go{en2-280}{II.280–282} Dharmakīrti works back from protection to compassion.}
\Subhead{What do we see?}
\Para{At \Go{en3-57}{III.57–58} two people run toward a gleam, each thinking it a jewel. One gleam comes from a jewel, the other from a lamp. How can this difference matter to a theory of knowledge if both people were mistaken? Compare the opening of \Go{en3-1}{chapter III} with the test at \Go{en2-1}{II.1}.}
\Para{Later, turn from the object to the seeing. If another cognition had to make seeing known, what would make that cognition known? At \Go{en3-327}{III.327–332} the comparison is with light. At \Go{en3-387}{III.387–397} the question is whether we can establish a difference between the blue we see and our awareness of it.}

\bookmark[dest=wheel,level=1]{Nine cases for a reason}
\PageHead{wheel}{Reading guide}{Nine cases for a reason}
\Para{In \Go{en4-1}{chapter IV} we have to convince someone else. What do we want to prove about sound? We may never say it aloud (\Go{en4-21}{IV.21–23}), but the same reason can support one claim and count against another.}
\Para{Suppose we want to prove that sound is impermanent. Set sound aside for a moment. Our \emph{similar cases} are other things known to be impermanent. Our \emph{dissimilar cases} are things taken to be permanent. Ask where the proposed reason occurs. Read down the left to choose a row, then across the top to choose a column. “Some” means some but not all.}
\vskip 12pt
{\setlength{\tabcolsep}{6pt}\renewcommand{\arraystretch}{1.35}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
& \multicolumn{3}{c}{\textbf{Dissimilar cases}}\\
\cmidrule(l){2-4}
\textbf{Similar cases} & All & None & Some\\
\midrule
All & 1\enspace Open & \textbf{2\enspace Proves} & 3\enspace Open\\
None & 4\enspace Opposite & 5\enspace Open & 6\enspace Opposite\\
Some & 7\enspace Open & \textbf{8\enspace Proves} & 9\enspace Open\\
\bottomrule
\end{tabular*}\par}
\vskip 6pt
{\fontsize{9.7}{13.5}\selectfont\color{Dim}
The nine cases of Dignāga’s wheel of reasons. Read with \Go{en4-189}{IV.189}, \Go{en4-195}{IV.195–201} and Manorathanandin on those verses. Compare \Go{refIw}{Iwata}, pp. 225–230 and 239–243. “Open” means the reason is inconclusive. The reason must also hold of the subject.\par}
\Subhead{Why the two successful cases differ}
\Para{In the examples, everything impermanent is produced. Only some impermanent things are produced \emph{by effort}. A pot is, a flash of lightning isn’t. Neither property belongs to anything permanent. So being produced gives case 2 and arising from effort gives case 8. Now try to prove that sound is permanent. The two classes of cases change places. The very same reasons now give cases 4 and 6. Each establishes the opposite. For the difference between producing a sound and making it heard see \Go{en4-201}{IV.201}.}
\Para{In case 5, try audibility. Apart from sound, we have no audible instance on either side. Does failing to find an instance in dissimilar cases establish exclusion (\Go{en4-206}{IV.206–207})? At \Go{en4-218}{IV.218–220} much turns on a single word. What would it take to show that audibility is absent from the dissimilar cases \emph{alone}? Compare \Go{en4-190}{IV.190–194}, where the place of a restrictive particle changes what a sentence rules out.}
\clearpage\pagestyle{sanskrit}
\bookmark[dest=partsa0,level=0]{\unichar{2360}\unichar{2306}\unichar{2360}\unichar{2381}\unichar{2325}\unichar{2371}\unichar{2340}\unichar{2350}\unichar{2381}}%
\SaChapter{0}{आदिश्लोकौ}{मङ्गलाचरणम्}
\bookmark[dest=sao1,level=1]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}}%
\SaBlock{\SaNum{o1}{१}{1}%
\SaPair{विधूतकल्पनाजालगम्भीरोदारमूर्तये ।}{vidhūtakalpanājālagambhīrodāramūrtaye}%
\SaPair{नमः समन्तभद्राय समन्तस्फरणत्विषे ॥}{namaḥ samantabhadrāya samantaspharaṇatviṣe}}
\SaBlock{\SaNum{o2}{२}{1}%
\SaPair{प्रायः प्राकृतसक्तिरप्रतिबलप्रज्ञो जनः केवलं}{prāyaḥ prākṛtasaktir apratibalaprajño janaḥ kevalaṃ}%
\SaPair{नानर्थ्येव सुभाषितैः परिगतो विद्वेष्ट्यपीर्ष्यामलैः ।}{nānarthy eva subhāṣitaiḥ parigato vidveṣṭy apīrṣyāmalaiḥ}%
\SaPair{तेनायं न परोपकार इति नश्चिन्तापि चेतश्चिरं}{tenāyaṃ na paropakāra iti naś cintāpi cetaś ciraṃ}%
\SaPair{सूक्ताभ्यासविवर्धितव्यसनमित्यत्रानुबद्धस्पृहम् ॥}{sūktābhyāsavivardhitavyasanam ity atrānubaddhaspṛham}}

\bookmark[dest=partsa1,level=1]{\unichar{2346}\unichar{2381}\unichar{2352}\unichar{2341}\unichar{2350}\unichar{2307} \unichar{2346}\unichar{2352}\unichar{2367}\unichar{2330}\unichar{2381}\unichar{2331}\unichar{2375}\unichar{2342}\unichar{2307}   \unichar{2360}\unichar{2381}\unichar{2357}\unichar{2366}\unichar{2352}\unichar{2381}\unichar{2341}\unichar{2366}\unichar{2344}\unichar{2369}\unichar{2350}\unichar{2366}\unichar{2344}\unichar{2350}\unichar{2381}}%
\SaChapter{1}{प्रथमः परिच्छेदः}{स्वार्थानुमानम्}
\bookmark[dest=sa1-1,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}}%
\SaBlock{\SaNum{1-1}{१}{1}%
\SaPair{पक्षधर्मस्तदंशेन व्याप्तो हेतुस्त्रिधैव सः ।}{pakṣadharmas tadaṃśena vyāpto hetus tridhaiva saḥ}%
\SaPair{अविनाभावनियमाद्धेत्वाभासास्ततोऽपरे ॥}{avinābhāvaniyamād dhetvābhāsās tato 'pare}}
\SaBlock{\SaNum{1-2}{२}{1}%
\SaPair{कार्यं स्वभावैर्यावद्भिरविनाभावि कारणे ।}{kāryaṃ svabhāvair yāvadbhir avinābhāvi kāraṇe}%
\SaPair{हेतुः स्वभावे भावोऽपि भावमात्रानुरोधिनि ॥}{hetuḥ svabhāve bhāvo 'pi bhāvamātrānurodhini}}
\SaBlock{\SaNum{1-3}{३}{1}%
\SaPair{अप्रवृत्तिः प्रमाणानामप्रवृत्तिफलासति ।}{apravṛttiḥ pramāṇānām apravṛttiphalāsati}%
\SaPair{असज्ज्ञानफला काचिद्धेतुभेदव्यपेक्षया ॥}{asajjñānaphalā kācid dhetubhedavyapekṣayā}}
\SaBlock{\SaNum{1-4}{४}{1}%
\SaPair{विरुद्धकार्ययोः सिद्धिरसिद्धिर्हेतुभावयोः ।}{viruddhakāryayoḥ siddhir asiddhir hetubhāvayoḥ}%
\SaPair{दृश्यात्मनोरभावार्थानुपलब्धिश्चतुर्विधा ॥}{dṛśyātmanor abhāvārthānupalabdhiś caturvidhā}}
\SaBlock{\SaNum{1-5}{५}{1}%
\SaPair{तद्विरुद्धनिमित्तस्य योपलब्धिः प्रयुज्यते ।}{tadviruddhanimittasya yopalabdhiḥ prayujyate}%
\SaPair{निमित्तयोर्विरुद्धत्वाभावे सा व्यभिचारिणी ॥}{nimittayor viruddhatvābhāve sā vyabhicāriṇī}}
\SaBlock{\SaNum{1-6}{६}{1}%
\SaPair{इष्टं विरुद्धकार्येऽपि देशकालाद्यपेक्षणम् ।}{iṣṭaṃ viruddhakārye 'pi deśakālādyapekṣaṇam}%
\SaPair{अन्यथा व्यभिचारि स्याद्भस्मेवाशीतसाधने ॥}{anyathā vyabhicāri syād bhasmevāśītasādhane}}
\bookmark[dest=sa1-7,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2413}}%
\SaBlock{\SaNum{1-7}{७}{1}%
\SaPair{हेतुना यः समग्रेण कार्योत्पादोऽनुमीयते ।}{hetunā yaḥ samagreṇa kāryotpādo 'numīyate}%
\SaPair{अर्थान्तरानपेक्षत्वात्स स्वभावोऽनुवर्णितः ॥}{arthāntarānapekṣatvāt sa svabhāvo 'nuvarṇitaḥ}}
\SaBlock{\SaNum{1-8}{८}{1}%
\SaPair{सामग्रीफलशक्तीनां परिणामानुबन्धिनि ।}{sāmagrīphalaśaktīnāṃ pariṇāmānubandhini}%
\SaPair{अनैकान्तिकता कार्ये प्रतिबन्धस्य सम्भवात् ॥}{anaikāntikatā kārye pratibandhasya sambhavāt}}
\SaBlock{\SaNum{1-9}{९}{1}%
\SaPair{एकसामग्र्यधीनस्य रूपादे रसतो गतिः ।}{ekasāmagryadhīnasya rūpāde rasato gatiḥ}%
\SaPair{हेतुधर्मानुमानेन धूमेन्धनविकारवत् ॥}{hetudharmānumānena dhūmendhanavikāravat}}
\SaBlock{\SaNum{1-10}{१०}{1}%
\SaPair{शक्तिप्रवृत्त्या न विना रसः सैवान्यकारणम् ।}{śaktipravṛttyā na vinā rasaḥ saivānyakāraṇam}%
\SaPair{इत्यतीतैककालानां गतिस्तत्कार्यलिङ्गजा ॥}{ity atītaikakālānāṃ gatis tat kāryaliṅgajā}}
\bookmark[dest=sa1-11,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2407}}%
\SaBlock{\SaNum{1-11}{११}{1}%
\SaPair{हेतुना त्वसमग्रेण यत्कार्यमनुमीयते ।}{hetunā tv asamagreṇa yat kāryam anumīyate}%
\SaPair{शेषवत्तदसामर्थ्याद्देहाद्रागानुमानवत् ॥}{śeṣavat tad asāmarthyād dehād rāgānumānavat}}
\SaBlock{\SaNum{1-12}{१२}{1}%
\SaPair{विपक्षेऽदृष्टिमात्रेण कार्यसामान्यदर्शनात् ।}{vipakṣe 'dṛṣṭimātreṇa kāryasāmānyadarśanāt}%
\SaPair{हेतुज्ञानं प्रमाणाभं वचनाद्रागितादिवत् ॥}{hetujñānaṃ pramāṇābhaṃ vacanād rāgitādivat}}
\SaBlock{\SaNum{1-13}{१३}{1}%
\SaPair{न चादर्शनमात्रेण विपक्षेऽव्यभिचारिता ।}{na cādarśanamātreṇa vipakṣe 'vyabhicāritā}%
\SaPair{सम्भाव्यव्यभिचारत्वात्स्थालीतण्डुलपाकवत् ॥}{sambhāvyavyabhicāratvāt sthālītaṇḍulapākavat}}
\SaBlock{\SaNum{1-14}{१४}{1}%
\SaPair{यस्यादर्शनमात्रेण व्यतिरेकः प्रदर्श्यते ।}{yasyādarśanamātreṇa vyatirekaḥ pradarśyate}%
\SaPair{तस्य संशयहेतुत्वाच्छेषवत्तदुदाहृतम् ॥}{tasya saṃśayahetutvāc cheṣavat tad udāhṛtam}}
\SaBlock{\SaNum{1-15}{१५}{1}%
\SaPair{हेतोस्त्रिष्वपि रूपेषु निश्चयस्तेन वर्णितः ।}{hetos triṣv api rūpeṣu niścayas tena varṇitaḥ}%
\SaPair{असिद्धविपरीतार्थव्यभिचारिविपक्षतः ॥}{asiddhaviparītārthavyabhicārivipakṣataḥ}}
\SaBlock{\SaNum{1-16}{१६}{0}%
\SaPair{व्यभिचारिविपक्षेण वैधर्म्यवचनं च यत् ।}{vyabhicārivipakṣeṇa vaidharmyavacanaṃ ca yat}%
\SaPair{यद्यदृष्टिफलं तच्च तदनुक्तेऽपि गम्यते ॥}{yady adṛṣṭiphalaṃ tac ca tad anukte 'pi gamyate}}
\SaBlock{\SaNum{1-17}{१७}{1}%
\SaPair{न च नास्तीति वचनात्तन्नास्त्येव यथा यदि ।}{na ca nāstīti vacanāt tan nāsty eva yathā yadi}%
\SaPair{नास्ति स ख्याप्यते न्यायस्तदा नास्तीति गम्यते ॥}{nāsti sa khyāpyate nyāyas tadā nāstīti gamyate}}
\SaBlock{\SaNum{1-18}{१८}{1}%
\SaPair{यद्यदृष्ट्या निवृत्तिः स्याच्छेषवद्व्यभिचारि किम् ।}{yady adṛṣṭyā nivṛttiḥ syāc cheṣavad vyabhicāri kim}%
\SaPair{व्यतिरेक्यपि हेतुः स्यान्न वाच्यासिद्धियोजना ॥}{vyatireky api hetuḥ syān na vācyāsiddhiyojanā}}
\SaBlock{\SaNum{1-19}{१९}{1}%
\SaPair{विशेषस्य व्यवच्छेदहेतुता स्याददर्शनात् ।}{viśeṣasya vyavacchedahetutā syād adarśanāt}%
\SaPair{प्रमाणान्तरबाधा चेन्नेदानीं नास्तितादृशः ॥}{pramāṇāntarabādhā cen nedānīṃ nāstitādṛśaḥ}}
\SaBlock{\SaNum{1-20}{२०}{1}%
\SaPair{तथान्यत्रापि सम्भाव्यं प्रमाणान्तरबाधनम् ।}{tathānyatrāpi sambhāvyaṃ pramāṇāntarabādhanam}%
\SaPair{दृष्टायुक्तिरदृष्टेश्च स्यात्स्पर्शस्याविरोधिनी ॥}{dṛṣṭāyuktir adṛṣṭeś ca syāt sparśasyāvirodhinī}}
\SaBlock{\SaNum{1-21}{२१}{1}%
\SaPair{देशादिभेदाद्दृश्यन्ते भिन्ना द्रव्येषु शक्तयः ।}{deśādibhedād dṛśyante bhinnā dravyeṣu śaktayaḥ}%
\SaPair{तत्रैकदृष्ट्या नान्यत्र युक्तस्तद्भावनिश्चयः ॥}{tatraikadṛṣṭyā nānyatra yuktas tadbhāvaniścayaḥ}}
\SaBlock{\SaNum{1-22}{२२}{1}%
\SaPair{आत्ममृच्चेतनादीनां योऽभावस्याप्रसाधकः ।}{ātmamṛccetanādīnāṃ yo 'bhāvasyāprasādhakaḥ}%
\SaPair{स एवानुपलम्भः किं हेत्वभावस्य साधकः ॥}{sa evānupalambhaḥ kiṃ hetvabhāvasya sādhakaḥ}}
\bookmark[dest=sa1-23,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2409}}%
\SaBlock{\SaNum{1-23}{२३}{1}%
\SaPair{तस्मात्तन्मात्रसम्बन्धः स्वभावो भावमेव वा ।}{tasmāt tanmātrasambandhaḥ svabhāvo bhāvam eva vā}%
\SaPair{निवर्तयेत्कारणं वा कार्यमव्यभिचारतः ॥}{nivartayet kāraṇaṃ vā kāryam avyabhicārataḥ}}
\SaBlock{\SaNum{1-24}{२४}{1}%
\SaPair{अन्यथैकनिवृत्त्यान्यविनिवृत्तिः कथं भवेत् ।}{anyathaikanivṛttyānyavinivṛttiḥ kathaṃ bhavet}%
\SaPair{नाश्ववानिति मर्त्येन न भाव्यं गोमतापि किम् ॥}{nāśvavān iti martyena na bhāvyaṃ gomatāpi kim}}
\SaBlock{\SaNum{1-25}{२५}{0}%
\SaPair{संनिधानात्तथैकस्य कथमन्यस्य संनिधिः ।}{saṃnidhānāt tathaikasya katham anyasya saṃnidhiḥ}%
\SaPair{गोमानित्येव मर्त्येन भाव्यमश्ववतापि किम् ॥}{gomān ity eva martyena bhāvyam aśvavatāpi kim}}
\SaBlock{\SaNum{1-26}{२६}{1}%
\SaPair{तस्माद्वैधर्म्यदृष्टान्ते नेष्टोऽवश्यमिहाश्रयः ।}{tasmād vaidharmyadṛṣṭānte neṣṭo 'vaśyam ihāśrayaḥ}%
\SaPair{तदभावे च तन्नेति वचनादपि तद्गतेः ॥}{tadabhāve ca tan neti vacanād api tadgateḥ}}
\SaBlock{\SaNum{1-27}{२७}{0}%
\SaPair{तद्भावहेतुभावौ हि दृष्टान्ते तदवेदिनः ।}{tadbhāvahetubhāvau hi dṛṣṭānte tadavedinaḥ}%
\SaPair{ख्याप्येते विदुषां वाच्यो हेतुरेव हि केवलः ॥}{khyāpyete viduṣāṃ vācyo hetur eva hi kevalaḥ}}
\SaBlock{\SaNum{1-28}{२८}{1}%
\SaPair{तेनैव ज्ञातसम्बन्धे द्वयोरन्यतरोक्तितः ।}{tenaiva jñātasambandhe dvayor anyataroktitaḥ}%
\SaPair{अर्थापत्त्या द्वितीयेऽपि स्मृतिः समुपजायते ॥}{arthāpattyā dvitīye 'pi smṛtiḥ samupajāyate}}
\SaBlock{\SaNum{1-29}{२९}{1}%
\SaPair{हेतुस्वभावाभावोऽतः प्रतिषेधे च कस्यचित् ।}{hetusvabhāvābhāvo 'taḥ pratiṣedhe ca kasyacit}%
\SaPair{हेतुर्युक्तोपलम्भस्य तस्य चानुपलम्भनम् ॥}{hetur yuktopalambhasya tasya cānupalambhanam}}
\SaBlock{\SaNum{1-30}{३०}{1}%
\SaPair{इतीयं त्रिविधोक्ताप्यनुपलब्धिरनेकधा ।}{itīyaṃ trividhoktāpy anupalabdhir anekadhā}%
\SaPair{तत्तद्विरुद्धाद्यगतिगतिभेदप्रयोगतः ॥}{tattadviruddhādyagatigatibhedaprayogataḥ}}
\bookmark[dest=sa1-31,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2407}}%
\SaBlock{\SaNum{1-31}{३१}{1}%
\SaPair{कार्यकारणभावाद्वा स्वभावाद्वा नियामकात् ।}{kāryakāraṇabhāvād vā svabhāvād vā niyāmakāt}%
\SaPair{अविनाभावनियमोऽदर्शनान्न न दर्शनात् ॥}{avinābhāvaniyamo 'darśanān na na darśanāt}}
\SaBlock{\SaNum{1-32}{३२}{1}%
\SaPair{अवश्यंभावनियमः कः परस्यान्यथा परैः ।}{avaśyaṃbhāvaniyamaḥ kaḥ parasyānyathā paraiḥ}%
\SaPair{अर्थान्तरनिमित्ते वा धर्मे वाससि रागवत् ॥}{arthāntaranimitte vā dharme vāsasi rāgavat}}
\SaBlock{\SaNum{1-33}{३३}{1}%
\SaPair{अर्थान्तरनिमित्तो हि धर्मः स्यादन्य एव सः ।}{arthāntaranimitto hi dharmaḥ syād anya eva saḥ}%
\SaPair{पश्चाद्भावान्न हेतुत्वं फलेऽप्येकान्तता कुतः ॥}{paścād bhāvān na hetutvaṃ phale 'py ekāntatā kutaḥ}}
\SaBlock{\SaNum{1-34}{३४}{1}%
\SaPair{कार्यं धूमो हुतभुजः कार्यधर्मानुवृत्तितः ।}{kāryaṃ dhūmo hutabhujaḥ kāryadharmānuvṛttitaḥ}%
\SaPair{स भवंस्तदभावे तु हेतुमत्तां विलङ्घयेत् ॥}{sa bhavaṃs tadabhāve tu hetumattāṃ vilaṅghayet}}
\SaBlock{\SaNum{1-35}{३५}{1}%
\SaPair{नित्यं सत्त्वमसत्त्वं वाऽहेतोरन्यानपेक्षणात् ।}{nityaṃ sattvam asattvaṃ vā 'hetor anyānapekṣaṇāt}%
\SaPair{अपेक्षातो हि भावानां कादाचित्कत्वसम्भवः ॥}{apekṣāto hi bhāvānāṃ kādācitkatvasambhavaḥ}}
\SaBlock{\SaNum{1-36}{३६}{1}%
\SaPair{अग्निस्वभावः शक्रस्य मूर्द्धा यद्यग्निरेव सः ।}{agnisvabhāvaḥ śakrasya mūrddhā yady agnir eva saḥ}%
\SaPair{अथानग्निस्वभावोऽसौ धूमस्तत्र कथं भवेत् ॥}{athānagnisvabhāvo 'sau dhūmas tatra kathaṃ bhavet}}
\SaBlock{\SaNum{1-37}{३७}{0}%
\SaPair{धूमहेतुस्वभावो हि वह्निस्तच्छक्तिभेदवान् ।}{dhūmahetusvabhāvo hi vahnis tacchaktibhedavān}%
\SaPair{अधूमहेतोर्धूमस्य भावे स स्यादहेतुकः ॥}{adhūmahetor dhūmasya bhāve sa syād ahetukaḥ}}
\SaBlock{\SaNum{1-38}{३८}{1}%
\SaPair{अन्वयव्यतिरेकाद्यो यस्य दृष्टोऽनुवर्तकः ।}{anvayavyatirekād yo yasya dṛṣṭo 'nuvartakaḥ}%
\SaPair{स्वभावस्तस्य तद्धेतुरतो भिन्नान्न सम्भवः ॥}{svabhāvas tasya taddhetur ato bhinnān na sambhavaḥ}}
\bookmark[dest=sa1-39,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2415}}%
\SaBlock{\SaNum{1-39}{३९}{1}%
\SaPair{स्वभावेऽप्यविनाभावो भावमात्रानुरोधिनि ।}{svabhāve 'py avinābhāvo bhāvamātrānurodhini}%
\SaPair{तदभावे स्वयं भावस्याभावः स्यादभेदतः ॥}{tadabhāve svayaṃ bhāvasyābhāvaḥ syād abhedataḥ}}
\SaBlock{\SaNum{1-40}{४०}{1}%
\SaPair{सर्वे भावाः स्वभावेन स्वस्वभावव्यवस्थितेः ।}{sarve bhāvāḥ svabhāvena svasvabhāvavyavasthiteḥ}%
\SaPair{स्वभावपरभावाभ्यां यस्माद्व्यावृत्तिभागिनः ॥}{svabhāvaparabhāvābhyāṃ yasmād vyāvṛttibhāginaḥ}}
\SaBlock{\SaNum{1-41}{४१}{1}%
\SaPair{तस्माद्यतो यतोऽर्थानां व्यावृत्तिस्तन्निबन्धनाः ।}{tasmād yato yato 'rthānāṃ vyāvṛttis tannibandhanāḥ}%
\SaPair{जातिभेदाः प्रकल्प्यन्ते तद्विशेषावगाहिनः ॥}{jātibhedāḥ prakalpyante tadviśeṣāvagāhinaḥ}}
\SaBlock{\SaNum{1-42}{४२}{1}%
\SaPair{तस्माद्यो येन धर्मेण विशेषः सम्प्रतीयते ।}{tasmād yo yena dharmeṇa viśeṣaḥ sampratīyate}%
\SaPair{न स शक्यस्ततोऽन्येन तेन भिन्ना व्यवस्थितिः ॥}{na sa śakyas tato 'nyena tena bhinnā vyavasthitiḥ}}
\bookmark[dest=sa1-43,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2409}}%
\SaBlock{\SaNum{1-43}{४३}{0}%
\SaPair{एकस्यार्थस्वभावस्य प्रत्यक्षस्य सतः स्वयम् ।}{ekasyārthasvabhāvasya pratyakṣasya sataḥ svayam}%
\SaPair{कोऽन्यो न दृष्टो भागः स्याद्यः प्रमाणैः परीक्ष्यते ॥}{ko 'nyo na dṛṣṭo bhāgaḥ syād yaḥ pramāṇaiḥ parīkṣyate}}
\SaBlock{\SaNum{1-44}{४४}{1}%
\SaPair{नो चेद्भ्रान्तिनिमित्तेन संयोज्येत गुणान्तरम् ।}{no ced bhrāntinimittena saṃyojyeta guṇāntaram}%
\SaPair{शुक्तौ वा रजताकारो रूपसाधर्म्यदर्शनात् ॥}{śuktau vā rajatākāro rūpasādharmyadarśanāt}}
\SaBlock{\SaNum{1-45}{४५}{0}%
\SaPair{तस्माद्दृष्टस्य भावस्य दृष्ट एवाखिलो गुणः ।}{tasmād dṛṣṭasya bhāvasya dṛṣṭa evākhilo guṇaḥ}%
\SaPair{भ्रान्तेर्निश्चीयते नेति साधनं सम्प्रवर्तते ॥}{bhrānter niścīyate neti sādhanaṃ sampravartate}}
\SaBlock{\SaNum{1-46}{४६}{1}%
\SaPair{वस्तुग्रहेऽनुमानाच्च धर्मस्यैकस्य निश्चये ।}{vastugrahe 'numānāc ca dharmasyaikasya niścaye}%
\SaPair{सर्वधर्मग्रहोऽपोहे नायं दोषः प्रसज्यते ॥}{sarvadharmagraho 'pohe nāyaṃ doṣaḥ prasajyate}}
\SaBlock{\SaNum{1-47}{४७}{1}%
\SaPair{तस्मादपोहविषयमिति लिङ्गं प्रकीर्तितम् ।}{tasmād apohaviṣayam iti liṅgaṃ prakīrtitam}%
\SaPair{अन्यथा धर्मिणः सिद्धावसिद्धं किमतः परम् ॥}{anyathā dharmiṇaḥ siddhāv asiddhaṃ kim ataḥ param}}
\SaBlock{\SaNum{1-48}{४८}{1}%
\SaPair{क्वचिद्दृष्टेऽपि यज्ज्ञानं सामान्यार्थं विकल्पकम् ।}{kvacid dṛṣṭe 'pi yaj jñānaṃ sāmānyārthaṃ vikalpakam}%
\SaPair{असमारोपितान्यांशे तन्मात्रापोहगोचरम् ॥}{asamāropitānyāṃśe tanmātrāpohagocaram}}
\SaBlock{\SaNum{1-49}{४९}{0}%
\SaPair{निश्चयारोपमनसोर्बाध्यबाधकभावतः ।}{niścayāropamanasor bādhyabādhakabhāvataḥ}%
\SaPair{समारोपविवेकेऽस्य प्रवृत्तिरिति गम्यते ॥}{samāropaviveke 'sya pravṛttir iti gamyate}}
\SaBlock{\SaNum{1-50}{५०}{1}%
\SaPair{यावन्तोऽंशसमारोपास्तन्निरासे विनिश्चयाः ।}{yāvanto 'ṃśasamāropās tannirāse viniścayāḥ}%
\SaPair{तावन्त एव शब्दाश्च तेन ते भिन्नगोचराः ॥}{tāvanta eva śabdāś ca tena te bhinnagocarāḥ}}
\SaBlock{\SaNum{1-51}{५१}{1}%
\SaPair{अन्यथैकेन शब्देन व्याप्त एकत्र वस्तुनि ।}{anyathaikena śabdena vyāpta ekatra vastuni}%
\SaPair{बुद्ध्या वा नान्यविषय इति पर्यायता भवेत् ॥}{buddhyā vā nānyaviṣaya iti paryāyatā bhavet}}
\bookmark[dest=sa1-52,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2408}}%
\SaBlock{\SaNum{1-52}{५२}{1}%
\SaPair{यस्यापि नानोपाधेर्धीर्ग्राहिकार्थस्य भेदिनः ।}{yasyāpi nānopādher dhīr grāhikārthasya bhedinaḥ}%
\SaPair{नानोपाध्युपकाराङ्गशक्त्यभिन्नात्मनो ग्रहे ॥}{nānopādhyupakārāṅgaśaktyabhinnātmano grahe}}
\SaBlock{\SaNum{1-53}{५३}{1}%
\SaPair{सर्वात्मनोपकार्यस्य को भेदः स्यादनिश्चितः ।}{sarvātmanopakāryasya ko bhedaḥ syād aniścitaḥ}%
\SaPair{तयोरात्मनि सम्बन्धादेकज्ञाने द्वयग्रहः ॥}{tayor ātmani sambandhād ekajñāne dvayagrahaḥ}}
\SaBlock{\SaNum{1-54}{५४}{0}%
\SaPair{धर्मोपकारशक्तीनां भेदे तास्तस्य किं यदि ।}{dharmopakāraśaktīnāṃ bhede tās tasya kiṃ yadi}%
\SaPair{नोपकारस्ततस्तासां तथा स्यादनवस्थितिः ॥}{nopakāras tatas tāsāṃ tathā syād anavasthitiḥ}}
\SaBlock{\SaNum{1-55}{५५}{1}%
\SaPair{एकोपकारके ग्राह्ये नोपकारास्ततोऽपरे ।}{ekopakārake grāhye nopakārās tato 'pare}%
\SaPair{दृष्टे तस्मिन्नदृष्टा ये तद्ग्रहे सकलग्रहः ॥}{dṛṣṭe tasminn adṛṣṭā ye tadgrahe sakalagrahaḥ}}
\SaBlock{\SaNum{1-56}{५६}{1}%
\SaPair{यदि भ्रान्तिनिवृत्त्यर्थं गृहीतेऽप्यन्यदिष्यते ।}{yadi bhrāntinivṛttyarthaṃ gṛhīte 'py anyad iṣyate}%
\SaPair{तद्व्यवच्छेदविषयं सिद्धं तद्वत्ततोऽपरम् ॥}{tad vyavacchedaviṣayaṃ siddhaṃ tadvat tato 'param}}
\SaBlock{\SaNum{1-57}{५७}{1}%
\SaPair{असमारोपविषये वृत्तेरपि च निश्चयैः ।}{asamāropaviṣaye vṛtter api ca niścayaiḥ}%
\SaPair{यन्न निश्चीयते रूपं तत्तेषां विषयः कथम् ॥}{yan na niścīyate rūpaṃ tat teṣāṃ viṣayaḥ katham}}
\SaBlock{\SaNum{1-58}{५८}{1}%
\SaPair{प्रत्यक्षेण गृहीतेऽपि विशेषेऽंशविवर्जिते ।}{pratyakṣeṇa gṛhīte 'pi viśeṣe 'ṃśavivarjite}%
\SaPair{यद्विशेषावसायेऽस्ति प्रत्ययः स प्रतीयते ॥}{yadviśeṣāvasāye 'sti pratyayaḥ sa pratīyate}}
\bookmark[dest=sa1-59,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2415}}%
\SaBlock{\SaNum{1-59}{५९}{1}%
\SaPair{तत्रापि चान्यव्यावृत्तिरन्यव्यावृत्त इत्यपि ।}{tatrāpi cānyavyāvṛttir anyavyāvṛtta ity api}%
\SaPair{शब्दाश्च निश्चयाश्चैव संकेतमनुरुन्धते ॥}{śabdāś ca niścayāś caiva saṃketam anurundhate}}
\SaBlock{\SaNum{1-60}{६०}{1}%
\SaPair{द्वयोरेकाभिधानेऽपि विभक्तिर्व्यतिरेकिणी ।}{dvayor ekābhidhāne 'pi vibhaktir vyatirekiṇī}%
\SaPair{भिन्नमर्थमिवान्वेति वाच्ये लेशविशेषतः ॥}{bhinnam artham ivānveti vācye leśaviśeṣataḥ}}
\SaBlock{\SaNum{1-61}{६१}{1}%
\SaPair{भेदान्तरप्रतिक्षेपाप्रतिक्षेपौ तयोर्द्वयोः ।}{bhedāntarapratikṣepāpratikṣepau tayor dvayoḥ}%
\SaPair{संकेतभेदस्य पदं ज्ञातृवाञ्छानुरोधिनः ॥}{saṃketabhedasya padaṃ jñātṛvāñchānurodhinaḥ}}
\SaBlock{\SaNum{1-62}{६२}{1}%
\SaPair{भेदोऽयमेव सर्वत्र द्रव्यभावाभिधायिनोः ।}{bhedo 'yam eva sarvatra dravyabhāvābhidhāyinoḥ}%
\SaPair{शब्दयोर्न तयोर्वाच्ये विशेषस्तेन कश्चन ॥}{śabdayor na tayor vācye viśeṣas tena kaścana}}
\SaBlock{\SaNum{1-63}{६३}{1}%
\SaPair{जिज्ञापयिषुरर्थं तं तद्धितेन कृतापि वा ।}{jijñāpayiṣur arthaṃ taṃ taddhitena kṛtāpi vā}%
\SaPair{अन्येन वा यदि ब्रूयाद्भेदो नास्ति ततोऽपरः ॥}{anyena vā yadi brūyād bhedo nāsti tato 'paraḥ}}
\SaBlock{\SaNum{1-64}{६४}{1}%
\SaPair{तेनान्यापोहविषये तद्वत्पक्षोपवर्णनम् ।}{tenānyāpohaviṣaye tadvatpakṣopavarṇanam}%
\SaPair{प्रत्याख्यातं पृथक्त्वे हि स्याद्दोषो जातितद्वतोः ॥}{pratyākhyātaṃ pṛthaktve hi syād doṣo jātitadvatoḥ}}
\SaBlock{\SaNum{1-65}{६५}{0}%
\SaPair{येषां वस्तुवशा वाचो न विवक्षापराश्रयाः ।}{yeṣāṃ vastuvaśā vāco na vivakṣāparāśrayāḥ}%
\SaPair{षष्ठीवचनभेदादिचोद्यं तान्प्रति युक्तिमत् ॥}{ṣaṣṭhīvacanabhedādicodyaṃ tān prati yuktimat}}
\SaBlock{\SaNum{1-66}{६६}{0}%
\SaPair{यद्यथा वाचकत्वेन वक्तृभिर्विनियम्यते ।}{yad yathā vācakatvena vaktṛbhir viniyamyate}%
\SaPair{अनपेक्षितबाह्यार्थं तत्तथा वाचकं वचः ॥}{anapekṣitabāhyārthaṃ tat tathā vācakaṃ vacaḥ}}
\SaBlock{\SaNum{1-67}{६७}{1}%
\SaPair{दाराः षण्णगरीत्यादौ भेदाभेदव्यवस्थितेः ।}{dārāḥ ṣaṇṇagarītyādau bhedābhedavyavasthiteḥ}%
\SaPair{खस्य स्वभावः खत्वं चेत्यत्र वा किं निबन्धनम् ॥}{khasya svabhāvaḥ khatvaṃ cety atra vā kiṃ nibandhanam}}
\bookmark[dest=sa1-68,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2412}\unichar{2414}}%
\SaBlock{\SaNum{1-68}{६८}{1}%
\SaPair{पररूपं स्वरूपेण यया संव्रियते धिया ।}{pararūpaṃ svarūpeṇa yayā saṃvriyate dhiyā}%
\SaPair{एकार्थप्रतिभासिन्या भावानाश्रित्य भेदिनः ॥}{ekārthapratibhāsinyā bhāvān āśritya bhedinaḥ}}
\SaBlock{\SaNum{1-69}{६९}{1}%
\SaPair{तया संवृतनानात्वाः संवृत्या भेदिनः स्वयम् ।}{tayā saṃvṛtanānātvāḥ saṃvṛtyā bhedinaḥ svayam}%
\SaPair{अभेदिन इवाभान्ति भावा रूपेण केनचित् ॥}{abhedina ivābhānti bhāvā rūpeṇa kenacit}}
\SaBlock{\SaNum{1-70}{७०}{0}%
\SaPair{तस्या अभिप्रायवशात्सामान्यं सत्प्रकीर्तितम् ।}{tasyā abhiprāyavaśāt sāmānyaṃ sat prakīrtitam}%
\SaPair{तदसत्परमार्थेन यथा संकल्पितं तया ॥}{tad asat paramārthena yathā saṃkalpitaṃ tayā}}
\SaBlock{\SaNum{1-71}{७१}{1}%
\SaPair{व्यक्तयो नानुयन्त्यन्यदनुयायि न भासते ।}{vyaktayo nānuyanty anyad anuyāyi na bhāsate}%
\SaPair{ज्ञानादव्यतिरिक्तं च कथमर्थान्तरं व्रजेत् ॥}{jñānād avyatiriktaṃ ca katham arthāntaraṃ vrajet}}
\SaBlock{\SaNum{1-72}{७२}{0}%
\SaPair{तस्मान्मिथ्याविकल्पोऽयमर्थेष्वेकात्मताग्रहः ।}{tasmān mithyāvikalpo 'yam artheṣv ekātmatāgrahaḥ}%
\SaPair{इतरेतरभेदोऽस्य बीजं संज्ञा यदर्थिका ॥}{itaretarabhedo 'sya bījaṃ saṃjñā yadarthikā}}
\SaBlock{\SaNum{1-73}{७३}{1}%
\SaPair{एकप्रत्यवमर्शार्थज्ञानाद्येकार्थसाधने ।}{ekapratyavamarśārthajñānādyekārthasādhane}%
\SaPair{भेदेऽपि नियताः केचित्स्वभावेनेन्द्रियादिवत् ॥}{bhede 'pi niyatāḥ kecit svabhāvenendriyādivat}}
\SaBlock{\SaNum{1-74}{७४}{0}%
\SaPair{ज्वरादिशमने काश्चित्सह प्रत्येकमेव वा ।}{jvarādiśamane kāścit saha pratyekam eva vā}%
\SaPair{दृष्टा यथा वौषधयो नानात्वेऽपि न चापराः ॥}{dṛṣṭā yathā vauṣadhayo nānātve 'pi na cāparāḥ}}
\SaBlock{\SaNum{1-75}{७५}{1}%
\SaPair{अविशेषान्न सामान्यमविशेषप्रसङ्गतः ।}{aviśeṣān na sāmānyam aviśeṣaprasaṅgataḥ}%
\SaPair{तासां क्षेत्रादिभेदेऽपि ध्रौव्याच्चानुपकारतः ॥}{tāsāṃ kṣetrādibhede 'pi dhrauvyāc cānupakārataḥ}}
\bookmark[dest=sa1-76,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2413}\unichar{2412}}%
\SaBlock{\SaNum{1-76}{७६}{1}%
\SaPair{तत्स्वभावग्रहाद्या धीस्तदर्थेवाप्यनर्थिका ।}{tatsvabhāvagrahād yā dhīs tadarthevāpy anarthikā}%
\SaPair{विकल्पिकाऽतत्कार्यार्थभेदनिष्ठा प्रजायते ॥}{vikalpikā 'tatkāryārthabhedaniṣṭhā prajāyate}}
\SaBlock{\SaNum{1-77}{७७}{1}%
\SaPair{तस्यां यद्रूपमाभाति बाह्यमेकमिवान्यतः ।}{tasyāṃ yad rūpam ābhāti bāhyam ekam ivānyataḥ}%
\SaPair{व्यावृत्तमिव निस्तत्त्वं परीक्षानङ्गभावतः ॥}{vyāvṛttam iva nistattvaṃ parīkṣānaṅgabhāvataḥ}}
\SaBlock{\SaNum{1-78}{७८}{1}%
\SaPair{अर्था ज्ञाननिविष्टास्ते यतो व्यावृत्तिरूपिणः ।}{arthā jñānaniviṣṭās te yato vyāvṛttirūpiṇaḥ}%
\SaPair{तेनाभिन्ना इवाभान्ति व्यावृत्ताः पुनरन्यतः ॥}{tenābhinnā ivābhānti vyāvṛttāḥ punar anyataḥ}}
\SaBlock{\SaNum{1-79}{७९}{1}%
\SaPair{त एव तेषां सामान्यसमानाधारगोचरैः ।}{ta eva teṣāṃ sāmānyasamānādhāragocaraiḥ}%
\SaPair{ज्ञानाभिधानैर्मिथ्यार्थो व्यवहारः प्रतन्यते ॥}{jñānābhidhānair mithyārtho vyavahāraḥ pratanyate}}
\SaBlock{\SaNum{1-80}{८०}{1}%
\SaPair{स च सर्वः पदार्थानामन्योन्याभावसंश्रयः ।}{sa ca sarvaḥ padārthānām anyonyābhāvasaṃśrayaḥ}%
\SaPair{तेनान्यापोहविषयो वस्तुलाभस्य चाश्रयः ॥}{tenānyāpohaviṣayo vastulābhasya cāśrayaḥ}}
\SaBlock{\SaNum{1-81}{८१}{1}%
\SaPair{यत्रास्ति वस्तुसम्बन्धो यथोक्तानुमितौ यथा ।}{yatrāsti vastusambandho yathoktānumitau yathā}%
\SaPair{नान्यत्र भ्रान्तिसाम्येऽपि दीपतेजो मणौ यथा ॥}{nānyatra bhrāntisāmye 'pi dīpatejo maṇau yathā}}
\SaBlock{\SaNum{1-82}{८२}{1}%
\SaPair{तत्रैककार्योऽनेकोऽपि तदकार्यान्यताश्रयैः ।}{tatraikakāryo 'neko 'pi tadakāryānyatāśrayaiḥ}%
\SaPair{एकत्वेनाभिधाज्ञानैर्व्यवहारं प्रतार्यते ॥}{ekatvenābhidhājñānair vyavahāraṃ pratāryate}}
\SaBlock{\SaNum{1-83}{८३}{1}%
\SaPair{तथानेककृदेकोऽपि तद्भावपरिदीपने ।}{tathānekakṛd eko 'pi tadbhāvaparidīpane}%
\SaPair{अतत्कार्यार्थभेदेन नानाधर्मा प्रतीयते ॥}{atatkāryārthabhedena nānādharmā pratīyate}}
\SaBlock{\SaNum{1-84}{८४}{1}%
\SaPair{यथाप्रतीति कथितः शब्दार्थोऽसावसन्नपि ।}{yathāpratīti kathitaḥ śabdārtho 'sāv asann api}%
\SaPair{सामानाधिकरण्यं च वस्तुन्यस्य न सम्भवः ॥}{sāmānādhikaraṇyaṃ ca vastuny asya na sambhavaḥ}}
\bookmark[dest=sa1-85,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2414}\unichar{2411}}%
\SaBlock{\SaNum{1-85}{८५}{0}%
\SaPair{धर्मधर्मिव्यवस्थानं भेदोऽभेदश्च यादृशः ।}{dharmadharmivyavasthānaṃ bhedo 'bhedaś ca yādṛśaḥ}%
\SaPair{असमीक्षिततत्त्वार्थो यथा लोके प्रतीयते ॥}{asamīkṣitatattvārtho yathā loke pratīyate}}
\SaBlock{\SaNum{1-86}{८६}{0}%
\SaPair{तं तथैव समाश्रित्य साध्यसाधनसंस्थितिः ।}{taṃ tathaiva samāśritya sādhyasādhanasaṃsthitiḥ}%
\SaPair{परमार्थावताराय विद्वद्भिरवकल्प्यते ॥}{paramārthāvatārāya vidvadbhir avakalpyate}}
\SaBlock{\SaNum{1-87}{८७}{1}%
\SaPair{संसृज्यन्ते न भिद्यन्ते स्वतोऽर्थाः पारमार्थिकाः ।}{saṃsṛjyante na bhidyante svato 'rthāḥ pāramārthikāḥ}%
\SaPair{रूपमेकमनेकं च तेषु बुद्धेरुपप्लवः ॥}{rūpam ekam anekaṃ ca teṣu buddher upaplavaḥ}}
\SaBlock{\SaNum{1-88}{८८}{1}%
\SaPair{भेदस्ततोऽयं बौद्धेऽर्थे सामान्यं भेद इत्यपि ।}{bhedas tato 'yaṃ bauddhe 'rthe sāmānyaṃ bheda ity api}%
\SaPair{तस्यैव चान्यव्यावृत्त्या धर्मभेदः प्रकल्प्यते ॥}{tasyaiva cānyavyāvṛttyā dharmabhedaḥ prakalpyate}}
\SaBlock{\SaNum{1-89}{८९}{1}%
\SaPair{साध्यसाधनसंकल्पे वस्तुदर्शनहानितः ।}{sādhyasādhanasaṃkalpe vastudarśanahānitaḥ}%
\SaPair{भेदः सामान्यसंसृष्टो ग्राह्यो नात्र स्वलक्षणम् ॥}{bhedaḥ sāmānyasaṃsṛṣṭo grāhyo nātra svalakṣaṇam}}
\SaBlock{\SaNum{1-90}{९०}{0}%
\SaPair{समानभिन्नाद्याकारैर्न तद्ग्राह्यं कथंचन ।}{samānabhinnādyākārair na tad grāhyaṃ kathaṃcana}%
\SaPair{भेदानां बहुभेदानां तत्रैकस्मिन्नयोगतः ॥}{bhedānāṃ bahubhedānāṃ tatraikasminn ayogataḥ}}
\SaBlock{\SaNum{1-91}{९१}{0}%
\SaPair{तद्रूपं सर्वतो भिन्नं तथा तत्प्रतिपादिका ।}{tadrūpaṃ sarvato bhinnaṃ tathā tatpratipādikā}%
\SaPair{न श्रुतिः कल्पना वास्ति सामान्येनैव वृत्तितः ॥}{na śrutiḥ kalpanā vāsti sāmānyenaiva vṛttitaḥ}}
\bookmark[dest=sa1-92,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2415}\unichar{2408}}%
\SaBlock{\SaNum{1-92}{९२}{1}%
\SaPair{शब्दाः संकेतितं प्राहुर्व्यवहाराय स स्मृतः ।}{śabdāḥ saṃketitaṃ prāhur vyavahārāya sa smṛtaḥ}%
\SaPair{तदा स्वलक्षणं नास्ति संकेतस्तेन तत्र न ॥}{tadā svalakṣaṇaṃ nāsti saṃketas tena tatra na}}
\SaBlock{\SaNum{1-93}{९३}{1}%
\SaPair{अपि प्रवर्तेत पुमान्विज्ञायार्थक्रियाक्षमान् ।}{api pravarteta pumān vijñāyārthakriyākṣamān}%
\SaPair{तत्साधनायेत्यर्थेषु संयोज्यन्तेऽभिधायकाः ॥}{tatsādhanāyety artheṣu saṃyojyante 'bhidhāyakāḥ}}
\SaBlock{\SaNum{1-94}{९४}{1}%
\SaPair{तत्रानर्थक्रियायोग्या जातिस्तद्वानलं स च ।}{tatrānarthakriyāyogyā jātis tadvān alaṃ sa ca}%
\SaPair{साक्षान्न योज्यते कस्मादानन्त्याच्चेदिदं समम् ॥}{sākṣān na yojyate kasmād ānantyāc ced idaṃ samam}}
\SaBlock{\SaNum{1-95}{९५}{0}%
\SaPair{तत्कारिणामतत्कारिभेदसाम्ये न किं कृतः ।}{tatkāriṇām atatkāribhedasāmye na kiṃ kṛtaḥ}%
\SaPair{तद्वद्दोषस्य साम्याच्चेदस्तु जातिरलं परा ॥}{tadvaddoṣasya sāmyāc ced astu jātir alaṃ parā}}
\SaBlock{\SaNum{1-96}{९६}{1}%
\SaPair{तदन्यपरिहारेण प्रवर्तेतेति च ध्वनिः ।}{tadanyaparihāreṇa pravarteteti ca dhvaniḥ}%
\SaPair{उच्यते तेन तेभ्योऽस्याव्यवच्छेदे कथं च सः ॥}{ucyate tena tebhyo 'syāvyavacchede kathaṃ ca saḥ}}
\SaBlock{\SaNum{1-97}{९७}{0}%
\SaPair{व्यवच्छेदोऽस्ति चेदस्य नन्वेतावत्प्रयोजनम् ।}{vyavacchedo 'sti ced asya nanv etāvat prayojanam}%
\SaPair{शब्दानामिति किं तत्र सामान्येनापरेण वः ॥}{śabdānām iti kiṃ tatra sāmānyenāpareṇa vaḥ}}
\bookmark[dest=sa1-98,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2415}\unichar{2414}}%
\SaBlock{\SaNum{1-98}{९८}{1}%
\SaPair{ज्ञानाद्यर्थक्रियां तां तां दृष्ट्वा भेदेऽपि कुर्वतः ।}{jñānādyarthakriyāṃ tāṃ tāṃ dṛṣṭvā bhede 'pi kurvataḥ}%
\SaPair{अर्थांस्तदन्यविश्लेषविषयैर्ध्वनिभिः सह ॥}{arthāṃs tadanyaviśleṣaviṣayair dhvanibhiḥ saha}}
\SaBlock{\SaNum{1-99}{९९}{1}%
\SaPair{संयोज्य प्रत्यभिज्ञानं कुर्यादप्यन्यदर्शने ।}{saṃyojya pratyabhijñānaṃ kuryād apy anyadarśane}%
\SaPair{परस्यापि न सा बुद्धिः सामान्यादेव केवलात् ॥}{parasyāpi na sā buddhiḥ sāmānyād eva kevalāt}}
\SaBlock{\SaNum{1-100}{१००}{0}%
\SaPair{नित्यं तन्मात्रविज्ञाने व्यक्त्यज्ञानप्रसङ्गतः ।}{nityaṃ tanmātravijñāne vyaktyajñānaprasaṅgataḥ}%
\SaPair{तदा कदाचित्सम्बद्धस्यागृहीतस्य तद्वतः ॥}{tadā kadācit sambaddhasyāgṛhītasya tadvataḥ}}
\SaBlock{\SaNum{1-101}{१०१}{1}%
\SaPair{तद्वत्तानिश्चयो न स्याद्व्यवहारस्ततः कथम् ।}{tadvattāniścayo na syād vyavahāras tataḥ katham}%
\SaPair{एकवस्तुसहायाश्चेद्व्यक्तयो ज्ञानकारणम् ॥}{ekavastusahāyāś ced vyaktayo jñānakāraṇam}}
\SaBlock{\SaNum{1-102}{१०२}{0}%
\SaPair{तदेकं वस्तु किं तासां नानात्वं समपोहति ।}{tad ekaṃ vastu kiṃ tāsāṃ nānātvaṃ samapohati}%
\SaPair{नानात्वाच्चैकविज्ञानहेतुता तासु नेष्यते ॥}{nānātvāc caikavijñānahetutā tāsu neṣyate}}
\SaBlock{\SaNum{1-103}{१०३}{0}%
\SaPair{अनेकमपि यद्येकमपेक्ष्याभिन्नबुद्धिकृत् ।}{anekam api yady ekam apekṣyābhinnabuddhikṛt}%
\SaPair{ताभिर्विनापि प्रत्येकं क्रियमाणां धियं प्रति ॥}{tābhir vināpi pratyekaṃ kriyamāṇāṃ dhiyaṃ prati}}
\SaBlock{\SaNum{1-104}{१०४}{1}%
\SaPair{तेनैकेनापि सामर्थ्यं तासां नेत्यग्रहो धिया ।}{tenaikenāpi sāmarthyaṃ tāsāṃ nety agraho dhiyā}%
\SaPair{नीलादेर्नेत्रविज्ञाने पृथक्सामर्थ्यदर्शनात् ॥}{nīlāder netravijñāne pṛthak sāmarthyadarśanāt}}
\SaBlock{\SaNum{1-105}{१०५}{1}%
\SaPair{शक्तिसिद्धिः समूहेऽपि नैवं व्यक्तेः कथंचन ।}{śaktisiddhiḥ samūhe 'pi naivaṃ vyakteḥ kathaṃcana}%
\SaPair{तासामन्यतमापेक्षं तच्चेच्छक्तं न केवलम् ॥}{tāsām anyatamāpekṣaṃ tac cec chaktaṃ na kevalam}}
\SaBlock{\SaNum{1-106}{१०६}{0}%
\SaPair{तदेकमुपकुर्युस्ताः कथमेकां धियं च न ।}{tad ekam upakuryus tāḥ katham ekāṃ dhiyaṃ ca na}%
\SaPair{कार्यश्च तासां प्राप्तोऽसौ जननं यदुपक्रिया ॥}{kāryaś ca tāsāṃ prāpto 'sau jananaṃ yad upakriyā}}
\SaBlock{\SaNum{1-107}{१०७}{1}%
\SaPair{अभिन्नप्रतिभासा धीर्न भिन्नेष्विति चेन्मतम् ।}{abhinnapratibhāsā dhīr na bhinneṣv iti cen matam}%
\SaPair{प्रतिभासो धियां भिन्नः समाना इति तद्ग्रहात् ॥}{pratibhāso dhiyāṃ bhinnaḥ samānā iti tadgrahāt}}
\SaBlock{\SaNum{1-108}{१०८}{1}%
\SaPair{कथं ता भिन्नधीग्राह्याः समाश्चेदेककार्यता ।}{kathaṃ tā bhinnadhīgrāhyāḥ samāś ced ekakāryatā}%
\SaPair{सादृश्यं ननु धीः कार्यं तासां सा च विभिद्यते ॥}{sādṛśyaṃ nanu dhīḥ kāryaṃ tāsāṃ sā ca vibhidyate}}
\SaBlock{\SaNum{1-109}{१०९}{0}%
\SaPair{एकप्रत्यवमर्शस्य हेतुत्वाद्धीरभेदिनी ।}{ekapratyavamarśasya hetutvād dhīr abhedinī}%
\SaPair{एकधीहेतुभावेन व्यक्तीनामप्यभिन्नता ॥}{ekadhīhetubhāvena vyaktīnām apy abhinnatā}}
\SaBlock{\SaNum{1-110}{११०}{0}%
\SaPair{सा चातत्कार्यविश्लेषस्तदन्यस्यानुवर्तिनः ।}{sā cātatkāryaviśleṣas tadanyasyānuvartinaḥ}%
\SaPair{अदृष्टेः प्रतिषेधाच्च संकेतस्तद्विदर्थिकः ॥}{adṛṣṭeḥ pratiṣedhāc ca saṃketas tadvidarthikaḥ}}
\SaBlock{\SaNum{1-111}{१११}{1}%
\SaPair{अतत्कारिविवेकेन प्रवृत्त्यर्थतया श्रुतिः ।}{atatkārivivekena pravṛttyarthatayā śrutiḥ}%
\SaPair{अकार्यकृति तत्कारितुल्यरूपावभासिनीम् ।}{akāryakṛti tatkāritulyarūpāvabhāsinīm}%
\SaPair{धियं वस्तुपृथग्भावमात्रबीजामनर्थिकाम् ॥}{dhiyaṃ vastupṛthagbhāvamātrabījām anarthikām}}
\SaBlock{\SaNum{1-112}{११२}{1}%
\SaPair{जनयन्त्यप्यतत्कारिपरिहाराङ्गभावतः ।}{janayanty apy atatkāriparihārāṅgabhāvataḥ}%
\SaPair{वस्तुभेदाश्रयाच्चार्थे न विसंवादिका मता ॥}{vastubhedāśrayāc cārthe na visaṃvādikā matā}}
\bookmark[dest=sa1-113,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2407}\unichar{2409}}%
\SaBlock{\SaNum{1-113}{११३}{1}%
\SaPair{ततोऽन्यापोहविषया तत्कर्त्राश्रितभावतः ।}{tato 'nyāpohaviṣayā tatkartrāśritabhāvataḥ}%
\SaPair{अवृक्षव्यतिरेकेण वृक्षार्थग्रहणे द्वयम् ॥}{avṛkṣavyatirekeṇa vṛkṣārthagrahaṇe dvayam}}
\SaBlock{\SaNum{1-114}{११४}{1}%
\SaPair{अन्योन्याश्रयमित्येकग्रहाभावे द्वयाग्रहः ।}{anyonyāśrayam ity ekagrahābhāve dvayāgrahaḥ}%
\SaPair{संकेतासम्भवस्तस्मादिति केचित्प्रचक्षते ॥}{saṃketāsambhavas tasmād iti kecit pracakṣate}}
\SaBlock{\SaNum{1-115}{११५}{1}%
\SaPair{तेषामवृक्षाः संकेते व्यवच्छिन्ना न वा यदि ।}{teṣām avṛkṣāḥ saṃkete vyavacchinnā na vā yadi}%
\SaPair{व्यवच्छिन्नाः कथं ज्ञाताः प्राग्वृक्षग्रहणादृते ॥}{vyavacchinnāḥ kathaṃ jñātāḥ prāg vṛkṣagrahaṇād ṛte}}
\SaBlock{\SaNum{1-116}{११६}{0}%
\SaPair{अनिराकरणे तेषां संकेते व्यवहारिणाम् ।}{anirākaraṇe teṣāṃ saṃkete vyavahāriṇām}%
\SaPair{न स्यात्तत्परिहारेण प्रवृत्तिर्वृक्षभेदवत् ॥}{na syāt tatparihāreṇa pravṛttir vṛkṣabhedavat}}
\SaBlock{\SaNum{1-117}{११७}{1}%
\SaPair{अविधाय निषिध्यान्यत्प्रदर्श्यैकं पुरः स्थितम् ।}{avidhāya niṣidhyānyat pradarśyaikaṃ puraḥ sthitam}%
\SaPair{वृक्षोऽयमिति संकेतः क्रियते तत्प्रपद्यते ॥}{vṛkṣo 'yam iti saṃketaḥ kriyate tat prapadyate}}
\SaBlock{\SaNum{1-118}{११८}{0}%
\SaPair{व्यवहारेऽपि तेनायमदोष इति चेत्तरुः ।}{vyavahāre 'pi tenāyam adoṣa iti cet taruḥ}%
\SaPair{अयमप्ययमेवेति प्रसङ्गो न निवर्तते ॥}{ayam apy ayam eveti prasaṅgo na nivartate}}
\SaBlock{\SaNum{1-119}{११९}{1}%
\SaPair{एकप्रत्यवमर्शाख्ये ज्ञान एकत्र हि स्थितः ।}{ekapratyavamarśākhye jñāna ekatra hi sthitaḥ}%
\SaPair{प्रपत्ता तदतद्धेतूनर्थान्विभजते स्वयम् ॥}{prapattā tadataddhetūn arthān vibhajate svayam}}
\SaBlock{\SaNum{1-120}{१२०}{1}%
\SaPair{तद्बुद्धिवर्तिनो भावान्भातो हेतुतया धियः ।}{tadbuddhivartino bhāvān bhāto hetutayā dhiyaḥ}%
\SaPair{अहेतुरूपविकलानेकरूपानिव स्वयम् ॥}{aheturūpavikalān ekarūpān iva svayam}}
\SaBlock{\SaNum{1-121}{१२१}{1}%
\SaPair{भेदेन प्रतिपद्येतेत्युक्तिर्भेदे नियुज्यते ।}{bhedena pratipadyetety uktir bhede niyujyate}%
\SaPair{तं तस्याः प्रतियती धीर्भ्रान्त्यैकं वस्त्विवेक्षते ॥}{taṃ tasyāḥ pratiyatī dhīr bhrāntyaikaṃ vastv ivekṣate}}
\bookmark[dest=sa1-122,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2408}\unichar{2408}}%
\SaBlock{\SaNum{1-122}{१२२}{1}%
\SaPair{क्वचिन्निवेशनायार्थे विनिवर्त्य कुतश्चन ।}{kvacin niveśanāyārthe vinivartya kutaścana}%
\SaPair{बुद्धेः प्रयुज्यते शब्दस्तदर्थस्यावधारणात् ॥}{buddheḥ prayujyate śabdas tadarthasyāvadhāraṇāt}}
\SaBlock{\SaNum{1-123}{१२३}{1}%
\SaPair{व्यर्थोऽन्यथा प्रयोगः स्यात्तज्ज्ञेयादिपदेष्वपि ।}{vyartho 'nyathā prayogaḥ syāt taj jñeyādipadeṣv api}%
\SaPair{व्यवहारोपनीतेषु व्यवच्छेद्योऽस्ति कश्चन ॥}{vyavahāropanīteṣu vyavacchedyo 'sti kaścana}}
\SaBlock{\SaNum{1-124}{१२४}{1}%
\SaPair{निवेशनं च यो यस्माद्भिद्यते विनिवर्त्य तम् ।}{niveśanaṃ ca yo yasmād bhidyate vinivartya tam}%
\SaPair{तद्भेदे भिद्यमानानां समानाकारभासिनि ॥}{tadbhede bhidyamānānāṃ samānākārabhāsini}}
\SaBlock{\SaNum{1-125}{१२५}{1}%
\SaPair{स चायमन्यव्यावृत्त्या गम्यते तस्य वस्तुनः ।}{sa cāyam anyavyāvṛttyā gamyate tasya vastunaḥ}%
\SaPair{कश्चिद्भाग इति प्रोक्तो रूपं नास्यापि किंचन ॥}{kaścid bhāga iti prokto rūpaṃ nāsyāpi kiṃcana}}
\SaBlock{\SaNum{1-126}{१२६}{1}%
\SaPair{तद्गतावेव शब्देभ्यो गम्यतेऽन्यनिवर्तनम् ।}{tadgatāv eva śabdebhyo gamyate 'nyanivartanam}%
\SaPair{न तत्र गम्यते कश्चिद्विशिष्टः केनचित्परः ॥}{na tatra gamyate kaścid viśiṣṭaḥ kenacit paraḥ}}
\SaBlock{\SaNum{1-127}{१२७}{1}%
\SaPair{न चापि शब्दो द्वयकृदन्योन्याभाव इत्यसौ ।}{na cāpi śabdo dvayakṛd anyonyābhāva ity asau}%
\SaPair{अरूपो रूपवत्त्वेन दर्शनं बुद्धिविप्लवः ॥}{arūpo rūpavattvena darśanaṃ buddhiviplavaḥ}}
\SaBlock{\SaNum{1-128}{१२८}{1}%
\SaPair{तेनैवापरमार्थोऽसावन्यथा न हि वस्तुनः ।}{tenaivāparamārtho 'sāv anyathā na hi vastunaḥ}%
\SaPair{व्यावृत्तिर्वस्तु भवति भेदोऽस्यास्मादितीरणात् ॥}{vyāvṛttir vastu bhavati bhedo 'syāsmād itīraṇāt}}
\bookmark[dest=sa1-129,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2408}\unichar{2415}}%
\SaBlock{\SaNum{1-129}{१२९}{1}%
\SaPair{एकार्थश्लेषविच्छेद एको व्याप्रियते ध्वनिः ।}{ekārthaśleṣaviccheda eko vyāpriyate dhvaniḥ}%
\SaPair{लिङ्गं वा तत्र विच्छिन्नं वाच्यं वस्तु न किंचन ॥}{liṅgaṃ vā tatra vicchinnaṃ vācyaṃ vastu na kiṃcana}}
\SaBlock{\SaNum{1-130}{१३०}{1}%
\SaPair{यस्याभिधानतो वस्तुसामर्थ्यादखिले गतिः ।}{yasyābhidhānato vastusāmarthyād akhile gatiḥ}%
\SaPair{भवेन्नानाफलः शब्द एकाधारो भवत्यतः ॥}{bhaven nānāphalaḥ śabda ekādhāro bhavaty ataḥ}}
\SaBlock{\SaNum{1-131}{१३१}{1}%
\SaPair{विच्छेदं सूचयन्नेकमप्रतिक्षिप्य वर्तते ।}{vicchedaṃ sūcayann ekam apratikṣipya vartate}%
\SaPair{यदान्यं तेन स व्याप्त एकत्वेन च भासते ॥}{yadānyaṃ tena sa vyāpta ekatvena ca bhāsate}}
\SaBlock{\SaNum{1-132}{१३२}{0}%
\SaPair{सामानाधिकरण्यं स्यात्तदा बुद्ध्यनुरोधतः ।}{sāmānādhikaraṇyaṃ syāt tadā buddhyanurodhataḥ}%
\SaPair{वस्तुधर्मस्य संस्पर्शो विच्छेदकरणे ध्वनेः ॥}{vastudharmasya saṃsparśo vicchedakaraṇe dhvaneḥ}}
\SaBlock{\SaNum{1-133}{१३३}{1}%
\SaPair{स्यात्सत्यं स हि तत्रेति नैकवस्त्वभिधायिनि ।}{syāt satyaṃ sa hi tatreti naikavastvabhidhāyini}%
\SaPair{बुद्धावभासमानस्य दृश्यस्याभावनिश्चयात् ॥}{buddhāv abhāsamānasya dṛśyasyābhāvaniścayāt}}
\SaBlock{\SaNum{1-134}{१३४}{1}%
\SaPair{तेनान्यापोहविषयाः प्रोक्ताः सामान्यगोचराः ।}{tenānyāpohaviṣayāḥ proktāḥ sāmānyagocarāḥ}%
\SaPair{शब्दाश्च बुद्धयश्चैव वस्तुन्येषामसम्भवात् ॥}{śabdāś ca buddhayaś caiva vastuny eṣām asambhavāt}}
\SaBlock{\SaNum{1-135}{१३५}{1}%
\SaPair{एकत्वाद्वस्तुरूपस्य भिन्नरूपा मतिः कुतः ।}{ekatvād vasturūpasya bhinnarūpā matiḥ kutaḥ}%
\SaPair{अन्वयव्यतिरेकौ वा नैकस्यैकार्थगोचरौ ॥}{anvayavyatirekau vā naikasyaikārthagocarau}}
\SaBlock{\SaNum{1-136}{१३६}{1}%
\SaPair{अभेदव्यवहाराश्च भेदे स्युरनिबन्धनाः ।}{abhedavyavahārāś ca bhede syur anibandhanāḥ}%
\SaPair{सर्वत्र भावाद्व्यावृत्तेर्नैते दोषाः प्रसङ्गिनः ॥}{sarvatra bhāvād vyāvṛtter naite doṣāḥ prasaṅginaḥ}}
\bookmark[dest=sa1-137,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2409}\unichar{2413}}%
\SaBlock{\SaNum{1-137}{१३७}{1}%
\SaPair{एककार्येषु भेदेषु तत्कार्यपरिचोदने ।}{ekakāryeṣu bhedeṣu tatkāryaparicodane}%
\SaPair{गौरवाशक्तिवैफल्याद्भेदाख्यायाः समा श्रुतिः ॥}{gauravāśaktivaiphalyād bhedākhyāyāḥ samā śrutiḥ}}
\SaBlock{\SaNum{1-138}{१३८}{1}%
\SaPair{कृता वृद्धैरतत्कार्यव्यावृत्तिविनिबन्धना ।}{kṛtā vṛddhair atatkāryavyāvṛttivinibandhanā}%
\SaPair{न भावे सर्वभावानां स्वभावस्य व्यवस्थितेः ॥}{na bhāve sarvabhāvānāṃ svabhāvasya vyavasthiteḥ}}
\SaBlock{\SaNum{1-139}{१३९}{1}%
\SaPair{यद्रूपं शाबलेयस्य बाहुलेयस्य नास्ति तत् ।}{yad rūpaṃ śābaleyasya bāhuleyasya nāsti tat}%
\SaPair{अतत्कार्यपरावृत्तिर्द्वयोरपि च विद्यते ॥}{atatkāryaparāvṛttir dvayor api ca vidyate}}
\SaBlock{\SaNum{1-140}{१४०}{1}%
\SaPair{अर्थाभेदेन च विना शब्दाभेदो न युज्यते ।}{arthābhedena ca vinā śabdābhedo na yujyate}%
\SaPair{तस्मात्तत्कार्यतापीष्टाऽतत्कार्यादेव भिन्नता ॥}{tasmāt tatkāryatāpīṣṭā 'tatkāryād eva bhinnatā}}
\SaBlock{\SaNum{1-141}{१४१}{1}%
\SaPair{चक्षुरादौ यथा रूपविज्ञानैकफले क्वचित् ।}{cakṣurādau yathā rūpavijñānaikaphale kvacit}%
\SaPair{अविशेषेण तत्कार्यचोदनासम्भवे सति ॥}{aviśeṣeṇa tatkāryacodanāsambhave sati}}
\SaBlock{\SaNum{1-142}{१४२}{1}%
\SaPair{सकृत्सर्वप्रतीत्यर्थं कश्चित्सांकेतिकीं श्रुतिम् ।}{sakṛt sarvapratītyarthaṃ kaścit sāṃketikīṃ śrutim}%
\SaPair{कुर्यादृतेऽपि तद्रूपसामान्याद्व्यतिरेकिणः ॥}{kuryād ṛte 'pi tadrūpasāmānyād vyatirekiṇaḥ}}
\bookmark[dest=sa1-143,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2410}\unichar{2409}}%
\SaBlock{\SaNum{1-143}{१४३}{1}%
\SaPair{एकवृत्तेरनेकोऽपि यद्येकश्रुतिमान्भवेत् ।}{ekavṛtter aneko 'pi yady ekaśrutimān bhavet}%
\SaPair{वृत्तिराधेयता व्यक्तिरिति तस्मिन्न युज्यते ॥}{vṛttir ādheyatā vyaktir iti tasmin na yujyate}}
\SaBlock{\SaNum{1-144}{१४४}{1}%
\SaPair{नित्यस्यानुपकार्यत्वान्नाधारः प्रविसर्पतः ।}{nityasyānupakāryatvān nādhāraḥ pravisarpataḥ}%
\SaPair{शक्तिस्तद्देशजननं कुण्डादेर्बदरादिषु ॥}{śaktis taddeśajananaṃ kuṇḍāder badarādiṣu}}
\SaBlock{\SaNum{1-145}{१४५}{0}%
\SaPair{न सम्भवति साप्यत्र तदभावेऽप्यवस्थितेः ।}{na sambhavati sāpy atra tadabhāve 'py avasthiteḥ}%
\SaPair{न स्थितिः साप्ययुक्तैव भेदाभेदविवेचने ॥}{na sthitiḥ sāpy ayuktaiva bhedābhedavivecane}}
\SaBlock{\SaNum{1-146}{१४६}{1}%
\SaPair{विज्ञानोत्पत्तियोग्यत्वायात्मन्यन्यानुरोधि यत् ।}{vijñānotpattiyogyatvāyātmany anyānurodhi yat}%
\SaPair{तद्व्यङ्ग्यं योग्यतायाश्च कारणं कारकं मतम् ॥}{tad vyaṅgyaṃ yogyatāyāś ca kāraṇaṃ kārakaṃ matam}}
\SaBlock{\SaNum{1-147}{१४७}{1}%
\SaPair{प्रागेवास्य च योग्यत्वे तदपेक्षा न युज्यते ।}{prāg evāsya ca yogyatve tadapekṣā na yujyate}%
\SaPair{सामान्यस्याविकार्यस्य तत्सामान्यवतः कुतः ॥}{sāmānyasyāvikāryasya tat sāmānyavataḥ kutaḥ}}
\SaBlock{\SaNum{1-148}{१४८}{1}%
\SaPair{अञ्जनादेरिव व्यक्तेः संस्कारो नेन्द्रियस्य च ।}{añjanāder iva vyakteḥ saṃskāro nendriyasya ca}%
\SaPair{प्रतिपत्तेरभिन्नत्वात्तद्भावाभावकालयोः ॥}{pratipatter abhinnatvāt tadbhāvābhāvakālayoḥ}}
\SaBlock{\SaNum{1-149}{१४९}{1}%
\SaPair{व्यञ्जकस्य च जातीनां जातिमत्ता यदीष्यते ।}{vyañjakasya ca jātīnāṃ jātimattā yadīṣyate}%
\SaPair{प्राप्तो गोत्वादिना तद्वान्प्रदीपादिः प्रकाशकः ॥}{prāpto gotvādinā tadvān pradīpādiḥ prakāśakaḥ}}
\bookmark[dest=sa1-150,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2411}\unichar{2406}}%
\SaBlock{\SaNum{1-150}{१५०}{1}%
\SaPair{व्यक्तेरन्याथवानन्या येषां जातिस्तु विद्यते ।}{vyakter anyāthavānanyā yeṣāṃ jātis tu vidyate}%
\SaPair{तेषां व्यक्तिष्वपूर्वासु कथं सामान्यबुद्धयः ॥}{teṣāṃ vyaktiṣv apūrvāsu kathaṃ sāmānyabuddhayaḥ}}
\SaBlock{\SaNum{1-151}{१५१}{1}%
\SaPair{एकत्र दृष्टस्यान्यत्र दर्शनासम्भवात्सतः ।}{ekatra dṛṣṭasyānyatra darśanāsambhavāt sataḥ}%
\SaPair{अनन्यत्वेऽन्वयाभावादन्यत्वेऽप्यनपाश्रयात् ॥}{ananyatve 'nvayābhāvād anyatve 'py anapāśrayāt}}
\SaBlock{\SaNum{1-152}{१५२}{1}%
\SaPair{न याति न च तत्रासीदस्ति पश्चान्न चांशवत् ।}{na yāti na ca tatrāsīd asti paścān na cāṃśavat}%
\SaPair{जहाति पूर्वं नाधारमहो व्यसनसन्ततिः ॥}{jahāti pūrvaṃ nādhāram aho vyasanasantatiḥ}}
\SaBlock{\SaNum{1-153}{१५३}{1}%
\SaPair{अन्यत्र वर्तमानस्य ततोऽन्यस्थानजन्मनि ।}{anyatra vartamānasya tato 'nyasthānajanmani}%
\SaPair{स्वस्मादचलतः स्थानाद्वृत्तिरित्यतियुक्तिमत् ॥}{svasmād acalataḥ sthānād vṛttir ity atiyuktimat}}
\SaBlock{\SaNum{1-154}{१५४}{0}%
\SaPair{यत्रासौ वर्तते भावस्तेन सम्बध्यतेऽपि न ।}{yatrāsau vartate bhāvas tena sambadhyate 'pi na}%
\SaPair{तद्देशिनं च व्याप्नोति किमप्येतन्महाद्भुतम् ॥}{taddeśinaṃ ca vyāpnoti kim apy etan mahādbhutam}}
\SaBlock{\SaNum{1-155}{१५५}{1}%
\SaPair{व्यक्तैवैकत्र सा व्यक्त्याभेदात्सर्वत्रगा यदि ।}{vyaktaivaikatra sā vyaktyābhedāt sarvatragā yadi}%
\SaPair{जातिर्दृश्येत सर्वत्र न च सा व्यक्त्यपेक्षिणी ॥}{jātir dṛśyeta sarvatra na ca sā vyaktyapekṣiṇī}}
\SaBlock{\SaNum{1-156}{१५६}{1}%
\SaPair{व्यञ्जकाप्रतिपत्तौ हि न व्यङ्ग्यं सम्प्रतीयते ।}{vyañjakāpratipattau hi na vyaṅgyaṃ sampratīyate}%
\SaPair{विपर्ययः पुनः कस्मादिष्टः सामान्यतद्वतोः ॥}{viparyayaḥ punaḥ kasmād iṣṭaḥ sāmānyatadvatoḥ}}
\bookmark[dest=sa1-157,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2411}\unichar{2413}}%
\SaBlock{\SaNum{1-157}{१५७}{0}%
\SaPair{पाचकादिष्वभिन्नेन विनाप्यर्थेन वाचकः ।}{pācakādiṣv abhinnena vināpy arthena vācakaḥ}%
\SaPair{भेदान्न हेतुः कर्मास्य न जातिः कर्मसंश्रयात् ॥}{bhedān na hetuḥ karmāsya na jātiḥ karmasaṃśrayāt}}
\SaBlock{\SaNum{1-158}{१५८}{1}%
\SaPair{श्रुत्यन्तरनिमित्तत्वात्स्थित्यभावाच्च कर्मणः ।}{śrutyantaranimittatvāt sthityabhāvāc ca karmaṇaḥ}%
\SaPair{असम्बन्धान्न सामान्यं नायुक्तं शब्दकारणम् ॥}{asambandhān na sāmānyaṃ nāyuktaṃ śabdakāraṇam}}
\SaBlock{\SaNum{1-159}{१५९}{1}%
\SaPair{अतिप्रसङ्गात्कर्मापि नासज्ज्ञानाभिधानयोः ।}{atiprasaṅgāt karmāpi nāsaj jñānābhidhānayoḥ}%
\SaPair{अनैमित्तिकतापत्तेर्न च शक्तिरनन्वयात् ॥}{anaimittikatāpatter na ca śaktir ananvayāt}}
\SaBlock{\SaNum{1-160}{१६०}{1}%
\SaPair{सामान्यं पाचकत्वादि यदि प्रागेव तद्भवेत् ।}{sāmānyaṃ pācakatvādi yadi prāg eva tad bhavet}%
\SaPair{व्यक्तं सत्तादिवन्नो चेन्न पश्चादविशेषतः ॥}{vyaktaṃ sattādivan no cen na paścād aviśeṣataḥ}}
\SaBlock{\SaNum{1-161}{१६१}{1}%
\SaPair{क्रियोपकारापेक्षस्य व्यञ्जकत्वेऽविकारिणः ।}{kriyopakārāpekṣasya vyañjakatve 'vikāriṇaḥ}%
\SaPair{नापेक्षातिशयेऽप्यस्य क्षणिकत्वात्क्रिया कुतः ॥}{nāpekṣātiśaye 'py asya kṣaṇikatvāt kriyā kutaḥ}}
\SaBlock{\SaNum{1-162}{१६२}{1}%
\SaPair{तुल्ये भेदे यया जातिः प्रत्यासत्त्या प्रसर्पति ।}{tulye bhede yayā jātiḥ pratyāsattyā prasarpati}%
\SaPair{क्वचिन्नान्यत्र सैवास्तु शब्दज्ञाननिबन्धनम् ॥}{kvacin nānyatra saivāstu śabdajñānanibandhanam}}
\bookmark[dest=sa1-163,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2412}\unichar{2409}}%
\SaBlock{\SaNum{1-163}{१६३}{1}%
\SaPair{न निवृत्तिं विहायास्ति यदि भावान्वयोऽपरः ।}{na nivṛttiṃ vihāyāsti yadi bhāvānvayo 'paraḥ}%
\SaPair{एकस्य कार्यमन्यस्य न स्यादत्यन्तभेदतः ॥}{ekasya kāryam anyasya na syād atyantabhedataḥ}}
\SaBlock{\SaNum{1-164}{१६४}{1}%
\SaPair{यद्येकात्मतयानेकः कार्यस्यैकस्य कारकः ।}{yady ekātmatayānekaḥ kāryasyaikasya kārakaḥ}%
\SaPair{आत्मैकत्रापि सोऽस्तीति व्यर्थाः स्युः सहकारिणः ॥}{ātmaikatrāpi so 'stīti vyarthāḥ syuḥ sahakāriṇaḥ}}
\SaBlock{\SaNum{1-165}{१६५}{0}%
\SaPair{नापैत्यभिन्नं तद्रूपं विशेषाः खल्वपायिनः ।}{nāpaity abhinnaṃ tad rūpaṃ viśeṣāḥ khalv apāyinaḥ}%
\SaPair{एकापाये फलाभावाद्विशेषेभ्यस्तदुद्भवः ॥}{ekāpāye phalābhāvād viśeṣebhyas tadudbhavaḥ}}
\SaBlock{\SaNum{1-166}{१६६}{1}%
\SaPair{स पारमार्थिको भावो य एवार्थक्रियाक्षमः ।}{sa pāramārthiko bhāvo ya evārthakriyākṣamaḥ}%
\SaPair{स च नान्वेति योऽन्वेति न तस्मात्कार्यसम्भवः ॥}{sa ca nānveti yo 'nveti na tasmāt kāryasambhavaḥ}}
\SaBlock{\SaNum{1-167}{१६७}{1}%
\SaPair{तेनात्मना हि भेदेऽपि हेतुः कश्चिन्न चापरः ।}{tenātmanā hi bhede 'pi hetuḥ kaścin na cāparaḥ}%
\SaPair{स्वभावोऽयमभेदे तु स्यातां नाशोद्भवौ सकृत् ॥}{svabhāvo 'yam abhede tu syātāṃ nāśodbhavau sakṛt}}
\SaBlock{\SaNum{1-168}{१६८}{0}%
\SaPair{भेदोऽपि तेन नैवं चेद्य एकस्मिन्विनश्यति ।}{bhedo 'pi tena naivaṃ ced ya ekasmin vinaśyati}%
\SaPair{तिष्ठत्यात्मा न तस्यातो न स्यात्सामान्यभेदधीः ॥}{tiṣṭhaty ātmā na tasyāto na syāt sāmānyabhedadhīḥ}}
\SaBlock{\SaNum{1-169}{१६९}{1}%
\SaPair{निवृत्तेर्निःस्वभावत्वान्न स्थानास्थानकल्पना ।}{nivṛtter niḥsvabhāvatvān na sthānāsthānakalpanā}%
\SaPair{उपप्लवश्च सामान्यधियस्तेनाप्यदूषणा ॥}{upaplavaś ca sāmānyadhiyas tenāpy adūṣaṇā}}
\SaBlock{\SaNum{1-170}{१७०}{1}%
\SaPair{यत्तस्य जनकं रूपं ततोऽन्यो जनकः कथम् ।}{yat tasya janakaṃ rūpaṃ tato 'nyo janakaḥ katham}%
\SaPair{भिन्ना विशेषा जनका अप्यभेदोऽपि तेषु चेत् ॥}{bhinnā viśeṣā janakā apy abhedo 'pi teṣu cet}}
\SaBlock{\SaNum{1-171}{१७१}{1}%
\SaPair{तेन तेऽजनकाः प्रोक्ताः प्रतिभासोऽपि भेदकः ।}{tena te 'janakāḥ proktāḥ pratibhāso 'pi bhedakaḥ}%
\SaPair{अनन्यभाक्स एवार्थस्तस्य व्यावृत्तयोऽपरे ॥}{ananyabhāk sa evārthas tasya vyāvṛttayo 'pare}}
\SaBlock{\SaNum{1-172}{१७२}{1}%
\SaPair{तत्कार्यं कारणं चोक्तं तत्स्वलक्षणमिष्यते ।}{tat kāryaṃ kāraṇaṃ coktaṃ tat svalakṣaṇam iṣyate}%
\SaPair{तत्त्यागाप्तिफलाः सर्वाः पुरुषाणां प्रवृत्तयः ॥}{tattyāgāptiphalāḥ sarvāḥ puruṣāṇāṃ pravṛttayaḥ}}
\SaBlock{\SaNum{1-173}{१७३}{1}%
\SaPair{यथाऽभेदाविशेषेऽपि न सर्वं सर्वसाधनम् ।}{yathā 'bhedāviśeṣe 'pi na sarvaṃ sarvasādhanam}%
\SaPair{तथा भेदाविशेषेऽपि न सर्वं सर्वसाधनम् ॥}{tathā bhedāviśeṣe 'pi na sarvaṃ sarvasādhanam}}
\SaBlock{\SaNum{1-174}{१७४}{0}%
\SaPair{भेदे हि कारकं किंचिद्वस्तुधर्मतया भवेत् ।}{bhede hi kārakaṃ kiṃcid vastudharmatayā bhavet}%
\SaPair{अभेदे तु विरुध्येते तस्यैकस्य क्रियाक्रिये ॥}{abhede tu virudhyete tasyaikasya kriyākriye}}
\bookmark[dest=sa1-175,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2413}\unichar{2411}}%
\SaBlock{\SaNum{1-175}{१७५}{1}%
\SaPair{भेदोऽप्यस्त्यक्रियातश्चेन्न कुर्युः सहकारिणः ।}{bhedo 'py asty akriyātaś cen na kuryuḥ sahakāriṇaḥ}%
\SaPair{पर्यायेणाथ कर्तृत्वं स किं तस्यैव वस्तुनः ॥}{paryāyeṇātha kartṛtvaṃ sa kiṃ tasyaiva vastunaḥ}}
\SaBlock{\SaNum{1-176}{१७६}{1}%
\SaPair{अत्यन्तभेदाभेदौ च स्यातां तद्वति वस्तुनि ।}{atyantabhedābhedau ca syātāṃ tadvati vastuni}%
\SaPair{अन्योन्यं वा तयोर्भेदः सदृशासदृशात्मनोः ॥}{anyonyaṃ vā tayor bhedaḥ sadṛśāsadṛśātmanoḥ}}
\SaBlock{\SaNum{1-177}{१७७}{0}%
\SaPair{तयोरपि भवेद्भेदो यदि येनात्मना तयोः ।}{tayor api bhaved bhedo yadi yenātmanā tayoḥ}%
\SaPair{भेदः सामान्यमित्येतद्यदि भेदस्तदात्मना ॥}{bhedaḥ sāmānyam ity etad yadi bhedas tadātmanā}}
\SaBlock{\SaNum{1-178}{१७८}{0}%
\SaPair{भेद एव तथा च स्यान्निःसामान्यविशेषता ।}{bheda eva tathā ca syān niḥsāmānyaviśeṣatā}%
\SaPair{भेदसामान्ययोर्यद्वद्घटादीनां परस्परम् ॥}{bhedasāmānyayor yadvad ghaṭādīnāṃ parasparam}}
\SaBlock{\SaNum{1-179}{१७९}{0}%
\SaPair{यमात्मानं पुरस्कृत्य पुरुषोऽयं प्रवर्तते ।}{yam ātmānaṃ puraskṛtya puruṣo 'yaṃ pravartate}%
\SaPair{तत्साध्यफलवाञ्छावान्भेदाभेदौ तदाश्रयौ ॥}{tatsādhyaphalavāñchāvān bhedābhedau tadāśrayau}}
\SaBlock{\SaNum{1-180}{१८०}{1}%
\SaPair{चिन्त्येते स्वात्मना भेदो व्यावृत्त्या च समानता ।}{cintyete svātmanā bhedo vyāvṛttyā ca samānatā}%
\SaPair{अस्त्येव वस्तु नान्वेति प्रवृत्त्यादिप्रसङ्गतः ॥}{asty eva vastu nānveti pravṛttyādiprasaṅgataḥ}}
\bookmark[dest=sa1-181,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2414}\unichar{2407}}%
\SaBlock{\SaNum{1-181}{१८१}{1}%
\SaPair{एतेनैव यदह्रीकाः किमप्यश्लीलमाकुलम् ।}{etenaiva yad ahrīkāḥ kim apy aślīlam ākulam}%
\SaPair{प्रलपन्ति प्रतिक्षिप्तं तदप्येकान्तसम्भवात् ॥}{pralapanti pratikṣiptaṃ tad apy ekāntasambhavāt}}
\SaBlock{\SaNum{1-182}{१८२}{1}%
\SaPair{सर्वस्योभयरूपत्वे तद्विशेषनिराकृतेः ।}{sarvasyobhayarūpatve tadviśeṣanirākṛteḥ}%
\SaPair{चोदितो दधि खादेति किमुष्ट्रं नाभिधावति ॥}{codito dadhi khādeti kim uṣṭraṃ nābhidhāvati}}
\SaBlock{\SaNum{1-183}{१८३}{1}%
\SaPair{अथास्त्यतिशयः कश्चिद्येन भेदेन वर्तते ।}{athāsty atiśayaḥ kaścid yena bhedena vartate}%
\SaPair{स एव दधि सोऽन्यत्र नास्तीत्यनुभयं परम् ॥}{sa eva dadhi so 'nyatra nāstīty anubhayaṃ param}}
\SaBlock{\SaNum{1-184}{१८४}{1}%
\SaPair{सर्वात्मत्वे च सर्वेषां भिन्नौ स्यातां न धीध्वनी ।}{sarvātmatve ca sarveṣāṃ bhinnau syātāṃ na dhīdhvanī}%
\SaPair{भेदसंहारवादस्य तदभावादसम्भवः ॥}{bhedasaṃhāravādasya tadabhāvād asambhavaḥ}}
\SaBlock{\SaNum{1-185}{१८५}{1}%
\SaPair{रूपाभावादभावस्य शब्दा रूपाभिधायिनः ।}{rūpābhāvād abhāvasya śabdā rūpābhidhāyinaḥ}%
\SaPair{नाशङ्क्या एव सिद्धास्ते व्यवच्छेदस्य वाचकाः ॥}{nāśaṅkyā eva siddhās te vyavacchedasya vācakāḥ}}
\bookmark[dest=sa1-186,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2414}\unichar{2412}}%
\SaBlock{\SaNum{1-186}{१८६}{1}%
\SaPair{उपाधिभेदापेक्षो वा स्वभावः केवलोऽथ वा ।}{upādhibhedāpekṣo vā svabhāvaḥ kevalo 'tha vā}%
\SaPair{उच्यते साध्यसिद्ध्यर्थं नाशे कार्यत्वसत्त्ववत् ॥}{ucyate sādhyasiddhyarthaṃ nāśe kāryatvasattvavat}}
\bookmark[dest=sa1-187,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2414}\unichar{2413}}%
\SaBlock{\SaNum{1-187}{१८७}{1}%
\SaPair{सत्तास्वभावो हेतुश्चेन्न सत्ता साध्यते कथम् ।}{sattāsvabhāvo hetuś cen na sattā sādhyate katham}%
\SaPair{अनन्वयो हि भेदानां व्याहतो हेतुसाध्ययोः ॥}{ananvayo hi bhedānāṃ vyāhato hetusādhyayoḥ}}
\SaBlock{\SaNum{1-188}{१८८}{1}%
\SaPair{भावोपादानमात्रे तु साध्ये सामान्यधर्मिणि ।}{bhāvopādānamātre tu sādhye sāmānyadharmiṇi}%
\SaPair{न कश्चिदर्थः सिद्धः स्यादनिषिद्धं च तादृशम् ॥}{na kaścid arthaḥ siddhaḥ syād aniṣiddhaṃ ca tādṛśam}}
\SaBlock{\SaNum{1-189}{१८९}{1}%
\SaPair{उपात्तभेदे साध्येऽस्मिन्भवेद्धेतुरनन्वयः ।}{upāttabhede sādhye 'smin bhaved dhetur ananvayaḥ}%
\SaPair{सत्तायां तेन साध्यायां विशेषः साधितो भवेत् ॥}{sattāyāṃ tena sādhyāyāṃ viśeṣaḥ sādhito bhavet}}
\SaBlock{\SaNum{1-190}{१९०}{0}%
\SaPair{अपरामृष्टतद्भेदे वस्तुमात्रे तु साधने ।}{aparāmṛṣṭatadbhede vastumātre tu sādhane}%
\SaPair{तन्मात्रव्यापिनः साध्यस्यान्वयो न विहन्यते ॥}{tanmātravyāpinaḥ sādhyasyānvayo na vihanyate}}
\SaBlock{\SaNum{1-191}{१९१}{1}%
\SaPair{नासिद्धे भावधर्मोऽस्ति व्यभिचार्युभयाश्रयः ।}{nāsiddhe bhāvadharmo 'sti vyabhicāry ubhayāśrayaḥ}%
\SaPair{धर्मो विरुद्धोऽभावस्य सा सत्ता साध्यते कथम् ॥}{dharmo viruddho 'bhāvasya sā sattā sādhyate katham}}
\SaBlock{\SaNum{1-192}{१९२}{1}%
\SaPair{सिद्धः स्वभावो गमको व्यापकस्तस्य निश्चितः ।}{siddhaḥ svabhāvo gamako vyāpakas tasya niścitaḥ}%
\SaPair{गम्यः स्वभावस्तस्यायं निवृत्तौ वा निवर्तकः ॥}{gamyaḥ svabhāvas tasyāyaṃ nivṛttau vā nivartakaḥ}}
\SaBlock{\SaNum{1-193}{१९३}{1}%
\SaPair{अनित्यत्वे यथा कार्यमकार्यं वाविनाशिनि ।}{anityatve yathā kāryam akāryaṃ vāvināśini}%
\SaPair{अहेतुत्वाद्विनाशस्य स्वभावादनुबन्धिता ॥}{ahetutvād vināśasya svabhāvād anubandhitā}}
\SaBlock{\SaNum{1-194}{१९४}{1}%
\SaPair{सापेक्षाणां हि भावानां नावश्यंभावितेक्ष्यते ।}{sāpekṣāṇāṃ hi bhāvānāṃ nāvaśyaṃbhāvitekṣyate}%
\SaPair{बाहुल्येऽपि हि तद्धेतोर्भवेत्क्वचिदसम्भवः ॥}{bāhulye 'pi hi taddhetor bhavet kvacid asambhavaḥ}}
\SaBlock{\SaNum{1-195}{१९५}{1}%
\SaPair{एतेन व्यभिचारित्वमुक्तं कार्याव्यवस्थितेः ।}{etena vyabhicāritvam uktaṃ kāryāvyavasthiteḥ}%
\SaPair{सर्वेषां नाशहेतूनां हेतुमन्नाशवादिनाम् ॥}{sarveṣāṃ nāśahetūnāṃ hetumannāśavādinām}}
\SaBlock{\SaNum{1-196}{१९६}{1}%
\SaPair{असामर्थ्याच्च तद्धेतोर्भवत्येष स्वभावतः ।}{asāmarthyāc ca taddhetor bhavaty eṣa svabhāvataḥ}%
\SaPair{यत्र नाम भवत्यस्मादन्यत्रापि स्वभावतः ॥}{yatra nāma bhavaty asmād anyatrāpi svabhāvataḥ}}
\SaBlock{\SaNum{1-197}{१९७}{1}%
\SaPair{या काचिद्भावविषया द्विधैवानुमितिस्ततः ।}{yā kācid bhāvaviṣayā dvidhaivānumitis tataḥ}%
\SaPair{स्वसाध्ये कार्यभावाभ्यां सम्बन्धनियमात्तयोः ॥}{svasādhye kāryabhāvābhyāṃ sambandhaniyamāt tayoḥ}}
\bookmark[dest=sa1-198,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2415}\unichar{2414}}%
\SaBlock{\SaNum{1-198}{१९८}{1}%
\SaPair{प्रवृत्तेर्बुद्धिपूर्वत्वात्तद्भावानुपलम्भने ।}{pravṛtter buddhipūrvatvāt tadbhāvānupalambhane}%
\SaPair{प्रवर्तितव्यं नेत्युक्तानुपलब्धेः प्रमाणता ॥}{pravartitavyaṃ nety uktānupalabdheḥ pramāṇatā}}
\SaBlock{\SaNum{1-199}{१९९}{1}%
\SaPair{शास्त्राधिकारासम्बद्धा बहवोऽर्था अतीन्द्रियाः ।}{śāstrādhikārāsambaddhā bahavo 'rthā atīndriyāḥ}%
\SaPair{अलिङ्गाश्च कथं तेषामभावोऽनुपलब्धितः ॥}{aliṅgāś ca kathaṃ teṣām abhāvo 'nupalabdhitaḥ}}
\SaBlock{\SaNum{1-200}{२००}{0}%
\SaPair{सदसन्निश्चयफला नेति स्याद्वाप्रमाणता ।}{sadasanniścayaphalā neti syād vāpramāṇatā}%
\SaPair{प्रमाणमपि काचित्स्याल्लिङ्गातिशयभाविनी ॥}{pramāṇam api kācit syāl liṅgātiśayabhāvinī}}
\SaBlock{\SaNum{1-201}{२०१}{1}%
\SaPair{स्वभावज्ञापकाज्ञानस्यायं न्याय उदाहृतः ।}{svabhāvajñāpakājñānasyāyaṃ nyāya udāhṛtaḥ}%
\SaPair{कार्ये तु कारकाज्ञानमभावस्यैव साधकम् ॥}{kārye tu kārakājñānam abhāvasyaiva sādhakam}}
\SaBlock{\SaNum{1-202}{२०२}{1}%
\SaPair{स्वभावानुपलम्भश्च स्वभावेऽर्थस्य लिङ्गिनि ।}{svabhāvānupalambhaś ca svabhāve 'rthasya liṅgini}%
\SaPair{तदभावः प्रतीयेत हेतुना यदि केनचित् ॥}{tadabhāvaḥ pratīyeta hetunā yadi kenacit}}
\SaBlock{\SaNum{1-203}{२०३}{1}%
\SaPair{दृश्यस्य दर्शनाभावकारणासम्भवे सति ।}{dṛśyasya darśanābhāvakāraṇāsambhave sati}%
\SaPair{भावस्यानुपलब्धस्य भावाभावः प्रतीयते ॥}{bhāvasyānupalabdhasya bhāvābhāvaḥ pratīyate}}
\SaBlock{\SaNum{1-204}{२०४}{0}%
\SaPair{विरुद्धस्य च भावस्य भावे तद्भावबाधनात् ।}{viruddhasya ca bhāvasya bhāve tadbhāvabādhanāt}%
\SaPair{तद्विरुद्धोपलब्धौ स्यादसत्ताया विनिश्चयः ॥}{tadviruddhopalabdhau syād asattāyā viniścayaḥ}}
\bookmark[dest=sa1-205,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2406}\unichar{2411}}%
\SaBlock{\SaNum{1-205}{२०५}{1}%
\SaPair{अनादिवासनोद्भूतविकल्पपरिनिष्ठितः ।}{anādivāsanodbhūtavikalpapariniṣṭhitaḥ}%
\SaPair{शब्दार्थस्त्रिविधो धर्मो भावाभावोभयाश्रयः ॥}{śabdārthas trividho dharmo bhāvābhāvobhayāśrayaḥ}}
\SaBlock{\SaNum{1-206}{२०६}{1}%
\SaPair{तस्मिन्भावानुपादाने साध्येऽस्यानुपलम्भनम् ।}{tasmin bhāvānupādāne sādhye 'syānupalambhanam}%
\SaPair{तथा हेतुर्न तस्यैवाभावः शब्दप्रयोगतः ॥}{tathā hetur na tasyaivābhāvaḥ śabdaprayogataḥ}}
\SaBlock{\SaNum{1-207}{२०७}{1}%
\SaPair{परमार्थैकतानत्वे शब्दानामनिबन्धना ।}{paramārthaikatānatve śabdānām anibandhanā}%
\SaPair{न स्यात्प्रवृत्तिरर्थेषु दर्शनान्तरभेदिषु ॥}{na syāt pravṛttir artheṣu darśanāntarabhediṣu}}
\SaBlock{\SaNum{1-208}{२०८}{0}%
\SaPair{अतीताजातयोर्वापि न च स्यादनृतार्थता ।}{atītājātayor vāpi na ca syād anṛtārthatā}%
\SaPair{वाचः कस्याश्चिदित्येषा बौद्धार्थविषया मता ॥}{vācaḥ kasyāścid ity eṣā bauddhārthaviṣayā matā}}
\SaBlock{\SaNum{1-209}{२०९}{1}%
\SaPair{शब्दार्थापह्नवे साध्ये धर्माधारनिराकृतेः ।}{śabdārthāpahnave sādhye dharmādhāranirākṛteḥ}%
\SaPair{न साध्यः समुदायः स्यात्सिद्धो धर्मश्च केवलः ॥}{na sādhyaḥ samudāyaḥ syāt siddho dharmaś ca kevalaḥ}}
\SaBlock{\SaNum{1-210}{२१०}{1}%
\SaPair{सदसत्पक्षभेदेन शब्दार्थानपवादिभिः ।}{sadasatpakṣabhedena śabdārthānapavādibhiḥ}%
\SaPair{वस्त्वेव चिन्त्यते ह्यत्र प्रतिबद्धः फलोदयः ॥}{vastv eva cintyate hy atra pratibaddhaḥ phalodayaḥ}}
\SaBlock{\SaNum{1-211}{२११}{1}%
\SaPair{अर्थक्रियाऽसमर्थस्य विचारैः किं तदर्थिनाम् ।}{arthakriyā'samarthasya vicāraiḥ kiṃ tadarthinām}%
\SaPair{षण्ढस्य रूपवैरूप्ये कामिन्याः किं परीक्षया ॥}{ṣaṇḍhasya rūpavairūpye kāminyāḥ kiṃ parīkṣayā}}
\SaBlock{\SaNum{1-212}{२१२}{1}%
\SaPair{शब्दार्थः कल्पनाज्ञानविषयत्वेन कल्पितः ।}{śabdārthaḥ kalpanājñānaviṣayatvena kalpitaḥ}%
\SaPair{धर्मो वस्त्वाश्रयासिद्धिरस्योक्तो न्यायवादिना ॥}{dharmo vastvāśrayāsiddhir asyokto nyāyavādinā}}
\bookmark[dest=sa1-213,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2407}\unichar{2409}}%
\SaBlock{\SaNum{1-213}{२१३}{1}%
\SaPair{नान्तरीयकताभावाच्छब्दानां वस्तुभिः सह ।}{nāntarīyakatābhāvāc chabdānāṃ vastubhiḥ saha}%
\SaPair{नार्थसिद्धिस्ततस्ते हि वक्त्रभिप्रायसूचकाः ॥}{nārthasiddhis tatas te hi vaktrabhiprāyasūcakāḥ}}
\SaBlock{\SaNum{1-214}{२१४}{1}%
\SaPair{सम्बद्धानुगुणोपायं पुरुषार्थाभिधायकम् ।}{sambaddhānuguṇopāyaṃ puruṣārthābhidhāyakam}%
\SaPair{परीक्षाधिकृतं वाक्यमतोऽनधिकृतं परम् ॥}{parīkṣādhikṛtaṃ vākyam ato 'nadhikṛtaṃ param}}
\SaBlock{\SaNum{1-215}{२१५}{1}%
\SaPair{प्रत्यक्षेणानुमानेन द्विविधेनाप्यबाधनम् ।}{pratyakṣeṇānumānena dvividhenāpy abādhanam}%
\SaPair{दृष्टादृष्टार्थयोरस्याविसंवादस्तदर्थयोः ॥}{dṛṣṭādṛṣṭārthayor asyāvisaṃvādas tadarthayoḥ}}
\SaBlock{\SaNum{1-216}{२१६}{1}%
\SaPair{आप्तवादाविसंवादसामान्यादनुमानता ।}{āptavādāvisaṃvādasāmānyād anumānatā}%
\SaPair{बुद्धेरगत्याभिहिता परोक्षेऽप्यस्य गोचरे ॥}{buddher agatyābhihitā parokṣe 'py asya gocare}}
\SaBlock{\SaNum{1-217}{२१७}{1}%
\SaPair{हेयोपादेयतत्त्वस्य सोपायस्य प्रसिद्धितः ।}{heyopādeyatattvasya sopāyasya prasiddhitaḥ}%
\SaPair{प्रधानार्थाविसंवादादनुमानं परत्र वा ॥}{pradhānārthāvisaṃvādād anumānaṃ paratra vā}}
\SaBlock{\SaNum{1-218}{२१८}{1}%
\SaPair{पुरुषातिशयापेक्षं यथार्थमपरे विदुः ।}{puruṣātiśayāpekṣaṃ yathārtham apare viduḥ}%
\SaPair{इष्टोऽयमर्थः शक्येत ज्ञातुं सोऽतिशयो यदि ॥}{iṣṭo 'yam arthaḥ śakyeta jñātuṃ so 'tiśayo yadi}}
\SaBlock{\SaNum{1-219}{२१९}{1}%
\SaPair{अयमेवं न वेत्यन्यदोषा निर्दोषतापि वा ।}{ayam evaṃ na vety anyadoṣā nirdoṣatāpi vā}%
\SaPair{दुर्लभत्वात्प्रमाणानां दुर्बोधेत्यपरे विदुः ॥}{durlabhatvāt pramāṇānāṃ durbodhety apare viduḥ}}
\SaBlock{\SaNum{1-220}{२२०}{1}%
\SaPair{सर्वेषां सविपक्षत्वान्निर्ह्रासातिशयश्रिताम् ।}{sarveṣāṃ savipakṣatvān nirhrāsātiśayaśritām}%
\SaPair{सात्मीभावात्तदभ्यासाद्धीयेरन्नास्रवाः क्वचित् ॥}{sātmībhāvāt tadabhyāsād dhīyerann āsravāḥ kvacit}}
\SaBlock{\SaNum{1-221}{२२१}{1}%
\SaPair{निरुपद्रवभूतार्थस्वभावस्य विपर्ययैः ।}{nirupadravabhūtārthasvabhāvasya viparyayaiḥ}%
\SaPair{न बाधा यत्नवत्त्वेऽपि बुद्धेस्तत्पक्षपाततः ॥}{na bādhā yatnavattve 'pi buddhes tatpakṣapātataḥ}}
\SaBlock{\SaNum{1-222}{२२२}{1}%
\SaPair{सर्वासां दोषजातीनां जातिः सत्कायदर्शनात् ।}{sarvāsāṃ doṣajātīnāṃ jātiḥ satkāyadarśanāt}%
\SaPair{साविद्या तत्र तत्स्नेहस्तस्माद्द्वेषादिसम्भवः ॥}{sāvidyā tatra tatsnehas tasmād dveṣādisambhavaḥ}}
\SaBlock{\SaNum{1-223}{२२३}{1}%
\SaPair{मोहो निदानं दोषाणामत एवाभिधीयते ।}{moho nidānaṃ doṣāṇām ata evābhidhīyate}%
\SaPair{सत्कायदृष्टिरन्यत्र तत्प्रहाणे प्रहाणतः ॥}{satkāyadṛṣṭir anyatra tatprahāṇe prahāṇataḥ}}
\bookmark[dest=sa1-224,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2408}\unichar{2410}}%
\SaBlock{\SaNum{1-224}{२२४}{1}%
\SaPair{गिरां मिथ्यात्वहेतूनां दोषाणां पुरुषाश्रयात् ।}{girāṃ mithyātvahetūnāṃ doṣāṇāṃ puruṣāśrayāt}%
\SaPair{अपौरुषेयं सत्यार्थमिति केचित्प्रचक्षते ॥}{apauruṣeyaṃ satyārtham iti kecit pracakṣate}}
\SaBlock{\SaNum{1-225}{२२५}{1}%
\SaPair{गिरां सत्यत्वहेतूनां गुणानां पुरुषाश्रयात् ।}{girāṃ satyatvahetūnāṃ guṇānāṃ puruṣāśrayāt}%
\SaPair{अपौरुषेयं मिथ्यार्थं किं नेत्यन्ये प्रचक्षते ॥}{apauruṣeyaṃ mithyārthaṃ kiṃ nety anye pracakṣate}}
\SaBlock{\SaNum{1-226}{२२६}{1}%
\SaPair{अर्थज्ञापनहेतुर्हि संकेतः पुरुषाश्रयः ।}{arthajñāpanahetur hi saṃketaḥ puruṣāśrayaḥ}%
\SaPair{गिरामपौरुषेयत्वेऽप्यतो मिथ्यात्वसम्भवः ॥}{girām apauruṣeyatve 'py ato mithyātvasambhavaḥ}}
\SaBlock{\SaNum{1-227}{२२७}{1}%
\SaPair{सम्बन्धापौरुषेयत्वे स्यात्प्रतीतिरसंविदः ।}{sambandhāpauruṣeyatve syāt pratītir asaṃvidaḥ}%
\SaPair{संकेतात्तदभिव्यक्तावसमर्थान्यकल्पना ॥}{saṃketāt tadabhivyaktāv asamarthānyakalpanā}}
\SaBlock{\SaNum{1-228}{२२८}{1}%
\SaPair{गिरामेकार्थनियमे न स्यादर्थान्तरे गतिः ।}{girām ekārthaniyame na syād arthāntare gatiḥ}%
\SaPair{अनेकार्थाभिसम्बन्धे विरुद्धव्यक्तिसम्भवः ॥}{anekārthābhisambandhe viruddhavyaktisambhavaḥ}}
\SaBlock{\SaNum{1-229}{२२९}{1}%
\SaPair{अपौरुषेयतायाश्च व्यर्था स्यात्परिकल्पना ।}{apauruṣeyatāyāś ca vyarthā syāt parikalpanā}%
\SaPair{वाच्यश्च हेतुर्भिन्नानां सम्बन्धस्य व्यवस्थितेः ॥}{vācyaś ca hetur bhinnānāṃ sambandhasya vyavasthiteḥ}}
\SaBlock{\SaNum{1-230}{२३०}{1}%
\SaPair{असंस्कार्यतया पुम्भिः सर्वथा स्यान्निरर्थता ।}{asaṃskāryatayā pumbhiḥ sarvathā syān nirarthatā}%
\SaPair{संस्कारोपगमे मुख्यं गजस्नानमिदं भवेत् ॥}{saṃskāropagame mukhyaṃ gajasnānam idaṃ bhavet}}
\SaBlock{\SaNum{1-231}{२३१}{1}%
\SaPair{सम्बन्धिनामनित्यत्वान्न सम्बन्धेऽस्ति नित्यता ।}{sambandhinām anityatvān na sambandhe 'sti nityatā}%
\SaPair{अर्थैरतः स शब्दानां संस्कार्यः पुरुषैर्धिया ॥}{arthair ataḥ sa śabdānāṃ saṃskāryaḥ puruṣair dhiyā}}
\SaBlock{\SaNum{1-232}{२३२}{1}%
\SaPair{अर्थैरेव सहोत्पादे न स्वभावविपर्ययः ।}{arthair eva sahotpāde na svabhāvaviparyayaḥ}%
\SaPair{शब्देषु युक्तः सम्बन्धे नायं दोषो विकल्पिते ॥}{śabdeṣu yuktaḥ sambandhe nāyaṃ doṣo vikalpite}}
\SaBlock{\SaNum{1-233}{२३३}{1}%
\SaPair{नित्यत्वादाश्रयापायेऽप्यनाशो यदि जातिवत् ।}{nityatvād āśrayāpāye 'py anāśo yadi jātivat}%
\SaPair{नित्येष्वाश्रयसामर्थ्यं किं येनेष्टः स आश्रयः ॥}{nityeṣv āśrayasāmarthyaṃ kiṃ yeneṣṭaḥ sa āśrayaḥ}}
\SaBlock{\SaNum{1-234}{२३४}{1}%
\SaPair{ज्ञानोत्पादनहेतूनां सम्बन्धात्सहकारिणाम् ।}{jñānotpādanahetūnāṃ sambandhāt sahakāriṇām}%
\SaPair{तदुत्पादनयोग्यत्वेनोत्पत्तिर्व्यक्तिरिष्यते ॥}{tadutpādanayogyatvenotpattir vyaktir iṣyate}}
\SaBlock{\SaNum{1-235}{२३५}{1}%
\SaPair{घटादिष्वपि युक्तिज्ञैरविशेषेऽविकारिणाम् ।}{ghaṭādiṣv api yuktijñair aviśeṣe 'vikāriṇām}%
\SaPair{व्यञ्जकैः स्वैः कृतः कोऽर्थो व्यक्तास्तैस्ते यतो मताः ॥}{vyañjakaiḥ svaiḥ kṛtaḥ ko 'rtho vyaktās tais te yato matāḥ}}
\SaBlock{\SaNum{1-236}{२३६}{1}%
\SaPair{सम्बन्धस्य च वस्तुत्वे स्याद्भेदाद्बुद्धिचित्रता ।}{sambandhasya ca vastutve syād bhedād buddhicitratā}%
\SaPair{ताभ्यामभेदे तावेव नातोऽन्या वस्तुनो गतिः ॥}{tābhyām abhede tāv eva nāto 'nyā vastuno gatiḥ}}
\SaBlock{\SaNum{1-237}{२३७}{1}%
\SaPair{भिन्नत्वाद्वस्तुरूपस्य सम्बन्धः कल्पनाकृतः ।}{bhinnatvād vasturūpasya sambandhaḥ kalpanākṛtaḥ}%
\SaPair{सद्द्रव्यं स्यात्पराधीनं सम्बन्धोऽन्यस्य वा कथम् ॥}{sad dravyaṃ syāt parādhīnaṃ sambandho 'nyasya vā katham}}
\bookmark[dest=sa1-238,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2409}\unichar{2414}}%
\SaBlock{\SaNum{1-238}{२३८}{1}%
\SaPair{वर्णा निरर्थकाः सन्तः पदादि परिकल्पितम् ।}{varṇā nirarthakāḥ santaḥ padādi parikalpitam}%
\SaPair{अवस्तुनि कथं वृत्तिः सम्बन्धस्यास्य वस्तुनः ॥}{avastuni kathaṃ vṛttiḥ sambandhasyāsya vastunaḥ}}
\SaBlock{\SaNum{1-239}{२३९}{1}%
\SaPair{अपौरुषेयतापीष्टा कर्तॄणामस्मृतेः किल ।}{apauruṣeyatāpīṣṭā kartṝṇām asmṛteḥ kila}%
\SaPair{सन्त्यस्याप्यनुवक्तार इति धिग्व्यापकं तमः ॥}{santy asyāpy anuvaktāra iti dhig vyāpakaṃ tamaḥ}}
\SaBlock{\SaNum{1-240}{२४०}{1}%
\SaPair{यथायमन्यतोऽश्रुत्वा नेमं वर्णपदक्रमम् ।}{yathāyam anyato 'śrutvā nemaṃ varṇapadakramam}%
\SaPair{वक्तुं समर्थः पुरुषस्तथान्योऽपीति कश्चन ॥}{vaktuṃ samarthaḥ puruṣas tathānyo 'pīti kaścana}}
\SaBlock{\SaNum{1-241}{२४१}{1}%
\SaPair{अन्यो वा रचितो ग्रन्थः सम्प्रदायादृते परैः ।}{anyo vā racito granthaḥ sampradāyād ṛte paraiḥ}%
\SaPair{दृष्टः कोऽभिहितो येन सोऽप्येवं नानुमीयते ॥}{dṛṣṭaḥ ko 'bhihito yena so 'py evaṃ nānumīyate}}
\SaBlock{\SaNum{1-242}{२४२}{1}%
\SaPair{यज्जातीयो यतः सिद्धः स तस्मादग्निकाष्ठवत् ।}{yajjātīyo yataḥ siddhaḥ sa tasmād agnikāṣṭhavat}%
\SaPair{अदृष्टहेतुरन्योऽप्यविशिष्टः सम्प्रतीयते ॥}{adṛṣṭahetur anyo 'py aviśiṣṭaḥ sampratīyate}}
\SaBlock{\SaNum{1-243}{२४३}{1}%
\SaPair{तत्राप्रदर्श्य ये भेदं कार्यसामान्यदर्शनात् ।}{tatrāpradarśya ye bhedaṃ kāryasāmānyadarśanāt}%
\SaPair{हेतवः प्रवितन्यन्ते सर्वे ते व्यभिचारिणः ॥}{hetavaḥ pravitanyante sarve te vyabhicāriṇaḥ}}
\SaBlock{\SaNum{1-244}{२४४}{1}%
\SaPair{सर्वथानादिता सिध्येदेवं नापुरुषाश्रयः ।}{sarvathānāditā sidhyed evaṃ nāpuruṣāśrayaḥ}%
\SaPair{तस्मादपौरुषेयत्वे स्यादन्योऽप्यनराश्रयः ॥}{tasmād apauruṣeyatve syād anyo 'py anarāśrayaḥ}}
\SaBlock{\SaNum{1-245}{२४५}{1}%
\SaPair{म्लेच्छादिव्यवहाराणां नास्तिक्यवचसामपि ।}{mlecchādivyavahārāṇāṃ nāstikyavacasām api}%
\SaPair{अनादित्वात्तथाभावः पूर्वसंस्कारसन्ततेः ॥}{anāditvāt tathābhāvaḥ pūrvasaṃskārasantateḥ}}
\SaBlock{\SaNum{1-246}{२४६}{1}%
\SaPair{तादृशेऽपौरुषेयत्वे कः सिद्धेऽपि गुणो भवेत् ।}{tādṛśe 'pauruṣeyatve kaḥ siddhe 'pi guṇo bhavet}%
\SaPair{अर्थसंस्कारभेदानां दर्शनात्संशयः पुनः ॥}{arthasaṃskārabhedānāṃ darśanāt saṃśayaḥ punaḥ}}
\bookmark[dest=sa1-247,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2410}\unichar{2413}}%
\SaBlock{\SaNum{1-247}{२४७}{1}%
\SaPair{अन्याविशेषाद्वर्णानां साधने किं फलं भवेत् ।}{anyāviśeṣād varṇānāṃ sādhane kiṃ phalaṃ bhavet}%
\SaPair{वाक्यं न भिन्नं वर्णेभ्यो विद्यतेऽनुपलम्भनात् ॥}{vākyaṃ na bhinnaṃ varṇebhyo vidyate 'nupalambhanāt}}
\SaBlock{\SaNum{1-248}{२४८}{1}%
\SaPair{अनेकावयवात्मत्वे पृथक्तेषां निरर्थता ।}{anekāvayavātmatve pṛthak teṣāṃ nirarthatā}%
\SaPair{अतद्रूपे च ताद्रूप्यं कल्पितं सिंहतादिवत् ॥}{atadrūpe ca tādrūpyaṃ kalpitaṃ siṃhatādivat}}
\SaBlock{\SaNum{1-249}{२४९}{1}%
\SaPair{प्रत्येकं सार्थकत्वेऽपि मिथ्यानेकत्वकल्पना ।}{pratyekaṃ sārthakatve 'pi mithyānekatvakalpanā}%
\SaPair{एकावयवगत्या च वाक्यार्थप्रतिपद्भवेत् ॥}{ekāvayavagatyā ca vākyārthapratipad bhavet}}
\SaBlock{\SaNum{1-250}{२५०}{1}%
\SaPair{सकृच्छ्रुतौ च सर्वेषां कालभेदो न युज्यते ।}{sakṛc chrutau ca sarveṣāṃ kālabhedo na yujyate}%
\SaPair{एकत्वेऽपि ह्यभिन्नस्य क्रमशो गत्यसम्भवात् ॥}{ekatve 'pi hy abhinnasya kramaśo gatyasambhavāt}}
\SaBlock{\SaNum{1-251}{२५१}{1}%
\SaPair{अनित्यं यत्नसम्भूतं पौरुषेयं कथं न तत् ।}{anityaṃ yatnasambhūtaṃ pauruṣeyaṃ kathaṃ na tat}%
\SaPair{नित्योपलब्धिर्नित्यत्वेऽप्यनावरणसम्भवात् ॥}{nityopalabdhir nityatve 'py anāvaraṇasambhavāt}}
\SaBlock{\SaNum{1-252}{२५२}{1}%
\SaPair{अश्रुतिर्विकलत्वाच्चेत्कस्यचित्सहकारिणः ।}{aśrutir vikalatvāc cet kasyacit sahakāriṇaḥ}%
\SaPair{काममन्यप्रतीक्षास्तु नियमस्तु विरुध्यते ॥}{kāmam anyapratīkṣāstu niyamas tu virudhyate}}
\SaBlock{\SaNum{1-253}{२५३}{1}%
\SaPair{सर्वत्रानुपलम्भः स्यात्तेषामव्यापिता यदि ।}{sarvatrānupalambhaḥ syāt teṣām avyāpitā yadi}%
\SaPair{सर्वेषामुपलम्भः स्याद्युगपद्व्यापिता यदि ॥}{sarveṣām upalambhaḥ syād yugapad vyāpitā yadi}}
\SaBlock{\SaNum{1-254}{२५४}{1}%
\SaPair{संस्कृतस्योपलम्भे च कः संस्कर्ताऽविकारिणः ।}{saṃskṛtasyopalambhe ca kaḥ saṃskartā 'vikāriṇaḥ}%
\SaPair{इन्द्रियस्य हि संस्कारः शृणुयान्निखिलं च तत् ॥}{indriyasya hi saṃskāraḥ śṛṇuyān nikhilaṃ ca tat}}
\SaBlock{\SaNum{1-255}{२५५}{1}%
\SaPair{संस्कारभेदाद्भिन्नत्वादेकार्थनियमो यदि ।}{saṃskārabhedād bhinnatvād ekārthaniyamo yadi}%
\SaPair{अनेकशब्दसंघाते श्रुतिः कलकले कथम् ॥}{anekaśabdasaṃghāte śrutiḥ kalakale katham}}
\SaBlock{\SaNum{1-256}{२५६}{1}%
\SaPair{ध्वनयः केवलं तत्र श्रूयन्ते चेन्न वाचकाः ।}{dhvanayaḥ kevalaṃ tatra śrūyante cen na vācakāḥ}%
\SaPair{ध्वनिभ्यो भिन्नमस्तीति श्रद्धेयमतिबह्विदम् ॥}{dhvanibhyo bhinnam astīti śraddheyam atibahv idam}}
\SaBlock{\SaNum{1-257}{२५७}{1}%
\SaPair{स्थितेष्वन्येषु शब्देषु श्रूयते वाचकः कथम् ।}{sthiteṣv anyeṣu śabdeṣu śrūyate vācakaḥ katham}%
\SaPair{कथं वा शक्तिनियमाद्भिन्नध्वनिगतिर्भवेत् ॥}{kathaṃ vā śaktiniyamād bhinnadhvanigatir bhavet}}
\SaBlock{\SaNum{1-258}{२५८}{1}%
\SaPair{ध्वनयः सम्मता यैस्ते दोषैः कैरप्यवाचकाः ।}{dhvanayaḥ sammatā yais te doṣaiḥ kair apy avācakāḥ}%
\SaPair{ध्वनिभिर्व्यज्यमानेऽस्मिन्वाचकेऽपि कथं न ते ॥}{dhvanibhir vyajyamāne 'smin vācake 'pi kathaṃ na te}}
\bookmark[dest=sa1-259,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2411}\unichar{2415}}%
\SaBlock{\SaNum{1-259}{२५९}{1}%
\SaPair{वर्णानुपूर्वी वाक्यं चेन्न वर्णानामभेदतः ।}{varṇānupūrvī vākyaṃ cen na varṇānām abhedataḥ}%
\SaPair{तेषां च न व्यवस्थानं क्रमान्तरविरोधतः ॥}{teṣāṃ ca na vyavasthānaṃ kramāntaravirodhataḥ}}
\SaBlock{\SaNum{1-260}{२६०}{1}%
\SaPair{देशकालक्रमाभावो व्याप्तिनित्यत्ववर्णनात् ।}{deśakālakramābhāvo vyāptinityatvavarṇanāt}%
\SaPair{अनित्याव्यापितायां च दोषः प्रागेव कीर्तितः ॥}{anityāvyāpitāyāṃ ca doṣaḥ prāg eva kīrtitaḥ}}
\SaBlock{\SaNum{1-261}{२६१}{1}%
\SaPair{व्यक्तिक्रमोऽपि वाक्यं न नित्यव्यक्तिनिराकृतेः ।}{vyaktikramo 'pi vākyaṃ na nityavyaktinirākṛteḥ}%
\SaPair{व्यापारादेव तत्सिद्धेः करणानां च कार्यता ॥}{vyāpārād eva tatsiddheḥ karaṇānāṃ ca kāryatā}}
\SaBlock{\SaNum{1-262}{२६२}{1}%
\SaPair{स्वज्ञानेनान्यधीहेतुः सिद्धेऽर्थे व्यञ्जको मतः ।}{svajñānenānyadhīhetuḥ siddhe 'rthe vyañjako mataḥ}%
\SaPair{यथा दीपोऽन्यथा वापि को विशेषोऽस्य कारकात् ॥}{yathā dīpo 'nyathā vāpi ko viśeṣo 'sya kārakāt}}
\SaBlock{\SaNum{1-263}{२६३}{1}%
\SaPair{करणानां समग्राणां व्यापारादुपलब्धितः ।}{karaṇānāṃ samagrāṇāṃ vyāpārād upalabdhitaḥ}%
\SaPair{नियमेन च कार्यत्वं व्यञ्जके तदसम्भवात् ॥}{niyamena ca kāryatvaṃ vyañjake tadasambhavāt}}
\SaBlock{\SaNum{1-264}{२६४}{1}%
\SaPair{तद्रूपावरणानां च व्यक्तिस्ते विगमो यदि ।}{tadrūpāvaraṇānāṃ ca vyaktis te vigamo yadi}%
\SaPair{अभावे करणग्रामसामर्थ्यं किं नु तद्भवेत् ॥}{abhāve karaṇagrāmasāmarthyaṃ kiṃ nu tad bhavet}}
\SaBlock{\SaNum{1-265}{२६५}{1}%
\SaPair{शब्दाविशेषादन्येषामपि व्यक्तिः प्रसज्यते ।}{śabdāviśeṣād anyeṣām api vyaktiḥ prasajyate}%
\SaPair{तथाभ्युपगमे सर्वकारणानां निरर्थता ॥}{tathābhyupagame sarvakāraṇānāṃ nirarthatā}}
\SaBlock{\SaNum{1-266}{२६६}{1}%
\SaPair{साधनं प्रत्यभिज्ञानं सत्प्रयोगादि यन्मतम् ।}{sādhanaṃ pratyabhijñānaṃ satprayogādi yan matam}%
\SaPair{अनुदाहरणं सर्वभावानां क्षणभङ्गतः ॥}{anudāharaṇaṃ sarvabhāvānāṃ kṣaṇabhaṅgataḥ}}
\SaBlock{\SaNum{1-267}{२६७}{1}%
\SaPair{दूष्यः कुहेतुरन्योऽपि बुद्धेरपुरुषाश्रये ।}{dūṣyaḥ kuhetur anyo 'pi buddher apuruṣāśraye}%
\SaPair{बाधाभ्युपेतप्रत्यक्षप्रतीतानुमितैः समम् ॥}{bādhābhyupetapratyakṣapratītānumitaiḥ samam}}
\SaBlock{\SaNum{1-268}{२६८}{1}%
\SaPair{आनुपूर्व्याश्च वर्णेभ्यो भेदः स्फोटेन चिन्तितः ।}{ānupūrvyāś ca varṇebhyo bhedaḥ sphoṭena cintitaḥ}%
\SaPair{कल्पनारोपिता सा स्यात्कथं वाऽपुरुषाश्रया ॥}{kalpanāropitā sā syāt kathaṃ vā 'puruṣāśrayā}}
\bookmark[dest=sa1-269,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2412}\unichar{2415}}%
\SaBlock{\SaNum{1-269}{२६९}{1}%
\SaPair{सत्तामात्रानुबन्धित्वान्नाशस्यानित्यता ध्वनेः ।}{sattāmātrānubandhitvān nāśasyānityatā dhvaneḥ}%
\SaPair{अग्नेरर्थान्तरोत्पत्तौ भवेत्काष्ठस्य दर्शनम् ॥}{agner arthāntarotpattau bhavet kāṣṭhasya darśanam}}
\SaBlock{\SaNum{1-270}{२७०}{1}%
\SaPair{अविनाशात्स एवास्य विनाश इति चेत्कथम् ।}{avināśāt sa evāsya vināśa iti cet katham}%
\SaPair{अन्योऽन्यस्य विनाशोऽस्तु काष्ठं कस्मान्न दृश्यते ॥}{anyo 'nyasya vināśo 'stu kāṣṭhaṃ kasmān na dṛśyate}}
\SaBlock{\SaNum{1-271}{२७१}{0}%
\SaPair{तत्परिग्रहतश्चेन्न तेनानावरणं यतः ।}{tatparigrahataś cen na tenānāvaraṇaṃ yataḥ}%
\SaPair{विनाशस्य विनाशित्वं स्यादुत्पत्तेस्ततः पुनः ॥}{vināśasya vināśitvaṃ syād utpattes tataḥ punaḥ}}
\SaBlock{\SaNum{1-272}{२७२}{1}%
\SaPair{काष्ठस्य दर्शनं हन्तृघाते चैत्रापुनर्भवः ।}{kāṣṭhasya darśanaṃ hantṛghāte caitrāpunarbhavaḥ}%
\SaPair{यथात्राप्येवमिति चेद्धन्तुर्नामरणत्वतः ॥}{yathātrāpy evam iti ced dhantur nāmaraṇatvataḥ}}
\SaBlock{\SaNum{1-273}{२७३}{1}%
\SaPair{अनन्यत्वेऽपि नाशस्य स्यान्नाशः काष्ठमेव तु ।}{ananyatve 'pi nāśasya syān nāśaḥ kāṣṭham eva tu}%
\SaPair{तस्य सत्त्वादहेतुत्वं नातोऽन्या विद्यते गतिः ॥}{tasya sattvād ahetutvaṃ nāto 'nyā vidyate gatiḥ}}
\SaBlock{\SaNum{1-274}{२७४}{1}%
\SaPair{अहेतुत्वेऽपि नाशस्य नित्यत्वाद्भावनाशयोः ।}{ahetutve 'pi nāśasya nityatvād bhāvanāśayoḥ}%
\SaPair{सहभावप्रसङ्गश्चेदसतो नित्यता कुतः ॥}{sahabhāvaprasaṅgaś ced asato nityatā kutaḥ}}
\SaBlock{\SaNum{1-275}{२७५}{1}%
\SaPair{असत्त्वेऽभावनाशित्वप्रसङ्गोऽपि न युज्यते ।}{asattve 'bhāvanāśitvaprasaṅgo 'pi na yujyate}%
\SaPair{यस्माद्भावस्य नाशेन न विनाशनमिष्यते ॥}{yasmād bhāvasya nāśena na vināśanam iṣyate}}
\SaBlock{\SaNum{1-276}{२७६}{1}%
\SaPair{नश्यन्भावोऽपरापेक्ष इति तज्ज्ञापनाय सा ।}{naśyan bhāvo 'parāpekṣa iti tajjñāpanāya sā}%
\SaPair{अवस्थाऽहेतुरुक्तास्या भेदमारोप्य चेतसा ॥}{avasthā 'hetur uktāsyā bhedam āropya cetasā}}
\SaBlock{\SaNum{1-277}{२७७}{1}%
\SaPair{स्वतोऽपि भावेऽभावस्य विकल्पश्चेदयं समः ।}{svato 'pi bhāve 'bhāvasya vikalpaś ced ayaṃ samaḥ}%
\SaPair{न तस्य किंचिद्भवति न भवत्येव केवलम् ॥}{na tasya kiṃcid bhavati na bhavaty eva kevalam}}
\SaBlock{\SaNum{1-278}{२७८}{1}%
\SaPair{भावे ह्येष विकल्पः स्याद्विधेर्वस्त्वनुरोधतः ।}{bhāve hy eṣa vikalpaḥ syād vidher vastvanurodhataḥ}%
\SaPair{न भावो भवतीत्युक्तमभावो भवतीत्यपि ॥}{na bhāvo bhavatīty uktam abhāvo bhavatīty api}}
\SaBlock{\SaNum{1-279}{२७९}{1}%
\SaPair{अपेक्ष्येत परः कार्यं यदि विद्येत किंचन ।}{apekṣyeta paraḥ kāryaṃ yadi vidyeta kiṃcana}%
\SaPair{यदकिंचित्करं वस्तु किं केनचिदपेक्ष्यते ॥}{yad akiṃcitkaraṃ vastu kiṃ kenacid apekṣyate}}
\SaBlock{\SaNum{1-280}{२८०}{0}%
\SaPair{एतेनाहेतुकत्वेऽपि ह्यभूत्वा नाशभावतः ।}{etenāhetukatve 'pi hy abhūtvā nāśabhāvataḥ}%
\SaPair{सत्तानाशित्वदोषस्य प्रत्याख्यातं प्रसञ्जनम् ॥}{sattānāśitvadoṣasya pratyākhyātaṃ prasañjanam}}
\SaBlock{\SaNum{1-281}{२८१}{1}%
\SaPair{यथा केषांचिदेवेष्टः प्रतिघो जन्मिनां तथा ।}{yathā keṣāṃcid eveṣṭaḥ pratigho janmināṃ tathā}%
\SaPair{नाशः स्वभावो भावानां नानुत्पत्तिमतां यदि ॥}{nāśaḥ svabhāvo bhāvānāṃ nānutpattimatāṃ yadi}}
\SaBlock{\SaNum{1-282}{२८२}{1}%
\SaPair{स्वभावनियमाद्धेतोः स्वभावनियमः फले ।}{svabhāvaniyamād dhetoḥ svabhāvaniyamaḥ phale}%
\SaPair{नानित्ये रूपभेदोऽस्ति भेदकानामभावतः ॥}{nānitye rūpabhedo 'sti bhedakānām abhāvataḥ}}
\bookmark[dest=sa1-283,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2414}\unichar{2409}}%
\SaBlock{\SaNum{1-283}{२८३}{1}%
\SaPair{प्रत्याख्येयात एवैषां सम्बन्धस्यापि नित्यता ।}{pratyākhyeyāta evaiṣāṃ sambandhasyāpi nityatā}%
\SaPair{सम्बन्धदोषैः प्रागुक्तैः शब्दशक्तिश्च दूषिता ॥}{sambandhadoṣaiḥ prāg uktaiḥ śabdaśaktiś ca dūṣitā}}
\SaBlock{\SaNum{1-284}{२८४}{1}%
\SaPair{नापौरुषेयमित्येव यथार्थज्ञानसाधनम् ।}{nāpauruṣeyam ity eva yathārthajñānasādhanam}%
\SaPair{दृष्टोऽन्यथापि वह्न्यादिरदुष्टः पुरुषागसा ॥}{dṛṣṭo 'nyathāpi vahnyādir aduṣṭaḥ puruṣāgasā}}
\SaBlock{\SaNum{1-285}{२८५}{1}%
\SaPair{न ज्ञानहेतुतैव स्यात्तस्मिन्नकृतके मते ।}{na jñānahetutaiva syāt tasminn akṛtake mate}%
\SaPair{नित्येभ्यो वस्तुसामर्थ्यान्न हि जन्मास्ति कस्यचित् ॥}{nityebhyo vastusāmarthyān na hi janmāsti kasyacit}}
\SaBlock{\SaNum{1-286}{२८६}{1}%
\SaPair{विकल्पवासनोद्भूताः समारोपितगोचराः ।}{vikalpavāsanodbhūtāḥ samāropitagocarāḥ}%
\SaPair{जायन्ते बुद्धयस्तत्र केवलं नार्थगोचराः ॥}{jāyante buddhayas tatra kevalaṃ nārthagocarāḥ}}
\SaBlock{\SaNum{1-287}{२८७}{1}%
\SaPair{मिथ्यात्वं कृतकेष्वेव दृष्टमित्यकृतं वचः ।}{mithyātvaṃ kṛtakeṣv eva dṛṣṭam ity akṛtaṃ vacaḥ}%
\SaPair{सत्यार्थं व्यतिरेकस्य विरोधिव्यापनाद्यदि ॥}{satyārthaṃ vyatirekasya virodhivyāpanād yadi}}
\SaBlock{\SaNum{1-288}{२८८}{1}%
\SaPair{हेतावसम्भवेऽनुक्ते भावस्तस्यापि शङ्क्यते ।}{hetāv asambhave 'nukte bhāvas tasyāpi śaṅkyate}%
\SaPair{विरुद्धानां पदार्थानामपि व्यापकदर्शनात् ॥}{viruddhānāṃ padārthānām api vyāpakadarśanāt}}
\SaBlock{\SaNum{1-289}{२८९}{1}%
\SaPair{नासत्तासिद्धिरित्युक्तं सर्वतोऽनुपलम्भनात् ।}{nāsattāsiddhir ity uktaṃ sarvato 'nupalambhanāt}%
\SaPair{असिद्धायामसत्तायां सन्दिग्धा व्यतिरेकिता ॥}{asiddhāyām asattāyāṃ sandigdhā vyatirekitā}}
\SaBlock{\SaNum{1-290}{२९०}{1}%
\SaPair{अन्वयो व्यतिरेको वा सत्त्वं वा साध्यधर्मिणि ।}{anvayo vyatireko vā sattvaṃ vā sādhyadharmiṇi}%
\SaPair{तन्निश्चयफलैर्ज्ञानैः सिध्यन्ति यदि साधनम् ॥}{tanniścayaphalair jñānaiḥ sidhyanti yadi sādhanam}}
\SaBlock{\SaNum{1-291}{२९१}{1}%
\SaPair{यत्र साध्यविपक्षस्य वर्ण्यते व्यतिरेकिता ।}{yatra sādhyavipakṣasya varṇyate vyatirekitā}%
\SaPair{स एवास्य सपक्षः स्यात्सर्वो हेतुरतोऽन्वयी ॥}{sa evāsya sapakṣaḥ syāt sarvo hetur ato 'nvayī}}
\bookmark[dest=sa1-292,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2415}\unichar{2408}}%
\SaBlock{\SaNum{1-292}{२९२}{1}%
\SaPair{समयत्वे हि मन्त्राणां कस्यचित्कार्यसाधनम् ।}{samayatve hi mantrāṇāṃ kasyacit kāryasādhanam}%
\SaPair{अथापि भावशक्तिः स्यादन्यत्राप्यविशेषतः ॥}{athāpi bhāvaśaktiḥ syād anyatrāpy aviśeṣataḥ}}
\SaBlock{\SaNum{1-293}{२९३}{1}%
\SaPair{क्रमस्यार्थान्तरत्वं च पूर्वमेव निराकृतम् ।}{kramasyārthāntaratvaṃ ca pūrvam eva nirākṛtam}%
\SaPair{नित्यं तदर्थसिद्धिः स्यादसामर्थ्यमपेक्षणे ॥}{nityaṃ tadarthasiddhiḥ syād asāmarthyam apekṣaṇe}}
\SaBlock{\SaNum{1-294}{२९४}{1}%
\SaPair{सर्वस्य साधनं ते स्युर्भावशक्तिर्यदीदृशी ।}{sarvasya sādhanaṃ te syur bhāvaśaktir yadīdṛśī}%
\SaPair{प्रयोक्तृभेदापेक्षा च नासंस्कार्यस्य युज्यते ॥}{prayoktṛbhedāpekṣā ca nāsaṃskāryasya yujyate}}
\SaBlock{\SaNum{1-295}{२९५}{1}%
\SaPair{संस्कार्यस्यापि भावस्य वस्तुभेदो हि भेदकः ।}{saṃskāryasyāpi bhāvasya vastubhedo hi bhedakaḥ}%
\SaPair{प्रयोक्तृभेदान्नियमः शक्तौ न समये भवेत् ॥}{prayoktṛbhedān niyamaḥ śaktau na samaye bhavet}}
\SaBlock{\SaNum{1-296}{२९६}{0}%
\SaPair{अनाधेयविशेषाणां किं कुर्वाणः प्रयोजकः ।}{anādheyaviśeṣāṇāṃ kiṃ kurvāṇaḥ prayojakaḥ}%
\SaPair{प्रयोगो यद्यभिव्यक्तिः सा प्रागेव निराकृता ॥}{prayogo yady abhivyaktiḥ sā prāg eva nirākṛtā}}
\SaBlock{\SaNum{1-297}{२९७}{1}%
\SaPair{व्यक्तिश्च बुद्धिः सा यस्मात्स फलैर्यदि युज्यते ।}{vyaktiś ca buddhiḥ sā yasmāt sa phalair yadi yujyate}%
\SaPair{स्याच्छ्रोतुः फलसम्बन्धो वक्ता हि व्यक्तिकारणम् ॥}{syāc chrotuḥ phalasambandho vaktā hi vyaktikāraṇam}}
\SaBlock{\SaNum{1-298}{२९८}{1}%
\SaPair{अनभिव्यक्तशब्दानां करणानां प्रयोजनम् ।}{anabhivyaktaśabdānāṃ karaṇānāṃ prayojanam}%
\SaPair{मनोजपो वा व्यर्थः स्याच्छब्दो हि श्रोत्रगोचरः ॥}{manojapo vā vyarthaḥ syāc chabdo hi śrotragocaraḥ}}
\SaBlock{\SaNum{1-299}{२९९}{1}%
\SaPair{पारंपर्येण तज्जत्वात्तद्व्यक्तिः सापि चेन्मतिः ।}{pāraṃparyeṇa tajjatvāt tadvyaktiḥ sāpi cen matiḥ}%
\SaPair{तेऽपि तथा स्युस्तदर्था चेदसिद्धं कल्पनान्वयात् ॥}{te 'pi tathā syus tadarthā ced asiddhaṃ kalpanānvayāt}}
\SaBlock{\SaNum{1-300}{३००}{1}%
\SaPair{स्वसामान्यस्वभावानामेकभावविवक्षया ।}{svasāmānyasvabhāvānām ekabhāvavivakṣayā}%
\SaPair{उक्तेः समयकाराणामविरोधो न वस्तुनि ॥}{ukteḥ samayakārāṇām avirodho na vastuni}}
\bookmark[dest=sa1-301,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2406}\unichar{2407}}%
\SaBlock{\SaNum{1-301}{३०१}{1}%
\SaPair{आनुपूर्व्यामसत्यां स्यात्सरो रस इति श्रुतौ ।}{ānupūrvyām asatyāṃ syāt saro rasa iti śrutau}%
\SaPair{न कार्यभेद इति चेदस्ति सा पुरुषाश्रया ॥}{na kāryabheda iti ced asti sā puruṣāśrayā}}
\SaBlock{\SaNum{1-302}{३०२}{1}%
\SaPair{यो यद्वर्णसमुत्थानज्ञानजाज्ज्ञानतो ध्वनिः ।}{yo yadvarṇasamutthānajñānajāj jñānato dhvaniḥ}%
\SaPair{जायते तदुपाधिः स श्रुत्या समवसीयते ॥}{jāyate tadupādhiḥ sa śrutyā samavasīyate}}
\SaBlock{\SaNum{1-303}{३०३}{1}%
\SaPair{तज्ज्ञानजनितज्ञानः स श्रुतावपटुश्रुतिः ।}{tajjñānajanitajñānaḥ sa śrutāv apaṭuśrutiḥ}%
\SaPair{अपेक्ष्य तत्स्मृतिं पश्चादाधत्ते स्मृतिमात्मनि ॥}{apekṣya tatsmṛtiṃ paścād ādhatte smṛtim ātmani}}
\SaBlock{\SaNum{1-304}{३०४}{1}%
\SaPair{इत्येषा पौरुषेय्येव तद्धेतुग्राहिचेतसाम् ।}{ity eṣā pauruṣeyy eva taddhetugrāhicetasām}%
\SaPair{कार्यकारणता वर्णेष्वानुपूर्वीति कथ्यते ॥}{kāryakāraṇatā varṇeṣv ānupūrvīti kathyate}}
\SaBlock{\SaNum{1-305}{३०५}{1}%
\SaPair{अन्यदेव ततो रूपं तद्वर्णानां पदं पदम् ।}{anyad eva tato rūpaṃ tad varṇānāṃ padaṃ padam}%
\SaPair{कर्तृसंस्कारतो भिन्नं सहितं कार्यभेदकृत् ॥}{kartṛsaṃskārato bhinnaṃ sahitaṃ kāryabhedakṛt}}
\SaBlock{\SaNum{1-306}{३०६}{1}%
\SaPair{सा चानुपूर्वी वर्णानां प्रवृत्ता रचनाकृतः ।}{sā cānupūrvī varṇānāṃ pravṛttā racanākṛtaḥ}%
\SaPair{इच्छाऽविरुद्धसिद्धीनां स्थितक्रमविरोधतः ॥}{icchā'viruddhasiddhīnāṃ sthitakramavirodhataḥ}}
\SaBlock{\SaNum{1-307}{३०७}{1}%
\SaPair{कार्यकारणतासिद्धेः पुंसां वर्णक्रमस्य च ।}{kāryakāraṇatāsiddheḥ puṃsāṃ varṇakramasya ca}%
\SaPair{सर्वो वर्णक्रमः पुम्भ्यो दहनेन्धनयुक्तिवत् ॥}{sarvo varṇakramaḥ pumbhyo dahanendhanayuktivat}}
\SaBlock{\SaNum{1-308}{३०८}{1}%
\SaPair{असाधारणता सिद्धा मन्त्राख्यक्रमकारिणाम् ।}{asādhāraṇatā siddhā mantrākhyakramakāriṇām}%
\SaPair{पुंसां ज्ञानप्रभावाभ्यामन्येषां तदभावतः ॥}{puṃsāṃ jñānaprabhāvābhyām anyeṣāṃ tadabhāvataḥ}}
\SaBlock{\SaNum{1-309}{३०९}{1}%
\SaPair{येऽपि तन्त्रविदः केचिन्मन्त्रान्कांश्चन कुर्वते ।}{ye 'pi tantravidaḥ kecin mantrān kāṃścana kurvate}%
\SaPair{प्रभुप्रभावस्तेषां स तदुक्तन्यायवृत्तितः ॥}{prabhuprabhāvas teṣāṃ sa taduktanyāyavṛttitaḥ}}
\SaBlock{\SaNum{1-310}{३१०}{1}%
\SaPair{कृतकाः पौरुषेयाश्च वाच्या मन्त्राः फलेप्सुना ।}{kṛtakāḥ pauruṣeyāś ca vācyā mantrāḥ phalepsunā}%
\SaPair{अशक्तिसाधनं पुंसामनेनैव निराकृतम् ॥}{aśaktisādhanaṃ puṃsām anenaiva nirākṛtam}}
\SaBlock{\SaNum{1-311}{३११}{1}%
\SaPair{बुद्धीन्द्रियोक्तिपुंस्त्वादि साधनं यत्तु वर्ण्यते ।}{buddhīndriyoktipuṃstvādi sādhanaṃ yat tu varṇyate}%
\SaPair{प्रमाणाभं यथार्थास्ति न हि शेषवतो गतिः ॥}{pramāṇābhaṃ yathārthāsti na hi śeṣavato gatiḥ}}
\bookmark[dest=sa1-312,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2407}\unichar{2408}}%
\SaBlock{\SaNum{1-312}{३१२}{1}%
\SaPair{अर्थोऽयं नायमर्थो न इति शब्दा वदन्ति न ।}{artho 'yaṃ nāyam artho na iti śabdā vadanti na}%
\SaPair{कल्प्योऽयमर्थः पुरुषैस्ते च रागादिसंयुताः ॥}{kalpyo 'yam arthaḥ puruṣais te ca rāgādisaṃyutāḥ}}
\SaBlock{\SaNum{1-313}{३१३}{1}%
\SaPair{तत्रैकस्तत्त्वविन्नान्य इति भेदश्च किंकृतः ।}{tatraikas tattvavin nānya iti bhedaś ca kiṃkṛtaḥ}%
\SaPair{तद्वत्पुंस्त्वे कथमपि ज्ञानी कश्चित्कथं न वः ॥}{tadvat puṃstve katham api jñānī kaścit kathaṃ na vaḥ}}
\SaBlock{\SaNum{1-314}{३१४}{1}%
\SaPair{यस्य प्रमाणसंवादि वचनं सोऽर्थविद्यदि ।}{yasya pramāṇasaṃvādi vacanaṃ so 'rthavid yadi}%
\SaPair{न ह्यत्यन्तपरोक्षेषु प्रमाणस्यास्ति सम्भवः ॥}{na hy atyantaparokṣeṣu pramāṇasyāsti sambhavaḥ}}
\SaBlock{\SaNum{1-315}{३१५}{1}%
\SaPair{यस्य प्रमाणसंवादि वचनं तत्कृतं वचः ।}{yasya pramāṇasaṃvādi vacanaṃ tatkṛtaṃ vacaḥ}%
\SaPair{स आगम इति प्राप्तं निरर्थापौरुषेयता ॥}{sa āgama iti prāptaṃ nirarthāpauruṣeyatā}}
\SaBlock{\SaNum{1-316}{३१६}{1}%
\SaPair{यद्यत्यन्तपरोक्षेऽर्थेऽनागमज्ञानसम्भवः ।}{yady atyantaparokṣe 'rthe 'nāgamajñānasambhavaḥ}%
\SaPair{अतीन्द्रियार्थवित्कश्चिदस्तीत्यभिमतं भवेत् ॥}{atīndriyārthavit kaścid astīty abhimataṃ bhavet}}
\SaBlock{\SaNum{1-317}{३१७}{1}%
\SaPair{स्वयं रागादिमान्नार्थं वेत्ति वेदस्य नान्यतः ।}{svayaṃ rāgādimān nārthaṃ vetti vedasya nānyataḥ}%
\SaPair{न वेदयति वेदोऽपि वेदार्थस्य कुतो गतिः ॥}{na vedayati vedo 'pi vedārthasya kuto gatiḥ}}
\SaBlock{\SaNum{1-318}{३१८}{1}%
\SaPair{तेनाग्निहोत्रं जुहुयात्स्वर्गकाम इति श्रुतौ ।}{tenāgnihotraṃ juhuyāt svargakāma iti śrutau}%
\SaPair{खादेच्छ्वमांसमित्येष नार्थ इत्यत्र का प्रमा ॥}{khādec chvamāṃsam ity eṣa nārtha ity atra kā pramā}}
\SaBlock{\SaNum{1-319}{३१९}{1}%
\SaPair{प्रसिद्धो लोकवादश्चेत्तत्र कोऽतीन्द्रियार्थदृक् ।}{prasiddho lokavādaś cet tatra ko 'tīndriyārthadṛk}%
\SaPair{अनेकार्थेषु शब्देषु येनार्थोऽयं विवेचितः ॥}{anekārtheṣu śabdeṣu yenārtho 'yaṃ vivecitaḥ}}
\SaBlock{\SaNum{1-320}{३२०}{1}%
\SaPair{स्वर्गोर्वश्यादिशब्दश्च दृष्टोऽरूढार्थवाचकः ।}{svargorvaśyādiśabdaś ca dṛṣṭo 'rūḍhārthavācakaḥ}%
\SaPair{शब्दान्तरेषु तादृक्षु तादृश्येवास्तु कल्पना ॥}{śabdāntareṣu tādṛkṣu tādṛśy evāstu kalpanā}}
\SaBlock{\SaNum{1-321}{३२१}{1}%
\SaPair{प्रसिद्धिश्च नृणां वादः प्रमाणं स च नेष्यते ।}{prasiddhiś ca nṛṇāṃ vādaḥ pramāṇaṃ sa ca neṣyate}%
\SaPair{ततश्च भूयोऽर्थगतिः किमेतद्द्विष्टकामितम् ॥}{tataś ca bhūyo 'rthagatiḥ kim etad dviṣṭakāmitam}}
\SaBlock{\SaNum{1-322}{३२२}{1}%
\SaPair{अथ प्रसिद्धिमुल्लङ्घ्य कल्पने न निबन्धनम् ।}{atha prasiddhim ullaṅghya kalpane na nibandhanam}%
\SaPair{प्रसिद्धेरप्रमाणत्वात्तद्ग्रहे किं निबन्धनम् ॥}{prasiddher apramāṇatvāt tadgrahe kiṃ nibandhanam}}
\SaBlock{\SaNum{1-323}{३२३}{1}%
\SaPair{उत्पादिता प्रसिद्ध्यैव शङ्का शब्दार्थनिश्चये ।}{utpāditā prasiddhyaiva śaṅkā śabdārthaniścaye}%
\SaPair{यस्मान्नानार्थवृत्तित्वं शब्दानां तत्र दृश्यते ॥}{yasmān nānārthavṛttitvaṃ śabdānāṃ tatra dṛśyate}}
\SaBlock{\SaNum{1-324}{३२४}{1}%
\SaPair{अन्यथाऽसम्भवाभावान्नानाशक्तेः स्वयं ध्वनेः ।}{anyathā 'sambhavābhāvān nānāśakteḥ svayaṃ dhvaneḥ}%
\SaPair{अवश्यं शङ्कया भाव्यं नियामकमपश्यताम् ॥}{avaśyaṃ śaṅkayā bhāvyaṃ niyāmakam apaśyatām}}
\SaBlock{\SaNum{1-325}{३२५}{1}%
\SaPair{एष स्थाणुरयं मार्ग इति वक्तीति कश्चन ।}{eṣa sthāṇur ayaṃ mārga iti vaktīti kaścana}%
\SaPair{अन्यः स्वयं ब्रवीमीति तयोर्भेदः परीक्ष्यताम् ॥}{anyaḥ svayaṃ bravīmīti tayor bhedaḥ parīkṣyatām}}
\SaBlock{\SaNum{1-326}{३२६}{1}%
\SaPair{सर्वत्र योग्यस्यैकार्थद्योतने नियमः कुतः ।}{sarvatra yogyasyaikārthadyotane niyamaḥ kutaḥ}%
\SaPair{ज्ञाता वातीन्द्रियाः केन विवक्षावचनादृते ॥}{jñātā vātīndriyāḥ kena vivakṣāvacanād ṛte}}
\SaBlock{\SaNum{1-327}{३२७}{1}%
\SaPair{विवक्षा नियमे हेतुः संकेतस्तत्प्रकाशनः ।}{vivakṣā niyame hetuḥ saṃketas tatprakāśanaḥ}%
\SaPair{अपौरुषेये सा नास्ति तस्य सैकार्थता कुतः ॥}{apauruṣeye sā nāsti tasya saikārthatā kutaḥ}}
\SaBlock{\SaNum{1-328}{३२८}{1}%
\SaPair{स्वभावनियमेऽन्यत्र न योज्येत तया पुनः ।}{svabhāvaniyame 'nyatra na yojyeta tayā punaḥ}%
\SaPair{संकेतश्च निरर्थः स्याद्व्यक्तौ च नियमः कुतः ॥}{saṃketaś ca nirarthaḥ syād vyaktau ca niyamaḥ kutaḥ}}
\SaBlock{\SaNum{1-329}{३२९}{1}%
\SaPair{यत्र स्वातन्त्र्यमिच्छाया नियमो नाम तत्र कः ।}{yatra svātantryam icchāyā niyamo nāma tatra kaḥ}%
\SaPair{द्योतयेत्तेन संकेतो नेष्टामेवास्य योग्यताम् ॥}{dyotayet tena saṃketo neṣṭām evāsya yogyatām}}
\bookmark[dest=sa1-330,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2409}\unichar{2406}}%
\SaBlock{\SaNum{1-330}{३३०}{1}%
\SaPair{यस्मात्किलेदृशं सत्यं यथाग्निः शीतनोदनः ।}{yasmāt kiledṛśaṃ satyaṃ yathāgniḥ śītanodanaḥ}%
\SaPair{वाक्यं वेदैकदेशत्वादन्यदप्यपरोऽब्रवीत् ॥}{vākyaṃ vedaikadeśatvād anyad apy aparo 'bravīt}}
\SaBlock{\SaNum{1-331}{३३१}{1}%
\SaPair{रसवत्तुल्यरूपत्वादेकभाण्डे च पाकवत् ।}{rasavat tulyarūpatvād ekabhāṇḍe ca pākavat}%
\SaPair{शेषवद्व्यभिचारित्वात्क्षिप्तं न्यायविदेदृशम् ॥}{śeṣavad vyabhicāritvāt kṣiptaṃ nyāyavidedṛśam}}
\SaBlock{\SaNum{1-332}{३३२}{1}%
\SaPair{नित्यस्य पुंसः कर्तृत्वं नित्यान्भावानतीन्द्रियान् ।}{nityasya puṃsaḥ kartṛtvaṃ nityān bhāvān atīndriyān}%
\SaPair{ऐन्द्रियान्विषमं हेतुं भावानां विषमां स्थितिम् ॥}{aindriyān viṣamaṃ hetuṃ bhāvānāṃ viṣamāṃ sthitim}}
\SaBlock{\SaNum{1-333}{३३३}{1}%
\SaPair{निवृत्तिं च प्रमाणाभ्यामन्यद्वा व्यस्तगोचरम् ।}{nivṛttiṃ ca pramāṇābhyām anyad vā vyastagocaram}%
\SaPair{विरुद्धमागमापेक्षेणानुमानेन वा वदत् ॥}{viruddham āgamāpekṣeṇānumānena vā vadat}}
\SaBlock{\SaNum{1-334}{३३४}{1}%
\SaPair{विरोधमसमाधाय शास्त्रार्थं चाप्रदर्श्य सः ।}{virodham asamādhāya śāstrārthaṃ cāpradarśya saḥ}%
\SaPair{सत्यार्थं प्रतिजानानो जयेद्धार्ष्ट्येन बन्धकीम् ॥}{satyārthaṃ pratijānāno jayed dhārṣṭyena bandhakīm}}
\SaBlock{\SaNum{1-335}{३३५}{1}%
\SaPair{सिध्येत्प्रमाणं यद्येवमप्रमाणमथेह किम् ।}{sidhyet pramāṇaṃ yady evam apramāṇam atheha kim}%
\SaPair{न ह्येकं नास्ति सत्यार्थं पुरुषे बहुभाषिणि ॥}{na hy ekaṃ nāsti satyārthaṃ puruṣe bahubhāṣiṇi}}
\SaBlock{\SaNum{1-336}{३३६}{1}%
\SaPair{नायं स्वभावः कार्यं वा वस्तूनां वक्तरि ध्वनिः ।}{nāyaṃ svabhāvaḥ kāryaṃ vā vastūnāṃ vaktari dhvaniḥ}%
\SaPair{न च तद्व्यतिरिक्तस्य विद्यतेऽव्यभिचारिता ॥}{na ca tadvyatiriktasya vidyate 'vyabhicāritā}}
\SaBlock{\SaNum{1-337}{३३७}{1}%
\SaPair{प्रवृत्तिर्वाचकानां च वाच्यदृष्टिकृतेति चेत् ।}{pravṛttir vācakānāṃ ca vācyadṛṣṭikṛteti cet}%
\SaPair{परस्परविरुद्धार्था कथमेकत्र सा भवेत् ॥}{parasparaviruddhārthā katham ekatra sā bhavet}}
\SaBlock{\SaNum{1-338}{३३८}{1}%
\SaPair{वस्तुभिर्नागमास्तेन कथंचिन्नान्तरीयकाः ।}{vastubhir nāgamās tena kathaṃcin nāntarīyakāḥ}%
\SaPair{प्रतिपत्तुः प्रसिध्यन्ति कुतस्तेभ्योऽर्थनिश्चयः ॥}{pratipattuḥ prasidhyanti kutas tebhyo 'rthaniścayaḥ}}
\SaBlock{\SaNum{1-339}{३३९}{1}%
\SaPair{तस्मान्न तन्निवृत्त्यापि भावाभावः प्रसिध्यति ।}{tasmān na tannivṛttyāpi bhāvābhāvaḥ prasidhyati}%
\SaPair{तेनासन्निश्चयफलानुपलब्धिर्न सिध्यति ॥}{tenāsanniścayaphalānupalabdhir na sidhyati}}
\SaBlock{\SaNum{1-340}{३४०}{1}%
\SaPair{वेदप्रामाण्यं कस्यचित्कर्तृवादः स्नाने धर्मेच्छा जातिवादावलेपः ।}{vedaprāmāṇyaṃ kasyacit kartṛvādaḥ snāne dharmecchā jātivādāvalepaḥ}%
\SaPair{सन्तापारम्भः पापहानाय चेति ध्वस्तप्रज्ञाने पञ्च लिङ्गानि जाड्ये ॥}{santāpārambhaḥ pāpahānāya ceti dhvastaprajñāne pañca liṅgāni jāḍye}}

\bookmark[dest=partsa2,level=1]{\unichar{2342}\unichar{2381}\unichar{2357}\unichar{2367}\unichar{2340}\unichar{2368}\unichar{2351}\unichar{2307} \unichar{2346}\unichar{2352}\unichar{2367}\unichar{2330}\unichar{2381}\unichar{2331}\unichar{2375}\unichar{2342}\unichar{2307}   \unichar{2346}\unichar{2381}\unichar{2352}\unichar{2350}\unichar{2366}\unichar{2339}\unichar{2360}\unichar{2367}\unichar{2342}\unichar{2381}\unichar{2343}\unichar{2367}\unichar{2307}}%
\SaChapter{2}{द्वितीयः परिच्छेदः}{प्रमाणसिद्धिः}
\bookmark[dest=sa2-1,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}}%
\SaBlock{\SaNum{2-1}{१}{1}%
\SaPair{प्रमाणमविसंवादि ज्ञानमर्थक्रियास्थितिः ।}{pramāṇam avisaṃvādi jñānam arthakriyāsthitiḥ}%
\SaPair{अविसंवादनं शाब्देऽप्यभिप्रायनिवेदनात् ॥}{avisaṃvādanaṃ śābde 'py abhiprāyanivedanāt}}
\SaBlock{\SaNum{2-2}{२}{1}%
\SaPair{वक्तृव्यापारविषयो योऽर्थो बुद्धौ प्रकाशते ।}{vaktṛvyāpāraviṣayo yo 'rtho buddhau prakāśate}%
\SaPair{प्रामाण्यं तत्र शब्दस्य नार्थतत्त्वनिबन्धनम् ॥}{prāmāṇyaṃ tatra śabdasya nārthatattvanibandhanam}}
\SaBlock{\SaNum{2-3}{३}{1}%
\SaPair{गृहीतग्रहणान्नेष्टं सांवृतं धीप्रमाणता ।}{gṛhītagrahaṇān neṣṭaṃ sāṃvṛtaṃ dhīpramāṇatā}%
\SaPair{प्रवृत्तेस्तत्प्रधानत्वाद्धेयोपादेयवस्तुनि ॥}{pravṛttes tatpradhānatvād dheyopādeyavastuni}}
\SaBlock{\SaNum{2-4}{४}{1}%
\SaPair{विषयाकारभेदाच्च धियोऽधिगमभेदतः ।}{viṣayākārabhedāc ca dhiyo 'dhigamabhedataḥ}%
\SaPair{भावादेवास्य तद्भावे स्वरूपस्य स्वतो गतिः ॥}{bhāvād evāsya tadbhāve svarūpasya svato gatiḥ}}
\SaBlock{\SaNum{2-5}{५}{1}%
\SaPair{प्रामाण्यं व्यवहारेण शास्त्रं मोहनिवर्तनम् ।}{prāmāṇyaṃ vyavahāreṇa śāstraṃ mohanivartanam}%
\SaPair{अज्ञातार्थप्रकाशो वा स्वरूपाधिगतेः परम् ॥}{ajñātārthaprakāśo vā svarūpādhigateḥ param}}
\SaBlock{\SaNum{2-6}{६}{1}%
\SaPair{प्राप्तं सामान्यविज्ञानमविज्ञाते स्वलक्षणे ।}{prāptaṃ sāmānyavijñānam avijñāte svalakṣaṇe}%
\SaPair{यज्ज्ञानमित्यभिप्रायात्स्वलक्षणविचारतः ॥}{yaj jñānam ity abhiprāyāt svalakṣaṇavicārataḥ}}
\bookmark[dest=sa2-7,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2413}}%
\SaBlock{\SaNum{2-7}{७}{1}%
\SaPair{तद्वत्प्रमाणं भगवानभूतविनिवृत्तये ।}{tadvat pramāṇaṃ bhagavān abhūtavinivṛttaye}%
\SaPair{भूतोक्तिः साधनापेक्षा ततो युक्ता प्रमाणता ॥}{bhūtoktiḥ sādhanāpekṣā tato yuktā pramāṇatā}}
\SaBlock{\SaNum{2-8}{८}{1}%
\SaPair{नित्यं प्रमाणं नैवास्ति प्रामाण्याद्वस्तुसद्गतेः ।}{nityaṃ pramāṇaṃ naivāsti prāmāṇyād vastusadgateḥ}%
\SaPair{ज्ञेयानित्यतया तस्या अध्रौव्यात्क्रमजन्मनः ॥}{jñeyānityatayā tasyā adhrauvyāt kramajanmanaḥ}}
\SaBlock{\SaNum{2-9}{९}{1}%
\SaPair{नित्यादुत्पत्तिविश्लेषादपेक्षाया अयोगतः ।}{nityād utpattiviśleṣād apekṣāyā ayogataḥ}%
\SaPair{कथंचिन्नोपकार्यत्वादनित्येऽप्यप्रमाणता ॥}{kathaṃcin nopakāryatvād anitye 'py apramāṇatā}}
\bookmark[dest=sa2-10,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2406}}%
\SaBlock{\SaNum{2-10}{१०}{1}%
\SaPair{स्थित्वा प्रवृत्तिसंस्थानविशेषार्थक्रियादिषु ।}{sthitvā pravṛttisaṃsthānaviśeṣārthakriyādiṣu}%
\SaPair{इष्टसिद्धिरसिद्धिर्वा दृष्टान्ते संशयोऽथवा ॥}{iṣṭasiddhir asiddhir vā dṛṣṭānte saṃśayo 'thavā}}
\SaBlock{\SaNum{2-11}{११}{1}%
\SaPair{सिद्धं यादृगधिष्ठातृभावाभावानुवृत्तिमत् ।}{siddhaṃ yādṛg adhiṣṭhātṛbhāvābhāvānuvṛttimat}%
\SaPair{संनिवेशादि तद्युक्तं तस्माद्यदनुमीयते ॥}{saṃniveśādi tad yuktaṃ tasmād yad anumīyate}}
\SaBlock{\SaNum{2-12}{१२}{1}%
\SaPair{वस्तुभेदे प्रसिद्धस्य शब्दसाम्यादभेदिनः ।}{vastubhede prasiddhasya śabdasāmyād abhedinaḥ}%
\SaPair{न युक्तानुमितिः पाण्डुद्रव्यादिव हुताशने ॥}{na yuktānumitiḥ pāṇḍudravyād iva hutāśane}}
\SaBlock{\SaNum{2-13}{१३}{1}%
\SaPair{अन्यथा कुम्भकारेण मृद्विकारस्य कस्यचित् ।}{anyathā kumbhakāreṇa mṛdvikārasya kasyacit}%
\SaPair{घटादेः करणात्सिध्येद्वल्मीकस्यापि तत्कृतिः ॥}{ghaṭādeḥ karaṇāt sidhyed valmīkasyāpi tatkṛtiḥ}}
\SaBlock{\SaNum{2-14}{१४}{1}%
\SaPair{साध्येनानुगमात्कार्ये सामान्येनापि साधने ।}{sādhyenānugamāt kārye sāmānyenāpi sādhane}%
\SaPair{सम्बन्धिभेदाद्भेदोक्तिदोषः कार्यसमो मतः ॥}{sambandhibhedād bhedoktidoṣaḥ kāryasamo mataḥ}}
\SaBlock{\SaNum{2-15}{१५}{1}%
\SaPair{जात्यन्तरे प्रसिद्धस्य शब्दसामान्यदर्शनात् ।}{jātyantare prasiddhasya śabdasāmānyadarśanāt}%
\SaPair{न युक्तं साधनं गोत्वाद्वागादीनां विषाणिवत् ॥}{na yuktaṃ sādhanaṃ gotvād vāgādīnāṃ viṣāṇivat}}
\SaBlock{\SaNum{2-16}{१६}{1}%
\SaPair{विवक्षापरतन्त्रत्वान्न शब्दाः सन्ति कुत्र वा ।}{vivakṣāparatantratvān na śabdāḥ santi kutra vā}%
\SaPair{तद्भावादर्थसिद्धौ तु सर्वं सर्वस्य सिध्यति ॥}{tadbhāvād arthasiddhau tu sarvaṃ sarvasya sidhyati}}
\SaBlock{\SaNum{2-17}{१७}{1}%
\SaPair{एतेन कापिलादीनामचैतन्यादि चिन्तितम् ।}{etena kāpilādīnām acaitanyādi cintitam}%
\SaPair{अनित्यादेश्च चैतन्यं मरणात्त्वगपोहतः ॥}{anityādeś ca caitanyaṃ maraṇāt tvagapohataḥ}}
\SaBlock{\SaNum{2-18}{१८}{1}%
\SaPair{वस्तुस्वरूपेऽसिद्धेऽयं न्यायः सिद्धे विशेषणम् ।}{vastusvarūpe 'siddhe 'yaṃ nyāyaḥ siddhe viśeṣaṇam}%
\SaPair{अबाधकमसिद्धावप्याकाशाश्रयवद्ध्वनेः ॥}{abādhakam asiddhāv apy ākāśāśrayavad dhvaneḥ}}
\SaBlock{\SaNum{2-19}{१९}{1}%
\SaPair{असिद्धावपि शब्दस्य सिद्धे वस्तुनि सिध्यति ।}{asiddhāv api śabdasya siddhe vastuni sidhyati}%
\SaPair{औलूक्यस्य यथा बौद्धेनोक्तं मूर्त्यादिसाधनम् ॥}{aulūkyasya yathā bauddhenoktaṃ mūrtyādisādhanam}}
\SaBlock{\SaNum{2-20}{२०}{1}%
\SaPair{तस्यैव व्यभिचारादौ शब्देऽप्यव्यभिचारिणि ।}{tasyaiva vyabhicārādau śabde 'py avyabhicāriṇi}%
\SaPair{दोषवत्साधनं ज्ञेयं वस्तुनो वस्तुसिद्धितः ॥}{doṣavat sādhanaṃ jñeyaṃ vastuno vastusiddhitaḥ}}
\bookmark[dest=sa2-21,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2407}}%
\SaBlock{\SaNum{2-21}{२१}{1}%
\SaPair{यथा तत्कारणं वस्तु तथैव तदकारणम् ।}{yathā tat kāraṇaṃ vastu tathaiva tad akāraṇam}%
\SaPair{यदा तत्कारणं केन मतं नेष्टमकारणम् ॥}{yadā tat kāraṇaṃ kena mataṃ neṣṭam akāraṇam}}
\SaBlock{\SaNum{2-22}{२२}{1}%
\SaPair{शस्त्रौषधाभिसम्बन्धाच्चैत्रस्य व्रणरोहणे ।}{śastrauṣadhābhisambandhāc caitrasya vraṇarohaṇe}%
\SaPair{असम्बद्धस्य किं स्थाणोः कारणत्वं न कल्प्यते ॥}{asambaddhasya kiṃ sthāṇoḥ kāraṇatvaṃ na kalpyate}}
\SaBlock{\SaNum{2-23}{२३}{1}%
\SaPair{स्वभावभेदेन विना व्यापारोऽपि न युज्यते ।}{svabhāvabhedena vinā vyāpāro 'pi na yujyate}%
\SaPair{नित्यस्याव्यतिरेकित्वात्सामर्थ्यं च दुरन्वयम् ॥}{nityasyāvyatirekitvāt sāmarthyaṃ ca duranvayam}}
\SaBlock{\SaNum{2-24}{२४}{1}%
\SaPair{येषु सत्सु भवत्येव यत्तेभ्योऽन्यस्य कल्पने ।}{yeṣu satsu bhavaty eva yat tebhyo 'nyasya kalpane}%
\SaPair{तद्धेतुत्वेन सर्वत्र हेतूनामनवस्थितिः ॥}{taddhetutvena sarvatra hetūnām anavasthitiḥ}}
\SaBlock{\SaNum{2-25}{२५}{1}%
\SaPair{स्वभावपरिणामेन हेतुरङ्कुरजन्मनि ।}{svabhāvapariṇāmena hetur aṅkurajanmani}%
\SaPair{भूम्यादिस्तस्य संस्कारे तद्विशेषस्य दर्शनात् ॥}{bhūmyādis tasya saṃskāre tadviśeṣasya darśanāt}}
\SaBlock{\SaNum{2-26}{२६}{1}%
\SaPair{यथा विशेषेण विना विषयेन्द्रियसंहतिः ।}{yathā viśeṣeṇa vinā viṣayendriyasaṃhatiḥ}%
\SaPair{बुद्धेर्हेतुस्तथेदं चेन्न तत्रापि विशेषतः ॥}{buddher hetus tathedaṃ cen na tatrāpi viśeṣataḥ}}
\SaBlock{\SaNum{2-27}{२७}{1}%
\SaPair{पृथक्पृथगशक्तानां स्वभावातिशयेऽसति ।}{pṛthak pṛthag aśaktānāṃ svabhāvātiśaye 'sati}%
\SaPair{संहतावप्यसामर्थ्यं स्यात्सिद्धोऽतिशयस्ततः ॥}{saṃhatāv apy asāmarthyaṃ syāt siddho 'tiśayas tataḥ}}
\SaBlock{\SaNum{2-28}{२८}{0}%
\SaPair{तस्मात्पृथगशक्तेषु येषु सम्भाव्यते गुणः ।}{tasmāt pṛthag aśakteṣu yeṣu sambhāvyate guṇaḥ}%
\SaPair{संहतौ हेतुता तेषां नेश्वरादेरभेदतः ॥}{saṃhatau hetutā teṣāṃ neśvarāder abhedataḥ}}
\bookmark[dest=sa2-29,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2415}}%
\SaBlock{\SaNum{2-29}{२९}{1}%
\SaPair{प्रामाण्यं च परोक्षार्थज्ञानं तत्साधनस्य च ।}{prāmāṇyaṃ ca parokṣārthajñānaṃ tatsādhanasya ca}%
\SaPair{अभावान्नास्त्यनुष्ठानमिति केचित्प्रचक्षते ॥}{abhāvān nāsty anuṣṭhānam iti kecit pracakṣate}}
\SaBlock{\SaNum{2-30}{३०}{1}%
\SaPair{ज्ञानवान्मृग्यते कश्चित्तदुक्तप्रतिपत्तये ।}{jñānavān mṛgyate kaścit taduktapratipattaye}%
\SaPair{अज्ञोपदेशकरणे विप्रलम्भनशङ्किभिः ॥}{ajñopadeśakaraṇe vipralambhanaśaṅkibhiḥ}}
\SaBlock{\SaNum{2-31}{३१}{1}%
\SaPair{तस्मादनुष्ठेयगतं ज्ञानमस्य विचार्यताम् ।}{tasmād anuṣṭheyagataṃ jñānam asya vicāryatām}%
\SaPair{कीटसंख्यापरिज्ञानं तस्य नः क्वोपयुज्यते ॥}{kīṭasaṃkhyāparijñānaṃ tasya naḥ kvopayujyate}}
\SaBlock{\SaNum{2-32}{३२}{1}%
\SaPair{हेयोपादेयतत्त्वस्य साभ्युपायस्य वेदकः ।}{heyopādeyatattvasya sābhyupāyasya vedakaḥ}%
\SaPair{यः प्रमाणमसाविष्टो न तु सर्वस्य वेदकः ॥}{yaḥ pramāṇam asāv iṣṭo na tu sarvasya vedakaḥ}}
\SaBlock{\SaNum{2-33}{३३}{1}%
\SaPair{दूरं पश्यतु वा मा वा तत्त्वमिष्टं तु पश्यतु ।}{dūraṃ paśyatu vā mā vā tattvam iṣṭaṃ tu paśyatu}%
\SaPair{प्रमाणं दूरदर्शी चेदेत गृध्रानुपास्महे ॥}{pramāṇaṃ dūradarśī ced eta gṛdhrān upāsmahe}}
\bookmark[dest=sa2-34,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2410}}%
\SaBlock{\SaNum{2-34}{३४}{1}%
\SaPair{साधनं करुणाभ्यासात्सा बुद्धेर्देहसंश्रयात् ।}{sādhanaṃ karuṇābhyāsāt sā buddher dehasaṃśrayāt}%
\SaPair{असिद्धोऽभ्यास इति चेन्नाश्रयप्रतिषेधतः ॥}{asiddho 'bhyāsa iti cen nāśrayapratiṣedhataḥ}}
\SaBlock{\SaNum{2-35}{३५}{1}%
\SaPair{प्राणापानेन्द्रियधियां देहादेव न केवलात् ।}{prāṇāpānendriyadhiyāṃ dehād eva na kevalāt}%
\SaPair{स्वजातिनिरपेक्षाणां जन्म जन्मपरिग्रहे ॥}{svajātinirapekṣāṇāṃ janma janmaparigrahe}}
\SaBlock{\SaNum{2-36}{३६}{1}%
\SaPair{अतिप्रसङ्गाद्यद्दृष्टं प्रतिसन्धानशक्तिमत् ।}{atiprasaṅgād yad dṛṣṭaṃ pratisandhānaśaktimat}%
\SaPair{किमासीत्तस्य यन्नास्ति पश्चाद्येन न सन्धिमत् ॥}{kim āsīt tasya yan nāsti paścād yena na sandhimat}}
\SaBlock{\SaNum{2-37}{३७}{1}%
\SaPair{न स कश्चित्पृथिव्यादेरंशो यत्र न जन्तवः ।}{na sa kaścit pṛthivyāder aṃśo yatra na jantavaḥ}%
\SaPair{संस्वेदजाद्या जायन्ते सर्वं बीजात्मकं ततः ॥}{saṃsvedajādyā jāyante sarvaṃ bījātmakaṃ tataḥ}}
\SaBlock{\SaNum{2-38}{३८}{1}%
\SaPair{तत्स्वजात्यनपेक्षाणामक्षादीनां समुद्भवे ।}{tat svajātyanapekṣāṇām akṣādīnāṃ samudbhave}%
\SaPair{परिणामो यथैकस्य स्यात्सर्वस्याविशेषतः ॥}{pariṇāmo yathaikasya syāt sarvasyāviśeṣataḥ}}
\SaBlock{\SaNum{2-39}{३९}{1}%
\SaPair{प्रत्येकमुपघातेऽपि नेन्द्रियाणां मनोमतेः ।}{pratyekam upaghāte 'pi nendriyāṇāṃ manomateḥ}%
\SaPair{उपघातोऽस्ति भङ्गेऽस्यास्तेषां भङ्गश्च दृश्यते ॥}{upaghāto 'sti bhaṅge 'syās teṣāṃ bhaṅgaś ca dṛśyate}}
\SaBlock{\SaNum{2-40}{४०}{1}%
\SaPair{तस्मात्स्थित्याश्रयो बुद्धेर्बुद्धिमेव समाश्रितः ।}{tasmāt sthityāśrayo buddher buddhim eva samāśritaḥ}%
\SaPair{कश्चिन्निमित्तमक्षाणां तस्मादक्षाणि बुद्धितः ॥}{kaścin nimittam akṣāṇāṃ tasmād akṣāṇi buddhitaḥ}}
\SaBlock{\SaNum{2-41}{४१}{1}%
\SaPair{यादृश्याक्षेपिका सासीत्पश्चादप्यस्तु तादृशी ।}{yādṛśy ākṣepikā sāsīt paścād apy astu tādṛśī}%
\SaPair{तज्ज्ञानैरुपकार्यत्वादुक्तं कायाश्रितं मनः ॥}{tajjñānair upakāryatvād uktaṃ kāyāśritaṃ manaḥ}}
\SaBlock{\SaNum{2-42}{४२}{1}%
\SaPair{यद्यप्यक्षैर्विना बुद्धिर्न तान्यपि तया विना ।}{yady apy akṣair vinā buddhir na tāny api tayā vinā}%
\SaPair{तथाप्यन्योन्यहेतुत्वं ततोऽप्यन्योन्यहेतुके ॥}{tathāpy anyonyahetutvaṃ tato 'py anyonyahetuke}}
\SaBlock{\SaNum{2-43}{४३}{1}%
\SaPair{नाक्रमात्क्रमिणो भावो नाप्यपेक्षाविशेषिणः ।}{nākramāt kramiṇo bhāvo nāpy apekṣāviśeṣiṇaḥ}%
\SaPair{क्रमाद्भवन्ती धीः कायात्क्रमं तस्यापि शंसति ॥}{kramād bhavantī dhīḥ kāyāt kramaṃ tasyāpi śaṃsati}}
\SaBlock{\SaNum{2-44}{४४}{1}%
\SaPair{प्रतिक्षणमपूर्वस्य पूर्वः पूर्वः क्षणो भवेत् ।}{pratikṣaṇam apūrvasya pūrvaḥ pūrvaḥ kṣaṇo bhavet}%
\SaPair{तस्य हेतुरतो हेतुर्दृष्ट एवास्तु सर्वदा ॥}{tasya hetur ato hetur dṛṣṭa evāstu sarvadā}}
\SaBlock{\SaNum{2-45}{४५}{1}%
\SaPair{चित्तान्तरस्य सन्धाने को विरोधोऽन्त्यचेतसः ।}{cittāntarasya sandhāne ko virodho 'ntyacetasaḥ}%
\SaPair{तद्वदप्यर्हतश्चित्तमसन्धानं कुतो मतम् ॥}{tadvad apy arhataś cittam asandhānaṃ kuto matam}}
\SaBlock{\SaNum{2-46}{४६}{1}%
\SaPair{असिद्धार्थः प्रमाणेन किं सिद्धान्तोऽनुगम्यते ।}{asiddhārthaḥ pramāṇena kiṃ siddhānto 'nugamyate}%
\SaPair{हेतोर्वैकल्यतस्तच्चेत्किं तदेवात्र नोदितम् ॥}{hetor vaikalyatas tac cet kiṃ tad evātra noditam}}
\bookmark[dest=sa2-47,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2413}}%
\SaBlock{\SaNum{2-47}{४७}{1}%
\SaPair{तद्धीवद्ग्रहणप्राप्तेर्मनोज्ञानं न सेन्द्रियात् ।}{taddhīvad grahaṇaprāpter manojñānaṃ na sendriyāt}%
\SaPair{ज्ञानोत्पादनसामर्थ्यभेदान्न सकलादपि ॥}{jñānotpādanasāmarthyabhedān na sakalād api}}
\SaBlock{\SaNum{2-48}{४८}{1}%
\SaPair{अचेतनत्वान्नान्यस्माद्धेत्वभेदात्सहस्थितिः ।}{acetanatvān nānyasmād dhetvabhedāt sahasthitiḥ}%
\SaPair{अक्षवद्रूपरसवदर्थद्वारेण विक्रिया ॥}{akṣavad rūparasavad arthadvāreṇa vikriyā}}
\SaBlock{\SaNum{2-49}{४९}{1}%
\SaPair{सत्तोपकारिणी यस्य नित्यं तदनुबन्धतः ।}{sattopakāriṇī yasya nityaṃ tadanubandhataḥ}%
\SaPair{स हेतुः सप्तमी तस्मादुत्पादादिति चोच्यते ॥}{sa hetuḥ saptamī tasmād utpādād iti cocyate}}
\SaBlock{\SaNum{2-50}{५०}{1}%
\SaPair{अस्तूपकारको वापि कदाचिच्चित्तसन्ततेः ।}{astūpakārako vāpi kadācic cittasantateḥ}%
\SaPair{वह्न्यादिवद्घटादीनां विनिवृत्तिर्न तावता ॥}{vahnyādivad ghaṭādīnāṃ vinivṛttir na tāvatā}}
\SaBlock{\SaNum{2-51}{५१}{1}%
\SaPair{अनिवृत्तिप्रसङ्गश्च देहे तिष्ठति चेतसः ।}{anivṛttiprasaṅgaś ca dehe tiṣṭhati cetasaḥ}%
\SaPair{तद्भावभावाद्वश्यत्वात्प्राणापानौ ततो न तत् ॥}{tadbhāvabhāvād vaśyatvāt prāṇāpānau tato na tat}}
\SaBlock{\SaNum{2-52}{५२}{1}%
\SaPair{प्रेरणाकर्षणे वायोः प्रयत्नेन विना कुतः ।}{preraṇākarṣaṇe vāyoḥ prayatnena vinā kutaḥ}%
\SaPair{निर्ह्रासातिशयापत्तिर्निर्ह्रासातिशयात्तयोः ॥}{nirhrāsātiśayāpattir nirhrāsātiśayāt tayoḥ}}
\SaBlock{\SaNum{2-53}{५३}{1}%
\SaPair{तुल्यः प्रसङ्गोऽपि तयोर्न तुल्यं चित्तकारणे ।}{tulyaḥ prasaṅgo 'pi tayor na tulyaṃ cittakāraṇe}%
\SaPair{स्थित्यावेधकमन्यच्च यतः कारणमिष्यते ॥}{sthityāvedhakam anyac ca yataḥ kāraṇam iṣyate}}
\SaBlock{\SaNum{2-54}{५४}{1}%
\SaPair{न दोषैर्विगुणो देहो हेतुर्वर्त्यादिवद्यदि ।}{na doṣair viguṇo deho hetur vartyādivad yadi}%
\SaPair{मृते शमीकृते दोषे पुनरुज्जीवनं भवेत् ॥}{mṛte śamīkṛte doṣe punarujjīvanaṃ bhavet}}
\SaBlock{\SaNum{2-55}{५५}{1}%
\SaPair{निवृत्तेऽप्यनले काष्ठविकाराविनिवृत्तिवत् ।}{nivṛtte 'py anale kāṣṭhavikārāvinivṛttivat}%
\SaPair{तस्यानिवृत्तिरिति चेन्न चिकित्साप्रयोगतः ॥}{tasyānivṛttir iti cen na cikitsāprayogataḥ}}
\SaBlock{\SaNum{2-56}{५६}{1}%
\SaPair{अपुनर्भावतः किंचिद्विकारजननं क्वचित् ।}{apunarbhāvataḥ kiṃcid vikārajananaṃ kvacit}%
\SaPair{किंचिद्विपर्ययादग्निर्यथा काष्ठसुवर्णयोः ॥}{kiṃcid viparyayād agnir yathā kāṣṭhasuvarṇayoḥ}}
\SaBlock{\SaNum{2-57}{५७}{1}%
\SaPair{आद्यस्याल्पोऽप्यसंहार्यः प्रत्यानेयस्तु यत्कृतः ।}{ādyasyālpo 'py asaṃhāryaḥ pratyāneyas tu yatkṛtaḥ}%
\SaPair{विकारः स्यात्पुनर्भावस्तस्य हेम्नि खरत्ववत् ॥}{vikāraḥ syāt punarbhāvas tasya hemni kharatvavat}}
\SaBlock{\SaNum{2-58}{५८}{1}%
\SaPair{दुर्लभत्वात्समाधातुरसाध्यं किंचिदीरितम् ।}{durlabhatvāt samādhātur asādhyaṃ kiṃcid īritam}%
\SaPair{आयुःक्षयाद्वा दोषे तु केवले नास्त्यसाध्यता ॥}{āyuḥkṣayād vā doṣe tu kevale nāsty asādhyatā}}
\SaBlock{\SaNum{2-59}{५९}{1}%
\SaPair{मृते विषादिसंहारात्तद्दंशच्छेदतोऽपि वा ।}{mṛte viṣādisaṃhārāt taddaṃśacchedato 'pi vā}%
\SaPair{विकारहेतोर्विगमे स नोच्छ्वसिति किं पुनः ॥}{vikārahetor vigame sa nocchvasiti kiṃ punaḥ}}
\bookmark[dest=sa2-60,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2412}\unichar{2406}}%
\SaBlock{\SaNum{2-60}{६०}{1}%
\SaPair{उपादानाविकारेण नोपादेयस्य विक्रिया ।}{upādānāvikāreṇa nopādeyasya vikriyā}%
\SaPair{कर्तुं शक्याऽविकारेण मृदः कुण्डादिनो यथा ॥}{kartuṃ śakyā 'vikāreṇa mṛdaḥ kuṇḍādino yathā}}
\SaBlock{\SaNum{2-61}{६१}{1}%
\SaPair{अविकृत्य हि यद्वस्तु यः पदार्थो विकार्यते ।}{avikṛtya hi yad vastu yaḥ padārtho vikāryate}%
\SaPair{उपादानं न तत्तस्य युक्तं गोगवयादिवत् ॥}{upādānaṃ na tat tasya yuktaṃ gogavayādivat}}
\SaBlock{\SaNum{2-62}{६२}{1}%
\SaPair{चेतःशरीरयोरेवं तद्धेतोः कार्यजन्मनः ।}{cetaḥśarīrayor evaṃ taddhetoḥ kāryajanmanaḥ}%
\SaPair{सहकारात्सहस्थानमग्निताम्रद्रवत्ववत् ॥}{sahakārāt sahasthānam agnitāmradravatvavat}}
\SaBlock{\SaNum{2-63}{६३}{1}%
\SaPair{अनाश्रयात्सदसतोर्नाश्रयः स्थितिकारणम् ।}{anāśrayāt sadasator nāśrayaḥ sthitikāraṇam}%
\SaPair{सतश्चेदाश्रयो नास्याः स्थातुरव्यतिरेकतः ॥}{sataś ced āśrayo nāsyāḥ sthātur avyatirekataḥ}}
\SaBlock{\SaNum{2-64}{६४}{1}%
\SaPair{व्यतिरेकेऽपि तद्धेतुस्तेन भावस्य किं कृतम् ।}{vyatireke 'pi taddhetus tena bhāvasya kiṃ kṛtam}%
\SaPair{अविनाशप्रसङ्गः स नाशहेतोर्मतो यदि ॥}{avināśaprasaṅgaḥ sa nāśahetor mato yadi}}
\SaBlock{\SaNum{2-65}{६५}{1}%
\SaPair{तुल्यः प्रसङ्गस्तत्रापि किं पुनः स्थितिहेतुना ।}{tulyaḥ prasaṅgas tatrāpi kiṃ punaḥ sthitihetunā}%
\SaPair{आ नाशकागमात्स्थानं ततश्चेद्वस्तुधर्मता ॥}{ā nāśakāgamāt sthānaṃ tataś ced vastudharmatā}}
\SaBlock{\SaNum{2-66}{६६}{1}%
\SaPair{नाशस्य सत्यबाधोऽसाविति किं स्थितिहेतुना ।}{nāśasya saty abādho 'sāv iti kiṃ sthitihetunā}%
\SaPair{यथा जलादेराधार इति चेत्तुल्यमत्र च ॥}{yathā jalāder ādhāra iti cet tulyam atra ca}}
\SaBlock{\SaNum{2-67}{६७}{1}%
\SaPair{प्रतिक्षणविनाशे हि भावानां भावसन्ततेः ।}{pratikṣaṇavināśe hi bhāvānāṃ bhāvasantateḥ}%
\SaPair{तथोत्पत्तेः स हेतुत्वादाश्रयोऽयुक्तमन्यथा ॥}{tathotpatteḥ sa hetutvād āśrayo 'yuktam anyathā}}
\SaBlock{\SaNum{2-68}{६८}{1}%
\SaPair{स्यादाधारो जलादीनां गमनप्रतिबन्धतः ।}{syād ādhāro jalādīnāṃ gamanapratibandhataḥ}%
\SaPair{अगतीनां किमाधारैर्गुणसामान्यकर्मणाम् ॥}{agatīnāṃ kim ādhārair guṇasāmānyakarmaṇām}}
\SaBlock{\SaNum{2-69}{६९}{1}%
\SaPair{एतेन समवायश्च समवायि च कारणम् ।}{etena samavāyaś ca samavāyi ca kāraṇam}%
\SaPair{व्यवस्थितत्वं जात्यादेर्निरस्तमनपाश्रयात् ॥}{vyavasthitatvaṃ jātyāder nirastam anapāśrayāt}}
\SaBlock{\SaNum{2-70}{७०}{1}%
\SaPair{परतो भावनाशश्चेत्तस्य किं स्थितिहेतुना ।}{parato bhāvanāśaś cet tasya kiṃ sthitihetunā}%
\SaPair{स विनश्येद्विनाप्यन्यैर्न शक्ताः स्थितिहेतवः ॥}{sa vinaśyed vināpy anyair na śaktāḥ sthitihetavaḥ}}
\SaBlock{\SaNum{2-71}{७१}{1}%
\SaPair{स्थितिमान्साश्रयः सर्वः सर्वोत्पत्तौ च साश्रयः ।}{sthitimān sāśrayaḥ sarvaḥ sarvotpattau ca sāśrayaḥ}%
\SaPair{तस्मात्सर्वस्य भावस्य न विनाशः कदाचन ॥}{tasmāt sarvasya bhāvasya na vināśaḥ kadācana}}
\SaBlock{\SaNum{2-72}{७२}{1}%
\SaPair{स्वयं विनश्वरात्मा चेत्तस्य कः स्थापकः परः ।}{svayaṃ vinaśvarātmā cet tasya kaḥ sthāpakaḥ paraḥ}%
\SaPair{स्वयं न नश्वरात्मा चेत्तस्य कः स्थापकः परः ॥}{svayaṃ na naśvarātmā cet tasya kaḥ sthāpakaḥ paraḥ}}
\bookmark[dest=sa2-73,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2413}\unichar{2409}}%
\SaBlock{\SaNum{2-73}{७३}{1}%
\SaPair{बुद्धिव्यापारभेदेन निर्ह्रासातिशयावपि ।}{buddhivyāpārabhedena nirhrāsātiśayāv api}%
\SaPair{प्रज्ञादेर्भवतो देहनिर्ह्रासातिशयौ विना ॥}{prajñāder bhavato dehanirhrāsātiśayau vinā}}
\SaBlock{\SaNum{2-74}{७४}{1}%
\SaPair{इदं दीपप्रभादीनामाश्रितानां न विद्यते ।}{idaṃ dīpaprabhādīnām āśritānāṃ na vidyate}%
\SaPair{स्यात्ततोऽपि विशेषोऽस्य न चित्तेऽनुपकारिणि ॥}{syāt tato 'pi viśeṣo 'sya na citte 'nupakāriṇi}}
\SaBlock{\SaNum{2-75}{७५}{1}%
\SaPair{रागादिवृद्धिः पुष्ट्यादेः कदाचित्सुखदुःखजा ।}{rāgādivṛddhiḥ puṣṭyādeḥ kadācit sukhaduḥkhajā}%
\SaPair{तयोश्च धातुसाम्यादेरन्तरर्थस्य संनिधेः ॥}{tayoś ca dhātusāmyāder antararthasya saṃnidheḥ}}
\SaBlock{\SaNum{2-76}{७६}{1}%
\SaPair{एतेन संनिपातादेः स्मृतिभ्रंशादयो गताः ।}{etena saṃnipātādeḥ smṛtibhraṃśādayo gatāḥ}%
\SaPair{विकारयति धीरेव ह्यन्तरर्थविशेषजा ॥}{vikārayati dhīr eva hy antararthaviśeṣajā}}
\SaBlock{\SaNum{2-77}{७७}{1}%
\SaPair{शार्दूलशोणितादीनां सन्तानातिशये क्वचित् ।}{śārdūlaśoṇitādīnāṃ santānātiśaye kvacit}%
\SaPair{मोहादयः सम्भवन्ति श्रवणेक्षणतो यथा ॥}{mohādayaḥ sambhavanti śravaṇekṣaṇato yathā}}
\SaBlock{\SaNum{2-78}{७८}{1}%
\SaPair{तस्माद्यस्यैव संस्कारं नियमेनानुवर्तते ।}{tasmād yasyaiva saṃskāraṃ niyamenānuvartate}%
\SaPair{तन्नान्तरीयकं चित्तमतश्चित्तसमाश्रितम् ॥}{tannāntarīyakaṃ cittam ataś cittasamāśritam}}
\SaBlock{\SaNum{2-79}{७९}{1}%
\SaPair{यथा श्रुतादिसंस्कारः कृतश्चेतसि चेतसि ।}{yathā śrutādisaṃskāraḥ kṛtaś cetasi cetasi}%
\SaPair{कालेन व्यज्यतेऽभेदात्स्याद्देहेऽपि ततो गुणः ॥}{kālena vyajyate 'bhedāt syād dehe 'pi tato guṇaḥ}}
\bookmark[dest=sa2-80,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2414}\unichar{2406}}%
\SaBlock{\SaNum{2-80}{८०}{1}%
\SaPair{अनन्यसत्त्वनेयस्य हीनस्थानपरिग्रहः ।}{ananyasattvaneyasya hīnasthānaparigrahaḥ}%
\SaPair{आत्मस्नेहवतो दुःखसुखत्यागाप्तिवाञ्छया ॥}{ātmasnehavato duḥkhasukhatyāgāptivāñchayā}}
\SaBlock{\SaNum{2-81}{८१}{1}%
\SaPair{दुःखे विपर्यासमतिस्तृष्णा चाबन्धकारणम् ।}{duḥkhe viparyāsamatis tṛṣṇā cābandhakāraṇam}%
\SaPair{जन्मिनो यस्य ते न स्तो न स जन्माधिगच्छति ॥}{janmino yasya te na sto na sa janmādhigacchati}}
\SaBlock{\SaNum{2-82}{८२}{1}%
\SaPair{गत्यागती न दृष्टे चेदिन्द्रियाणामपाटवात् ।}{gatyāgatī na dṛṣṭe ced indriyāṇām apāṭavāt}%
\SaPair{अदृष्टिर्मन्दनेत्रस्य तनुधूमागतिर्यथा ॥}{adṛṣṭir mandanetrasya tanudhūmāgatir yathā}}
\SaBlock{\SaNum{2-83}{८३}{1}%
\SaPair{तनुत्वान्मूर्तमपि तु किंचित्क्वचिदसक्तिमत् ।}{tanutvān mūrtam api tu kiṃcit kvacid asaktimat}%
\SaPair{जलवत्सूतवद्धेम्नि नादृष्टेरसदेव वा ॥}{jalavat sūtavad dhemni nādṛṣṭer asad eva vā}}
\SaBlock{\SaNum{2-84}{८४}{1}%
\SaPair{पाण्यादिकम्पे सर्वस्य कम्पप्राप्तेर्विरोधिनः ।}{pāṇyādikampe sarvasya kampaprāpter virodhinaḥ}%
\SaPair{एकस्मिन्कर्मणोऽयोगात्स्यात्पृथक्सिद्धिरन्यथा ॥}{ekasmin karmaṇo 'yogāt syāt pṛthak siddhir anyathā}}
\SaBlock{\SaNum{2-85}{८५}{1}%
\SaPair{एकस्य चावृतौ सर्वस्यावृतिः स्यादनावृतौ ।}{ekasya cāvṛtau sarvasyāvṛtiḥ syād anāvṛtau}%
\SaPair{दृश्येत रक्ते चैकस्मिन्रागोऽरक्तस्य वा गतिः ॥}{dṛśyeta rakte caikasmin rāgo 'raktasya vā gatiḥ}}
\SaBlock{\SaNum{2-86}{८६}{1}%
\SaPair{नास्त्येकसमुदायोऽस्मादनेकत्वेऽपि पूर्ववत् ।}{nāsty ekasamudāyo 'smād anekatve 'pi pūrvavat}%
\SaPair{अविशेषादणुत्वाच्च न गतिश्चेन्न सिध्यति ॥}{aviśeṣād aṇutvāc ca na gatiś cen na sidhyati}}
\SaBlock{\SaNum{2-87}{८७}{1}%
\SaPair{अविशेषो विशिष्टानामैन्द्रियत्वमतोऽनणुः ।}{aviśeṣo viśiṣṭānām aindriyatvam ato 'naṇuḥ}%
\SaPair{एतेनावरणादीनामभावश्च निराकृतः ॥}{etenāvaraṇādīnām abhāvaś ca nirākṛtaḥ}}
\SaBlock{\SaNum{2-88}{८८}{1}%
\SaPair{कथं वा सूतहेमादि मिश्रं तप्तोपलादि वा ।}{kathaṃ vā sūtahemādi miśraṃ taptopalādi vā}%
\SaPair{दृश्यं पृथगशक्तानामक्षादीनां गतिः कथम् ॥}{dṛśyaṃ pṛthag aśaktānām akṣādīnāṃ gatiḥ katham}}
\SaBlock{\SaNum{2-89}{८९}{1}%
\SaPair{संयोगाच्चेत्समानोऽत्र प्रसङ्गो हेमसूतयोः ।}{saṃyogāc cet samāno 'tra prasaṅgo hemasūtayoḥ}%
\SaPair{दृश्यः संयोग इति चेत्कुतोऽदृष्टाश्रये गतिः ॥}{dṛśyaḥ saṃyoga iti cet kuto 'dṛṣṭāśraye gatiḥ}}
\SaBlock{\SaNum{2-90}{९०}{1}%
\SaPair{रसरूपादियोगश्च विरुद्ध उपचारतः ।}{rasarūpādiyogaś ca viruddha upacārataḥ}%
\SaPair{इष्टश्चेद्बुद्धिभेदोऽस्तु पङ्क्तिर्दीर्घेति वा कथम् ॥}{iṣṭaś ced buddhibhedo 'stu paṅktir dīrgheti vā katham}}
\bookmark[dest=sa2-91,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2415}\unichar{2407}}%
\SaBlock{\SaNum{2-91}{९१}{1}%
\SaPair{संख्यासंयोगकर्मादेरपि तद्वत्स्वरूपतः ।}{saṃkhyāsaṃyogakarmāder api tadvatsvarūpataḥ}%
\SaPair{अभिलापाच्च भेदेन रूपं बुद्धौ न भासते ॥}{abhilāpāc ca bhedena rūpaṃ buddhau na bhāsate}}
\SaBlock{\SaNum{2-92}{९२}{1}%
\SaPair{शब्दज्ञाने विकल्पेन वस्तुभेदानुसारिणा ।}{śabdajñāne vikalpena vastubhedānusāriṇā}%
\SaPair{गुणादिष्विव कल्प्यार्थे नष्टाजातेषु वा यथा ॥}{guṇādiṣv iva kalpyārthe naṣṭājāteṣu vā yathā}}
\SaBlock{\SaNum{2-93}{९३}{1}%
\SaPair{मतो यद्युपचारोऽत्र स इष्टो यन्निबन्धनः ।}{mato yady upacāro 'tra sa iṣṭo yannibandhanaḥ}%
\SaPair{स एव सर्वभावेषु हेतुः किं नेष्यते तयोः ॥}{sa eva sarvabhāveṣu hetuḥ kiṃ neṣyate tayoḥ}}
\SaBlock{\SaNum{2-94}{९४}{1}%
\SaPair{उपचारो न सर्वत्र यदि भिन्नविशेषणम् ।}{upacāro na sarvatra yadi bhinnaviśeṣaṇam}%
\SaPair{मुख्यमित्येव च कुतोऽभिन्नेऽभिन्नार्थतेति चेत् ॥}{mukhyam ity eva ca kuto 'bhinne 'bhinnārthateti cet}}
\SaBlock{\SaNum{2-95}{९५}{1}%
\SaPair{अनर्थान्तरहेतुत्वेऽप्यपर्यायः सितादिषु ।}{anarthāntarahetutve 'py aparyāyaḥ sitādiṣu}%
\SaPair{संख्यादियोगिनः शब्दास्तत्राप्यर्थान्तरं यदि ॥}{saṃkhyādiyoginaḥ śabdās tatrāpy arthāntaraṃ yadi}}
\SaBlock{\SaNum{2-96}{९६}{1}%
\SaPair{गुणद्रव्याविशेषः स्याद्भिन्नो व्यावृत्तिभेदतः ।}{guṇadravyāviśeṣaḥ syād bhinno vyāvṛttibhedataḥ}%
\SaPair{स्यादनर्थान्तरार्थत्वेऽप्यकर्माद्रव्यशब्दवत् ॥}{syād anarthāntarārthatve 'py akarmādravyaśabdavat}}
\SaBlock{\SaNum{2-97}{९७}{1}%
\SaPair{व्यतिरेकीव यच्चापि सूच्यते भाववाचिभिः ।}{vyatirekīva yac cāpi sūcyate bhāvavācibhiḥ}%
\SaPair{संख्यादि तद्वतः शब्दैस्तद्धर्मान्तरभेदकम् ॥}{saṃkhyādi tadvataḥ śabdais tad dharmāntarabhedakam}}
\SaBlock{\SaNum{2-98}{९८}{1}%
\SaPair{श्रुतिस्तन्मात्रजिज्ञासोरनाक्षिप्ताखिलापरा ।}{śrutis tanmātrajijñāsor anākṣiptākhilāparā}%
\SaPair{भिन्नं धर्ममिवाचष्टे योगोऽङ्गुल्या इति क्वचित् ॥}{bhinnaṃ dharmam ivācaṣṭe yogo 'ṅgulyā iti kvacit}}
\SaBlock{\SaNum{2-99}{९९}{1}%
\SaPair{युक्ताङ्गुलीति सर्वेषामाक्षेपाद्धर्मिवाचिनी ।}{yuktāṅgulīti sarveṣām ākṣepād dharmivācinī}%
\SaPair{ख्यातैकार्थाभिधानेऽपि तथा विहितसंस्थितिः ॥}{khyātaikārthābhidhāne 'pi tathā vihitasaṃsthitiḥ}}
\SaBlock{\SaNum{2-100}{१००}{1}%
\SaPair{रूपादिशक्तिभेदानामनाक्षेपेण वर्तते ।}{rūpādiśaktibhedānām anākṣepeṇa vartate}%
\SaPair{तत्समानफलाहेतुव्यवच्छेदे घटश्रुतिः ॥}{tatsamānaphalāhetuvyavacchede ghaṭaśrutiḥ}}
\SaBlock{\SaNum{2-101}{१०१}{1}%
\SaPair{अतो न रूपं घट इत्येकाधिकरणा श्रुतिः ।}{ato na rūpaṃ ghaṭa ity ekādhikaraṇā śrutiḥ}%
\SaPair{भेदश्चायमतो जातिसमुदायाभिधायिनोः ॥}{bhedaś cāyam ato jātisamudāyābhidhāyinoḥ}}
\SaBlock{\SaNum{2-102}{१०२}{1}%
\SaPair{रूपादयो घटस्येति तत्सामान्योपसर्जनाः ।}{rūpādayo ghaṭasyeti tatsāmānyopasarjanāḥ}%
\SaPair{तच्छक्तिभेदाः ख्याप्यन्ते वाच्योऽन्योऽप्यनया दिशा ॥}{tacchaktibhedāḥ khyāpyante vācyo 'nyo 'py anayā diśā}}
\bookmark[dest=sa2-103,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2406}\unichar{2409}}%
\SaBlock{\SaNum{2-103}{१०३}{1}%
\SaPair{हेतुत्वे च समस्तानामेकाङ्गविकलेऽपि न ।}{hetutve ca samastānām ekāṅgavikale 'pi na}%
\SaPair{प्रत्येकमपि सामर्थ्ये युगपद्बहुसम्भवः ॥}{pratyekam api sāmarthye yugapad bahusambhavaḥ}}
\SaBlock{\SaNum{2-104}{१०४}{0}%
\SaPair{नानेकत्वस्य तुल्यत्वात्प्राणापानौ नियामकौ ।}{nānekatvasya tulyatvāt prāṇāpānau niyāmakau}%
\SaPair{एकत्वेऽपि बहुव्यक्तिस्तद्धेतोर्नित्यसंनिधेः ॥}{ekatve 'pi bahuvyaktis taddhetor nityasaṃnidheḥ}}
\SaBlock{\SaNum{2-105}{१०५}{1}%
\SaPair{नानेकहेतुरिति चेन्नाविशेषात्क्रमादपि ।}{nānekahetur iti cen nāviśeṣāt kramād api}%
\SaPair{नैकप्राणेऽप्यनेकार्थग्रहणान्नियमस्ततः ॥}{naikaprāṇe 'py anekārthagrahaṇān niyamas tataḥ}}
\SaBlock{\SaNum{2-106}{१०६}{0}%
\SaPair{एकयानेकविज्ञाने बुद्ध्यास्तु सकृदेव तत् ।}{ekayānekavijñāne buddhyāstu sakṛd eva tat}%
\SaPair{अविरोधात्क्रमेणापि मा भूत्तदविशेषतः ॥}{avirodhāt krameṇāpi mā bhūt tadaviśeṣataḥ}}
\SaBlock{\SaNum{2-107}{१०७}{1}%
\SaPair{बहवः क्षणिकाः प्राणा अस्वजातीयकालिकाः ।}{bahavaḥ kṣaṇikāḥ prāṇā asvajātīyakālikāḥ}%
\SaPair{तादृशामेव चित्तानां कल्प्यन्ते यदि कारणम् ॥}{tādṛśām eva cittānāṃ kalpyante yadi kāraṇam}}
\SaBlock{\SaNum{2-108}{१०८}{1}%
\SaPair{क्रमवन्तः कथं ते स्युः क्रमवद्धेतुना विना ।}{kramavantaḥ kathaṃ te syuḥ kramavaddhetunā vinā}%
\SaPair{पूर्वस्वजातिहेतुत्वे न स्यादाद्यस्य सम्भवः ॥}{pūrvasvajātihetutve na syād ādyasya sambhavaḥ}}
\SaBlock{\SaNum{2-109}{१०९}{1}%
\SaPair{तद्धेतुस्तादृशो नास्ति सति वानेकता ध्रुवम् ।}{taddhetus tādṛśo nāsti sati vānekatā dhruvam}%
\SaPair{प्राणानां भिन्नदेशत्वात्सकृज्जन्म धियामतः ॥}{prāṇānāṃ bhinnadeśatvāt sakṛj janma dhiyām ataḥ}}
\SaBlock{\SaNum{2-110}{११०}{0}%
\SaPair{यद्येककालिकोऽनेकोऽप्येकचैतन्यकारणम् ।}{yady ekakāliko 'neko 'py ekacaitanyakāraṇam}%
\SaPair{एकस्यापि न वैकल्ये स्यान्मन्दश्वसितादिषु ॥}{ekasyāpi na vaikalye syān mandaśvasitādiṣu}}
\SaBlock{\SaNum{2-111}{१११}{1}%
\SaPair{अथ हेतुर्यथाभावं ज्ञानेऽपि स्याद्विशिष्टता ।}{atha hetur yathābhāvaṃ jñāne 'pi syād viśiṣṭatā}%
\SaPair{न हि तत्तस्य कार्यं यद्यस्य भेदान्न भिद्यते ॥}{na hi tat tasya kāryaṃ yad yasya bhedān na bhidyate}}
\SaBlock{\SaNum{2-112}{११२}{1}%
\SaPair{विज्ञानं शक्तिनियमादेकमेकस्य कारणम् ।}{vijñānaṃ śaktiniyamād ekam ekasya kāraṇam}%
\SaPair{अन्यार्थासक्तिविगुणे ज्ञानेऽनर्थान्तरग्रहात् ॥}{anyārthāsaktiviguṇe jñāne 'narthāntaragrahāt}}
\SaBlock{\SaNum{2-113}{११३}{1}%
\SaPair{शरीरात्सकृदुत्पन्ना धीः स्वजात्या नियम्यते ।}{śarīrāt sakṛd utpannā dhīḥ svajātyā niyamyate}%
\SaPair{परतश्चेत्समर्थस्य देहस्य विरतिः कुतः ॥}{parataś cet samarthasya dehasya viratiḥ kutaḥ}}
\SaBlock{\SaNum{2-114}{११४}{1}%
\SaPair{अनाश्रयान्निवृत्ते स्याच्छरीरे चेतसः स्थितिः ।}{anāśrayān nivṛtte syāc charīre cetasaḥ sthitiḥ}%
\SaPair{केवलस्येति चेच्चित्तसन्तानस्थितिकारणम् ॥}{kevalasyeti cec cittasantānasthitikāraṇam}}
\SaBlock{\SaNum{2-115}{११५}{1}%
\SaPair{तद्धेतुवृत्तिलाभाय नाङ्गतां यदि गच्छति ।}{taddhetuvṛttilābhāya nāṅgatāṃ yadi gacchati}%
\SaPair{हेतुर्देहान्तरोत्पत्तौ पञ्चायतनमैहिकम् ॥}{hetur dehāntarotpattau pañcāyatanam aihikam}}
\SaBlock{\SaNum{2-116}{११६}{1}%
\SaPair{तदङ्गभावहेतुत्वनिषेधेऽनुपलम्भनम् ।}{tadaṅgabhāvahetutvaniṣedhe 'nupalambhanam}%
\SaPair{अनिश्चयकरं प्रोक्तमिन्द्रियाद्यपि शेषवत् ॥}{aniścayakaraṃ proktam indriyādy api śeṣavat}}
\SaBlock{\SaNum{2-117}{११७}{1}%
\SaPair{दृष्टा च शक्तिः पूर्वेषामिन्द्रियाणां स्वजातिषु ।}{dṛṣṭā ca śaktiḥ pūrveṣām indriyāṇāṃ svajātiṣu}%
\SaPair{विकारदर्शनात्सिद्धमपरापरजन्म च ॥}{vikāradarśanāt siddham aparāparajanma ca}}
\SaBlock{\SaNum{2-118}{११८}{1}%
\SaPair{शरीराद्यदि तज्जन्म प्रसङ्गः पूर्ववद्भवेत् ।}{śarīrād yadi tajjanma prasaṅgaḥ pūrvavad bhavet}%
\SaPair{चित्ताच्चेत्तत एवास्तु जन्म देहान्तरस्य च ॥}{cittāc cet tata evāstu janma dehāntarasya ca}}
\SaBlock{\SaNum{2-119}{११९}{1}%
\SaPair{तस्मान्न हेतुवैकल्यात्सर्वेषामन्त्यचेतसाम् ।}{tasmān na hetuvaikalyāt sarveṣām antyacetasām}%
\SaPair{असन्धिरीदृशं तेन शेषवत्साधनं मतम् ॥}{asandhir īdṛśaṃ tena śeṣavat sādhanaṃ matam}}
\bookmark[dest=sa2-120,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2408}\unichar{2406}}%
\SaBlock{\SaNum{2-120}{१२०}{1}%
\SaPair{अभ्यासेन विशेषेऽपि लङ्घनोदकतापवत् ।}{abhyāsena viśeṣe 'pi laṅghanodakatāpavat}%
\SaPair{स्वभावातिक्रमो मा भूदिति चेदाहितः स चेत् ॥}{svabhāvātikramo mā bhūd iti ced āhitaḥ sa cet}}
\SaBlock{\SaNum{2-121}{१२१}{1}%
\SaPair{पुनर्यत्नमपेक्षेत यदि स्याच्चास्थिराश्रयः ।}{punar yatnam apekṣeta yadi syāc cāsthirāśrayaḥ}%
\SaPair{विशेषो नैव वर्धेत स्वभावश्च न तादृशः ॥}{viśeṣo naiva vardheta svabhāvaś ca na tādṛśaḥ}}
\SaBlock{\SaNum{2-122}{१२२}{1}%
\SaPair{तत्रोपयुक्तशक्तीनां विशेषानुत्तरान्प्रति ।}{tatropayuktaśaktīnāṃ viśeṣān uttarān prati}%
\SaPair{साधनानामसामर्थ्यान्नित्यं चानाश्रयस्थितेः ॥}{sādhanānām asāmarthyān nityaṃ cānāśrayasthiteḥ}}
\SaBlock{\SaNum{2-123}{१२३}{1}%
\SaPair{विशेषस्यास्वभावत्वाद्वृद्धावप्याहितो यदा ।}{viśeṣasyāsvabhāvatvād vṛddhāv apy āhito yadā}%
\SaPair{नापेक्षेत पुनर्यत्नं यत्नोऽन्यः स्याद्विशेषकृत् ॥}{nāpekṣeta punar yatnaṃ yatno 'nyaḥ syād viśeṣakṛt}}
\SaBlock{\SaNum{2-124}{१२४}{1}%
\SaPair{काष्ठपारदहेमादेरग्न्यादेरिव चेतसि ।}{kāṣṭhapāradahemāder agnyāder iva cetasi}%
\SaPair{अभ्यासजाः प्रवर्तन्ते स्वरसेन कृपादयः ॥}{abhyāsajāḥ pravartante svarasena kṛpādayaḥ}}
\SaBlock{\SaNum{2-125}{१२५}{1}%
\SaPair{तस्मात्स तेषामुत्पन्नः स्वभावो जायते गुणः ।}{tasmāt sa teṣām utpannaḥ svabhāvo jāyate guṇaḥ}%
\SaPair{तदुत्तरोत्तरो यत्नो विशेषस्य विधायकः ॥}{tad uttarottaro yatno viśeṣasya vidhāyakaḥ}}
\SaBlock{\SaNum{2-126}{१२६}{1}%
\SaPair{यस्माच्च तुल्यजातीयपूर्वबीजप्रवृद्धयः ।}{yasmāc ca tulyajātīyapūrvabījapravṛddhayaḥ}%
\SaPair{कृपादिबुद्धयस्तासां सत्यभ्यासे कुतः स्थितिः ॥}{kṛpādibuddhayas tāsāṃ saty abhyāse kutaḥ sthitiḥ}}
\SaBlock{\SaNum{2-127}{१२७}{1}%
\SaPair{न चैवं लङ्घनादेव लङ्घनं बलयत्नयोः ।}{na caivaṃ laṅghanād eva laṅghanaṃ balayatnayoḥ}%
\SaPair{तद्धेत्वोः स्थितशक्तित्वाल्लङ्घनस्य स्थितात्मता ॥}{taddhetvoḥ sthitaśaktitvāl laṅghanasya sthitātmatā}}
\SaBlock{\SaNum{2-128}{१२८}{1}%
\SaPair{तस्यादौ देहवैगुण्यात्पश्चाद्वदविलङ्घनम् ।}{tasyādau dehavaiguṇyāt paścādvad avilaṅghanam}%
\SaPair{शनैर्यत्नेन वैगुण्ये निरस्ते स्वबले स्थितिः ॥}{śanair yatnena vaiguṇye niraste svabale sthitiḥ}}
\SaBlock{\SaNum{2-129}{१२९}{1}%
\SaPair{कृपा स्वबीजप्रभवा स्वबीजप्रभवैर्न चेत् ।}{kṛpā svabījaprabhavā svabījaprabhavair na cet}%
\SaPair{विपक्षैर्बाध्यते चित्ते प्रयात्यत्यन्तसात्मताम् ॥}{vipakṣair bādhyate citte prayāty atyantasātmatām}}
\SaBlock{\SaNum{2-130}{१३०}{1}%
\SaPair{तथा हि मूलमभ्यासः पूर्वः पूर्वः परस्य तु ।}{tathā hi mūlam abhyāsaḥ pūrvaḥ pūrvaḥ parasya tu}%
\SaPair{कृपावैराग्यबोधादेश्चित्तधर्मस्य पाटवे ॥}{kṛpāvairāgyabodhādeś cittadharmasya pāṭave}}
\SaBlock{\SaNum{2-131}{१३१}{1}%
\SaPair{कृपात्मकत्वमभ्यासाद्घृणावैराग्यरागवत् ।}{kṛpātmakatvam abhyāsād ghṛṇāvairāgyarāgavat}%
\SaPair{निष्पन्नकरुणोत्कर्षः परदुःखाक्षमेरितः ॥}{niṣpannakaruṇotkarṣaḥ paraduḥkhākṣameritaḥ}}
\SaBlock{\SaNum{2-132}{१३२}{1}%
\SaPair{दयावान्दुःखहानार्थमुपायेष्वभियुज्यते ।}{dayāvān duḥkhahānārtham upāyeṣv abhiyujyate}%
\SaPair{परोक्षोपेयतद्धेतोस्तदाख्यानं हि दुष्करम् ॥}{parokṣopeyataddhetos tadākhyānaṃ hi duṣkaram}}
\bookmark[dest=sa2-133,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2409}\unichar{2409}}%
\SaBlock{\SaNum{2-133}{१३३}{1}%
\SaPair{युक्त्यागमाभ्यां विमृशन्दुःखहेतुं परीक्षते ।}{yuktyāgamābhyāṃ vimṛśan duḥkhahetuṃ parīkṣate}%
\SaPair{तस्यानित्यादिरूपं च दुःखस्यैव विशेषणैः ॥}{tasyānityādirūpaṃ ca duḥkhasyaiva viśeṣaṇaiḥ}}
\SaBlock{\SaNum{2-134}{१३४}{1}%
\SaPair{यतस्तथा स्थिते हेतौ निवृत्तिर्नेति पश्यति ।}{yatas tathā sthite hetau nivṛttir neti paśyati}%
\SaPair{फलस्य हेतोर्हानार्थं तद्विपक्षं परीक्षते ॥}{phalasya hetor hānārthaṃ tadvipakṣaṃ parīkṣate}}
\SaBlock{\SaNum{2-135}{१३५}{1}%
\SaPair{साध्यते तद्विपक्षोऽपि हेतो रूपावबोधतः ।}{sādhyate tadvipakṣo 'pi heto rūpāvabodhataḥ}%
\SaPair{आत्मात्मीयग्रहकृतः स्नेहः संस्कारगोचरः ॥}{ātmātmīyagrahakṛtaḥ snehaḥ saṃskāragocaraḥ}}
\SaBlock{\SaNum{2-136}{१३६}{1}%
\SaPair{हेतुर्विरोधि नैरात्म्यदर्शनं तस्य बाधकम् ।}{hetur virodhi nairātmyadarśanaṃ tasya bādhakam}%
\SaPair{बहुशो बहुधोपायं कालेन बहुनास्य च ॥}{bahuśo bahudhopāyaṃ kālena bahunāsya ca}}
\SaBlock{\SaNum{2-137}{१३७}{1}%
\SaPair{गच्छन्त्यभ्यस्यतस्तत्र गुणदोषाः प्रकाशताम् ।}{gacchanty abhyasyatas tatra guṇadoṣāḥ prakāśatām}%
\SaPair{बुद्धेश्च पाटवाद्धेतोर्वासनातः प्रहीयते ॥}{buddheś ca pāṭavād dhetor vāsanātaḥ prahīyate}}
\SaBlock{\SaNum{2-138}{१३८}{1}%
\SaPair{परार्थवृत्तेः खड्गादेर्विशेषोऽयं महामुनेः ।}{parārthavṛtteḥ khaḍgāder viśeṣo 'yaṃ mahāmuneḥ}%
\SaPair{उपायाभ्यास एवायं तादर्थ्याच्छासनं मतम् ॥}{upāyābhyāsa evāyaṃ tādarthyāc chāsanaṃ matam}}
\SaBlock{\SaNum{2-139}{१३९}{1}%
\SaPair{निष्पत्तेः प्रथमं भावाद्धेतुरुक्तमिदं द्वयम् ।}{niṣpatteḥ prathamaṃ bhāvād dhetur uktam idaṃ dvayam}%
\SaPair{हेतोः प्रहाणं त्रिगुणं सुगतत्वमनिश्रयात् ॥}{hetoḥ prahāṇaṃ triguṇaṃ sugatatvam aniśrayāt}}
\SaBlock{\SaNum{2-140}{१४०}{1}%
\SaPair{दुःखस्य शस्तं नैरात्म्यदृष्टेस्तद्युक्तितोऽपि वा ।}{duḥkhasya śastaṃ nairātmyadṛṣṭes tad yuktito 'pi vā}%
\SaPair{पुनरावृत्तिरित्युक्तौ जन्मदोषसमुद्भवौ ॥}{punarāvṛttir ity uktau janmadoṣasamudbhavau}}
\SaBlock{\SaNum{2-141}{१४१}{1}%
\SaPair{आत्मदर्शनबीजस्य हानादपुनरागमः ।}{ātmadarśanabījasya hānād apunarāgamaḥ}%
\SaPair{तद्भूतभिन्नात्मतया शेषमक्लेशनिर्ज्वरम् ॥}{tad bhūtabhinnātmatayā śeṣam akleśanirjvaram}}
\SaBlock{\SaNum{2-142}{१४२}{1}%
\SaPair{कायवाग्बुद्धिवैगुण्यं मार्गोक्त्यपटुतापि वा ।}{kāyavāgbuddhivaiguṇyaṃ mārgoktyapaṭutāpi vā}%
\SaPair{अशेषहानमभ्यासादुक्त्यादेर्दोषसंक्षयः ॥}{aśeṣahānam abhyāsād uktyāder doṣasaṃkṣayaḥ}}
\SaBlock{\SaNum{2-143}{१४३}{1}%
\SaPair{नेत्येके व्यतिरेकोऽस्य सन्दिग्धो व्यभिचार्यतः ।}{nety eke vyatireko 'sya sandigdho vyabhicāry ataḥ}%
\SaPair{अक्षयित्वं च दोषाणां नित्यत्वादनुपायतः ॥}{akṣayitvaṃ ca doṣāṇāṃ nityatvād anupāyataḥ}}
\SaBlock{\SaNum{2-144}{१४४}{1}%
\SaPair{उपायस्यापरिज्ञानादिति वा परिकल्पयेत् ।}{upāyasyāparijñānād iti vā parikalpayet}%
\SaPair{हेतुमत्त्वाद्विरुद्धस्य हेतोरभ्यासतः क्षयात् ॥}{hetumattvād viruddhasya hetor abhyāsataḥ kṣayāt}}
\SaBlock{\SaNum{2-145}{१४५}{1}%
\SaPair{हेतुस्वभावज्ञानेन तज्ज्ञानमपि साध्यते ।}{hetusvabhāvajñānena tajjñānam api sādhyate}%
\SaPair{तायः स्वदृष्टमार्गोक्तिर्वैफल्याद्वक्ति नानृतम् ॥}{tāyaḥ svadṛṣṭamārgoktir vaiphalyād vakti nānṛtam}}
\SaBlock{\SaNum{2-146}{१४६}{1}%
\SaPair{दयालुत्वात्परार्थं च सर्वारम्भाभियोगतः ।}{dayālutvāt parārthaṃ ca sarvārambhābhiyogataḥ}%
\SaPair{ततः प्रमाणं तायो वा चतुःसत्यप्रकाशनम् ॥}{tataḥ pramāṇaṃ tāyo vā catuḥsatyaprakāśanam}}
\bookmark[dest=sa2-147,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2410}\unichar{2413}}%
\SaBlock{\SaNum{2-147}{१४७}{1}%
\SaPair{दुःखं संसारिणः स्कन्धा रागादेः पाटवेक्षणात् ।}{duḥkhaṃ saṃsāriṇaḥ skandhā rāgādeḥ pāṭavekṣaṇāt}%
\SaPair{अभ्यासान्न यदृच्छातोऽहेतोर्जन्मविरोधतः ॥}{abhyāsān na yadṛcchāto 'hetor janmavirodhataḥ}}
\SaBlock{\SaNum{2-148}{१४८}{1}%
\SaPair{व्यभिचारान्न वातादिधर्मः प्रकृतिसंकरात् ।}{vyabhicārān na vātādidharmaḥ prakṛtisaṃkarāt}%
\SaPair{अदोषश्चेत्तदन्योऽपि धर्मः किं तस्य नेक्ष्यते ॥}{adoṣaś cet tadanyo 'pi dharmaḥ kiṃ tasya nekṣyate}}
\SaBlock{\SaNum{2-149}{१४९}{1}%
\SaPair{न सर्वधर्मः सर्वेषां समरागप्रसङ्गतः ।}{na sarvadharmaḥ sarveṣāṃ samarāgaprasaṅgataḥ}%
\SaPair{रूपादिवददोषश्चेत्तुल्यं तत्रापि चोदनम् ॥}{rūpādivad adoṣaś cet tulyaṃ tatrāpi codanam}}
\SaBlock{\SaNum{2-150}{१५०}{1}%
\SaPair{आधिपत्यं विशिष्टानां यदि तत्र न कर्मणाम् ।}{ādhipatyaṃ viśiṣṭānāṃ yadi tatra na karmaṇām}%
\SaPair{विशेषेऽपि च दोषाणामविशेषादसिद्धता ॥}{viśeṣe 'pi ca doṣāṇām aviśeṣād asiddhatā}}
\SaBlock{\SaNum{2-151}{१५१}{1}%
\SaPair{न विकाराद्विकारेण सर्वेषां न च सर्वजाः ।}{na vikārād vikāreṇa sarveṣāṃ na ca sarvajāḥ}%
\SaPair{कारणे वर्धमाने च कार्यहानिर्न युज्यते ॥}{kāraṇe vardhamāne ca kāryahānir na yujyate}}
\SaBlock{\SaNum{2-152}{१५२}{1}%
\SaPair{तापादिष्विव रागादेर्विकारोऽपि सुखादिजः ।}{tāpādiṣv iva rāgāder vikāro 'pi sukhādijaḥ}%
\SaPair{वैषम्यजेन दुःखेन रागस्यानुद्भवो यदि ॥}{vaiṣamyajena duḥkhena rāgasyānudbhavo yadi}}
\SaBlock{\SaNum{2-153}{१५३}{1}%
\SaPair{वाच्यं केनोद्भवः साम्यान्मदवृद्धिः स्मरस्ततः ।}{vācyaṃ kenodbhavaḥ sāmyān madavṛddhiḥ smaras tataḥ}%
\SaPair{रागी विषमदोषोऽपि दृष्टः साम्येऽपि नापरः ॥}{rāgī viṣamadoṣo 'pi dṛṣṭaḥ sāmye 'pi nāparaḥ}}
\SaBlock{\SaNum{2-154}{१५४}{1}%
\SaPair{क्षयादसृक्स्रुतोऽप्यन्ये नैकस्त्रीनियतो मदः ।}{kṣayād asṛksruto 'py anye naikastrīniyato madaḥ}%
\SaPair{तेनैकस्यां न तीव्रः स्यादङ्गं रूपाद्यपीति चेत् ॥}{tenaikasyāṃ na tīvraḥ syād aṅgaṃ rūpādy apīti cet}}
\SaBlock{\SaNum{2-155}{१५५}{1}%
\SaPair{न सर्वेषामनेकान्तान्न चाप्यनियतो भवेत् ।}{na sarveṣām anekāntān na cāpy aniyato bhavet}%
\SaPair{अगुणग्राहिणोऽपि स्यादङ्गं सोऽपि गुणग्रहः ॥}{aguṇagrāhiṇo 'pi syād aṅgaṃ so 'pi guṇagrahaḥ}}
\SaBlock{\SaNum{2-156}{१५६}{1}%
\SaPair{यदि सर्वो गुणग्राही स्याद्धेतोरविशेषतः ।}{yadi sarvo guṇagrāhī syād dhetor aviśeṣataḥ}%
\SaPair{यदवस्थो मतो रागी न द्वेषी स्याच्च तादृशः ॥}{yadavastho mato rāgī na dveṣī syāc ca tādṛśaḥ}}
\SaBlock{\SaNum{2-157}{१५७}{0}%
\SaPair{तयोरसमरूपत्वान्नियमश्चात्र नेक्ष्यते ।}{tayor asamarūpatvān niyamaś cātra nekṣyate}%
\SaPair{सजातिवासनाभेदप्रतिबद्धप्रवृत्तयः ॥}{sajātivāsanābhedapratibaddhapravṛttayaḥ}}
\SaBlock{\SaNum{2-158}{१५८}{1}%
\SaPair{यस्य रागादयस्तस्य नैते दोषाः प्रसङ्गिनः ।}{yasya rāgādayas tasya naite doṣāḥ prasaṅginaḥ}%
\SaPair{एतेन भूतधर्मत्वं निषिद्धं निश्रयस्य च ॥}{etena bhūtadharmatvaṃ niṣiddhaṃ niśrayasya ca}}
\SaBlock{\SaNum{2-159}{१५९}{1}%
\SaPair{निषेधान्न पृथिव्यादिनिश्रिता धवलादयः ।}{niṣedhān na pṛthivyādiniśritā dhavalādayaḥ}%
\SaPair{तदुपादायशब्दश्च हेत्वर्थः स्वाश्रयेण च ॥}{tadupādāyaśabdaś ca hetvarthaḥ svāśrayeṇa ca}}
\SaBlock{\SaNum{2-160}{१६०}{1}%
\SaPair{अविनिर्भागवर्तित्वादाश्रयोऽयुक्तमन्यथा ।}{avinirbhāgavartitvād āśrayo 'yuktam anyathā}%
\SaPair{मदादिशक्तेरिव चेद्विनिर्भागो न वस्तुनः ॥}{madādiśakter iva ced vinirbhāgo na vastunaḥ}}
\SaBlock{\SaNum{2-161}{१६१}{1}%
\SaPair{शक्तिरर्थान्तरं वस्तु नश्येन्नाश्रितमाश्रये ।}{śaktir arthāntaraṃ vastu naśyen nāśritam āśraye}%
\SaPair{तिष्ठत्यविकले याति तत्तुल्यं चेन्न भेदतः ॥}{tiṣṭhaty avikale yāti tat tulyaṃ cen na bhedataḥ}}
\SaBlock{\SaNum{2-162}{१६२}{1}%
\SaPair{भूतचेतनयोर्भिन्नप्रतिभासावबोधतः ।}{bhūtacetanayor bhinnapratibhāsāvabodhataḥ}%
\SaPair{आविकारं च कायस्य तुल्यरूपं भवेन्मनः ॥}{āvikāraṃ ca kāyasya tulyarūpaṃ bhaven manaḥ}}
\SaBlock{\SaNum{2-163}{१६३}{1}%
\SaPair{रूपादिवद्विकल्पस्य कैवार्थपरतन्त्रता ।}{rūpādivad vikalpasya kaivārthaparatantratā}%
\SaPair{अनपेक्ष्य यदा कायं वासनाबोधकारणम् ॥}{anapekṣya yadā kāyaṃ vāsanābodhakāraṇam}}
\SaBlock{\SaNum{2-164}{१६४}{1}%
\SaPair{ज्ञानं स्यात्कस्यचित्किंचित्कुतश्चित्तेन किंचन ।}{jñānaṃ syāt kasyacit kiṃcit kutaścit tena kiṃcana}%
\SaPair{अविज्ञानस्य विज्ञानानुपादानाच्च सिध्यति ॥}{avijñānasya vijñānānupādānāc ca sidhyati}}
\bookmark[dest=sa2-165,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2412}\unichar{2411}}%
\SaBlock{\SaNum{2-165}{१६५}{1}%
\SaPair{विज्ञानशक्तिसम्बन्धादिष्टं चेत्सर्ववस्तुनः ।}{vijñānaśaktisambandhād iṣṭaṃ cet sarvavastunaḥ}%
\SaPair{एतत्सांख्यपशोः कोऽन्यः सलज्जो वक्तुमीहते ॥}{etat sāṃkhyapaśoḥ ko 'nyaḥ salajjo vaktum īhate}}
\SaBlock{\SaNum{2-166}{१६६}{1}%
\SaPair{अदृष्टपूर्वमस्तीति तृणाग्रे करिणां शतम् ।}{adṛṣṭapūrvam astīti tṛṇāgre kariṇāṃ śatam}%
\SaPair{यद्रूपं दृश्यतां यातं तद्रूपं प्राङ्न दृश्यते ॥}{yad rūpaṃ dṛśyatāṃ yātaṃ tad rūpaṃ prāṅ na dṛśyate}}
\SaBlock{\SaNum{2-167}{१६७}{1}%
\SaPair{शतधा विप्रकीर्णेऽपि हेतौ तद्विद्यते कथम् ।}{śatadhā viprakīrṇe 'pi hetau tad vidyate katham}%
\SaPair{रागाद्यनियमोऽपूर्वप्रादुर्भावे प्रसज्यते ॥}{rāgādyaniyamo 'pūrvaprādurbhāve prasajyate}}
\SaBlock{\SaNum{2-168}{१६८}{1}%
\SaPair{भूतात्मतानतिक्रान्तेः सर्वो रागादिमान्यदि ।}{bhūtātmatānatikrānteḥ sarvo rāgādimān yadi}%
\SaPair{सर्वः समानरागः स्याद्भूतातिशयतो न चेत् ॥}{sarvaḥ samānarāgaḥ syād bhūtātiśayato na cet}}
\SaBlock{\SaNum{2-169}{१६९}{1}%
\SaPair{भूतानां प्राणिताऽभेदेऽप्ययं भेदो यदाश्रयः ।}{bhūtānāṃ prāṇitā'bhede 'py ayaṃ bhedo yadāśrayaḥ}%
\SaPair{तन्निर्ह्रासातिशयवत्तद्भावात्तानि हापयेत् ॥}{tan nirhrāsātiśayavat tadbhāvāt tāni hāpayet}}
\SaBlock{\SaNum{2-170}{१७०}{1}%
\SaPair{न चेद्भेदेऽपि रागादिहेतुतुल्यात्मताक्षयः ।}{na ced bhede 'pi rāgādihetutulyātmatākṣayaḥ}%
\SaPair{सर्वत्र रागः सदृशः स्याद्धेतोः सदृशात्मनः ॥}{sarvatra rāgaḥ sadṛśaḥ syād dhetoḥ sadṛśātmanaḥ}}
\SaBlock{\SaNum{2-171}{१७१}{1}%
\SaPair{न हि गोप्रत्ययस्यास्ति समानात्मभुवः क्वचित् ।}{na hi gopratyayasyāsti samānātmabhuvaḥ kvacit}%
\SaPair{तारतम्यं पृथिव्यादौ प्राणितादेरिहापि वा ॥}{tāratamyaṃ pṛthivyādau prāṇitāder ihāpi vā}}
\SaBlock{\SaNum{2-172}{१७२}{1}%
\SaPair{औष्ण्यस्य तारतम्येऽपि नानुष्णोऽग्निः कदाचन ।}{auṣṇyasya tāratamye 'pi nānuṣṇo 'gniḥ kadācana}%
\SaPair{तथेहापीति चेन्नाग्नेरौष्ण्याद्भेदनिषेधतः ॥}{tathehāpīti cen nāgner auṣṇyād bhedaniṣedhataḥ}}
\SaBlock{\SaNum{2-173}{१७३}{0}%
\SaPair{तारतम्यानुभविनो यस्यान्यस्य सतो गुणाः ।}{tāratamyānubhavino yasyānyasya sato guṇāḥ}%
\SaPair{ते क्वचित्प्रतिहन्यन्ते तद्भेदे धवलादिवत् ॥}{te kvacit pratihanyante tadbhede dhavalādivat}}
\SaBlock{\SaNum{2-174}{१७४}{1}%
\SaPair{रूपादिवन्न नियमस्तेषां भूताविभागतः ।}{rūpādivan na niyamas teṣāṃ bhūtāvibhāgataḥ}%
\SaPair{तत्तुल्यं चेन्न रागादेः सहोत्पत्तिप्रसङ्गतः ॥}{tat tulyaṃ cen na rāgādeḥ sahotpattiprasaṅgataḥ}}
\SaBlock{\SaNum{2-175}{१७५}{1}%
\SaPair{विकल्प्यविषयत्वाच्च विषया न नियामकाः ।}{vikalpyaviṣayatvāc ca viṣayā na niyāmakāḥ}%
\SaPair{सभागहेतुविरहाद्रागादेर्नियमो न वा ॥}{sabhāgahetuvirahād rāgāder niyamo na vā}}
\SaBlock{\SaNum{2-176}{१७६}{1}%
\SaPair{सर्वदा सर्वबुद्धीनां जन्म वा हेतुसंनिधेः ।}{sarvadā sarvabuddhīnāṃ janma vā hetusaṃnidheḥ}%
\SaPair{कदाचिदुपलम्भात्तदध्रुवं दोषनिश्रयात् ॥}{kadācid upalambhāt tad adhruvaṃ doṣaniśrayāt}}
\SaBlock{\SaNum{2-177}{१७७}{1}%
\SaPair{दुःखं हेतुवशत्वाच्च न चात्मा नाप्यधिष्ठितम् ।}{duḥkhaṃ hetuvaśatvāc ca na cātmā nāpy adhiṣṭhitam}%
\SaPair{नाकारणमधिष्ठाता नित्यं वा जनकं कथम् ॥}{nākāraṇam adhiṣṭhātā nityaṃ vā janakaṃ katham}}
\bookmark[dest=sa2-178,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2413}\unichar{2414}}%
\SaBlock{\SaNum{2-178}{१७८}{1}%
\SaPair{तस्मादनेकमेकस्माद्भिन्नकालं न जायते ।}{tasmād anekam ekasmād bhinnakālaṃ na jāyate}%
\SaPair{कार्यानुत्पादतोऽन्येषु संगतेष्वपि हेतुषु ॥}{kāryānutpādato 'nyeṣu saṃgateṣv api hetuṣu}}
\SaBlock{\SaNum{2-179}{१७९}{1}%
\SaPair{हेत्वन्तरानुमानं स्यान्नैतन्नित्येषु विद्यते ।}{hetvantarānumānaṃ syān naitan nityeṣu vidyate}%
\SaPair{कादाचित्कतया सिद्धा दुःखस्यास्य सहेतुता ॥}{kādācitkatayā siddhā duḥkhasyāsya sahetutā}}
\SaBlock{\SaNum{2-180}{१८०}{1}%
\SaPair{नित्यं सत्त्वमसत्त्वं वाऽहेतोरन्यानपेक्षणात् ।}{nityaṃ sattvam asattvaṃ vā 'hetor anyānapekṣaṇāt}%
\SaPair{तैक्ष्ण्यादीनां यथा नास्ति कारणं कण्टकादिषु ॥}{taikṣṇyādīnāṃ yathā nāsti kāraṇaṃ kaṇṭakādiṣu}}
\SaBlock{\SaNum{2-181}{१८१}{1}%
\SaPair{तथाकारणमेतत्स्यादिति केचित्प्रचक्षते ।}{tathākāraṇam etat syād iti kecit pracakṣate}%
\SaPair{सत्येव यस्मिन्यज्जन्म विकारे वापि विक्रिया ॥}{saty eva yasmin yaj janma vikāre vāpi vikriyā}}
\SaBlock{\SaNum{2-182}{१८२}{1}%
\SaPair{तत्तस्य कारणं प्राहुस्तत्तेषामपि विद्यते ।}{tat tasya kāraṇaṃ prāhus tat teṣām api vidyate}%
\SaPair{स्पर्शस्य रूपहेतुत्वाद्दर्शनेऽस्ति निमित्तता ॥}{sparśasya rūpahetutvād darśane 'sti nimittatā}}
\bookmark[dest=sa2-183,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2414}\unichar{2409}}%
\SaBlock{\SaNum{2-183}{१८३}{1}%
\SaPair{नित्यानां प्रतिषेधेन नेश्वरादेश्च सम्भवः ।}{nityānāṃ pratiṣedhena neśvarādeś ca sambhavaḥ}%
\SaPair{असामर्थ्यादतो हेतुर्भववाञ्छा परिग्रहः ॥}{asāmarthyād ato hetur bhavavāñchā parigrahaḥ}}
\SaBlock{\SaNum{2-184}{१८४}{1}%
\SaPair{यस्माद्देशविशेषस्य तत्प्राप्त्याशाकृतो नृणाम् ।}{yasmād deśaviśeṣasya tatprāptyāśākṛto nṛṇām}%
\SaPair{सा भवेच्छाप्त्यनाप्तीच्छोः प्रवृत्तिः सुखदुःखयोः ॥}{sā bhavecchāptyanāptīcchoḥ pravṛttiḥ sukhaduḥkhayoḥ}}
\SaBlock{\SaNum{2-185}{१८५}{1}%
\SaPair{यतोऽपि प्राणिनः कामविभवेच्छे च ते मते ।}{yato 'pi prāṇinaḥ kāmavibhavecche ca te mate}%
\SaPair{सर्वत्र चात्मस्नेहस्य हेतुत्वात्सम्प्रवर्तते ॥}{sarvatra cātmasnehasya hetutvāt sampravartate}}
\SaBlock{\SaNum{2-186}{१८६}{1}%
\SaPair{असुखे सुखसंज्ञस्य तस्मात्तृष्णा भवाश्रयः ।}{asukhe sukhasaṃjñasya tasmāt tṛṣṇā bhavāśrayaḥ}%
\SaPair{विरक्तजन्मादृष्टेरित्याचार्याः सम्प्रचक्षते ॥}{viraktajanmādṛṣṭer ity ācāryāḥ sampracakṣate}}
\SaBlock{\SaNum{2-187}{१८७}{1}%
\SaPair{अदेहरागादृष्टेश्च देहाद्रागसमुद्भवः ।}{adeharāgādṛṣṭeś ca dehād rāgasamudbhavaḥ}%
\SaPair{निमित्तोपगमादिष्टमुपादानं तु वार्यते ॥}{nimittopagamād iṣṭam upādānaṃ tu vāryate}}
\SaBlock{\SaNum{2-188}{१८८}{1}%
\SaPair{इमां तु युक्तिमन्विच्छन्बाधते स्वमतं स्वयम् ।}{imāṃ tu yuktim anvicchan bādhate svamataṃ svayam}%
\SaPair{जन्मना सहभावश्चेज्जातानां रागदर्शनात् ॥}{janmanā sahabhāvaś cej jātānāṃ rāgadarśanāt}}
\SaBlock{\SaNum{2-189}{१८९}{1}%
\SaPair{सभागजातेः प्राक्सिद्धिः कारणत्वेऽपि नोदितम् ।}{sabhāgajāteḥ prāk siddhiḥ kāraṇatve 'pi noditam}%
\SaPair{अज्ञानमुक्ता तृष्णैव सन्तानप्रेरणाद्भवे ॥}{ajñānam uktā tṛṣṇaiva santānapreraṇād bhave}}
\SaBlock{\SaNum{2-190}{१९०}{1}%
\SaPair{आनन्तर्यान्न कर्मापि सति तस्मिन्नसम्भवात् ।}{ānantaryān na karmāpi sati tasminn asambhavāt}%
\SaPair{तदनात्यन्तिकं हेतोः प्रतिबन्धादिसम्भवात् ॥}{tad anātyantikaṃ hetoḥ pratibandhādisambhavāt}}
\SaBlock{\SaNum{2-191}{१९१}{1}%
\SaPair{संसारित्वादनिर्मोक्षो नेष्टत्वादप्रसिद्धितः ।}{saṃsāritvād anirmokṣo neṣṭatvād aprasiddhitaḥ}%
\SaPair{यावदात्मनि न प्रेम्णो हानिः स परितस्यति ॥}{yāvad ātmani na premṇo hāniḥ sa paritasyati}}
\SaBlock{\SaNum{2-192}{१९२}{1}%
\SaPair{तावद्दुःखितमारोप्य न च स्वस्थोऽवतिष्ठते ।}{tāvad duḥkhitam āropya na ca svastho 'vatiṣṭhate}%
\SaPair{मिथ्याध्यारोपहानार्थं यत्नोऽसत्यपि मोक्तरि ॥}{mithyādhyāropahānārthaṃ yatno 'saty api moktari}}
\bookmark[dest=sa2-193,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2415}\unichar{2409}}%
\SaBlock{\SaNum{2-193}{१९३}{1}%
\SaPair{अवस्था वीतरागाणां दयया कर्मणापि वा ।}{avasthā vītarāgāṇāṃ dayayā karmaṇāpi vā}%
\SaPair{आक्षिप्तेऽविनिवृत्तीष्टेः सहकारिक्षयादलम् ॥}{ākṣipte 'vinivṛttīṣṭeḥ sahakārikṣayād alam}}
\SaBlock{\SaNum{2-194}{१९४}{1}%
\SaPair{नाक्षेप्तुमपरं कर्म भवतृष्णाविलङ्घिनाम् ।}{nākṣeptum aparaṃ karma bhavatṛṣṇāvilaṅghinām}%
\SaPair{दुःखज्ञानेऽविरुद्धस्य पूर्वसंस्कारवाहिनी ॥}{duḥkhajñāne 'viruddhasya pūrvasaṃskāravāhinī}}
\SaBlock{\SaNum{2-195}{१९५}{1}%
\SaPair{वस्तुधर्मो दयोत्पत्तिर्न सा सत्त्वानुरोधिनी ।}{vastudharmo dayotpattir na sā sattvānurodhinī}%
\SaPair{आत्मान्तरसमारोपाद्रागो धर्मेऽतदात्मके ॥}{ātmāntarasamāropād rāgo dharme 'tadātmake}}
\SaBlock{\SaNum{2-196}{१९६}{1}%
\SaPair{दुःखसन्तानसंस्पर्शमात्रेणैव दयोदयः ।}{duḥkhasantānasaṃsparśamātreṇaiva dayodayaḥ}%
\SaPair{मोहश्च मूलं दोषाणां स च सत्त्वग्रहो विना ॥}{mohaś ca mūlaṃ doṣāṇāṃ sa ca sattvagraho vinā}}
\SaBlock{\SaNum{2-197}{१९७}{1}%
\SaPair{तेनाघहेतौ न द्वेषो न दोषोऽतः कृपा मता ।}{tenāghahetau na dveṣo na doṣo 'taḥ kṛpā matā}%
\SaPair{नामुक्तिः पूर्वसंस्कारक्षयेऽन्याप्रतिसन्धितः ॥}{nāmuktiḥ pūrvasaṃskārakṣaye 'nyāpratisandhitaḥ}}
\SaBlock{\SaNum{2-198}{१९८}{1}%
\SaPair{अक्षीणशक्तिः संस्कारो येषां तिष्ठन्ति तेऽनघाः ।}{akṣīṇaśaktiḥ saṃskāro yeṣāṃ tiṣṭhanti te 'naghāḥ}%
\SaPair{मन्दत्वात्करुणायाश्च न यत्नः स्थापने महान् ॥}{mandatvāt karuṇāyāś ca na yatnaḥ sthāpane mahān}}
\SaBlock{\SaNum{2-199}{१९९}{1}%
\SaPair{तिष्ठन्त्येव पराधीना येषां तु महती कृपा ।}{tiṣṭhanty eva parādhīnā yeṣāṃ tu mahatī kṛpā}%
\SaPair{सत्कायदृष्टेर्विगमादाद्य एवाभवो भवेत् ॥}{satkāyadṛṣṭer vigamād ādya evābhavo bhavet}}
\SaBlock{\SaNum{2-200}{२००}{1}%
\SaPair{मार्गे चेत्सहजाहानेर्न हानौ वा भवः कुतः ।}{mārge cet sahajāhāner na hānau vā bhavaḥ kutaḥ}%
\SaPair{सुखी भवेयं दुःखी वा मा भूवमिति तृष्यतः ॥}{sukhī bhaveyaṃ duḥkhī vā mā bhūvam iti tṛṣyataḥ}}
\SaBlock{\SaNum{2-201}{२०१}{1}%
\SaPair{यैवाहमिति धीः सैव सहजं सत्त्वदर्शनम् ।}{yaivāham iti dhīḥ saiva sahajaṃ sattvadarśanam}%
\SaPair{न ह्यपश्यन्नहमिति स्निह्यत्यात्मनि कश्चन ॥}{na hy apaśyann aham iti snihyaty ātmani kaścana}}
\SaBlock{\SaNum{2-202}{२०२}{1}%
\SaPair{न चात्मनि विना प्रेम्णा सुखकामोऽभिधावति ।}{na cātmani vinā premṇā sukhakāmo 'bhidhāvati}%
\SaPair{दुःखोत्पादस्य हेतुत्वं बन्धो नित्यस्य तत्कुतः ॥}{duḥkhotpādasya hetutvaṃ bandho nityasya tat kutaḥ}}
\SaBlock{\SaNum{2-203}{२०३}{1}%
\SaPair{अदुःखोत्पादहेतुत्वं मोक्षो नित्यस्य तत्कुतः ।}{aduḥkhotpādahetutvaṃ mokṣo nityasya tat kutaḥ}%
\SaPair{अनित्यत्वेन योऽवाच्यः स हेतुर्न हि कस्यचित् ॥}{anityatvena yo 'vācyaḥ sa hetur na hi kasyacit}}
\SaBlock{\SaNum{2-204}{२०४}{1}%
\SaPair{बन्धमोक्षाववाच्येऽपि न विद्येते कथंचन ।}{bandhamokṣāv avācye 'pi na vidyete kathaṃcana}%
\SaPair{नित्यं तमाहुर्विद्वांसो यः स्वभावो न नश्यति ॥}{nityaṃ tam āhur vidvāṃso yaḥ svabhāvo na naśyati}}
\SaBlock{\SaNum{2-205}{२०५}{1}%
\SaPair{त्यक्त्वेमां ह्रेपणीं दृष्टिमतो नित्यः स उच्यताम् ।}{tyaktvemāṃ hrepaṇīṃ dṛṣṭim ato nityaḥ sa ucyatām}%
\SaPair{उक्तो मार्गस्तदभ्यासादाश्रयः परिवर्तते ॥}{ukto mārgas tadabhyāsād āśrayaḥ parivartate}}
\bookmark[dest=sa2-206,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2406}\unichar{2412}}%
\SaBlock{\SaNum{2-206}{२०६}{1}%
\SaPair{सात्म्येऽपि दोषभावश्चेन्मार्गवन्नाविभुत्वतः ।}{sātmye 'pi doṣabhāvaś cen mārgavan nāvibhutvataḥ}%
\SaPair{विषयग्रहणं धर्मो विज्ञानस्य यथास्ति सः ॥}{viṣayagrahaṇaṃ dharmo vijñānasya yathāsti saḥ}}
\SaBlock{\SaNum{2-207}{२०७}{1}%
\SaPair{गृह्यते सोऽस्य जनको विद्यमानात्मनेति च ।}{gṛhyate so 'sya janako vidyamānātmaneti ca}%
\SaPair{एषा प्रकृतिरस्यास्तन्निमित्तान्तरतः स्खलत् ॥}{eṣā prakṛtir asyās tan nimittāntarataḥ skhalat}}
\SaBlock{\SaNum{2-208}{२०८}{1}%
\SaPair{व्यावृत्तौ प्रत्ययापेक्षमदृढं सर्पबुद्धिवत् ।}{vyāvṛttau pratyayāpekṣam adṛḍhaṃ sarpabuddhivat}%
\SaPair{प्रभास्वरमिदं चित्तं प्रकृत्यागन्तवो मलाः ॥}{prabhāsvaram idaṃ cittaṃ prakṛtyāgantavo malāḥ}}
\SaBlock{\SaNum{2-209}{२०९}{1}%
\SaPair{तत्प्रागप्यसमर्थानां पश्चाच्छक्तिः क्व तन्मये ।}{tat prāg apy asamarthānāṃ paścāc chaktiḥ kva tanmaye}%
\SaPair{नालं प्ररोढुमत्यन्तं स्यन्दिन्यामग्निवद्भुवि ॥}{nālaṃ praroḍhum atyantaṃ syandinyām agnivad bhuvi}}
\SaBlock{\SaNum{2-210}{२१०}{1}%
\SaPair{बाधकोत्पत्तिसामर्थ्यगर्भे शक्तोऽपि वस्तुनि ।}{bādhakotpattisāmarthyagarbhe śakto 'pi vastuni}%
\SaPair{निरुपद्रवभूतार्थस्वभावस्य विपर्ययैः ॥}{nirupadravabhūtārthasvabhāvasya viparyayaiḥ}}
\SaBlock{\SaNum{2-211}{२११}{1}%
\SaPair{न बाधा यत्नवत्त्वेऽपि बुद्धेस्तत्पक्षपाततः ।}{na bādhā yatnavattve 'pi buddhes tatpakṣapātataḥ}%
\SaPair{आत्मग्रहैकयोनित्वात्कार्यकारणभावतः ॥}{ātmagrahaikayonitvāt kāryakāraṇabhāvataḥ}}
\SaBlock{\SaNum{2-212}{२१२}{0}%
\SaPair{रागप्रतिघयोर्बाधा भेदेऽपि न परस्परम् ।}{rāgapratighayor bādhā bhede 'pi na parasparam}%
\SaPair{मोहाविरोधान्मैत्र्यादेर्नात्यन्तं दोषनिग्रहः ॥}{mohāvirodhān maitryāder nātyantaṃ doṣanigrahaḥ}}
\SaBlock{\SaNum{2-213}{२१३}{1}%
\SaPair{तन्मूलाश्च मलाः सर्वे स च सत्कायदर्शनम् ।}{tanmūlāś ca malāḥ sarve sa ca satkāyadarśanam}%
\SaPair{विद्यायाः प्रतिपक्षत्वाच्चैत्तत्वेनोपलब्धितः ॥}{vidyāyāḥ pratipakṣatvāc caittatvenopalabdhitaḥ}}
\SaBlock{\SaNum{2-214}{२१४}{1}%
\SaPair{मिथ्योपलब्धिरज्ञानमुक्तेश्चान्यदयुक्तिमत् ।}{mithyopalabdhir ajñānam ukteś cānyad ayuktimat}%
\SaPair{व्याख्येयोऽत्र विरोधो यस्तद्विरोधाच्च तन्मयैः ॥}{vyākhyeyo 'tra virodho yas tadvirodhāc ca tanmayaiḥ}}
\SaBlock{\SaNum{2-215}{२१५}{1}%
\SaPair{विरोधः शून्यतादृष्टेः सर्वदोषैः प्रसिध्यति ।}{virodhaḥ śūnyatādṛṣṭeḥ sarvadoṣaiḥ prasidhyati}%
\SaPair{नाक्षयः प्राणिधर्मत्वाद्रूपादिवदसिद्धितः ॥}{nākṣayaḥ prāṇidharmatvād rūpādivad asiddhitaḥ}}
\SaBlock{\SaNum{2-216}{२१६}{1}%
\SaPair{सम्बन्धे प्रतिपक्षस्य त्यागस्य दर्शनादपि ।}{sambandhe pratipakṣasya tyāgasya darśanād api}%
\SaPair{न काठिन्यवदुत्पत्तिः पुनर्दोषविरोधिनः ॥}{na kāṭhinyavad utpattiḥ punar doṣavirodhinaḥ}}
\SaBlock{\SaNum{2-217}{२१७}{1}%
\SaPair{सात्मत्वेनानपायत्वादनेकान्ताच्च भस्मवत् ।}{sātmatvenānapāyatvād anekāntāc ca bhasmavat}%
\SaPair{यः पश्यत्यात्मानं तत्रास्याहमिति शाश्वतः स्नेहः ॥}{yaḥ paśyaty ātmānaṃ tatrāsyāham iti śāśvataḥ snehaḥ}}
\SaBlock{\SaNum{2-218}{२१८}{1}%
\SaPair{स्नेहात्सुखेषु तृष्यति तृष्णा दोषांस्तिरस्कुरुते ।}{snehāt sukheṣu tṛṣyati tṛṣṇā doṣāṃs tiraskurute}%
\SaPair{गुणदर्शी परितृष्यन्ममेति तत्साधनान्युपादत्ते ॥}{guṇadarśī paritṛṣyan mameti tatsādhanāny upādatte}}
\SaBlock{\SaNum{2-219}{२१९}{1}%
\SaPair{तेनात्माभिनिवेशो यावत्तावत्स संसारे ।}{tenātmābhiniveśo yāvat tāvat sa saṃsāre}%
\SaPair{आत्मनि सति परसंज्ञा स्वपरविभागात्परिग्रहद्वेषौ ॥}{ātmani sati parasaṃjñā svaparavibhāgāt parigrahadveṣau}}
\SaBlock{\SaNum{2-220}{२२०}{1}%
\SaPair{अनयोः सम्प्रतिबद्धाः सर्वे दोषाः प्रजायन्ते ।}{anayoḥ sampratibaddhāḥ sarve doṣāḥ prajāyante}%
\SaPair{नियमेनात्मनि स्निह्यंस्तदीये न विरज्यते ॥}{niyamenātmani snihyaṃs tadīye na virajyate}}
\bookmark[dest=sa2-221,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2408}\unichar{2407}}%
\SaBlock{\SaNum{2-221}{२२१}{1}%
\SaPair{न चास्त्यात्मनि निर्दोषे स्नेहापगमकारणम् ।}{na cāsty ātmani nirdoṣe snehāpagamakāraṇam}%
\SaPair{स्नेहः सदोष इति चेत्ततः किं तस्य वर्जनम् ॥}{snehaḥ sadoṣa iti cet tataḥ kiṃ tasya varjanam}}
\SaBlock{\SaNum{2-222}{२२२}{1}%
\SaPair{अदूषितेऽस्य विषये न शक्यं तस्य वर्जनम् ।}{adūṣite 'sya viṣaye na śakyaṃ tasya varjanam}%
\SaPair{प्रहाणिरिच्छाद्वेषादेर्गुणदोषानुबन्धिनः ॥}{prahāṇir icchādveṣāder guṇadoṣānubandhinaḥ}}
\SaBlock{\SaNum{2-223}{२२३}{1}%
\SaPair{तयोरदृष्टिर्विषये न तु बाह्येषु यः क्रमः ।}{tayor adṛṣṭir viṣaye na tu bāhyeṣu yaḥ kramaḥ}%
\SaPair{न हि स्नेहगुणात्स्नेहः किं त्वर्थगुणदर्शनात् ॥}{na hi snehaguṇāt snehaḥ kiṃ tv arthaguṇadarśanāt}}
\SaBlock{\SaNum{2-224}{२२४}{1}%
\SaPair{कारणेऽविकले तस्मिन्कार्यं केन निवार्यते ।}{kāraṇe 'vikale tasmin kāryaṃ kena nivāryate}%
\SaPair{का वा सदोषता दृष्टा स्नेहे दुःखसमाश्रयः ॥}{kā vā sadoṣatā dṛṣṭā snehe duḥkhasamāśrayaḥ}}
\SaBlock{\SaNum{2-225}{२२५}{1}%
\SaPair{तथापि न विरागोऽत्र स्वत्वदृष्टेर्यथात्मनि ।}{tathāpi na virāgo 'tra svatvadṛṣṭer yathātmani}%
\SaPair{न तैर्विना दुःखहेतुरात्मा चेत्तेऽपि तादृशाः ॥}{na tair vinā duḥkhahetur ātmā cet te 'pi tādṛśāḥ}}
\SaBlock{\SaNum{2-226}{२२६}{1}%
\SaPair{निर्दोषं द्वयमप्येवं वैराग्यं न द्वयोस्ततः ।}{nirdoṣaṃ dvayam apy evaṃ vairāgyaṃ na dvayos tataḥ}%
\SaPair{दुःखभावनया स्याच्चेदहिदष्टाङ्गहानिवत् ॥}{duḥkhabhāvanayā syāc ced ahidaṣṭāṅgahānivat}}
\SaBlock{\SaNum{2-227}{२२७}{1}%
\SaPair{आत्मीयबुद्धिहान्यात्र त्यागो न तु विपर्यये ।}{ātmīyabuddhihānyātra tyāgo na tu viparyaye}%
\SaPair{उपभोगाश्रयत्वेन गृहीतेष्विन्द्रियादिषु ॥}{upabhogāśrayatvena gṛhīteṣv indriyādiṣu}}
\SaBlock{\SaNum{2-228}{२२८}{1}%
\SaPair{स्वत्वधीः केन वार्येत वैराग्यं तत्र तत्कुतः ।}{svatvadhīḥ kena vāryeta vairāgyaṃ tatra tat kutaḥ}%
\SaPair{प्रत्यक्षमेव सर्वस्य केशादिषु कलेवरात् ॥}{pratyakṣam eva sarvasya keśādiṣu kalevarāt}}
\SaBlock{\SaNum{2-229}{२२९}{1}%
\SaPair{च्युतेषु सघृणा बुद्धिर्जायतेऽन्यत्र सस्पृहा ।}{cyuteṣu saghṛṇā buddhir jāyate 'nyatra saspṛhā}%
\SaPair{समवायादिसम्बन्धजनिता तत्र हि स्वधीः ॥}{samavāyādisambandhajanitā tatra hi svadhīḥ}}
\SaBlock{\SaNum{2-230}{२३०}{1}%
\SaPair{सम्बन्धः स तथैवेति दृष्टावपि न हीयते ।}{sambandhaḥ sa tathaiveti dṛṣṭāv api na hīyate}%
\SaPair{समवायाद्यभावेऽपि सर्वत्रास्त्युपकारिता ॥}{samavāyādyabhāve 'pi sarvatrāsty upakāritā}}
\SaBlock{\SaNum{2-231}{२३१}{1}%
\SaPair{दुःखोपकारान्न भवेदङ्गुल्यामिव चेत्स्वधीः ।}{duḥkhopakārān na bhaved aṅgulyām iva cet svadhīḥ}%
\SaPair{न ह्येकान्तेन तद्दुःखं भूयसा सविषान्नवत् ॥}{na hy ekāntena tad duḥkhaṃ bhūyasā saviṣānnavat}}
\SaBlock{\SaNum{2-232}{२३२}{1}%
\SaPair{विशिष्टसुखसंगात्स्यात्तद्विरुद्धे विरागिता ।}{viśiṣṭasukhasaṃgāt syāt tadviruddhe virāgitā}%
\SaPair{किंचित्परित्यजेत्सौख्यं विशिष्टसुखतृष्णया ॥}{kiṃcit parityajet saukhyaṃ viśiṣṭasukhatṛṣṇayā}}
\SaBlock{\SaNum{2-233}{२३३}{1}%
\SaPair{नैराश्ये तु यथालाभमात्मस्नेहात्प्रवर्तते ।}{nairāśye tu yathālābham ātmasnehāt pravartate}%
\SaPair{अलाभे मत्तकाशिन्या दृष्टा तिर्यक्षु कामिता ॥}{alābhe mattakāśinyā dṛṣṭā tiryakṣu kāmitā}}
\bookmark[dest=sa2-234,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2409}\unichar{2410}}%
\SaBlock{\SaNum{2-234}{२३४}{1}%
\SaPair{यस्यात्मा वल्लभस्तस्य स नाशं कथमिच्छति ।}{yasyātmā vallabhas tasya sa nāśaṃ katham icchati}%
\SaPair{निवृत्तसर्वानुभवव्यवहारगुणाश्रयम् ॥}{nivṛttasarvānubhavavyavahāraguṇāśrayam}}
\SaBlock{\SaNum{2-235}{२३५}{1}%
\SaPair{इच्छेत्प्रेम कथं प्रेम्णः प्रकृतिर्न हि तादृशी ।}{icchet prema kathaṃ premṇaḥ prakṛtir na hi tādṛśī}%
\SaPair{सर्वथात्मग्रहः स्नेहमात्मनि द्रढयत्यलम् ॥}{sarvathātmagrahaḥ sneham ātmani draḍhayaty alam}}
\SaBlock{\SaNum{2-236}{२३६}{1}%
\SaPair{आत्मीयस्नेहबीजं तत्तदवस्थं व्यवस्थितम् ।}{ātmīyasnehabījaṃ tat tadavasthaṃ vyavasthitam}%
\SaPair{यत्नेऽप्यात्मीयवैराग्यं गुणलेशसमाश्रयात् ॥}{yatne 'py ātmīyavairāgyaṃ guṇaleśasamāśrayāt}}
\SaBlock{\SaNum{2-237}{२३७}{1}%
\SaPair{वृत्तिमान्प्रतिबध्नाति तद्दोषान्संवृणोति च ।}{vṛttimān pratibadhnāti taddoṣān saṃvṛṇoti ca}%
\SaPair{आत्मन्यपि विरागश्चेन्नेदानीं यो विरज्यते ॥}{ātmany api virāgaś cen nedānīṃ yo virajyate}}
\SaBlock{\SaNum{2-238}{२३८}{1}%
\SaPair{त्यजत्यसौ यथात्मानं व्यर्थातो दुःखभावना ।}{tyajaty asau yathātmānaṃ vyarthāto duḥkhabhāvanā}%
\SaPair{दुःखभावनयाप्येष दुःखमेव विभावयेत् ॥}{duḥkhabhāvanayāpy eṣa duḥkham eva vibhāvayet}}
\SaBlock{\SaNum{2-239}{२३९}{1}%
\SaPair{प्रत्यक्षं पूर्वमपि तत्तथापि न विरागवान् ।}{pratyakṣaṃ pūrvam api tat tathāpi na virāgavān}%
\SaPair{यद्यप्येकत्र दोषेण तत्क्षणं चलिता मतिः ॥}{yady apy ekatra doṣeṇa tatkṣaṇaṃ calitā matiḥ}}
\SaBlock{\SaNum{2-240}{२४०}{1}%
\SaPair{विरक्तो नैव तत्रापि कामीव वनितान्तरे ।}{virakto naiva tatrāpi kāmīva vanitāntare}%
\SaPair{त्याज्योपादेयभेदे हि सक्तिर्यैवैकभाविनी ॥}{tyājyopādeyabhede hi saktir yaivaikabhāvinī}}
\SaBlock{\SaNum{2-241}{२४१}{1}%
\SaPair{सा बीजं सर्वसक्तीनां पर्यायेण समुद्भवे ।}{sā bījaṃ sarvasaktīnāṃ paryāyeṇa samudbhave}%
\SaPair{निर्दोषविषयः स्नेहो निर्दोषः साधनानि च ॥}{nirdoṣaviṣayaḥ sneho nirdoṣaḥ sādhanāni ca}}
\SaBlock{\SaNum{2-242}{२४२}{1}%
\SaPair{एतावदेव च जगत्क्वेदानीं स विरज्यते ।}{etāvad eva ca jagat kvedānīṃ sa virajyate}%
\SaPair{सदोषतापि चेत्तस्य तत्रात्मन्यपि सा समा ॥}{sadoṣatāpi cet tasya tatrātmany api sā samā}}
\SaBlock{\SaNum{2-243}{२४३}{1}%
\SaPair{तत्राविरक्तस्तद्दोषे क्वेदानीं स विरज्यते ।}{tatrāviraktas taddoṣe kvedānīṃ sa virajyate}%
\SaPair{गुणदर्शनसम्भूतं स्नेहं बाधेत दोषदृक् ॥}{guṇadarśanasambhūtaṃ snehaṃ bādheta doṣadṛk}}
\SaBlock{\SaNum{2-244}{२४४}{1}%
\SaPair{स चेन्द्रियादौ न त्वेवं बालादेरपि दर्शनात् ।}{sa cendriyādau na tv evaṃ bālāder api darśanāt}%
\SaPair{दोषवत्यपि सद्भावादभावाद्गुणवत्यपि ॥}{doṣavaty api sadbhāvād abhāvād guṇavaty api}}
\SaBlock{\SaNum{2-245}{२४५}{1}%
\SaPair{अन्यत्रात्मीयतायां वा व्यतीतादौ विहानितः ।}{anyatrātmīyatāyāṃ vā vyatītādau vihānitaḥ}%
\SaPair{तत एव च नात्मीयबुद्धेरपि गुणेक्षणम् ॥}{tata eva ca nātmīyabuddher api guṇekṣaṇam}}
\SaBlock{\SaNum{2-246}{२४६}{1}%
\SaPair{कारणं हीयते सापि तस्मान्नागुणदर्शनात् ।}{kāraṇaṃ hīyate sāpi tasmān nāguṇadarśanāt}%
\SaPair{अपि चासद्गुणारोपः स्नेहात्तत्र हि दृश्यते ॥}{api cāsadguṇāropaḥ snehāt tatra hi dṛśyate}}
\bookmark[dest=sa2-247,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2410}\unichar{2413}}%
\SaBlock{\SaNum{2-247}{२४७}{1}%
\SaPair{तस्मात्तत्कारणाबाधी विधिस्तं बाधते कथम् ।}{tasmāt tatkāraṇābādhī vidhis taṃ bādhate katham}%
\SaPair{परापरप्रार्थनातो विनाशोत्पत्तिबुद्धितः ॥}{parāparaprārthanāto vināśotpattibuddhitaḥ}}
\SaBlock{\SaNum{2-248}{२४८}{1}%
\SaPair{इन्द्रियादेः पृथग्भूतमात्मानं वेत्त्ययं जनः ।}{indriyādeḥ pṛthagbhūtam ātmānaṃ vetty ayaṃ janaḥ}%
\SaPair{तस्मान्नैकत्वदृष्ट्यापि स्नेहः स्निह्यन्स आत्मनि ॥}{tasmān naikatvadṛṣṭyāpi snehaḥ snihyan sa ātmani}}
\SaBlock{\SaNum{2-249}{२४९}{1}%
\SaPair{उपलम्भान्तरङ्गेषु प्रकृत्यैवानुरज्यते ।}{upalambhāntaraṅgeṣu prakṛtyaivānurajyate}%
\SaPair{प्रत्युत्पन्नात्तु यो दुःखान्निर्वेदो द्वेष ईदृशः ॥}{pratyutpannāt tu yo duḥkhān nirvedo dveṣa īdṛśaḥ}}
\SaBlock{\SaNum{2-250}{२५०}{1}%
\SaPair{न वैराग्यं तदाप्यस्य स्नेहोऽवस्थान्तरैषणात् ।}{na vairāgyaṃ tadāpy asya sneho 'vasthāntaraiṣaṇāt}%
\SaPair{द्वेषस्य दुःखयोनित्वात्स तावन्मात्रसंस्थितिः ॥}{dveṣasya duḥkhayonitvāt sa tāvanmātrasaṃsthitiḥ}}
\SaBlock{\SaNum{2-251}{२५१}{1}%
\SaPair{तस्मिन्निवृत्ते प्रकृतिं स्वामेव भजते पुनः ।}{tasmin nivṛtte prakṛtiṃ svām eva bhajate punaḥ}%
\SaPair{औदासीन्यं तु सर्वत्र त्यागोपादानहानितः ॥}{audāsīnyaṃ tu sarvatra tyāgopādānahānitaḥ}}
\SaBlock{\SaNum{2-252}{२५२}{1}%
\SaPair{वासीचन्दनकल्पानां वैराग्यं नाम कथ्यते ।}{vāsīcandanakalpānāṃ vairāgyaṃ nāma kathyate}%
\SaPair{संस्कारदुःखतां मत्वा कथिता दुःखभावना ॥}{saṃskāraduḥkhatāṃ matvā kathitā duḥkhabhāvanā}}
\bookmark[dest=sa2-253,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2411}\unichar{2409}}%
\SaBlock{\SaNum{2-253}{२५३}{1}%
\SaPair{सा च नः प्रत्ययोत्पत्तिः सा नैरात्म्यदृगाश्रयः ।}{sā ca naḥ pratyayotpattiḥ sā nairātmyadṛgāśrayaḥ}%
\SaPair{मुक्तिस्तु शून्यतादृष्टेस्तदर्थाः शेषभावनाः ॥}{muktis tu śūnyatādṛṣṭes tadarthāḥ śeṣabhāvanāḥ}}
\SaBlock{\SaNum{2-254}{२५४}{1}%
\SaPair{अनित्यात्प्राह तेनैव दुःखं दुःखान्निरात्मताम् ।}{anityāt prāha tenaiva duḥkhaṃ duḥkhān nirātmatām}%
\SaPair{अविरक्तश्च तृष्णावान्सर्वारम्भसमाश्रितः ॥}{aviraktaś ca tṛṣṇāvān sarvārambhasamāśritaḥ}}
\SaBlock{\SaNum{2-255}{२५५}{1}%
\SaPair{सोऽमुक्तः क्लेशकर्मभ्यां संसारी नाम तादृशः ।}{so 'muktaḥ kleśakarmabhyāṃ saṃsārī nāma tādṛśaḥ}%
\SaPair{आत्मीयमेव यो नेच्छेद्भोक्ताप्यस्य न विद्यते ॥}{ātmīyam eva yo necched bhoktāpy asya na vidyate}}
\SaBlock{\SaNum{2-256}{२५६}{1}%
\SaPair{आत्मापि न तदा तस्य क्रियाभोगौ हि लक्षणम् ।}{ātmāpi na tadā tasya kriyābhogau hi lakṣaṇam}%
\SaPair{तस्मादनादिसन्तानतुल्यजातीयबीजिकाम् ॥}{tasmād anādisantānatulyajātīyabījikām}}
\SaBlock{\SaNum{2-257}{२५७}{1}%
\SaPair{उत्खातमूलां कुरुत सत्त्वदृष्टिं मुमुक्षवः ।}{utkhātamūlāṃ kuruta sattvadṛṣṭiṃ mumukṣavaḥ}%
\SaPair{आगमस्य तथाभावनिबन्धनमपश्यताम् ॥}{āgamasya tathābhāvanibandhanam apaśyatām}}
\SaBlock{\SaNum{2-258}{२५८}{1}%
\SaPair{मुक्तिमागममात्रेण वदन्न परितोषकृत् ।}{muktim āgamamātreṇa vadan na paritoṣakṛt}%
\SaPair{नालं बीजादिसंसिद्धो विधिः पुंसामजन्मने ॥}{nālaṃ bījādisaṃsiddho vidhiḥ puṃsām ajanmane}}
\SaBlock{\SaNum{2-259}{२५९}{1}%
\SaPair{तैलाभ्यङ्गाग्निदाहादेरपि मुक्तिप्रसङ्गतः ।}{tailābhyaṅgāgnidāhāder api muktiprasaṅgataḥ}%
\SaPair{प्राग्गुरोर्लाघवात्पश्चान्न पापहरणं कृतम् ॥}{prāg guror lāghavāt paścān na pāpaharaṇaṃ kṛtam}}
\SaBlock{\SaNum{2-260}{२६०}{1}%
\SaPair{मा भूद्गौरवमेवास्य न पापं गुर्वमूर्तितः ।}{mā bhūd gauravam evāsya na pāpaṃ gurv amūrtitaḥ}%
\SaPair{मिथ्याज्ञानतदुद्भूततर्षसंचेतनावशात् ॥}{mithyājñānatadudbhūtatarṣasaṃcetanāvaśāt}}
\SaBlock{\SaNum{2-261}{२६१}{1}%
\SaPair{हीनस्थानगतिर्जन्म तेन तच्छिन्न जायते ।}{hīnasthānagatir janma tena tacchin na jāyate}%
\SaPair{तयोरेव हि सामर्थ्यं जातौ तन्मात्रभावतः ॥}{tayor eva hi sāmarthyaṃ jātau tanmātrabhāvataḥ}}
\bookmark[dest=sa2-262,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2412}\unichar{2408}}%
\SaBlock{\SaNum{2-262}{२६२}{1}%
\SaPair{ते चेतने स्वयं कर्मेत्यखण्डं जन्मकारणम् ।}{te cetane svayaṃ karmety akhaṇḍaṃ janmakāraṇam}%
\SaPair{गतिप्रतीत्योः करणान्याश्रयस्तान्यदृष्टतः ॥}{gatipratītyoḥ karaṇāny āśrayas tāny adṛṣṭataḥ}}
\SaBlock{\SaNum{2-263}{२६३}{1}%
\SaPair{अदृष्टनाशादगतिस्तत्संस्कारो न चेतना ।}{adṛṣṭanāśād agatis tat saṃskāro na cetanā}%
\SaPair{सामर्थ्यं करणोत्पत्तेर्भावाभावानुवृत्तितः ॥}{sāmarthyaṃ karaṇotpatter bhāvābhāvānuvṛttitaḥ}}
\SaBlock{\SaNum{2-264}{२६४}{1}%
\SaPair{दृष्टं बुद्धेर्न चान्यस्य तानि सन्ति न सन्ति किम् ।}{dṛṣṭaṃ buddher na cānyasya tāni santi na santi kim}%
\SaPair{धारणप्रेरणक्षोभनिरोधाश्चेतनावशाः ॥}{dhāraṇapreraṇakṣobhanirodhāś cetanāvaśāḥ}}
\SaBlock{\SaNum{2-265}{२६५}{1}%
\SaPair{न स्युस्तेषामसामर्थ्ये तस्य दीक्षाद्यनन्तरम् ।}{na syus teṣām asāmarthye tasya dīkṣādyanantaram}%
\SaPair{अथ बुद्धेस्तदाभावान्न स्युः सन्धीयते मलैः ॥}{atha buddhes tadābhāvān na syuḥ sandhīyate malaiḥ}}
\SaBlock{\SaNum{2-266}{२६६}{1}%
\SaPair{बुद्धेस्तेषामसामर्थ्ये जीवतोऽपि स्युरक्षमाः ।}{buddhes teṣām asāmarthye jīvato 'pi syur akṣamāḥ}%
\SaPair{निर्ह्रासातिशयात्पुष्टौ प्रतिपक्षस्वपक्षयोः ॥}{nirhrāsātiśayāt puṣṭau pratipakṣasvapakṣayoḥ}}
\SaBlock{\SaNum{2-267}{२६७}{1}%
\SaPair{दोषाः स्वबीजसन्ताना दीक्षितेऽप्यनिवारिताः ।}{doṣāḥ svabījasantānā dīkṣite 'py anivāritāḥ}%
\SaPair{नित्यस्य निरपेक्षत्वात्क्रमोत्पत्तिर्विरुध्यते ॥}{nityasya nirapekṣatvāt kramotpattir virudhyate}}
\SaBlock{\SaNum{2-268}{२६८}{1}%
\SaPair{क्रियायामक्रियायां च क्रिया च सदृशात्मनः ।}{kriyāyām akriyāyāṃ ca kriyā ca sadṛśātmanaḥ}%
\SaPair{ऐक्यं च हेतुफलयोर्व्यतिरेके ततस्तयोः ॥}{aikyaṃ ca hetuphalayor vyatireke tatas tayoḥ}}
\SaBlock{\SaNum{2-269}{२६९}{1}%
\SaPair{कर्तृभोक्तृत्वहानिः स्यात्सामर्थ्यं च न सिध्यति ।}{kartṛbhoktṛtvahāniḥ syāt sāmarthyaṃ ca na sidhyati}%
\SaPair{अन्यस्मरणभोगादिप्रसङ्गाश्च न बाधकाः ॥}{anyasmaraṇabhogādiprasaṅgāś ca na bādhakāḥ}}
\SaBlock{\SaNum{2-270}{२७०}{1}%
\SaPair{अस्मृतेः कस्यचित्तेन ह्यनुभूतेः स्मृतोद्भवः ।}{asmṛteḥ kasyacit tena hy anubhūteḥ smṛtodbhavaḥ}%
\SaPair{स्थिरं सुखं ममाहं चेत्यादि सत्यचतुष्टये ॥}{sthiraṃ sukhaṃ mamāhaṃ cetyādi satyacatuṣṭaye}}
\SaBlock{\SaNum{2-271}{२७१}{1}%
\SaPair{अभूतान्षोडशाकारानारोप्य परितृष्यति ।}{abhūtān ṣoḍaśākārān āropya paritṛṣyati}%
\SaPair{तत्रैव तद्विरुद्धार्थतत्त्वाकारानुरोधिनी ॥}{tatraiva tadviruddhārthatattvākārānurodhinī}}
\SaBlock{\SaNum{2-272}{२७२}{1}%
\SaPair{हन्ति सानुचरां तृष्णां सम्यग्दृष्टिः सुभाविता ।}{hanti sānucarāṃ tṛṣṇāṃ samyagdṛṣṭiḥ subhāvitā}%
\SaPair{त्रिहेतोर्नोद्भवः कर्मदेहयोः स्थितयोरपि ॥}{trihetor nodbhavaḥ karmadehayoḥ sthitayor api}}
\SaBlock{\SaNum{2-273}{२७३}{1}%
\SaPair{एकाभावाद्विना बीजं नाङ्कुरस्येव सम्भवः ।}{ekābhāvād vinā bījaṃ nāṅkurasyeva sambhavaḥ}%
\SaPair{असम्भवाद्विपक्षस्य न हानिः कर्मदेहयोः ॥}{asambhavād vipakṣasya na hāniḥ karmadehayoḥ}}
\SaBlock{\SaNum{2-274}{२७४}{1}%
\SaPair{अशक्यत्वाच्च तृष्णायां स्थितायां पुनरुद्भवात् ।}{aśakyatvāc ca tṛṣṇāyāṃ sthitāyāṃ punar udbhavāt}%
\SaPair{द्वयक्षयार्थं यत्ने च व्यर्थः कर्मक्षये श्रमः ॥}{dvayakṣayārthaṃ yatne ca vyarthaḥ karmakṣaye śramaḥ}}
\bookmark[dest=sa2-275,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2413}\unichar{2411}}%
\SaBlock{\SaNum{2-275}{२७५}{1}%
\SaPair{फलवैचित्र्यदृष्टेश्च शक्तिभेदोऽनुमीयते ।}{phalavaicitryadṛṣṭeś ca śaktibhedo 'numīyate}%
\SaPair{कर्मणां तापसंक्लेशान्नैकरूपात्ततः क्षयः ॥}{karmaṇāṃ tāpasaṃkleśān naikarūpāt tataḥ kṣayaḥ}}
\SaBlock{\SaNum{2-276}{२७६}{1}%
\SaPair{फलं कथंचित्तज्जन्यमल्पं स्यान्न विजातिमत् ।}{phalaṃ kathaṃcit tajjanyam alpaṃ syān na vijātimat}%
\SaPair{अथापि तपसः शक्त्या शक्तिसंकरसंक्षयैः ॥}{athāpi tapasaḥ śaktyā śaktisaṃkarasaṃkṣayaiḥ}}
\SaBlock{\SaNum{2-277}{२७७}{1}%
\SaPair{क्लेशात्कुतश्चिद्धीयेताशेषमक्लेशलेशतः ।}{kleśāt kutaścid dhīyetāśeṣam akleśaleśataḥ}%
\SaPair{यदीष्टमपरं क्लेशात्तत्तपः क्लेश एव चेत् ॥}{yadīṣṭam aparaṃ kleśāt tat tapaḥ kleśa eva cet}}
\SaBlock{\SaNum{2-278}{२७८}{1}%
\SaPair{तत्कर्मफलमित्यस्मान्न शक्तेः संकरादिकम् ।}{tat karmaphalam ity asmān na śakteḥ saṃkarādikam}%
\SaPair{उत्पित्सुदोषनिर्घाताद्येऽपि दोषविरोधिनः ॥}{utpitsudoṣanirghātād ye 'pi doṣavirodhinaḥ}}
\SaBlock{\SaNum{2-279}{२७९}{1}%
\SaPair{तज्जे कर्मणि शक्ताः स्युः कृतहानिः कथं भवेत् ।}{tajje karmaṇi śaktāḥ syuḥ kṛtahāniḥ kathaṃ bhavet}%
\SaPair{दोषा न कर्मणो दुष्टः करोति न विपर्ययात् ॥}{doṣā na karmaṇo duṣṭaḥ karoti na viparyayāt}}
\bookmark[dest=sa2-280,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2414}\unichar{2406}}%
\SaBlock{\SaNum{2-280}{२८०}{1}%
\SaPair{मिथ्याविकल्पेन विना नाभिलाषः सुखादपि ।}{mithyāvikalpena vinā nābhilāṣaḥ sukhād api}%
\SaPair{तायात्तत्त्वस्थिराशेषविशेषज्ञानसाधनम् ॥}{tāyāt tattvasthirāśeṣaviśeṣajñānasādhanam}}
\SaBlock{\SaNum{2-281}{२८१}{1}%
\SaPair{बोधार्थत्वाद्गमेर्बाह्यशैक्षाशैक्षाधिकस्ततः ।}{bodhārthatvād gamer bāhyaśaikṣāśaikṣādhikas tataḥ}%
\SaPair{परार्थज्ञानघटनं तस्मात्तच्छासनं दया ॥}{parārthajñānaghaṭanaṃ tasmāt tac chāsanaṃ dayā}}
\SaBlock{\SaNum{2-282}{२८२}{1}%
\SaPair{ततः परार्थतन्त्रत्वं सिद्धार्थस्याविरामतः ।}{tataḥ parārthatantratvaṃ siddhārthasyāvirāmataḥ}%
\SaPair{दयया श्रेय आचष्टे ज्ञानात्सत्यं ससाधनम् ॥}{dayayā śreya ācaṣṭe jñānāt satyaṃ sasādhanam}}
\SaBlock{\SaNum{2-283}{२८३}{1}%
\SaPair{तच्चाभियोगवान्वक्तुं यतस्तस्मात्प्रमाणता ।}{tac cābhiyogavān vaktuṃ yatas tasmāt pramāṇatā}%
\SaPair{उपदेशतथाभावस्तुतिस्तदुपदेशतः ॥}{upadeśatathābhāvastutis tadupadeśataḥ}}
\SaBlock{\SaNum{2-284}{२८४}{0}%
\SaPair{प्रमाणतत्त्वसिद्ध्यर्थमनुमानेऽप्यवारणात् ।}{pramāṇatattvasiddhyartham anumāne 'py avāraṇāt}%
\SaPair{प्रयोगदर्शनाद्वास्य यत्किंचिदुदयात्मकम् ॥}{prayogadarśanād vāsya yat kiṃcid udayātmakam}}
\SaBlock{\SaNum{2-285}{२८५}{1}%
\SaPair{निरोधधर्मकं सर्वं तदित्यादावनेकधा ।}{nirodhadharmakaṃ sarvaṃ tad ityādāv anekadhā}%
\SaPair{अनुमानाश्रयो लिङ्गमविनाभावलक्षणम् ।}{anumānāśrayo liṅgam avinābhāvalakṣaṇam}%
\SaPair{व्याप्तिप्रदर्शनाद्धेतोः साध्येनोक्तं च तत्स्फुटम् ॥}{vyāptipradarśanād dhetoḥ sādhyenoktaṃ ca tat sphuṭam}}

\bookmark[dest=partsa3,level=1]{\unichar{2340}\unichar{2371}\unichar{2340}\unichar{2368}\unichar{2351}\unichar{2307} \unichar{2346}\unichar{2352}\unichar{2367}\unichar{2330}\unichar{2381}\unichar{2331}\unichar{2375}\unichar{2342}\unichar{2307}   \unichar{2346}\unichar{2381}\unichar{2352}\unichar{2340}\unichar{2381}\unichar{2351}\unichar{2325}\unichar{2381}\unichar{2359}\unichar{2350}\unichar{2381}}%
\SaChapter{3}{तृतीयः परिच्छेदः}{प्रत्यक्षम्}
\bookmark[dest=sa3-1,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}}%
\SaBlock{\SaNum{3-1}{१}{1}%
\SaPair{प्रमाणं द्विविधं मेयद्वैविध्याच्छक्त्यशक्तितः ।}{pramāṇaṃ dvividhaṃ meyadvaividhyāc chaktyaśaktitaḥ}%
\SaPair{अर्थक्रियायां केशादिर्नार्थोऽनर्थाधिमोक्षतः ॥}{arthakriyāyāṃ keśādir nārtho 'narthādhimokṣataḥ}}
\SaBlock{\SaNum{3-2}{२}{1}%
\SaPair{सदृशासदृशत्वाच्च विषयाविषयत्वतः ।}{sadṛśāsadṛśatvāc ca viṣayāviṣayatvataḥ}%
\SaPair{शब्दस्यान्यनिमित्तानां भावे धीसदसत्त्वतः ॥}{śabdasyānyanimittānāṃ bhāve dhīsadasattvataḥ}}
\SaBlock{\SaNum{3-3}{३}{1}%
\SaPair{अर्थक्रियासमर्थं यत्तदत्र परमार्थसत् ।}{arthakriyāsamarthaṃ yat tad atra paramārthasat}%
\SaPair{अन्यत्संवृतिसत्प्रोक्तं ते स्वसामान्यलक्षणे ॥}{anyat saṃvṛtisat proktaṃ te svasāmānyalakṣaṇe}}
\SaBlock{\SaNum{3-4}{४}{1}%
\SaPair{अशक्तं सर्वमिति चेद्बीजादेरङ्कुरादिषु ।}{aśaktaṃ sarvam iti ced bījāder aṅkurādiṣu}%
\SaPair{दृष्टा शक्तिर्मता सा चेत्संवृत्यास्तु यथा तथा ॥}{dṛṣṭā śaktir matā sā cet saṃvṛtyāstu yathā tathā}}
\SaBlock{\SaNum{3-5}{५}{1}%
\SaPair{सास्ति सर्वत्र चेद्बुद्धेर्नान्वयव्यतिरेकयोः ।}{sāsti sarvatra ced buddher nānvayavyatirekayoḥ}%
\SaPair{सामान्यलक्षणेऽदृष्टेश्चक्षूरूपादिबुद्धिवत् ॥}{sāmānyalakṣaṇe 'dṛṣṭeś cakṣūrūpādibuddhivat}}
\SaBlock{\SaNum{3-6}{६}{1}%
\SaPair{एतेन समयाभोगाद्यन्तरङ्गानुरोधतः ।}{etena samayābhogādyantaraṅgānurodhataḥ}%
\SaPair{घटोत्क्षेपणसामान्यसंख्यादिषु धियो गताः ॥}{ghaṭotkṣepaṇasāmānyasaṃkhyādiṣu dhiyo gatāḥ}}
\SaBlock{\SaNum{3-7}{७}{1}%
\SaPair{केशादयो न सामान्यमनर्थाभिनिवेशतः ।}{keśādayo na sāmānyam anarthābhiniveśataḥ}%
\SaPair{ज्ञेयत्वेन ग्रहाद्दोषो नाभावेषु प्रसज्यते ॥}{jñeyatvena grahād doṣo nābhāveṣu prasajyate}}
\SaBlock{\SaNum{3-8}{८}{1}%
\SaPair{तेषामपि तथाभावेऽप्रतिषेधात्स्फुटाभता ।}{teṣām api tathābhāve 'pratiṣedhāt sphuṭābhatā}%
\SaPair{ज्ञानरूपतयार्थत्वात्केशादीति मतिः पुनः ॥}{jñānarūpatayārthatvāt keśādīti matiḥ punaḥ}}
\SaBlock{\SaNum{3-9}{९}{1}%
\SaPair{सामान्यविषया केशप्रतिभासमनर्थकम् ।}{sāmānyaviṣayā keśapratibhāsam anarthakam}%
\SaPair{ज्ञानरूपतयार्थत्वे सामान्ये चेत्प्रसज्यते ॥}{jñānarūpatayārthatve sāmānye cet prasajyate}}
\SaBlock{\SaNum{3-10}{१०}{1}%
\SaPair{तथेष्टत्वाददोषोऽर्थरूपत्वेन समानता ।}{tatheṣṭatvād adoṣo 'rtharūpatvena samānatā}%
\SaPair{सर्वत्र समरूपत्वात्तद्व्यावृत्तिसमाश्रयात् ॥}{sarvatra samarūpatvāt tadvyāvṛttisamāśrayāt}}
\bookmark[dest=sa3-11,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2407}}%
\SaBlock{\SaNum{3-11}{११}{1}%
\SaPair{तदवस्त्वभिधेयत्वात्साफल्यादक्षसंहतेः ।}{tad avastv abhidheyatvāt sāphalyād akṣasaṃhateḥ}%
\SaPair{नामादिवचने वक्तृश्रोतृवाच्यानुबन्धिनि ॥}{nāmādivacane vaktṛśrotṛvācyānubandhini}}
\SaBlock{\SaNum{3-12}{१२}{1}%
\SaPair{असम्बन्धिनि नामादावर्थे स्यादप्रवर्तनम् ।}{asambandhini nāmādāv arthe syād apravartanam}%
\SaPair{सारूप्याद्भ्रान्तितो वृत्तिरर्थे चेत्स्यान्न सर्वदा ॥}{sārūpyād bhrāntito vṛttir arthe cet syān na sarvadā}}
\SaBlock{\SaNum{3-13}{१३}{1}%
\SaPair{देशभ्रान्तिश्च न ज्ञाने तुल्यमुत्पत्तितो धियः ।}{deśabhrāntiś ca na jñāne tulyam utpattito dhiyaḥ}%
\SaPair{तथाविधाया अन्यत्र तत्रानुपगमाद्धियः ॥}{tathāvidhāyā anyatra tatrānupagamād dhiyaḥ}}
\SaBlock{\SaNum{3-14}{१४}{1}%
\SaPair{बाह्यार्थप्रतिभासाया उपाये वाप्रमाणता ।}{bāhyārthapratibhāsāyā upāye vāpramāṇatā}%
\SaPair{विज्ञानव्यतिरिक्तस्य व्यतिरेकाप्रसिद्धितः ॥}{vijñānavyatiriktasya vyatirekāprasiddhitaḥ}}
\SaBlock{\SaNum{3-15}{१५}{1}%
\SaPair{सर्वज्ञानार्थवत्त्वाच्चेत्स्वप्नादावन्यथेक्षणात् ।}{sarvajñānārthavattvāc cet svapnādāv anyathekṣaṇāt}%
\SaPair{अयुक्तं न च संस्कारान्नीलादिप्रतिभासतः ॥}{ayuktaṃ na ca saṃskārān nīlādipratibhāsataḥ}}
\SaBlock{\SaNum{3-16}{१६}{1}%
\SaPair{नीलाद्यप्रतिघातान्न ज्ञानं तद्योग्यदेशकैः ।}{nīlādy apratighātān na jñānaṃ tad yogyadeśakaiḥ}%
\SaPair{अज्ञातस्य स्वयं ज्ञानान्नामाद्येतेन वर्णितम् ॥}{ajñātasya svayaṃ jñānān nāmādy etena varṇitam}}
\SaBlock{\SaNum{3-17}{१७}{1}%
\SaPair{सैवेष्टार्थवती केन चक्षुरादिमतिर्मता ।}{saiveṣṭārthavatī kena cakṣurādimatir matā}%
\SaPair{अर्थसामर्थ्यदृष्टेश्चेदन्यत्प्राप्तमनर्थकम् ॥}{arthasāmarthyadṛṣṭeś ced anyat prāptam anarthakam}}
\SaBlock{\SaNum{3-18}{१८}{1}%
\SaPair{अप्रवृत्तिरसम्बन्धेऽप्यर्थसम्बन्धवद्यदि ।}{apravṛttir asambandhe 'py arthasambandhavad yadi}%
\SaPair{अतीतानागतं वाच्यं न स्यादर्थेन तत्क्षयात् ॥}{atītānāgataṃ vācyaṃ na syād arthena tatkṣayāt}}
\bookmark[dest=sa3-19,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2415}}%
\SaBlock{\SaNum{3-19}{१९}{1}%
\SaPair{सामान्यग्रहणाच्छब्दादप्रसङ्गो मतो यदि ।}{sāmānyagrahaṇāc chabdād aprasaṅgo mato yadi}%
\SaPair{तन्न केवलसामान्याग्रहणाद्ग्रहणेऽपि वा ॥}{tan na kevalasāmānyāgrahaṇād grahaṇe 'pi vā}}
\SaBlock{\SaNum{3-20}{२०}{1}%
\SaPair{अतत्समानताव्यक्ती तेन नित्योपलम्भनम् ।}{atatsamānatāvyaktī tena nityopalambhanam}%
\SaPair{नित्यत्वाच्च यदि व्यक्तिर्व्यक्तेः प्रत्यक्षतां प्रति ॥}{nityatvāc ca yadi vyaktir vyakteḥ pratyakṣatāṃ prati}}
\SaBlock{\SaNum{3-21}{२१}{0}%
\SaPair{आत्मनि ज्ञानजनने यच्छक्तं शक्तमेव तत् ।}{ātmani jñānajanane yac chaktaṃ śaktam eva tat}%
\SaPair{अथाशक्तं कदाचिच्चेदशक्तं सर्वदैव तत् ॥}{athāśaktaṃ kadācic ced aśaktaṃ sarvadaiva tat}}
\SaBlock{\SaNum{3-22}{२२}{1}%
\SaPair{तस्य शक्तिरशक्तिर्वा या स्वभावेन संस्थिता ।}{tasya śaktir aśaktir vā yā svabhāvena saṃsthitā}%
\SaPair{नित्यत्वादचिकित्स्यस्य कस्तां क्षपयितुं क्षमः ॥}{nityatvād acikitsyasya kas tāṃ kṣapayituṃ kṣamaḥ}}
\SaBlock{\SaNum{3-23}{२३}{1}%
\SaPair{तच्च सामान्यविज्ञानमनुरुन्धन्विभाव्यते ।}{tac ca sāmānyavijñānam anurundhan vibhāvyate}%
\SaPair{नीलाद्याकारलेशो यः स तस्मिन्केन निर्मितः ॥}{nīlādyākāraleśo yaḥ sa tasmin kena nirmitaḥ}}
\SaBlock{\SaNum{3-24}{२४}{1}%
\SaPair{प्रत्यक्षप्रत्ययार्थत्वान्नाक्षाणां व्यर्थतेति चेत् ।}{pratyakṣapratyayārthatvān nākṣāṇāṃ vyarthateti cet}%
\SaPair{सैवैकरूपाच्छब्दादेर्भिन्नाभासा मतिः कुतः ॥}{saivaikarūpāc chabdāder bhinnābhāsā matiḥ kutaḥ}}
\bookmark[dest=sa3-25,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2411}}%
\SaBlock{\SaNum{3-25}{२५}{1}%
\SaPair{न जातिर्जातिमद्व्यक्तिरूपं येनापराश्रयम् ।}{na jātir jātimad vyaktirūpaṃ yenāparāśrayam}%
\SaPair{सिद्धं पृथक्चेत्कार्यत्वं ह्यपेक्षेत्यभिधीयते ॥}{siddhaṃ pṛthak cet kāryatvaṃ hy apekṣety abhidhīyate}}
\SaBlock{\SaNum{3-26}{२६}{1}%
\SaPair{निष्पत्तेरपराधीनमपि कार्यं स्वहेतुतः ।}{niṣpatter aparādhīnam api kāryaṃ svahetutaḥ}%
\SaPair{सम्बध्यते कल्पनया किमकार्यं कथंचन ॥}{sambadhyate kalpanayā kim akāryaṃ kathaṃcana}}
\SaBlock{\SaNum{3-27}{२७}{1}%
\SaPair{अन्यत्वे तदसम्बद्धं सिद्धातो निःस्वभावता ।}{anyatve tad asambaddhaṃ siddhāto niḥsvabhāvatā}%
\SaPair{जातिप्रसङ्गोऽभावस्य नापेक्षाभावतस्तयोः ॥}{jātiprasaṅgo 'bhāvasya nāpekṣābhāvatas tayoḥ}}
\SaBlock{\SaNum{3-28}{२८}{1}%
\SaPair{तस्मादरूपा रूपाणामाश्रयेणोपकल्पिता ।}{tasmād arūpā rūpāṇām āśrayeṇopakalpitā}%
\SaPair{तद्विशेषावगाहार्थैर्जातिः शब्दैः प्रकाश्यते ॥}{tadviśeṣāvagāhārthair jātiḥ śabdaiḥ prakāśyate}}
\SaBlock{\SaNum{3-29}{२९}{1}%
\SaPair{तस्यां रूपावभासो यस्तत्त्वेनार्थस्य वा ग्रहः ।}{tasyāṃ rūpāvabhāso yas tattvenārthasya vā grahaḥ}%
\SaPair{भ्रान्तिः सानादिकालीनदर्शनाभ्यासनिर्मिता ॥}{bhrāntiḥ sānādikālīnadarśanābhyāsanirmitā}}
\SaBlock{\SaNum{3-30}{३०}{0}%
\SaPair{अर्थानां यच्च सामान्यमन्यव्यावृत्तिलक्षणम् ।}{arthānāṃ yac ca sāmānyam anyavyāvṛttilakṣaṇam}%
\SaPair{यन्निष्ठास्त इमे शब्दा न रूपं तस्य किंचन ॥}{yanniṣṭhās ta ime śabdā na rūpaṃ tasya kiṃcana}}
\SaBlock{\SaNum{3-31}{३१}{1}%
\SaPair{सामान्यबुद्धौ सामान्येनारूपायामपीक्षणात् ।}{sāmānyabuddhau sāmānyenārūpāyām apīkṣaṇāt}%
\SaPair{अर्थभ्रान्तिरपीष्येत सामान्यं साप्यभिप्लवात् ॥}{arthabhrāntir apīṣyeta sāmānyaṃ sāpy abhiplavāt}}
\SaBlock{\SaNum{3-32}{३२}{1}%
\SaPair{अर्थरूपतया तत्त्वेनाभावाच्च न रूपिणी ।}{artharūpatayā tattvenābhāvāc ca na rūpiṇī}%
\SaPair{निःस्वभावतयावाच्यं कुतश्चिद्वचनान्मतम् ॥}{niḥsvabhāvatayāvācyaṃ kutaścid vacanān matam}}
\SaBlock{\SaNum{3-33}{३३}{1}%
\SaPair{यदि वस्तु न वस्तूनामवाच्यत्वं कथंचन ।}{yadi vastu na vastūnām avācyatvaṃ kathaṃcana}%
\SaPair{नैव वाच्यमुपादानभेदाद्भेदोपचारतः ॥}{naiva vācyam upādānabhedād bhedopacārataḥ}}
\bookmark[dest=sa3-34,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2410}}%
\SaBlock{\SaNum{3-34}{३४}{1}%
\SaPair{अतीतानागतेऽप्यर्थे सामान्यविनिबन्धनाः ।}{atītānāgate 'py arthe sāmānyavinibandhanāḥ}%
\SaPair{श्रुतयो निविशन्ते सदसद्धर्मः कथं भवेत् ॥}{śrutayo niviśante sad asaddharmaḥ kathaṃ bhavet}}
\SaBlock{\SaNum{3-35}{३५}{0}%
\SaPair{उपचारात्तदिष्टं चेद्वर्तमानघटस्य का ।}{upacārāt tad iṣṭaṃ ced vartamānaghaṭasya kā}%
\SaPair{प्रत्यासत्तिरभावेन या पटादौ न विद्यते ॥}{pratyāsattir abhāvena yā paṭādau na vidyate}}
\SaBlock{\SaNum{3-36}{३६}{1}%
\SaPair{बुद्धेरस्खलिता वृत्तिर्मुख्यारोपितयोः सदा ।}{buddher askhalitā vṛttir mukhyāropitayoḥ sadā}%
\SaPair{सिंहे माणवके तद्वद्घोषणाप्यस्ति लौकिकी ॥}{siṃhe māṇavake tadvad ghoṣaṇāpy asti laukikī}}
\SaBlock{\SaNum{3-37}{३७}{0}%
\SaPair{यत्र रूढ्यासदर्थोऽपि जनैः शब्दो निवेशितः ।}{yatra rūḍhyāsadartho 'pi janaiḥ śabdo niveśitaḥ}%
\SaPair{स मुख्यस्तत्र तत्साम्याद्गौणोऽन्यत्र स्खलद्गतिः ॥}{sa mukhyas tatra tatsāmyād gauṇo 'nyatra skhaladgatiḥ}}
\SaBlock{\SaNum{3-38}{३८}{1}%
\SaPair{यथा भावेऽप्यभावाख्यां यथाकल्पनमेव वा ।}{yathā bhāve 'py abhāvākhyāṃ yathākalpanam eva vā}%
\SaPair{कुर्यादशक्ते शक्ते वा प्रधानादिश्रुतिं जनः ॥}{kuryād aśakte śakte vā pradhānādiśrutiṃ janaḥ}}
\SaBlock{\SaNum{3-39}{३९}{1}%
\SaPair{शब्देभ्यो यादृशी बुद्धिर्नष्टेऽनष्टेऽपि दृश्यते ।}{śabdebhyo yādṛśī buddhir naṣṭe 'naṣṭe 'pi dṛśyate}%
\SaPair{तादृश्येव सदर्थानां नैतच्छ्रोत्रादिचेतसाम् ॥}{tādṛśy eva sadarthānāṃ naitac chrotrādicetasām}}
\SaBlock{\SaNum{3-40}{४०}{1}%
\SaPair{सामान्यमात्रग्रहणात्सामान्यं चेतसोर्द्वयोः ।}{sāmānyamātragrahaṇāt sāmānyaṃ cetasor dvayoḥ}%
\SaPair{तस्यापि केवलस्य प्राग्ग्रहणं विनिवारितम् ॥}{tasyāpi kevalasya prāg grahaṇaṃ vinivāritam}}
\bookmark[dest=sa3-41,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2407}}%
\SaBlock{\SaNum{3-41}{४१}{1}%
\SaPair{परस्परविशिष्टानामविशिष्टं कथं भवेत् ।}{parasparaviśiṣṭānām aviśiṣṭaṃ kathaṃ bhavet}%
\SaPair{रूपं द्विरूपतायां वा तद्वस्त्वेकं कथं भवेत् ॥}{rūpaṃ dvirūpatāyāṃ vā tad vastv ekaṃ kathaṃ bhavet}}
\SaBlock{\SaNum{3-42}{४२}{1}%
\SaPair{ताभ्यां तदन्यदेव स्याद्यदि रूपं समं तयोः ।}{tābhyāṃ tad anyad eva syād yadi rūpaṃ samaṃ tayoḥ}%
\SaPair{तयोरिति न सम्बन्धो व्यावृत्तिस्तु न दुष्यति ॥}{tayor iti na sambandho vyāvṛttis tu na duṣyati}}
\SaBlock{\SaNum{3-43}{४३}{1}%
\SaPair{तस्मात्समानतैवास्मिन्सामान्येऽवस्तुलक्षणम् ।}{tasmāt samānataivāsmin sāmānye 'vastulakṣaṇam}%
\SaPair{कार्यं चेत्तदनेकं स्यान्नश्वरं च न तन्मतम् ॥}{kāryaṃ cet tad anekaṃ syān naśvaraṃ ca na tan matam}}
\SaBlock{\SaNum{3-44}{४४}{1}%
\SaPair{वस्तुमात्रानुबन्धित्वाद्विनाशस्य न नित्यता ।}{vastumātrānubandhitvād vināśasya na nityatā}%
\SaPair{असम्बन्धश्च जातीनामकार्यत्वादरूपता ॥}{asambandhaś ca jātīnām akāryatvād arūpatā}}
\SaBlock{\SaNum{3-45}{४५}{1}%
\SaPair{यच्च वस्तुबलाज्ज्ञानं जायते तदपेक्षते ।}{yac ca vastubalāj jñānaṃ jāyate tad apekṣate}%
\SaPair{न संकेतं न सामान्यबुद्धिष्वेतद्विभाव्यते ॥}{na saṃketaṃ na sāmānyabuddhiṣv etad vibhāvyate}}
\SaBlock{\SaNum{3-46}{४६}{1}%
\SaPair{याप्यभेदानुगा बुद्धिः काचिद्वस्तुद्वयेक्षणे ।}{yāpy abhedānugā buddhiḥ kācid vastudvayekṣaṇe}%
\SaPair{संकेतेन विना सार्थप्रत्यासत्तिनिबन्धना ॥}{saṃketena vinā sārthapratyāsattinibandhanā}}
\SaBlock{\SaNum{3-47}{४७}{1}%
\SaPair{प्रत्यासत्तिर्विना जात्या यथेष्टा चक्षुरादिषु ।}{pratyāsattir vinā jātyā yatheṣṭā cakṣurādiṣu}%
\SaPair{ज्ञानकार्येषु जातिर्वा ययान्वेति विभागतः ॥}{jñānakāryeṣu jātir vā yayānveti vibhāgataḥ}}
\SaBlock{\SaNum{3-48}{४८}{1}%
\SaPair{कथंचिदपि विज्ञाने तद्रूपानवभासतः ।}{kathaṃcid api vijñāne tadrūpānavabhāsataḥ}%
\SaPair{यदि नामेन्द्रियाणां स्याद्द्रष्टा भासेत तद्वपुः ॥}{yadi nāmendriyāṇāṃ syād draṣṭā bhāseta tadvapuḥ}}
\SaBlock{\SaNum{3-49}{४९}{1}%
\SaPair{रूपवत्त्वान्न जातीनां केवलानामदर्शनात् ।}{rūpavattvān na jātīnāṃ kevalānām adarśanāt}%
\SaPair{व्यक्तिग्रहे च तच्छब्दरूपादन्यन्न दृश्यते ॥}{vyaktigrahe ca tacchabdarūpād anyan na dṛśyate}}
\SaBlock{\SaNum{3-50}{५०}{1}%
\SaPair{ज्ञानमात्रार्थकरणेऽप्ययोग्यमत एव तत् ।}{jñānamātrārthakaraṇe 'py ayogyam ata eva tat}%
\SaPair{तदयोग्यतयारूपं तद्ध्यवस्तुषु लक्षणम् ॥}{tad ayogyatayārūpaṃ tad dhy avastuṣu lakṣaṇam}}
\bookmark[dest=sa3-51,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2407}}%
\SaBlock{\SaNum{3-51}{५१}{1}%
\SaPair{यथोक्तविपरीतं यत्तत्स्वलक्षणमिष्यते ।}{yathoktaviparītaṃ yat tat svalakṣaṇam iṣyate}%
\SaPair{सामान्यं त्रिविधं तच्च भावाभावोभयाश्रयात् ॥}{sāmānyaṃ trividhaṃ tac ca bhāvābhāvobhayāśrayāt}}
\SaBlock{\SaNum{3-52}{५२}{1}%
\SaPair{यदि भावाश्रयं ज्ञानं भावे भावानुबन्धतः ।}{yadi bhāvāśrayaṃ jñānaṃ bhāve bhāvānubandhataḥ}%
\SaPair{नोक्तोत्तरत्वाद्दृष्टत्वादतीतादिषु चान्यथा ॥}{noktottaratvād dṛṣṭatvād atītādiṣu cānyathā}}
\SaBlock{\SaNum{3-53}{५३}{1}%
\SaPair{भावधर्मत्वहानिश्चेद्भावग्रहणपूर्वकम् ।}{bhāvadharmatvahāniś ced bhāvagrahaṇapūrvakam}%
\SaPair{तज्ज्ञानमित्यदोषोऽयं मेयं त्वेकं स्वलक्षणम् ॥}{tajjñānam ity adoṣo 'yaṃ meyaṃ tv ekaṃ svalakṣaṇam}}
\SaBlock{\SaNum{3-54}{५४}{1}%
\SaPair{तस्मादर्थक्रियासिद्धेः सदसत्ताविचारणात् ।}{tasmād arthakriyāsiddheḥ sadasattāvicāraṇāt}%
\SaPair{तस्य स्वपररूपाभ्यां गतेर्मेयद्वयं मतम् ॥}{tasya svapararūpābhyāṃ gater meyadvayaṃ matam}}
\SaBlock{\SaNum{3-55}{५५}{1}%
\SaPair{अयथाभिनिवेशेन द्वितीया भ्रान्तिरिष्यते ।}{ayathābhiniveśena dvitīyā bhrāntir iṣyate}%
\SaPair{गतिश्चेत्पररूपेण न च भ्रान्तेः प्रमाणता ॥}{gatiś cet pararūpeṇa na ca bhrānteḥ pramāṇatā}}
\SaBlock{\SaNum{3-56}{५६}{1}%
\SaPair{अभिप्रायाविसंवादादपि भ्रान्तेः प्रमाणता ।}{abhiprāyāvisaṃvādād api bhrānteḥ pramāṇatā}%
\SaPair{गतिरप्यन्यथा दृष्टा पक्षश्चायं कृतोत्तरः ॥}{gatir apy anyathā dṛṣṭā pakṣaś cāyaṃ kṛtottaraḥ}}
\SaBlock{\SaNum{3-57}{५७}{1}%
\SaPair{मणिप्रदीपप्रभयोर्मणिबुद्ध्याभिधावतोः ।}{maṇipradīpaprabhayor maṇibuddhyābhidhāvatoḥ}%
\SaPair{मिथ्याज्ञानाविशेषेऽपि विशेषोऽर्थक्रियां प्रति ॥}{mithyājñānāviśeṣe 'pi viśeṣo 'rthakriyāṃ prati}}
\SaBlock{\SaNum{3-58}{५८}{0}%
\SaPair{यथा तथायथार्थत्वेऽप्यनुमानतदाभयोः ।}{yathā tathāyathārthatve 'py anumānatadābhayoḥ}%
\SaPair{अर्थक्रियानुरोधेन प्रमाणत्वं व्यवस्थितम् ॥}{arthakriyānurodhena pramāṇatvaṃ vyavasthitam}}
\bookmark[dest=sa3-59,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2415}}%
\SaBlock{\SaNum{3-59}{५९}{1}%
\SaPair{बुद्धिर्यत्रार्थसामर्थ्यादन्वयव्यतिरेकिणी ।}{buddhir yatrārthasāmarthyād anvayavyatirekiṇī}%
\SaPair{तस्य स्वतन्त्रं ग्रहणमतोऽन्यद्वस्त्वतीन्द्रियम् ॥}{tasya svatantraṃ grahaṇam ato 'nyad vastv atīndriyam}}
\SaBlock{\SaNum{3-60}{६०}{1}%
\SaPair{तस्यादृष्टात्मरूपस्य गतेरन्योऽर्थ आश्रयः ।}{tasyādṛṣṭātmarūpasya gater anyo 'rtha āśrayaḥ}%
\SaPair{तदाश्रयेण सम्बन्धी यदि स्याद्गमकस्तदा ॥}{tadāśrayeṇa sambandhī yadi syād gamakas tadā}}
\SaBlock{\SaNum{3-61}{६१}{0}%
\SaPair{गमकानुगसामान्यरूपेणैव तदा गतिः ।}{gamakānugasāmānyarūpeṇaiva tadā gatiḥ}%
\SaPair{तस्मात्सर्वः परोक्षोऽर्थो विशेषेण न गम्यते ॥}{tasmāt sarvaḥ parokṣo 'rtho viśeṣeṇa na gamyate}}
\SaBlock{\SaNum{3-62}{६२}{1}%
\SaPair{या च सम्बन्धिनो धर्माद्गतिर्धर्मिणि जायते ।}{yā ca sambandhino dharmād gatir dharmiṇi jāyate}%
\SaPair{सानुमानं परोक्षाणामेकान्तेनैव साधनम् ॥}{sānumānaṃ parokṣāṇām ekāntenaiva sādhanam}}
\SaBlock{\SaNum{3-63}{६३}{0}%
\SaPair{न प्रत्यक्षपरोक्षाभ्यां मेयस्यान्यस्य सम्भवः ।}{na pratyakṣaparokṣābhyāṃ meyasyānyasya sambhavaḥ}%
\SaPair{तस्मात्प्रमेयद्वित्वेन प्रमाणद्वित्वमिष्यते ॥}{tasmāt prameyadvitvena pramāṇadvitvam iṣyate}}
\SaBlock{\SaNum{3-64}{६४}{1}%
\SaPair{त्र्येकसंख्यानिरासो वा प्रमेयद्वयदर्शनात् ।}{tryekasaṃkhyānirāso vā prameyadvayadarśanāt}%
\SaPair{एकमेवाप्रमेयत्वादसतश्चेन्मतं च नः ॥}{ekam evāprameyatvād asataś cen mataṃ ca naḥ}}
\SaBlock{\SaNum{3-65}{६५}{1}%
\SaPair{अनेकान्तोऽप्रमेयत्वेऽसद्भावस्यापि निश्चयात् ।}{anekānto 'prameyatve 'sadbhāvasyāpi niścayāt}%
\SaPair{तन्निश्चयप्रमाणं वा द्वितीयं नाक्षजा मतिः ॥}{tanniścayapramāṇaṃ vā dvitīyaṃ nākṣajā matiḥ}}
\SaBlock{\SaNum{3-66}{६६}{1}%
\SaPair{अभावेऽर्थबलाज्जातेरर्थशक्त्यनपेक्षणे ।}{abhāve 'rthabalāj jāter arthaśaktyanapekṣaṇe}%
\SaPair{व्यवधानादिभावेऽपि जायेतेन्द्रियजा मतिः ॥}{vyavadhānādibhāve 'pi jāyetendriyajā matiḥ}}
\SaBlock{\SaNum{3-67}{६७}{1}%
\SaPair{अभावे विनिवृत्तिश्चेत्प्रत्यक्षस्यैव निश्चयः ।}{abhāve vinivṛttiś cet pratyakṣasyaiva niścayaḥ}%
\SaPair{विरुद्धं सैव वा लिङ्गमन्वयव्यतिरेकिणी ॥}{viruddhaṃ saiva vā liṅgam anvayavyatirekiṇī}}
\SaBlock{\SaNum{3-68}{६८}{1}%
\SaPair{सिद्धं च परचैतन्यप्रतिपत्तेः प्रमाद्वयम् ।}{siddhaṃ ca paracaitanyapratipatteḥ pramādvayam}%
\SaPair{व्याहारादौ प्रवृत्तेश्च सिद्धस्तद्भावनिश्चयः ॥}{vyāhārādau pravṛtteś ca siddhas tadbhāvaniścayaḥ}}
\bookmark[dest=sa3-69,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2412}\unichar{2415}}%
\SaBlock{\SaNum{3-69}{६९}{1}%
\SaPair{प्रमाणमविसंवादात्तत्क्वचिद्व्यभिचारतः ।}{pramāṇam avisaṃvādāt tat kvacid vyabhicārataḥ}%
\SaPair{नाश्वास इति चेल्लिङ्गं दुर्दृष्टेरेतदीदृशम् ॥}{nāśvāsa iti cel liṅgaṃ durdṛṣṭer etad īdṛśam}}
\SaBlock{\SaNum{3-70}{७०}{1}%
\SaPair{यतः कदाचित्सिद्धास्य प्रतीतिर्वस्तुनः क्वचित् ।}{yataḥ kadācit siddhāsya pratītir vastunaḥ kvacit}%
\SaPair{तदवश्यं ततो जातं तत्स्वभावोऽपि वा भवेत् ॥}{tad avaśyaṃ tato jātaṃ tatsvabhāvo 'pi vā bhavet}}
\SaBlock{\SaNum{3-71}{७१}{1}%
\SaPair{स्वनिमित्तं स्वभावं वा विना नार्थस्य सम्भवः ।}{svanimittaṃ svabhāvaṃ vā vinā nārthasya sambhavaḥ}%
\SaPair{यच्च रूपं तयोर्दृष्टं तदेवान्यत्र लक्षणम् ॥}{yac ca rūpaṃ tayor dṛṣṭaṃ tad evānyatra lakṣaṇam}}
\SaBlock{\SaNum{3-72}{७२}{1}%
\SaPair{स्वभावे स्वनिमित्ते वा दृश्ये दर्शनहेतुषु ।}{svabhāve svanimitte vā dṛśye darśanahetuṣu}%
\SaPair{अन्येषु सत्स्वदृश्ये च सत्ता वा तद्वतः कथम् ॥}{anyeṣu satsv adṛśye ca sattā vā tadvataḥ katham}}
\SaBlock{\SaNum{3-73}{७३}{1}%
\SaPair{अप्रामाण्ये च सामान्यबुद्धेस्तल्लोप आगतः ।}{aprāmāṇye ca sāmānyabuddhes tallopa āgataḥ}%
\SaPair{प्रेत्यभाववदक्षैश्चेत्पर्यायेण प्रतीयते ॥}{pretyabhāvavad akṣaiś cet paryāyeṇa pratīyate}}
\SaBlock{\SaNum{3-74}{७४}{1}%
\SaPair{तच्च नेन्द्रियशक्त्यादावक्षबुद्धेरसम्भवात् ।}{tac ca nendriyaśaktyādāv akṣabuddher asambhavāt}%
\SaPair{अभावप्रतिपत्तौ स्याद्बुद्धिजन्मानिमित्तकम् ॥}{abhāvapratipattau syād buddhijanmānimittakam}}
\SaBlock{\SaNum{3-75}{७५}{0}%
\SaPair{स्वलक्षणे च प्रत्यक्षमविकल्पतया विना ।}{svalakṣaṇe ca pratyakṣam avikalpatayā vinā}%
\SaPair{विकल्पेन न सामान्यग्रहस्तस्मिंस्ततोऽनुमा ॥}{vikalpena na sāmānyagrahas tasmiṃs tato 'numā}}
\bookmark[dest=sa3-76,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2413}\unichar{2412}}%
\SaBlock{\SaNum{3-76}{७६}{1}%
\SaPair{प्रमेयनियमे वर्णानित्यता न प्रतीयते ।}{prameyaniyame varṇānityatā na pratīyate}%
\SaPair{प्रमाणमन्यत्तद्बुद्धिर्विना लिङ्गेन सम्भवात् ॥}{pramāṇam anyat tadbuddhir vinā liṅgena sambhavāt}}
\SaBlock{\SaNum{3-77}{७७}{1}%
\SaPair{विशेषदृष्टे लिङ्गस्य सम्बन्धस्याप्रसिद्धितः ।}{viśeṣadṛṣṭe liṅgasya sambandhasyāprasiddhitaḥ}%
\SaPair{तत्प्रमाणान्तरं मेयबहुत्वाद्बहुतापि वा ॥}{tat pramāṇāntaraṃ meyabahutvād bahutāpi vā}}
\SaBlock{\SaNum{3-78}{७८}{0}%
\SaPair{प्रमाणानामनेकस्य वृत्तेरेकत्र वा यथा ।}{pramāṇānām anekasya vṛtter ekatra vā yathā}%
\SaPair{विशेषदृष्टेरेकत्रिसंख्यापोहो न वा भवेत् ॥}{viśeṣadṛṣṭer ekatrisaṃkhyāpoho na vā bhavet}}
\SaBlock{\SaNum{3-79}{७९}{1}%
\SaPair{विषयानियमादन्यप्रमेयस्य च सम्भवात् ।}{viṣayāniyamād anyaprameyasya ca sambhavāt}%
\SaPair{योजनाद्वर्णसामान्ये नायं दोषः प्रसज्यते ॥}{yojanād varṇasāmānye nāyaṃ doṣaḥ prasajyate}}
\SaBlock{\SaNum{3-80}{८०}{1}%
\SaPair{नावस्तुरूपं तस्यैव तथा सिद्धेः प्रसाधनात् ।}{nāvasturūpaṃ tasyaiva tathā siddheḥ prasādhanāt}%
\SaPair{अन्यत्र नान्यसिद्धिश्चेन्न तस्यैव प्रसिद्धितः ॥}{anyatra nānyasiddhiś cen na tasyaiva prasiddhitaḥ}}
\SaBlock{\SaNum{3-81}{८१}{1}%
\SaPair{यो हि भावो यथाभूतः स तादृग्लिङ्गचेतसः ।}{yo hi bhāvo yathābhūtaḥ sa tādṛgliṅgacetasaḥ}%
\SaPair{हेतुस्तज्जा तथाभूते तस्माद्वस्तुनि लिङ्गिधीः ॥}{hetus tajjā tathābhūte tasmād vastuni liṅgidhīḥ}}
\SaBlock{\SaNum{3-82}{८२}{1}%
\SaPair{लिङ्गलिङ्गिधियोरेवं पारंपर्येण वस्तुनि ।}{liṅgaliṅgidhiyor evaṃ pāraṃparyeṇa vastuni}%
\SaPair{प्रतिबन्धात्तदाभासशून्ययोरप्यवञ्चनम् ॥}{pratibandhāt tadābhāsaśūnyayor apy avañcanam}}
\SaBlock{\SaNum{3-83}{८३}{0}%
\SaPair{तद्रूपाध्यवसायाच्च तयोस्तद्रूपशून्ययोः ।}{tadrūpādhyavasāyāc ca tayos tadrūpaśūnyayoḥ}%
\SaPair{तद्रूपावञ्चकत्वेऽपि कृता भ्रान्तिव्यवस्थितिः ॥}{tadrūpāvañcakatve 'pi kṛtā bhrāntivyavasthitiḥ}}
\SaBlock{\SaNum{3-84}{८४}{1}%
\SaPair{तस्माद्वस्तुनि बोद्धव्ये व्यापकं व्याप्यचेतसः ।}{tasmād vastuni boddhavye vyāpakaṃ vyāpyacetasaḥ}%
\SaPair{निमित्तं तत्स्वभावो वा कारणं तच्च तद्धियः ॥}{nimittaṃ tat svabhāvo vā kāraṇaṃ tac ca taddhiyaḥ}}
\bookmark[dest=sa3-85,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2414}\unichar{2411}}%
\SaBlock{\SaNum{3-85}{८५}{1}%
\SaPair{प्रतिषेधस्तु सर्वत्र साध्यतेऽनुपलम्भतः ।}{pratiṣedhas tu sarvatra sādhyate 'nupalambhataḥ}%
\SaPair{सिद्धिं प्रमाणैर्वदतामर्थादेव विपर्ययात् ॥}{siddhiṃ pramāṇair vadatām arthād eva viparyayāt}}
\SaBlock{\SaNum{3-86}{८६}{1}%
\SaPair{दृष्टा विरुद्धधर्मोक्तिस्तस्य तत्कारणस्य वा ।}{dṛṣṭā viruddhadharmoktis tasya tatkāraṇasya vā}%
\SaPair{निषेधे यापि तस्यैव साप्रमाणत्वसूचना ॥}{niṣedhe yāpi tasyaiva sāpramāṇatvasūcanā}}
\SaBlock{\SaNum{3-87}{८७}{1}%
\SaPair{अन्यथैकस्य भावस्य सद्भावोक्त्या परस्य तत् ।}{anyathaikasya bhāvasya sadbhāvoktyā parasya tat}%
\SaPair{नास्तित्वं केन गम्येत विरोधाच्चेदसावपि ॥}{nāstitvaṃ kena gamyeta virodhāc ced asāv api}}
\SaBlock{\SaNum{3-88}{८८}{0}%
\SaPair{सिद्धः केनासहस्थानादिति चेत्तत्कुतो मतम् ।}{siddhaḥ kenāsahasthānād iti cet tat kuto matam}%
\SaPair{दृश्यस्य दर्शनाभावादिति चेत्साप्रमाणता ॥}{dṛśyasya darśanābhāvād iti cet sāpramāṇatā}}
\SaBlock{\SaNum{3-89}{८९}{1}%
\SaPair{तस्मात्स्वशब्देनोक्तापि साभावस्य प्रसाधिका ।}{tasmāt svaśabdenoktāpi sābhāvasya prasādhikā}%
\SaPair{यस्याप्रमाणं सावाच्यो निषेधस्तेन सर्वथा ॥}{yasyāpramāṇaṃ sāvācyo niṣedhas tena sarvathā}}
\SaBlock{\SaNum{3-90}{९०}{1}%
\SaPair{एतेन तद्विरुद्धार्थकार्योक्तिरुपवर्णिता ।}{etena tadviruddhārthakāryoktir upavarṇitā}%
\SaPair{प्रयोगः केवलं भिन्नः सर्वत्रार्थो न भिद्यते ॥}{prayogaḥ kevalaṃ bhinnaḥ sarvatrārtho na bhidyate}}
\SaBlock{\SaNum{3-91}{९१}{1}%
\SaPair{विरुद्धं तच्च सोपायमविधायापिधाय च ।}{viruddhaṃ tac ca sopāyam avidhāyāpidhāya ca}%
\SaPair{प्रमाणोक्तिर्निषेधे या न सा न्यायानुसारिणी ॥}{pramāṇoktir niṣedhe yā na sā nyāyānusāriṇī}}
\SaBlock{\SaNum{3-92}{९२}{1}%
\SaPair{उक्त्यादेः सर्ववित्प्रेत्यभावादिप्रतिषेधवत् ।}{uktyādeḥ sarvavitpretyabhāvādipratiṣedhavat}%
\SaPair{अतीन्द्रियाणामर्थानां विरोधस्याप्रसिद्धितः ॥}{atīndriyāṇām arthānāṃ virodhasyāprasiddhitaḥ}}
\SaBlock{\SaNum{3-93}{९३}{1}%
\SaPair{बाध्यबाधकभावः कः स्यातां यद्युक्तिसंविदौ ।}{bādhyabādhakabhāvaḥ kaḥ syātāṃ yady uktisaṃvidau}%
\SaPair{तादृशोऽनुपलब्धेश्चेदुच्यतां सैव साधनम् ॥}{tādṛśo 'nupalabdheś ced ucyatāṃ saiva sādhanam}}
\SaBlock{\SaNum{3-94}{९४}{1}%
\SaPair{अनिश्चयकरं प्रोक्तमीदृक्षानुपलम्भनम् ।}{aniścayakaraṃ proktam īdṛkṣānupalambhanam}%
\SaPair{तन्नात्यन्तपरोक्षेषु सदसत्ताविनिश्चयौ ॥}{tan nātyantaparokṣeṣu sadasattāviniścayau}}
\SaBlock{\SaNum{3-95}{९५}{1}%
\SaPair{भिन्नोऽभिन्नोऽपि वा धर्मः स विरुद्धः प्रयुज्यते ।}{bhinno 'bhinno 'pi vā dharmaḥ sa viruddhaḥ prayujyate}%
\SaPair{यथाग्निरहिमे साध्ये सत्ता वा जन्मबाधनी ॥}{yathāgnir ahime sādhye sattā vā janmabādhanī}}
\SaBlock{\SaNum{3-96}{९६}{0}%
\SaPair{यथा वस्त्वेव वस्तूनां साधने साधनं मतम् ।}{yathā vastv eva vastūnāṃ sādhane sādhanaṃ matam}%
\SaPair{तथा वस्त्वेव वस्तूनां स्वनिवृत्तौ निवर्तकम् ॥}{tathā vastv eva vastūnāṃ svanivṛttau nivartakam}}
\SaBlock{\SaNum{3-97}{९७}{0}%
\SaPair{एतेन कल्पनान्यस्तो यत्र क्वचन सम्भवात् ।}{etena kalpanānyasto yatra kvacana sambhavāt}%
\SaPair{धर्मः पक्षसपक्षान्यतरत्वादिरपोदितः ॥}{dharmaḥ pakṣasapakṣānyataratvādir apoditaḥ}}
\SaBlock{\SaNum{3-98}{९८}{0}%
\SaPair{तत्रापि व्यापको धर्मो निवृत्तेर्गमको मतः ।}{tatrāpi vyāpako dharmo nivṛtter gamako mataḥ}%
\SaPair{व्याप्यस्य स्वनिवृत्तिश्चेत्परिच्छिन्ना कथंचन ॥}{vyāpyasya svanivṛttiś cet paricchinnā kathaṃcana}}
\SaBlock{\SaNum{3-99}{९९}{1}%
\SaPair{यदप्रमाणताभावे लिङ्गं तस्यैव कथ्यते ।}{yad apramāṇatābhāve liṅgaṃ tasyaiva kathyate}%
\SaPair{तदत्यन्तविमूढार्थमागोपालमसंवृतेः ॥}{tad atyantavimūḍhārtham āgopālam asaṃvṛteḥ}}
\SaBlock{\SaNum{3-100}{१००}{1}%
\SaPair{एतावन्निश्चयफलमभावेऽनुपलम्भनम् ।}{etāvan niścayaphalam abhāve 'nupalambhanam}%
\SaPair{तच्च हेतौ स्वभावे वादृश्ये दृश्यतया मते ॥}{tac ca hetau svabhāve vādṛśye dṛśyatayā mate}}
\bookmark[dest=sa3-101,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2406}\unichar{2407}}%
\SaBlock{\SaNum{3-101}{१०१}{1}%
\SaPair{अनुमानादनित्यादेर्ग्रहणेऽयं क्रमो मतः ।}{anumānād anityāder grahaṇe 'yaṃ kramo mataḥ}%
\SaPair{प्रामाण्यमेव नान्यत्र गृहीतग्रहणान्मतम् ॥}{prāmāṇyam eva nānyatra gṛhītagrahaṇān matam}}
\SaBlock{\SaNum{3-102}{१०२}{1}%
\SaPair{नान्यास्यानित्यता भावात्पूर्वसिद्धः स चैन्द्रियात् ।}{nānyāsyānityatā bhāvāt pūrvasiddhaḥ sa caindriyāt}%
\SaPair{नानेकरूपो वाच्योऽसौ वाच्यो धर्मो विकल्पजः ॥}{nānekarūpo vācyo 'sau vācyo dharmo vikalpajaḥ}}
\SaBlock{\SaNum{3-103}{१०३}{1}%
\SaPair{सामान्याश्रयसंसिद्धौ सामान्यं सिद्धमेव तत् ।}{sāmānyāśrayasaṃsiddhau sāmānyaṃ siddham eva tat}%
\SaPair{तदसिद्धौ तथास्यैव ह्यनुमानं प्रवर्तते ॥}{tadasiddhau tathāsyaiva hy anumānaṃ pravartate}}
\SaBlock{\SaNum{3-104}{१०४}{1}%
\SaPair{क्वचित्तदपरिज्ञानं सदृशापरसम्भवात् ।}{kvacit tadaparijñānaṃ sadṛśāparasambhavāt}%
\SaPair{भ्रान्तेरपश्यतो भेदं मायागोलकभेदवत् ॥}{bhrānter apaśyato bhedaṃ māyāgolakabhedavat}}
\SaBlock{\SaNum{3-105}{१०५}{1}%
\SaPair{तथा ह्यलिङ्गमाबालमसंश्लिष्टोत्तरोदयम् ।}{tathā hy aliṅgam ābālam asaṃśliṣṭottarodayam}%
\SaPair{पश्यन्परिच्छिनत्त्येव दीपादिं नाशिनं जनः ॥}{paśyan paricchinatty eva dīpādiṃ nāśinaṃ janaḥ}}
\SaBlock{\SaNum{3-106}{१०६}{1}%
\SaPair{भावस्वभावभूतायामपि शक्तौ फलेऽदृशः ।}{bhāvasvabhāvabhūtāyām api śaktau phale 'dṛśaḥ}%
\SaPair{अनानन्तर्यतो मोहो विनिश्चेतुरपाटवात् ॥}{anānantaryato moho viniścetur apāṭavāt}}
\SaBlock{\SaNum{3-107}{१०७}{1}%
\SaPair{तस्यैव विनिवृत्त्यर्थमनुमानोपवर्णनम् ।}{tasyaiva vinivṛttyartham anumānopavarṇanam}%
\SaPair{व्यवस्यन्तीक्षणादेव सर्वाकारान्महाधियः ॥}{vyavasyantīkṣaṇād eva sarvākārān mahādhiyaḥ}}
\SaBlock{\SaNum{3-108}{१०८}{1}%
\SaPair{व्यावृत्तेः सर्वतस्तस्मिन्व्यावृत्तिविनिबन्धनाः ।}{vyāvṛtteḥ sarvatas tasmin vyāvṛttivinibandhanāḥ}%
\SaPair{बुद्धयोऽर्थे प्रवर्तन्तेऽभिन्ने भिन्नाश्रया इव ॥}{buddhayo 'rthe pravartante 'bhinne bhinnāśrayā iva}}
\SaBlock{\SaNum{3-109}{१०९}{1}%
\SaPair{यथाचोदनमाख्याश्च सोऽसति भ्रान्तिकारणे ।}{yathācodanam ākhyāś ca so 'sati bhrāntikāraṇe}%
\SaPair{प्रतिभाः प्रतिसन्धत्ते स्वानुरूपाः स्वभावतः ॥}{pratibhāḥ pratisandhatte svānurūpāḥ svabhāvataḥ}}
\bookmark[dest=sa3-110,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2407}\unichar{2406}}%
\SaBlock{\SaNum{3-110}{११०}{1}%
\SaPair{सिद्धोऽत्राप्यथवा ध्वंसो लिङ्गादनुपलम्भनात् ।}{siddho 'trāpy athavā dhvaṃso liṅgād anupalambhanāt}%
\SaPair{प्राग्भूत्वा ह्यभवन्भावोऽनित्य इत्यभिधीयते ॥}{prāg bhūtvā hy abhavan bhāvo 'nitya ity abhidhīyate}}
\SaBlock{\SaNum{3-111}{१११}{1}%
\SaPair{यस्योभयान्तव्यवधिसत्तासम्बन्धवाचिनी ।}{yasyobhayāntavyavadhisattāsambandhavācinī}%
\SaPair{अनित्यताश्रुतिस्तेन तावन्ताविति कौ स्मृतौ ॥}{anityatāśrutis tena tāv antāv iti kau smṛtau}}
\SaBlock{\SaNum{3-112}{११२}{1}%
\SaPair{प्राक्पश्चादप्यभावश्चेत्स एवानित्यता न किम् ।}{prāk paścād apy abhāvaś cet sa evānityatā na kim}%
\SaPair{षष्ठ्याद्ययोगादिति चेदन्तयोः स कथं भवेत् ॥}{ṣaṣṭhyādyayogād iti ced antayoḥ sa kathaṃ bhavet}}
\SaBlock{\SaNum{3-113}{११३}{0}%
\SaPair{सत्तासम्बन्धयोर्ध्रौव्यादन्ताभ्यां न विशेषणम् ।}{sattāsambandhayor dhrauvyād antābhyāṃ na viśeṣaṇam}%
\SaPair{अविशेषणमेव स्यादन्तौ चेत्कार्यकारणे ॥}{aviśeṣaṇam eva syād antau cet kāryakāraṇe}}
\SaBlock{\SaNum{3-114}{११४}{1}%
\SaPair{असम्बन्धान्न भावस्य प्रागभावं स वाञ्छति ।}{asambandhān na bhāvasya prāgabhāvaṃ sa vāñchati}%
\SaPair{तदुपाधिसमाख्याने तेऽप्यस्य च न सिध्यतः ॥}{tadupādhisamākhyāne te 'py asya ca na sidhyataḥ}}
\SaBlock{\SaNum{3-115}{११५}{1}%
\SaPair{सत्तास्वकारणाश्लेषकरणात्कारणं किल ।}{sattāsvakāraṇāśleṣakaraṇāt kāraṇaṃ kila}%
\SaPair{सा सत्ता स च सम्बन्धो नित्यौ कार्यमथेह किम् ॥}{sā sattā sa ca sambandho nityau kāryam atheha kim}}
\SaBlock{\SaNum{3-116}{११६}{0}%
\SaPair{यस्याभावः क्रियेतासौ न भावः प्रागभाववान् ।}{yasyābhāvaḥ kriyetāsau na bhāvaḥ prāgabhāvavān}%
\SaPair{सम्बन्धानभ्युपगमान्नित्यं विश्वमिदं ततः ॥}{sambandhānabhyupagamān nityaṃ viśvam idaṃ tataḥ}}
\SaBlock{\SaNum{3-117}{११७}{1}%
\SaPair{तस्मादनर्थास्कन्दिन्योऽभिन्नार्थाभिमतेष्वपि ।}{tasmād anarthāskandinyo 'bhinnārthābhimateṣv api}%
\SaPair{शब्देषु वाच्यभेदिन्यो व्यतिरेकास्पदं धियः ॥}{śabdeṣu vācyabhedinyo vyatirekāspadaṃ dhiyaḥ}}
\bookmark[dest=sa3-118,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2407}\unichar{2414}}%
\SaBlock{\SaNum{3-118}{११८}{1}%
\SaPair{विशेषप्रत्यभिज्ञानं न प्रतिक्षणभेदतः ।}{viśeṣapratyabhijñānaṃ na pratikṣaṇabhedataḥ}%
\SaPair{न वा विशेषविषयं दृष्टसाम्येन तद्ग्रहात् ॥}{na vā viśeṣaviṣayaṃ dṛṣṭasāmyena tadgrahāt}}
\SaBlock{\SaNum{3-119}{११९}{1}%
\SaPair{निदर्शनं तदेवेति सामान्याग्रहणं यदि ।}{nidarśanaṃ tad eveti sāmānyāgrahaṇaṃ yadi}%
\SaPair{निदर्शनत्वात्सिद्धस्य प्रमाणेनास्य किं पुनः ॥}{nidarśanatvāt siddhasya pramāṇenāsya kiṃ punaḥ}}
\SaBlock{\SaNum{3-120}{१२०}{1}%
\SaPair{विस्मृतत्वाददोषश्चेत्तत एवानिदर्शनम् ।}{vismṛtatvād adoṣaś cet tata evānidarśanam}%
\SaPair{दृष्टे तद्भावसिद्धिश्चेत्प्रमाणादन्यवस्तुनि ॥}{dṛṣṭe tadbhāvasiddhiś cet pramāṇād anyavastuni}}
\SaBlock{\SaNum{3-121}{१२१}{1}%
\SaPair{तत्त्वारोपे विपर्यासस्तत्सिद्धेरप्रमाणता ।}{tattvārope viparyāsas tatsiddher apramāṇatā}%
\SaPair{प्रत्यक्षेतरयोरैक्यादेकसिद्धिर्द्वयोरपि ॥}{pratyakṣetarayor aikyād ekasiddhir dvayor api}}
\SaBlock{\SaNum{3-122}{१२२}{1}%
\SaPair{सन्धीयमानं चान्येन व्यवसायं स्मृतिं विदुः ।}{sandhīyamānaṃ cānyena vyavasāyaṃ smṛtiṃ viduḥ}%
\SaPair{तल्लिङ्गापेक्षणान्नो चेत्स्मृतिर्न व्यभिचारतः ॥}{talliṅgāpekṣaṇān no cet smṛtir na vyabhicārataḥ}}
\bookmark[dest=sa3-123,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2408}\unichar{2409}}%
\SaBlock{\SaNum{3-123}{१२३}{1}%
\SaPair{प्रत्यक्षं कल्पनापोढं प्रत्यक्षेणैव सिध्यति ।}{pratyakṣaṃ kalpanāpoḍhaṃ pratyakṣeṇaiva sidhyati}%
\SaPair{प्रत्यात्मवेद्यः सर्वेषां विकल्पो नामसंश्रयः ॥}{pratyātmavedyaḥ sarveṣāṃ vikalpo nāmasaṃśrayaḥ}}
\SaBlock{\SaNum{3-124}{१२४}{0}%
\SaPair{संहृत्य सर्वतश्चिन्तां स्तिमितेनान्तरात्मना ।}{saṃhṛtya sarvataś cintāṃ stimitenāntarātmanā}%
\SaPair{स्थितोऽपि चक्षुषा रूपमीक्षते साक्षजा मतिः ॥}{sthito 'pi cakṣuṣā rūpam īkṣate sākṣajā matiḥ}}
\SaBlock{\SaNum{3-125}{१२५}{1}%
\SaPair{पुनर्विकल्पयन्किंचिदासीन्मे कल्पनेदृशी ।}{punar vikalpayan kiṃcid āsīn me kalpanedṛśī}%
\SaPair{वेत्ति चेति न पूर्वोक्तावस्थायामिन्द्रियाद्गतौ ॥}{vetti ceti na pūrvoktāvasthāyām indriyād gatau}}
\SaBlock{\SaNum{3-126}{१२६}{1}%
\SaPair{एकत्र दृष्टो भेदो हि क्वचिन्नान्यत्र दृश्यते ।}{ekatra dṛṣṭo bhedo hi kvacin nānyatra dṛśyate}%
\SaPair{न तस्माद्भिन्नमस्त्यन्यत्सामान्यं बुद्ध्यभेदतः ॥}{na tasmād bhinnam asty anyat sāmānyaṃ buddhyabhedataḥ}}
\SaBlock{\SaNum{3-127}{१२७}{1}%
\SaPair{तस्माद्विशेषविषया सर्वैवेन्द्रियजा मतिः ।}{tasmād viśeṣaviṣayā sarvaivendriyajā matiḥ}%
\SaPair{न विशेषेषु शब्दानां प्रवृत्तावस्ति सम्भवः ॥}{na viśeṣeṣu śabdānāṃ pravṛttāv asti sambhavaḥ}}
\SaBlock{\SaNum{3-128}{१२८}{1}%
\SaPair{अनन्वयाद्विशेषाणां संकेतस्याप्रवृत्तितः ।}{ananvayād viśeṣāṇāṃ saṃketasyāpravṛttitaḥ}%
\SaPair{विषयो यश्च शब्दानां संयोज्येत स एव तैः ॥}{viṣayo yaś ca śabdānāṃ saṃyojyeta sa eva taiḥ}}
\SaBlock{\SaNum{3-129}{१२९}{1}%
\SaPair{अस्येदमिति सम्बन्धे यावर्थौ प्रतिभासिनौ ।}{asyedam iti sambandhe yāv arthau pratibhāsinau}%
\SaPair{तयोरेव हि सम्बन्धो न तदेन्द्रियगोचरः ॥}{tayor eva hi sambandho na tadendriyagocaraḥ}}
\SaBlock{\SaNum{3-130}{१३०}{1}%
\SaPair{विशदप्रतिभासस्य तदार्थस्याविभावनात् ।}{viśadapratibhāsasya tadārthasyāvibhāvanāt}%
\SaPair{विज्ञानाभासभेदश्च पदार्थानां विशेषकः ॥}{vijñānābhāsabhedaś ca padārthānāṃ viśeṣakaḥ}}
\SaBlock{\SaNum{3-131}{१३१}{1}%
\SaPair{चक्षुषोऽर्थावभासेऽपि यं परोऽस्येति शंसति ।}{cakṣuṣo 'rthāvabhāse 'pi yaṃ paro 'syeti śaṃsati}%
\SaPair{स एव योज्यते शब्दैर्न खल्विन्द्रियगोचरः ॥}{sa eva yojyate śabdair na khalv indriyagocaraḥ}}
\SaBlock{\SaNum{3-132}{१३२}{1}%
\SaPair{अव्यापृतेन्द्रियस्यान्यवाङ्मात्रेणाविभावनात् ।}{avyāpṛtendriyasyānyavāṅmātreṇāvibhāvanāt}%
\SaPair{न चानुदितसम्बन्धः स्वयं ज्ञानप्रसङ्गतः ॥}{na cānuditasambandhaḥ svayaṃ jñānaprasaṅgataḥ}}
\bookmark[dest=sa3-133,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2409}\unichar{2409}}%
\SaBlock{\SaNum{3-133}{१३३}{1}%
\SaPair{मनसोर्युगपद्वृत्तेः सविकल्पाविकल्पयोः ।}{manasor yugapad vṛtteḥ savikalpāvikalpayoḥ}%
\SaPair{विमूढो लघुवृत्तेर्वा तयोरैक्यं व्यवस्यति ॥}{vimūḍho laghuvṛtter vā tayor aikyaṃ vyavasyati}}
\SaBlock{\SaNum{3-134}{१३४}{1}%
\SaPair{विकल्पव्यवधानेन विच्छिन्नं दर्शनं भवेत् ।}{vikalpavyavadhānena vicchinnaṃ darśanaṃ bhavet}%
\SaPair{इति चेद्भिन्नजातीयविकल्पेऽन्यस्य वा कथम् ॥}{iti ced bhinnajātīyavikalpe 'nyasya vā katham}}
\SaBlock{\SaNum{3-135}{१३५}{1}%
\SaPair{अलातदृष्टिवद्भावपक्षश्चेद्बलवान्मतः ।}{alātadṛṣṭivad bhāvapakṣaś ced balavān mataḥ}%
\SaPair{अन्यत्रापि समानं तद्वर्णयोर्वा सकृच्छ्रुतिः ॥}{anyatrāpi samānaṃ tad varṇayor vā sakṛc chrutiḥ}}
\SaBlock{\SaNum{3-136}{१३६}{1}%
\SaPair{सकृत्संगतसर्वार्थेष्विन्द्रियेष्विह सत्स्वपि ।}{sakṛt saṃgatasarvārtheṣv indriyeṣv iha satsv api}%
\SaPair{पञ्चभिर्व्यवधानेऽपि भात्यव्यवहितेव या ॥}{pañcabhir vyavadhāne 'pi bhāty avyavahiteva yā}}
\SaBlock{\SaNum{3-137}{१३७}{1}%
\SaPair{सा मतिर्नामपर्यन्तक्षणिकज्ञानमिश्रणात् ।}{sā matir nāmaparyantakṣaṇikajñānamiśraṇāt}%
\SaPair{विच्छिन्नाभेति तच्चित्रं तस्मात्सन्तु सकृद्धियः ॥}{vicchinnābheti tac citraṃ tasmāt santu sakṛd dhiyaḥ}}
\SaBlock{\SaNum{3-138}{१३८}{0}%
\SaPair{प्रतिभासाविशेषश्च सान्तरानन्तरे कथम् ।}{pratibhāsāviśeṣaś ca sāntarānantare katham}%
\SaPair{शुद्धे मनोविकल्पे च न क्रमग्रहणं भवेत् ॥}{śuddhe manovikalpe ca na kramagrahaṇaṃ bhavet}}
\SaBlock{\SaNum{3-139}{१३९}{1}%
\SaPair{योऽग्रहः संगतेऽप्यर्थे क्वचिदासक्तचेतसः ।}{yo 'grahaḥ saṃgate 'py arthe kvacid āsaktacetasaḥ}%
\SaPair{सक्त्यान्योत्पत्तिवैगुण्याच्चोद्यं वैतद्द्वयोरपि ॥}{saktyānyotpattivaiguṇyāc codyaṃ vaitad dvayor api}}
\SaBlock{\SaNum{3-140}{१४०}{1}%
\SaPair{शीघ्रवृत्तेरलातादेरन्वयप्रतिघातिनी ।}{śīghravṛtter alātāder anvayapratighātinī}%
\SaPair{चक्रभ्रान्तिं दृगाधत्ते न दृशां घटनेन सा ॥}{cakrabhrāntiṃ dṛg ādhatte na dṛśāṃ ghaṭanena sā}}
\bookmark[dest=sa3-141,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2410}\unichar{2407}}%
\SaBlock{\SaNum{3-141}{१४१}{1}%
\SaPair{केचिदिन्द्रियजत्वादेर्बालधीवदकल्पनाम् ।}{kecid indriyajatvāder bāladhīvad akalpanām}%
\SaPair{आहुर्बालाविकल्पे च हेतुं संकेतमन्दताम् ॥}{āhur bālāvikalpe ca hetuṃ saṃketamandatām}}
\SaBlock{\SaNum{3-142}{१४२}{1}%
\SaPair{तेषां प्रत्यक्षमेव स्याद्बालानामविकल्पनात् ।}{teṣāṃ pratyakṣam eva syād bālānām avikalpanāt}%
\SaPair{संकेतोपायविगमात्पश्चादपि भवेन्न सः ॥}{saṃketopāyavigamāt paścād api bhaven na saḥ}}
\SaBlock{\SaNum{3-143}{१४३}{1}%
\SaPair{मनोऽव्युत्पन्नसंकेतमस्ति तेन स चेन्मतः ।}{mano 'vyutpannasaṃketam asti tena sa cen mataḥ}%
\SaPair{एवमिन्द्रियजेऽपि स्याच्छेषवच्चेदमीदृशम् ॥}{evam indriyaje 'pi syāc cheṣavac cedam īdṛśam}}
\SaBlock{\SaNum{3-144}{१४४}{0}%
\SaPair{यदेव साधनं बाले तदेवात्रापि कथ्यताम् ।}{yad eva sādhanaṃ bāle tad evātrāpi kathyatām}%
\SaPair{साम्यादक्षधियामुक्तमनेनानुभवादिकम् ॥}{sāmyād akṣadhiyām uktam anenānubhavādikam}}
\SaBlock{\SaNum{3-145}{१४५}{1}%
\SaPair{विशेषणं विशेष्यं च सम्बन्धं लौकिकीं स्थितिम् ।}{viśeṣaṇaṃ viśeṣyaṃ ca sambandhaṃ laukikīṃ sthitim}%
\SaPair{गृहीत्वा संकलय्यैतत्तथा प्रत्येति नान्यथा ॥}{gṛhītvā saṃkalayyaitat tathā pratyeti nānyathā}}
\SaBlock{\SaNum{3-146}{१४६}{1}%
\SaPair{यथा दण्डिनि जात्यादेर्विवेकेनानिरूपणात् ।}{yathā daṇḍini jātyāder vivekenānirūpaṇāt}%
\SaPair{तद्वता योजना नास्ति कल्पनाप्यत्र नास्त्यतः ॥}{tadvatā yojanā nāsti kalpanāpy atra nāsty ataḥ}}
\SaBlock{\SaNum{3-147}{१४७}{1}%
\SaPair{यदप्यन्वयि विज्ञानं शब्दव्यक्त्यवभासि तत् ।}{yad apy anvayi vijñānaṃ śabdavyaktyavabhāsi tat}%
\SaPair{वर्णाकृत्यक्षराकारशून्यं गोत्वं हि वर्ण्यते ॥}{varṇākṛtyakṣarākāraśūnyaṃ gotvaṃ hi varṇyate}}
\SaBlock{\SaNum{3-148}{१४८}{1}%
\SaPair{समानत्वेऽपि तस्यैव नेक्षणं नेत्रगोचरे ।}{samānatve 'pi tasyaiva nekṣaṇaṃ netragocare}%
\SaPair{प्रतिभासद्वयाभावाद्बुद्धेर्भेदश्च दुर्लभः ॥}{pratibhāsadvayābhāvād buddher bhedaś ca durlabhaḥ}}
\bookmark[dest=sa3-149,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2410}\unichar{2415}}%
\SaBlock{\SaNum{3-149}{१४९}{1}%
\SaPair{समवायाग्रहादक्षैः सम्बन्धादर्शनं स्थितम् ।}{samavāyāgrahād akṣaiḥ sambandhādarśanaṃ sthitam}%
\SaPair{पटस्तन्तुष्विहेत्यादिशब्दाश्चेमे स्वयं कृताः ॥}{paṭas tantuṣv ihetyādiśabdāś ceme svayaṃ kṛtāḥ}}
\SaBlock{\SaNum{3-150}{१५०}{0}%
\SaPair{शृङ्गं गवीति लोके स्याच्छृङ्गे गौरित्यलौकिकम् ।}{śṛṅgaṃ gavīti loke syāc chṛṅge gaur ity alaukikam}%
\SaPair{गवाख्यपरिशिष्टाङ्गविच्छेदानुपलम्भनात् ॥}{gavākhyapariśiṣṭāṅgavicchedānupalambhanāt}}
\SaBlock{\SaNum{3-151}{१५१}{0}%
\SaPair{तैस्तन्तुभिरियं शाटीत्युत्तरं कार्यमुच्यते ।}{tais tantubhir iyaṃ śāṭīty uttaraṃ kāryam ucyate}%
\SaPair{तन्तुसंस्कारसम्भूतं नैककालं कथंचन ॥}{tantusaṃskārasambhūtaṃ naikakālaṃ kathaṃcana}}
\SaBlock{\SaNum{3-152}{१५२}{1}%
\SaPair{कारणारोपतः कश्चिदेकापोद्धारतोऽपि वा ।}{kāraṇāropataḥ kaścid ekāpoddhārato 'pi vā}%
\SaPair{तन्त्वाख्यां वर्तयेत्कार्ये दर्शयन्नाश्रयं श्रुतेः ॥}{tantvākhyāṃ vartayet kārye darśayann āśrayaṃ śruteḥ}}
\SaBlock{\SaNum{3-153}{१५३}{1}%
\SaPair{उपकार्योपकारित्वं विच्छेदादृष्टिरेव वा ।}{upakāryopakāritvaṃ vicchedādṛṣṭir eva vā}%
\SaPair{मुख्यं यदस्खलज्ज्ञानमादिसंकेतगोचरः ॥}{mukhyaṃ yad askhalaj jñānam ādisaṃketagocaraḥ}}
\SaBlock{\SaNum{3-154}{१५४}{1}%
\SaPair{अनुमानं च जात्यादौ वस्तुनो नास्ति भेदिनि ।}{anumānaṃ ca jātyādau vastuno nāsti bhedini}%
\SaPair{सर्वत्र व्यपदेशो हि दण्डादेरपि सांवृतात् ॥}{sarvatra vyapadeśo hi daṇḍāder api sāṃvṛtāt}}
\SaBlock{\SaNum{3-155}{१५५}{1}%
\SaPair{वस्तुप्रासादमालादिशब्दाश्चान्यानपेक्षिणः ।}{vastuprāsādamālādiśabdāś cānyānapekṣiṇaḥ}%
\SaPair{गेहो यद्यपि संयोगस्तन्माला किं नु तद्भवेत् ॥}{geho yady api saṃyogas tanmālā kiṃ nu tad bhavet}}
\SaBlock{\SaNum{3-156}{१५६}{1}%
\SaPair{जातिश्चेद्गेह एकोऽपि मालेत्युच्येत वृक्षवत् ।}{jātiś ced geha eko 'pi mālety ucyeta vṛkṣavat}%
\SaPair{मालाबहुत्वे तच्छब्दः कथं जातेरजातितः ॥}{mālābahutve tacchabdaḥ kathaṃ jāter ajātitaḥ}}
\SaBlock{\SaNum{3-157}{१५७}{1}%
\SaPair{मालादौ च महत्त्वादिरिष्टो यश्चौपचारिकः ।}{mālādau ca mahattvādir iṣṭo yaś caupacārikaḥ}%
\SaPair{मुख्याविशिष्टविज्ञानग्राह्यत्वान्नौपचारिकः ॥}{mukhyāviśiṣṭavijñānagrāhyatvān naupacārikaḥ}}
\SaBlock{\SaNum{3-158}{१५८}{1}%
\SaPair{अनन्यहेतुता तुल्या सा मुख्याभिमतेष्वपि ।}{ananyahetutā tulyā sā mukhyābhimateṣv api}%
\SaPair{पदार्थशब्दः कं हेतुमन्यं षट्सु समीक्षते ॥}{padārthaśabdaḥ kaṃ hetum anyaṃ ṣaṭsu samīkṣate}}
\bookmark[dest=sa3-159,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2411}\unichar{2415}}%
\SaBlock{\SaNum{3-159}{१५९}{1}%
\SaPair{यो यथा रूढितः सिद्धस्तत्साम्याद्यस्तथोच्यते ।}{yo yathā rūḍhitaḥ siddhas tatsāmyād yas tathocyate}%
\SaPair{मुख्यो गौणश्च भावेष्वप्यभावस्योपचारतः ॥}{mukhyo gauṇaś ca bhāveṣv apy abhāvasyopacārataḥ}}
\SaBlock{\SaNum{3-160}{१६०}{1}%
\SaPair{संकेतान्वयिनी रूढिर्वक्तुरिच्छान्वयी च सः ।}{saṃketānvayinī rūḍhir vaktur icchānvayī ca saḥ}%
\SaPair{क्रियते व्यवहारार्थं छन्दःशब्दांशनामवत् ॥}{kriyate vyavahārārthaṃ chandaḥśabdāṃśanāmavat}}
\SaBlock{\SaNum{3-161}{१६१}{1}%
\SaPair{वस्तुधर्मतयैवार्थास्तादृग्विज्ञानकारणम् ।}{vastudharmatayaivārthās tādṛgvijñānakāraṇam}%
\SaPair{भेदेऽपि यत्र तज्ज्ञानं तांस्तथा प्रतिपद्यते ॥}{bhede 'pi yatra tajjñānaṃ tāṃs tathā pratipadyate}}
\SaBlock{\SaNum{3-162}{१६२}{1}%
\SaPair{ज्ञानान्यपि तथा भेदेऽभेदप्रत्यवमर्शने ।}{jñānāny api tathā bhede 'bhedapratyavamarśane}%
\SaPair{इत्यतत्कार्यविश्लेषस्यान्वयो नैकवस्तुनः ॥}{ity atatkāryaviśleṣasyānvayo naikavastunaḥ}}
\SaBlock{\SaNum{3-163}{१६३}{1}%
\SaPair{वस्तूनां विद्यते तस्मात्तन्निष्ठा वस्तुनि श्रुतिः ।}{vastūnāṃ vidyate tasmāt tanniṣṭhā vastuni śrutiḥ}%
\SaPair{बाह्यशक्तिव्यवच्छेदनिष्ठाभावेऽपि तच्छ्रुतिः ॥}{bāhyaśaktivyavacchedaniṣṭhābhāve 'pi tacchrutiḥ}}
\SaBlock{\SaNum{3-164}{१६४}{0}%
\SaPair{विकल्पप्रतिबिम्बेषु तन्निष्ठेषु निबध्यते ।}{vikalpapratibimbeṣu tanniṣṭheṣu nibadhyate}%
\SaPair{ततोऽन्यापोहनिष्ठत्वादुक्तान्यापोहकृच्छ्रुतिः ॥}{tato 'nyāpohaniṣṭhatvād uktānyāpohakṛc chrutiḥ}}
\bookmark[dest=sa3-165,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2412}\unichar{2411}}%
\SaBlock{\SaNum{3-165}{१६५}{1}%
\SaPair{व्यतिरेकीव यज्ज्ञाने भात्यर्थप्रतिबिम्बकम् ।}{vyatirekīva yaj jñāne bhāty arthapratibimbakam}%
\SaPair{शब्दात्तदपि नार्थात्मा भ्रान्तिः सा वासनोद्भवा ॥}{śabdāt tad api nārthātmā bhrāntiḥ sā vāsanodbhavā}}
\SaBlock{\SaNum{3-166}{१६६}{0}%
\SaPair{तस्याभिधाने श्रुतिभिरर्थे कोऽंशोऽवगम्यते ।}{tasyābhidhāne śrutibhir arthe ko 'ṃśo 'vagamyate}%
\SaPair{तस्यागतौ च संकेतक्रिया व्यर्था तदर्थिका ॥}{tasyāgatau ca saṃketakriyā vyarthā tadarthikā}}
\SaBlock{\SaNum{3-167}{१६७}{1}%
\SaPair{शब्दोऽर्थांशं कमाहेति तत्रान्यापोह उच्यते ।}{śabdo 'rthāṃśaṃ kam āheti tatrānyāpoha ucyate}%
\SaPair{आकारः स च नार्थेऽस्ति तं वदन्नर्थभाक्कथम् ॥}{ākāraḥ sa ca nārthe 'sti taṃ vadann arthabhāk katham}}
\SaBlock{\SaNum{3-168}{१६८}{1}%
\SaPair{शब्दस्यान्वयिनः कार्यमर्थेनान्वयिना स च ।}{śabdasyānvayinaḥ kāryam arthenānvayinā sa ca}%
\SaPair{अनन्वयी धियोऽभेदाद्दर्शनाभ्यासनिर्मितः ॥}{ananvayī dhiyo 'bhedād darśanābhyāsanirmitaḥ}}
\SaBlock{\SaNum{3-169}{१६९}{1}%
\SaPair{तद्रूपारोपगत्यान्यव्यावृत्ताधिगतेः पुनः ।}{tadrūpāropagatyānyavyāvṛttādhigateḥ punaḥ}%
\SaPair{शब्दार्थोऽर्थः स एवेति वचने न विरुध्यते ॥}{śabdārtho 'rthaḥ sa eveti vacane na virudhyate}}
\SaBlock{\SaNum{3-170}{१७०}{1}%
\SaPair{मिथ्यावभासिनो वैते प्रत्ययाः शब्दनिर्मिताः ।}{mithyāvabhāsino vaite pratyayāḥ śabdanirmitāḥ}%
\SaPair{अनुयान्तीममर्थांशमिति चापोहकृच्छ्रुतिः ॥}{anuyāntīmam arthāṃśam iti cāpohakṛc chrutiḥ}}
\SaBlock{\SaNum{3-171}{१७१}{1}%
\SaPair{तस्मात्संकेतकालेऽपि निर्दिष्टार्थेन संयुतः ।}{tasmāt saṃketakāle 'pi nirdiṣṭārthena saṃyutaḥ}%
\SaPair{स्वप्रतीतिफलेनान्यापोहः सम्बध्यते श्रुतौ ॥}{svapratītiphalenānyāpohaḥ sambadhyate śrutau}}
\SaBlock{\SaNum{3-172}{१७२}{1}%
\SaPair{अन्यत्रादृष्ट्यपेक्षत्वात्क्वचित्तद्दृष्ट्यपेक्षणात् ।}{anyatrādṛṣṭyapekṣatvāt kvacit taddṛṣṭyapekṣaṇāt}%
\SaPair{श्रुतौ सम्बध्यतेऽपोहो नैतद्वस्तुनि युज्यते ॥}{śrutau sambadhyate 'poho naitad vastuni yujyate}}
\SaBlock{\SaNum{3-173}{१७३}{1}%
\SaPair{तस्माज्जात्यादितद्योगा नार्थे तेषु च न श्रुतिः ।}{tasmāj jātyāditadyogā nārthe teṣu ca na śrutiḥ}%
\SaPair{संयोज्यतेऽन्यव्यावृत्तौ शब्दानामेव योजनात् ॥}{saṃyojyate 'nyavyāvṛttau śabdānām eva yojanāt}}
\bookmark[dest=sa3-174,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2413}\unichar{2410}}%
\SaBlock{\SaNum{3-174}{१७४}{1}%
\SaPair{संकेतस्मरणोपायं दृष्टसंकलनात्मकम् ।}{saṃketasmaraṇopāyaṃ dṛṣṭasaṃkalanātmakam}%
\SaPair{पूर्वापरपरामर्शशून्ये तच्चाक्षुषे कथम् ॥}{pūrvāparaparāmarśaśūnye tac cākṣuṣe katham}}
\SaBlock{\SaNum{3-175}{१७५}{1}%
\SaPair{अन्यत्र गतचित्तोऽपि चक्षुषा रूपमीक्षते ।}{anyatra gatacitto 'pi cakṣuṣā rūpam īkṣate}%
\SaPair{तत्संकेताग्रहस्तत्र स्पष्टस्तज्जा च कल्पना ॥}{tatsaṃketāgrahas tatra spaṣṭas tajjā ca kalpanā}}
\SaBlock{\SaNum{3-176}{१७६}{1}%
\SaPair{जायन्ते कल्पनास्तत्र यत्र शब्दो निवेशितः ।}{jāyante kalpanās tatra yatra śabdo niveśitaḥ}%
\SaPair{तेनेच्छातः प्रवर्तेरन्नेक्षेरन्बाह्यमक्षजाः ॥}{tenecchātaḥ pravarteran nekṣeran bāhyam akṣajāḥ}}
\SaBlock{\SaNum{3-177}{१७७}{1}%
\SaPair{रूपं रूपमितीक्षेत तद्धियं किमितीक्षते ।}{rūpaṃ rūpam itīkṣeta taddhiyaṃ kim itīkṣate}%
\SaPair{अस्ति चानुभवस्तस्याः सोऽविकल्पः कथं भवेत् ॥}{asti cānubhavas tasyāḥ so 'vikalpaḥ kathaṃ bhavet}}
\SaBlock{\SaNum{3-178}{१७८}{1}%
\SaPair{तयैवानुभवे दृष्टं न विकल्पद्वयं सकृत् ।}{tayaivānubhave dṛṣṭaṃ na vikalpadvayaṃ sakṛt}%
\SaPair{एतेन तुल्यकालान्यविज्ञानानुभवो गतः ॥}{etena tulyakālānyavijñānānubhavo gataḥ}}
\SaBlock{\SaNum{3-179}{१७९}{0}%
\SaPair{स्मृतिर्भवेदतीते च सागृहीते कथं भवेत् ।}{smṛtir bhaved atīte ca sāgṛhīte kathaṃ bhavet}%
\SaPair{स्याच्चान्यधीपरिच्छेदाभिन्नरूपा स्वबुद्धिधीः ॥}{syāc cānyadhīparicchedābhinnarūpā svabuddhidhīḥ}}
\SaBlock{\SaNum{3-180}{१८०}{1}%
\SaPair{अतीतमपदृष्टान्तमलिङ्गं चार्थवेदनम् ।}{atītam apadṛṣṭāntam aliṅgaṃ cārthavedanam}%
\SaPair{सिद्धं तत्केन तस्मिन्हि न प्रत्यक्षं न लैङ्गिकम् ॥}{siddhaṃ tat kena tasmin hi na pratyakṣaṃ na laiṅgikam}}
\SaBlock{\SaNum{3-181}{१८१}{1}%
\SaPair{तत्स्वरूपावभासिन्या बुद्ध्यानन्तरया यदि ।}{tatsvarūpāvabhāsinyā buddhyānantarayā yadi}%
\SaPair{रूपादिरिव गृह्येत न स्यात्तत्पूर्वधीग्रहः ॥}{rūpādir iva gṛhyeta na syāt tatpūrvadhīgrahaḥ}}
\SaBlock{\SaNum{3-182}{१८२}{1}%
\SaPair{सोऽविकल्पः स्वविषयो विज्ञानानुभवो यथा ।}{so 'vikalpaḥ svaviṣayo vijñānānubhavo yathā}%
\SaPair{अशक्यसमयं तद्वदन्यदप्यविकल्पकम् ॥}{aśakyasamayaṃ tadvad anyad apy avikalpakam}}
\SaBlock{\SaNum{3-183}{१८३}{1}%
\SaPair{सामान्यवाचिनः शब्दास्तदेकार्था च कल्पना ।}{sāmānyavācinaḥ śabdās tadekārthā ca kalpanā}%
\SaPair{अभावे निर्विकल्पस्य विशेषाधिगमः कथम् ॥}{abhāve nirvikalpasya viśeṣādhigamaḥ katham}}
\SaBlock{\SaNum{3-184}{१८४}{1}%
\SaPair{अस्ति चेन्निर्विकल्पं च किंचित्तत्तुल्यहेतुकम् ।}{asti cen nirvikalpaṃ ca kiṃcit tattulyahetukam}%
\SaPair{सर्वं तथैव हेतोर्हि भेदाद्भेदः फलात्मनाम् ॥}{sarvaṃ tathaiva hetor hi bhedād bhedaḥ phalātmanām}}
\bookmark[dest=sa3-185,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2414}\unichar{2411}}%
\SaBlock{\SaNum{3-185}{१८५}{1}%
\SaPair{अनपेक्षितबाह्यार्था योजना समयस्मृतेः ।}{anapekṣitabāhyārthā yojanā samayasmṛteḥ}%
\SaPair{तथानपेक्ष्य समयं वस्तुशक्त्यैव नेत्रधीः ॥}{tathānapekṣya samayaṃ vastuśaktyaiva netradhīḥ}}
\SaBlock{\SaNum{3-186}{१८६}{1}%
\SaPair{संकेतस्मरणापेक्षं रूपं यद्यक्षचेतसि ।}{saṃketasmaraṇāpekṣaṃ rūpaṃ yady akṣacetasi}%
\SaPair{अनपेक्ष्य न चेच्छक्तं स्यात्स्मृतावेव लिङ्गवत् ॥}{anapekṣya na cec chaktaṃ syāt smṛtāv eva liṅgavat}}
\SaBlock{\SaNum{3-187}{१८७}{0}%
\SaPair{तस्यास्तत्संगमोत्पत्तेरक्षधीः स्यात्स्मृतेर्न वा ।}{tasyās tatsaṃgamotpatter akṣadhīḥ syāt smṛter na vā}%
\SaPair{ततः कालान्तरेऽपि स्यात्क्वचिद्व्याक्षेपसम्भवात् ॥}{tataḥ kālāntare 'pi syāt kvacid vyākṣepasambhavāt}}
\SaBlock{\SaNum{3-188}{१८८}{1}%
\SaPair{क्रमेणोभयहेतुश्चेत्प्रागेव स्यादभेदतः ।}{krameṇobhayahetuś cet prāg eva syād abhedataḥ}%
\SaPair{अन्योऽक्षबुद्धिहेतुश्चेत्स्मृतिस्तत्राप्यनर्थिका ॥}{anyo 'kṣabuddhihetuś cet smṛtis tatrāpy anarthikā}}
\SaBlock{\SaNum{3-189}{१८९}{0}%
\SaPair{यथा समितसिद्ध्यर्थमिष्यते समयस्मृतिः ।}{yathā samitasiddhyartham iṣyate samayasmṛtiḥ}%
\SaPair{भेदश्चासमितो ग्राह्यः स्मृतिस्तत्र किमर्थिका ॥}{bhedaś cāsamito grāhyaḥ smṛtis tatra kimarthikā}}
\SaBlock{\SaNum{3-190}{१९०}{1}%
\SaPair{सामान्यमात्रग्रहणे भेदापेक्षा न युज्यते ।}{sāmānyamātragrahaṇe bhedāpekṣā na yujyate}%
\SaPair{तस्माच्चक्षुश्च रूपं च प्रतीत्योदेति नेत्रधीः ॥}{tasmāc cakṣuś ca rūpaṃ ca pratītyodeti netradhīḥ}}
\SaBlock{\SaNum{3-191}{१९१}{1}%
\SaPair{साक्षाच्चेज्ज्ञानजनने समर्थो विषयोऽक्षवत् ।}{sākṣāc cej jñānajanane samartho viṣayo 'kṣavat}%
\SaPair{अथ कस्माद्द्वयाधीनजन्म तत्तेन नोच्यते ॥}{atha kasmād dvayādhīnajanma tat tena nocyate}}
\SaBlock{\SaNum{3-192}{१९२}{1}%
\SaPair{समीक्ष्य गमकत्वं हि व्यपदेशो नियुज्यते ।}{samīkṣya gamakatvaṃ hi vyapadeśo niyujyate}%
\SaPair{तच्चाक्षव्यपदेशेऽस्ति तद्धर्मश्च नियोज्यताम् ॥}{tac cākṣavyapadeśe 'sti taddharmaś ca niyojyatām}}
\SaBlock{\SaNum{3-193}{१९३}{1}%
\SaPair{ततो लिङ्गस्वभावोऽत्र व्यपदेशे नियोज्यताम् ।}{tato liṅgasvabhāvo 'tra vyapadeśe niyojyatām}%
\SaPair{निवर्तते व्यापकस्य स्वभावस्य निवृत्तितः ॥}{nivartate vyāpakasya svabhāvasya nivṛttitaḥ}}
\bookmark[dest=sa3-194,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2415}\unichar{2410}}%
\SaBlock{\SaNum{3-194}{१९४}{1}%
\SaPair{संचितः समुदायः स सामान्यं तत्र चाक्षधीः ।}{saṃcitaḥ samudāyaḥ sa sāmānyaṃ tatra cākṣadhīḥ}%
\SaPair{सामान्यबुद्धिश्चावश्यं विकल्पेनानुबध्यते ॥}{sāmānyabuddhiś cāvaśyaṃ vikalpenānubadhyate}}
\SaBlock{\SaNum{3-195}{१९५}{1}%
\SaPair{अर्थान्तराभिसम्बन्धाज्जायन्ते येऽणवोऽपरे ।}{arthāntarābhisambandhāj jāyante ye 'ṇavo 'pare}%
\SaPair{उक्तास्ते संचितास्ते हि निमित्तं ज्ञानजन्मनः ॥}{uktās te saṃcitās te hi nimittaṃ jñānajanmanaḥ}}
\SaBlock{\SaNum{3-196}{१९६}{0}%
\SaPair{अणूनां स विशेषश्च नान्तरेणापरानणून् ।}{aṇūnāṃ sa viśeṣaś ca nāntareṇāparān aṇūn}%
\SaPair{तदेकानियमाज्ज्ञानमुक्तं सामान्यगोचरम् ॥}{tad ekāniyamāj jñānam uktaṃ sāmānyagocaram}}
\SaBlock{\SaNum{3-197}{१९७}{1}%
\SaPair{अथैकायतनत्वेऽपि नानेकं गृह्यते सकृत् ।}{athaikāyatanatve 'pi nānekaṃ gṛhyate sakṛt}%
\SaPair{सकृद्ग्रहावभासः किं वियुक्तेषु तिलादिषु ॥}{sakṛdgrahāvabhāsaḥ kiṃ viyukteṣu tilādiṣu}}
\SaBlock{\SaNum{3-198}{१९८}{1}%
\SaPair{प्रत्युक्तं लाघवं चात्र तेष्वेव क्रमपातिषु ।}{pratyuktaṃ lāghavaṃ cātra teṣv eva kramapātiṣu}%
\SaPair{किं नाक्रमग्रहस्तुल्यकालाः सर्वाश्च बुद्धयः ॥}{kiṃ nākramagrahas tulyakālāḥ sarvāś ca buddhayaḥ}}
\SaBlock{\SaNum{3-199}{१९९}{0}%
\SaPair{काश्चित्तास्वक्रमाभासाः क्रमवत्योऽपराश्च किम् ।}{kāścit tāsv akramābhāsāḥ kramavatyo 'parāś ca kim}%
\SaPair{सर्वार्थग्रहणे तस्मादक्रमोऽयं प्रसज्यते ॥}{sarvārthagrahaṇe tasmād akramo 'yaṃ prasajyate}}
\SaBlock{\SaNum{3-200}{२००}{1}%
\SaPair{नैकं चित्रपतंगादि रूपं वा दृश्यते कथम् ।}{naikaṃ citrapataṃgādi rūpaṃ vā dṛśyate katham}%
\SaPair{चित्रं तदेकमिति चेदिदं चित्रतरं ततः ॥}{citraṃ tad ekam iti ced idaṃ citrataraṃ tataḥ}}
\SaBlock{\SaNum{3-201}{२०१}{1}%
\SaPair{नैकस्वभावं चित्रं हि मणिरूपं यथैव तत् ।}{naikasvabhāvaṃ citraṃ hi maṇirūpaṃ yathaiva tat}%
\SaPair{नीलादिप्रतिभासश्च तुल्यश्चित्रपटादिषु ॥}{nīlādipratibhāsaś ca tulyaś citrapaṭādiṣu}}
\SaBlock{\SaNum{3-202}{२०२}{0}%
\SaPair{तत्रावयवरूपं चेत्केवलं दृश्यते तथा ।}{tatrāvayavarūpaṃ cet kevalaṃ dṛśyate tathā}%
\SaPair{नीलादीनि निरस्यान्यच्चित्रं चित्रं यदीक्षसे ॥}{nīlādīni nirasyānyac citraṃ citraṃ yad īkṣase}}
\SaBlock{\SaNum{3-203}{२०३}{1}%
\SaPair{तुल्यार्थाकारकालत्वेनोपलक्षितयोर्धियोः ।}{tulyārthākārakālatvenopalakṣitayor dhiyoḥ}%
\SaPair{नानार्था क्रमवत्येका किमेकार्थाक्रमापरा ॥}{nānārthā kramavaty ekā kim ekārthākramāparā}}
\SaBlock{\SaNum{3-204}{२०४}{0}%
\SaPair{वैश्वरूप्याद्धियामेव भावानां विश्वरूपता ।}{vaiśvarūpyād dhiyām eva bhāvānāṃ viśvarūpatā}%
\SaPair{तच्चेदनङ्गं केनेयं सिद्धा भेदव्यवस्थितिः ॥}{tac ced anaṅgaṃ keneyaṃ siddhā bhedavyavasthitiḥ}}
\SaBlock{\SaNum{3-205}{२०५}{1}%
\SaPair{विजातीनामनारम्भान्नालेख्यादौ विचित्रधीः ।}{vijātīnām anārambhān nālekhyādau vicitradhīḥ}%
\SaPair{अरूपत्वान्न संयोगश्चित्रो भक्तेश्च नाश्रयः ॥}{arūpatvān na saṃyogaś citro bhakteś ca nāśrayaḥ}}
\SaBlock{\SaNum{3-206}{२०६}{1}%
\SaPair{प्रत्येकमविचित्रत्वाद्गृहीतेषु क्रमेण च ।}{pratyekam avicitratvād gṛhīteṣu krameṇa ca}%
\SaPair{न चित्रधीसंकलनमनेकस्यैकयाग्रहात् ॥}{na citradhīsaṃkalanam anekasyaikayāgrahāt}}
\SaBlock{\SaNum{3-207}{२०७}{1}%
\SaPair{नानार्थैका भवेत्तस्मात्सिद्धातोऽप्यविकल्पिका ।}{nānārthaikā bhavet tasmāt siddhāto 'py avikalpikā}%
\SaPair{विकल्पयन्नप्येकार्थं यतोऽन्यदपि पश्यति ॥}{vikalpayann apy ekārthaṃ yato 'nyad api paśyati}}
\bookmark[dest=sa3-208,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2406}\unichar{2414}}%
\SaBlock{\SaNum{3-208}{२०८}{1}%
\SaPair{चित्रावभासेष्वर्थेषु यद्येकत्वं न युज्यते ।}{citrāvabhāseṣv artheṣu yady ekatvaṃ na yujyate}%
\SaPair{सैव तावत्कथं बुद्धिरेका चित्रावभासिनी ॥}{saiva tāvat kathaṃ buddhir ekā citrāvabhāsinī}}
\SaBlock{\SaNum{3-209}{२०९}{1}%
\SaPair{इदं वस्तुबलायातं यद्वदन्ति विपश्चितः ।}{idaṃ vastubalāyātaṃ yad vadanti vipaścitaḥ}%
\SaPair{यथा यथार्थाश्चिन्त्यन्ते विशीर्यन्ते तथा तथा ॥}{yathā yathārthāś cintyante viśīryante tathā tathā}}
\SaBlock{\SaNum{3-210}{२१०}{1}%
\SaPair{किं स्यात्सा चित्रतैकस्यां न स्यात्तस्यां मतावपि ।}{kiṃ syāt sā citrataikasyāṃ na syāt tasyāṃ matāv api}%
\SaPair{यदीदं स्वयमर्थानां रोचते तत्र के वयम् ॥}{yadīdaṃ svayam arthānāṃ rocate tatra ke vayam}}
\SaBlock{\SaNum{3-211}{२११}{1}%
\SaPair{तस्मान्नार्थेषु न ज्ञाने स्थूलाभासस्तदात्मनः ।}{tasmān nārtheṣu na jñāne sthūlābhāsas tadātmanaḥ}%
\SaPair{एकत्र प्रतिषिद्धत्वाद्बहुष्वपि न सम्भवः ॥}{ekatra pratiṣiddhatvād bahuṣv api na sambhavaḥ}}
\SaBlock{\SaNum{3-212}{२१२}{1}%
\SaPair{परिच्छेदोऽन्तरन्योऽयं भागो बहिरिव स्थितः ।}{paricchedo 'ntar anyo 'yaṃ bhāgo bahir iva sthitaḥ}%
\SaPair{ज्ञानस्याभेदिनो भेदप्रतिभासो ह्युपप्लवः ॥}{jñānasyābhedino bhedapratibhāso hy upaplavaḥ}}
\SaBlock{\SaNum{3-213}{२१३}{1}%
\SaPair{तत्रैकस्याप्यभावेन द्वयमप्यवहीयते ।}{tatraikasyāpy abhāvena dvayam apy avahīyate}%
\SaPair{तस्मात्तदेव तस्यापि तत्त्वं या द्वयशून्यता ॥}{tasmāt tad eva tasyāpi tattvaṃ yā dvayaśūnyatā}}
\SaBlock{\SaNum{3-214}{२१४}{0}%
\SaPair{तद्भेदाश्रयिणी चेयं भावानां भेदसंस्थितिः ।}{tadbhedāśrayiṇī ceyaṃ bhāvānāṃ bhedasaṃsthitiḥ}%
\SaPair{तदुपप्लवभावे च तेषां भेदोऽप्युपप्लवः ॥}{tadupaplavabhāve ca teṣāṃ bhedo 'py upaplavaḥ}}
\SaBlock{\SaNum{3-215}{२१५}{1}%
\SaPair{न ग्राह्यग्राहकाकारबाह्यमस्ति च लक्षणम् ।}{na grāhyagrāhakākārabāhyam asti ca lakṣaṇam}%
\SaPair{अतो लक्षणशून्यत्वान्निःस्वभावाः प्रकाशिताः ॥}{ato lakṣaṇaśūnyatvān niḥsvabhāvāḥ prakāśitāḥ}}
\SaBlock{\SaNum{3-216}{२१६}{1}%
\SaPair{व्यापारोपाधिकं सर्वं स्कन्धादीनां विशेषतः ।}{vyāpāropādhikaṃ sarvaṃ skandhādīnāṃ viśeṣataḥ}%
\SaPair{लक्षणं स च तत्त्वं न तेनाप्येते विलक्षणाः ॥}{lakṣaṇaṃ sa ca tattvaṃ na tenāpy ete vilakṣaṇāḥ}}
\SaBlock{\SaNum{3-217}{२१७}{1}%
\SaPair{यथास्वंप्रत्ययापेक्षादविद्योपप्लुतात्मनाम् ।}{yathāsvaṃpratyayāpekṣād avidyopaplutātmanām}%
\SaPair{विज्ञप्तिर्वितथाकारा जायते तिमिरादिवत् ॥}{vijñaptir vitathākārā jāyate timirādivat}}
\SaBlock{\SaNum{3-218}{२१८}{1}%
\SaPair{असंविदिततत्त्वा च सा सर्वापरदर्शनैः ।}{asaṃviditatattvā ca sā sarvāparadarśanaiḥ}%
\SaPair{असम्भवाद्विना तेषां ग्राह्यग्राहकविप्लवैः ॥}{asambhavād vinā teṣāṃ grāhyagrāhakaviplavaiḥ}}
\SaBlock{\SaNum{3-219}{२१९}{1}%
\SaPair{तदुपेक्षिततत्त्वार्थैः कृत्वा गजनिमीलनम् ।}{tad upekṣitatattvārthaiḥ kṛtvā gajanimīlanam}%
\SaPair{केवलं लोकबुद्ध्यैव बाह्यचिन्ता प्रतन्यते ॥}{kevalaṃ lokabuddhyaiva bāhyacintā pratanyate}}
\bookmark[dest=sa3-220,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2408}\unichar{2406}}%
\SaBlock{\SaNum{3-220}{२२०}{1}%
\SaPair{नीलादिश्चित्रविज्ञाने ज्ञानोपाधिरनन्यभाक् ।}{nīlādiś citravijñāne jñānopādhir ananyabhāk}%
\SaPair{अशक्यदर्शनस्तं हि पतत्यर्थे विवेचयन् ॥}{aśakyadarśanas taṃ hi pataty arthe vivecayan}}
\SaBlock{\SaNum{3-221}{२२१}{1}%
\SaPair{यद्यथा भासते ज्ञानं तत्तथैव प्रकाशते ।}{yad yathā bhāsate jñānaṃ tat tathaiva prakāśate}%
\SaPair{इति नामैकभावः स्याच्चित्राकारस्य चेतसि ॥}{iti nāmaikabhāvaḥ syāc citrākārasya cetasi}}
\SaBlock{\SaNum{3-222}{२२२}{1}%
\SaPair{पटादिरूपस्यैकत्वे तथा स्यादविवेकिता ।}{paṭādirūpasyaikatve tathā syād avivekitā}%
\SaPair{विवेकीनि निरस्यान्यदविवेकि च नेक्षते ॥}{vivekīni nirasyānyad aviveki ca nekṣate}}
\SaBlock{\SaNum{3-223}{२२३}{1}%
\SaPair{को वा विरोधो बहवः संजातातिशयाः सकृत् ।}{ko vā virodho bahavaḥ saṃjātātiśayāḥ sakṛt}%
\SaPair{भवेयुः कारणं बुद्धेर्यदि नामेन्द्रियादिवत् ॥}{bhaveyuḥ kāraṇaṃ buddher yadi nāmendriyādivat}}
\SaBlock{\SaNum{3-224}{२२४}{1}%
\SaPair{हेतुभावादृते नान्या ग्राह्यता नाम काचन ।}{hetubhāvād ṛte nānyā grāhyatā nāma kācana}%
\SaPair{तत्र बुद्धिर्यदाकारा तस्यास्तद्ग्राह्यमुच्यते ॥}{tatra buddhir yadākārā tasyās tad grāhyam ucyate}}
\SaBlock{\SaNum{3-225}{२२५}{0}%
\SaPair{कथं वावयवी ग्राह्यः सकृत्स्वावयवैः सह ।}{kathaṃ vāvayavī grāhyaḥ sakṛt svāvayavaiḥ saha}%
\SaPair{न हि गोप्रत्ययो दृष्टः सास्नादीनामदर्शने ॥}{na hi gopratyayo dṛṣṭaḥ sāsnādīnām adarśane}}
\SaBlock{\SaNum{3-226}{२२६}{1}%
\SaPair{गुणप्रधानाधिगमः सहाप्यभिमतो यदि ।}{guṇapradhānādhigamaḥ sahāpy abhimato yadi}%
\SaPair{सम्पूर्णाङ्गो न गृह्येत सकृन्नापि गुणादिमान् ॥}{sampūrṇāṅgo na gṛhyeta sakṛn nāpi guṇādimān}}
\SaBlock{\SaNum{3-227}{२२७}{1}%
\SaPair{विवक्षापरतन्त्रत्वाद्विशेषणविशेष्ययोः ।}{vivakṣāparatantratvād viśeṣaṇaviśeṣyayoḥ}%
\SaPair{यदङ्गभावेनोपात्तं तत्तेनैव हि गृह्यते ॥}{yad aṅgabhāvenopāttaṃ tat tenaiva hi gṛhyate}}
\SaBlock{\SaNum{3-228}{२२८}{1}%
\SaPair{स्वतो वस्त्वन्तराभेदाद्गुणादेर्भेदकस्य च ।}{svato vastvantarābhedād guṇāder bhedakasya ca}%
\SaPair{अग्रहादेकबुद्धिः स्यात्पश्यतोऽपि परापरम् ॥}{agrahād ekabuddhiḥ syāt paśyato 'pi parāparam}}
\SaBlock{\SaNum{3-229}{२२९}{1}%
\SaPair{गुणादिभेदग्रहणान्नानात्वप्रतिपद्यदि ।}{guṇādibhedagrahaṇān nānātvapratipad yadi}%
\SaPair{अस्तु नाम तथाप्येषां भवेत्सम्बन्धिसंकरः ॥}{astu nāma tathāpy eṣāṃ bhavet sambandhisaṃkaraḥ}}
\SaBlock{\SaNum{3-230}{२३०}{1}%
\SaPair{शब्दादीनामनेकत्वात्सिद्धोऽनेकग्रहः सकृत् ।}{śabdādīnām anekatvāt siddho 'nekagrahaḥ sakṛt}%
\SaPair{संनिवेशग्रहायोगादग्रहे संनिवेशिनाम् ॥}{saṃniveśagrahāyogād agrahe saṃniveśinām}}
\bookmark[dest=sa3-231,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2409}\unichar{2407}}%
\SaBlock{\SaNum{3-231}{२३१}{1}%
\SaPair{सर्वतो विनिवृत्तस्य विनिवृत्तिर्यतो यतः ।}{sarvato vinivṛttasya vinivṛttir yato yataḥ}%
\SaPair{तद्भेदोन्नीतभेदा सा धर्मिणोऽनेकरूपता ॥}{tadbhedonnītabhedā sā dharmiṇo 'nekarūpatā}}
\SaBlock{\SaNum{3-232}{२३२}{1}%
\SaPair{ते कल्पिता रूपभेदा निर्विकल्पस्य चेतसः ।}{te kalpitā rūpabhedā nirvikalpasya cetasaḥ}%
\SaPair{न विचित्रस्य चित्राभाः कादाचित्कस्य गोचरः ॥}{na vicitrasya citrābhāḥ kādācitkasya gocaraḥ}}
\SaBlock{\SaNum{3-233}{२३३}{1}%
\SaPair{यद्यप्यस्ति सितत्वादिर्यादृगिन्द्रियगोचरः ।}{yady apy asti sitatvādir yādṛg indriyagocaraḥ}%
\SaPair{न सोऽभिधीयते शब्दैर्ज्ञानयो रूपभेदतः ॥}{na so 'bhidhīyate śabdair jñānayo rūpabhedataḥ}}
\SaBlock{\SaNum{3-234}{२३४}{1}%
\SaPair{एकार्थत्वेऽपि बुद्धीनां नानाश्रयतया स चेत् ।}{ekārthatve 'pi buddhīnāṃ nānāśrayatayā sa cet}%
\SaPair{श्रोत्रादिचित्तानीदानीं भिन्नार्थानीति तत्कुतः ॥}{śrotrādicittānīdānīṃ bhinnārthānīti tat kutaḥ}}
\SaBlock{\SaNum{3-235}{२३५}{1}%
\SaPair{जातो नामाश्रयोऽन्योऽन्यश्चेतसां तस्य वस्तुनः ।}{jāto nāmāśrayo 'nyo 'nyaś cetasāṃ tasya vastunaḥ}%
\SaPair{एकस्यैव कुतो रूपं भिन्नाकारावभासि तत् ॥}{ekasyaiva kuto rūpaṃ bhinnākārāvabhāsi tat}}
\SaBlock{\SaNum{3-236}{२३६}{1}%
\SaPair{वृत्तेर्दृश्यापरामर्शेनाभिधानविकल्पयोः ।}{vṛtter dṛśyāparāmarśenābhidhānavikalpayoḥ}%
\SaPair{दर्शनात्प्रत्यभिज्ञानं गवादीनां निवारितम् ॥}{darśanāt pratyabhijñānaṃ gavādīnāṃ nivāritam}}
\SaBlock{\SaNum{3-237}{२३७}{0}%
\SaPair{अन्वयाच्चानुमानं यदभिधानविकल्पयोः ।}{anvayāc cānumānaṃ yad abhidhānavikalpayoḥ}%
\SaPair{दृश्ये गवादौ जात्यादेस्तदप्येतेन दूषितम् ॥}{dṛśye gavādau jātyādes tad apy etena dūṣitam}}
\SaBlock{\SaNum{3-238}{२३८}{0}%
\SaPair{दर्शनान्येव भिन्नान्यप्येकां कुर्वन्ति कल्पनाम् ।}{darśanāny eva bhinnāny apy ekāṃ kurvanti kalpanām}%
\SaPair{प्रत्यभिज्ञानसंख्यातां स्वभावेनेति वर्णितम् ॥}{pratyabhijñānasaṃkhyātāṃ svabhāveneti varṇitam}}
\bookmark[dest=sa3-239,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2409}\unichar{2415}}%
\SaBlock{\SaNum{3-239}{२३९}{1}%
\SaPair{पूर्वानुभूतग्रहणे मानसस्याप्रमाणता ।}{pūrvānubhūtagrahaṇe mānasasyāpramāṇatā}%
\SaPair{अदृष्टग्रहणेऽन्धादेरपि स्यादर्थदर्शनम् ॥}{adṛṣṭagrahaṇe 'ndhāder api syād arthadarśanam}}
\SaBlock{\SaNum{3-240}{२४०}{1}%
\SaPair{क्षणिकत्वादतीतस्य दर्शनस्य न सम्भवः ।}{kṣaṇikatvād atītasya darśanasya na sambhavaḥ}%
\SaPair{वाच्यमक्षणिकत्वे स्याल्लक्षणं सविशेषणम् ॥}{vācyam akṣaṇikatve syāl lakṣaṇaṃ saviśeṣaṇam}}
\SaBlock{\SaNum{3-241}{२४१}{1}%
\SaPair{निष्पादितक्रिये कंचिद्विशेषमसमादधत् ।}{niṣpāditakriye kaṃcid viśeṣam asamādadhat}%
\SaPair{कर्मण्यैन्द्रियमन्यद्वा साधनं किमितीष्यते ॥}{karmaṇy aindriyam anyad vā sādhanaṃ kim itīṣyate}}
\SaBlock{\SaNum{3-242}{२४२}{1}%
\SaPair{सकृद्भावश्च सर्वासां धियां तद्भावजन्मनाम् ।}{sakṛd bhāvaś ca sarvāsāṃ dhiyāṃ tadbhāvajanmanām}%
\SaPair{अन्यैरकार्यभेदस्य तदपेक्षाविरोधतः ॥}{anyair akāryabhedasya tadapekṣāvirodhataḥ}}
\SaBlock{\SaNum{3-243}{२४३}{1}%
\SaPair{तस्मादिन्द्रियविज्ञानानन्तरप्रत्ययोद्भवम् ।}{tasmād indriyavijñānānantarapratyayodbhavam}%
\SaPair{मनोऽन्यमेव गृह्णाति विषयं नान्धदृक्ततः ॥}{mano 'nyam eva gṛhṇāti viṣayaṃ nāndhadṛk tataḥ}}
\SaBlock{\SaNum{3-244}{२४४}{1}%
\SaPair{स्वार्थान्वयार्थापेक्षैव हेतुरिन्द्रियजा मतिः ।}{svārthānvayārthāpekṣaiva hetur indriyajā matiḥ}%
\SaPair{ततोऽन्यग्रहणेऽप्यस्य नियतग्राह्यता मता ॥}{tato 'nyagrahaṇe 'py asya niyatagrāhyatā matā}}
\SaBlock{\SaNum{3-245}{२४५}{1}%
\SaPair{तदतुल्यक्रियाकालः कथं स्वज्ञानकालिकः ।}{tadatulyakriyākālaḥ kathaṃ svajñānakālikaḥ}%
\SaPair{सहकारी भवेदर्थ इति चेदक्षचेतसः ॥}{sahakārī bhaved artha iti ced akṣacetasaḥ}}
\SaBlock{\SaNum{3-246}{२४६}{1}%
\SaPair{असतः प्रागसामर्थ्यात्पश्चाच्चानुपयोगतः ।}{asataḥ prāg asāmarthyāt paścāc cānupayogataḥ}%
\SaPair{प्राग्भावः सर्वहेतूनां नातोऽर्थः स्वधिया सह ॥}{prāgbhāvaḥ sarvahetūnāṃ nāto 'rthaḥ svadhiyā saha}}
\SaBlock{\SaNum{3-247}{२४७}{1}%
\SaPair{भिन्नकालं कथं ग्राह्यमिति चेद्ग्राह्यतां विदुः ।}{bhinnakālaṃ kathaṃ grāhyam iti ced grāhyatāṃ viduḥ}%
\SaPair{हेतुत्वमेव युक्तिज्ञा ज्ञानाकारार्पणक्षमम् ॥}{hetutvam eva yuktijñā jñānākārārpaṇakṣamam}}
\SaBlock{\SaNum{3-248}{२४८}{1}%
\SaPair{कार्यं ह्यनेकहेतुत्वेऽप्यनुकुर्वदुदेति यत् ।}{kāryaṃ hy anekahetutve 'py anukurvad udeti yat}%
\SaPair{तत्तेनार्पिततद्रूपं गृहीतमिति चोच्यते ॥}{tat tenārpitatadrūpaṃ gṛhītam iti cocyate}}
\bookmark[dest=sa3-249,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2410}\unichar{2415}}%
\SaBlock{\SaNum{3-249}{२४९}{1}%
\SaPair{अशक्यसमयो ह्यात्मा सुखादीनामनन्यभाक् ।}{aśakyasamayo hy ātmā sukhādīnām ananyabhāk}%
\SaPair{तेषामतः स्वसंवित्तिर्नाभिजल्पानुषङ्गिणी ॥}{teṣām ataḥ svasaṃvittir nābhijalpānuṣaṅgiṇī}}
\SaBlock{\SaNum{3-250}{२५०}{1}%
\SaPair{अवेदकाः परस्यापि ते स्वरूपं कथं विदुः ।}{avedakāḥ parasyāpi te svarūpaṃ kathaṃ viduḥ}%
\SaPair{एकार्थाश्रयिणा वेद्या विज्ञानेनेति केचन ॥}{ekārthāśrayiṇā vedyā vijñāneneti kecana}}
\SaBlock{\SaNum{3-251}{२५१}{1}%
\SaPair{तदतद्रूपिणो भावास्तदतद्रूपहेतुजाः ।}{tadatadrūpiṇo bhāvās tadatadrūpahetujāḥ}%
\SaPair{तत्सुखादि किमज्ञानं विज्ञानाभिन्नहेतुजम् ॥}{tat sukhādi kim ajñānaṃ vijñānābhinnahetujam}}
\SaBlock{\SaNum{3-252}{२५२}{1}%
\SaPair{सार्थे सतीन्द्रिये योग्ये यथास्वमपि चेतसि ।}{sārthe satīndriye yogye yathāsvam api cetasi}%
\SaPair{दृष्टं जन्म सुखादीनां तत्तुल्यं मनसामपि ॥}{dṛṣṭaṃ janma sukhādīnāṃ tat tulyaṃ manasām api}}
\SaBlock{\SaNum{3-253}{२५३}{1}%
\SaPair{असत्सु सत्सु चैतेषु न जन्माजन्म वा क्वचित् ।}{asatsu satsu caiteṣu na janmājanma vā kvacit}%
\SaPair{दृष्टं सुखादेर्बुद्धेर्वा तत्ततो नान्यतश्च ते ॥}{dṛṣṭaṃ sukhāder buddher vā tat tato nānyataś ca te}}
\SaBlock{\SaNum{3-254}{२५४}{1}%
\SaPair{सुखदुःखादिभेदश्च तेषामेव विशेषतः ।}{sukhaduḥkhādibhedaś ca teṣām eva viśeṣataḥ}%
\SaPair{तस्या एव यथा बुद्धेर्मान्द्यपाटवसंशयाः ॥}{tasyā eva yathā buddher māndyapāṭavasaṃśayāḥ}}
\SaBlock{\SaNum{3-255}{२५५}{1}%
\SaPair{यस्यार्थस्य निपातेन ते जाता धीसुखादयः ।}{yasyārthasya nipātena te jātā dhīsukhādayaḥ}%
\SaPair{तं मुक्त्वा प्रतिपद्येत सुखादीनेव सा कथम् ॥}{taṃ muktvā pratipadyeta sukhādīn eva sā katham}}
\SaBlock{\SaNum{3-256}{२५६}{1}%
\SaPair{अविच्छिन्ना न भासेत तत्संवित्तिः क्रमग्रहे ।}{avicchinnā na bhāseta tatsaṃvittiḥ kramagrahe}%
\SaPair{तल्लाघवाच्चेत्तत्तुल्यमित्यसंवेदनं न किम् ॥}{tallāghavāc cet tat tulyam ity asaṃvedanaṃ na kim}}
\SaBlock{\SaNum{3-257}{२५७}{1}%
\SaPair{न चैकया द्वयज्ञानं नियमादक्षचेतसः ।}{na caikayā dvayajñānaṃ niyamād akṣacetasaḥ}%
\SaPair{सुखाद्यभावेऽप्यर्थाच्च जातेस्तच्छक्त्यसिद्धितः ॥}{sukhādyabhāve 'py arthāc ca jātes tacchaktyasiddhitaḥ}}
\SaBlock{\SaNum{3-258}{२५८}{1}%
\SaPair{पृथक्पृथक्च सामर्थ्ये द्वयोर्नीलादिवत्सुखम् ।}{pṛthak pṛthak ca sāmarthye dvayor nīlādivat sukham}%
\SaPair{गृह्येत केवलं तस्य तद्धेत्वर्थमगृह्णतः ॥}{gṛhyeta kevalaṃ tasya taddhetvartham agṛhṇataḥ}}
\SaBlock{\SaNum{3-259}{२५९}{1}%
\SaPair{न हि संवेदनं युक्तमर्थेनैव सह ग्रहे ।}{na hi saṃvedanaṃ yuktam arthenaiva saha grahe}%
\SaPair{किं सामर्थ्यं सुखादीनां नेष्टा धीर्यत्तदुद्भवा ॥}{kiṃ sāmarthyaṃ sukhādīnāṃ neṣṭā dhīr yat tadudbhavā}}
\SaBlock{\SaNum{3-260}{२६०}{1}%
\SaPair{विनार्थेन सुखादीनां वेदने चक्षुरादिभिः ।}{vinārthena sukhādīnāṃ vedane cakṣurādibhiḥ}%
\SaPair{रूपादिः स्त्र्यादिभेदोऽक्ष्णा न गृह्येत कदाचन ॥}{rūpādiḥ stryādibhedo 'kṣṇā na gṛhyeta kadācana}}
\SaBlock{\SaNum{3-261}{२६१}{1}%
\SaPair{न हि सत्यन्तरङ्गेऽर्थे शक्ते धीर्बाह्यदर्शनी ।}{na hi saty antaraṅge 'rthe śakte dhīr bāhyadarśanī}%
\SaPair{अर्थग्रहे सुखादीनां तज्जानां स्यादवेदनम् ॥}{arthagrahe sukhādīnāṃ tajjānāṃ syād avedanam}}
\SaBlock{\SaNum{3-262}{२६२}{0}%
\SaPair{धियोर्युगपदुत्पत्तौ तत्तद्विषयसम्भवात् ।}{dhiyor yugapadutpattau tattadviṣayasambhavāt}%
\SaPair{सुखदुःखविदौ स्यातां सकृदर्थस्य सम्भवे ॥}{sukhaduḥkhavidau syātāṃ sakṛd arthasya sambhave}}
\SaBlock{\SaNum{3-263}{२६३}{1}%
\SaPair{सत्यान्तरेऽप्युपादाने ज्ञाने दुःखादिसम्भवः ।}{saty āntare 'py upādāne jñāne duḥkhādisambhavaḥ}%
\SaPair{नोपादानं विरुद्धस्य तच्चैकमिति चेन्मतम् ॥}{nopādānaṃ viruddhasya tac caikam iti cen matam}}
\SaBlock{\SaNum{3-264}{२६४}{1}%
\SaPair{अविज्ञानस्य विज्ञानं केनोपादानकारणम् ।}{avijñānasya vijñānaṃ kenopādānakāraṇam}%
\SaPair{आधिपत्यं तु कुर्वीत तद्विरुद्धेऽपि दृश्यते ॥}{ādhipatyaṃ tu kurvīta tad viruddhe 'pi dṛśyate}}
\SaBlock{\SaNum{3-265}{२६५}{1}%
\SaPair{अक्ष्णोर्यथैक आलोको नक्तंचरतदन्ययोः ।}{akṣṇor yathaika āloko naktaṃcaratadanyayoḥ}%
\SaPair{रूपदर्शनवैगुण्यावैगुण्ये कुरुते सकृत् ॥}{rūpadarśanavaiguṇyāvaiguṇye kurute sakṛt}}
\SaBlock{\SaNum{3-266}{२६६}{1}%
\SaPair{तस्मात्सुखादयोऽर्थानां स्वसंक्रान्तावभासिनाम् ।}{tasmāt sukhādayo 'rthānāṃ svasaṃkrāntāvabhāsinām}%
\SaPair{वेदकाः स्वात्मनश्चैषामर्थेभ्यो जन्म केवलम् ॥}{vedakāḥ svātmanaś caiṣām arthebhyo janma kevalam}}
\SaBlock{\SaNum{3-267}{२६७}{0}%
\SaPair{अर्थात्मा स्वात्मभूतो हि तेषां तैरनुभूयते ।}{arthātmā svātmabhūto hi teṣāṃ tair anubhūyate}%
\SaPair{तेनार्थानुभवख्यातिरालम्बस्तु तदाभता ॥}{tenārthānubhavakhyātir ālambas tu tadābhatā}}
\bookmark[dest=sa3-268,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2412}\unichar{2414}}%
\SaBlock{\SaNum{3-268}{२६८}{1}%
\SaPair{कश्चिद्बहिः स्थितानेव सुखादीनप्रचेतनान् ।}{kaścid bahiḥ sthitān eva sukhādīn apracetanān}%
\SaPair{ग्राह्यानाह न तस्यापि सकृद्युक्तो द्वयग्रहः ॥}{grāhyān āha na tasyāpi sakṛd yukto dvayagrahaḥ}}
\SaBlock{\SaNum{3-269}{२६९}{0}%
\SaPair{सुखाद्यभिन्नरूपत्वान्नीलादेश्चेत्सकृद्ग्रहः ।}{sukhādyabhinnarūpatvān nīlādeś cet sakṛd grahaḥ}%
\SaPair{भिन्नावभासिनोर्ग्राह्यं चेतसोस्तदभेदि किम् ॥}{bhinnāvabhāsinor grāhyaṃ cetasos tad abhedi kim}}
\SaBlock{\SaNum{3-270}{२७०}{1}%
\SaPair{तस्याविशेषे बाह्यस्य भावनातारतम्यतः ।}{tasyāviśeṣe bāhyasya bhāvanātāratamyataḥ}%
\SaPair{तारतम्यं च बुद्धौ स्यान्न प्रीतिपरितापयोः ॥}{tāratamyaṃ ca buddhau syān na prītiparitāpayoḥ}}
\SaBlock{\SaNum{3-271}{२७१}{0}%
\SaPair{सुखाद्यात्मतया बुद्धेरपि यद्यविरोधिता ।}{sukhādyātmatayā buddher api yady avirodhitā}%
\SaPair{स इदानीं कथं बाह्यः सुखाद्यात्मेति गम्यते ॥}{sa idānīṃ kathaṃ bāhyaḥ sukhādyātmeti gamyate}}
\SaBlock{\SaNum{3-272}{२७२}{1}%
\SaPair{अग्राह्यग्राहकत्वाच्चेद्भिन्नजातीययोः पुमान् ।}{agrāhyagrāhakatvāc ced bhinnajātīyayoḥ pumān}%
\SaPair{अग्राहकः स्यात्सर्वस्य ततो हीयेत भोक्तृता ॥}{agrāhakaḥ syāt sarvasya tato hīyeta bhoktṛtā}}
\SaBlock{\SaNum{3-273}{२७३}{1}%
\SaPair{कार्यकारणतानेन प्रत्युक्ताऽकार्यकारणे ।}{kāryakāraṇatānena pratyuktā 'kāryakāraṇe}%
\SaPair{ग्राह्यग्राहकताभावाद्भावेऽन्यत्रापि सा भवेत् ॥}{grāhyagrāhakatābhāvād bhāve 'nyatrāpi sā bhavet}}
\SaBlock{\SaNum{3-274}{२७४}{1}%
\SaPair{तस्मात्त आन्तरा एव संवेद्यत्वाच्च चेतनाः ।}{tasmāt ta āntarā eva saṃvedyatvāc ca cetanāḥ}%
\SaPair{संवेदनं न यद्रूपं न हि तत्तस्य वेदनम् ॥}{saṃvedanaṃ na yadrūpaṃ na hi tat tasya vedanam}}
\SaBlock{\SaNum{3-275}{२७५}{1}%
\SaPair{अतत्स्वभावोऽनुभवो बौद्धांस्तान्सन्नवैति चेत् ।}{atatsvabhāvo 'nubhavo bauddhāṃs tān sann avaiti cet}%
\SaPair{मुक्त्वाध्यक्षस्मृताकारां संवित्तिं बुद्धिरत्र का ॥}{muktvādhyakṣasmṛtākārāṃ saṃvittiṃ buddhir atra kā}}
\SaBlock{\SaNum{3-276}{२७६}{0}%
\SaPair{तांस्तानर्थानुपादाय सुखदुःखादिवेदनम् ।}{tāṃs tān arthān upādāya sukhaduḥkhādivedanam}%
\SaPair{एकमाविर्भवद्दृष्टं न दृष्टं त्वन्यदन्तरा ॥}{ekam āvirbhavad dṛṣṭaṃ na dṛṣṭaṃ tv anyad antarā}}
\SaBlock{\SaNum{3-277}{२७७}{0}%
\SaPair{संसर्गादविभागश्चेदयोगोलकवह्निवत् ।}{saṃsargād avibhāgaś ced ayogolakavahnivat}%
\SaPair{भेदाभेदव्यवस्थैवमुच्छिन्ना सर्ववस्तुषु ॥}{bhedābhedavyavasthaivam ucchinnā sarvavastuṣu}}
\SaBlock{\SaNum{3-278}{२७८}{1}%
\SaPair{अभिन्नवेदनस्यैक्ये यन्नैवं तद्विभेदवत् ।}{abhinnavedanasyaikye yan naivaṃ tad vibhedavat}%
\SaPair{सिध्येदसाधनत्वेऽस्य न सिद्धं भेदसाधनम् ॥}{sidhyed asādhanatve 'sya na siddhaṃ bhedasādhanam}}
\SaBlock{\SaNum{3-279}{२७९}{1}%
\SaPair{भिन्नाभः सितदुःखादिरभिन्नो बुद्धिवेदने ।}{bhinnābhaḥ sitaduḥkhādir abhinno buddhivedane}%
\SaPair{अभिन्नाभे विभिन्ने चेद्भेदाभेदौ किमाश्रयौ ॥}{abhinnābhe vibhinne ced bhedābhedau kimāśrayau}}
\SaBlock{\SaNum{3-280}{२८०}{1}%
\SaPair{तिरस्कृतानां पटुनाप्येकदा भेददर्शनात् ।}{tiraskṛtānāṃ paṭunāpy ekadā bhedadarśanāt}%
\SaPair{प्रवाहे वित्तिभेदानां सिद्धा भेदव्यवस्थितिः ॥}{pravāhe vittibhedānāṃ siddhā bhedavyavasthitiḥ}}
\bookmark[dest=sa3-281,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2414}\unichar{2407}}%
\SaBlock{\SaNum{3-281}{२८१}{1}%
\SaPair{प्रागुक्तं योगिनां ज्ञानं तेषां तद्भावनामयम् ।}{prāg uktaṃ yogināṃ jñānaṃ teṣāṃ tad bhāvanāmayam}%
\SaPair{विधूतकल्पनाजालं स्पष्टमेवावभासते ॥}{vidhūtakalpanājālaṃ spaṣṭam evāvabhāsate}}
\SaBlock{\SaNum{3-282}{२८२}{1}%
\SaPair{कामशोकभयोन्मादचौरस्वप्नाद्युपप्लुताः ।}{kāmaśokabhayonmādacaurasvapnādyupaplutāḥ}%
\SaPair{अभूतानपि पश्यन्ति पुरतोऽवस्थितानिव ॥}{abhūtān api paśyanti purato 'vasthitān iva}}
\SaBlock{\SaNum{3-283}{२८३}{1}%
\SaPair{न विकल्पानुबद्धस्य स्पष्टार्थप्रतिभासिता ।}{na vikalpānubaddhasya spaṣṭārthapratibhāsitā}%
\SaPair{स्वप्नेऽपि स्मर्यते स्मार्तं न च तत्तादृगर्थवत् ॥}{svapne 'pi smaryate smārtaṃ na ca tat tādṛg arthavat}}
\SaBlock{\SaNum{3-284}{२८४}{1}%
\SaPair{अशुभापृथिवीकृत्स्नाद्यभूतमपि वर्ण्यते ।}{aśubhāpṛthivīkṛtsnādy abhūtam api varṇyate}%
\SaPair{स्पष्टाभं निर्विकल्पं च भावनाबलनिर्मितम् ॥}{spaṣṭābhaṃ nirvikalpaṃ ca bhāvanābalanirmitam}}
\SaBlock{\SaNum{3-285}{२८५}{1}%
\SaPair{तस्माद्भूतमभूतं वा यद्यदेवातिभाव्यते ।}{tasmād bhūtam abhūtaṃ vā yad yad evātibhāvyate}%
\SaPair{भावनापरिनिष्पत्तौ तत्स्फुटाकल्पधीफलम् ॥}{bhāvanāpariniṣpattau tat sphuṭākalpadhīphalam}}
\SaBlock{\SaNum{3-286}{२८६}{1}%
\SaPair{तत्र प्रमाणं संवादि यत्प्राङ्निर्णीतवस्तुवत् ।}{tatra pramāṇaṃ saṃvādi yat prāṅ nirṇītavastuvat}%
\SaPair{तद्भावनाजं प्रत्यक्षमिष्टं शेषा उपप्लवाः ॥}{tad bhāvanājaṃ pratyakṣam iṣṭaṃ śeṣā upaplavāḥ}}
\SaBlock{\SaNum{3-287}{२८७}{1}%
\SaPair{शब्दार्थग्राहि यद्यत्र तज्ज्ञानं तत्र कल्पना ।}{śabdārthagrāhi yad yatra taj jñānaṃ tatra kalpanā}%
\SaPair{स्वरूपं च न शब्दार्थस्तत्राध्यक्षमतोऽखिलम् ॥}{svarūpaṃ ca na śabdārthas tatrādhyakṣam ato 'khilam}}
\bookmark[dest=sa3-288,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2414}\unichar{2414}}%
\SaBlock{\SaNum{3-288}{२८८}{1}%
\SaPair{त्रिविधं कल्पनाज्ञानमाश्रयोपप्लवोद्भवम् ।}{trividhaṃ kalpanājñānam āśrayopaplavodbhavam}%
\SaPair{अविकल्पकमेकं च प्रत्यक्षाभं चतुर्विधम् ॥}{avikalpakam ekaṃ ca pratyakṣābhaṃ caturvidham}}
\SaBlock{\SaNum{3-289}{२८९}{1}%
\SaPair{अनक्षजत्वसिद्ध्यर्थमुक्ते द्वे भ्रान्तिदर्शनात् ।}{anakṣajatvasiddhyartham ukte dve bhrāntidarśanāt}%
\SaPair{सिद्धानुमादिवचनं साधनायैव पूर्वयोः ॥}{siddhānumādivacanaṃ sādhanāyaiva pūrvayoḥ}}
\SaBlock{\SaNum{3-290}{२९०}{1}%
\SaPair{संकेतसंश्रयान्यार्थसमारोपविकल्पने ।}{saṃketasaṃśrayānyārthasamāropavikalpane}%
\SaPair{प्रत्यक्षासन्नवृत्तित्वात्कदाचिद्भ्रान्तिकारणम् ॥}{pratyakṣāsannavṛttitvāt kadācid bhrāntikāraṇam}}
\SaBlock{\SaNum{3-291}{२९१}{1}%
\SaPair{यथैवेयं परोक्षार्थकल्पना स्मरणादिका ।}{yathaiveyaṃ parokṣārthakalpanā smaraṇādikā}%
\SaPair{समयापेक्षिणी नार्थं प्रत्यक्षं प्रत्यवस्यति ॥}{samayāpekṣiṇī nārthaṃ pratyakṣaṃ pratyavasyati}}
\SaBlock{\SaNum{3-292}{२९२}{1}%
\SaPair{तथानुभूतस्मरणमन्तरेण घटादिषु ।}{tathānubhūtasmaraṇam antareṇa ghaṭādiṣu}%
\SaPair{न प्रत्ययोऽनुयंस्तच्च प्रत्यक्षात्परिहीयते ॥}{na pratyayo 'nuyaṃs tac ca pratyakṣāt parihīyate}}
\SaBlock{\SaNum{3-293}{२९३}{1}%
\SaPair{अपवादश्चतुर्थोऽत्र तेनोक्तमुपघातजम् ।}{apavādaś caturtho 'tra tenoktam upaghātajam}%
\SaPair{केवलं तत्र तिमिरमुपघातोपलक्षणम् ॥}{kevalaṃ tatra timiram upaghātopalakṣaṇam}}
\SaBlock{\SaNum{3-294}{२९४}{1}%
\SaPair{मानसं तदपीत्येके तेषां ग्रन्थो विरुध्यते ।}{mānasaṃ tad apīty eke teṣāṃ grantho virudhyate}%
\SaPair{नीलद्विचन्द्रादिधियां हेतुरक्षाण्यपीत्ययम् ॥}{nīladvicandrādidhiyāṃ hetur akṣāṇy apīty ayam}}
\SaBlock{\SaNum{3-295}{२९५}{1}%
\SaPair{पारंपर्येण हेतुश्चेदिन्द्रियज्ञानगोचरे ।}{pāraṃparyeṇa hetuś ced indriyajñānagocare}%
\SaPair{विचार्यमाणे प्रस्तावो मानसस्येह कीदृशः ॥}{vicāryamāṇe prastāvo mānasasyeha kīdṛśaḥ}}
\SaBlock{\SaNum{3-296}{२९६}{1}%
\SaPair{किं वैन्द्रियं यदक्षाणां भावाभावानुरोधि चेत् ।}{kiṃ vaindriyaṃ yad akṣāṇāṃ bhāvābhāvānurodhi cet}%
\SaPair{तत्तुल्यं विक्रियावच्चेत्सैवेयं किं निषिध्यते ॥}{tat tulyaṃ vikriyāvac cet saiveyaṃ kiṃ niṣidhyate}}
\SaBlock{\SaNum{3-297}{२९७}{1}%
\SaPair{सर्पादिभ्रान्तिवच्चास्याः स्यादक्षविकृतावपि ।}{sarpādibhrāntivac cāsyāḥ syād akṣavikṛtāv api}%
\SaPair{निवृत्तिर्न निवर्तेत निवृत्तेऽप्यक्षविप्लवे ॥}{nivṛttir na nivarteta nivṛtte 'py akṣaviplave}}
\SaBlock{\SaNum{3-298}{२९८}{1}%
\SaPair{कदाचिदन्यसन्ताने तथैवार्प्येत वाचकैः ।}{kadācid anyasantāne tathaivārpyeta vācakaiḥ}%
\SaPair{दृष्टस्मृतिमपेक्षेत न भासेत परिस्फुटम् ॥}{dṛṣṭasmṛtim apekṣeta na bhāseta parisphuṭam}}
\SaBlock{\SaNum{3-299}{२९९}{1}%
\SaPair{सुप्तस्य जाग्रतो वापि यैव धीः स्फुटभासिनी ।}{suptasya jāgrato vāpi yaiva dhīḥ sphuṭabhāsinī}%
\SaPair{सा निर्विकल्पोभयथाप्यन्यथैव विकल्पिका ॥}{sā nirvikalpobhayathāpy anyathaiva vikalpikā}}
\SaBlock{\SaNum{3-300}{३००}{1}%
\SaPair{तस्मात्तस्याविकल्पेऽपि प्रामाण्यं प्रतिषिध्यते ।}{tasmāt tasyāvikalpe 'pi prāmāṇyaṃ pratiṣidhyate}%
\SaPair{विसंवादात्तदर्थं च प्रत्यक्षाभं द्विधोदितम् ॥}{visaṃvādāt tadarthaṃ ca pratyakṣābhaṃ dvidhoditam}}
\bookmark[dest=sa3-301,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2406}\unichar{2407}}%
\SaBlock{\SaNum{3-301}{३०१}{1}%
\SaPair{क्रियासाधनमित्येव सर्वं सर्वस्य कर्मणः ।}{kriyāsādhanam ity eva sarvaṃ sarvasya karmaṇaḥ}%
\SaPair{साधनं न हि तत्तस्याः साधनं या क्रिया यतः ॥}{sādhanaṃ na hi tat tasyāḥ sādhanaṃ yā kriyā yataḥ}}
\SaBlock{\SaNum{3-302}{३०२}{1}%
\SaPair{तत्रानुभवमात्रेण ज्ञानस्य सदृशात्मनः ।}{tatrānubhavamātreṇa jñānasya sadṛśātmanaḥ}%
\SaPair{भाव्यं तेनात्मना येन प्रतिकर्म विभज्यते ॥}{bhāvyaṃ tenātmanā yena pratikarma vibhajyate}}
\SaBlock{\SaNum{3-303}{३०३}{1}%
\SaPair{अनात्मभूतो भेदोऽस्य विद्यमानोऽपि हेतुषु ।}{anātmabhūto bhedo 'sya vidyamāno 'pi hetuṣu}%
\SaPair{भिन्ने कर्मण्यभिन्नस्य न भेदेन नियामकः ॥}{bhinne karmaṇy abhinnasya na bhedena niyāmakaḥ}}
\SaBlock{\SaNum{3-304}{३०४}{1}%
\SaPair{तस्माद्यतोऽस्यात्मभेदादस्याधिगतिरित्ययम् ।}{tasmād yato 'syātmabhedād asyādhigatir ity ayam}%
\SaPair{क्रियायाः कर्मनियमः सिद्धा सा तत्प्रसाधना ॥}{kriyāyāḥ karmaniyamaḥ siddhā sā tatprasādhanā}}
\SaBlock{\SaNum{3-305}{३०५}{1}%
\SaPair{अर्थेन घटयत्येनां न हि मुक्त्वार्थरूपताम् ।}{arthena ghaṭayaty enāṃ na hi muktvārtharūpatām}%
\SaPair{अन्यः स्वभेदाज्ज्ञानस्य भेदकोऽपि कथंचन ॥}{anyaḥ svabhedāj jñānasya bhedako 'pi kathaṃcana}}
\SaBlock{\SaNum{3-306}{३०६}{1}%
\SaPair{तस्मात्प्रमेयाधिगतेः साधनं मेयरूपता ।}{tasmāt prameyādhigateḥ sādhanaṃ meyarūpatā}%
\SaPair{साधनेऽन्यत्र तत्कर्मसम्बन्धो न प्रसिध्यति ॥}{sādhane 'nyatra tatkarmasambandho na prasidhyati}}
\SaBlock{\SaNum{3-307}{३०७}{1}%
\SaPair{सा च तस्यात्मभूतैव तेन नार्थान्तरं फलम् ।}{sā ca tasyātmabhūtaiva tena nārthāntaraṃ phalam}%
\SaPair{दधानं तच्च तामात्मन्यर्थाधिगमनात्मना ॥}{dadhānaṃ tac ca tām ātmany arthādhigamanātmanā}}
\SaBlock{\SaNum{3-308}{३०८}{1}%
\SaPair{सव्यापारमिवाभाति व्यापारेण स्वकर्मणि ।}{savyāpāram ivābhāti vyāpāreṇa svakarmaṇi}%
\SaPair{तद्वशात्तद्व्यवस्थानादकारकमपि स्वयम् ॥}{tadvaśāt tadvyavasthānād akārakam api svayam}}
\SaBlock{\SaNum{3-309}{३०९}{1}%
\SaPair{यथा फलस्य हेतूनां सदृशात्मतयोद्भवात् ।}{yathā phalasya hetūnāṃ sadṛśātmatayodbhavāt}%
\SaPair{हेतुरूपग्रहो लोकेऽक्रियावत्त्वेऽपि कथ्यते ॥}{heturūpagraho loke 'kriyāvattve 'pi kathyate}}
\bookmark[dest=sa3-310,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2407}\unichar{2406}}%
\SaBlock{\SaNum{3-310}{३१०}{1}%
\SaPair{आलोचनाक्षसम्बन्धविशेषणधियामतः ।}{ālocanākṣasambandhaviśeṣaṇadhiyām ataḥ}%
\SaPair{नेष्टं प्रामाण्यमेतेषां व्यवधानात्क्रियां प्रति ॥}{neṣṭaṃ prāmāṇyam eteṣāṃ vyavadhānāt kriyāṃ prati}}
\SaBlock{\SaNum{3-311}{३११}{1}%
\SaPair{सर्वेषामुपयोगेऽपि कारकाणां क्रियां प्रति ।}{sarveṣām upayoge 'pi kārakāṇāṃ kriyāṃ prati}%
\SaPair{यदन्त्यं भेदकं तस्यास्तत्साधकतमं मतम् ॥}{yad antyaṃ bhedakaṃ tasyās tat sādhakatamaṃ matam}}
\SaBlock{\SaNum{3-312}{३१२}{1}%
\SaPair{सर्वसामान्यहेतुत्वादक्षाणामस्ति नेदृशम् ।}{sarvasāmānyahetutvād akṣāṇām asti nedṛśam}%
\SaPair{तद्भेदेऽपि ह्यतद्रूपस्यास्येदमिति तत्कुतः ॥}{tadbhede 'pi hy atadrūpasyāsyedam iti tat kutaḥ}}
\SaBlock{\SaNum{3-313}{३१३}{1}%
\SaPair{एतेन शेषं व्याख्यातं विशेषणधियां पुनः ।}{etena śeṣaṃ vyākhyātaṃ viśeṣaṇadhiyāṃ punaḥ}%
\SaPair{अताद्रूप्ये न भेदोऽपि तद्वदन्यधियोऽपि वा ॥}{atādrūpye na bhedo 'pi tadvad anyadhiyo 'pi vā}}
\SaBlock{\SaNum{3-314}{३१४}{1}%
\SaPair{नेष्टो विषयभेदोऽपि क्रियासाधनयोर्द्वयोः ।}{neṣṭo viṣayabhedo 'pi kriyāsādhanayor dvayoḥ}%
\SaPair{एकार्थत्वे द्वयं व्यर्थं न च स्यात्क्रमभाविता ॥}{ekārthatve dvayaṃ vyarthaṃ na ca syāt kramabhāvitā}}
\SaBlock{\SaNum{3-315}{३१५}{1}%
\SaPair{साध्यसाधनताभावः सकृद्भावे धियोऽंशयोः ।}{sādhyasādhanatābhāvaḥ sakṛdbhāve dhiyo 'ṃśayoḥ}%
\SaPair{तद्व्यवस्थाश्रयत्वेन साध्यसाधनसंस्थितिः ॥}{tadvyavasthāśrayatvena sādhyasādhanasaṃsthitiḥ}}
\SaBlock{\SaNum{3-316}{३१६}{1}%
\SaPair{सर्वात्मनापि सम्बद्धं कैश्चिदेवावगम्यते ।}{sarvātmanāpi sambaddhaṃ kaiścid evāvagamyate}%
\SaPair{धर्मैः स नियमो न स्यात्सम्बन्धस्याविशेषतः ॥}{dharmaiḥ sa niyamo na syāt sambandhasyāviśeṣataḥ}}
\SaBlock{\SaNum{3-317}{३१७}{1}%
\SaPair{तदभेदेऽपि भेदोऽयं यस्मात्तस्य प्रमाणता ।}{tad abhede 'pi bhedo 'yaṃ yasmāt tasya pramāṇatā}%
\SaPair{संस्काराच्चेदताद्रूप्ये न तस्याप्यव्यवस्थितेः ॥}{saṃskārāc ced atādrūpye na tasyāpy avyavasthiteḥ}}
\SaBlock{\SaNum{3-318}{३१८}{1}%
\SaPair{क्रियाकरणयोरैक्यविरोध इति चेदसत् ।}{kriyākaraṇayor aikyavirodha iti ced asat}%
\SaPair{धर्मभेदाभ्युपगमाद्वस्त्वभिन्नमितीष्यते ॥}{dharmabhedābhyupagamād vastv abhinnam itīṣyate}}
\SaBlock{\SaNum{3-319}{३१९}{1}%
\SaPair{एवंप्रकारा सर्वैव क्रियाकारकसंस्थितिः ।}{evaṃprakārā sarvaiva kriyākārakasaṃsthitiḥ}%
\SaPair{भावेषु भिन्नाभिमतेष्वप्यारोपेण वृत्तितः ॥}{bhāveṣu bhinnābhimateṣv apy āropeṇa vṛttitaḥ}}
\bookmark[dest=sa3-320,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2408}\unichar{2406}}%
\SaBlock{\SaNum{3-320}{३२०}{1}%
\SaPair{कार्थसंविद्यदेवेदं प्रत्यक्षं प्रतिवेदनम् ।}{kārthasaṃvid yad evedaṃ pratyakṣaṃ prativedanam}%
\SaPair{तदर्थवेदनं केन ताद्रूप्याद्व्यभिचारि तत् ॥}{tad arthavedanaṃ kena tādrūpyād vyabhicāri tat}}
\SaBlock{\SaNum{3-321}{३२१}{1}%
\SaPair{अथ सोऽनुभवः क्वास्य तदेवेदं विचार्यते ।}{atha so 'nubhavaḥ kvāsya tad evedaṃ vicāryate}%
\SaPair{सरूपयन्ति तत्केन स्थूलाभासं च तेऽणवः ॥}{sarūpayanti tat kena sthūlābhāsaṃ ca te 'ṇavaḥ}}
\SaBlock{\SaNum{3-322}{३२२}{1}%
\SaPair{तन्नार्थरूपता तस्य सत्यां वा व्यभिचारिणी ।}{tan nārtharūpatā tasya satyāṃ vā vyabhicāriṇī}%
\SaPair{तत्संवेदनभावस्य न समर्था प्रसाधने ॥}{tatsaṃvedanabhāvasya na samarthā prasādhane}}
\SaBlock{\SaNum{3-323}{३२३}{1}%
\SaPair{तत्सारूप्यतदुत्पत्ती यदि संवेद्यलक्षणम् ।}{tatsārūpyatadutpattī yadi saṃvedyalakṣaṇam}%
\SaPair{संवेद्यं स्यात्समानार्थं विज्ञानं समनन्तरम् ॥}{saṃvedyaṃ syāt samānārthaṃ vijñānaṃ samanantaram}}
\SaBlock{\SaNum{3-324}{३२४}{1}%
\SaPair{इदं दृष्टं श्रुतं वेदमिति यत्रावसायधीः ।}{idaṃ dṛṣṭaṃ śrutaṃ vedam iti yatrāvasāyadhīḥ}%
\SaPair{स तस्यानुभवः सैव प्रत्यासत्तिर्विचार्यते ॥}{sa tasyānubhavaḥ saiva pratyāsattir vicāryate}}
\SaBlock{\SaNum{3-325}{३२५}{1}%
\SaPair{दृश्यदर्शनयोर्येन तस्य तद्दर्शनं मतम् ।}{dṛśyadarśanayor yena tasya tad darśanaṃ matam}%
\SaPair{तयोः सम्बन्धमाश्रित्य द्रष्टुरेष विनिश्चयः ॥}{tayoḥ sambandham āśritya draṣṭur eṣa viniścayaḥ}}
\bookmark[dest=sa3-326,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2408}\unichar{2412}}%
\SaBlock{\SaNum{3-326}{३२६}{1}%
\SaPair{आत्मा स तस्यानुभवः स च नान्यस्य कस्यचित् ।}{ātmā sa tasyānubhavaḥ sa ca nānyasya kasyacit}%
\SaPair{प्रत्यक्षप्रतिवेद्यत्वमपि तस्य तदात्मता ॥}{pratyakṣaprativedyatvam api tasya tadātmatā}}
\SaBlock{\SaNum{3-327}{३२७}{1}%
\SaPair{नान्योऽनुभाव्यस्तेनास्ति तस्य नानुभवोऽपरः ।}{nānyo 'nubhāvyas tenāsti tasya nānubhavo 'paraḥ}%
\SaPair{तस्यापि तुल्यचोद्यत्वात्तत्स्वयं तत्प्रकाशते ॥}{tasyāpi tulyacodyatvāt tat svayaṃ tat prakāśate}}
\SaBlock{\SaNum{3-328}{३२८}{1}%
\SaPair{नीलादिरूपस्तस्यासौ स्वभावोऽनुभवश्च सः ।}{nīlādirūpas tasyāsau svabhāvo 'nubhavaś ca saḥ}%
\SaPair{नीलाद्यनुभवः ख्यातः स्वरूपानुभवोऽपि सन् ॥}{nīlādyanubhavaḥ khyātaḥ svarūpānubhavo 'pi san}}
\SaBlock{\SaNum{3-329}{३२९}{1}%
\SaPair{प्रकाशमानस्तादात्म्यात्स्वरूपस्य प्रकाशकः ।}{prakāśamānas tādātmyāt svarūpasya prakāśakaḥ}%
\SaPair{यथा प्रकाशोऽभिमतस्तथा धीरात्मवेदिनी ॥}{yathā prakāśo 'bhimatas tathā dhīr ātmavedinī}}
\SaBlock{\SaNum{3-330}{३३०}{1}%
\SaPair{तस्याश्चार्थान्तरे वेद्ये दुर्घटौ वेद्यवेदकौ ।}{tasyāś cārthāntare vedye durghaṭau vedyavedakau}%
\SaPair{अवेद्यवेदकाकारा यथा भ्रान्तैर्निरीक्ष्यते ॥}{avedyavedakākārā yathā bhrāntair nirīkṣyate}}
\SaBlock{\SaNum{3-331}{३३१}{1}%
\SaPair{विभक्तलक्षणग्राह्यग्राहकाकारविप्लवा ।}{vibhaktalakṣaṇagrāhyagrāhakākāraviplavā}%
\SaPair{तथा कृतव्यवस्थेयं केशादिज्ञानभेदवत् ॥}{tathā kṛtavyavastheyaṃ keśādijñānabhedavat}}
\SaBlock{\SaNum{3-332}{३३२}{1}%
\SaPair{यदा तदा न संचोद्यग्राह्यग्राहकलक्षणा ।}{yadā tadā na saṃcodyagrāhyagrāhakalakṣaṇā}%
\SaPair{तदान्यसंविदोऽभावात्स्वसंवित्फलमिष्यते ॥}{tadānyasaṃvido 'bhāvāt svasaṃvit phalam iṣyate}}
\bookmark[dest=sa3-333,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2409}\unichar{2409}}%
\SaBlock{\SaNum{3-333}{३३३}{1}%
\SaPair{यदि बाह्योऽनुभूयेत को दोषो नैव कश्चन ।}{yadi bāhyo 'nubhūyeta ko doṣo naiva kaścana}%
\SaPair{इदमेव किमुक्तं स्यात्स बाह्योऽर्थोऽनुभूयते ॥}{idam eva kim uktaṃ syāt sa bāhyo 'rtho 'nubhūyate}}
\SaBlock{\SaNum{3-334}{३३४}{1}%
\SaPair{यदि बुद्धिस्तदाकारा सास्त्याकारनिवेशिनी ।}{yadi buddhis tadākārā sāsty ākāraniveśinī}%
\SaPair{सा बाह्यादन्यतो वेति विचारमिदमर्हति ॥}{sā bāhyād anyato veti vicāram idam arhati}}
\SaBlock{\SaNum{3-335}{३३५}{1}%
\SaPair{दर्शनोपाधिरहितस्याग्रहात्तद्ग्रहे ग्रहात् ।}{darśanopādhirahitasyāgrahāt tadgrahe grahāt}%
\SaPair{दर्शनं नीलनिर्भासं नार्थो बाह्योऽस्ति केवलः ॥}{darśanaṃ nīlanirbhāsaṃ nārtho bāhyo 'sti kevalaḥ}}
\SaBlock{\SaNum{3-336}{३३६}{1}%
\SaPair{कस्यचित्किंचिदेवान्तर्वासनायाः प्रबोधकम् ।}{kasyacit kiṃcid evāntarvāsanāyāḥ prabodhakam}%
\SaPair{ततो धियां विनियमो न बाह्यार्थव्यपेक्षया ॥}{tato dhiyāṃ viniyamo na bāhyārthavyapekṣayā}}
\SaBlock{\SaNum{3-337}{३३७}{1}%
\SaPair{तस्माद्द्विरूपमस्त्येकं यदेवमनुभूयते ।}{tasmād dvirūpam asty ekaṃ yad evam anubhūyate}%
\SaPair{स्मर्यते चोभयाकारस्यास्य संवेदनं फलम् ॥}{smaryate cobhayākārasyāsya saṃvedanaṃ phalam}}
\SaBlock{\SaNum{3-338}{३३८}{1}%
\SaPair{यदाऽनिष्पन्नतद्भाव इष्टोऽनिष्टोऽपि वा परः ।}{yadā 'niṣpannatadbhāva iṣṭo 'niṣṭo 'pi vā paraḥ}%
\SaPair{विज्ञप्तिहेतुर्विषयस्तस्याश्चानुभवस्तथा ॥}{vijñaptihetur viṣayas tasyāś cānubhavas tathā}}
\SaBlock{\SaNum{3-339}{३३९}{1}%
\SaPair{यदा सविषयं ज्ञानं ज्ञानांशेऽर्थव्यवस्थितेः ।}{yadā saviṣayaṃ jñānaṃ jñānāṃśe 'rthavyavasthiteḥ}%
\SaPair{तदा य आत्मानुभवः स एवार्थविनिश्चयः ॥}{tadā ya ātmānubhavaḥ sa evārthaviniścayaḥ}}
\SaBlock{\SaNum{3-340}{३४०}{1}%
\SaPair{यदीष्टाकार आत्मास्या अन्यथा वानुभूयते ।}{yadīṣṭākāra ātmāsyā anyathā vānubhūyate}%
\SaPair{इष्टोऽनिष्टोऽपि वा तेन भवत्यर्थः प्रवेदितः ॥}{iṣṭo 'niṣṭo 'pi vā tena bhavaty arthaḥ praveditaḥ}}
\SaBlock{\SaNum{3-341}{३४१}{1}%
\SaPair{विद्यमानेऽपि बाह्येऽर्थे यथानुभवमेव सः ।}{vidyamāne 'pi bāhye 'rthe yathānubhavam eva saḥ}%
\SaPair{निश्चितात्मा स्वरूपेण नानेकात्मत्वदोषतः ॥}{niścitātmā svarūpeṇa nānekātmatvadoṣataḥ}}
\bookmark[dest=sa3-P1,level=2]{\unichar{2346}\unichar{2381}\unichar{2352}\unichar{2332}\unichar{2381}\unichar{2334}\unichar{2366}\unichar{2325}\unichar{2352}\unichar{2327}\unichar{2369}\unichar{2346}\unichar{2381}\unichar{2340}\unichar{2307} \unichar{2407}}%
\Additional{प्रज्ञाकरगुप्तस्य श्लोकः}
\SaBlock{\SaNum{3-P1}{प्र१}{1}%
\SaPair{यदि बाह्यं न विद्येत कस्य संवेदनं भवेत् ।}{yadi bāhyaṃ na vidyeta kasya saṃvedanaṃ bhavet}%
\SaPair{यद्यगत्या स्वरूपस्य बाह्यस्यैव न किं मतम् ॥}{yady agatyā svarūpasya bāhyasyaiva na kiṃ matam}}
\vskip 6pt
\bookmark[dest=sa3-342,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2410}\unichar{2408}}%
\SaBlock{\SaNum{3-342}{३४२}{1}%
\SaPair{अभ्युपायेऽपि भेदेन न स्यादनुभवो द्वयोः ।}{abhyupāye 'pi bhedena na syād anubhavo dvayoḥ}%
\SaPair{अदृष्टावरणात्स्याच्चेन्न नामार्थवशा गतिः ॥}{adṛṣṭāvaraṇāt syāc cen na nāmārthavaśā gatiḥ}}
\SaBlock{\SaNum{3-343}{३४३}{1}%
\SaPair{तमनेकात्मकं भावमेकात्मत्वेन दर्शयत् ।}{tam anekātmakaṃ bhāvam ekātmatvena darśayat}%
\SaPair{तददृष्टं कथं नाम भवेदर्थस्य दर्शकम् ॥}{tad adṛṣṭaṃ kathaṃ nāma bhaved arthasya darśakam}}
\SaBlock{\SaNum{3-344}{३४४}{1}%
\SaPair{इष्टानिष्टावभासिन्यः कल्पना नाक्षधीर्यदि ।}{iṣṭāniṣṭāvabhāsinyaḥ kalpanā nākṣadhīr yadi}%
\SaPair{अरिष्टादावसन्धानं दृष्टं तत्रापि चेतसाम् ॥}{ariṣṭādāv asandhānaṃ dṛṣṭaṃ tatrāpi cetasām}}
\bookmark[dest=sa3-345,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2410}\unichar{2411}}%
\SaBlock{\SaNum{3-345}{३४५}{1}%
\SaPair{तस्मात्प्रमेये बाह्येऽपि युक्तं स्वानुभवः फलम् ।}{tasmāt prameye bāhye 'pi yuktaṃ svānubhavaḥ phalam}%
\SaPair{यतः स्वभावोऽस्य यथा तथैवार्थविनिश्चयः ॥}{yataḥ svabhāvo 'sya yathā tathaivārthaviniścayaḥ}}
\SaBlock{\SaNum{3-346}{३४६}{1}%
\SaPair{तदार्थाभासतैवास्य प्रमाणं न तु सन्नपि ।}{tadārthābhāsataivāsya pramāṇaṃ na tu sann api}%
\SaPair{ग्राहकात्माऽपरार्थत्वाद्बाह्येष्वर्थेष्वपेक्ष्यते ॥}{grāhakātmā 'parārthatvād bāhyeṣv artheṣv apekṣyate}}
\SaBlock{\SaNum{3-347}{३४७}{1}%
\SaPair{यस्माद्यथा निविष्टोऽसावर्थात्मा प्रत्यये तथा ।}{yasmād yathā niviṣṭo 'sāv arthātmā pratyaye tathā}%
\SaPair{निश्चीयते निविष्टोऽसावेवमित्यात्मसंविदः ॥}{niścīyate niviṣṭo 'sāv evam ity ātmasaṃvidaḥ}}
\SaBlock{\SaNum{3-348}{३४८}{1}%
\SaPair{इत्यर्थसंवित्सैवेष्टा यतोऽर्थात्मा न दृश्यते ।}{ity arthasaṃvit saiveṣṭā yato 'rthātmā na dṛśyate}%
\SaPair{तस्या बुद्धिनिवेश्यार्थः साधनं तस्य सा क्रिया ॥}{tasyā buddhiniveśyārthaḥ sādhanaṃ tasya sā kriyā}}
\SaBlock{\SaNum{3-349}{३४९}{1}%
\SaPair{यथा निविशते सोऽर्थो यतः सा प्रथते तथा ।}{yathā niviśate so 'rtho yataḥ sā prathate tathā}%
\SaPair{अर्थस्थितेस्तदात्मत्वात्स्वविदप्यर्थविन्मता ॥}{arthasthites tadātmatvāt svavid apy arthavin matā}}
\SaBlock{\SaNum{3-350}{३५०}{1}%
\SaPair{तस्माद्विषयभेदोऽपि न स्वसंवेदनं फलम् ।}{tasmād viṣayabhedo 'pi na svasaṃvedanaṃ phalam}%
\SaPair{उक्तं स्वभावचिन्तायां तादात्म्यादर्थसंविदः ॥}{uktaṃ svabhāvacintāyāṃ tādātmyād arthasaṃvidaḥ}}
\SaBlock{\SaNum{3-351}{३५१}{1}%
\SaPair{तथावभासमानस्य तादृशोऽन्यादृशोऽपि वा ।}{tathāvabhāsamānasya tādṛśo 'nyādṛśo 'pi vā}%
\SaPair{ज्ञानस्य हेतुरर्थोऽपीत्यर्थस्येष्टा प्रमेयता ॥}{jñānasya hetur artho 'pīty arthasyeṣṭā prameyatā}}
\SaBlock{\SaNum{3-352}{३५२}{1}%
\SaPair{यथा कथंचित्तस्यार्थरूपं मुक्त्वावभासिनः ।}{yathā kathaṃcit tasyārtharūpaṃ muktvāvabhāsinaḥ}%
\SaPair{अर्थग्रहः कथं सत्यं न जानेऽहमपीदृशम् ॥}{arthagrahaḥ kathaṃ satyaṃ na jāne 'ham apīdṛśam}}
\bookmark[dest=sa3-353,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2411}\unichar{2409}}%
\SaBlock{\SaNum{3-353}{३५३}{1}%
\SaPair{अविभागोऽपि बुद्ध्यात्मा विपर्यासितदर्शनैः ।}{avibhāgo 'pi buddhyātmā viparyāsitadarśanaiḥ}%
\SaPair{ग्राह्यग्राहकसंवित्तिभेदवानिव लक्ष्यते ॥}{grāhyagrāhakasaṃvittibhedavān iva lakṣyate}}
\SaBlock{\SaNum{3-354}{३५४}{1}%
\SaPair{मन्त्राद्युपप्लुताक्षाणां यथा मृच्छकलादयः ।}{mantrādyupaplutākṣāṇāṃ yathā mṛcchakalādayaḥ}%
\SaPair{अन्यथैवावभासन्ते तद्रूपरहिता अपि ॥}{anyathaivāvabhāsante tadrūparahitā api}}
\SaBlock{\SaNum{3-355}{३५५}{1}%
\SaPair{तथैवादर्शनात्तेषामनुपप्लुतचक्षुषाम् ।}{tathaivādarśanāt teṣām anupaplutacakṣuṣām}%
\SaPair{दूरे यथा वा मरुषु महानल्पोऽपि दृश्यते ॥}{dūre yathā vā maruṣu mahān alpo 'pi dṛśyate}}
\SaBlock{\SaNum{3-356}{३५६}{0}%
\SaPair{यथानुदर्शनं चेयं मेयमानफलस्थितिः ।}{yathānudarśanaṃ ceyaṃ meyamānaphalasthitiḥ}%
\SaPair{क्रियतेऽविद्यमानापि ग्राह्यग्राहकसंविदाम् ॥}{kriyate 'vidyamānāpi grāhyagrāhakasaṃvidām}}
\SaBlock{\SaNum{3-357}{३५७}{1}%
\SaPair{अन्यथैकस्य भावस्य नानारूपावभासिनः ।}{anyathaikasya bhāvasya nānārūpāvabhāsinaḥ}%
\SaPair{सत्यं कथं स्युराकारास्तदेकत्वस्य हानितः ॥}{satyaṃ kathaṃ syur ākārās tadekatvasya hānitaḥ}}
\SaBlock{\SaNum{3-358}{३५८}{1}%
\SaPair{अन्यस्यान्यत्वहानेश्च नाभेदोऽरूपदर्शनात् ।}{anyasyānyatvahāneś ca nābhedo 'rūpadarśanāt}%
\SaPair{रूपाभेदं हि पश्यन्ती धीरभेदं व्यवस्यति ॥}{rūpābhedaṃ hi paśyantī dhīr abhedaṃ vyavasyati}}
\SaBlock{\SaNum{3-359}{३५९}{1}%
\SaPair{भावा येन निरूप्यन्ते तद्रूपं नास्ति तत्त्वतः ।}{bhāvā yena nirūpyante tad rūpaṃ nāsti tattvataḥ}%
\SaPair{यस्मादेकमनेकं च रूपं तेषां न विद्यते ॥}{yasmād ekam anekaṃ ca rūpaṃ teṣāṃ na vidyate}}
\SaBlock{\SaNum{3-360}{३६०}{1}%
\SaPair{साधर्म्यदर्शनाल्लोके भ्रान्तिर्नामोपजायते ।}{sādharmyadarśanāl loke bhrāntir nāmopajāyate}%
\SaPair{अतदात्मनि तादात्म्यव्यवसायेन नेह तत् ॥}{atadātmani tādātmyavyavasāyena neha tat}}
\SaBlock{\SaNum{3-361}{३६१}{1}%
\SaPair{अदर्शनाज्जगत्यस्मिन्नेकस्यापि तदात्मनः ।}{adarśanāj jagaty asminn ekasyāpi tadātmanaḥ}%
\SaPair{अस्तीयमपि या त्वन्तरुपप्लवसमुद्भवा ॥}{astīyam api yā tv antar upaplavasamudbhavā}}
\SaBlock{\SaNum{3-362}{३६२}{1}%
\SaPair{दोषोद्भवा प्रकृत्या सा वितथप्रतिभासिनी ।}{doṣodbhavā prakṛtyā sā vitathapratibhāsinī}%
\SaPair{अनपेक्षितसाधर्म्यदृगादिस्तैमिरादिवत् ॥}{anapekṣitasādharmyadṛgādis taimirādivat}}
\bookmark[dest=sa3-363,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2412}\unichar{2409}}%
\SaBlock{\SaNum{3-363}{३६३}{1}%
\SaPair{तत्र बुद्धेः परिच्छेदो ग्राहकाकारसम्मतः ।}{tatra buddheḥ paricchedo grāhakākārasammataḥ}%
\SaPair{तादात्म्यादात्मवित्तस्य स तस्याः साधनं ततः ॥}{tādātmyād ātmavit tasya sa tasyāḥ sādhanaṃ tataḥ}}
\SaBlock{\SaNum{3-364}{३६४}{1}%
\SaPair{तत्रात्मविषये माने यथा रागादिवेदनम् ।}{tatrātmaviṣaye māne yathā rāgādivedanam}%
\SaPair{इयं सर्वत्र संयोज्या मानमेयफलस्थितिः ॥}{iyaṃ sarvatra saṃyojyā mānameyaphalasthitiḥ}}
\SaBlock{\SaNum{3-365}{३६५}{1}%
\SaPair{तत्राप्यनुभवात्मत्वात्ते योग्याः स्वात्मसंविदि ।}{tatrāpy anubhavātmatvāt te yogyāḥ svātmasaṃvidi}%
\SaPair{इति सा योग्यता मानमात्मा मेयः फलं स्ववित् ॥}{iti sā yogyatā mānam ātmā meyaḥ phalaṃ svavit}}
\SaBlock{\SaNum{3-366}{३६६}{1}%
\SaPair{ग्राहकाकारसंख्याता परिच्छेदात्मतात्मनि ।}{grāhakākārasaṃkhyātā paricchedātmatātmani}%
\SaPair{सा योग्यतेति च प्रोक्तं प्रमाणं स्वात्मवेदनम् ॥}{sā yogyateti ca proktaṃ pramāṇaṃ svātmavedanam}}
\bookmark[dest=sa3-367,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2412}\unichar{2413}}%
\SaBlock{\SaNum{3-367}{३६७}{1}%
\SaPair{सर्वमेव हि विज्ञानं विषयेभ्यः समुद्भवत् ।}{sarvam eva hi vijñānaṃ viṣayebhyaḥ samudbhavat}%
\SaPair{तदन्यस्यापि हेतुत्वे कथंचिद्विषयाकृति ॥}{tadanyasyāpi hetutve kathaṃcid viṣayākṛti}}
\SaBlock{\SaNum{3-368}{३६८}{0}%
\SaPair{यथैवाहारकालादेर्हेतुत्वेऽपत्यजन्मनि ।}{yathaivāhārakālāder hetutve 'patyajanmani}%
\SaPair{पित्रोस्तदेकस्याकारं धत्ते नान्यस्य कस्यचित् ॥}{pitros tad ekasyākāraṃ dhatte nānyasya kasyacit}}
\SaBlock{\SaNum{3-369}{३६९}{1}%
\SaPair{तद्धेतुत्वेन तुल्येऽपि तदन्यैर्विषये मतम् ।}{taddhetutvena tulye 'pi tadanyair viṣaye matam}%
\SaPair{विषयत्वं तदंशेन तदभावे न तद्भवेत् ॥}{viṣayatvaṃ tadaṃśena tadabhāve na tad bhavet}}
\SaBlock{\SaNum{3-370}{३७०}{1}%
\SaPair{अनर्थाकारशङ्का स्यादप्यर्थवति चेतसि ।}{anarthākāraśaṅkā syād apy arthavati cetasi}%
\SaPair{अतीतार्थग्रहे सिद्धे द्विरूपत्वात्मवेदने ॥}{atītārthagrahe siddhe dvirūpatvātmavedane}}
\SaBlock{\SaNum{3-371}{३७१}{1}%
\SaPair{नीलाद्याभासभेदित्वान्नार्थो जातिरतद्वती ।}{nīlādyābhāsabheditvān nārtho jātir atadvatī}%
\SaPair{सा चानित्या न जातिः स्यान्नित्या वा जनिका कथम् ॥}{sā cānityā na jātiḥ syān nityā vā janikā katham}}
\SaBlock{\SaNum{3-372}{३७२}{1}%
\SaPair{नामादिकं निषिद्धं प्राङ्नायमर्थवतां क्रमः ।}{nāmādikaṃ niṣiddhaṃ prāṅ nāyam arthavatāṃ kramaḥ}%
\SaPair{इच्छामात्रानुबन्धित्वादर्थशक्तिर्न सिध्यति ॥}{icchāmātrānubandhitvād arthaśaktir na sidhyati}}
\SaBlock{\SaNum{3-373}{३७३}{0}%
\SaPair{स्मृतिश्चेदृग्विधं ज्ञानं तस्याश्चानुभवाद्भवः ।}{smṛtiś cedṛgvidhaṃ jñānaṃ tasyāś cānubhavād bhavaḥ}%
\SaPair{स चार्थाकाररहितः सेदानीं तद्वती कथम् ॥}{sa cārthākārarahitaḥ sedānīṃ tadvatī katham}}
\SaBlock{\SaNum{3-374}{३७४}{1}%
\SaPair{नार्थाद्भावस्तदाभावात्स्यात्तथानुभवेऽपि सः ।}{nārthād bhāvas tadābhāvāt syāt tathānubhave 'pi saḥ}%
\SaPair{आकारः स च नार्थस्य स्पष्टाकारविवेकतः ॥}{ākāraḥ sa ca nārthasya spaṣṭākāravivekataḥ}}
\SaBlock{\SaNum{3-375}{३७५}{1}%
\SaPair{व्यतिरिक्तं तदाकारं प्रतीयादपरस्तथा ।}{vyatiriktaṃ tadākāraṃ pratīyād aparas tathā}%
\SaPair{नित्यमात्मनि सम्बन्धे प्रतीयात्कथितं च न ॥}{nityam ātmani sambandhe pratīyāt kathitaṃ ca na}}
\SaBlock{\SaNum{3-376}{३७६}{1}%
\SaPair{एकैकेनाभिसम्बन्धे प्रतिसन्धिर्न युज्यते ।}{ekaikenābhisambandhe pratisandhir na yujyate}%
\SaPair{एकार्थाभिनिवेशात्मा प्रवक्तृश्रोतृचेतसोः ॥}{ekārthābhiniveśātmā pravaktṛśrotṛcetasoḥ}}
\SaBlock{\SaNum{3-377}{३७७}{0}%
\SaPair{तदेकव्यवहारश्चेत्सादृश्यादतदाभयोः ।}{tadekavyavahāraś cet sādṛśyād atadābhayoḥ}%
\SaPair{भिन्नात्मार्थः कथं ग्राह्यस्तदा स्याद्धीरनर्थिका ॥}{bhinnātmārthaḥ kathaṃ grāhyas tadā syād dhīr anarthikā}}
\bookmark[dest=sa3-378,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2413}\unichar{2414}}%
\SaBlock{\SaNum{3-378}{३७८}{1}%
\SaPair{तच्चानुभवविज्ञानमुभयांशावलम्बिना ।}{tac cānubhavavijñānam ubhayāṃśāvalambinā}%
\SaPair{एकाकारविशेषेण तज्ज्ञानेनानुबध्यते ॥}{ekākāraviśeṣeṇa tajjñānenānubadhyate}}
\SaBlock{\SaNum{3-379}{३७९}{0}%
\SaPair{अन्यथा ह्यतदाकारं कथं ज्ञानेऽधिरोहति ।}{anyathā hy atadākāraṃ kathaṃ jñāne 'dhirohati}%
\SaPair{एकाकारोत्तरं ज्ञानं तथा ह्युत्तरमुत्तरम् ॥}{ekākārottaraṃ jñānaṃ tathā hy uttaram uttaram}}
\SaBlock{\SaNum{3-380}{३८०}{1}%
\SaPair{तस्यार्थरूपेणाकारावात्माकारश्च कश्चन ।}{tasyārtharūpeṇākārāv ātmākāraś ca kaścana}%
\SaPair{द्वितीयस्य तृतीयेन ज्ञानेन हि विविच्यते ॥}{dvitīyasya tṛtīyena jñānena hi vivicyate}}
\SaBlock{\SaNum{3-381}{३८१}{1}%
\SaPair{अर्थकार्यतया ज्ञानस्मृतावर्थस्मृतेर्यदि ।}{arthakāryatayā jñānasmṛtāv arthasmṛter yadi}%
\SaPair{भ्रान्त्या सङ्कलनं ज्योतिर्मनस्कारे च सा भवेत् ॥}{bhrāntyā saṅkalanaṃ jyotirmanaskāre ca sā bhavet}}
\SaBlock{\SaNum{3-382}{३८२}{0}%
\SaPair{सर्वेषामपि कार्याणां कारणैः स्यात्तथा ग्रहः ।}{sarveṣām api kāryāṇāṃ kāraṇaiḥ syāt tathā grahaḥ}%
\SaPair{कुलालादिविवेकेन न स्मर्येत घटस्ततः ॥}{kulālādivivekena na smaryeta ghaṭas tataḥ}}
\SaBlock{\SaNum{3-383}{३८३}{1}%
\SaPair{यस्मादतिशयाज्ज्ञानमर्थसंसर्गभाजनम् ।}{yasmād atiśayāj jñānam arthasaṃsargabhājanam}%
\SaPair{सारूप्यात्तत्किमन्यत्स्याद्दृष्टेश्च यमलादिषु ॥}{sārūpyāt tat kim anyat syād dṛṣṭeś ca yamalādiṣu}}
\SaBlock{\SaNum{3-384}{३८४}{1}%
\SaPair{आद्यानुभयरूपत्वे ह्येकरूपे व्यवस्थितम् ।}{ādyānubhayarūpatve hy ekarūpe vyavasthitam}%
\SaPair{द्वितीयं व्यतिरिच्येत न परामर्शचेतसा ॥}{dvitīyaṃ vyatiricyeta na parāmarśacetasā}}
\SaBlock{\SaNum{3-385}{३८५}{1}%
\SaPair{अर्थसंकलनाश्लेषा धीर्द्वितीयावलम्बते ।}{arthasaṃkalanāśleṣā dhīr dvitīyāvalambate}%
\SaPair{नीलादिरूपेण धियं भासमानां पुरस्ततः ॥}{nīlādirūpeṇa dhiyaṃ bhāsamānāṃ puras tataḥ}}
\SaBlock{\SaNum{3-386}{३८६}{1}%
\SaPair{अन्यथा ह्याद्यमेवैकं संयोज्येतार्थसम्भवात् ।}{anyathā hy ādyam evaikaṃ saṃyojyetārthasambhavāt}%
\SaPair{ज्ञानं नादृष्टसम्बन्धं पूर्वार्थेनोत्तरोत्तरम् ॥}{jñānaṃ nādṛṣṭasambandhaṃ pūrvārthenottarottaram}}
\bookmark[dest=sa3-387,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2414}\unichar{2413}}%
\SaBlock{\SaNum{3-387}{३८७}{1}%
\SaPair{सकृत्संवेद्यमानस्य नियमेन धिया सह ।}{sakṛt saṃvedyamānasya niyamena dhiyā saha}%
\SaPair{विषयस्य ततोऽन्यत्वं केनाकारेण सिध्यति ॥}{viṣayasya tato 'nyatvaṃ kenākāreṇa sidhyati}}
\SaBlock{\SaNum{3-388}{३८८}{1}%
\SaPair{भेदश्च भ्रान्तिविज्ञानैर्दृश्येतेन्दाविवाद्वये ।}{bhedaś ca bhrāntivijñānair dṛśyetendāv ivādvaye}%
\SaPair{संवित्तिनियमो नास्ति भिन्नयोर्नीलपीतयोः ॥}{saṃvittiniyamo nāsti bhinnayor nīlapītayoḥ}}
\SaBlock{\SaNum{3-389}{३८९}{1}%
\SaPair{नार्थोऽसंवेदनः कश्चिदनर्थं वापि वेदनम् ।}{nārtho 'saṃvedanaḥ kaścid anarthaṃ vāpi vedanam}%
\SaPair{दृष्टं संवेद्यमानं तत्तयोर्नास्ति विवेकिता ॥}{dṛṣṭaṃ saṃvedyamānaṃ tat tayor nāsti vivekitā}}
\SaBlock{\SaNum{3-390}{३९०}{1}%
\SaPair{तस्मादर्थस्य दुर्वारं ज्ञानकालावभासिनः ।}{tasmād arthasya durvāraṃ jñānakālāvabhāsinaḥ}%
\SaPair{ज्ञानादव्यतिरेकित्वं हेतुभेदानुमा भवेत् ॥}{jñānād avyatirekitvaṃ hetubhedānumā bhavet}}
\SaBlock{\SaNum{3-391}{३९१}{1}%
\SaPair{अभावादक्षबुद्धीनां सत्स्वप्यन्येषु हेतुषु ।}{abhāvād akṣabuddhīnāṃ satsv apy anyeṣu hetuṣu}%
\SaPair{नियमं यदि न ब्रूयात्प्रत्ययात्समनन्तरात् ॥}{niyamaṃ yadi na brūyāt pratyayāt samanantarāt}}
\bookmark[dest=sa3-392,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2415}\unichar{2408}}%
\SaBlock{\SaNum{3-392}{३९२}{1}%
\SaPair{बीजादङ्कुरजन्माग्नेर्धूमात्सिद्धिरितीदृशी ।}{bījād aṅkurajanmāgner dhūmāt siddhir itīdṛśī}%
\SaPair{बाह्यार्थाश्रयिणी यापि कारकज्ञापकस्थितिः ॥}{bāhyārthāśrayiṇī yāpi kārakajñāpakasthitiḥ}}
\SaBlock{\SaNum{3-393}{३९३}{1}%
\SaPair{सापि तद्रूपनिर्भासास्तथा नियतसंगमाः ।}{sāpi tadrūpanirbhāsās tathā niyatasaṃgamāḥ}%
\SaPair{बुद्धीराश्रित्य कल्प्येत यदि किं वा विरुध्यते ॥}{buddhīr āśritya kalpyeta yadi kiṃ vā virudhyate}}
\SaBlock{\SaNum{3-394}{३९४}{1}%
\SaPair{अनग्निजन्यो धूमः स्यात्तत्कार्यात्कारणे गतिः ।}{anagnijanyo dhūmaḥ syāt tat kāryāt kāraṇe gatiḥ}%
\SaPair{न स्यात्कारणतायां वा कुत एकान्ततो गतिः ॥}{na syāt kāraṇatāyāṃ vā kuta ekāntato gatiḥ}}
\SaBlock{\SaNum{3-395}{३९५}{1}%
\SaPair{तत्रापि धूमाभासा धीः प्रबोधपटुवासनाम् ।}{tatrāpi dhūmābhāsā dhīḥ prabodhapaṭuvāsanām}%
\SaPair{गमयेदग्निनिर्भासां धियमेव न पावकम् ॥}{gamayed agninirbhāsāṃ dhiyam eva na pāvakam}}
\SaBlock{\SaNum{3-396}{३९६}{1}%
\SaPair{तद्योग्यवासनागर्भ एव धूमावभासिनीम् ।}{tadyogyavāsanāgarbha eva dhūmāvabhāsinīm}%
\SaPair{व्यनक्ति चित्तसन्तानो धियं धूमोऽग्नितस्ततः ॥}{vyanakti cittasantāno dhiyaṃ dhūmo 'gnitas tataḥ}}
\SaBlock{\SaNum{3-397}{३९७}{1}%
\SaPair{अस्त्येष विदुषां वादो बाह्यं त्वाश्रित्य वर्ण्यते ।}{asty eṣa viduṣāṃ vādo bāhyaṃ tv āśritya varṇyate}%
\SaPair{द्वैरूप्यं सहसंवित्तिनियमात्तच्च सिध्यति ॥}{dvairūpyaṃ sahasaṃvittiniyamāt tac ca sidhyati}}
\bookmark[dest=sa3-398,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2415}\unichar{2414}}%
\SaBlock{\SaNum{3-398}{३९८}{1}%
\SaPair{ज्ञानमिन्द्रियभेदेन पटुमन्दाविलादिकाम् ।}{jñānam indriyabhedena paṭumandāvilādikām}%
\SaPair{प्रतिभासभिदामर्थे बिभ्रदेकत्र दृश्यते ॥}{pratibhāsabhidām arthe bibhrad ekatra dṛśyate}}
\SaBlock{\SaNum{3-399}{३९९}{1}%
\SaPair{अर्थस्याभिन्नरूपत्वादेकरूपं भवेन्मनः ।}{arthasyābhinnarūpatvād ekarūpaṃ bhaven manaḥ}%
\SaPair{सर्वं तदर्थमर्थाच्चेत्तस्य नास्ति तदाभता ॥}{sarvaṃ tadartham arthāc cet tasya nāsti tadābhatā}}
\SaBlock{\SaNum{3-400}{४००}{1}%
\SaPair{अर्थाश्रयेणोद्भवतस्तद्रूपमनुकुर्वतः ।}{arthāśrayeṇodbhavatas tadrūpam anukurvataḥ}%
\SaPair{तस्य केनचिदंशेन परतोऽपि भिदा भवेत् ॥}{tasya kenacid aṃśena parato 'pi bhidā bhavet}}
\SaBlock{\SaNum{3-401}{४०१}{1}%
\SaPair{तथा ह्याश्रित्य पितरं तद्रूपोऽपि सुतः पितुः ।}{tathā hy āśritya pitaraṃ tadrūpo 'pi sutaḥ pituḥ}%
\SaPair{भेदं केनचिदंशेन कुतश्चिदवलम्बते ॥}{bhedaṃ kenacid aṃśena kutaścid avalambate}}
\SaBlock{\SaNum{3-402}{४०२}{1}%
\SaPair{मयूरचन्द्रकाकारं नीललोहितभास्वरम् ।}{mayūracandrakākāraṃ nīlalohitabhāsvaram}%
\SaPair{सम्पश्यन्ति प्रदीपादेर्मण्डलं मन्दचक्षुषः ॥}{sampaśyanti pradīpāder maṇḍalaṃ mandacakṣuṣaḥ}}
\SaBlock{\SaNum{3-403}{४०३}{1}%
\SaPair{तस्य तद्बाह्यरूपत्वे का प्रसन्नेक्षणेऽक्षमा ।}{tasya tadbāhyarūpatve kā prasannekṣaṇe 'kṣamā}%
\SaPair{भूतं पश्यंश्च तद्दर्शी कथं चोपहतेन्द्रियः ॥}{bhūtaṃ paśyaṃś ca taddarśī kathaṃ copahatendriyaḥ}}
\SaBlock{\SaNum{3-404}{४०४}{1}%
\SaPair{शोधितं तिमिरेणास्य व्यक्तं चक्षुरतीन्द्रियम् ।}{śodhitaṃ timireṇāsya vyaktaṃ cakṣur atīndriyam}%
\SaPair{पश्यतोऽन्याक्षदृश्येऽर्थे तदव्यक्तं कथं पुनः ॥}{paśyato 'nyākṣadṛśye 'rthe tad avyaktaṃ kathaṃ punaḥ}}
\SaBlock{\SaNum{3-405}{४०५}{1}%
\SaPair{आलोकाक्षमनस्कारादन्यस्यैकस्य गम्यते ।}{ālokākṣamanaskārād anyasyaikasya gamyate}%
\SaPair{शक्तिर्हेतुस्ततो नान्योऽहेतुश्च विषयः कथम् ॥}{śaktir hetus tato nānyo 'hetuś ca viṣayaḥ katham}}
\SaBlock{\SaNum{3-406}{४०६}{1}%
\SaPair{स एव यदि धीहेतुः किं प्रदीपमपेक्षते ।}{sa eva yadi dhīhetuḥ kiṃ pradīpam apekṣate}%
\SaPair{दीपमात्रेण सद्भावादुभयं नापि कारणम् ॥}{dīpamātreṇa sadbhāvād ubhayaṃ nāpi kāraṇam}}
\bookmark[dest=sa3-407,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2406}\unichar{2413}}%
\SaBlock{\SaNum{3-407}{४०७}{1}%
\SaPair{दूरासन्नादिभेदेन व्यक्ताव्यक्तं न युज्यते ।}{dūrāsannādibhedena vyaktāvyaktaṃ na yujyate}%
\SaPair{तत्स्यादालोकभेदाच्चेत्तत्पिधानापिधानयोः ॥}{tat syād ālokabhedāc cet tatpidhānāpidhānayoḥ}}
\SaBlock{\SaNum{3-408}{४०८}{1}%
\SaPair{तुल्या दृष्टिरदृष्टिर्वा सूक्ष्मोऽंशस्तस्य कश्चन ।}{tulyā dṛṣṭir adṛṣṭir vā sūkṣmo 'ṃśas tasya kaścana}%
\SaPair{आलोकेन न मन्देन दृश्यतेऽतो भिदा यदि ॥}{ālokena na mandena dṛśyate 'to bhidā yadi}}
\SaBlock{\SaNum{3-409}{४०९}{1}%
\SaPair{एकत्वेऽर्थस्य बाह्यस्य दृश्यादृश्यभिदा कुतः ।}{ekatve 'rthasya bāhyasya dṛśyādṛśyabhidā kutaḥ}%
\SaPair{अनेकत्वेऽणुशो भिन्ने दृश्यादृश्यभिदा कुतः ॥}{anekatve 'ṇuśo bhinne dṛśyādṛśyabhidā kutaḥ}}
\SaBlock{\SaNum{3-410}{४१०}{1}%
\SaPair{मान्द्यपाटवभेदेन भासो बुद्धिभिदा यदि ।}{māndyapāṭavabhedena bhāso buddhibhidā yadi}%
\SaPair{भिन्नेऽन्यस्मिन्नभिन्नस्य कुतो भेदेन भासनम् ॥}{bhinne 'nyasminn abhinnasya kuto bhedena bhāsanam}}
\SaBlock{\SaNum{3-411}{४११}{1}%
\SaPair{मन्दं तदपि तेजः किमावृत्तेरिह सा न किम् ।}{mandaṃ tad api tejaḥ kim āvṛtter iha sā na kim}%
\SaPair{तनुत्वात्तेजसोऽप्येतदस्त्यन्यत्राप्यतानवम् ॥}{tanutvāt tejaso 'py etad asty anyatrāpy atānavam}}
\SaBlock{\SaNum{3-412}{४१२}{1}%
\SaPair{अत्यासन्ने च सुव्यक्तं तेजस्तत्स्यादतिस्फुटम् ।}{atyāsanne ca suvyaktaṃ tejas tat syād atisphuṭam}%
\SaPair{तत्राप्यदृष्टमाश्रित्य भवेद्रूपान्तरं यदि ॥}{tatrāpy adṛṣṭam āśritya bhaved rūpāntaraṃ yadi}}
\SaBlock{\SaNum{3-413}{४१३}{1}%
\SaPair{अन्योन्यावरणात्तेषां स्यात्तेजोविहतिस्ततः ।}{anyonyāvaraṇāt teṣāṃ syāt tejovihatis tataḥ}%
\SaPair{तत्रैकमेव दृश्येत तस्यानावरणे सकृत् ॥}{tatraikam eva dṛśyeta tasyānāvaraṇe sakṛt}}
\SaBlock{\SaNum{3-414}{४१४}{1}%
\SaPair{पश्येत्स्फुटास्फुटं रूपमेकोऽदृष्टेन वारणे ।}{paśyet sphuṭāsphuṭaṃ rūpam eko 'dṛṣṭena vāraṇe}%
\SaPair{अर्थानर्थौ न येन स्तस्तददृष्टं करोति किम् ॥}{arthānarthau na yena stas tad adṛṣṭaṃ karoti kim}}
\SaBlock{\SaNum{3-415}{४१५}{1}%
\SaPair{तस्मात्संविद्यथाहेतु जायमानार्थसंश्रयात् ।}{tasmāt saṃvid yathāhetu jāyamānārthasaṃśrayāt}%
\SaPair{प्रतिभासभिदां धत्ते शेषाः कुमतिदुर्नयाः ॥}{pratibhāsabhidāṃ dhatte śeṣāḥ kumatidurnayāḥ}}
\bookmark[dest=sa3-416,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2407}\unichar{2412}}%
\SaBlock{\SaNum{3-416}{४१६}{1}%
\SaPair{ज्ञानशब्दप्रदीपानां प्रत्यक्षस्येतरस्य वा ।}{jñānaśabdapradīpānāṃ pratyakṣasyetarasya vā}%
\SaPair{जनकत्वेन पूर्वेषां क्षणिकानां विनाशतः ॥}{janakatvena pūrveṣāṃ kṣaṇikānāṃ vināśataḥ}}
\SaBlock{\SaNum{3-417}{४१७}{1}%
\SaPair{व्यक्तिः कुतोऽसतां ज्ञानादन्यस्यानुपकारिणः ।}{vyaktiḥ kuto 'satāṃ jñānād anyasyānupakāriṇaḥ}%
\SaPair{व्यक्तौ व्यज्येत सर्वोऽर्थस्तद्धेतोर्नियमो यदि ॥}{vyaktau vyajyeta sarvo 'rthas taddhetor niyamo yadi}}
\SaBlock{\SaNum{3-418}{४१८}{1}%
\SaPair{नैषापि कल्पना ज्ञाने ज्ञानं त्वर्थावभासतः ।}{naiṣāpi kalpanā jñāne jñānaṃ tv arthāvabhāsataḥ}%
\SaPair{तं व्यनक्तीति कथ्येत तदभावेऽपि तत्कृतम् ॥}{taṃ vyanaktīti kathyeta tadabhāve 'pi tatkṛtam}}
\SaBlock{\SaNum{3-419}{४१९}{1}%
\SaPair{नाकारयति चान्योऽर्थोऽनुपकारात्सहोदितः ।}{nākārayati cānyo 'rtho 'nupakārāt sahoditaḥ}%
\SaPair{व्यक्तोऽनाकारयञ्ज्ञानं स्वाकारेण कथं भवेत् ॥}{vyakto 'nākārayañ jñānaṃ svākāreṇa kathaṃ bhavet}}
\SaBlock{\SaNum{3-420}{४२०}{1}%
\SaPair{वज्रोपलादिरप्यर्थः स्थिरः सोऽन्यानपेक्षणात् ।}{vajropalādir apy arthaḥ sthiraḥ so 'nyānapekṣaṇāt}%
\SaPair{सकृत्सर्वस्य जनयेज्ज्ञानानि जगतः समम् ॥}{sakṛt sarvasya janayej jñānāni jagataḥ samam}}
\SaBlock{\SaNum{3-421}{४२१}{1}%
\SaPair{क्रमाद्भवन्ति तान्यस्य सहकार्युपकारतः ।}{kramād bhavanti tāny asya sahakāryupakārataḥ}%
\SaPair{आहुः प्रतिक्षणं भेदं स दोषोऽत्रापि पूर्ववत् ॥}{āhuḥ pratikṣaṇaṃ bhedaṃ sa doṣo 'trāpi pūrvavat}}
\bookmark[dest=sa3-422,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2408}\unichar{2408}}%
\SaBlock{\SaNum{3-422}{४२२}{1}%
\SaPair{संवेदनस्य तादात्म्ये न विवादोऽस्ति कस्यचित् ।}{saṃvedanasya tādātmye na vivādo 'sti kasyacit}%
\SaPair{तस्यार्थरूपताऽसिद्धा सापि सिध्यति संस्मृतेः ॥}{tasyārtharūpatā 'siddhā sāpi sidhyati saṃsmṛteḥ}}
\SaBlock{\SaNum{3-423}{४२३}{1}%
\SaPair{भेदेनाननुभूतेऽस्मिन्नविभक्ते स्वगोचरैः ।}{bhedenānanubhūte 'sminn avibhakte svagocaraiḥ}%
\SaPair{एवमेतन्न खल्वेवमिति सा स्यान्न भेदिनी ॥}{evam etan na khalv evam iti sā syān na bhedinī}}
\SaBlock{\SaNum{3-424}{४२४}{1}%
\SaPair{न चानुभवमात्रेण कश्चिद्भेदो विवेचकः ।}{na cānubhavamātreṇa kaścid bhedo vivecakaḥ}%
\SaPair{विवेकिनी न चास्पष्टभेदे धीर्यमलादिवत् ॥}{vivekinī na cāspaṣṭabhede dhīr yamalādivat}}
\SaBlock{\SaNum{3-425}{४२५}{1}%
\SaPair{द्वैरूप्यसाधनेनापि प्रायः सिद्धं स्ववेदनम् ।}{dvairūpyasādhanenāpi prāyaḥ siddhaṃ svavedanam}%
\SaPair{स्वरूपभूताभासस्य तदा संवेदनेक्षणात् ॥}{svarūpabhūtābhāsasya tadā saṃvedanekṣaṇāt}}
\SaBlock{\SaNum{3-426}{४२६}{1}%
\SaPair{धियाऽतद्रूपया ज्ञाने निरुद्धेऽनुभवः कुतः ।}{dhiyā 'tadrūpayā jñāne niruddhe 'nubhavaḥ kutaḥ}%
\SaPair{स्वं च रूपं न सा वेत्तीत्युत्सन्नोऽनुभवोऽखिलः ॥}{svaṃ ca rūpaṃ na sā vettīty utsanno 'nubhavo 'khilaḥ}}
\SaBlock{\SaNum{3-427}{४२७}{1}%
\SaPair{बहिर्मुखं च तज्ज्ञानं भात्यर्थप्रतिभासवत् ।}{bahirmukhaṃ ca taj jñānaṃ bhāty arthapratibhāsavat}%
\SaPair{बुद्धेश्च ग्राहिका बुद्धिर्नित्यमन्तर्मुखात्मनि ॥}{buddheś ca grāhikā buddhir nityam antarmukhātmani}}
\SaBlock{\SaNum{3-428}{४२८}{1}%
\SaPair{यो यस्य विषयाभासस्तं वेत्ति न तदित्यपि ।}{yo yasya viṣayābhāsas taṃ vetti na tad ity api}%
\SaPair{प्राप्तं का संविदन्यास्ति ताद्रूप्यादिति चेन्मतम् ॥}{prāptaṃ kā saṃvid anyāsti tādrūpyād iti cen matam}}
\SaBlock{\SaNum{3-429}{४२९}{1}%
\SaPair{प्राप्तं संवेदनं सर्वसदृशानां परस्परम् ।}{prāptaṃ saṃvedanaṃ sarvasadṛśānāṃ parasparam}%
\SaPair{बुद्धिः सरूपा तद्विच्चेन्नेदानीं वित्सरूपिका ॥}{buddhiḥ sarūpā tadvic cen nedānīṃ vit sarūpikā}}
\SaBlock{\SaNum{3-430}{४३०}{0}%
\SaPair{स्वयं सोऽनुभवस्तस्या न स सारूप्यकारणः ।}{svayaṃ so 'nubhavas tasyā na sa sārūpyakāraṇaḥ}%
\SaPair{क्रियाकर्मव्यवस्थायास्तल्लोके स्यान्निबन्धनम् ॥}{kriyākarmavyavasthāyās tal loke syān nibandhanam}}
\SaBlock{\SaNum{3-431}{४३१}{1}%
\SaPair{स्वभावभूततद्रूपसंविदारोपविप्लवात् ।}{svabhāvabhūtatadrūpasaṃvidāropaviplavāt}%
\SaPair{नीलादेरनुभूताख्या नानुभूतेः परात्मनः ॥}{nīlāder anubhūtākhyā nānubhūteḥ parātmanaḥ}}
\SaBlock{\SaNum{3-432}{४३२}{1}%
\SaPair{धियो नीलादिरूपत्वे बाह्योऽर्थः किंप्रमाणकः ।}{dhiyo nīlādirūpatve bāhyo 'rthaḥ kiṃpramāṇakaḥ}%
\SaPair{धियोऽनीलादिरूपत्वे स तस्यानुभवः कथम् ॥}{dhiyo 'nīlādirūpatve sa tasyānubhavaḥ katham}}
\SaBlock{\SaNum{3-433}{४३३}{0}%
\SaPair{यदा संवेदनात्मत्वं न सारूप्यनिबन्धनम् ।}{yadā saṃvedanātmatvaṃ na sārūpyanibandhanam}%
\SaPair{सिद्धं तत्स्वत एवास्य किमर्थेनोपनीयते ॥}{siddhaṃ tat svata evāsya kim arthenopanīyate}}
\SaBlock{\SaNum{3-434}{४३४}{1}%
\SaPair{सर्वात्मना हि सारूप्ये ज्ञानमज्ञानतां व्रजेत् ।}{sarvātmanā hi sārūpye jñānam ajñānatāṃ vrajet}%
\SaPair{साम्ये केनचिदंशेन स्यात्सर्वं सर्ववेदनम् ॥}{sāmye kenacid aṃśena syāt sarvaṃ sarvavedanam}}
\bookmark[dest=sa3-435,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2409}\unichar{2411}}%
\SaBlock{\SaNum{3-435}{४३५}{1}%
\SaPair{यथा नीलादिरूपत्वान्नीलाद्यनुभवो मतः ।}{yathā nīlādirūpatvān nīlādyanubhavo mataḥ}%
\SaPair{तथानुभवरूपत्वात्तस्याप्यनुभवो भवेत् ॥}{tathānubhavarūpatvāt tasyāpy anubhavo bhavet}}
\SaBlock{\SaNum{3-436}{४३६}{1}%
\SaPair{नानुभूतोऽनुभव इत्यर्थवत्तद्विनिश्चयः ।}{nānubhūto 'nubhava ity arthavat tadviniścayaḥ}%
\SaPair{तस्माददोष इति चेन्नार्थेऽप्यस्त्येष सर्वदा ॥}{tasmād adoṣa iti cen nārthe 'py asty eṣa sarvadā}}
\SaBlock{\SaNum{3-437}{४३७}{1}%
\SaPair{कस्माद्वानुभवे नास्ति सति सत्तानिबन्धने ।}{kasmād vānubhave nāsti sati sattānibandhane}%
\SaPair{अपि चेदं यदाभाति दृश्यमाने सितादिके ॥}{api cedaṃ yad ābhāti dṛśyamāne sitādike}}
\SaBlock{\SaNum{3-438}{४३८}{1}%
\SaPair{पुंसां सिताद्यभिव्यक्तिरूपं संवेदनं स्फुटम् ।}{puṃsāṃ sitādyabhivyaktirūpaṃ saṃvedanaṃ sphuṭam}%
\SaPair{तत्किं सिताद्यभिव्यक्तेः पररूपमथात्मनः ॥}{tat kiṃ sitādyabhivyakteḥ pararūpam athātmanaḥ}}
\SaBlock{\SaNum{3-439}{४३९}{0}%
\SaPair{पररूपेऽप्रकाशायां व्यक्तौ व्यक्तं कथं सितम् ।}{pararūpe 'prakāśāyāṃ vyaktau vyaktaṃ kathaṃ sitam}%
\SaPair{ज्ञानं व्यक्तिर्न सा व्यक्तेत्यव्यक्तमखिलं जगत् ॥}{jñānaṃ vyaktir na sā vyaktety avyaktam akhilaṃ jagat}}
\SaBlock{\SaNum{3-440}{४४०}{1}%
\SaPair{व्यक्तेर्व्यक्त्यन्तरव्यक्तावपि दोषप्रसङ्गतः ।}{vyakter vyaktyantaravyaktāv api doṣaprasaṅgataḥ}%
\SaPair{दृष्ट्या चाज्ञातसम्बन्धं विशिनष्टि तया कथम् ॥}{dṛṣṭyā cājñātasambandhaṃ viśinaṣṭi tayā katham}}
\SaBlock{\SaNum{3-441}{४४१}{1}%
\SaPair{यस्माद्द्वयोरेकगतौ न द्वितीयस्य दर्शनम् ।}{yasmād dvayor ekagatau na dvitīyasya darśanam}%
\SaPair{द्वयोः संसृष्टयोर्दृष्टौ स्याद्दृष्टमिति निश्चयः ॥}{dvayoḥ saṃsṛṣṭayor dṛṣṭau syād dṛṣṭam iti niścayaḥ}}
\SaBlock{\SaNum{3-442}{४४२}{1}%
\SaPair{सरूपं दर्शनं यस्य दृश्यतेऽन्येन चेतसा ।}{sarūpaṃ darśanaṃ yasya dṛśyate 'nyena cetasā}%
\SaPair{दृष्टाख्या तत्र चेत्सिद्धं सारूप्येऽस्य स्ववेदनम् ॥}{dṛṣṭākhyā tatra cet siddhaṃ sārūpye 'sya svavedanam}}
\SaBlock{\SaNum{3-443}{४४३}{1}%
\SaPair{अथात्मरूपन्नो वेत्ति पररूपस्य वित्कथम् ।}{athātmarūpan no vetti pararūpasya vit katham}%
\SaPair{सारूप्याद्वेदनाख्या च प्रागेव प्रतिपादिता ॥}{sārūpyād vedanākhyā ca prāg eva pratipāditā}}
\SaBlock{\SaNum{3-444}{४४४}{0}%
\SaPair{दृष्टयोरेव सारूप्यग्रहोऽर्थं च न दृष्टवान् ।}{dṛṣṭayor eva sārūpyagraho 'rthaṃ ca na dṛṣṭavān}%
\SaPair{प्राक्कथं दर्शनेनास्य सारूप्यं सोऽध्यवस्यति ॥}{prāk kathaṃ darśanenāsya sārūpyaṃ so 'dhyavasyati}}
\SaBlock{\SaNum{3-445}{४४५}{1}%
\SaPair{सारूप्यमपि नेच्छेद्यस्तस्य नोभयदर्शनम् ।}{sārūpyam api necched yas tasya nobhayadarśanam}%
\SaPair{तदार्थो ज्ञानमिति च ज्ञाते चेति गता कथा ॥}{tadārtho jñānam iti ca jñāte ceti gatā kathā}}
\SaBlock{\SaNum{3-446}{४४६}{1}%
\SaPair{अथ स्वरूपं सा तर्हि स्वयमेव प्रकाशते ।}{atha svarūpaṃ sā tarhi svayam eva prakāśate}%
\SaPair{यत्तस्यामप्रकाशायामर्थः स्यादप्रकाशितः ॥}{yat tasyām aprakāśāyām arthaḥ syād aprakāśitaḥ}}
\SaBlock{\SaNum{3-447}{४४७}{1}%
\SaPair{एतेनानात्मवित्पक्षे सर्वार्थादर्शनेन ये ।}{etenānātmavitpakṣe sarvārthādarśanena ye}%
\SaPair{अप्रत्यक्षां धियं प्राहुस्तेऽपि निर्वर्णितोत्तराः ॥}{apratyakṣāṃ dhiyaṃ prāhus te 'pi nirvarṇitottarāḥ}}
\bookmark[dest=sa3-448,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2410}\unichar{2414}}%
\SaBlock{\SaNum{3-448}{४४८}{1}%
\SaPair{आश्रयालम्बनाभ्यासभेदाद्भिन्नप्रवृत्तयः ।}{āśrayālambanābhyāsabhedād bhinnapravṛttayaḥ}%
\SaPair{सुखदुःखाभिलाषादिभेदा बुद्धय एव ताः ॥}{sukhaduḥkhābhilāṣādibhedā buddhaya eva tāḥ}}
\SaBlock{\SaNum{3-449}{४४९}{1}%
\SaPair{प्रत्यक्षास्तद्विविक्तं च नान्यत्किंचिद्विभाव्यते ।}{pratyakṣās tadviviktaṃ ca nānyat kiṃcid vibhāvyate}%
\SaPair{यत्तज्ज्ञानं परोऽप्येनां भुञ्जीतान्येन विद्यदि ॥}{yat tajjñānaṃ paro 'py enāṃ bhuñjītānyena vid yadi}}
\SaBlock{\SaNum{3-450}{४५०}{1}%
\SaPair{तज्जा तत्प्रतिभासा वा यदि धीर्वेत्ति नापरा ।}{tajjā tatpratibhāsā vā yadi dhīr vetti nāparā}%
\SaPair{आलम्बमानस्यान्यस्याप्यस्त्यवश्यमिदं द्वयम् ॥}{ālambamānasyānyasyāpy asty avaśyam idaṃ dvayam}}
\SaBlock{\SaNum{3-451}{४५१}{1}%
\SaPair{अथ नोत्पद्यते तस्मान्न च तत्प्रतिभासिनी ।}{atha notpadyate tasmān na ca tatpratibhāsinī}%
\SaPair{सा धीर्निर्विषया प्राप्ता सामान्यं च तदग्रहे ॥}{sā dhīr nirviṣayā prāptā sāmānyaṃ ca tadagrahe}}
\SaBlock{\SaNum{3-452}{४५२}{0}%
\SaPair{न गृह्यत इति प्रोक्तं न च तद्वस्तु किंचन ।}{na gṛhyata iti proktaṃ na ca tad vastu kiṃcana}%
\SaPair{तस्मादर्थावभासोऽसौ नान्यस्तस्या धियस्ततः ॥}{tasmād arthāvabhāso 'sau nānyas tasyā dhiyas tataḥ}}
\SaBlock{\SaNum{3-453}{४५३}{1}%
\SaPair{सिद्धे प्रत्यक्षभावात्मविदौ गृह्णाति तत्पुनः ।}{siddhe pratyakṣabhāvātmavidau gṛhṇāti tat punaḥ}%
\SaPair{नाध्यक्षमिति चेदेष कुतो भेदः समार्थयोः ॥}{nādhyakṣam iti ced eṣa kuto bhedaḥ samārthayoḥ}}
\SaBlock{\SaNum{3-454}{४५४}{1}%
\SaPair{अदृष्टैकार्थयोगादेः संविदो नियमो यदि ।}{adṛṣṭaikārthayogādeḥ saṃvido niyamo yadi}%
\SaPair{सर्वथान्यो न गृह्णीयात्संविद्भेदोऽप्यपोदितः ॥}{sarvathānyo na gṛhṇīyāt saṃvidbhedo 'py apoditaḥ}}
\SaBlock{\SaNum{3-455}{४५५}{1}%
\SaPair{येषां च योगिनोऽन्यस्य प्रत्यक्षेण सुखादिकम् ।}{yeṣāṃ ca yogino 'nyasya pratyakṣeṇa sukhādikam}%
\SaPair{विदन्ति तुल्यानुभवास्तद्वत्तेऽपि स्युरातुराः ॥}{vidanti tulyānubhavās tadvat te 'pi syur āturāḥ}}
\SaBlock{\SaNum{3-456}{४५६}{0}%
\SaPair{विषयेन्द्रियसम्पाताभावात्तेषां तदुद्भवम् ।}{viṣayendriyasampātābhāvāt teṣāṃ tadudbhavam}%
\SaPair{नोदेति दुःखमिति चेन्न वै दुःखसमुद्भवः ॥}{nodeti duḥkham iti cen na vai duḥkhasamudbhavaḥ}}
\SaBlock{\SaNum{3-457}{४५७}{1}%
\SaPair{दुःखस्य वेदनं किं तु दुःखज्ञानसमुद्भवः ।}{duḥkhasya vedanaṃ kiṃ tu duḥkhajñānasamudbhavaḥ}%
\SaPair{न हि दुःखाद्यसंवेद्यं पीडानुग्रहकारणम् ॥}{na hi duḥkhādy asaṃvedyaṃ pīḍānugrahakāraṇam}}
\SaBlock{\SaNum{3-458}{४५८}{1}%
\SaPair{भासमानं स्वरूपेण पीडा दुःखं स्वयं यदा ।}{bhāsamānaṃ svarūpeṇa pīḍā duḥkhaṃ svayaṃ yadā}%
\SaPair{न तदालम्बनं ज्ञानं न तदैवं प्रसज्यते ॥}{na tadālambanaṃ jñānaṃ na tadaivaṃ prasajyate}}
\SaBlock{\SaNum{3-459}{४५९}{1}%
\SaPair{भिन्ने ज्ञानस्य सर्वस्य तेनालम्बनवेदने ।}{bhinne jñānasya sarvasya tenālambanavedane}%
\SaPair{अर्थसारूप्यमालम्ब आत्मा वित्तिः स्वयं स्फुटा ॥}{arthasārūpyam ālamba ātmā vittiḥ svayaṃ sphuṭā}}
\bookmark[dest=sa3-460,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2412}\unichar{2406}}%
\SaBlock{\SaNum{3-460}{४६०}{1}%
\SaPair{अपि चाध्यक्षताभावे धियः स्याल्लिङ्गतो गतिः ।}{api cādhyakṣatābhāve dhiyaḥ syāl liṅgato gatiḥ}%
\SaPair{तच्चाक्षमर्थो धीः पूर्वो मनस्कारोऽपि वा भवेत् ॥}{tac cākṣam artho dhīḥ pūrvo manaskāro 'pi vā bhavet}}
\SaBlock{\SaNum{3-461}{४६१}{1}%
\SaPair{कार्यकारणसामग्र्यामस्यां सम्बन्धि नापरम् ।}{kāryakāraṇasāmagryām asyāṃ sambandhi nāparam}%
\SaPair{सामर्थ्यादर्शनात्तत्र नेन्द्रियं व्यभिचारतः ॥}{sāmarthyādarśanāt tatra nendriyaṃ vyabhicārataḥ}}
\SaBlock{\SaNum{3-462}{४६२}{1}%
\SaPair{तथार्थो धीमनस्कारौ ज्ञानं तौ च न सिध्यतः ।}{tathārtho dhīmanaskārau jñānaṃ tau ca na sidhyataḥ}%
\SaPair{नाप्रसिद्धस्य लिङ्गत्वं व्यक्तिरर्थस्य चेन्मता ॥}{nāprasiddhasya liṅgatvaṃ vyaktir arthasya cen matā}}
\SaBlock{\SaNum{3-463}{४६३}{1}%
\SaPair{लिङ्गं सैव ननु ज्ञानं व्यक्तोऽर्थोऽनेन वर्णितः ।}{liṅgaṃ saiva nanu jñānaṃ vyakto 'rtho 'nena varṇitaḥ}%
\SaPair{व्यक्तावननुभूतायां तद्व्यक्तत्वाविनिश्चयात् ॥}{vyaktāv ananubhūtāyāṃ tadvyaktatvāviniścayāt}}
\SaBlock{\SaNum{3-464}{४६४}{0}%
\SaPair{अथार्थस्यैव कश्चित्स विशेषो व्यक्तिरिष्यते ।}{athārthasyaiva kaścit sa viśeṣo vyaktir iṣyate}%
\SaPair{नानुत्पादव्ययवतो विशेषोऽर्थस्य कश्चन ॥}{nānutpādavyayavato viśeṣo 'rthasya kaścana}}
\SaBlock{\SaNum{3-465}{४६५}{1}%
\SaPair{तदिष्टौ वा प्रतिज्ञानं क्षणभङ्गः प्रसज्यते ।}{tadiṣṭau vā pratijñānaṃ kṣaṇabhaṅgaḥ prasajyate}%
\SaPair{स च ज्ञातोऽथवाज्ञातो भवेज्ज्ञातस्य लिङ्गता ॥}{sa ca jñāto 'thavājñāto bhavej jñātasya liṅgatā}}
\SaBlock{\SaNum{3-466}{४६६}{1}%
\SaPair{यदि ज्ञानेऽपरिच्छिन्ने ज्ञातोऽसाविति तत्कुतः ।}{yadi jñāne 'paricchinne jñāto 'sāv iti tat kutaḥ}%
\SaPair{ज्ञातत्वेनापरिच्छिन्नमपि तद्गमकं कथम् ॥}{jñātatvenāparicchinnam api tad gamakaṃ katham}}
\SaBlock{\SaNum{3-467}{४६७}{1}%
\SaPair{अदृष्टदृष्टयोऽन्येन द्रष्ट्रा दृष्टा न हि क्वचित् ।}{adṛṣṭadṛṣṭayo 'nyena draṣṭrā dṛṣṭā na hi kvacit}%
\SaPair{विशेषः सोऽन्यदृष्टावप्यस्तीति स्यात्स्वधीगतिः ॥}{viśeṣaḥ so 'nyadṛṣṭāv apy astīti syāt svadhīgatiḥ}}
\SaBlock{\SaNum{3-468}{४६८}{1}%
\SaPair{तस्मादनुमितिर्बुद्धेः स्वधर्मनिरपेक्षिणः ।}{tasmād anumitir buddheḥ svadharmanirapekṣiṇaḥ}%
\SaPair{केवलान्नार्थधर्मात्कः स्वधर्मः स्वधियोऽपरः ॥}{kevalān nārthadharmāt kaḥ svadharmaḥ svadhiyo 'paraḥ}}
\SaBlock{\SaNum{3-469}{४६९}{1}%
\SaPair{यः प्रत्यक्षो धियो हेतुस्तुल्यकारणजन्मनः ।}{yaḥ pratyakṣo dhiyo hetus tulyakāraṇajanmanaḥ}%
\SaPair{तस्य भेदः कुतो बुद्धेर्व्यभिचार्यन्यजश्च सः ॥}{tasya bhedaḥ kuto buddher vyabhicāry anyajaś ca saḥ}}
\SaBlock{\SaNum{3-470}{४७०}{1}%
\SaPair{रूपादीन्पञ्च विषयानिन्द्रियाण्युपलम्भनम् ।}{rūpādīn pañca viṣayān indriyāṇy upalambhanam}%
\SaPair{मुक्त्वा न कार्यमपरं तस्याः समुपलभ्यते ॥}{muktvā na kāryam aparaṃ tasyāḥ samupalabhyate}}
\SaBlock{\SaNum{3-471}{४७१}{1}%
\SaPair{तत्रात्यक्षं द्वयं पञ्चस्वर्थेष्वेकोऽपि नेक्ष्यते ।}{tatrātyakṣaṃ dvayaṃ pañcasv artheṣv eko 'pi nekṣyate}%
\SaPair{रूपदर्शनतो जातो योऽन्यथा व्यस्तसम्भवः ॥}{rūpadarśanato jāto yo 'nyathā vyastasambhavaḥ}}
\SaBlock{\SaNum{3-472}{४७२}{1}%
\SaPair{यदेवमप्रतीतं तल्लिङ्गमित्यतिलौकिकम् ।}{yad evam apratītaṃ tal liṅgam ity atilaukikam}%
\SaPair{विद्यमानेऽपि लिङ्गे तां तेन सार्धमपश्यतः ॥}{vidyamāne 'pi liṅge tāṃ tena sārdham apaśyataḥ}}
\SaBlock{\SaNum{3-473}{४७३}{1}%
\SaPair{कथं प्रतीतिर्लिङ्गं हि नादृष्टस्य प्रकाशकम् ।}{kathaṃ pratītir liṅgaṃ hi nādṛṣṭasya prakāśakam}%
\SaPair{तत एवास्य लिङ्गात्प्राक्प्रसिद्धेरुपवर्णने ॥}{tata evāsya liṅgāt prāk prasiddher upavarṇane}}
\SaBlock{\SaNum{3-474}{४७४}{1}%
\SaPair{दृष्टान्तान्तरसाध्यत्वं तस्यापीत्यनवस्थितिः ।}{dṛṣṭāntāntarasādhyatvaṃ tasyāpīty anavasthitiḥ}%
\SaPair{इत्यर्थस्य धियः सिद्धिर्नार्थात्तस्याः कथंचन ॥}{ity arthasya dhiyaḥ siddhir nārthāt tasyāḥ kathaṃcana}}
\SaBlock{\SaNum{3-475}{४७५}{1}%
\SaPair{तदप्रसिद्धावर्थस्य स्वयमेवाप्रसिद्धितः ।}{tadaprasiddhāv arthasya svayam evāprasiddhitaḥ}%
\SaPair{प्रत्यक्षां च धियं दृष्ट्वा तस्याश्चेष्टाभिधादिकम् ॥}{pratyakṣāṃ ca dhiyaṃ dṛṣṭvā tasyāś ceṣṭābhidhādikam}}
\SaBlock{\SaNum{3-476}{४७६}{1}%
\SaPair{परचित्तानुमानं च न स्यादात्मन्यदर्शनात् ।}{paracittānumānaṃ ca na syād ātmany adarśanāt}%
\SaPair{सम्बन्धस्य मनोबुद्धावर्थलिङ्गाप्रसिद्धितः ॥}{sambandhasya manobuddhāv arthaliṅgāprasiddhitaḥ}}
\SaBlock{\SaNum{3-477}{४७७}{1}%
\SaPair{प्रकाशिता कथं वा स्याद्बुद्धिर्बुद्ध्यन्तरेण वः ।}{prakāśitā kathaṃ vā syād buddhir buddhyantareṇa vaḥ}%
\SaPair{अप्रकाशात्मनोः साम्याद्व्यङ्ग्यव्यञ्जकता कुतः ॥}{aprakāśātmanoḥ sāmyād vyaṅgyavyañjakatā kutaḥ}}
\bookmark[dest=sa3-478,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2413}\unichar{2414}}%
\SaBlock{\SaNum{3-478}{४७८}{1}%
\SaPair{विषयस्य कथं व्यक्तिः प्रकाशे रूपसंक्रमात् ।}{viṣayasya kathaṃ vyaktiḥ prakāśe rūpasaṃkramāt}%
\SaPair{स च प्रकाशस्तद्रूपः स्वयमेव प्रकाशते ॥}{sa ca prakāśas tadrūpaḥ svayam eva prakāśate}}
\SaBlock{\SaNum{3-479}{४७९}{1}%
\SaPair{तथाभ्युपगमे बुद्धेर्बुद्धौ बुद्धिः स्ववेदिका ।}{tathābhyupagame buddher buddhau buddhiḥ svavedikā}%
\SaPair{सिद्धान्यथा तुल्यधर्मा विषयोऽपि धिया सह ॥}{siddhānyathā tulyadharmā viṣayo 'pi dhiyā saha}}
\SaBlock{\SaNum{3-480}{४८०}{1}%
\SaPair{इति प्रकाशरूपा नः स्वयं धीः सम्प्रकाशते ।}{iti prakāśarūpā naḥ svayaṃ dhīḥ samprakāśate}%
\SaPair{अन्योऽस्यां रूपसंक्रान्त्या प्रकाशः सन्प्रकाशते ॥}{anyo 'syāṃ rūpasaṃkrāntyā prakāśaḥ san prakāśate}}
\SaBlock{\SaNum{3-481}{४८१}{1}%
\SaPair{सादृश्येऽपि हि धीरन्या प्रकाश्या न तया मता ।}{sādṛśye 'pi hi dhīr anyā prakāśyā na tayā matā}%
\SaPair{स्वयं प्रकाशनादर्थस्तद्रूपेण प्रकाशते ॥}{svayaṃ prakāśanād arthas tadrūpeṇa prakāśate}}
\SaBlock{\SaNum{3-482}{४८२}{1}%
\SaPair{यथा प्रदीपयोर्दीपघटयोश्च तदाश्रयः ।}{yathā pradīpayor dīpaghaṭayoś ca tadāśrayaḥ}%
\SaPair{व्यङ्ग्यव्यञ्जकभावेन व्यवहारः प्रतन्यते ॥}{vyaṅgyavyañjakabhāvena vyavahāraḥ pratanyate}}
\SaBlock{\SaNum{3-483}{४८३}{1}%
\SaPair{विषयेन्द्रियमात्रेण न दृष्टमिति निश्चयः ।}{viṣayendriyamātreṇa na dṛṣṭam iti niścayaḥ}%
\SaPair{तस्माद्यतोऽयं तस्यापि वाच्यमन्यस्य दर्शनम् ॥}{tasmād yato 'yaṃ tasyāpi vācyam anyasya darśanam}}
\bookmark[dest=sa3-484,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2414}\unichar{2410}}%
\SaBlock{\SaNum{3-484}{४८४}{1}%
\SaPair{स्मृतेरप्यात्मवित्सिद्धा ज्ञानस्यान्येन वेदने ।}{smṛter apy ātmavit siddhā jñānasyānyena vedane}%
\SaPair{दीर्घादिग्रहणं न स्याद्बहुमात्रानवस्थितेः ॥}{dīrghādigrahaṇaṃ na syād bahumātrānavasthiteḥ}}
\SaBlock{\SaNum{3-485}{४८५}{1}%
\SaPair{अवस्थितावक्रमायां सकृदाभासनान्मतौ ।}{avasthitāv akramāyāṃ sakṛd ābhāsanān matau}%
\SaPair{वर्णः स्यादक्रमोऽदीर्घः क्रमवानक्रमां कथम् ॥}{varṇaḥ syād akramo 'dīrghaḥ kramavān akramāṃ katham}}
\SaBlock{\SaNum{3-486}{४८६}{1}%
\SaPair{उपकुर्यादसंश्लिष्यन्वर्णभागः परस्परम् ।}{upakuryād asaṃśliṣyan varṇabhāgaḥ parasparam}%
\SaPair{आन्त्यं पूर्वस्थितावूर्ध्वं वर्धमानो ध्वनिर्भवेत् ॥}{āntyaṃ pūrvasthitāv ūrdhvaṃ vardhamāno dhvanir bhavet}}
\SaBlock{\SaNum{3-487}{४८७}{1}%
\SaPair{अक्रमेण ग्रहादन्ते क्रमवद्धीश्च नो भवेत् ।}{akrameṇa grahād ante kramavaddhīś ca no bhavet}%
\SaPair{धियः स्वयं च न स्थानं तदूर्ध्वविषयास्थितेः ॥}{dhiyaḥ svayaṃ ca na sthānaṃ tadūrdhvaviṣayāsthiteḥ}}
\SaBlock{\SaNum{3-488}{४८८}{1}%
\SaPair{स्थाने स्वयं न नश्येत्सा पश्चादप्यविशेषतः ।}{sthāne svayaṃ na naśyet sā paścād apy aviśeṣataḥ}%
\SaPair{दोषोऽयं सकृदुत्पन्नाक्रमवर्णस्थितावपि ॥}{doṣo 'yaṃ sakṛd utpannākramavarṇasthitāv api}}
\SaBlock{\SaNum{3-489}{४८९}{1}%
\SaPair{सकृद्यत्नोद्भवाद्व्यर्थः स्याद्यत्नश्चोत्तरोत्तरः ।}{sakṛd yatnodbhavād vyarthaḥ syād yatnaś cottarottaraḥ}%
\SaPair{व्यक्तावप्येष वर्णानां दोषः समनुषज्यते ॥}{vyaktāv apy eṣa varṇānāṃ doṣaḥ samanuṣajyate}}
\SaBlock{\SaNum{3-490}{४९०}{1}%
\SaPair{अनेकया तद्ग्रहणे यान्त्या धीः सानुभूयते ।}{anekayā tadgrahaṇe yāntyā dhīḥ sānubhūyate}%
\SaPair{न दीर्घग्राहिका सा च तन्न स्याद्दीर्घधीस्मृतिः ॥}{na dīrghagrāhikā sā ca tan na syād dīrghadhīsmṛtiḥ}}
\SaBlock{\SaNum{3-491}{४९१}{1}%
\SaPair{पृथक्पृथक्च बुद्धीनां संवित्तौ तद्ध्वनिश्रुतेः ।}{pṛthak pṛthak ca buddhīnāṃ saṃvittau taddhvaniśruteḥ}%
\SaPair{अविच्छिन्नाभता न स्याद्घटनं च निराकृतम् ॥}{avicchinnābhatā na syād ghaṭanaṃ ca nirākṛtam}}
\SaBlock{\SaNum{3-492}{४९२}{1}%
\SaPair{विच्छिन्नं शृण्वतोऽप्यस्य यद्यविच्छिन्नविभ्रमः ।}{vicchinnaṃ śṛṇvato 'py asya yady avicchinnavibhramaḥ}%
\SaPair{ह्रस्वद्वयोच्चारणेऽपि स्यादविच्छिन्नविभ्रमः ॥}{hrasvadvayoccāraṇe 'pi syād avicchinnavibhramaḥ}}
\SaBlock{\SaNum{3-493}{४९३}{0}%
\SaPair{विच्छिन्ने दर्शने चाक्षादविच्छिन्नाधिरोपणम् ।}{vicchinne darśane cākṣād avicchinnādhiropaṇam}%
\SaPair{नाक्षात्सर्वाक्षबुद्धीनां वितथत्वप्रसङ्गतः ॥}{nākṣāt sarvākṣabuddhīnāṃ vitathatvaprasaṅgataḥ}}
\bookmark[dest=sa3-494,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2415}\unichar{2410}}%
\SaBlock{\SaNum{3-494}{४९४}{1}%
\SaPair{सर्वान्त्योऽपि हि वर्णात्मा निमेषतुलितस्थितिः ।}{sarvāntyo 'pi hi varṇātmā nimeṣatulitasthitiḥ}%
\SaPair{स च क्रमादनेकाणुसम्बन्धेन नितिष्ठति ॥}{sa ca kramād anekāṇusambandhena nitiṣṭhati}}
\SaBlock{\SaNum{3-495}{४९५}{1}%
\SaPair{एकाण्वत्ययकालश्च कालोऽल्पीयान्क्षणो मतः ।}{ekāṇvatyayakālaś ca kālo 'lpīyān kṣaṇo mataḥ}%
\SaPair{बुद्धिश्च क्षणिका तस्मात्क्रमाद्वर्णान्प्रपद्यते ॥}{buddhiś ca kṣaṇikā tasmāt kramād varṇān prapadyate}}
\SaBlock{\SaNum{3-496}{४९६}{1}%
\SaPair{इति वर्णेषु रूपादावविच्छिन्नावभासिनी ।}{iti varṇeṣu rūpādāv avicchinnāvabhāsinī}%
\SaPair{विच्छिन्नाप्यन्यया बुद्धिः सर्वा स्याद्वितथार्थिका ॥}{vicchinnāpy anyayā buddhiḥ sarvā syād vitathārthikā}}
\SaBlock{\SaNum{3-497}{४९७}{1}%
\SaPair{घटनं यच्च भावानामन्यत्रेन्द्रियविभ्रमात् ।}{ghaṭanaṃ yac ca bhāvānām anyatrendriyavibhramāt}%
\SaPair{भेदालक्षणविभ्रान्तं स्मरणं तद्विकल्पकम् ॥}{bhedālakṣaṇavibhrāntaṃ smaraṇaṃ tad vikalpakam}}
\SaBlock{\SaNum{3-498}{४९८}{1}%
\SaPair{तस्य स्पष्टावभासित्वं जल्पसंसर्गिणः कुतः ।}{tasya spaṣṭāvabhāsitvaṃ jalpasaṃsargiṇaḥ kutaḥ}%
\SaPair{नाक्षग्राह्येऽस्ति शब्दानां योजनेति विवेचितम् ॥}{nākṣagrāhye 'sti śabdānāṃ yojaneti vivecitam}}
\SaBlock{\SaNum{3-499}{४९९}{1}%
\SaPair{विच्छिन्नं पश्यतोऽप्यक्षैर्घटयेद्यदि कल्पना ।}{vicchinnaṃ paśyato 'py akṣair ghaṭayed yadi kalpanā}%
\SaPair{अर्थस्य तत्संवित्तेश्च सततं भासमानयोः ॥}{arthasya tatsaṃvitteś ca satataṃ bhāsamānayoḥ}}
\SaBlock{\SaNum{3-500}{५००}{1}%
\SaPair{बाधकेऽसति सन्न्याये विच्छिन्न इति तत्कुतः ।}{bādhake 'sati sannyāye vicchinna iti tat kutaḥ}%
\SaPair{बुद्धीनां शक्तिनियमादिति चेत्स कुतो मतः ॥}{buddhīnāṃ śaktiniyamād iti cet sa kuto mataḥ}}
\SaBlock{\SaNum{3-501}{५०१}{1}%
\SaPair{युगपद्बुद्ध्यदृष्टेश्चेत्तदेवेदं विचार्यते ।}{yugapad buddhyadṛṣṭeś cet tad evedaṃ vicāryate}%
\SaPair{तासां समानजातीये सामर्थ्यनियमो भवेत् ॥}{tāsāṃ samānajātīye sāmarthyaniyamo bhavet}}
\bookmark[dest=sa3-502,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2406}\unichar{2408}}%
\SaBlock{\SaNum{3-502}{५०२}{1}%
\SaPair{तथा हि सम्यग्लक्ष्यन्ते विकल्पाः क्रमभाविनः ।}{tathā hi samyag lakṣyante vikalpāḥ kramabhāvinaḥ}%
\SaPair{एतेन यः समक्षेऽर्थे प्रत्यभिज्ञानकल्पनाम् ॥}{etena yaḥ samakṣe 'rthe pratyabhijñānakalpanām}}
\SaBlock{\SaNum{3-503}{५०३}{1}%
\SaPair{स्पष्टावभासां प्रत्यक्षां कल्पयेत्सोऽपि वारितः ।}{spaṣṭāvabhāsāṃ pratyakṣāṃ kalpayet so 'pi vāritaḥ}%
\SaPair{केशगोलकदीपादावपि स्पष्टावभासनात् ॥}{keśagolakadīpādāv api spaṣṭāvabhāsanāt}}
\SaBlock{\SaNum{3-504}{५०४}{0}%
\SaPair{प्रतीतभेदेऽप्यध्यक्षा धीः कथं तादृशी भवेत् ।}{pratītabhede 'py adhyakṣā dhīḥ kathaṃ tādṛśī bhavet}%
\SaPair{तस्मान्न प्रत्यभिज्ञानाद्वर्णाद्येकत्वनिश्चयः ॥}{tasmān na pratyabhijñānād varṇādyekatvaniścayaḥ}}
\SaBlock{\SaNum{3-505}{५०५}{1}%
\SaPair{पूर्वानुभूतस्मरणात्तद्धर्मारोपणाद्विना ।}{pūrvānubhūtasmaraṇāt taddharmāropaṇād vinā}%
\SaPair{स एवायमिति ज्ञानं नास्ति तच्चाक्षजे कुतः ॥}{sa evāyam iti jñānaṃ nāsti tac cākṣaje kutaḥ}}
\SaBlock{\SaNum{3-506}{५०६}{1}%
\SaPair{न चार्थज्ञानसंवित्त्योर्युगपत्सम्भवो यतः ।}{na cārthajñānasaṃvittyor yugapat sambhavo yataḥ}%
\SaPair{लक्ष्येते प्रतिभासौ द्वौ नार्थार्थज्ञानयोः पृथक् ॥}{lakṣyete pratibhāsau dvau nārthārthajñānayoḥ pṛthak}}
\SaBlock{\SaNum{3-507}{५०७}{1}%
\SaPair{न ह्यर्थाभासि च ज्ञानमर्थो बाह्यश्च केवलः ।}{na hy arthābhāsi ca jñānam artho bāhyaś ca kevalaḥ}%
\SaPair{एकाकारमतिग्राह्ये भेदाभावप्रसङ्गतः ॥}{ekākāramatigrāhye bhedābhāvaprasaṅgataḥ}}
\SaBlock{\SaNum{3-508}{५०८}{1}%
\SaPair{सूपलक्षेण भेदेन यौ संवित्तौ न लक्षितौ ।}{sūpalakṣeṇa bhedena yau saṃvittau na lakṣitau}%
\SaPair{अर्थार्थप्रत्ययौ पश्चात्स्मर्येते तौ पृथक्कथम् ॥}{arthārthapratyayau paścāt smaryete tau pṛthak katham}}
\SaBlock{\SaNum{3-509}{५०९}{0}%
\SaPair{क्रमेणानुभवोत्पादेऽप्यर्थार्थमनसोरयम् ।}{krameṇānubhavotpāde 'py arthārthamanasor ayam}%
\SaPair{प्रतिभासस्य नानात्वचोद्यदोषो दुरुद्धरः ॥}{pratibhāsasya nānātvacodyadoṣo duruddharaḥ}}
\bookmark[dest=sa3-P2,level=2]{\unichar{2346}\unichar{2381}\unichar{2352}\unichar{2332}\unichar{2381}\unichar{2334}\unichar{2366}\unichar{2325}\unichar{2352}\unichar{2327}\unichar{2369}\unichar{2346}\unichar{2381}\unichar{2340}\unichar{2307} \unichar{2408}}%
\Additional{प्रज्ञाकरगुप्तस्य श्लोकः}
\SaBlock{\SaNum{3-P2}{प्र२}{1}%
\SaPair{अर्थसंवेदनं तावत्ततोऽर्थाभासवेदनम् ।}{arthasaṃvedanaṃ tāvat tato 'rthābhāsavedanam}%
\SaPair{न हि संवेदनं शुद्धं भवेदर्थस्य वेदनम् ॥}{na hi saṃvedanaṃ śuddhaṃ bhaved arthasya vedanam}}
\vskip 6pt
\bookmark[dest=sa3-510,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2407}\unichar{2406}}%
\SaBlock{\SaNum{3-510}{५१०}{1}%
\SaPair{तथा हि नीलाद्याकार एक एकं च वेदनम् ।}{tathā hi nīlādyākāra eka ekaṃ ca vedanam}%
\SaPair{लक्ष्यते न तु नीलाभे वेदने वेदनं परम् ॥}{lakṣyate na tu nīlābhe vedane vedanaṃ param}}
\SaBlock{\SaNum{3-511}{५११}{1}%
\SaPair{ज्ञानान्तरेणानुभवो भवेत्तत्रापि च स्मृतिः ।}{jñānāntareṇānubhavo bhavet tatrāpi ca smṛtiḥ}%
\SaPair{दृष्टा तद्वेदनं केन तस्याप्यन्येन चेदिमाम् ॥}{dṛṣṭā tadvedanaṃ kena tasyāpy anyena ced imām}}
\SaBlock{\SaNum{3-512}{५१२}{0}%
\SaPair{मालां ज्ञानविदां कोऽयं जनयत्यनुबन्धिनीम् ।}{mālāṃ jñānavidāṃ ko 'yaṃ janayaty anubandhinīm}%
\SaPair{पूर्वा धीः सैव चेन्न स्यात्संचारो विषयान्तरे ॥}{pūrvā dhīḥ saiva cen na syāt saṃcāro viṣayāntare}}
\SaBlock{\SaNum{3-513}{५१३}{1}%
\SaPair{तां ग्राह्यलक्षणप्राप्तामासन्नां जनिकां धियम् ।}{tāṃ grāhyalakṣaṇaprāptām āsannāṃ janikāṃ dhiyam}%
\SaPair{अगृहीत्वोत्तरं ज्ञानं गृह्णीयादपरं कथम् ॥}{agṛhītvottaraṃ jñānaṃ gṛhṇīyād aparaṃ katham}}
\SaBlock{\SaNum{3-514}{५१४}{1}%
\SaPair{आत्मनि ज्ञानजनने स्वभावे नियतां च ताम् ।}{ātmani jñānajanane svabhāve niyatāṃ ca tām}%
\SaPair{को नामान्यो विबध्नीयाद्बहिरङ्गोऽन्तरङ्गिकाम् ॥}{ko nāmānyo vibadhnīyād bahiraṅgo 'ntaraṅgikām}}
\SaBlock{\SaNum{3-515}{५१५}{1}%
\SaPair{बाह्यः संनिहितोऽप्यर्थस्तां विबन्धुं हि न प्रभुः ।}{bāhyaḥ saṃnihito 'py arthas tāṃ vibandhuṃ hi na prabhuḥ}%
\SaPair{धियं नानुभवेत्कश्चिदन्यथार्थस्य संनिधौ ॥}{dhiyaṃ nānubhavet kaścid anyathārthasya saṃnidhau}}
\SaBlock{\SaNum{3-516}{५१६}{1}%
\SaPair{न चासंनिहितार्थास्ति दशा काचिदतो धियः ।}{na cāsaṃnihitārthāsti daśā kācid ato dhiyaḥ}%
\SaPair{उत्सन्नमूला स्मृतिरप्युत्सन्नेत्युज्ज्वलं मतम् ॥}{utsannamūlā smṛtir apy utsannety ujjvalaṃ matam}}
\SaBlock{\SaNum{3-517}{५१७}{1}%
\SaPair{अतीतादिविकल्पानां येषां नार्थस्य संनिधिः ।}{atītādivikalpānāṃ yeṣāṃ nārthasya saṃnidhiḥ}%
\SaPair{संचारकारणाभावादुत्सीदेदर्थचिन्तनम् ॥}{saṃcārakāraṇābhāvād utsīded arthacintanam}}
\bookmark[dest=sa3-518,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2407}\unichar{2414}}%
\SaBlock{\SaNum{3-518}{५१८}{0}%
\SaPair{आत्मनि ज्ञानजनने शक्तिसंक्षयतः शनैः ।}{ātmani jñānajanane śaktisaṃkṣayataḥ śanaiḥ}%
\SaPair{विषयान्तरसंचारो यदि सैवार्थधीः कुतः ॥}{viṣayāntarasaṃcāro yadi saivārthadhīḥ kutaḥ}}
\SaBlock{\SaNum{3-519}{५१९}{1}%
\SaPair{शक्तिक्षये पूर्वधियो न हि धीः प्राग्धिया विना ।}{śaktikṣaye pūrvadhiyo na hi dhīḥ prāgdhiyā vinā}%
\SaPair{अन्यार्थासक्तिविगुणे ज्ञाने ज्ञानोदयागतेः ॥}{anyārthāsaktiviguṇe jñāne jñānodayāgateḥ}}
\SaBlock{\SaNum{3-520}{५२०}{1}%
\SaPair{सकृद्विजातीयजातावप्येकेन पटीयसा ।}{sakṛd vijātīyajātāv apy ekena paṭīyasā}%
\SaPair{चित्तेनाहितवैगुण्यादालयान्नान्यसम्भवः ॥}{cittenāhitavaiguṇyād ālayān nānyasambhavaḥ}}
\SaBlock{\SaNum{3-521}{५२१}{1}%
\SaPair{नापेक्षेतान्यथा साम्यं मनोवृत्तेर्मनोऽन्तरम् ।}{nāpekṣetānyathā sāmyaṃ manovṛtter mano 'ntaram}%
\SaPair{मनोज्ञानक्रमोत्पत्तिरप्यपेक्षाप्रसाधनी ॥}{manojñānakramotpattir apy apekṣāprasādhanī}}
\SaBlock{\SaNum{3-522}{५२२}{1}%
\SaPair{एकत्वान्मनसोऽन्यस्मिन्सक्तस्यान्यागतेर्यदि ।}{ekatvān manaso 'nyasmin saktasyānyāgater yadi}%
\SaPair{ज्ञानान्तरस्यानुदयो न कदाचित्सहोदयात् ॥}{jñānāntarasyānudayo na kadācit sahodayāt}}
\SaBlock{\SaNum{3-523}{५२३}{1}%
\SaPair{समवृत्तौ च तुल्यत्वात्सर्वदान्यागतिर्भवेत् ।}{samavṛttau ca tulyatvāt sarvadānyāgatir bhavet}%
\SaPair{जन्म चात्ममनोयोगमात्रजानां सकृद्भवेत् ॥}{janma cātmamanoyogamātrajānāṃ sakṛd bhavet}}
\SaBlock{\SaNum{3-524}{५२४}{1}%
\SaPair{एकैव चेत्क्रियैकस्मात्किं दीपोऽनेकदर्शनः ।}{ekaiva cet kriyaikasmāt kiṃ dīpo 'nekadarśanaḥ}%
\SaPair{क्रमेणापि न शक्तं स्यात्पश्चादप्यविशेषतः ॥}{krameṇāpi na śaktaṃ syāt paścād apy aviśeṣataḥ}}
\SaBlock{\SaNum{3-525}{५२५}{1}%
\SaPair{अनेन देहपुरुषावुक्तौ संस्कारतो यदि ।}{anena dehapuruṣāv uktau saṃskārato yadi}%
\SaPair{नियमः स कुतः पश्चाद्बुद्धेश्चेदस्तु सम्मतम् ॥}{niyamaḥ sa kutaḥ paścād buddheś ced astu sammatam}}
\bookmark[dest=sa3-526,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2408}\unichar{2412}}%
\SaBlock{\SaNum{3-526}{५२६}{1}%
\SaPair{न ग्राह्यतान्या जननाज्जननं ग्राह्यलक्षणम् ।}{na grāhyatānyā jananāj jananaṃ grāhyalakṣaṇam}%
\SaPair{अग्राह्यं न हि तेजोऽस्ति न च सौक्ष्म्याद्यनंशके ॥}{agrāhyaṃ na hi tejo 'sti na ca saukṣmyādy anaṃśake}}
\SaBlock{\SaNum{3-527}{५२७}{1}%
\SaPair{ग्राह्यताशक्तिहानिः स्यान्नान्यस्य जननात्मनः ।}{grāhyatāśaktihāniḥ syān nānyasya jananātmanaḥ}%
\SaPair{ग्राह्यताया न खल्वन्यज्जननं ग्राह्यलक्षणे ॥}{grāhyatāyā na khalv anyaj jananaṃ grāhyalakṣaṇe}}
\SaBlock{\SaNum{3-528}{५२८}{1}%
\SaPair{साक्षान्न ह्यन्यथा बुद्धे रूपादिरुपकारकः ।}{sākṣān na hy anyathā buddhe rūpādir upakārakaḥ}%
\SaPair{ग्राह्यतालक्षणादन्यस्तद्भावनियमोऽस्य कः ॥}{grāhyatālakṣaṇād anyas tadbhāvaniyamo 'sya kaḥ}}
\SaBlock{\SaNum{3-529}{५२९}{1}%
\SaPair{बुद्धेरपि तदस्तीति सापि तत्त्वे व्यवस्थिता ।}{buddher api tad astīti sāpi tattve vyavasthitā}%
\SaPair{ग्राह्युपादानसंवित्ती चेतसो ग्राह्यलक्षणम् ॥}{grāhyupādānasaṃvittī cetaso grāhyalakṣaṇam}}
\SaBlock{\SaNum{3-530}{५३०}{1}%
\SaPair{रूपादेश्चेतसश्चैवमविशुद्धधियं प्रति ।}{rūpādeś cetasaś caivam aviśuddhadhiyaṃ prati}%
\SaPair{ग्राह्यलक्षणचिन्तेयमचिन्त्या योगिनां गतिः ॥}{grāhyalakṣaṇacinteyam acintyā yogināṃ gatiḥ}}
\SaBlock{\SaNum{3-531}{५३१}{1}%
\SaPair{तत्र सूक्ष्मादिभावेन ग्राह्यमग्राह्यतां व्रजेत् ।}{tatra sūkṣmādibhāvena grāhyam agrāhyatāṃ vrajet}%
\SaPair{रूपादि बुद्धेः किं जातं पश्चाद्यत्प्राङ्न विद्यते ॥}{rūpādi buddheḥ kiṃ jātaṃ paścād yat prāṅ na vidyate}}
\SaBlock{\SaNum{3-532}{५३२}{1}%
\SaPair{सति स्वधीग्रहे तस्माद्यैवानन्तरहेतुता ।}{sati svadhīgrahe tasmād yaivānantarahetutā}%
\SaPair{चेतसो ग्राह्यता सैव ततो नार्थान्तरे गतिः ॥}{cetaso grāhyatā saiva tato nārthāntare gatiḥ}}
\bookmark[dest=sa3-533,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2409}\unichar{2409}}%
\SaBlock{\SaNum{3-533}{५३३}{1}%
\SaPair{नानैकशक्त्यभावेऽपि भावो नानैककार्यकृत् ।}{nānaikaśaktyabhāve 'pi bhāvo nānaikakāryakṛt}%
\SaPair{प्रकृत्यैवेति गदितं नानैकस्मान्न चेद्भवेत् ॥}{prakṛtyaiveti gaditaṃ nānaikasmān na ced bhavet}}
\SaBlock{\SaNum{3-534}{५३४}{1}%
\SaPair{न किंचिदेकमेकस्मात्सामग्र्याः सर्वसम्भवः ।}{na kiṃcid ekam ekasmāt sāmagryāḥ sarvasambhavaḥ}%
\SaPair{एकं स्यादपि सामग्र्योरित्युक्तं तदनेककृत् ॥}{ekaṃ syād api sāmagryor ity uktaṃ tad anekakṛt}}
\SaBlock{\SaNum{3-535}{५३५}{1}%
\SaPair{अर्थं पूर्वं च विज्ञानं गृह्णीयाद्यदि धीः परा ।}{arthaṃ pūrvaṃ ca vijñānaṃ gṛhṇīyād yadi dhīḥ parā}%
\SaPair{पूर्वापरार्थभासित्वाच्चिन्तादावेकचेतसि ॥}{pūrvāparārthabhāsitvāc cintādāv ekacetasi}}
\SaBlock{\SaNum{3-536}{५३६}{1}%
\SaPair{अभिलापद्वयं नित्यं स्याद्दृष्टक्रममक्रमम् ।}{abhilāpadvayaṃ nityaṃ syād dṛṣṭakramam akramam}%
\SaPair{द्विर्द्विरेकं च भासेत भासनादात्मतद्विदोः ॥}{dvir dvir ekaṃ ca bhāseta bhāsanād ātmatadvidoḥ}}
\SaBlock{\SaNum{3-537}{५३७}{1}%
\SaPair{विषयान्तरसंचारे यद्यन्त्यं नानुभूयते ।}{viṣayāntarasaṃcāre yady antyaṃ nānubhūyate}%
\SaPair{परानुभूतिवत्सर्वाननुभूतिः प्रसज्यते ॥}{parānubhūtivat sarvānanubhūtiḥ prasajyate}}
\SaBlock{\SaNum{3-538}{५३८}{1}%
\SaPair{आत्मानुभूतं प्रत्यक्षं नानुभूतं परैर्यदि ।}{ātmānubhūtaṃ pratyakṣaṃ nānubhūtaṃ parair yadi}%
\SaPair{आत्मानुभूतिः सा सिद्धा कुतो येनैवमुच्यते ॥}{ātmānubhūtiḥ sā siddhā kuto yenaivam ucyate}}
\SaBlock{\SaNum{3-539}{५३९}{1}%
\SaPair{व्यक्तिहेत्वप्रसिद्धिः स्यान्न व्यक्तेर्व्यक्तमिच्छतः ।}{vyaktihetvaprasiddhiḥ syān na vyakter vyaktam icchataḥ}%
\SaPair{व्यक्त्यसिद्धावपि व्यक्तं यदि व्यक्तमिदं जगत् ॥}{vyaktyasiddhāv api vyaktaṃ yadi vyaktam idaṃ jagat}}

\bookmark[dest=partsa4,level=1]{\unichar{2330}\unichar{2340}\unichar{2369}\unichar{2352}\unichar{2381}\unichar{2341}\unichar{2307} \unichar{2346}\unichar{2352}\unichar{2367}\unichar{2330}\unichar{2381}\unichar{2331}\unichar{2375}\unichar{2342}\unichar{2307}   \unichar{2346}\unichar{2352}\unichar{2366}\unichar{2352}\unichar{2381}\unichar{2341}\unichar{2366}\unichar{2344}\unichar{2369}\unichar{2350}\unichar{2366}\unichar{2344}\unichar{2350}\unichar{2381}}%
\SaChapter{4}{चतुर्थः परिच्छेदः}{परार्थानुमानम्}
\bookmark[dest=sa4-1,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}}%
\SaBlock{\SaNum{4-1}{१}{1}%
\SaPair{परस्य प्रतिपाद्यत्वाददृष्टोऽपि स्वयं परैः ।}{parasya pratipādyatvād adṛṣṭo 'pi svayaṃ paraiḥ}%
\SaPair{दृष्टः साधनमित्येके तत्क्षेपायात्मदृग्वचः ॥}{dṛṣṭaḥ sādhanam ity eke tatkṣepāyātmadṛgvacaḥ}}
\SaBlock{\SaNum{4-2}{२}{1}%
\SaPair{अनुमाविषये नेष्टं परीक्षितपरिग्रहात् ।}{anumāviṣaye neṣṭaṃ parīkṣitaparigrahāt}%
\SaPair{वाचः प्रामाण्यमस्मिन्हि नानुमानं प्रवर्तते ॥}{vācaḥ prāmāṇyam asmin hi nānumānaṃ pravartate}}
\SaBlock{\SaNum{4-3}{३}{1}%
\SaPair{बाधनायागमस्योक्तेः साधनस्य परं प्रति ।}{bādhanāyāgamasyokteḥ sādhanasya paraṃ prati}%
\SaPair{सोऽप्रमाणं तदासिद्धं तत्सिद्धमखिलं ततः ॥}{so 'pramāṇaṃ tadāsiddhaṃ tatsiddham akhilaṃ tataḥ}}
\SaBlock{\SaNum{4-4}{४}{0}%
\SaPair{तदागमवतः सिद्धं यदि कस्य क आगमः ।}{tadāgamavataḥ siddhaṃ yadi kasya ka āgamaḥ}%
\SaPair{बाध्यमानः प्रमाणेन स सिद्धः कथमागमः ॥}{bādhyamānaḥ pramāṇena sa siddhaḥ katham āgamaḥ}}
\SaBlock{\SaNum{4-5}{५}{0}%
\SaPair{तद्विरुद्धाभ्युपगमस्तेनैव च कथं भवेत् ।}{tadviruddhābhyupagamas tenaiva ca kathaṃ bhavet}%
\SaPair{तदन्योपगमे तस्य त्यागाङ्गस्याप्रमाणता ॥}{tadanyopagame tasya tyāgāṅgasyāpramāṇatā}}
\SaBlock{\SaNum{4-6}{६}{1}%
\SaPair{तत्कस्मात्साधनं नोक्तं स्वप्रतीतिर्यदुद्भवा ।}{tat kasmāt sādhanaṃ noktaṃ svapratītir yadudbhavā}%
\SaPair{युक्त्या ययागमो ग्राह्यो ग्राहिकास्यापि सा न किम् ॥}{yuktyā yayāgamo grāhyo grāhikāsyāpi sā na kim}}
\SaBlock{\SaNum{4-7}{७}{1}%
\SaPair{प्राकृतस्य सतः प्राग्यैः प्रतिपत्त्यक्षसम्भवौ ।}{prākṛtasya sataḥ prāg yaiḥ pratipattyakṣasambhavau}%
\SaPair{साधनैः साधनान्यर्थशक्तिज्ञानेऽस्य तान्यलम् ॥}{sādhanaiḥ sādhanāny arthaśaktijñāne 'sya tāny alam}}
\SaBlock{\SaNum{4-8}{८}{1}%
\SaPair{विच्छिन्नानुगमा ये च सामान्येनाप्यगोचराः ।}{vicchinnānugamā ye ca sāmānyenāpy agocarāḥ}%
\SaPair{साध्यसाधनचिन्तास्ति न तेष्वर्थेषु काचन ॥}{sādhyasādhanacintāsti na teṣv artheṣu kācana}}
\bookmark[dest=sa4-9,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2415}}%
\SaBlock{\SaNum{4-9}{९}{1}%
\SaPair{पुंसामभिप्रायवशात्तत्त्वातत्त्वव्यवस्थितौ ।}{puṃsām abhiprāyavaśāt tattvātattvavyavasthitau}%
\SaPair{लुप्तौ हेतुतदाभासौ तस्य वस्त्वसमाश्रयात् ॥}{luptau hetutadābhāsau tasya vastvasamāśrayāt}}
\SaBlock{\SaNum{4-10}{१०}{1}%
\SaPair{सन्नर्थो ज्ञानसापेक्षो नासन्ज्ञानेन साधकः ।}{sann artho jñānasāpekṣo nāsan jñānena sādhakaḥ}%
\SaPair{सतोऽपि वस्त्वसंश्लिष्टासद्गत्या सदृशी गतिः ॥}{sato 'pi vastvasaṃśliṣṭāsadgatyā sadṛśī gatiḥ}}
\SaBlock{\SaNum{4-11}{११}{0}%
\SaPair{लिङ्गं स्वभावः कार्यं वा दृश्यादर्शनमेव वा ।}{liṅgaṃ svabhāvaḥ kāryaṃ vā dṛśyādarśanam eva vā}%
\SaPair{सम्बद्धं वस्तुतः सिद्धं तदसिद्धं किमात्मनः ॥}{sambaddhaṃ vastutaḥ siddhaṃ tad asiddhaṃ kim ātmanaḥ}}
\SaBlock{\SaNum{4-12}{१२}{1}%
\SaPair{परेणाप्यन्यतो गन्तुमयुक्तं परकल्पितैः ।}{pareṇāpy anyato gantum ayuktaṃ parakalpitaiḥ}%
\SaPair{प्रसङ्गो द्वयसम्बन्धादेकाभावेऽन्यहानये ॥}{prasaṅgo dvayasambandhād ekābhāve 'nyahānaye}}
\SaBlock{\SaNum{4-13}{१३}{1}%
\SaPair{तदर्थग्रहणं शब्दकल्पनारोपितात्मनाम् ।}{tadarthagrahaṇaṃ śabdakalpanāropitātmanām}%
\SaPair{अलिङ्गत्वप्रसिद्ध्यर्थमर्थादर्थप्रसिद्धितः ॥}{aliṅgatvaprasiddhyartham arthād arthaprasiddhitaḥ}}
\SaBlock{\SaNum{4-14}{१४}{1}%
\SaPair{कल्पनागमयोः कर्तुरिच्छामात्रानुरोधतः ।}{kalpanāgamayoḥ kartur icchāmātrānurodhataḥ}%
\SaPair{वस्तुनश्चान्यथा भावात्तत्कृता व्यभिचारिणः ॥}{vastunaś cānyathā bhāvāt tatkṛtā vyabhicāriṇaḥ}}
\bookmark[dest=sa4-15,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2411}}%
\SaBlock{\SaNum{4-15}{१५}{0}%
\SaPair{अर्थादर्थगतेः शक्तिः पक्षहेत्वभिधानयोः ।}{arthād arthagateḥ śaktiḥ pakṣahetvabhidhānayoḥ}%
\SaPair{नार्थे तेन तयोर्नास्ति स्वतः साधनसंस्थितिः ॥}{nārthe tena tayor nāsti svataḥ sādhanasaṃsthitiḥ}}
\SaBlock{\SaNum{4-16}{१६}{0}%
\SaPair{तत्पक्षवचनं वक्तुरभिप्रायनिवेदने ।}{tat pakṣavacanaṃ vaktur abhiprāyanivedane}%
\SaPair{प्रमाणं संशयोत्पत्तेस्ततः साक्षान्न साधनम् ॥}{pramāṇaṃ saṃśayotpattes tataḥ sākṣān na sādhanam}}
\SaBlock{\SaNum{4-17}{१७}{0}%
\SaPair{साध्यस्यैवाभिधानेन पारंपर्येण नाप्यलम् ।}{sādhyasyaivābhidhānena pāraṃparyeṇa nāpy alam}%
\SaPair{शक्तस्य सूचकं हेतुवचोऽशक्तमपि स्वयम् ॥}{śaktasya sūcakaṃ hetuvaco 'śaktam api svayam}}
\SaBlock{\SaNum{4-18}{१८}{0}%
\SaPair{हेत्वर्थविषयत्वेन तदशक्तोक्तिरीरिता ।}{hetvarthaviṣayatvena tadaśaktoktir īritā}%
\SaPair{शक्तिस्तस्यापि चेद्धेतुवचनस्य प्रवर्तनात् ॥}{śaktis tasyāpi ced dhetuvacanasya pravartanāt}}
\SaBlock{\SaNum{4-19}{१९}{1}%
\SaPair{तत्संशयेन जिज्ञासोर्भवेत्प्रकरणाश्रयः ।}{tatsaṃśayena jijñāsor bhavet prakaraṇāśrayaḥ}%
\SaPair{विपक्षोपगमेऽप्येतत्तुल्यमित्यनवस्थितिः ॥}{vipakṣopagame 'py etat tulyam ity anavasthitiḥ}}
\SaBlock{\SaNum{4-20}{२०}{1}%
\SaPair{अन्तरङ्गं तु सामर्थ्यं त्रिषु रूपेषु संस्थितम् ।}{antaraṅgaṃ tu sāmarthyaṃ triṣu rūpeṣu saṃsthitam}%
\SaPair{तत्र स्मृतिसमाधानं तद्वचस्येव संस्थितम् ॥}{tatra smṛtisamādhānaṃ tadvacasy eva saṃsthitam}}
\SaBlock{\SaNum{4-21}{२१}{1}%
\SaPair{अख्यापिते हि विषये हेतुवृत्तेरसम्भवात् ।}{akhyāpite hi viṣaye hetuvṛtter asambhavāt}%
\SaPair{विषयख्यापनादेव सिद्धौ चेत्तस्य शक्तता ॥}{viṣayakhyāpanād eva siddhau cet tasya śaktatā}}
\SaBlock{\SaNum{4-22}{२२}{1}%
\SaPair{व्याप्तिपूर्वे विनाप्यस्मात्कृतकः शब्द ईदृशाः ।}{vyāptipūrve vināpy asmāt kṛtakaḥ śabda īdṛśāḥ}%
\SaPair{सर्वेऽनित्या इति प्रोक्तेऽप्यर्थात्तन्नाशधीर्भवेत् ॥}{sarve 'nityā iti prokte 'py arthāt tannāśadhīr bhavet}}
\SaBlock{\SaNum{4-23}{२३}{1}%
\SaPair{अनुक्तावपि पक्षस्य सिद्धेरप्रतिबन्धतः ।}{anuktāv api pakṣasya siddher apratibandhataḥ}%
\SaPair{त्रिष्वन्यतमरूपस्यैवानुक्तिर्न्यूनतोदिता ॥}{triṣv anyatamarūpasyaivānuktir nyūnatoditā}}
\SaBlock{\SaNum{4-24}{२४}{1}%
\SaPair{साध्योक्तिं वा प्रतिज्ञां स वदन्दोषैर्न युज्यते ।}{sādhyoktiṃ vā pratijñāṃ sa vadan doṣair na yujyate}%
\SaPair{साधनाधिकृतेरेव हेत्वाभासाप्रसङ्गतः ॥}{sādhanādhikṛter eva hetvābhāsāprasaṅgataḥ}}
\SaBlock{\SaNum{4-25}{२५}{1}%
\SaPair{अविशेषोक्तिरप्येकजातीये संशयावहा ।}{aviśeṣoktir apy ekajātīye saṃśayāvahā}%
\SaPair{अन्यथा सर्वसाध्योक्तेः प्रतिज्ञात्वं प्रसज्यते ॥}{anyathā sarvasādhyokteḥ pratijñātvaṃ prasajyate}}
\SaBlock{\SaNum{4-26}{२६}{1}%
\SaPair{सिद्धोक्तेः साधनत्वाच्चेत्परस्यापि न दुष्यति ।}{siddhokteḥ sādhanatvāc cet parasyāpi na duṣyati}%
\SaPair{इदानीं साध्यनिर्देशः साधनावयवः कथम् ॥}{idānīṃ sādhyanirdeśaḥ sādhanāvayavaḥ katham}}
\SaBlock{\SaNum{4-27}{२७}{1}%
\SaPair{साभासोक्त्याद्युपक्षेपपरिहारविडम्बना ।}{sābhāsoktyādyupakṣepaparihāraviḍambanā}%
\SaPair{असम्बद्धा तथा ह्येष न न्याय इति सूचितम् ॥}{asambaddhā tathā hy eṣa na nyāya iti sūcitam}}
\bookmark[dest=sa4-28,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2414}}%
\SaBlock{\SaNum{4-28}{२८}{1}%
\SaPair{गम्यार्थत्वेऽपि साध्योक्तेरसम्मोहाय लक्षणम् ।}{gamyārthatve 'pi sādhyokter asammohāya lakṣaṇam}%
\SaPair{तच्चतुर्लक्षणं रूपनिपातेष्टस्वयम्पदैः ॥}{tac caturlakṣaṇaṃ rūpanipāteṣṭasvayampadaiḥ}}
\SaBlock{\SaNum{4-29}{२९}{1}%
\SaPair{असिद्धासाधनार्थोक्तवाद्यभ्युपगमग्रहः ।}{asiddhāsādhanārthoktavādyabhyupagamagrahaḥ}%
\SaPair{अनुक्तोऽपीच्छया व्याप्तः साध्य आत्मार्थवन्मतः ॥}{anukto 'pīcchayā vyāptaḥ sādhya ātmārthavan mataḥ}}
\SaBlock{\SaNum{4-30}{३०}{1}%
\SaPair{सर्वान्येष्टनिवृत्तावप्याशङ्कास्थानवारणम् ।}{sarvānyeṣṭanivṛttāv apy āśaṅkāsthānavāraṇam}%
\SaPair{वृत्तौ स्वयंश्रुतेः प्राह कृता चैषा तदर्थिका ॥}{vṛttau svayaṃśruteḥ prāha kṛtā caiṣā tadarthikā}}
\SaBlock{\SaNum{4-31}{३१}{1}%
\SaPair{विशेषस्तद्व्यपेक्षातः कथितो धर्मधर्मिणोः ।}{viśeṣas tadvyapekṣātaḥ kathito dharmadharmiṇoḥ}%
\SaPair{अनुक्तावपि वाञ्छाया भवेत्प्रकरणाद्गतिः ॥}{anuktāv api vāñchāyā bhavet prakaraṇād gatiḥ}}
\SaBlock{\SaNum{4-32}{३२}{1}%
\SaPair{अनन्वयोऽपि दृष्टान्ते दोषस्तस्य यथोदितः ।}{ananvayo 'pi dṛṣṭānte doṣas tasya yathoditaḥ}%
\SaPair{आत्मा परश्चेत्सोऽसिद्ध इति तत्रेष्टघातकृत् ॥}{ātmā paraś cet so 'siddha iti tatreṣṭaghātakṛt}}
\SaBlock{\SaNum{4-33}{३३}{1}%
\SaPair{साधनं यद्विवादेन न्यस्तं तच्चेन्न साध्यते ।}{sādhanaṃ yadvivādena nyastaṃ tac cen na sādhyate}%
\SaPair{किं साध्यमन्यथानिष्टं भवेद्वैफल्यमेव वा ॥}{kiṃ sādhyam anyathāniṣṭaṃ bhaved vaiphalyam eva vā}}
\bookmark[dest=sa4-34,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2409}\unichar{2410}}%
\SaBlock{\SaNum{4-34}{३४}{1}%
\SaPair{सद्वितीयप्रयोगेषु निरन्वयविरुद्धते ।}{sadvitīyaprayogeṣu niranvayaviruddhate}%
\SaPair{एतेन कथिते साध्यं सामान्येनाथ सम्मतम् ॥}{etena kathite sādhyaṃ sāmānyenātha sammatam}}
\SaBlock{\SaNum{4-35}{३५}{1}%
\SaPair{तदेवार्थान्तराभावाद्देहानाप्तौ न सिध्यति ।}{tad evārthāntarābhāvād dehānāptau na sidhyati}%
\SaPair{वाच्यशून्यं प्रलपतां तदेतज्जाड्यचिन्तितम् ॥}{vācyaśūnyaṃ pralapatāṃ tad etaj jāḍyacintitam}}
\SaBlock{\SaNum{4-36}{३६}{0}%
\SaPair{तुल्यं नाशेऽपि चेच्छब्दघटभेदेन कल्पने ।}{tulyaṃ nāśe 'pi cec chabdaghaṭabhedena kalpane}%
\SaPair{न सिद्धेन विनाशेन तद्वतः साधनाद्ध्वनेः ॥}{na siddhena vināśena tadvataḥ sādhanād dhvaneḥ}}
\SaBlock{\SaNum{4-37}{३७}{0}%
\SaPair{तथार्थान्तरभावे स्यात्तद्वान्कुम्भोऽप्यनित्यता ।}{tathārthāntarabhāve syāt tadvān kumbho 'py anityatā}%
\SaPair{विशिष्टा ध्वनिनान्वेति नो चेन्नायोगवारणात् ॥}{viśiṣṭā dhvaninānveti no cen nāyogavāraṇāt}}
\SaBlock{\SaNum{4-38}{३८}{1}%
\SaPair{द्विविधो हि व्यवच्छेदो वियोगापरयोगयोः ।}{dvividho hi vyavacchedo viyogāparayogayoḥ}%
\SaPair{व्यवच्छेदादयोगे तु वार्ये नानन्वयागमः ॥}{vyavacchedād ayoge tu vārye nānanvayāgamaḥ}}
\SaBlock{\SaNum{4-39}{३९}{0}%
\SaPair{सामान्यमेव तत्साध्यं न च सिद्धप्रसाधनम् ।}{sāmānyam eva tat sādhyaṃ na ca siddhaprasādhanam}%
\SaPair{विशिष्टं धर्मिणा तच्च न निरन्वयदोषवत् ॥}{viśiṣṭaṃ dharmiṇā tac ca na niranvayadoṣavat}}
\SaBlock{\SaNum{4-40}{४०}{1}%
\SaPair{एतेन धर्मिधर्माभ्यां विशिष्टौ धर्मधर्मिणौ ।}{etena dharmidharmābhyāṃ viśiṣṭau dharmadharmiṇau}%
\SaPair{प्रत्याख्यातो निराकुर्वन्धर्मिण्येवमसाधनात् ॥}{pratyākhyāto nirākurvan dharmiṇy evam asādhanāt}}
\SaBlock{\SaNum{4-41}{४१}{1}%
\SaPair{समुदायापवादो हि न धर्मिणि विरुध्यते ।}{samudāyāpavādo hi na dharmiṇi virudhyate}%
\SaPair{साध्यं यतस्तथा नेष्टं साध्यो धर्मोऽत्र केवलः ॥}{sādhyaṃ yatas tathā neṣṭaṃ sādhyo dharmo 'tra kevalaḥ}}
\bookmark[dest=sa4-42,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2410}\unichar{2408}}%
\SaBlock{\SaNum{4-42}{४२}{1}%
\SaPair{एकस्य धर्मिणः शास्त्रे नानाधर्मस्थितावपि ।}{ekasya dharmiṇaḥ śāstre nānādharmasthitāv api}%
\SaPair{साध्यः स्यादात्मनैवेष्ट इत्युपात्ता स्वयंश्रुतिः ॥}{sādhyaḥ syād ātmanaiveṣṭa ity upāttā svayaṃśrutiḥ}}
\SaBlock{\SaNum{4-43}{४३}{0}%
\SaPair{शास्त्राभ्युपगमादेव सर्वादानात्प्रबाधने ।}{śāstrābhyupagamād eva sarvādānāt prabādhane}%
\SaPair{तत्रैकस्यापि दोषः स्याद्यदि हेतुप्रतिज्ञयोः ॥}{tatraikasyāpi doṣaḥ syād yadi hetupratijñayoḥ}}
\SaBlock{\SaNum{4-44}{४४}{1}%
\SaPair{शब्दनाशे प्रसाध्ये स्याद्गन्धे भूगुणताक्षतेः ।}{śabdanāśe prasādhye syād gandhe bhūguṇatākṣateḥ}%
\SaPair{हेतुर्विरुद्धोऽप्रकृतेर्नो चेदन्यत्र सा समा ॥}{hetur viruddho 'prakṛter no ced anyatra sā samā}}
\SaBlock{\SaNum{4-45}{४५}{0}%
\SaPair{अथात्र धर्मी प्रकृतस्तत्र शास्त्रार्थबाधनम् ।}{athātra dharmī prakṛtas tatra śāstrārthabādhanam}%
\SaPair{अथ वादीष्टतां ब्रूयाद्धर्मिधर्मादिसाधनैः ॥}{atha vādīṣṭatāṃ brūyād dharmidharmādisādhanaiḥ}}
\SaBlock{\SaNum{4-46}{४६}{1}%
\SaPair{कैश्चित्प्रकरणैरिच्छा भवेत्सा गम्यते च तैः ।}{kaiścit prakaraṇair icchā bhavet sā gamyate ca taiḥ}%
\SaPair{बलात्तवेच्छेयमिति व्यक्तमीश्वरचेष्टितम् ॥}{balāt taveccheyam iti vyaktam īśvaraceṣṭitam}}
\SaBlock{\SaNum{4-47}{४७}{1}%
\SaPair{वदन्नकार्यलिङ्गां तां व्यभिचारेण बाध्यते ।}{vadann akāryaliṅgāṃ tāṃ vyabhicāreṇa bādhyate}%
\SaPair{अनान्तरीयके चार्थे बाधितेऽन्यस्य का क्षतिः ॥}{anāntarīyake cārthe bādhite 'nyasya kā kṣatiḥ}}
\SaBlock{\SaNum{4-48}{४८}{1}%
\SaPair{उक्तं च नागमापेक्षमनुमानं स्वगोचरे ।}{uktaṃ ca nāgamāpekṣam anumānaṃ svagocare}%
\SaPair{सिद्धं तेन सुसिद्धं तन्न तदा शास्त्रमीक्ष्यते ॥}{siddhaṃ tena susiddhaṃ tan na tadā śāstram īkṣyate}}
\SaBlock{\SaNum{4-49}{४९}{1}%
\SaPair{वादत्यागस्तदा स्याच्चेन्न तदानभ्युपायतः ।}{vādatyāgas tadā syāc cen na tadānabhyupāyataḥ}%
\SaPair{उपायो ह्यभ्युपायेऽयमनङ्गं स तदापि सन् ॥}{upāyo hy abhyupāye 'yam anaṅgaṃ sa tadāpi san}}
\SaBlock{\SaNum{4-50}{५०}{1}%
\SaPair{तथा विशुद्धे विषयद्वये शास्त्रपरिग्रहम् ।}{tathā viśuddhe viṣayadvaye śāstraparigraham}%
\SaPair{चिकीर्षोः स हि कालः स्यात्तदा शास्त्रेण बाधनम् ॥}{cikīrṣoḥ sa hi kālaḥ syāt tadā śāstreṇa bādhanam}}
\SaBlock{\SaNum{4-51}{५१}{1}%
\SaPair{तद्विरोधेन चिन्तायास्तत्सिद्धार्थेष्वयोगतः ।}{tadvirodhena cintāyās tatsiddhārtheṣv ayogataḥ}%
\SaPair{तृतीयस्थानसंक्रान्तौ न्याय्यः शास्त्रपरिग्रहः ॥}{tṛtīyasthānasaṃkrāntau nyāyyaḥ śāstraparigrahaḥ}}
\SaBlock{\SaNum{4-52}{५२}{1}%
\SaPair{तत्रापि साध्यधर्मस्य नान्तरीयकबाधनम् ।}{tatrāpi sādhyadharmasya nāntarīyakabādhanam}%
\SaPair{परिहार्यं न चान्येषामनवस्थाप्रसङ्गतः ॥}{parihāryaṃ na cānyeṣām anavasthāprasaṅgataḥ}}
\bookmark[dest=sa4-53,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2411}\unichar{2409}}%
\SaBlock{\SaNum{4-53}{५३}{1}%
\SaPair{केनेयं सर्वचिन्तासु शास्त्रं ग्राह्यमिति स्थितिः ।}{keneyaṃ sarvacintāsu śāstraṃ grāhyam iti sthitiḥ}%
\SaPair{कृतेदानीमसिद्धान्तैर्ग्राह्यो धूमेन नानलः ॥}{kṛtedānīm asiddhāntair grāhyo dhūmena nānalaḥ}}
\SaBlock{\SaNum{4-54}{५४}{1}%
\SaPair{रिक्तस्य जन्तोर्जातस्य गुणदोषमपश्यतः ।}{riktasya jantor jātasya guṇadoṣam apaśyataḥ}%
\SaPair{विलब्धा बत केनामी सिद्धान्तविषमग्रहाः ॥}{vilabdhā bata kenāmī siddhāntaviṣamagrahāḥ}}
\SaBlock{\SaNum{4-55}{५५}{0}%
\SaPair{यदि साधन एकत्र सर्वं शास्त्रं निदर्शने ।}{yadi sādhana ekatra sarvaṃ śāstraṃ nidarśane}%
\SaPair{दर्शयेत्साधनं स्यादित्येषा लोकोत्तरा स्थितिः ॥}{darśayet sādhanaṃ syād ity eṣā lokottarā sthitiḥ}}
\SaBlock{\SaNum{4-56}{५६}{0}%
\SaPair{असम्बद्धस्य धर्मस्य किमसिद्धौ न सिध्यति ।}{asambaddhasya dharmasya kim asiddhau na sidhyati}%
\SaPair{हेतुस्तत्साधनायोक्तः किं दुष्टस्तत्र सिध्यति ॥}{hetus tatsādhanāyoktaḥ kiṃ duṣṭas tatra sidhyati}}
\SaBlock{\SaNum{4-57}{५७}{1}%
\SaPair{धर्माननुपनीयैव दृष्टान्ते धर्मिणोऽखिलान् ।}{dharmān anupanīyaiva dṛṣṭānte dharmiṇo 'khilān}%
\SaPair{वाग्धूमादेर्जनोऽन्वेति चैतन्यदहनादिकम् ॥}{vāgdhūmāder jano 'nveti caitanyadahanādikam}}
\SaBlock{\SaNum{4-58}{५८}{1}%
\SaPair{स्वभावं कारणं वार्थोऽव्यभिचारेण साधयन् ।}{svabhāvaṃ kāraṇaṃ vārtho 'vyabhicāreṇa sādhayan}%
\SaPair{कस्यचिद्वादबाधायां स्वभावान्न निवर्तते ॥}{kasyacid vādabādhāyāṃ svabhāvān na nivartate}}
\SaBlock{\SaNum{4-59}{५९}{0}%
\SaPair{प्रपद्यमानश्चान्यस्तं नान्तरीयकमीप्सितैः ।}{prapadyamānaś cānyas taṃ nāntarīyakam īpsitaiḥ}%
\SaPair{साध्यार्थैर्हेतुना तेन कथमप्रतिपादितः ॥}{sādhyārthair hetunā tena katham apratipāditaḥ}}
\SaBlock{\SaNum{4-60}{६०}{1}%
\SaPair{उक्तोऽनुक्तोऽपि वा हेतुर्विरोद्धा वादिनोऽत्र किम् ।}{ukto 'nukto 'pi vā hetur viroddhā vādino 'tra kim}%
\SaPair{न हि तस्योक्तिदोषेण स जातः शास्त्रबाधनः ॥}{na hi tasyoktidoṣeṇa sa jātaḥ śāstrabādhanaḥ}}
\SaBlock{\SaNum{4-61}{६१}{1}%
\SaPair{बाधकस्याभिधानाच्चेद्दोषो यदि वदेन्न सः ।}{bādhakasyābhidhānāc ced doṣo yadi vaden na saḥ}%
\SaPair{किं न बाधेत सोऽकुर्वन्नयुक्तं केन दुष्यति ॥}{kiṃ na bādheta so 'kurvann ayuktaṃ kena duṣyati}}
\SaBlock{\SaNum{4-62}{६२}{1}%
\SaPair{अन्येषु हेत्वाभासेषु स्वेष्टस्यैवाप्रसाधनात् ।}{anyeṣu hetvābhāseṣu sveṣṭasyaivāprasādhanāt}%
\SaPair{दुष्येद्व्यर्थाभिधानेन नात्र तस्य प्रसाधनात् ॥}{duṣyed vyarthābhidhānena nātra tasya prasādhanāt}}
\SaBlock{\SaNum{4-63}{६३}{0}%
\SaPair{यदि किंचित्क्वचिच्छास्त्रे न युक्तं प्रतिषिध्यते ।}{yadi kiṃcit kvacic chāstre na yuktaṃ pratiṣidhyate}%
\SaPair{ब्रुवाणो युक्तमप्यन्यदिति राजकुलस्थितिः ॥}{bruvāṇo yuktam apy anyad iti rājakulasthitiḥ}}
\SaBlock{\SaNum{4-64}{६४}{1}%
\SaPair{सर्वानर्थान्समीकृत्य वक्तुं शक्यं न साधनम् ।}{sarvān arthān samīkṛtya vaktuṃ śakyaṃ na sādhanam}%
\SaPair{सर्वत्र तेनोत्सन्नेयं साध्यसाधनसंस्थितिः ॥}{sarvatra tenotsanneyaṃ sādhyasādhanasaṃsthitiḥ}}
\bookmark[dest=sa4-65,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2412}\unichar{2411}}%
\SaBlock{\SaNum{4-65}{६५}{1}%
\SaPair{विरुद्धयोरेकधर्मिण्ययोगादस्तु बाधनम् ।}{viruddhayor ekadharmiṇy ayogād astu bādhanam}%
\SaPair{विरुद्धैकान्तिके नात्र तद्वदस्ति विरोधिता ॥}{viruddhaikāntike nātra tadvad asti virodhitā}}
\SaBlock{\SaNum{4-66}{६६}{1}%
\SaPair{अबाध्यबाधकत्वेऽपि तयोः शास्त्रार्थविप्लवात् ।}{abādhyabādhakatve 'pi tayoḥ śāstrārthaviplavāt}%
\SaPair{असम्बन्धेऽपि बाधा चेत्स्यात्सर्वं सर्वबाधनम् ॥}{asambandhe 'pi bādhā cet syāt sarvaṃ sarvabādhanam}}
\SaBlock{\SaNum{4-67}{६७}{1}%
\SaPair{सम्बन्धस्तेन तत्रैव बाधनादस्ति चेदसत् ।}{sambandhas tena tatraiva bādhanād asti ced asat}%
\SaPair{हेतोः सर्वस्य चिन्त्यत्वात्स्वसाध्ये गुणदोषयोः ॥}{hetoḥ sarvasya cintyatvāt svasādhye guṇadoṣayoḥ}}
\SaBlock{\SaNum{4-68}{६८}{1}%
\SaPair{नान्तरीयकता साध्ये सम्बन्धः सेह नेक्ष्यते ।}{nāntarīyakatā sādhye sambandhaḥ seha nekṣyate}%
\SaPair{केवलं शास्त्रपीडेह दोषः सान्यकृते समा ॥}{kevalaṃ śāstrapīḍeha doṣaḥ sānyakṛte samā}}
\SaBlock{\SaNum{4-69}{६९}{1}%
\SaPair{शास्त्राभ्युपगमात्साध्यः शास्त्रदृष्टोऽखिलो यदि ।}{śāstrābhyupagamāt sādhyaḥ śāstradṛṣṭo 'khilo yadi}%
\SaPair{प्रतिज्ञासिद्धदृष्टान्तहेतुवादः प्रसज्यते ॥}{pratijñāsiddhadṛṣṭāntahetuvādaḥ prasajyate}}
\SaBlock{\SaNum{4-70}{७०}{0}%
\SaPair{उक्तयोः साधनत्वेन नो चेदीप्सितवादतः ।}{uktayoḥ sādhanatvena no ced īpsitavādataḥ}%
\SaPair{न्यायप्राप्तं न साध्यत्वं वचनाद्विनिवर्तते ॥}{nyāyaprāptaṃ na sādhyatvaṃ vacanād vinivartate}}
\SaBlock{\SaNum{4-71}{७१}{0}%
\SaPair{अनीप्सितमसाध्यं चेद्वादिनान्योऽप्यनीप्सितः ।}{anīpsitam asādhyaṃ ced vādinānyo 'py anīpsitaḥ}%
\SaPair{धर्मोऽसाध्यस्तदासाध्यं बाधमानं विरोधि किम् ॥}{dharmo 'sādhyas tadāsādhyaṃ bādhamānaṃ virodhi kim}}
\SaBlock{\SaNum{4-72}{७२}{1}%
\SaPair{पक्षलक्षणबाह्यार्थः स्वयंशब्दोऽप्यनर्थकः ।}{pakṣalakṣaṇabāhyārthaḥ svayaṃśabdo 'py anarthakaḥ}%
\SaPair{शास्त्रेष्विच्छाप्रवृत्त्यर्थो यदि शङ्का कुतो न्वियम् ॥}{śāstreṣv icchāpravṛttyartho yadi śaṅkā kuto nv iyam}}
\SaBlock{\SaNum{4-73}{७३}{1}%
\SaPair{सोऽनिषिद्धः प्रमाणेन गृह्णन्केन निवार्यते ।}{so 'niṣiddhaḥ pramāṇena gṛhṇan kena nivāryate}%
\SaPair{निषिद्धश्चेत्प्रमाणेन वाचा केन प्रवर्त्यते ॥}{niṣiddhaś cet pramāṇena vācā kena pravartyate}}
\SaBlock{\SaNum{4-74}{७४}{1}%
\SaPair{पूर्वमप्येष सिद्धान्तं स्वेच्छयैव गृहीतवान् ।}{pūrvam apy eṣa siddhāntaṃ svecchayaiva gṛhītavān}%
\SaPair{कथंचिदन्यं स पुनर्ग्रहीतुं लभते न किम् ॥}{kathaṃcid anyaṃ sa punar grahītuṃ labhate na kim}}
\SaBlock{\SaNum{4-75}{७५}{1}%
\SaPair{दृष्टेर्विप्रतिपत्तीनामत्राकार्षीत्स्वयंश्रुतिम् ।}{dṛṣṭer vipratipattīnām atrākārṣīt svayaṃśrutim}%
\SaPair{इष्टाक्षतिमसाध्यत्वमनवस्थां च दर्शयन् ॥}{iṣṭākṣatim asādhyatvam anavasthāṃ ca darśayan}}
\bookmark[dest=sa4-76,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2413}\unichar{2412}}%
\SaBlock{\SaNum{4-76}{७६}{1}%
\SaPair{समयाहितभेदस्य परिहारेण धर्मिणः ।}{samayāhitabhedasya parihāreṇa dharmiṇaḥ}%
\SaPair{प्रसिद्धस्य गृहीत्यर्थं जगादान्यः स्वयंश्रुतिम् ॥}{prasiddhasya gṛhītyarthaṃ jagādānyaḥ svayaṃśrutim}}
\SaBlock{\SaNum{4-77}{७७}{0}%
\SaPair{विचारप्रस्तुतेरेव प्रसिद्धः सिद्ध आश्रयः ।}{vicāraprastuter eva prasiddhaḥ siddha āśrayaḥ}%
\SaPair{स्वेच्छाकल्पितभेदेषु पदार्थेष्वविवादतः ॥}{svecchākalpitabhedeṣu padārtheṣv avivādataḥ}}
\SaBlock{\SaNum{4-78}{७८}{0}%
\SaPair{असाध्यतामथ प्राह सिद्धादेशेन धर्मिणः ।}{asādhyatām atha prāha siddhādeśena dharmiṇaḥ}%
\SaPair{स्वरूपेणैव निर्देश्य इत्यनेनैव तद्गतम् ॥}{svarūpeṇaiva nirdeśya ity anenaiva tad gatam}}
\SaBlock{\SaNum{4-79}{७९}{0}%
\SaPair{सिद्धसाधनरूपेण निर्देशस्य हि सम्भवे ।}{siddhasādhanarūpeṇa nirdeśasya hi sambhave}%
\SaPair{साध्यत्वेनैव निर्देश्य इतीदं फलवद्भवेत् ॥}{sādhyatvenaiva nirdeśya itīdaṃ phalavad bhavet}}
\SaBlock{\SaNum{4-80}{८०}{1}%
\SaPair{अनुमानस्य सामान्यविषयत्वं च वर्णितम् ।}{anumānasya sāmānyaviṣayatvaṃ ca varṇitam}%
\SaPair{इहैवं न ह्यनुक्तेऽपि किंचित्पक्षे विरुध्यते ॥}{ihaivaṃ na hy anukte 'pi kiṃcit pakṣe virudhyate}}
\SaBlock{\SaNum{4-81}{८१}{1}%
\SaPair{कुर्याच्चेद्धर्मिणं साध्यं ततः किं तन्न शक्यते ।}{kuryāc ced dharmiṇaṃ sādhyaṃ tataḥ kiṃ tan na śakyate}%
\SaPair{कस्माद्धेत्वन्वयाभावान्ननु दोषस्तयोरयम् ॥}{kasmād dhetvanvayābhāvān nanu doṣas tayor ayam}}
\SaBlock{\SaNum{4-82}{८२}{1}%
\SaPair{उत्तरावयवापेक्षो न दोषः पक्ष इष्यते ।}{uttarāvayavāpekṣo na doṣaḥ pakṣa iṣyate}%
\SaPair{तथा हेत्वादिदोषोऽपि पक्षदोषः प्रसज्यते ॥}{tathā hetvādidoṣo 'pi pakṣadoṣaḥ prasajyate}}
\SaBlock{\SaNum{4-83}{८३}{1}%
\SaPair{सर्वैः पक्षस्य बाधातस्तस्मात्तन्मात्रसङ्गिनः ।}{sarvaiḥ pakṣasya bādhātas tasmāt tanmātrasaṅginaḥ}%
\SaPair{पक्षदोषा मता नान्ये प्रत्यक्षादिविरोधवत् ॥}{pakṣadoṣā matā nānye pratyakṣādivirodhavat}}
\bookmark[dest=sa4-84,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2414}\unichar{2410}}%
\SaBlock{\SaNum{4-84}{८४}{0}%
\SaPair{हेत्वादिलक्षणैर्बाध्यं मुक्त्वा पक्षस्य लक्षणम् ।}{hetvādilakṣaṇair bādhyaṃ muktvā pakṣasya lakṣaṇam}%
\SaPair{उच्यते परिहारार्थमव्याप्तिव्यतिरेकयोः ॥}{ucyate parihārārtham avyāptivyatirekayoḥ}}
\SaBlock{\SaNum{4-85}{८५}{1}%
\SaPair{स्वयंनिपातरूपाख्या व्यतिरेकस्य बाधिकाः ।}{svayaṃnipātarūpākhyā vyatirekasya bādhikāḥ}%
\SaPair{सहानिराकृतेनेष्टश्रुतिरव्याप्तिबाधनी ॥}{sahānirākṛteneṣṭaśrutir avyāptibādhanī}}
\SaBlock{\SaNum{4-86}{८६}{1}%
\SaPair{साध्याभ्युपगमः पक्षलक्षणं तेष्वपक्षता ।}{sādhyābhyupagamaḥ pakṣalakṣaṇaṃ teṣv apakṣatā}%
\SaPair{निराकृते बाधनतः शेषेऽलक्षणवृत्तितः ॥}{nirākṛte bādhanataḥ śeṣe 'lakṣaṇavṛttitaḥ}}
\SaBlock{\SaNum{4-87}{८७}{1}%
\SaPair{स्वयमिष्टाभिधानेन गतार्थेऽप्यवधारणे ।}{svayam iṣṭābhidhānena gatārthe 'py avadhāraṇe}%
\SaPair{कृत्यान्तेनाभिसम्बन्धादुक्तं कालान्तरच्छिदे ॥}{kṛtyāntenābhisambandhād uktaṃ kālāntaracchide}}
\SaBlock{\SaNum{4-88}{८८}{1}%
\SaPair{इहानङ्गमिषेर्निष्ठा तेनेप्सितपदे पुनः ।}{ihānaṅgam iṣer niṣṭhā tenepsitapade punaḥ}%
\SaPair{अङ्गमेव तयाऽसिद्धहेत्वादि प्रतिषिध्यते ॥}{aṅgam eva tayā 'siddhahetvādi pratiṣidhyate}}
\SaBlock{\SaNum{4-89}{८९}{1}%
\SaPair{अवाचकत्वाच्चायुक्तं तेनेष्टं स्वयमात्मना ।}{avācakatvāc cāyuktaṃ teneṣṭaṃ svayam ātmanā}%
\SaPair{अनपेक्ष्याखिलं शास्त्रं तदभीष्टस्य साध्यता ॥}{anapekṣyākhilaṃ śāstraṃ tadabhīṣṭasya sādhyatā}}
\SaBlock{\SaNum{4-90}{९०}{1}%
\SaPair{तेनानभीष्टसंसृष्टस्येष्टस्यापि हि बाधने ।}{tenānabhīṣṭasaṃsṛṣṭasyeṣṭasyāpi hi bādhane}%
\SaPair{यथा साध्यमबाधातः पक्षहेतू न दुष्यतः ॥}{yathā sādhyam abādhātaḥ pakṣahetū na duṣyataḥ}}
\bookmark[dest=sa4-91,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2415}\unichar{2407}}%
\SaBlock{\SaNum{4-91}{९१}{1}%
\SaPair{अनिषिद्धः प्रमाणाभ्यां स चोपगम इष्यते ।}{aniṣiddhaḥ pramāṇābhyāṃ sa copagama iṣyate}%
\SaPair{सन्दिग्धे हेतुवचनाद्व्यस्तो हेतोरनाश्रयः ॥}{sandigdhe hetuvacanād vyasto hetor anāśrayaḥ}}
\SaBlock{\SaNum{4-92}{९२}{1}%
\SaPair{अनुमानस्य भेदेन सा बाधोक्ता चतुर्विधा ।}{anumānasya bhedena sā bādhoktā caturvidhā}%
\SaPair{तत्राभ्युपायः कार्याङ्गं स्वभावाङ्गं जगत्स्थितिः ॥}{tatrābhyupāyaḥ kāryāṅgaṃ svabhāvāṅgaṃ jagatsthitiḥ}}
\SaBlock{\SaNum{4-93}{९३}{1}%
\SaPair{आत्मा परो वाभिमतो भूतनिश्चययुक्तवाक् ।}{ātmā paro vābhimato bhūtaniścayayuktavāk}%
\SaPair{आप्तः स्ववचनं शास्त्रं चैकमुक्तं समत्वतः ॥}{āptaḥ svavacanaṃ śāstraṃ caikam uktaṃ samatvataḥ}}
\SaBlock{\SaNum{4-94}{९४}{1}%
\SaPair{यथात्मनोऽप्रमाणत्वे वचनं न प्रवर्तते ।}{yathātmano 'pramāṇatve vacanaṃ na pravartate}%
\SaPair{शास्त्रदृष्टे तथा नार्थे विचारस्तदनाश्रये ॥}{śāstradṛṣṭe tathā nārthe vicāras tadanāśraye}}
\SaBlock{\SaNum{4-95}{९५}{0}%
\SaPair{तत्प्रस्तावाश्रयत्वे हि शास्त्रं बाधकमित्यमुम् ।}{tatprastāvāśrayatve hi śāstraṃ bādhakam ity amum}%
\SaPair{वक्तुमर्थं स्ववाचास्य सहोक्तिः साम्यदृष्टये ॥}{vaktum arthaṃ svavācāsya sahoktiḥ sāmyadṛṣṭaye}}
\SaBlock{\SaNum{4-96}{९६}{1}%
\SaPair{उदाहरणमप्यत्र सदृशं तेन वर्णितम् ।}{udāharaṇam apy atra sadṛśaṃ tena varṇitam}%
\SaPair{प्रमाणानामभावे हि शास्त्रवाचोरयोगतः ॥}{pramāṇānām abhāve hi śāstravācor ayogataḥ}}
\SaBlock{\SaNum{4-97}{९७}{1}%
\SaPair{स्ववाग्विरोधे विस्पष्टमुदाहरणमागमे ।}{svavāgvirodhe vispaṣṭam udāharaṇam āgame}%
\SaPair{दिङ्मात्रदर्शनं तत्र प्रेत्य धर्मोऽसुखप्रदः ॥}{diṅmātradarśanaṃ tatra pretya dharmo 'sukhapradaḥ}}
\SaBlock{\SaNum{4-98}{९८}{1}%
\SaPair{शास्त्रिणोऽप्यतदालम्बे विरुद्धोक्तौ तु वस्तुनि ।}{śāstriṇo 'py atadālambe viruddhoktau tu vastuni}%
\SaPair{न बाधा प्रतिबन्धः स्यात्तुल्यकक्ष्यतया द्वयोः ॥}{na bādhā pratibandhaḥ syāt tulyakakṣyatayā dvayoḥ}}
\SaBlock{\SaNum{4-99}{९९}{1}%
\SaPair{यथा स्ववाचि तच्चास्य तदा स्ववचनात्मकम् ।}{yathā svavāci tac cāsya tadā svavacanātmakam}%
\SaPair{तयोः प्रमाणं यस्यास्ति तत्स्यादन्यस्य बाधकम् ॥}{tayoḥ pramāṇaṃ yasyāsti tat syād anyasya bādhakam}}
\SaBlock{\SaNum{4-100}{१००}{1}%
\SaPair{प्रतिज्ञामनुमानं वा प्रतिज्ञापेतयुक्तिका ।}{pratijñām anumānaṃ vā pratijñāpetayuktikā}%
\SaPair{तुल्यकक्ष्या यथार्थं वा बाधेत कथमन्यथा ॥}{tulyakakṣyā yathārthaṃ vā bādheta katham anyathā}}
\SaBlock{\SaNum{4-101}{१०१}{1}%
\SaPair{प्रामाण्यमागमानां च प्रागेव विनिवारितम् ।}{prāmāṇyam āgamānāṃ ca prāg eva vinivāritam}%
\SaPair{अभ्युपायविचारेषु तस्माद्दोषोऽयमिष्यते ॥}{abhyupāyavicāreṣu tasmād doṣo 'yam iṣyate}}
\SaBlock{\SaNum{4-102}{१०२}{1}%
\SaPair{तस्माद्विषयभेदस्य दर्शनाय पृथक्कृतः ।}{tasmād viṣayabhedasya darśanāya pṛthak kṛtaḥ}%
\SaPair{अनुमानाबहिर्भूतोऽप्यभ्युपायः प्रबाधनात् ॥}{anumānābahirbhūto 'py abhyupāyaḥ prabādhanāt}}
\SaBlock{\SaNum{4-103}{१०३}{1}%
\SaPair{अन्यथातिप्रसङ्गः स्याद्व्यर्थता वा पृथक्कृतेः ।}{anyathātiprasaṅgaḥ syād vyarthatā vā pṛthak kṛteḥ}%
\SaPair{भेदो वाङ्मात्रवचने प्रतिबन्धः स्ववाच्यपि ॥}{bhedo vāṅmātravacane pratibandhaḥ svavācy api}}
\SaBlock{\SaNum{4-104}{१०४}{1}%
\SaPair{तेनाभ्युपगमाच्छास्त्रं प्रमाणं सर्ववस्तुषु ।}{tenābhyupagamāc chāstraṃ pramāṇaṃ sarvavastuṣu}%
\SaPair{बाधकं यदि नेच्छेत्स बाधकं किं पुनर्भवेत् ॥}{bādhakaṃ yadi necchet sa bādhakaṃ kiṃ punar bhavet}}
\SaBlock{\SaNum{4-105}{१०५}{1}%
\SaPair{स्ववाग्विरोधेऽभेदः स्यात्स्ववाक्शास्त्रविरोधयोः ।}{svavāgvirodhe 'bhedaḥ syāt svavākśāstravirodhayoḥ}%
\SaPair{पुरुषेच्छाकृता चास्य परिपूर्णा प्रमाणता ॥}{puruṣecchākṛtā cāsya paripūrṇā pramāṇatā}}
\SaBlock{\SaNum{4-106}{१०६}{1}%
\SaPair{तस्मात्प्रसिद्धेष्वर्थेषु शास्त्रत्यागेऽपि न क्षतिः ।}{tasmāt prasiddheṣv artheṣu śāstratyāge 'pi na kṣatiḥ}%
\SaPair{परोक्षेष्वागमानिष्टौ न चिन्तैव प्रवर्तते ॥}{parokṣeṣv āgamāniṣṭau na cintaiva pravartate}}
\SaBlock{\SaNum{4-107}{१०७}{1}%
\SaPair{विरोधोद्भावनप्राया परीक्षाप्यत्र तद्यथा ।}{virodhodbhāvanaprāyā parīkṣāpy atra tad yathā}%
\SaPair{अधर्ममूलं रागादि स्नानं चाधर्मशोधनम् ॥}{adharmamūlaṃ rāgādi snānaṃ cādharmaśodhanam}}
\SaBlock{\SaNum{4-108}{१०८}{1}%
\SaPair{शास्त्रं यत्सिद्धया युक्त्या स्ववाचा च न बाध्यते ।}{śāstraṃ yat siddhayā yuktyā svavācā ca na bādhyate}%
\SaPair{दृष्टेऽदृष्टेऽपि तद्ग्राह्यमिति चिन्ता प्रवर्तते ॥}{dṛṣṭe 'dṛṣṭe 'pi tad grāhyam iti cintā pravartate}}
\bookmark[dest=sa4-109,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2406}\unichar{2415}}%
\SaBlock{\SaNum{4-109}{१०९}{1}%
\SaPair{अर्थेष्वप्रतिषिद्धत्वात्पुरुषेच्छानुरोधिनः ।}{artheṣv apratiṣiddhatvāt puruṣecchānurodhinaḥ}%
\SaPair{इष्टशब्दाभिधेयत्वस्याप्तोऽत्राक्षतवाग्जनः ॥}{iṣṭaśabdābhidheyatvasyāpto 'trākṣatavāg janaḥ}}
\SaBlock{\SaNum{4-110}{११०}{1}%
\SaPair{उक्तः प्रसिद्धशब्देन धर्मस्तद्व्यवहारजः ।}{uktaḥ prasiddhaśabdena dharmas tadvyavahārajaḥ}%
\SaPair{प्रत्यक्षादिमिता मानश्रुत्यारोपेण सूचिताः ॥}{pratyakṣādimitā mānaśrutyāropeṇa sūcitāḥ}}
\SaBlock{\SaNum{4-111}{१११}{1}%
\SaPair{तदाश्रयभुवामिच्छावर्तित्वादनिषेधिनाम् ।}{tadāśrayabhuvām icchāvartitvād aniṣedhinām}%
\SaPair{कृतानामकृतानां च योग्यं विश्वं स्वभावतः ॥}{kṛtānām akṛtānāṃ ca yogyaṃ viśvaṃ svabhāvataḥ}}
\SaBlock{\SaNum{4-112}{११२}{1}%
\SaPair{अर्थमात्रानुरोधिन्या भाविन्या भूतयापि वा ।}{arthamātrānurodhinyā bhāvinyā bhūtayāpi vā}%
\SaPair{बाध्यते प्रतिरुन्धानः शब्दयोग्यतया तया ॥}{bādhyate pratirundhānaḥ śabdayogyatayā tayā}}
\SaBlock{\SaNum{4-113}{११३}{1}%
\SaPair{तद्योग्यताबलादेव वस्तुतो घटितो ध्वनिः ।}{tadyogyatābalād eva vastuto ghaṭito dhvaniḥ}%
\SaPair{सर्वोऽस्यामप्रतीतेऽपि तस्मिंस्तत्सिद्धता ततः ॥}{sarvo 'syām apratīte 'pi tasmiṃs tatsiddhatā tataḥ}}
\SaBlock{\SaNum{4-114}{११४}{1}%
\SaPair{असाधारणता न स्याद्बाधाहेतोरिहान्यथा ।}{asādhāraṇatā na syād bādhāhetor ihānyathā}%
\SaPair{तन्निषेधोऽनुमानात्स्याच्छब्दार्थेऽनक्षवृत्तितः ॥}{tanniṣedho 'numānāt syāc chabdārthe 'nakṣavṛttitaḥ}}
\SaBlock{\SaNum{4-115}{११५}{1}%
\SaPair{असाधारणता तत्र हेतूनां यत्र नान्वयि ।}{asādhāraṇatā tatra hetūnāṃ yatra nānvayi}%
\SaPair{सत्त्वमित्यप्युदाहारो हेतोरेवंफलो मतः ॥}{sattvam ity apy udāhāro hetor evaṃphalo mataḥ}}
\SaBlock{\SaNum{4-116}{११६}{1}%
\SaPair{संकेतसंश्रयाः शब्दाः स चेच्छामात्रसंश्रयः ।}{saṃketasaṃśrayāḥ śabdāḥ sa cecchāmātrasaṃśrayaḥ}%
\SaPair{नासिद्धिः शब्दसिद्धानामिति शाब्दप्रसिद्धवाक् ॥}{nāsiddhiḥ śabdasiddhānām iti śābdaprasiddhavāk}}
\SaBlock{\SaNum{4-117}{११७}{1}%
\SaPair{अनुमानप्रसाध्येषु विरुद्धाव्यभिचारिणः ।}{anumānaprasādhyeṣu viruddhāvyabhicāriṇaḥ}%
\SaPair{अभावं दर्शयत्येवं प्रतीतेरनुमात्वतः ॥}{abhāvaṃ darśayaty evaṃ pratīter anumātvataḥ}}
\SaBlock{\SaNum{4-118}{११८}{1}%
\SaPair{अथ वा ब्रुवतो लोकस्यानुमाभाव उच्यते ।}{atha vā bruvato lokasyānumābhāva ucyate}%
\SaPair{किं तेन भिन्नविषया प्रतीतिरनुमानतः ॥}{kiṃ tena bhinnaviṣayā pratītir anumānataḥ}}
\SaBlock{\SaNum{4-119}{११९}{1}%
\SaPair{तेनानुमानाद्वस्तूनां सदसत्तानुरोधिनः ।}{tenānumānād vastūnāṃ sadasattānurodhinaḥ}%
\SaPair{भिन्नस्यातद्वशाद्वृत्तिस्तदिच्छाजेति सूचितम् ॥}{bhinnasyātadvaśād vṛttis tadicchājeti sūcitam}}
\bookmark[dest=sa4-120,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2408}\unichar{2406}}%
\SaBlock{\SaNum{4-120}{१२०}{1}%
\SaPair{चन्द्रतां शशिनोऽनिच्छन्कां प्रतीतिं स वाञ्छति ।}{candratāṃ śaśino 'nicchan kāṃ pratītiṃ sa vāñchati}%
\SaPair{इति तं प्रत्यदृष्टान्तं तदसाधारणं मतम् ॥}{iti taṃ praty adṛṣṭāntaṃ tad asādhāraṇaṃ matam}}
\SaBlock{\SaNum{4-121}{१२१}{1}%
\SaPair{नोदाहरणमेवेदमधिकृत्येदमुच्यते ।}{nodāharaṇam evedam adhikṛtyedam ucyate}%
\SaPair{लक्षणत्वात्तथाऽवृक्षो धात्रीत्युक्तौ च बाधनात् ॥}{lakṣaṇatvāt tathā 'vṛkṣo dhātrīty uktau ca bādhanāt}}
\SaBlock{\SaNum{4-122}{१२२}{1}%
\SaPair{अत्रापि लोके दृष्टत्वात्कर्पूररजतादिषु ।}{atrāpi loke dṛṣṭatvāt karpūrarajatādiṣu}%
\SaPair{समयाद्वर्तमानस्य काऽसाधारणताभिधा ॥}{samayād vartamānasya kā 'sādhāraṇatābhidhā}}
\SaBlock{\SaNum{4-123}{१२३}{1}%
\SaPair{यदि तस्य क्वचित्सिध्येत्सिद्धं वस्तुबलेन तत् ।}{yadi tasya kvacit sidhyet siddhaṃ vastubalena tat}%
\SaPair{प्रतीतिसिद्धोपगमेऽशशिन्यप्यनिवारणात् ॥}{pratītisiddhopagame 'śaśiny apy anivāraṇāt}}
\SaBlock{\SaNum{4-124}{१२४}{1}%
\SaPair{तस्य वस्तुनि सिद्धस्य शशिन्यप्यनिवारणम् ।}{tasya vastuni siddhasya śaśiny apy anivāraṇam}%
\SaPair{तद्वस्त्वभावे शशिनि वारणेऽपि न दुष्यति ॥}{tadvastvabhāve śaśini vāraṇe 'pi na duṣyati}}
\SaBlock{\SaNum{4-125}{१२५}{1}%
\SaPair{तस्मादवस्तुनियतसंकेतध्वनिभाविनाम् ।}{tasmād avastuniyatasaṃketadhvanibhāvinām}%
\SaPair{योग्याः पदार्था धर्माणामिच्छाया अनिरोधनात् ॥}{yogyāḥ padārthā dharmāṇām icchāyā anirodhanāt}}
\SaBlock{\SaNum{4-126}{१२६}{1}%
\SaPair{तां योग्यतां निरुन्धानं संकेताप्रतिषेधजा ।}{tāṃ yogyatāṃ nirundhānaṃ saṃketāpratiṣedhajā}%
\SaPair{प्रतिहन्ति प्रतीताख्या योग्यताविषयानुमा ॥}{pratihanti pratītākhyā yogyatāviṣayānumā}}
\SaBlock{\SaNum{4-127}{१२७}{0}%
\SaPair{शब्दानामर्थनियमः संकेतानुविधायिनाम् ।}{śabdānām arthaniyamaḥ saṃketānuvidhāyinām}%
\SaPair{नेत्यनेनोक्तमत्रैषां प्रतिषेधो विरुध्यते ॥}{nety anenoktam atraiṣāṃ pratiṣedho virudhyate}}
\SaBlock{\SaNum{4-128}{१२८}{1}%
\SaPair{नैमित्तिक्याः श्रुतेरर्थमर्थं वा पारमार्थिकम् ।}{naimittikyāḥ śruter artham arthaṃ vā pāramārthikam}%
\SaPair{शब्दानां प्रतिरुन्धानो न बाध्यस्तेन वर्णितः ॥}{śabdānāṃ pratirundhāno na bādhyas tena varṇitaḥ}}
\SaBlock{\SaNum{4-129}{१२९}{1}%
\SaPair{तस्माद्विषयभेदस्य दर्शनाय पृथक्कृता ।}{tasmād viṣayabhedasya darśanāya pṛthak kṛtā}%
\SaPair{अनुमानाबहिर्भूता प्रतीतिरपि पूर्ववत् ॥}{anumānābahirbhūtā pratītir api pūrvavat}}
\SaBlock{\SaNum{4-130}{१३०}{1}%
\SaPair{सिद्धयोः पृथगाख्याने दर्शयंश्च प्रयोजनम् ।}{siddhayoḥ pṛthagākhyāne darśayaṃś ca prayojanam}%
\SaPair{एते सहेतुके प्राह नानुमाध्यक्षबाधने ॥}{ete sahetuke prāha nānumādhyakṣabādhane}}
\bookmark[dest=sa4-131,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2409}\unichar{2407}}%
\SaBlock{\SaNum{4-131}{१३१}{1}%
\SaPair{तत्राप्यध्यक्षबाधायां नानारूपतया ध्वनौ ।}{tatrāpy adhyakṣabādhāyāṃ nānārūpatayā dhvanau}%
\SaPair{प्रसिद्धस्य श्रुतौ रूपं यदेव प्रतिभासते ॥}{prasiddhasya śrutau rūpaṃ yad eva pratibhāsate}}
\SaBlock{\SaNum{4-132}{१३२}{1}%
\SaPair{अद्वयं शबलाभासस्यादृष्टेर्बुद्धिजन्मनः ।}{advayaṃ śabalābhāsasyādṛṣṭer buddhijanmanaḥ}%
\SaPair{तदर्थार्थोक्तिरस्यैव क्षेपेऽध्यक्षेण बाधनम् ॥}{tadarthārthoktir asyaiva kṣepe 'dhyakṣeṇa bādhanam}}
\SaBlock{\SaNum{4-133}{१३३}{1}%
\SaPair{तदेव रूपं तत्रार्थः शेषं व्यावृत्तिलक्षणम् ।}{tad eva rūpaṃ tatrārthaḥ śeṣaṃ vyāvṛttilakṣaṇam}%
\SaPair{अवस्तुरूपं सामान्यमतस्तन्नाक्षगोचरः ॥}{avasturūpaṃ sāmānyam atas tan nākṣagocaraḥ}}
\SaBlock{\SaNum{4-134}{१३४}{1}%
\SaPair{तेन सामान्यधर्माणामप्रत्यक्षत्वसिद्धितः ।}{tena sāmānyadharmāṇām apratyakṣatvasiddhitaḥ}%
\SaPair{प्रतिक्षेपेऽप्यबाधेति श्रावणोक्त्या प्रकाशितम् ॥}{pratikṣepe 'py abādheti śrāvaṇoktyā prakāśitam}}
\SaBlock{\SaNum{4-135}{१३५}{1}%
\SaPair{सर्वथाऽवाच्यरूपत्वात्सिद्ध्या तस्य समाश्रयात् ।}{sarvathā 'vācyarūpatvāt siddhyā tasya samāśrayāt}%
\SaPair{बाधनात्तद्बलेनोक्तः श्रावणेनाक्षगोचरः ॥}{bādhanāt tadbalenoktaḥ śrāvaṇenākṣagocaraḥ}}
\bookmark[dest=sa4-136,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2409}\unichar{2412}}%
\SaBlock{\SaNum{4-136}{१३६}{1}%
\SaPair{सर्वत्र वादिनो धर्मो यः स्वसाध्यतयेप्सितः ।}{sarvatra vādino dharmo yaḥ svasādhyatayepsitaḥ}%
\SaPair{तद्धर्मवति बाधा स्यान्नान्यधर्मेण धर्मिणि ॥}{taddharmavati bādhā syān nānyadharmeṇa dharmiṇi}}
\SaBlock{\SaNum{4-137}{१३७}{1}%
\SaPair{अन्यथास्योपरोधः को बाधितेऽन्यत्र धर्मिणि ।}{anyathāsyoparodhaḥ ko bādhite 'nyatra dharmiṇi}%
\SaPair{गतार्थे लक्षणेनास्मिन्स्वधर्मिवचनं पुनः ॥}{gatārthe lakṣaṇenāsmin svadharmivacanaṃ punaḥ}}
\SaBlock{\SaNum{4-138}{१३८}{0}%
\SaPair{बाधायां धर्मिणोऽपि स्याद्बाधेत्यस्य प्रसिद्धये ।}{bādhāyāṃ dharmiṇo 'pi syād bādhety asya prasiddhaye}%
\SaPair{आश्रयस्य विरोधेन तदाश्रितविरोधनात् ॥}{āśrayasya virodhena tadāśritavirodhanāt}}
\SaBlock{\SaNum{4-139}{१३९}{0}%
\SaPair{अन्यथैवंविधो धर्मः साध्य इत्यभिधानतः ।}{anyathaivaṃvidho dharmaḥ sādhya ity abhidhānataḥ}%
\SaPair{तद्बाधामेव मन्येत स्वधर्मिवचनं ततः ॥}{tadbādhām eva manyeta svadharmivacanaṃ tataḥ}}
\SaBlock{\SaNum{4-140}{१४०}{1}%
\SaPair{नन्वेतदप्यर्थसिद्धं सत्यं केचित्तु धर्मिणः ।}{nanv etad apy arthasiddhaṃ satyaṃ kecit tu dharmiṇaḥ}%
\SaPair{केवलस्योपरोधेऽपि दोषवत्तामुपागताः ॥}{kevalasyoparodhe 'pi doṣavattām upāgatāḥ}}
\SaBlock{\SaNum{4-141}{१४१}{1}%
\SaPair{यथा परैरनुत्पाद्यापूर्वरूपं न खादिकम् ।}{yathā parair anutpādyāpūrvarūpaṃ na khādikam}%
\SaPair{सकृच्छब्दाद्यहेतुत्वादित्युक्ते प्राह दूषकः ॥}{sakṛc chabdādyahetutvād ity ukte prāha dūṣakaḥ}}
\SaBlock{\SaNum{4-142}{१४२}{1}%
\SaPair{तद्वद्वस्तुस्वभावोऽसन्धर्मी व्योमादिरित्यपि ।}{tadvad vastusvabhāvo 'san dharmī vyomādir ity api}%
\SaPair{नैवमिष्टस्य साध्यस्य बाधा काचन विद्यते ॥}{naivam iṣṭasya sādhyasya bādhā kācana vidyate}}
\SaBlock{\SaNum{4-143}{१४३}{0}%
\SaPair{द्वयस्यापि हि साध्यत्वे साध्यधर्मोपरोधि यत् ।}{dvayasyāpi hi sādhyatve sādhyadharmoparodhi yat}%
\SaPair{बाधनं धर्मिणस्तत्र बाधेत्येतेन वर्णितम् ॥}{bādhanaṃ dharmiṇas tatra bādhety etena varṇitam}}
\SaBlock{\SaNum{4-144}{१४४}{1}%
\SaPair{तथैव धर्मिणोऽप्यत्र साध्यत्वात्केवलस्य न ।}{tathaiva dharmiṇo 'py atra sādhyatvāt kevalasya na}%
\SaPair{यद्येवमत्र बाधा स्यान्नान्यानुत्पाद्यशक्तिकः ॥}{yady evam atra bādhā syān nānyānutpādyaśaktikaḥ}}
\SaBlock{\SaNum{4-145}{१४५}{1}%
\SaPair{सकृच्छब्दाद्यहेतुत्वात्सुखादिरिति पूर्ववत् ।}{sakṛc chabdādyahetutvāt sukhādir iti pūrvavat}%
\SaPair{विरोधिता भवेदत्र हेतुरैकान्तिको यदि ॥}{virodhitā bhaved atra hetur aikāntiko yadi}}
\SaBlock{\SaNum{4-146}{१४६}{1}%
\SaPair{क्रमक्रियाऽनित्यतयोरविरोधाद्विपक्षतः ।}{kramakriyā'nityatayor avirodhād vipakṣataḥ}%
\SaPair{व्यावृत्तेः संशयादेष शेषवद्भेद इष्यते ॥}{vyāvṛtteḥ saṃśayād eṣa śeṣavadbheda iṣyate}}
\SaBlock{\SaNum{4-147}{१४७}{0}%
\SaPair{स्वयमिष्टो यतो धर्मः साध्यस्तस्मात्तदाश्रयः ।}{svayam iṣṭo yato dharmaḥ sādhyas tasmāt tadāśrayaḥ}%
\SaPair{बाध्यो न केवलो नान्यसंश्रयो वेति सूचितम् ॥}{bādhyo na kevalo nānyasaṃśrayo veti sūcitam}}
\SaBlock{\SaNum{4-148}{१४८}{1}%
\SaPair{स्वयंश्रुत्यान्यधर्माणां बाधाऽबाधेति कथ्यते ।}{svayaṃśrutyānyadharmāṇāṃ bādhā 'bādheti kathyate}%
\SaPair{तथा स्वधर्मिणान्यस्य धर्मिणोऽपीति कथ्यते ॥}{tathā svadharmiṇānyasya dharmiṇo 'pīti kathyate}}
\bookmark[dest=sa4-149,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2410}\unichar{2415}}%
\SaBlock{\SaNum{4-149}{१४९}{1}%
\SaPair{सर्वसाधनदोषेण पक्ष एवोपरुध्यते ।}{sarvasādhanadoṣeṇa pakṣa evoparudhyate}%
\SaPair{तथापि पक्षदोषत्वं प्रतिज्ञामात्रभाविनः ॥}{tathāpi pakṣadoṣatvaṃ pratijñāmātrabhāvinaḥ}}
\SaBlock{\SaNum{4-150}{१५०}{1}%
\SaPair{उत्तरावयवापेक्षो यो दोषः सोऽनुबध्यते ।}{uttarāvayavāpekṣo yo doṣaḥ so 'nubadhyate}%
\SaPair{तेनेत्युक्तमतोऽपक्षदोषोऽसिद्धाश्रयादिकः ॥}{tenety uktam ato 'pakṣadoṣo 'siddhāśrayādikaḥ}}
\SaBlock{\SaNum{4-151}{१५१}{1}%
\SaPair{धर्मिधर्मविशेषाणां स्वरूपस्य च धर्मिणः ।}{dharmidharmaviśeṣāṇāṃ svarūpasya ca dharmiṇaḥ}%
\SaPair{बाधा साध्याङ्गभूतानामनेनैवोपदर्शिता ॥}{bādhā sādhyāṅgabhūtānām anenaivopadarśitā}}
\bookmark[dest=sa4-152,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2411}\unichar{2408}}%
\SaBlock{\SaNum{4-152}{१५२}{1}%
\SaPair{तत्रोदाहृतिदिङ्मात्रमुच्यतेऽर्थस्य दृष्टये ।}{tatrodāhṛtidiṅmātram ucyate 'rthasya dṛṣṭaye}%
\SaPair{द्रव्यलक्षणयुक्तोऽन्यः संयोगेऽर्थोऽस्ति दृष्टिभाक् ॥}{dravyalakṣaṇayukto 'nyaḥ saṃyoge 'rtho 'sti dṛṣṭibhāk}}
\SaBlock{\SaNum{4-153}{१५३}{1}%
\SaPair{अदृश्यस्याविशिष्टस्य प्रतिज्ञा निष्प्रयोजना ।}{adṛśyasyāviśiṣṭasya pratijñā niṣprayojanā}%
\SaPair{इष्टो ह्यवयवी कार्यं दृष्ट्वादृश्येष्वसम्भवि ॥}{iṣṭo hy avayavī kāryaṃ dṛṣṭvādṛśyeṣv asambhavi}}
\SaBlock{\SaNum{4-154}{१५४}{1}%
\SaPair{अविशिष्टस्य चान्यस्य साधने सिद्धसाधनम् ।}{aviśiṣṭasya cānyasya sādhane siddhasādhanam}%
\SaPair{गुरुत्वाधोगती स्यातां यद्यस्य स्यात्तुलानतिः ॥}{gurutvādhogatī syātāṃ yady asya syāt tulānatiḥ}}
\SaBlock{\SaNum{4-155}{१५५}{1}%
\SaPair{तन्निर्गुणक्रियस्तस्मात्समवायि न कारणम् ।}{tan nirguṇakriyas tasmāt samavāyi na kāraṇam}%
\SaPair{तत एव न दृश्योऽसावदृष्टेः कार्यरूपयोः ॥}{tata eva na dṛśyo 'sāv adṛṣṭeḥ kāryarūpayoḥ}}
\SaBlock{\SaNum{4-156}{१५६}{1}%
\SaPair{तद्बाधान्यविशेषस्य नान्तरीयकभाविनः ।}{tad bādhānyaviśeṣasya nāntarīyakabhāvinaḥ}%
\SaPair{आ सूक्ष्माद्द्रव्यमालायास्तोल्यत्वादंशुपातवत् ॥}{ā sūkṣmād dravyamālāyās tolyatvād aṃśupātavat}}
\SaBlock{\SaNum{4-157}{१५७}{1}%
\SaPair{द्रव्यान्तरगुरुत्वस्य गतिर्नेत्यपरोऽब्रवीत् ।}{dravyāntaragurutvasya gatir nety aparo 'bravīt}%
\SaPair{तस्य क्रमेण संयुक्ते पांशुराशौ सकृद्युते ॥}{tasya krameṇa saṃyukte pāṃśurāśau sakṛd yute}}
\SaBlock{\SaNum{4-158}{१५८}{1}%
\SaPair{भेदः स्याद्गौरवे तस्मात्पृथक्सह च तोलिते ।}{bhedaḥ syād gaurave tasmāt pṛthak saha ca tolite}%
\SaPair{सुवर्णमाषकादीनां संख्यासाम्यं न युज्यते ॥}{suvarṇamāṣakādīnāṃ saṃkhyāsāmyaṃ na yujyate}}
\SaBlock{\SaNum{4-159}{१५९}{1}%
\SaPair{सर्षपादा महाराशेरुत्तरोत्तरवृद्धिमत् ।}{sarṣapād ā mahārāśer uttarottaravṛddhimat}%
\SaPair{गौरवं कार्यमालाया यदि नैवोपलभ्यते ॥}{gauravaṃ kāryamālāyā yadi naivopalabhyate}}
\SaBlock{\SaNum{4-160}{१६०}{1}%
\SaPair{आ सर्षपाद्गौरवं तु दुर्लक्षतममल्पकम् ।}{ā sarṣapād gauravaṃ tu durlakṣatamam alpakam}%
\SaPair{तोल्यं तत्कारणं कार्यगौरवानुपलक्षणात् ॥}{tolyaṃ tatkāraṇaṃ kāryagauravānupalakṣaṇāt}}
\SaBlock{\SaNum{4-161}{१६१}{1}%
\SaPair{नन्वदृष्टोऽंशुवत्सोऽर्थो न च तत्कार्यमीक्ष्यते ।}{nanv adṛṣṭo 'ṃśuvat so 'rtho na ca tatkāryam īkṣyate}%
\SaPair{गुरुत्वागतिवत्सर्वतद्गुणानुपलक्षणात् ॥}{gurutvāgativat sarvatadguṇānupalakṣaṇāt}}
\SaBlock{\SaNum{4-162}{१६२}{1}%
\SaPair{माषकादेरनाधिक्यमनतिः सोपलक्षणम् ।}{māṣakāder anādhikyam anatiḥ sopalakṣaṇam}%
\SaPair{यथास्वमक्षेणादृष्टे रूपादावधिकाधिके ॥}{yathāsvam akṣeṇādṛṣṭe rūpādāv adhikādhike}}
\SaBlock{\SaNum{4-163}{१६३}{1}%
\SaPair{अभ्युपायस्ववागादिबाधायाः सम्भवेन तु ।}{abhyupāyasvavāgādibādhāyāḥ sambhavena tu}%
\SaPair{उदाहरणमप्यन्यद्दिशा गम्यं यथोक्तया ॥}{udāharaṇam apy anyad diśā gamyaṃ yathoktayā}}
\bookmark[dest=sa4-164,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2412}\unichar{2410}}%
\SaBlock{\SaNum{4-164}{१६४}{1}%
\SaPair{त्रिकालविषयत्वात्तु कृत्यानामतथात्मकम् ।}{trikālaviṣayatvāt tu kṛtyānām atathātmakam}%
\SaPair{तथा परं प्रति न्यस्तं साध्यं नेष्टं तदापि तत् ॥}{tathā paraṃ prati nyastaṃ sādhyaṃ neṣṭaṃ tadāpi tat}}
\SaBlock{\SaNum{4-165}{१६५}{1}%
\SaPair{प्रत्यायनाधिकारे तु सर्वासिद्धावरोधिनी ।}{pratyāyanādhikāre tu sarvāsiddhāvarodhinī}%
\SaPair{यस्मात्साध्यश्रुतिर्नेष्टं विशेषमवलम्बते ॥}{yasmāt sādhyaśrutir neṣṭaṃ viśeṣam avalambate}}
\SaBlock{\SaNum{4-166}{१६६}{1}%
\SaPair{तेनाप्रसिद्धदृष्टान्तहेतूदाहरणं कृतम् ।}{tenāprasiddhadṛṣṭāntahetūdāharaṇaṃ kṛtam}%
\SaPair{अन्यथा शशशृङ्गादौ सर्वासिद्धेऽपि साध्यता ॥}{anyathā śaśaśṛṅgādau sarvāsiddhe 'pi sādhyatā}}
\SaBlock{\SaNum{4-167}{१६७}{1}%
\SaPair{सर्वस्य चाप्रसिद्धत्वात्कथञ्चित्तेन न क्षमाः ।}{sarvasya cāprasiddhatvāt kathañcit tena na kṣamāḥ}%
\SaPair{कर्मादिभेदोपक्षेपपरिहारा विवेचने ॥}{karmādibhedopakṣepaparihārā vivecane}}
\SaBlock{\SaNum{4-168}{१६८}{1}%
\SaPair{प्रागसिद्धस्वभावत्वात्साध्योऽवयव इत्यसत् ।}{prāg asiddhasvabhāvatvāt sādhyo 'vayava ity asat}%
\SaPair{तुल्या सिद्धान्तता ते हि येनोपगमलक्षणाः ॥}{tulyā siddhāntatā te hi yenopagamalakṣaṇāḥ}}
\SaBlock{\SaNum{4-169}{१६९}{1}%
\SaPair{समुदायस्य साध्यत्वेऽप्यन्योन्यस्य विशेषणम् ।}{samudāyasya sādhyatve 'py anyonyasya viśeṣaṇam}%
\SaPair{साध्यं द्वयं तदासिद्धं हेतुदृष्टान्तलक्षणम् ॥}{sādhyaṃ dvayaṃ tadāsiddhaṃ hetudṛṣṭāntalakṣaṇam}}
\SaBlock{\SaNum{4-170}{१७०}{1}%
\SaPair{असम्भवात्साध्यशब्दो धर्मिवृत्तिर्यदीष्यते ।}{asambhavāt sādhyaśabdo dharmivṛttir yadīṣyate}%
\SaPair{शास्त्रेणालं यथायोगं लोक एव प्रवर्तताम् ॥}{śāstreṇālaṃ yathāyogaṃ loka eva pravartatām}}
\SaBlock{\SaNum{4-171}{१७१}{1}%
\SaPair{साधनाख्यानसामर्थ्यात्तदर्थे साध्यता गता ।}{sādhanākhyānasāmarthyāt tadarthe sādhyatā gatā}%
\SaPair{हेत्वादिवचनैर्व्याप्तेरनाशङ्क्यं च साधनम् ॥}{hetvādivacanair vyāpter anāśaṅkyaṃ ca sādhanam}}
\SaBlock{\SaNum{4-172}{१७२}{1}%
\SaPair{पूर्वावधारणे तेन प्रतिज्ञालक्षणाभिधा ।}{pūrvāvadhāraṇe tena pratijñālakṣaṇābhidhā}%
\SaPair{व्यर्था व्याप्तिफला सोक्तिः सामर्थ्याद्गम्यते ततः ॥}{vyarthā vyāptiphalā soktiḥ sāmarthyād gamyate tataḥ}}
\bookmark[dest=sa4-173,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2413}\unichar{2409}}%
\SaBlock{\SaNum{4-173}{१७३}{1}%
\SaPair{विरुद्धतेष्टासम्बन्धोऽनुपकारसहास्थिती ।}{viruddhateṣṭāsambandho 'nupakārasahāsthitī}%
\SaPair{एवं सर्वाङ्गदोषाणां प्रतिज्ञादोषता भवेत् ॥}{evaṃ sarvāṅgadoṣāṇāṃ pratijñādoṣatā bhavet}}
\SaBlock{\SaNum{4-174}{१७४}{1}%
\SaPair{पक्षदोषः परापेक्षो नेति च प्रतिपादितम् ।}{pakṣadoṣaḥ parāpekṣo neti ca pratipāditam}%
\SaPair{इष्टासम्भव्यसिद्धश्च स एवं स्यान्निराकृतः ॥}{iṣṭāsambhavy asiddhaś ca sa evaṃ syān nirākṛtaḥ}}
\SaBlock{\SaNum{4-175}{१७५}{1}%
\SaPair{अनित्यत्वसहेतुत्वे शब्द एवं प्रकीर्तयेत् ।}{anityatvasahetutve śabda evaṃ prakīrtayet}%
\SaPair{दृष्टान्ताख्यानतोऽन्यत्किमस्त्यत्रार्थानुदर्शनम् ॥}{dṛṣṭāntākhyānato 'nyat kim asty atrārthānudarśanam}}
\SaBlock{\SaNum{4-176}{१७६}{1}%
\SaPair{विशेषे भिन्नमाख्याय सामान्यस्यानुवर्तने ।}{viśeṣe bhinnam ākhyāya sāmānyasyānuvartane}%
\SaPair{न तद्व्याप्तिः फलं वा किं सामान्येनानुवर्तने ॥}{na tadvyāptiḥ phalaṃ vā kiṃ sāmānyenānuvartane}}
\SaBlock{\SaNum{4-177}{१७७}{1}%
\SaPair{स्यान्निराकरणं शब्दे स्थितेनैवेत्यतोऽब्रवीत् ।}{syān nirākaraṇaṃ śabde sthitenaivety ato 'bravīt}%
\SaPair{विरुद्धविषयेऽन्यस्मिन्वदन्नाहान्यतां श्रुतेः ॥}{viruddhaviṣaye 'nyasmin vadann āhānyatāṃ śruteḥ}}
\SaBlock{\SaNum{4-178}{१७८}{1}%
\SaPair{स च भेदाप्रतिक्षेपात्सामान्यानां न विद्यते ।}{sa ca bhedāpratikṣepāt sāmānyānāṃ na vidyate}%
\SaPair{वृक्षो न शिंशपैवेति यथा प्रकरणे क्वचित् ॥}{vṛkṣo na śiṃśapaiveti yathā prakaraṇe kvacit}}
\SaBlock{\SaNum{4-179}{१७९}{1}%
\SaPair{सर्वश्रुतेरेकवृत्तिनिषेधः स्यान्न चेयता ।}{sarvaśruter ekavṛttiniṣedhaḥ syān na ceyatā}%
\SaPair{सोऽसर्वः सर्वभेदानामतत्त्वे तदसम्भवात् ॥}{so 'sarvaḥ sarvabhedānām atattve tadasambhavāt}}
\bookmark[dest=sa4-180,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2414}\unichar{2406}}%
\SaBlock{\SaNum{4-180}{१८०}{1}%
\SaPair{ज्ञाप्यज्ञापकयोर्भेदाद्धर्मिणो हेतुभाविनः ।}{jñāpyajñāpakayor bhedād dharmiṇo hetubhāvinaḥ}%
\SaPair{असिद्धेर्ज्ञापकत्वस्य धर्म्यसिद्धः स्वसाधने ॥}{asiddher jñāpakatvasya dharmy asiddhaḥ svasādhane}}
\SaBlock{\SaNum{4-181}{१८१}{1}%
\SaPair{धर्मधर्मिविवेकस्य सर्वभावेष्वसिद्धितः ।}{dharmadharmivivekasya sarvabhāveṣv asiddhitaḥ}%
\SaPair{सर्वत्र दोषस्तुल्यश्चेन्न संवृत्या विशेषतः ॥}{sarvatra doṣas tulyaś cen na saṃvṛtyā viśeṣataḥ}}
\SaBlock{\SaNum{4-182}{१८२}{1}%
\SaPair{परमार्थविचारेषु तथाभूताप्रसिद्धितः ।}{paramārthavicāreṣu tathābhūtāprasiddhitaḥ}%
\SaPair{तत्त्वान्यत्वं पदार्थेषु सांवृतेषु निषिध्यते ॥}{tattvānyatvaṃ padārtheṣu sāṃvṛteṣu niṣidhyate}}
\SaBlock{\SaNum{4-183}{१८३}{1}%
\SaPair{अनुमानानुमेयार्थव्यवहारस्थितिस्त्वियम् ।}{anumānānumeyārthavyavahārasthitis tv iyam}%
\SaPair{भेदं प्रत्ययसंसिद्धमवलम्ब्य च कल्प्यते ॥}{bhedaṃ pratyayasaṃsiddham avalambya ca kalpyate}}
\SaBlock{\SaNum{4-184}{१८४}{1}%
\SaPair{यथास्वं भेदनिष्ठेषु प्रत्ययेषु विवेकिनः ।}{yathāsvaṃ bhedaniṣṭheṣu pratyayeṣu vivekinaḥ}%
\SaPair{धर्मी धर्माश्च भासन्ते व्यवहारस्तदाश्रयः ॥}{dharmī dharmāś ca bhāsante vyavahāras tadāśrayaḥ}}
\SaBlock{\SaNum{4-185}{१८५}{1}%
\SaPair{व्यवहारोपनीतोऽत्र स एवाश्लिष्टभेदधीः ।}{vyavahāropanīto 'tra sa evāśliṣṭabhedadhīḥ}%
\SaPair{साध्यः साधनतां नीतस्तेनासिद्धः प्रकाशितः ॥}{sādhyaḥ sādhanatāṃ nītas tenāsiddhaḥ prakāśitaḥ}}
\SaBlock{\SaNum{4-186}{१८६}{1}%
\SaPair{भेदसामान्ययोर्धर्मभेदादङ्गाङ्गिता ततः ।}{bhedasāmānyayor dharmabhedād aṅgāṅgitā tataḥ}%
\SaPair{यथानित्यः प्रयत्नोत्थः प्रयत्नोत्थतया ध्वनिः ॥}{yathānityaḥ prayatnotthaḥ prayatnotthatayā dhvaniḥ}}
\SaBlock{\SaNum{4-187}{१८७}{1}%
\SaPair{पक्षाङ्गत्वेऽप्यबाधत्वान्नासिद्धिर्भिन्नधर्मिणि ।}{pakṣāṅgatve 'py abādhatvān nāsiddhir bhinnadharmiṇi}%
\SaPair{यथाश्वो न विषाणित्वादेष पिण्डो विषाणवान् ॥}{yathāśvo na viṣāṇitvād eṣa piṇḍo viṣāṇavān}}
\SaBlock{\SaNum{4-188}{१८८}{1}%
\SaPair{साध्यकालाङ्गता वा न निवृत्तेरुपलक्ष्य तत् ।}{sādhyakālāṅgatā vā na nivṛtter upalakṣya tat}%
\SaPair{विशेषोऽपि प्रतिज्ञार्थो धर्मभेदान्न युज्यते ॥}{viśeṣo 'pi pratijñārtho dharmabhedān na yujyate}}
\bookmark[dest=sa4-189,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2407}\unichar{2414}\unichar{2415}}%
\SaBlock{\SaNum{4-189}{१८९}{1}%
\SaPair{पक्षधर्मप्रभेदेन सुखग्रहणसिद्धये ।}{pakṣadharmaprabhedena sukhagrahaṇasiddhaye}%
\SaPair{हेतुप्रकरणार्थस्य सूत्रसंक्षेप उच्यते ॥}{hetuprakaraṇārthasya sūtrasaṃkṣepa ucyate}}
\SaBlock{\SaNum{4-190}{१९०}{1}%
\SaPair{अयोगं योगमपरैरत्यन्तायोगमेव च ।}{ayogaṃ yogam aparair atyantāyogam eva ca}%
\SaPair{व्यवच्छिनत्ति धर्मस्य निपातो व्यतिरेचकः ॥}{vyavacchinatti dharmasya nipāto vyatirecakaḥ}}
\SaBlock{\SaNum{4-191}{१९१}{1}%
\SaPair{विशेषणविशेष्याभ्यां क्रियया च सहोदितः ।}{viśeṣaṇaviśeṣyābhyāṃ kriyayā ca sahoditaḥ}%
\SaPair{विवक्षातोऽप्रयोगेऽपि तस्यार्थोऽयं प्रतीयते ॥}{vivakṣāto 'prayoge 'pi tasyārtho 'yaṃ pratīyate}}
\SaBlock{\SaNum{4-192}{१९२}{1}%
\SaPair{व्यवच्छेदफलं वाक्यं यतश्चैत्रो धनुर्धरः ।}{vyavacchedaphalaṃ vākyaṃ yataś caitro dhanurdharaḥ}%
\SaPair{पार्थो धनुर्धरो नीलं सरोजमिति वा यथा ॥}{pārtho dhanurdharo nīlaṃ sarojam iti vā yathā}}
\SaBlock{\SaNum{4-193}{१९३}{1}%
\SaPair{प्रतियोगिव्यवच्छेदस्तत्राप्यर्थेषु गम्यते ।}{pratiyogivyavacchedas tatrāpy artheṣu gamyate}%
\SaPair{तथा प्रसिद्धेः सामर्थ्याद्विवक्षानुगमाद्ध्वनेः ॥}{tathā prasiddheḥ sāmarthyād vivakṣānugamād dhvaneḥ}}
\SaBlock{\SaNum{4-194}{१९४}{1}%
\SaPair{तदयोगव्यवच्छेदाद्धर्मी धर्मविशेषणम् ।}{tad ayogavyavacchedād dharmī dharmaviśeṣaṇam}%
\SaPair{तद्विशिष्टतया धर्मो न निरन्वयदोषभाक् ॥}{tadviśiṣṭatayā dharmo na niranvayadoṣabhāk}}
\SaBlock{\SaNum{4-195}{१९५}{1}%
\SaPair{स्वभावकार्यसिद्ध्यर्थं द्वौ द्वौ हेतुविपर्ययौ ।}{svabhāvakāryasiddhyarthaṃ dvau dvau hetuviparyayau}%
\SaPair{विवादाद्भेदसामान्ये शेषो व्यावृत्तिसाधनः ॥}{vivādād bhedasāmānye śeṣo vyāvṛttisādhanaḥ}}
\SaBlock{\SaNum{4-196}{१९६}{1}%
\SaPair{न हि स्वभावादन्येन व्याप्तिर्गम्यस्य कारणे ।}{na hi svabhāvād anyena vyāptir gamyasya kāraṇe}%
\SaPair{सम्भवाद्व्यभिचारस्य द्विधावृत्ति फलं ततः ॥}{sambhavād vyabhicārasya dvidhāvṛtti phalaṃ tataḥ}}
\SaBlock{\SaNum{4-197}{१९७}{1}%
\SaPair{प्रयत्नानन्तरं ज्ञानं प्राक्सतो नियमेन न ।}{prayatnānantaraṃ jñānaṃ prāk sato niyamena na}%
\SaPair{तस्यावृत्यक्षशब्देषु सर्वथानुपयोगतः ॥}{tasyāvṛtyakṣaśabdeṣu sarvathānupayogataḥ}}
\SaBlock{\SaNum{4-198}{१९८}{1}%
\SaPair{कदाचिन्निरपेक्षस्य कार्याकृतिविरोधतः ।}{kadācin nirapekṣasya kāryākṛtivirodhataḥ}%
\SaPair{कादाचित्कफलं सिद्धं तल्लिङ्गं ज्ञानमीदृशम् ॥}{kādācitkaphalaṃ siddhaṃ talliṅgaṃ jñānam īdṛśam}}
\SaBlock{\SaNum{4-199}{१९९}{1}%
\SaPair{एतावतैव सिद्धेऽपि स्वभावस्य पृथक्कृतिः ।}{etāvataiva siddhe 'pi svabhāvasya pṛthakkṛtiḥ}%
\SaPair{कार्येण सह निर्देशे मा ज्ञासीत्सर्वमीदृशम् ॥}{kāryeṇa saha nirdeśe mā jñāsīt sarvam īdṛśam}}
\SaBlock{\SaNum{4-200}{२००}{1}%
\SaPair{व्युत्पत्त्यर्था च हेतूक्तिरुक्तार्थानुमितौ कृता ।}{vyutpattyarthā ca hetūktir uktārthānumitau kṛtā}%
\SaPair{अत्र प्रभेद आख्यातो लक्षणं तु न भिद्यते ॥}{atra prabheda ākhyāto lakṣaṇaṃ tu na bhidyate}}
\SaBlock{\SaNum{4-201}{२०१}{1}%
\SaPair{तेनात्र कार्यलिङ्गेन स्वभावोऽप्येकदेशभाक् ।}{tenātra kāryaliṅgena svabhāvo 'py ekadeśabhāk}%
\SaPair{सदृशोदाहृतिश्चातः प्रयत्नाद्व्यक्तिजन्मनः ॥}{sadṛśodāhṛtiś cātaḥ prayatnād vyaktijanmanaḥ}}
\bookmark[dest=sa4-202,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2406}\unichar{2408}}%
\SaBlock{\SaNum{4-202}{२०२}{1}%
\SaPair{यन्नान्तरीयका सत्ता यो वात्मा स्वोऽविभागवान् ।}{yannāntarīyakā sattā yo vātmā svo 'vibhāgavān}%
\SaPair{स तेनाव्यभिचारी स्यादित्यर्थं तत्प्रभेदनम् ॥}{sa tenāvyabhicārī syād ityarthaṃ tatprabhedanam}}
\SaBlock{\SaNum{4-203}{२०३}{1}%
\SaPair{संयोग्यादिषु येष्वस्ति प्रतिबन्धो न तादृशः ।}{saṃyogyādiṣu yeṣv asti pratibandho na tādṛśaḥ}%
\SaPair{न ते हेतव इत्युक्तं व्यभिचारस्य सम्भवात् ॥}{na te hetava ity uktaṃ vyabhicārasya sambhavāt}}
\SaBlock{\SaNum{4-204}{२०४}{1}%
\SaPair{सति वा प्रतिबन्धेऽस्तु स एव गतिसाधनः ।}{sati vā pratibandhe 'stu sa eva gatisādhanaḥ}%
\SaPair{नियमो ह्यविनाभावोऽनियतश्च न साधनम् ॥}{niyamo hy avinābhāvo 'niyataś ca na sādhanam}}
\SaBlock{\SaNum{4-205}{२०५}{1}%
\SaPair{ऐकान्तिकत्वं व्यावृत्तेरविनाभाव उच्यते ।}{aikāntikatvaṃ vyāvṛtter avinābhāva ucyate}%
\SaPair{तच्च नाप्रतिबद्धेषु तत एवान्वयस्थितिः ॥}{tac ca nāpratibaddheṣu tata evānvayasthitiḥ}}
\SaBlock{\SaNum{4-206}{२०६}{1}%
\SaPair{स्वात्मत्वे हेतुभावे वा सिद्धे हि व्यतिरेकिता ।}{svātmatve hetubhāve vā siddhe hi vyatirekitā}%
\SaPair{सिध्येदतो विशेषे न व्यतिरेको न चान्वयः ॥}{sidhyed ato viśeṣe na vyatireko na cānvayaḥ}}
\SaBlock{\SaNum{4-207}{२०७}{1}%
\SaPair{अदृष्टिमात्रमादाय केवलं व्यतिरेकिता ।}{adṛṣṭimātram ādāya kevalaṃ vyatirekitā}%
\SaPair{उक्तानैकान्तिकस्तस्मादन्यथा गमको भवेत् ॥}{uktānaikāntikas tasmād anyathā gamako bhavet}}
\bookmark[dest=sa4-208,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2406}\unichar{2414}}%
\SaBlock{\SaNum{4-208}{२०८}{1}%
\SaPair{प्राणाद्यभावो नैरात्म्यव्यापीति विनिवर्तने ।}{prāṇādyabhāvo nairātmyavyāpīti vinivartane}%
\SaPair{आत्मनो विनिवर्तेत प्राणादिर्यदि तच्च न ॥}{ātmano vinivarteta prāṇādir yadi tac ca na}}
\SaBlock{\SaNum{4-209}{२०९}{1}%
\SaPair{अन्यस्य विनिवृत्त्यान्यविनिवृत्तेरयोगतः ।}{anyasya vinivṛttyānyavinivṛtter ayogataḥ}%
\SaPair{तदात्मा तत्प्रसूतिश्चेन्नैतदात्मोपलम्भने ॥}{tadātmā tatprasūtiś cen naitad ātmopalambhane}}
\SaBlock{\SaNum{4-210}{२१०}{1}%
\SaPair{तस्योपलब्धावगतावगतौ च प्रसिध्यति ।}{tasyopalabdhāv agatāv agatau ca prasidhyati}%
\SaPair{ते चात्यन्तपरोक्षस्य दृष्ट्यदृष्टी न सिध्यतः ॥}{te cātyantaparokṣasya dṛṣṭyadṛṣṭī na sidhyataḥ}}
\SaBlock{\SaNum{4-211}{२११}{1}%
\SaPair{अन्यत्रादृष्टरूपस्य घटादौ नेति वा कुतः ।}{anyatrādṛṣṭarūpasya ghaṭādau neti vā kutaḥ}%
\SaPair{अज्ञातव्यतिरेकस्य व्यावृत्तेर्व्यापिता कुतः ॥}{ajñātavyatirekasya vyāvṛtter vyāpitā kutaḥ}}
\SaBlock{\SaNum{4-212}{२१२}{1}%
\SaPair{प्राणादेश्च क्वचिद्दृष्ट्या सत्त्वासत्त्वं प्रतीयते ।}{prāṇādeś ca kvacid dṛṣṭyā sattvāsattvaṃ pratīyate}%
\SaPair{तथात्मा यदि दृश्येत सत्त्वासत्त्वं प्रतीयते ॥}{tathātmā yadi dṛśyeta sattvāsattvaṃ pratīyate}}
\SaBlock{\SaNum{4-213}{२१३}{1}%
\SaPair{यस्य हेतोरभावेन घटे प्राणो न दृश्यते ।}{yasya hetor abhāvena ghaṭe prāṇo na dṛśyate}%
\SaPair{देहेऽपि यद्यसौ न स्याद्युक्तो देहे न सम्भवः ॥}{dehe 'pi yady asau na syād yukto dehe na sambhavaḥ}}
\SaBlock{\SaNum{4-214}{२१४}{1}%
\SaPair{भिन्नेऽपि किञ्चित्साधर्म्याद्यदि तत्त्वं प्रतीयते ।}{bhinne 'pi kiñcit sādharmyād yadi tattvaṃ pratīyate}%
\SaPair{प्रमेयत्वाद्घटादीनां सात्मत्वं किं न मीयते ॥}{prameyatvād ghaṭādīnāṃ sātmatvaṃ kiṃ na mīyate}}
\SaBlock{\SaNum{4-215}{२१५}{1}%
\SaPair{अनिष्टेश्चेत्प्रमाणं हि सर्वेष्टीनां निबन्धनम् ।}{aniṣṭeś cet pramāṇaṃ hi sarveṣṭīnāṃ nibandhanam}%
\SaPair{भावाभावव्यवस्थां कः कर्तुं तेन विना प्रभुः ॥}{bhāvābhāvavyavasthāṃ kaḥ kartuṃ tena vinā prabhuḥ}}
\SaBlock{\SaNum{4-216}{२१६}{1}%
\SaPair{स्मृतीच्छायत्नजः प्राणनिमेषादिस्तदुद्भवः ।}{smṛtīcchāyatnajaḥ prāṇanimeṣādis tadudbhavaḥ}%
\SaPair{विषयेन्द्रियचित्तेभ्यस्ताः स्वजातिसमुद्भवाः ॥}{viṣayendriyacittebhyas tāḥ svajātisamudbhavāḥ}}
\SaBlock{\SaNum{4-217}{२१७}{1}%
\SaPair{अन्योन्यप्रत्ययापेक्षा अन्वयव्यतिरेकभाक् ।}{anyonyapratyayāpekṣā anvayavyatirekabhāk}%
\SaPair{एतावत्यात्मभावोऽयमनवस्थान्यकल्पने ॥}{etāvaty ātmabhāvo 'yam anavasthānyakalpane}}
\bookmark[dest=sa4-218,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2407}\unichar{2414}}%
\SaBlock{\SaNum{4-218}{२१८}{1}%
\SaPair{श्रावणत्वेन तत्तुल्यं प्राणादि व्यभिचारतः ।}{śrāvaṇatvena tat tulyaṃ prāṇādi vyabhicārataḥ}%
\SaPair{न तस्य व्यभिचारित्वाद्व्यतिरेकेऽपि चेत्कथम् ॥}{na tasya vyabhicāritvād vyatireke 'pi cet katham}}
\SaBlock{\SaNum{4-219}{२१९}{1}%
\SaPair{नासाध्यादेव विश्लेषस्तस्य नन्वेवमुच्यते ।}{nāsādhyād eva viśleṣas tasya nanv evam ucyate}%
\SaPair{साध्येऽनुवृत्त्यभावोऽर्थात्तस्यान्यत्राप्यसौ समः ॥}{sādhye 'nuvṛttyabhāvo 'rthāt tasyānyatrāpy asau samaḥ}}
\SaBlock{\SaNum{4-220}{२२०}{1}%
\SaPair{असाध्यादेव विच्छेद इति साध्येऽस्तितोच्यते ।}{asādhyād eva viccheda iti sādhye 'stitocyate}%
\SaPair{अर्थापत्त्यात एवोक्तमेकेनोभयदर्शनम् ॥}{arthāpattyāta evoktam ekenobhayadarśanam}}
\SaBlock{\SaNum{4-221}{२२१}{1}%
\SaPair{ईदृगव्यभिचारोऽतोऽनन्वयिषु न सिध्यति ।}{īdṛg avyabhicāro 'to 'nanvayiṣu na sidhyati}%
\SaPair{प्रतिषेधनिषेधश्च विधानात्कीदृशोऽपरः ॥}{pratiṣedhaniṣedhaś ca vidhānāt kīdṛśo 'paraḥ}}
\SaBlock{\SaNum{4-222}{२२२}{1}%
\SaPair{निवृत्तिर्नासतः साध्यादसाध्येष्वेव नो ततः ।}{nivṛttir nāsataḥ sādhyād asādhyeṣv eva no tataḥ}%
\SaPair{नेति सैव निवृत्तिः किं निवृत्तेरसतो मता ॥}{neti saiva nivṛttiḥ kiṃ nivṛtter asato matā}}
\SaBlock{\SaNum{4-223}{२२३}{1}%
\SaPair{निवृत्त्यभावस्तु विधिर्वस्तुभावोऽसतोऽपि सन् ।}{nivṛttyabhāvas tu vidhir vastubhāvo 'sato 'pi san}%
\SaPair{वस्त्वभावस्तु नास्तीति पश्य धान्ध्यविजृम्भितम् ॥}{vastvabhāvas tu nāstīti paśya dhāndhyavijṛmbhitam}}
\SaBlock{\SaNum{4-224}{२२४}{1}%
\SaPair{निवृत्तिर्यदि तस्मिन्न हेतोर्वृत्तिः किमिष्यते ।}{nivṛttir yadi tasmin na hetor vṛttiḥ kim iṣyate}%
\SaPair{सापि न प्रतिषेधोऽयं निवृत्तिः किं निषिध्यते ॥}{sāpi na pratiṣedho 'yaṃ nivṛttiḥ kiṃ niṣidhyate}}
\bookmark[dest=sa4-225,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2408}\unichar{2411}}%
\SaBlock{\SaNum{4-225}{२२५}{0}%
\SaPair{विधानं प्रतिषेधं च मुक्त्वा शाब्दोऽस्ति नापरः ।}{vidhānaṃ pratiṣedhaṃ ca muktvā śābdo 'sti nāparaḥ}%
\SaPair{व्यवहारः स चासत्सु नेति प्राप्तात्र मूकता ॥}{vyavahāraḥ sa cāsatsu neti prāptātra mūkatā}}
\SaBlock{\SaNum{4-226}{२२६}{0}%
\SaPair{सतां च न निषेधोऽस्ति सोऽसत्सु च न विद्यते ।}{satāṃ ca na niṣedho 'sti so 'satsu ca na vidyate}%
\SaPair{जगत्यनेन न्यायेन नञर्थः प्रलयं गतः ॥}{jagaty anena nyāyena nañarthaḥ pralayaṃ gataḥ}}
\SaBlock{\SaNum{4-227}{२२७}{1}%
\SaPair{देशकालनिषेधश्चेद्यथास्ति स निषिध्यते ।}{deśakālaniṣedhaś ced yathāsti sa niṣidhyate}%
\SaPair{न तथा न यथा सोऽस्ति तथापि न निषिध्यते ॥}{na tathā na yathā so 'sti tathāpi na niṣidhyate}}
\SaBlock{\SaNum{4-228}{२२८}{1}%
\SaPair{तस्मादाश्रित्य शब्दार्थं भावाभावसमाश्रयम् ।}{tasmād āśritya śabdārthaṃ bhāvābhāvasamāśrayam}%
\SaPair{अबाह्याश्रयमत्रेष्टं सर्वं विधिनिषेधनम् ॥}{abāhyāśrayam atreṣṭaṃ sarvaṃ vidhiniṣedhanam}}
\SaBlock{\SaNum{4-229}{२२९}{1}%
\SaPair{ताभ्यां स धर्मी सम्बद्धः ख्यात्यभावेऽपि तादृशः ।}{tābhyāṃ sa dharmī sambaddhaḥ khyāty abhāve 'pi tādṛśaḥ}%
\SaPair{शब्दप्रवृत्तेरस्तीति सोऽपीष्टो व्यवहारभाक् ॥}{śabdapravṛtter astīti so 'pīṣṭo vyavahārabhāk}}
\SaBlock{\SaNum{4-230}{२३०}{1}%
\SaPair{अन्यथा स्यात्पदार्थानां विधानप्रतिषेधने ।}{anyathā syāt padārthānāṃ vidhānapratiṣedhane}%
\SaPair{एकधर्मस्य सर्वात्मविधानप्रतिषेधनम् ॥}{ekadharmasya sarvātmavidhānapratiṣedhanam}}
\SaBlock{\SaNum{4-231}{२३१}{1}%
\SaPair{अनानात्मतया भेदे नानाविधिनिषेधवत् ।}{anānātmatayā bhede nānāvidhiniṣedhavat}%
\SaPair{एकधर्मिण्यसंहारो विधानप्रतिषेधयोः ॥}{ekadharmiṇy asaṃhāro vidhānapratiṣedhayoḥ}}
\SaBlock{\SaNum{4-232}{२३२}{1}%
\SaPair{एकधर्मिणमुद्दिश्य नानाधर्मसमाश्रयम् ।}{ekadharmiṇam uddiśya nānādharmasamāśrayam}%
\SaPair{विधावेकस्य तद्भाजमिवान्येषामुपेक्षकम् ॥}{vidhāv ekasya tadbhājam ivānyeṣām upekṣakam}}
\SaBlock{\SaNum{4-233}{२३३}{1}%
\SaPair{निषेधे तद्विविक्तं च तदन्येषामपेक्षकम् ।}{niṣedhe tadviviktaṃ ca tadanyeṣām apekṣakam}%
\SaPair{व्यवहारमसत्यार्थं प्रकल्पयति धीर्यथा ॥}{vyavahāram asatyārthaṃ prakalpayati dhīr yathā}}
\SaBlock{\SaNum{4-234}{२३४}{1}%
\SaPair{तं तथैवाविकल्प्यार्थभेदाश्रयमुपागताः ।}{taṃ tathaivāvikalpyārthabhedāśrayam upāgatāḥ}%
\SaPair{अनादिवासनोद्भूतं बाधन्तेऽर्थं न लौकिकम् ॥}{anādivāsanodbhūtaṃ bādhante 'rthaṃ na laukikam}}
\SaBlock{\SaNum{4-235}{२३५}{1}%
\SaPair{तत्फलोऽतत्फलश्चार्थो भिन्न एकस्ततस्ततः ।}{tatphalo 'tatphalaś cārtho bhinna ekas tatas tataḥ}%
\SaPair{तैस्तैरुपप्लवैर्नीतसंचयापचयैरिव ॥}{tais tair upaplavair nītasaṃcayāpacayair iva}}
\SaBlock{\SaNum{4-236}{२३६}{1}%
\SaPair{अतद्वानपि सम्बन्धात्कुतश्चिदुपनीयते ।}{atadvān api sambandhāt kutaścid upanīyate}%
\SaPair{दृष्टिं भेदाश्रयैस्तेऽपि तस्मादज्ञातविप्लवाः ॥}{dṛṣṭiṃ bhedāśrayais te 'pi tasmād ajñātaviplavāḥ}}
\bookmark[dest=sa4-237,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2409}\unichar{2413}}%
\SaBlock{\SaNum{4-237}{२३७}{1}%
\SaPair{सत्तासाधनवृत्तेश्च सन्दिग्धः स्यादसन्न सः ।}{sattāsādhanavṛtteś ca sandigdhaḥ syād asan na saḥ}%
\SaPair{असत्त्वं चाभ्युपगमादप्रमाणान्न युज्यते ॥}{asattvaṃ cābhyupagamād apramāṇān na yujyate}}
\SaBlock{\SaNum{4-238}{२३८}{1}%
\SaPair{असतो व्यतिरेकेऽपि सपक्षाद्विनिवर्तनम् ।}{asato vyatireke 'pi sapakṣād vinivartanam}%
\SaPair{सन्दिग्धं तस्य सन्देहाद्विपक्षाद्विनिवर्तनम् ॥}{sandigdhaṃ tasya sandehād vipakṣād vinivartanam}}
\SaBlock{\SaNum{4-239}{२३९}{1}%
\SaPair{एकत्र नियमे सिद्धे सिध्यत्यन्यनिवर्तनम् ।}{ekatra niyame siddhe sidhyaty anyanivartanam}%
\SaPair{द्वैराश्ये सति दृष्टेषु स्याददृष्टेऽपि संशयः ॥}{dvairāśye sati dṛṣṭeṣu syād adṛṣṭe 'pi saṃśayaḥ}}
\SaBlock{\SaNum{4-240}{२४०}{1}%
\SaPair{अव्यक्तिव्यापिनोऽप्यर्थाः सन्ति तज्जातिभाविनः ।}{avyaktivyāpino 'py arthāḥ santi tajjātibhāvinaḥ}%
\SaPair{क्वचिन्न नियमोऽदृष्ट्या पार्थिवालोहलेख्यवत् ॥}{kvacin na niyamo 'dṛṣṭyā pārthivālohalekhyavat}}
\SaBlock{\SaNum{4-241}{२४१}{1}%
\SaPair{भावे विरोधस्यादृष्टेः कः सन्देहं निवारयेत् ।}{bhāve virodhasyādṛṣṭeḥ kaḥ sandehaṃ nivārayet}%
\SaPair{क्वचिद्विनियमात्कोऽन्यस्तत्कार्यात्मतया स च ॥}{kvacid viniyamāt ko 'nyas tatkāryātmatayā sa ca}}
\SaBlock{\SaNum{4-242}{२४२}{1}%
\SaPair{नैरात्म्यादपि तेनास्य सन्दिग्धं विनिवर्तनम् ।}{nairātmyād api tenāsya sandigdhaṃ vinivartanam}%
\SaPair{अस्तु नाम तथाप्यात्मा नानैरात्म्यात्प्रसिध्यति ॥}{astu nāma tathāpy ātmā nānairātmyāt prasidhyati}}
\SaBlock{\SaNum{4-243}{२४३}{1}%
\SaPair{येनासौ व्यतिरेकस्य नाभावं भावमिच्छति ।}{yenāsau vyatirekasya nābhāvaṃ bhāvam icchati}%
\SaPair{यथा नाव्यतिरेकेऽपि प्राणादिर्न सपक्षतः ॥}{yathā nāvyatireke 'pi prāṇādir na sapakṣataḥ}}
\SaBlock{\SaNum{4-244}{२४४}{1}%
\SaPair{सपक्षाव्यतिरेकी चेद्धेतुर्हेतुरतोऽन्वयी ।}{sapakṣāvyatirekī ced dhetur hetur ato 'nvayī}%
\SaPair{नान्वय्यव्यतिरेकी चेदनैरात्म्यं न सात्मकम् ॥}{nānvayy avyatirekī ced anairātmyaṃ na sātmakam}}
\SaBlock{\SaNum{4-245}{२४५}{1}%
\SaPair{यन्नान्तरीयकः स्वात्मा यस्य सिद्धः प्रवृत्तिषु ।}{yannāntarīyakaḥ svātmā yasya siddhaḥ pravṛttiṣu}%
\SaPair{निवर्तकः स एवातः प्रवृत्तौ च प्रवर्तकः ॥}{nivartakaḥ sa evātaḥ pravṛttau ca pravartakaḥ}}
\SaBlock{\SaNum{4-246}{२४६}{1}%
\SaPair{नान्तरीयकता सा च साधनं समपेक्षते ।}{nāntarīyakatā sā ca sādhanaṃ samapekṣate}%
\SaPair{कार्ये दृष्टिरदृष्टिश्च कार्यकारणता हि ते ॥}{kārye dṛṣṭir adṛṣṭiś ca kāryakāraṇatā hi te}}
\SaBlock{\SaNum{4-247}{२४७}{1}%
\SaPair{अर्थान्तरस्य तद्भावे भावानियमतोऽगतिः ।}{arthāntarasya tadbhāve bhāvāniyamato 'gatiḥ}%
\SaPair{अभावासम्भवात्तेषामभावे नित्यभाविनः ॥}{abhāvāsambhavāt teṣām abhāve nityabhāvinaḥ}}
\bookmark[dest=sa4-248,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2410}\unichar{2414}}%
\SaBlock{\SaNum{4-248}{२४८}{1}%
\SaPair{कार्यस्वभावभेदानां कारणेभ्यः समुद्भवात् ।}{kāryasvabhāvabhedānāṃ kāraṇebhyaḥ samudbhavāt}%
\SaPair{तैर्विना भवतोऽन्यस्मात्तज्जं रूपं कथं भवेत् ॥}{tair vinā bhavato 'nyasmāt tajjaṃ rūpaṃ kathaṃ bhavet}}
\SaBlock{\SaNum{4-249}{२४९}{1}%
\SaPair{सामग्रीशक्तिभेदाद्धि वस्तूनां विश्वरूपता ।}{sāmagrīśaktibhedād dhi vastūnāṃ viśvarūpatā}%
\SaPair{सा चेन्न भेदिका प्राप्तमेकरूपमिदं जगत् ॥}{sā cen na bhedikā prāptam ekarūpam idaṃ jagat}}
\SaBlock{\SaNum{4-250}{२५०}{1}%
\SaPair{भेदकाभेदकत्वे स्याद्व्याहता भिन्नरूपता ।}{bhedakābhedakatve syād vyāhatā bhinnarūpatā}%
\SaPair{एकस्य नानारूपत्वे द्वे रूपे पावकेतरौ ॥}{ekasya nānārūpatve dve rūpe pāvaketarau}}
\SaBlock{\SaNum{4-251}{२५१}{1}%
\SaPair{तत्तस्या जननं रूपमन्यस्य यदि सैव सा ।}{tat tasyā jananaṃ rūpam anyasya yadi saiva sā}%
\SaPair{न तस्या जननं रूपं तत्तस्याः सम्भवेत्कथम् ॥}{na tasyā jananaṃ rūpaṃ tat tasyāḥ sambhavet katham}}
\SaBlock{\SaNum{4-252}{२५२}{1}%
\SaPair{ततः स्वभावौ नियतावन्योन्यं हेतुकार्ययोः ।}{tataḥ svabhāvau niyatāv anyonyaṃ hetukāryayoḥ}%
\SaPair{तस्मात्स्वदृष्टाविव तद्दृष्टे कार्येऽपि गम्यते ॥}{tasmāt svadṛṣṭāv iva tad dṛṣṭe kārye 'pi gamyate}}
\SaBlock{\SaNum{4-253}{२५३}{1}%
\SaPair{एकं कथमनेकस्मात्क्लेदवद्दुग्धवारिणः ।}{ekaṃ katham anekasmāt kledavad dugdhavāriṇaḥ}%
\SaPair{द्रवशक्तेर्यतः क्लेदः सा त्वेकैव द्वयोरपि ॥}{dravaśakter yataḥ kledaḥ sā tv ekaiva dvayor api}}
\SaBlock{\SaNum{4-254}{२५४}{1}%
\SaPair{भिन्नाभिन्नः किमस्यात्मा भिन्नोऽथ द्रवता कथम् ।}{bhinnābhinnaḥ kim asyātmā bhinno 'tha dravatā katham}%
\SaPair{अभिन्नेत्युच्यते बुद्धेस्तद्रूपाया अभेदतः ॥}{abhinnety ucyate buddhes tadrūpāyā abhedataḥ}}
\SaBlock{\SaNum{4-255}{२५५}{1}%
\SaPair{तद्वद्भेदेऽपि दहनो दहनप्रत्ययाश्रयः ।}{tadvad bhede 'pi dahano dahanapratyayāśrayaḥ}%
\SaPair{येनांशेनादधद्धूमं तेनांशेन तथा गतिः ॥}{yenāṃśenādadhad dhūmaṃ tenāṃśena tathā gatiḥ}}
\SaBlock{\SaNum{4-256}{२५६}{1}%
\SaPair{दहनप्रत्ययाङ्गादेवान्यापेक्षात्समुद्भवात् ।}{dahanapratyayāṅgād evānyāpekṣāt samudbhavāt}%
\SaPair{धूमोऽतद्व्यभिचारीति तद्वत्कार्यं तथापरम् ॥}{dhūmo 'tadvyabhicārīti tadvat kāryaṃ tathāparam}}
\SaBlock{\SaNum{4-257}{२५७}{1}%
\SaPair{धूमेन्धनविकाराङ्गतापदे दहनस्थितेः ।}{dhūmendhanavikārāṅgatāpade dahanasthiteḥ}%
\SaPair{अनग्निश्चेदधूमोऽसौ सधूमश्चेत्स पावकः ॥}{anagniś ced adhūmo 'sau sadhūmaś cet sa pāvakaḥ}}
\SaBlock{\SaNum{4-258}{२५८}{1}%
\SaPair{नान्तरीयकता ज्ञेया यथास्वं हेत्वपेक्षया ।}{nāntarīyakatā jñeyā yathāsvaṃ hetvapekṣayā}%
\SaPair{स्वभावस्य यथोक्तं प्राग्विनाशकृतकत्वयोः ॥}{svabhāvasya yathoktaṃ prāg vināśakṛtakatvayoḥ}}
\SaBlock{\SaNum{4-259}{२५९}{1}%
\SaPair{अहेतुत्वगतिन्यायः सर्वोऽयं व्यतिरेकिणः ।}{ahetutvagatinyāyaḥ sarvo 'yaṃ vyatirekiṇaḥ}%
\SaPair{अभ्यूह्यः श्रावणत्वोक्तेः कृतायाः साम्यदृष्टये ॥}{abhyūhyaḥ śrāvaṇatvokteḥ kṛtāyāḥ sāmyadṛṣṭaye}}
\bookmark[dest=sa4-260,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2412}\unichar{2406}}%
\SaBlock{\SaNum{4-260}{२६०}{1}%
\SaPair{हेतुस्वभावव्यावृत्त्यैवार्थव्यावृत्तिवर्णनात् ।}{hetusvabhāvavyāvṛttyaivārthavyāvṛttivarṇanāt}%
\SaPair{सिद्धोदाहरणेत्युक्तानुपलब्धिः पृथग्न तु ॥}{siddhodāharaṇety uktānupalabdhiḥ pṛthag na tu}}
\SaBlock{\SaNum{4-261}{२६१}{1}%
\SaPair{तत्राप्यदृश्यात्पुरुषात्प्राणादेरनिवर्तनात् ।}{tatrāpy adṛśyāt puruṣāt prāṇāder anivartanāt}%
\SaPair{सन्देहहेतुताख्यात्या दृश्येऽर्थे सेति सूचितम् ॥}{sandehahetutākhyātyā dṛśye 'rthe seti sūcitam}}
\SaBlock{\SaNum{4-262}{२६२}{1}%
\SaPair{अनङ्गीकृतवस्त्वंशो निषेधः साध्यतेऽनया ।}{anaṅgīkṛtavastvaṃśo niṣedhaḥ sādhyate 'nayā}%
\SaPair{वस्तुन्यपि तु पूर्वाभ्यां पर्युदासो विधानतः ॥}{vastuny api tu pūrvābhyāṃ paryudāso vidhānataḥ}}
\SaBlock{\SaNum{4-263}{२६३}{1}%
\SaPair{तत्रोपलभ्येष्वस्तित्वमुपलब्धेर्न चापरम् ।}{tatropalabhyeṣv astitvam upalabdher na cāparam}%
\SaPair{इत्यज्ञज्ञापनायैकानुपाख्योदाहृतिर्मता ॥}{ity ajñajñāpanāyaikānupākhyodāhṛtir matā}}
\SaBlock{\SaNum{4-264}{२६४}{1}%
\SaPair{विषयासत्त्वतस्तत्र विषयि प्रतिषिध्यते ।}{viṣayāsattvatas tatra viṣayi pratiṣidhyate}%
\SaPair{ज्ञानाभिधानसन्देहं यथादाहादपावकः ॥}{jñānābhidhānasandehaṃ yathādāhād apāvakaḥ}}
\SaBlock{\SaNum{4-265}{२६५}{1}%
\SaPair{तथान्या नोपलभ्येषु नास्तितानुपलम्भनात् ।}{tathānyā nopalabhyeṣu nāstitānupalambhanāt}%
\SaPair{तज्ज्ञानशब्दाः साध्यन्ते तद्भावात्तन्निबन्धनाः ॥}{taj jñānaśabdāḥ sādhyante tadbhāvāt tannibandhanāḥ}}
\SaBlock{\SaNum{4-266}{२६६}{1}%
\SaPair{सिद्धो हि व्यवहारोऽयं दृश्यादृष्टावसन्निति ।}{siddho hi vyavahāro 'yaṃ dṛśyādṛṣṭāv asann iti}%
\SaPair{तस्याः सिद्धावसन्दिग्धौ तत्कार्यत्वेऽपि धीध्वनी ॥}{tasyāḥ siddhāv asandigdhau tatkāryatve 'pi dhīdhvanī}}
\SaBlock{\SaNum{4-267}{२६७}{1}%
\SaPair{विद्यमानेऽपि विषये मोहादत्राननुब्रुवन् ।}{vidyamāne 'pi viṣaye mohād atrānanubruvan}%
\SaPair{केवलं सिद्धसाधर्म्यात्स्मार्यते समयं परः ॥}{kevalaṃ siddhasādharmyāt smāryate samayaṃ paraḥ}}
\SaBlock{\SaNum{4-268}{२६८}{1}%
\SaPair{कार्यकारणता यद्वत्साध्यते दृष्ट्यदृष्टितः ।}{kāryakāraṇatā yadvat sādhyate dṛṣṭyadṛṣṭitaḥ}%
\SaPair{कार्यादिशब्दा हि तयोर्व्यवहाराय कल्पिताः ॥}{kāryādiśabdā hi tayor vyavahārāya kalpitāḥ}}
\SaBlock{\SaNum{4-269}{२६९}{1}%
\SaPair{कारणात्कार्यसंसिद्धिः स्वभावान्तर्गमादियम् ।}{kāraṇāt kāryasaṃsiddhiḥ svabhāvāntargamād iyam}%
\SaPair{हेतुप्रभेदाख्याने न दर्शितोदाहृतिः पृथक् ॥}{hetuprabhedākhyāne na darśitodāhṛtiḥ pṛthak}}
\bookmark[dest=sa4-270,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2413}\unichar{2406}}%
\SaBlock{\SaNum{4-270}{२७०}{1}%
\SaPair{एकोपलम्भानुभवादिदं नोपलभे इति ।}{ekopalambhānubhavād idaṃ nopalabhe iti}%
\SaPair{बुद्धेरुपलभे वेति कल्पिकायाः समुद्भवः ॥}{buddher upalabhe veti kalpikāyāḥ samudbhavaḥ}}
\SaBlock{\SaNum{4-271}{२७१}{1}%
\SaPair{विशेषो गम्यतेऽर्थानां विशिष्टादेव वेदनात् ।}{viśeṣo gamyate 'rthānāṃ viśiṣṭād eva vedanāt}%
\SaPair{तथाभूतात्मसंवित्तिर्भेदधीहेतुरस्य च ॥}{tathābhūtātmasaṃvittir bhedadhīhetur asya ca}}
\SaBlock{\SaNum{4-272}{२७२}{1}%
\SaPair{तस्मात्स्वतो धियोर्भेदसिद्धिस्ताभ्यां तदर्थयोः ।}{tasmāt svato dhiyor bhedasiddhis tābhyāṃ tadarthayoḥ}%
\SaPair{अन्यथा ह्यनवस्थातो भेदः सिध्येन्न कस्यचित् ॥}{anyathā hy anavasthāto bhedaḥ sidhyen na kasyacit}}
\SaBlock{\SaNum{4-273}{२७३}{1}%
\SaPair{विशिष्टरूपानुभवान्नातोऽन्यान्यनिराक्रिया ।}{viśiṣṭarūpānubhavān nāto 'nyānyanirākriyā}%
\SaPair{तद्विशिष्टोपलम्भोऽतस्तस्याप्यनुपलम्भनम् ॥}{tadviśiṣṭopalambho 'tas tasyāpy anupalambhanam}}
\SaBlock{\SaNum{4-274}{२७४}{1}%
\SaPair{तस्मादनुपलम्भोऽयं स्वयं प्रत्यक्षतो गतः ।}{tasmād anupalambho 'yaṃ svayaṃ pratyakṣato gataḥ}%
\SaPair{स्वमात्रवृत्तेर्गमकस्तदभावव्यवस्थितेः ॥}{svamātravṛtter gamakas tadabhāvavyavasthiteḥ}}
\SaBlock{\SaNum{4-275}{२७५}{1}%
\SaPair{अन्यथार्थस्य नास्तित्वं गम्यतेऽनुपलम्भतः ।}{anyathārthasya nāstitvaṃ gamyate 'nupalambhataḥ}%
\SaPair{उपलम्भस्य नास्तित्वमन्येनेत्यनवस्थितिः ॥}{upalambhasya nāstitvam anyenety anavasthitiḥ}}
\SaBlock{\SaNum{4-276}{२७६}{1}%
\SaPair{अदृश्ये निश्चयायोगात्स्थितिरन्यत्र बाध्यते ।}{adṛśye niścayāyogāt sthitir anyatra bādhyate}%
\SaPair{यथालिङ्गोऽन्यसत्त्वेषु विकल्पादिर्न सिध्यति ॥}{yathāliṅgo 'nyasattveṣu vikalpādir na sidhyati}}
\SaBlock{\SaNum{4-277}{२७७}{1}%
\SaPair{अनिश्चयफला ह्येषा नालं व्यावृत्तिसाधने ।}{aniścayaphalā hy eṣā nālaṃ vyāvṛttisādhane}%
\SaPair{आद्याधिक्रियते हेतोर्निश्चितेनैव साधने ॥}{ādyādhikriyate hetor niścitenaiva sādhane}}
\SaBlock{\SaNum{4-278}{२७८}{1}%
\SaPair{तस्याः स्वयं प्रयोगेषु स्वरूपं वा प्रयुज्यते ।}{tasyāḥ svayaṃ prayogeṣu svarūpaṃ vā prayujyate}%
\SaPair{अर्थबाधनरूपं वा भावे भावादभावतः ॥}{arthabādhanarūpaṃ vā bhāve bhāvād abhāvataḥ}}
\SaBlock{\SaNum{4-279}{२७९}{1}%
\SaPair{अन्योन्यभेदसिद्धेर्वा ध्रुवभावविनाशवत् ।}{anyonyabhedasiddher vā dhruvabhāvavināśavat}%
\SaPair{प्रमाणान्तरबाधाद्वा सापेक्षध्रुवभाववत् ॥}{pramāṇāntarabādhād vā sāpekṣadhruvabhāvavat}}
\bookmark[dest=sa4-280,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2414}\unichar{2406}}%
\SaBlock{\SaNum{4-280}{२८०}{1}%
\SaPair{हेत्वन्तरसमुत्थस्य सन्निधौ नियमः कुतः ।}{hetvantarasamutthasya sannidhau niyamaḥ kutaḥ}%
\SaPair{भावहेतुभवत्वे किं पारम्पर्यपरिश्रमैः ॥}{bhāvahetubhavatve kiṃ pāramparyapariśramaiḥ}}
\SaBlock{\SaNum{4-281}{२८१}{1}%
\SaPair{नाशनं जनयित्वान्यं स हेतुस्तस्य नाशकः ।}{nāśanaṃ janayitvānyaṃ sa hetus tasya nāśakaḥ}%
\SaPair{तमेव नश्वरं भावं जनयेद्यदि किं भवेत् ॥}{tam eva naśvaraṃ bhāvaṃ janayed yadi kiṃ bhavet}}
\SaBlock{\SaNum{4-282}{२८२}{1}%
\SaPair{आत्मोपकारकः कः स्यात्तस्य सिद्धात्मनः सतः ।}{ātmopakārakaḥ kaḥ syāt tasya siddhātmanaḥ sataḥ}%
\SaPair{नात्मोपकारकः कः स्यात्तेन यः समपेक्ष्यते ॥}{nātmopakārakaḥ kaḥ syāt tena yaḥ samapekṣyate}}
\SaBlock{\SaNum{4-283}{२८३}{1}%
\SaPair{अनपेक्षश्च किं भावोऽतथाभूतः कदाचन ।}{anapekṣaś ca kiṃ bhāvo 'tathābhūtaḥ kadācana}%
\SaPair{यथा न क्षेपभागिष्टः स एवोद्भूतनाशकः ॥}{yathā na kṣepabhāg iṣṭaḥ sa evodbhūtanāśakaḥ}}
\SaBlock{\SaNum{4-284}{२८४}{1}%
\SaPair{क्षणमप्यनपेक्षत्वे भावो भावस्य नेति चेत् ।}{kṣaṇam apy anapekṣatve bhāvo bhāvasya neti cet}%
\SaPair{भावो हि स तथाभूतोऽभावे भावस्तथा कथम् ॥}{bhāvo hi sa tathābhūto 'bhāve bhāvas tathā katham}}
\SaBlock{\SaNum{4-285}{२८५}{1}%
\SaPair{येऽपरापेक्षतद्भावास्तद्भावनियता हि ते ।}{ye 'parāpekṣatadbhāvās tadbhāvaniyatā hi te}%
\SaPair{असम्भवद्विबन्धेव सामग्री कार्यकर्मणि ॥}{asambhavadvibandheva sāmagrī kāryakarmaṇi}}
\bookmark[dest=sa4-286,level=2]{\unichar{2358}\unichar{2381}\unichar{2354}\unichar{2379}\unichar{2325}\unichar{2307} \unichar{2408}\unichar{2414}\unichar{2412}}%
\SaBlock{\SaNum{4-286}{२८६}{1}%
\SaPair{अनध्यवसितावगाहनमनल्पधीशक्तिनाप्य्}{anadhyavasitāvagāhanam analpadhīśaktināpy}%
\SaPair{अदृष्टपरमार्थसारमधिकाभियोगैरपि ।}{adṛṣṭaparamārthasāram adhikābhiyogair api}%
\SaPair{मतं मम जगत्यलब्धसदृशप्रतिग्राहकं}{mataṃ mama jagaty alabdhasadṛśapratigrāhakaṃ}%
\SaPair{प्रयास्यति पयोनिधेः पय इव स्वदेहे जराम् ॥}{prayāsyati payonidheḥ paya iva svadehe jarām}}

\clearpage\pagestyle{reader}
\bookmark[dest=parten0,level=0]{English}%
\PageHead{parten0}{English}{Opening verses}
\renewcommand{\RightName}{Opening verses}
\noindent\Small{Earlier readings\quad \Go{refHG}{Hayes and Gillon} and \Go{refHay}{Hayes}\quad\Go{earlier0}{Guide}\quad\Go{earlier}{Pramāṇa}}\par\vskip 6pt
\bookmark[dest=eno1,level=1]{1\unichar{8211}2   Homage and purpose}%
\ENum{o1}{1}{1}I bow to Samantabhadra, good in every way, who has shaken off the net of conception, whose form is deep and vast, whose light spreads in every direction.
\NewPara%
\ENum{o2}{2}{1}Most people cling to the commonplace and have little power of understanding. They have no use for what is well said. Stained by envy, they even hate the one who says it. So it never even occurs to me that this work will help others. Yet my heart is set on it. Long practice in what is well said has fed my passion for it.

\bookmark[dest=parten1,level=1]{I   Inference for oneself}%
\PageHead{parten1}{Chapter I}{Inference for oneself}
\renewcommand{\RightName}{Inference for oneself}
\noindent\Small{Earlier readings\quad \Go{refHG}{Hayes and Gillon}, \Go{refMN64}{Mookerjee and Nagasaki} and \Go{refK23}{Kilty}\quad\Go{earlier1}{Guide}\quad\Go{earlier}{Pramāṇa}}\par\vskip 6pt
\bookmark[dest=en1-1,level=2]{1\unichar{8211}6   Three kinds of reason}%
\EnSection{1-1}{Three kinds of reason}%
\ENum{1-1}{1}{1}A reason is a property of the subject, pervaded by the property we want to prove of it. There are just three kinds, since only these three satisfy the rule that the reason cannot occur without what it proves. Anything else only looks like a reason.
\ENum{1-2}{2}{1}An effect is a reason for inferring just those features of its cause without which it cannot occur. A thing’s nature, too, is a reason for inferring whatever follows from the mere presence of that nature.
\NewPara%
\ENum{1-3}{3}{1}When the means of knowledge do not come into play with respect to something absent, we in turn do not treat it as present. In some cases, depending on how the reason is qualified, we also know it to be absent.
\ENum{1-4}{4}{1}Non-perception bearing on absence takes four forms. We establish the presence of something incompatible with the thing, or of an effect of what is incompatible with it. Or we fail to establish the presence of its cause or of the thing itself. In all four cases what is at issue must be perceptible by nature.
\NewPara%
\ENum{1-5}{5}{1}Suppose you offer as your reason that you perceive a cause of something incompatible with the thing in question. That reason can lead you astray unless the two causes are themselves incompatible.
\ENum{1-6}{6}{1}Even when we use an effect of what is incompatible, we must take place, time and the like into account. Otherwise our reason might lead us astray, as ashes do if we use them to prove it isn’t cold here.
\bookmark[dest=en1-7,level=2]{7\unichar{8211}10   What causes tell us}%
\EnSection{1-7}{What causes tell us}%
\ENum{1-7}{7}{1}When we infer from the full set of causes that an effect can arise, this counts as an inference from their nature, since their fitness to produce the effect depends on nothing else.
\ENum{1-8}{8}{1}The full set of causes is inconclusive as a reason for inferring the effect itself. The effect depends on a transformation of the capacities that result from that set, and something may get in the way.
\NewPara%
\ENum{1-9}{9}{1}When color and the like depend on the same full set of causes as taste, we know them from taste by inferring a property of the cause, just as we know from smoke that the fuel has changed.
\ENum{1-10}{10}{1}There is no taste unless the capacity of its cause comes into play. That very activity helps produce the other qualities. So we know both the earlier cause and the qualities present along with the taste by taking the effect as our sign.
\bookmark[dest=en1-11,level=2]{11\unichar{8211}22   When failure to see leaves doubt}%
\EnSection{1-11}{When failure to see leaves doubt}%
\ENum{1-11}{11}{1}But to infer an effect from an incomplete set of causes is to leave something open, since the set lacks the capacity. An example is inferring desire from the body.
\ENum{1-12}{12}{1}Suppose we see an effect of a kind common to several cases and infer one particular cause merely because we have never seen the effect in a dissimilar case. That only looks like a means of knowledge. An example is inferring from someone’s speech that they are subject to desire or the like.
\NewPara%
\ENum{1-13}{13}{1}Just because we haven’t seen the reason in a dissimilar case, it doesn’t follow that it never deviates. It still might, as when we infer that the grains of rice in a pot are cooked.
\ENum{1-14}{14}{1}If all you can offer for a reason’s co-absence is that you haven’t seen it in dissimilar cases, you are left in doubt. That is why such a reason is said to leave something open.
\NewPara%
\ENum{1-15}{15}{1}So the Master taught that we must be certain of all three features of a reason. This guards against reasons that are unestablished, that prove the opposite or that deviate.
\ENum{1-16}{16}{0}And what of stating the dissimilarity to counter a reason that deviates? If all that tells us is that we haven’t seen the reason in dissimilar cases, we know that much without being told.
\ENum{1-17}{17}{1}Nor is the reason necessarily absent just because someone says, “It isn’t there.” If we are shown the reasoning that explains why it isn’t there, then we know it isn’t.
\NewPara%
\ENum{1-18}{18}{1}If not seeing a reason established its absence, why would a reason that leaves something open count as deviating? Even co-absence alone would make a reason valid. Nor would the Master have needed to explain how the fault of being unestablished applies here.
\NewPara%
\ENum{1-19}{19}{1}Then a property peculiar to the subject would justify ruling out both alternatives just because we haven’t seen it in either kind of case. “Another means of knowledge refutes that conclusion.” In that case, merely failing to see something doesn’t establish its absence.
\ENum{1-20}{20}{1}By the same token, another means of knowledge might refute the conclusion in other cases too. And there would be no objection to ruling out a particular kind of touch in the substances we have observed simply because we have not noticed it there.
\NewPara%
\ENum{1-21}{21}{1}We see that the capacities of substances vary with place and other circumstances. Seeing a particular capacity in one case is not enough to be sure it is there in another.
\ENum{1-22}{22}{1}If non-perception cannot prove the absence of a self, of consciousness in clay and so on, how can that very same non-perception prove the absence of a reason in dissimilar cases?
\bookmark[dest=en1-23,level=2]{23\unichar{8211}30   What an example shows}%
\EnSection{1-23}{What an example shows}%
\ENum{1-23}{23}{1}So the absence of a nature that goes with a thing’s mere existence rules out that thing itself. Or the absence of a cause rules out its effect. For a thing cannot occur without its nature, or an effect without its cause.
\ENum{1-24}{24}{1}Otherwise how could the absence of one thing imply the absence of another? Just because a man has no horses, must he have no cows either?
\ENum{1-25}{25}{0}And how could the presence of one thing imply the presence of another? Just because a man has cows, must he have horses too?
\NewPara%
\ENum{1-26}{26}{1}So in giving an example by dissimilarity here we need not name an actual subject. For we can grasp co-absence even from the statement “Where what is to be proved is absent, the reason too is absent.”
\ENum{1-27}{27}{0}To anyone unfamiliar with the connection, the example shows that what is to be proved belongs to the very nature of the reason or is its cause. For those who know the connection, we need only state the reason.
\ENum{1-28}{28}{1}That is just why, once the relation is known, stating either co-presence or co-absence calls the other to mind as well, since it follows from what was said.
\NewPara%
\ENum{1-29}{29}{1}So we can also give as a reason for denying something the absence of its cause or of a property that pervades it, or our failure to perceive the thing itself when we would perceive it if it were there.
\ENum{1-30}{30}{1}Though we have described three kinds of non-perception, there are many ways of using them in a proof. We can cite our failure to perceive one of the three, our perceiving something incompatible with it, and so on.
\bookmark[dest=en1-31,level=2]{31\unichar{8211}38   Why smoke implies fire}%
\EnSection{1-31}{Why smoke implies fire}%
\ENum{1-31}{31}{1}What ensures that one thing never occurs without another is either the relation of effect to cause or a determining nature. Neither failing to see nor seeing gives us that assurance.
\ENum{1-32}{32}{1}Otherwise, what could make it a fixed rule that one thing must be present whenever others are? Or what could make a property necessary if it depends on some further cause, as the color a cloth takes on depends on dye?
\ENum{1-33}{33}{1}For a property that depends on a further cause would be distinct from the thing itself. If it comes later, it can’t be the thing’s cause. And even if it is an effect, why must it follow?
\NewPara%
\ENum{1-34}{34}{1}Smoke is an effect of fire, the devourer of offerings, for it has the mark of an effect. If smoke occurred without fire, it would have to be uncaused.
\ENum{1-35}{35}{1}What has no cause would either always exist or never exist, since it depends on nothing else. It is dependence that makes it possible for things to occur only at certain times.
\NewPara%
\ENum{1-36}{36}{1}If Śakra’s head has the nature of fire, it simply is fire. If it doesn’t have the nature of fire, how could smoke arise there?
\ENum{1-37}{37}{0}For fire is by nature a cause of smoke. It has that particular capacity. If smoke arose from something that was no cause of smoke, it would have no cause.
\ENum{1-38}{38}{1}When co-presence and co-absence show us what a thing depends on, that is the cause of its distinctive nature. Nothing of that nature can therefore arise from a cause of a different kind.
\bookmark[dest=en1-39,level=2]{39\unichar{8211}42   A thing and its nature}%
\EnSection{1-39}{A thing and its nature}%
\ENum{1-39}{39}{1}Nor can a thing occur without a nature that goes with its mere existence. If that nature were absent, the thing itself would be absent, since there is no difference between them.
\NewPara%
\ENum{1-40}{40}{1}Since each thing is determined by its own nature, all things are by nature set apart both from others of their own kind and from things of other kinds.
\ENum{1-41}{41}{1}So we conceive of different universals that apply to those particulars. Each has its basis in a different way of setting the particulars apart.
\ENum{1-42}{42}{1}It follows that the distinction conveyed by the name of one property cannot be conveyed by the name of another. That is why the reason and what it proves have distinct roles.
\bookmark[dest=en1-43,level=2]{43\unichar{8211}51   What remains to prove}%
\EnSection{1-43}{What remains to prove}%
\ENum{1-43}{43}{0}When the single nature of a thing is itself perceived, what other part could remain unseen for the means of knowledge to examine,
\ENum{1-44}{44}{1}unless something led us astray and we attributed another property to it, as when a likeness in color makes us take mother-of-pearl for silver?
\ENum{1-45}{45}{0}So when we see a thing, we do see every property it has. We turn to proof because error keeps us from being sure of what we see.
\NewPara%
\ENum{1-46}{46}{1}And if inference too grasped the real thing itself, becoming certain of one of its properties would mean grasping them all. This difficulty does not arise if the object is exclusion.
\ENum{1-47}{47}{1}That is why a sign is said to have exclusion for its object. Otherwise, once the subject is established, what else remains to be established?
\NewPara%
\ENum{1-48}{48}{1}Even when we have seen something without superimposing a contrary aspect on it, the conceptual cognition that takes the general as its object concerns the exclusion of just that contrary aspect.
\ENum{1-49}{49}{0}A judgment and the thought that superimposes the contrary stand in each other’s way. So we see that the judgment operates where that superimposition is absent.
\ENum{1-50}{50}{1}There are just as many judgments, and just as many words, as there are superimpositions of aspects to be ruled out. That is why they have different ranges.
\ENum{1-51}{51}{1}Otherwise, once a single word or cognition took in the whole of a real thing, nothing would be left for another to grasp. All the words for that thing would be synonyms.
\bookmark[dest=en1-52,level=2]{52\unichar{8211}58   A thing and its qualifications}%
\EnSection{1-52}{A thing and its qualifications}%
\ENum{1-52}{52}{1}Suppose, as some hold, that cognition grasps a thing as differentiated by its many qualifications. The thing’s very nature is one with the capacities by which it helps those qualifications. Even on this view,
\ENum{1-53}{53}{1}if we grasp the thing in every respect, which of the qualifications it helps could we still be unsure of? The thing and the qualification it helps are linked by the thing’s very nature. To know either as such is to grasp both.
\NewPara%
\ENum{1-54}{54}{0}Now suppose the capacities by which the thing helps its properties are distinct from it. What makes them its capacities if it does nothing to help them? And if it helps them by further distinct capacities, the regress is infinite.
\ENum{1-55}{55}{1}Take a thing we grasp as helping one qualification. There are no separate capacities to help the others that stay out of sight when we see it. So in grasping that thing we would grasp all its qualifications.
\NewPara%
\ENum{1-56}{56}{1}If you allow a further means of knowledge to remove error after a first judgment has grasped the thing, you have established that the second has the ruling out of error for its object. The same holds for the first judgment,
\ENum{1-57}{57}{1}since it operates where the contrary has not been superimposed. Besides, how can a form that our judgments leave uncertain be the object of those judgments?
\ENum{1-58}{58}{1}Even when perception grasps a particular that has no parts, we recognize only those distinctions for which the conditions for judgment are present.
\bookmark[dest=en1-59,level=2]{59\unichar{8211}67   What grammatical distinctions show}%
\EnSection{1-59}{What grammatical distinctions show}%
\ENum{1-59}{59}{1}There too, words and judgments such as “being set apart from others” and “what is set apart from others” follow convention.
\ENum{1-60}{60}{1}Although both expressions denote one thing, a case ending that marks a distinction applies as if they denoted different things, because of a slight difference in what is meant.
\ENum{1-61}{61}{1}The two conventions differ according to what the person wants to know. The basis of the difference is that one expression sets other distinctions aside and the other leaves them open.
\ENum{1-62}{62}{1}This is the only difference anywhere between a word for a substance and a word for its property. So there is no difference at all in the thing they denote.
\NewPara%
\ENum{1-63}{63}{1}Someone wishing to convey that meaning may use a suffix added to a noun stem, a suffix added to a verbal root or some other expression. There is no further difference.
\NewPara%
\ENum{1-64}{64}{1}This answers a charge against the view that a word’s object is the exclusion of what is other. The charge is that this view invites the same objection as the view that a word denotes the bearer of a universal. The fault would arise only if the universal and its bearer were distinct.
\NewPara%
\ENum{1-65}{65}{0}Objections based on the genitive case, differences in grammatical number and the like have force against those who hold that words are governed by real things and do not depend primarily on what the speaker wants to say.
\ENum{1-66}{66}{0}A word expresses what speakers assign it to express, in just the way they assign it, without depending on an external object.
\ENum{1-67}{67}{1}What grounds the distinction between many and one, for instance, when we use a plural for one wife and a singular for six cities? Or what grounds the distinction in “the nature of space” and “spaceness”?
\bookmark[dest=en1-68,level=2]{68\unichar{8211}75   How different things appear alike}%
\EnSection{1-68}{How different things appear alike}%
\ENum{1-68}{68}{1}A cognition based on different things presents the appearance of a single thing. It covers the form of the things themselves with its own form.
\ENum{1-69}{69}{1}Beneath this covering their differences lie covered up. Though different in themselves, the things appear to be the same in some respect.
\ENum{1-70}{70}{0}We speak of a universal as existing because this cognition takes it to exist. Ultimately no universal exists as this cognition conceives it.
\NewPara%
\ENum{1-71}{71}{1}No individual recurs in another, and nothing else appears that recurs in them all. And how could a form inseparable from a cognition pass over into another thing?
\ENum{1-72}{72}{0}So taking things to have one and the same nature is a false conceptual thought. Its seed is the difference between those things and others that do not bring about the same result. That is the difference a name is meant to convey.
\NewPara%
\ENum{1-73}{73}{1}Certain things, though different, are by nature fitted to bring about one and the same result, such as a single judgment that takes things to be the same, or the cognition of an object. A sense and the other conditions of perception are an example.
\ENum{1-74}{74}{0}Or take herbs. Different as they are, we see that some, together or each on its own, relieve fever and the like, while others do not.
\ENum{1-75}{75}{1}A universal cannot be what does this work. It never varies, so the effect too would never vary, even if the soil the herbs grew in and other conditions varied. Besides, being permanent, a universal can give no help.
\bookmark[dest=en1-76,level=2]{76\unichar{8211}84   The object of conceptual thought}%
\EnSection{1-76}{The object of conceptual thought}%
\ENum{1-76}{76}{1}Grasping a thing’s nature gives rise to a conceptual cognition. Though it has no real object, it seems to have that very thing for its object. It rests on the thing’s difference from others that do not produce the same effect.
\ENum{1-77}{77}{1}A form appears in that cognition as though it were external, one and set apart from other things. It has no reality, since it can play no part in the examination.
\NewPara%
\ENum{1-78}{78}{1}Objects take form in cognition by being set apart. That is why they appear to be alike. In turn,
\ENum{1-79}{79}{1}those very objects appear as set apart from something else. Cognitions and expressions concerning the universals we ascribe to them and the way these apply to the same subject give rise to everyday usage whose object is unreal.
\ENum{1-80}{80}{1}All this everyday usage rests on things excluding one another. Its object, then, is the exclusion of what is other. It also enables us to reach a real thing
\ENum{1-81}{81}{1}where there is a connection with that thing, as in the inference described above. Elsewhere it fails, even when the error is the same, as when we mistake the light of a lamp for a jewel.
\NewPara%
\ENum{1-82}{82}{1}In everyday dealings we thus treat many things as one when they produce the same effect. The expressions and cognitions we use rest on their difference from things that do not produce that effect.
\ENum{1-83}{83}{1}Likewise, to bring out how a single thing produces many effects, we understand it to have many properties. For each effect we distinguish it from things that do not produce that effect.
\ENum{1-84}{84}{1}We follow common usage when we speak of a word’s meaning and of different terms applying to the same subject, though neither really exists. Neither is possible in the real thing itself.
\bookmark[dest=en1-85,level=2]{85\unichar{8211}91   Proof and everyday usage}%
\EnSection{1-85}{Proof and everyday usage}%
\ENum{1-85}{85}{0}People ordinarily distinguish a property from its subject and treat the two as different or as one, without examining how things really are.
\ENum{1-86}{86}{0}Taking this usage just as it stands, the wise lay out what is to be proved and what proves it, to lead people to what is ultimately real.
\NewPara%
\ENum{1-87}{87}{1}In themselves, truly real things neither merge into one nor split into many. It is a disturbance of cognition that makes us see one form in many things or many forms in one.
\ENum{1-88}{88}{1}So the distinction between a universal and a distinguishing feature, too, belongs to the object as conceived. We conceive of different properties of the particular itself on the basis of what sets it apart from others.
\NewPara%
\ENum{1-89}{89}{1}When we conceive what is to be proved and what proves it, we lose sight of the real thing. What we grasp here is a distinguishing feature blended with a universal. We do not grasp the particular.
\ENum{1-90}{90}{0}There is no way to grasp the particular in terms of what is common, what is different and so on. Differences of so many kinds cannot belong to that one thing.
\ENum{1-91}{91}{0}Its form differs from that of everything else. No word or conception can make it known in that form, for both operate only through the general.
\bookmark[dest=en1-92,level=2]{92\unichar{8211}97   What words are for}%
\EnSection{1-92}{What words are for}%
\ENum{1-92}{92}{1}Words tell us what convention has fixed. A convention is meant for later use. By then the particular is gone, so we cannot make a convention for it.
\ENum{1-93}{93}{1}We link words to things in the hope that someone who recognizes which things are capable of effective action will set out to bring it about.
\NewPara%
\ENum{1-94}{94}{1}Now a universal is unfit for effective action. “But the individual that has it can act.” Then why not link the word directly to the individual? “Because there are infinitely many.” There are just as many when we take them as having the universal.
\ENum{1-95}{95}{0}Things that perform that action all differ from things that do not. Why not base the convention on this common difference? “But we face the same difficulty as we did with the bearers of a universal.” So be it. We have no need of a separate universal.
\NewPara%
\ENum{1-96}{96}{1}Besides, we use a word so that the listener will seek what can do the work and pass over the rest. How can the listener do that unless the word marks off what can do it from what cannot?
\ENum{1-97}{97}{0}And if the word does mark it off, isn’t that all words are for? What use have you for a further universal?
\bookmark[dest=en1-98,level=2]{98\unichar{8211}112   Recognizing different things as the same}%
\EnSection{1-98}{Recognizing different things as the same}%
\ENum{1-98}{98}{1}Once we see different things perform the same effective action in each case, such as giving rise to a cognition, and link them with words that set them apart from the rest,
\ENum{1-99}{99}{1}we can have the thought “This is the very same one” even when we see a different thing. Even on your account this recognition cannot come from the universal alone,
\ENum{1-100}{100}{0}for if we always knew the universal alone, this cognition would never reveal the individual. And if we never grasped the individual as connected with the universal,
\ENum{1-101}{101}{1}we could never be sure the individual had that universal. How then could we speak of it as having one? “The individuals cause the cognition with the help of that one real thing.”
\NewPara%
\ENum{1-102}{102}{0}If so, does that one real thing do away with their diversity? Yet it was precisely because of their diversity that you refused to let them cause a single cognition.
\NewPara%
\ENum{1-103}{103}{0}“Even many individuals can produce the same cognition if they depend on one thing.” But suppose that even if we leave out any one of the individuals,
\ENum{1-104}{104}{1}the universal can still produce the cognition. Then the individuals have no power to produce it, so the cognition does not grasp them. We see that blue and the other colors each have the capacity to produce a visual cognition separately,
\ENum{1-105}{105}{1}so we can establish their capacity to do so together as well. We can establish no such independent capacity for an individual to produce recognition. “The universal can produce recognition only with the help of one or another individual.”
\NewPara%
\ENum{1-106}{106}{0}Then how could those individuals help one universal and yet be unable to help one cognition? Besides, the universal would be their effect, since to help is to produce.
\NewPara%
\ENum{1-107}{107}{1}“A cognition cannot present different things in just the same way.” But the appearances in our cognitions do differ. After all, we grasp the things as alike.
\ENum{1-108}{108}{1}“If they’re alike, how can we grasp them in different cognitions?” Likeness consists in producing a single effect. “But their effect is a cognition, and that differs in each case.”
\ENum{1-109}{109}{0}The cognitions count as one because they give rise to a single judgment that the things are the same. The individuals too count as one because they give rise to that one cognition.
\NewPara%
\ENum{1-110}{110}{0}What they have in common is just their separation from things that do not produce that effect. We see nothing else common to them all, and we have ruled out any such thing. A convention serves to make that separation known.
\ENum{1-111}{111}{1}The aim is to guide us in acting so we avoid what cannot produce that effect. A word gives rise to a cognition with no real object. Its only seed is the separateness of real things. In this cognition a form that cannot produce the effect appears like the things that can.
\ENum{1-112}{112}{1}Even so, the word is held not to deceive us about the thing, since it helps us avoid what cannot produce that effect and rests on differences between real things.
\bookmark[dest=en1-113,level=2]{113\unichar{8211}121   How we learn the word \unichar{8220}tree\unichar{8221}}%
\EnSection{1-113}{How we learn the word “tree”}%
\ENum{1-113}{113}{1}Thus a word has the exclusion of what is other for its object, since it rests on things that produce that effect. Some argue, “If we grasp what ‘tree’ means by setting trees apart from non-trees, our grasp of each
\ENum{1-114}{114}{1}depends on our grasp of the other. So if we fail to grasp one, we grasp neither, and no convention is possible.”
\NewPara%
\ENum{1-115}{115}{1}On their own account, when they make the convention, do they rule out non-trees or not? If they do, how did they know them beforehand without grasping what a tree is?
\ENum{1-116}{116}{0}If the convention does not rule non-trees out, people using the word would no more avoid them than they would avoid any particular kind of tree.
\NewPara%
\ENum{1-117}{117}{1}“We don’t affirm one thing by denying another. We point to a single thing in front of us and establish the convention ‘This is a tree.’ We understand the same thing
\ENum{1-118}{118}{0}in everyday usage too, so there’s no such fault.” But you still face the same dilemma. Does “This is a tree” mean “This too is a tree” or “Only this is a tree”?
\NewPara%
\ENum{1-119}{119}{1}Once we have the single cognition called “judging things to be the same,” we distinguish for ourselves which things cause it and which do not.
\ENum{1-120}{120}{1}The things present in that cognition appear as if they caused it, lacked the form of what does not cause it and had a single form.
\ENum{1-121}{121}{1}We assign an expression to their difference from the rest so that the listener can distinguish them for himself. A cognition that grasps this difference from the expression mistakenly sees it as if it were one real thing.
\bookmark[dest=en1-122,level=2]{122\unichar{8211}128   What even \unichar{8220}knowable\unichar{8221} rules out}%
\EnSection{1-122}{What even “knowable” rules out}%
\ENum{1-122}{122}{1}We use a word to turn the mind away from one thing and direct it to another, for the word singles out what it means.
\ENum{1-123}{123}{1}Otherwise there would be no point in using it. So even a word like “knowable,” when put to use, has something to rule out.
\NewPara%
\ENum{1-124}{124}{1}We set aside what a thing differs from and apply the word to that difference. The difference appears in the same form for everything that differs in this respect.
\ENum{1-125}{125}{1}This is just the difference meant by saying that we come to know a certain aspect of a real thing through its being set apart from what is other. Yet even that aspect has no form of its own at all.
\ENum{1-126}{126}{1}In learning that aspect from words, we learn at the same time that other things are ruled out. We learn of no further thing qualified by something else.
\NewPara%
\ENum{1-127}{127}{1}Nor does a word do two jobs, for each thing is what the other is not. This difference has no form. To see it as having a form is a disturbance of cognition.
\ENum{1-128}{128}{1}That is just why this difference is not ultimately real. Suppose otherwise. Yet a real thing’s being set apart cannot itself be a real thing, for we speak of “this thing’s difference from that one.”
\bookmark[dest=en1-129,level=2]{129\unichar{8211}136   How two words name one thing}%
\EnSection{1-129}{How two words name one thing}%
\ENum{1-129}{129}{1}A single word or sign serves to cut off one association. It does not express a real thing set apart from everything else,
\ENum{1-130}{130}{1}whose mere mention would let us know it in full by the power of the thing itself. That is why words can give different results even when they have a single support.
\NewPara%
\ENum{1-131}{131}{1}Suppose a word indicates one exclusion without ruling out another. If what the second singles out falls under that word and appears as one with what the first singles out,
\ENum{1-132}{132}{0}the words can then refer to the same thing, in keeping with that cognition. In making an exclusion a word can touch on a property of a real thing,
\ENum{1-133}{133}{1}for that distinction really is there in the thing. A word could not do that if it expressed a single real universal. We know for certain that what would be visible but fails to appear in cognition is absent.
\NewPara%
\ENum{1-134}{134}{1}That is why words, and cognitions that range over the general, were said to have the exclusion of what is other for their object. They cannot take a real thing itself as their object.
\ENum{1-135}{135}{1}If the form of a real thing is one, how could cognitions of it take different forms? Nor can one and the same thing be both present and absent in the very same individual.
\ENum{1-136}{136}{1}And if the universal were a separate thing, there would be no ground for treating things as the same. These faults do not arise, since in every case things are set apart from others.
\bookmark[dest=en1-137,level=2]{137\unichar{8211}142   One word for many things}%
\EnSection{1-137}{One word for many things}%
\ENum{1-137}{137}{1}When different things produce the same effect and we want to point them out as producing it, naming them one by one would be cumbersome, impossible and pointless. So a single word for them all
\ENum{1-138}{138}{1}was established by the elders on the basis of what sets those things apart from the ones that lack that effect. They did not assign it to the particular itself, since each thing’s nature belongs to it alone.
\NewPara%
\ENum{1-139}{139}{1}Śābaleya’s form is not Bāhuleya’s. Yet both are set apart from things that lack that effect.
\ENum{1-140}{140}{1}And how could the word be the same unless what it meant was in some way the same? So even having that effect is understood to be just a matter of differing from what lacks it.
\NewPara%
\ENum{1-141}{141}{1}Take a case like that of the eye and the other causes that together yield a single result, a cognition of form. Since we can refer to them all alike in terms of that effect,
\ENum{1-142}{142}{1}someone could coin a conventional word to make them all known at once, even without a separate universal of that form.
\bookmark[dest=en1-143,level=2]{143\unichar{8211}149   Supporting a universal or making it manifest}%
\EnSection{1-143}{Supporting a universal or making it manifest}%
\ENum{1-143}{143}{1}“One word can apply to many things because one universal is present in them.” But neither way of being present makes sense for a universal, whether it rests on them for support or they make it manifest.
\ENum{1-144}{144}{1}Nothing can help a permanent thing, so it has no support. A bowl, for instance, has the capacity to make jujubes and the like arise again in the very same place when they would otherwise fall.
\ENum{1-145}{145}{0}Even that capacity is out of the question here. Nor does an individual keep the universal in place, since the universal remains even in that individual’s absence. And if we ask whether its staying there is distinct from the universal or identical with it, neither answer makes sense.
\NewPara%
\ENum{1-146}{146}{1}What can be made manifest is a thing that depends on something else to become fit to give rise to a cognition of itself. What causes that fitness is held to produce the thing itself.
\ENum{1-147}{147}{1}If it was already fit to do that, it makes no sense for it to depend on something else for that purpose. How, then, could the individual that has the universal make it manifest, when the universal cannot change?
\ENum{1-148}{148}{1}Nor does the individual prepare the sense faculty the way eye salve does, for our cognition of the universal is the same whether that individual is present or absent.
\ENum{1-149}{149}{1}And if you accept that whatever makes a universal manifest has that universal, then a lamp that lights up cowness must itself have cowness, and so on.
\bookmark[dest=en1-150,level=2]{150\unichar{8211}156   A familiar universal in new individuals}%
\EnSection{1-150}{A familiar universal in new individuals}%
\ENum{1-150}{150}{1}Whether you think a universal is distinct from the individual or identical with it, if you insist that it really exists, how can we recognize the universal in new individuals?
\ENum{1-151}{151}{1}For we cannot see in another individual the very same real thing we saw in one. If it is identical with the individual, it does not recur in another. If it is distinct, it has no support.
\NewPara%
\ENum{1-152}{152}{1}The universal does not go there. It was not there before, yet there it is afterward. It has no parts and never leaves its first support. What a succession of troubles!
\ENum{1-153}{153}{1}How very reasonable! Without budging from its own place, a universal present in one individual is present in another born somewhere else.
\ENum{1-154}{154}{0}The universal is not even related to the place where the new individual stands, yet it pervades the individual in that place. What a marvel!
\NewPara%
\ENum{1-155}{155}{1}If a universal is everywhere, then once an individual makes it manifest in one place we should see it everywhere, since it is the same throughout. Nor does it depend on the individual.
\ENum{1-156}{156}{1}For unless we perceive what makes something manifest, we do not perceive what it makes manifest. Why, then, do you accept the reverse order for a universal and its bearer?
\bookmark[dest=en1-157,level=2]{157\unichar{8211}162   Who counts as a cook}%
\EnSection{1-157}{Who counts as a cook}%
\ENum{1-157}{157}{0}Take cooks, for example. One word, “cook,” can apply to many cooks even without a single thing common to them all. The action cannot account for this, since it differs in each case. Nor can the universal of the action, since it rests in the action.
\ENum{1-158}{158}{1}That universal is the ground for a different word. Besides, the action does not last. Once the relation is gone, it makes no sense to treat the universal as the cause of the word “cook,”
\ENum{1-159}{159}{1}for that would let the word apply too widely. Nor can a nonexistent action be the ground of either the cognition or the expression. That would leave both without a ground. Nor can a capacity serve, since it does not recur from person to person.
\NewPara%
\ENum{1-160}{160}{1}If there were a universal such as being a cook, it would be manifest from the outset, like existence and the rest. If it were not, it would not become manifest later either, since nothing would have changed.
\ENum{1-161}{161}{1}“The person needs the help of the action to make that universal manifest.” What cannot change has no such need. And even if the person gained something more, that would make the person momentary. How could such a person act?
\ENum{1-162}{162}{1}All things are alike in differing from one another. Whatever closeness lets a universal extend to some but not to others, let that very closeness be the ground of both the word and the cognition.
\bookmark[dest=en1-163,level=2]{163\unichar{8211}174   How different causes produce one effect}%
\EnSection{1-163}{How different causes produce one effect}%
\ENum{1-163}{163}{1}“If all that things have in common is what sets them apart from others, the effect of one could not also be the effect of another, since the two would be utterly different.”
\ENum{1-164}{164}{1}If many things brought about a single effect by having one nature, then the helping causes would be pointless, since that nature is already there in any one of them alone.
\ENum{1-165}{165}{0}That common form does not go away. It is the particulars that can be absent. Since there is no result when even one is absent, the effect arises from the particulars.
\NewPara%
\ENum{1-166}{166}{1}Only what is capable of effective action is ultimately real. And what can act does not recur across things. From what does recur no effect can arise.
\ENum{1-167}{167}{1}So even though things differ in nature, one is a cause and another is not. That is their nature. But if there were no difference, one and the same thing would perish and arise at once.
\NewPara%
\ENum{1-168}{168}{0}“There is also a difference, so this does not follow.” But a nature that remains when one thing perishes cannot be that thing’s own nature. How then could we think of one as the universal of the other, or the other as its particular?
\ENum{1-169}{169}{1}The exclusion of what is other has no nature of its own, so it makes no sense to ask whether it remains or not. Besides, the cognition of a universal is a disturbance, so on this score too the objection fails.
\NewPara%
\ENum{1-170}{170}{1}“How can anything other than the form that produces an effect also produce it?” The different particulars produce it. “But surely there is something the same in them too?”
\ENum{1-171}{171}{1}We have already said that they do not produce it by virtue of what is the same in them. Appearance too distinguishes them, since each has an appearance it shares with no other. The particular alone is the real thing. Other properties are ways it is set apart.
\ENum{1-172}{172}{1}We call it both effect and cause and accept it as the particular. All human activity has as its fruit either avoiding it or obtaining it.
\NewPara%
\ENum{1-173}{173}{1}Just as not everything can bring about everything even if all things are alike in being the same, so not everything can bring about everything even if all things are alike in being different.
\ENum{1-174}{174}{0}For if things differ, some can produce the effect by their very nature. But if they are the same, one and the same thing would both produce that effect and fail to produce it. That is a contradiction.
\bookmark[dest=en1-175,level=2]{175\unichar{8211}180   Difference and identity}%
\EnSection{1-175}{Difference and identity}%
\ENum{1-175}{175}{1}“There is a difference too, and that is why some things do not produce the effect.” Then the helping causes would not produce it either. “Or things take turns acting.” How could one and the same real thing take turns?
\ENum{1-176}{176}{1}Besides, a real thing said to have both the universal and the particular would face the extremes of complete difference and complete identity. Or the two would differ from each other, one being common and the other peculiar to the individual.
\NewPara%
\ENum{1-177}{177}{0}“The two can also differ in some respect.” If they differ in the very natures by which they count as particular and universal,
\ENum{1-178}{178}{0}they are simply different. Then the supposed universal and particular would no more be universal and particular to each other than pots and the like are to one another.
\NewPara%
\ENum{1-179}{179}{0}A person sets out with a particular nature in mind, wanting the result it can bring about. That nature is the basis for examining
\ENum{1-180}{180}{1}difference and sameness. Things do indeed differ by their own natures and resemble each other in what sets them apart from others. A real thing does not recur in another. Otherwise, among other consequences, we would go after either one indifferently.
\bookmark[dest=en1-181,level=2]{181\unichar{8211}185   The camel and the curds}%
\EnSection{1-181}{The camel and the curds}%
\ENum{1-181}{181}{1}This very argument also disposes of the unseemly jumble the shameless ones babble, since things can be absolutely different.
\ENum{1-182}{182}{1}If everything had both forms, there would be nothing to tell them apart. So when someone is told “Eat the curds,” why doesn’t he rush at a camel?
\ENum{1-183}{183}{1}Suppose there is some distinguishing feature that makes him act differently. That very feature is the curds. It is absent elsewhere, so a thing simply does not have both forms.
\NewPara%
\ENum{1-184}{184}{1}And if everything had the nature of everything else, we would have no distinct cognitions or words for different things. Without those distinctions you could not even state the doctrine that brings the differences together.
\NewPara%
\ENum{1-185}{185}{1}Since an absence has no form of its own, there can be no question of words for it expressing a form. What they express, then, is the ruling out of something.
\bookmark[dest=en1-186,level=2]{186   A thing\unichar{8217}s nature as a reason}%
\EnSection{1-186}{A thing’s nature as a reason}%
\ENum{1-186}{186}{1}To establish what is to be proved, we can give a thing’s nature as the reason, either with a particular qualification or on its own. To prove that a thing perishes, for example, we can say that it is an effect or simply that it exists.
\bookmark[dest=en1-187,level=2]{187\unichar{8211}197   Can we prove that something exists}%
\EnSection{1-187}{Can we prove that something exists}%
\ENum{1-187}{187}{1}“If the very fact that something exists can serve as a reason, why can’t we prove existence too? Particulars don’t recur in other cases. That’s as much an obstacle for the reason as for what we’re trying to prove.”
\NewPara%
\ENum{1-188}{188}{1}But suppose you set out to prove only that some unspecified subject exists. What would that get you? No one denies that much.
\ENum{1-189}{189}{1}Once you specify what distinguishes the thing whose existence you want to prove, your reason lacks co-presence. So in proving existence you’d be proving that something of a particular kind exists.
\ENum{1-190}{190}{0}But when the reason is simply that something is real, quite apart from its distinguishing features, co-presence holds. What’s to be proved pervades whatever is real.
\ENum{1-191}{191}{1}We can’t ascribe a property peculiar to what exists to something whose existence isn’t established. A property common to both what exists and what doesn’t can lead us astray. A property peculiar to what doesn’t exist would contradict what we’re trying to prove. How then can we prove that existence?
\NewPara%
\ENum{1-192}{192}{1}An established nature makes another nature known if we’re certain the second pervades the first. Or we can say that the absence of the pervading nature rules out the one it pervades.
\ENum{1-193}{193}{1}For example, whatever is an effect is impermanent. Or whatever doesn’t perish isn’t an effect. Perishing has no cause, so it follows from a thing’s very nature.
\ENum{1-194}{194}{1}For we don’t see things that depend on something else come about without fail. However plentiful the causes of perishing, in some case none might occur.
\ENum{1-195}{195}{1}This shows that every cause proposed by those who say perishing has a cause can fail as a sign of perishing. There’s no guarantee the effect will follow.
\NewPara%
\ENum{1-196}{196}{1}Besides, a supposed cause of perishing has no power to bring it about. So where we see a thing perish, it perishes by nature. Elsewhere too, then, things perish by nature.
\ENum{1-197}{197}{1}So every inference about an existing thing proceeds from either an effect or a thing’s nature. Only these two have a fixed connection with what each is to prove.
\bookmark[dest=en1-198,level=2]{198\unichar{8211}204   What non-perception establishes}%
\EnSection{1-198}{What non-perception establishes}%
\ENum{1-198}{198}{1}Speaking of something as existing presupposes a cognition. If we don’t perceive its existence, we ought not to speak of it as existing. In this sense non-perception has been called a means of knowledge.
\ENum{1-199}{199}{1}Many things fall outside the scope of a treatise, lie beyond the senses and have no sign. How could non-perception show that they don’t exist?
\ENum{1-200}{200}{0}Or we might say that such non-perception is no means of knowledge, since it gives us no certainty either way about existence. Yet in some cases non-perception can be a means of knowledge when it rests on a special kind of sign.
\NewPara%
\ENum{1-201}{201}{1}This rule concerns our failure to perceive a thing’s own nature or the sign that would reveal it. Failing to perceive the cause of an effect, however, proves the absence of the effect,
\ENum{1-202}{202}{1}and failing to perceive a pervading nature proves the absence of the nature it pervades, provided in either case that we have grounds for knowing that the cause or the pervading nature is absent.
\NewPara%
\ENum{1-203}{203}{1}When nothing could prevent us from seeing a visible thing if it were there, and we don’t perceive it, we know it isn’t there.
\ENum{1-204}{204}{0}And since a thing can’t exist in the presence of something incompatible with it, perceiving the one lets us be certain of the other’s absence.
\bookmark[dest=en1-205,level=2]{205\unichar{8211}212   What denying a word\unichar{8217}s meaning would entail}%
\EnSection{1-205}{What denying a word’s meaning would entail}%
\ENum{1-205}{205}{1}Conceptual thought arising from beginningless latent traces shapes a word’s meaning. That meaning is a property of three kinds, resting on what exists, what doesn’t exist, or both.
\ENum{1-206}{206}{1}To prove that this meaning has no basis in a real thing, we give as our reason that we don’t perceive it as having such a basis. We aren’t denying the meaning itself, since we’re using the word.
\NewPara%
\ENum{1-207}{207}{1}If words referred only to what is truly real, they couldn’t apply without a real basis to things that differ from one school of thought to another,
\ENum{1-208}{208}{0}or to what’s past or has yet to arise. Nor could anyone ever say anything false. So we take the object of speech to be something in the mind.
\NewPara%
\ENum{1-209}{209}{1}If you set out to deny the word’s meaning itself, you’d be rejecting the very subject that bears the property. There’d be no proving the property of that subject, and the property by itself is already established.
\ENum{1-210}{210}{1}When people debate whether something exists, they leave the word’s meaning undisputed. They’re concerned only with the real thing, for that’s what the result depends on.
\ENum{1-211}{211}{1}What use is it to those who want effective action to examine what’s incapable of it? What use is it to a woman who wants a lover to find out whether a eunuch is handsome or ugly?
\NewPara%
\ENum{1-212}{212}{1}What’s conceived is the meaning of the word, since that’s what conceptual cognition takes as its object. According to the teacher of reasoning, one property of that meaning is that it has no established basis in a real thing.
\bookmark[dest=en1-213,level=2]{213\unichar{8211}223   When to rely on scripture}%
\EnSection{1-213}{When to rely on scripture}%
\ENum{1-213}{213}{1}Words can occur without the real things they refer to. So they don’t establish how things are. They indicate what the speaker means to say.
\NewPara%
\ENum{1-214}{214}{1}A teaching deserves examination if it hangs together, sets out practicable means and tells us of a goal people seek. Nothing else does.
\ENum{1-215}{215}{1}For such a teaching to be free of deception means that neither perception nor either kind of inference refutes what it says about things seen and unseen.
\NewPara%
\ENum{1-216}{216}{1}When the word of someone we can rely on hasn’t deceived us, we expect the same of it in other cases. For lack of any other way, the cognition we get from it has been called inference even about matters out of sight.
\ENum{1-217}{217}{1}Or suppose we’ve established the truth about what to give up and what to adopt, and the means to each. Since the teaching doesn’t deceive us about what matters most, we call the cognition it gives us about other matters inference too.
\NewPara%
\ENum{1-218}{218}{1}Others hold that whether a statement is true to the facts depends on some special excellence in the speaker. I’d accept that if we could tell that a given speaker had that excellence.
\ENum{1-219}{219}{1}Still others hold that it’s hard to know another person’s faults or freedom from faults. It’s hard to find the means of knowing whether this particular person has faults or is free of them.
\NewPara%
\ENum{1-220}{220}{1}All the defilements grow weaker or stronger and have their opposites. So someone might rid themselves of defilements by practicing those opposites until they become second nature.
\ENum{1-221}{221}{1}Once what counters these faults has become second nature, it brings no trouble and takes what’s real as its object. Mistaken views can’t drive it out, however hard one tries, because the mind takes its side.
\NewPara%
\ENum{1-222}{222}{1}Every kind of fault is born of the view that there’s a self. That view is ignorance. With it comes attachment to oneself and what one takes to be one’s own, and from that come hatred and the rest.
\ENum{1-223}{223}{1}That’s just why the main source of the faults is called delusion in one place and the view that there’s a self in another. Giving it up puts an end to the faults.
\bookmark[dest=en1-224,level=2]{224\unichar{8211}237   Can speech no person made deceive us}%
\EnSection{1-224}{Can speech no person made deceive us}%
\ENum{1-224}{224}{1}Some say that since the faults that make speech false have their basis in a person, speech no person made must be true.
\ENum{1-225}{225}{1}Others ask why, since the good qualities that make speech true have their basis in a person, speech no person made shouldn’t be false.
\ENum{1-226}{226}{1}For the convention that lets words make their meaning known depends on people. So even speech no person made could be false.
\NewPara%
\ENum{1-227}{227}{1}If no person made the relation between word and meaning, even someone who didn’t know the convention would understand. If convention makes the relation manifest, what good is it to suppose a further relation?
\ENum{1-228}{228}{1}If words were each tied to one meaning, we couldn’t understand them in any other sense. If they were tied to many, they could convey the opposite of what we expect.
\ENum{1-229}{229}{1}And then there’d be no point in supposing that no person made the relation. You’d also have to give a reason why words and things, distinct as they are, must go together.
\ENum{1-230}{230}{1}If people couldn’t settle how to use words, words would have no meaning at all. But admit that they can, and you have a real elephant’s bath!
\NewPara%
\ENum{1-231}{231}{1}Since the things words refer to are impermanent, the relation can’t be permanent. So people must form the link between words and their meanings in their minds.
\ENum{1-232}{232}{1}Suppose the relation arose along with the things themselves. How could words change their very nature to its opposite? A relation formed in thought presents no such difficulty.
\NewPara%
\ENum{1-233}{233}{1}Suppose the relation, like a universal, is permanent and so survives the loss of its support. What can a support do for permanent things to earn the name of support?
\ENum{1-234}{234}{1}When the helping causes of a cognition come together, a thing arises fit to produce that cognition. That’s what those who understand reasoning call manifestation,
\ENum{1-235}{235}{1}even in the case of pots and the like. But if things that can’t change gain nothing new, what have their supposed causes of manifestation done for them? On what grounds can we say that these causes make them manifest?
\NewPara%
\ENum{1-236}{236}{1}If the relation were real and distinct from word and thing, we’d distinguish it from both in cognition, provided we could perceive it. If it weren’t distinct from them, there’d be just the two. For anything real those are the only possibilities.
\ENum{1-237}{237}{1}Since real things differ in their own forms, it’s conception that makes the relation. How could what already exists depend on something else? Or how could one thing’s own nature be the bond between two others?
\bookmark[dest=en1-238,level=2]{238\unichar{8211}246   The order of sounds and words}%
\EnSection{1-238}{The order of sounds and words}%
\ENum{1-238}{238}{1}Speech sounds exist but have no meaning of their own. Words and sentences are formed in thought. How could this supposedly real relation reside in something unreal?
\NewPara%
\ENum{1-239}{239}{1}They even hold, it seems, that no person made the sentences of the Veda because no one remembers their makers. And there are people who repeat even that! Shame on the darkness that pervades the world!
\NewPara%
\ENum{1-240}{240}{1}Someone argues that just as this person can’t recite this sequence of speech sounds and words without having heard it from someone else, neither can anyone else.
\ENum{1-241}{241}{1}But what other work that someone composed have you ever seen others recite without being taught it? Why not infer in the same way that no one composed it either?
\NewPara%
\ENum{1-242}{242}{1}Once we know what causes something of a given kind, we infer the same kind of cause in another case that shows no difference, even when its cause is unseen. For instance, if a fire whose fuel we can’t see is just like a wood fire, we infer that its fuel is wood.
\ENum{1-243}{243}{1}But when all we see is a resemblance to known effects, we have no difference to point to. All the reasons people spin out in such a case admit of exceptions.
\NewPara%
\ENum{1-244}{244}{1}At most, this would establish that reciting the Veda had no beginning. It wouldn’t establish that it was independent of people. If having no beginning meant that no person made the Veda, other things too would be independent of people.
\ENum{1-245}{245}{1}The same would go for the customs of barbarians and others, and even for expressions of disbelief. They too have no beginning, since the traces left by what came before form a continuous stream.
\ENum{1-246}{246}{1}Even if you proved that no one made any of these in that sense, what good would it do? And even if the Veda alone had no human author, the different interpretations we see raise doubts again.
\bookmark[dest=en1-247,level=2]{247\unichar{8211}258   Do we hear a whole sentence}%
\EnSection{1-247}{Do we hear a whole sentence}%
\ENum{1-247}{247}{1}What good would it do to prove that no person made the speech sounds of the Veda? They’re no different from those of ordinary speech. As for a sentence, there’s no such thing apart from the speech sounds, since we don’t perceive one.
\ENum{1-248}{248}{1}Suppose a sentence has many parts and the parts taken separately have no meaning. We then conceive of them as having a meaning they lack, much as we might picture someone as a lion.
\ENum{1-249}{249}{1}But if each part carries the whole meaning on its own, it’s a mistake to conceive of the sentence as having many parts. You’d understand the entire sentence on grasping any one part.
\ENum{1-250}{250}{1}And if all the parts were heard at once, how could we hear them at different times? The same difficulty arises if the sentence is one indivisible whole, since we can’t grasp an undivided thing in stages.
\NewPara%
\ENum{1-251}{251}{1}If it’s impermanent, it arises from effort. How could it fail to be made by a person? If it’s permanent and we can perceive it even once, we’d perceive it all the time, since nothing could obstruct it.
\ENum{1-252}{252}{1}You may say we fail to hear it because some helping cause is missing. By all means let the sound depend on something else. But then its nature can’t stay fixed.
\NewPara%
\ENum{1-253}{253}{1}If sounds didn’t pervade all space, we couldn’t hear them everywhere. If they did, everyone would hear them all at once.
\ENum{1-254}{254}{1}And if we perceive a sound only when it’s been prepared, what could prepare something that can’t change? The sense of hearing can indeed be prepared, but then it would hear every sound.
\NewPara%
\ENum{1-255}{255}{1}Suppose the sense of hearing differs with each preparation and so is restricted to a single object. How do we hear a hubbub of many sounds all together?
\ENum{1-256}{256}{1}You may say we hear mere sounds there and don’t hear what expresses the meaning. To believe there’s something distinct from the sounds takes a great deal of faith!
\ENum{1-257}{257}{1}When the other voices fall silent, how is it that we hear what expresses the meaning? And how could we distinguish different sounds if our sense of hearing had such a restricted capacity?
\ENum{1-258}{258}{1}Whatever faults lead you to think the sounds can’t express meaning, why wouldn’t those same faults apply to the expression you say the sounds make manifest?
\bookmark[dest=en1-259,level=2]{259\unichar{8211}268   Can speech sounds have a fixed order}%
\EnSection{1-259}{Can speech sounds have a fixed order}%
\ENum{1-259}{259}{1}You may say that a sentence is the order of its speech sounds. No, the order is nothing distinct from the sounds. And they can’t have a fixed arrangement, since that would rule out a different order.
\ENum{1-260}{260}{1}If, as you say, speech sounds pervade all space and are permanent, they can have no order in space or time. We’ve already seen the trouble with saying they’re impermanent or don’t pervade all space.
\NewPara%
\ENum{1-261}{261}{1}Nor can the sentence be the order in which the speech sounds become manifest. We’ve ruled out the manifestation of anything permanent. And the sounds are effects, since it’s only through the activity of the organs of speech that we establish their presence.
\ENum{1-262}{262}{1}If something is already there and cognition of a second thing gives rise to cognition of the first, we say the second makes the first manifest. Take a lamp. Otherwise, how would it differ from a producing cause?
\ENum{1-263}{263}{1}We invariably perceive sounds when all the organs of speech act together. That too shows the sounds are effects, since nothing that merely makes something manifest can guarantee we’ll perceive it.
\NewPara%
\ENum{1-264}{264}{1}And if by manifestation you mean the disappearance of what obscures the form of the sounds, what capacity could all the organs together have to bring about an absence?
\ENum{1-265}{265}{1}If the organs merely made sounds manifest, other things too would have to be merely made manifest, since in this respect they’re no different from sounds. Grant that, and all causes become pointless.
\NewPara%
\ENum{1-266}{266}{1}There’s no example to support any of the proposed proofs that sound is permanent, whether by recognition, by the use of something already there, or the like. For everything perishes in a single moment.
\ENum{1-267}{267}{1}Any other faulty reason should be refuted too. If you claim that cognition is independent of a person, what you yourself accept, what we know by perception and what we infer all refute the claim at once.
\ENum{1-268}{268}{1}We’ve already examined the claim that the order is distinct from the speech sounds in our discussion of the indivisible unit of speech. So the order would be superimposed by conception. How could it be independent of a person?
\bookmark[dest=en1-269,level=2]{269\unichar{8211}282   Does fire make wood perish}%
\EnSection{1-269}{Does fire make wood perish}%
\ENum{1-269}{269}{1}Sound is impermanent because perishing follows from mere existence. If the perishing that fire produced were something other than the wood, we’d still see the wood,
\ENum{1-270}{270}{1}since it wouldn’t have perished. “That very thing is the wood’s perishing.” How can one thing be the perishing of another? Even granting that, why don’t we see the wood?
\NewPara%
\ENum{1-271}{271}{0}“Because that other thing takes hold of the wood.” No, it doesn’t hide the wood from view. And since this perishing would itself have arisen, it too would perish. Then once again
\ENum{1-272}{272}{1}we’d see the wood. “But surely it’s just like Caitra. Killing his killer doesn’t bring Caitra back to life.” No, the killer isn’t Caitra’s death.
\NewPara%
\ENum{1-273}{273}{1}If, on the other hand, perishing is no different from the wood, it would be the wood itself. Since the wood already exists, fire can’t be its cause. There’s no third possibility.
\NewPara%
\ENum{1-274}{274}{1}“But if perishing has no cause, it must be permanent. That would mean that a thing and its perishing exist together.” How could what doesn’t exist be permanent?
\ENum{1-275}{275}{1}Nor does it follow that if there’s no such thing as perishing, things can’t perish. We don’t hold that perishing makes a thing perish.
\ENum{1-276}{276}{1}To show that a thing needs nothing else to perish, we mentally set the state of perishing apart from the thing itself and say that the state has no cause.
\NewPara%
\ENum{1-277}{277}{1}“Even if its absence comes about of itself, the same alternatives apply.” The thing acquires nothing. It simply ceases to be.
\ENum{1-278}{278}{1}Those alternatives would apply if something came to be, since an activity requires a real thing. Even saying “its absence comes to be” just means “the thing ceases to be.”
\ENum{1-279}{279}{1}A thing would depend on another if there were some effect to produce. Why would anything depend on a real thing that does nothing?
\ENum{1-280}{280}{0}This also answers the objection that even if perishing has no cause, it comes to be after once being absent and so would itself both exist and perish.
\NewPara%
\ENum{1-281}{281}{1}“Only some of the things that arise are held to offer resistance. What if, likewise, only things that arise perish by nature?”
\ENum{1-282}{282}{1}The particular nature of a cause fixes the nature of its effect. But as far as impermanence goes, there’s no such distinction, since there are no causes to make one.
\bookmark[dest=en1-283,level=2]{283\unichar{8211}291   Would an unmade utterance be true}%
\EnSection{1-283}{Would an unmade utterance be true}%
\ENum{1-283}{283}{1}For this very reason we must also reject the claim that words are permanently related to their meanings. The objections we’ve already raised to a separate relation also refute the claim that words have a separate capacity to convey meaning.
\ENum{1-284}{284}{1}The mere fact that no person made an utterance doesn’t make it a means of knowing things as they are. We’ve seen fire and the like give a false impression too, through no fault of anyone’s.
\ENum{1-285}{285}{1}If a word is held to be unmade, it couldn’t even cause cognition. For nothing can arise from permanent things by any real power of theirs.
\ENum{1-286}{286}{1}When we think of things taken to be permanent, the only cognitions that arise spring from latent traces of conceptual thought. Their objects are superimposed. They don’t have real things as their objects.
\NewPara%
\ENum{1-287}{287}{1}“We’ve seen falsehood only in utterances that were made. So wouldn’t an unmade utterance have a true meaning? The opposite of the reason pervades the opposite of what’s to be proved.”
\NewPara%
\ENum{1-288}{288}{1}Unless you give a reason why an unmade utterance can’t have a false meaning, we must allow that it too might have one. After all, we see a single property pervade even things that contradict each other.
\ENum{1-289}{289}{1}As we’ve said, non-perception alone can’t establish that the reason is absent from every dissimilar case. Until its absence is established, co-absence is in doubt.
\ENum{1-290}{290}{1}A reason proves its point only if we establish co-presence, co-absence and the reason’s presence in the subject of the proof by cognitions that give us certainty about each.
\ENum{1-291}{291}{1}The very case in which the opposite of what’s to be proved is said to be absent would count as a similar case for the reason. So every reason has co-presence.
\bookmark[dest=en1-292,level=2]{292\unichar{8211}300   What makes a mantra work}%
\EnSection{1-292}{What makes a mantra work}%
\ENum{1-292}{292}{1}If someone laid down a convention for mantras, we can see how they could bring about a result. But if it were the sounds’ own capacity, they’d work in other uses too, since the sounds are the same.
\ENum{1-293}{293}{1}We’ve already ruled out an order distinct from the speech sounds. If the mantra were permanent and had this power by nature, the intended result would follow all the time. Dependence on anything else would mean a lack of capacity.
\ENum{1-294}{294}{1}If mantras had this capacity by nature, they’d work for everyone. And if nothing can be done to prepare a mantra, how could it matter who uses it?
\ENum{1-295}{295}{1}Even when a thing can be prepared, it takes a real difference to make a difference. Who uses a mantra could restrict its effect by convention, but not by virtue of the mantra’s own capacity.
\NewPara%
\ENum{1-296}{296}{0}If mantras can’t be changed in any way, what does someone do to count as using them? If using them means making them manifest, we’ve already ruled that out.
\ENum{1-297}{297}{1}Suppose manifestation is cognition, and whoever brings it about reaps the fruits. Then the listener too would reap the fruit, for it’s as a cause of manifestation that the speaker does so.
\ENum{1-298}{298}{1}Moving the organs of speech without making a sound audible, or reciting in the mind, would be pointless. After all, sound is an object of hearing.
\NewPara%
\ENum{1-299}{299}{1}“That cognition too is a manifestation of the sound, since it comes indirectly from the sound.” Then thoughts of its meaning would be manifestations too. “Only if the cognition has the sound for its object.” But since mental recitation involves conception, it’s yet to be established that its object is the particular sound.
\ENum{1-300}{300}{1}There’s no conflict if those who laid down the convention meant to speak of the particular sound and its general form as one. There is a conflict if the result depends on the real thing itself.
\bookmark[dest=en1-301,level=2]{301\unichar{8211}311   How we hear sounds in order}%
\EnSection{1-301}{How we hear sounds in order}%
\ENum{1-301}{301}{1}“Without an order, wouldn’t hearing the word for ‘lake’ have the same effect as hearing the word for ‘taste,’ with the sounds reversed?” There is an order. It depends on a person.
\NewPara%
\ENum{1-302}{302}{1}The cognition that produces one speech sound gives rise to a cognition that produces the next. We hear that second sound as coming immediately after the first.
\ENum{1-303}{303}{1}When the sounds come slowly enough to hear them separately, our cognition of the first helps bring about our cognition of the second. The second sound later calls up a memory of itself that depends on our memory of the first.
\ENum{1-304}{304}{1}In turn each speech sound is an effect of the thought that produces it and a cause of the cognition that grasps it. This is what we call the order of the sounds. It is entirely the work of people.
\ENum{1-305}{305}{1}So the form of the speech sounds varies from word to word with the way the thought that produces them is conditioned. Taken together, the sounds produce different effects.
\NewPara%
\ENum{1-306}{306}{1}This order of speech sounds comes from the person who arranges them. The sounds can follow one another as we wish, which would be impossible if their sequence were fixed.
\ENum{1-307}{307}{1}We’ve established that people cause sequences of speech sounds. By the same reasoning as with fire and fuel, every such sequence comes from people.
\NewPara%
\ENum{1-308}{308}{1}Those who compose the sequences called mantras are thus shown to stand apart by their knowledge and power, since others lack both.
\ENum{1-309}{309}{1}Even when some who know the tantras make certain mantras, their power is the master’s, since they follow the rule he laid down.
\ENum{1-310}{310}{1}Anyone who wants the fruit of mantras must admit that they’re made, and made by people. This alone refutes the proof that people lack the capacity to make them.
\NewPara%
\ENum{1-311}{311}{1}The supposed proof from having a mind, having senses, speaking, being a person and so on only looks like a means of knowledge. A reason that leaves something open can’t tell us how things really are.
\bookmark[dest=en1-312,level=2]{312\unichar{8211}329   Who knows what the Veda means}%
\EnSection{1-312}{Who knows what the Veda means}%
\ENum{1-312}{312}{1}Words don’t tell us, “This is our meaning and that isn’t.” People have to assign them a meaning, and people are subject to desire and the rest.
\ENum{1-313}{313}{1}What makes one of them know the truth and another not? Why won’t you allow that someone else too, though just as human, might somehow come to have such knowledge?
\NewPara%
\ENum{1-314}{314}{1}“Suppose the one who knows the meaning is the one whose statement agrees with a means of knowledge.” But where the matter is utterly out of sight, there can be no independent means of knowledge.
\ENum{1-315}{315}{1}If what someone says agrees with a means of knowledge, it would follow that a Vedic statement that person vouches for counts as scripture. What point, then, in insisting that no person made it?
\ENum{1-316}{316}{1}And if we could know something utterly out of sight without scripture, you’d have to admit that someone knows things beyond the senses.
\NewPara%
\ENum{1-317}{317}{1}A person subject to desire and the rest knows the meaning of the Veda neither on his own nor from anyone else. Even the Veda doesn’t make it known. How, then, can we know what the Veda means?
\ENum{1-318}{318}{1}So when the Veda says, “Whoever wants heaven should make the Agnihotra fire offering,” what means of knowledge tells us that this doesn’t mean “one should eat dog meat”?
\NewPara%
\ENum{1-319}{319}{1}“But accepted usage in ordinary speech tells us.” Who among those speakers sees beyond the senses and has singled out this one meaning from the many those words can bear?
\ENum{1-320}{320}{1}Yet we see you take words like “heaven” and “Urvaśī” in unfamiliar senses. Then let us take other words of that kind in equally unfamiliar senses.
\NewPara%
\ENum{1-321}{321}{1}What’s generally accepted is just what people say. You don’t accept that as a means of knowledge, yet here you are again taking the meaning from what they say. How can you want the very thing you hate?
\ENum{1-322}{322}{1}“But there’s no ground for taking a word in a sense that goes against accepted usage.” Since accepted usage is no means of knowledge, what ground is there for following it?
\ENum{1-323}{323}{1}Accepted usage itself makes us doubt whether we can be sure what a word means. For in that very usage we find words used in many senses.
\NewPara%
\ENum{1-324}{324}{1}A speech sound can itself convey many meanings. Since we can’t rule out a different meaning, those who see nothing to fix the meaning are bound to have doubts.
\ENum{1-325}{325}{1}One man says, “This stump says, ‘This is the way.’” Another says, “I’m telling you myself.” See what difference you can find between them.
\NewPara%
\ENum{1-326}{326}{1}If a word can express any meaning, what restricts it to showing just one? Or who could know meanings beyond the senses without a statement of what the speaker wants to say?
\ENum{1-327}{327}{1}What the speaker wants to say fixes the meaning, and convention makes that intention known. Where no person made the utterance, there’s no such intention. How, then, could the utterance have just one meaning?
\ENum{1-328}{328}{1}If a word’s meaning were fixed by nature, the speaker’s intention could never put the word to another use. Convention would be pointless. And if convention merely reveals a natural capacity, what fixes which capacity it reveals?
\ENum{1-329}{329}{1}Where people are free to choose, what restriction can there be? So convention needn’t reveal just the capacity you claim for this word.
\bookmark[dest=en1-330,level=2]{330\unichar{8211}340   Can one truth establish the rest}%
\EnSection{1-330}{Can one truth establish the rest}%
\ENum{1-330}{330}{1}That’s why someone else maintained that just as the statement “Fire drives away cold” is true, so too, supposedly, is any other statement in the Veda, simply because it’s part of the Veda.
\ENum{1-331}{331}{1}One versed in reasoning rejected this sort of inference as leaving something open, since it can go astray. It’s like inferring that two fruits taste alike because they look alike, or that all the rice is cooked because it’s in the same pot as the grains you checked.
\NewPara%
\ENum{1-332}{332}{1}The Veda says that a permanent person acts, that some things are permanent, that things beyond the senses can be perceived by the senses, and that things have an incongruous cause, an incongruous way of persisting
\ENum{1-333}{333}{1}and an incongruous way of ceasing. Or it says other things the two means of knowledge rule out, or things that conflict with an inference based on scripture.
\ENum{1-334}{334}{1}Without resolving the conflict or showing what purpose the treatise serves, the man who declares all this true would outdo an unfaithful wife in sheer brazenness.
\ENum{1-335}{335}{1}If that were enough to establish a means of knowledge, what wouldn’t count as one? Anyone who talks a great deal is bound to say at least one true thing.
\NewPara%
\ENum{1-336}{336}{1}A speech sound occurs in the speaker. It’s neither the very nature of the real things spoken of nor an effect of them. Outside those two ties there’s no guarantee against deviation.
\ENum{1-337}{337}{1}“But we use words because we see what they express.” Then how could we use them to say contradictory things about one and the same thing?
\ENum{1-338}{338}{1}So someone seeking guidance has no way to establish that scriptures are inseparable from the real things they describe. How then could those scriptures give anyone certainty about the things themselves?
\ENum{1-339}{339}{1}So even the silence of scripture can’t establish that a thing is absent. We’ve therefore failed to establish that non-perception of this kind yields certainty that the thing doesn’t exist.
\NewPara%
\ENum{1-340}{340}{1}Taking the Veda as a means of knowledge, claiming that something is the agent, seeking merit in ritual bathing, boasting of one’s caste and tormenting oneself to be rid of evil are five signs of dullness in which discernment is lost.

\bookmark[dest=parten2,level=1]{II   Establishing a means of knowledge}%
\PageHead{parten2}{Chapter II}{Establishing a means of knowledge}
\renewcommand{\RightName}{Establishing a means of knowledge}
\noindent\Small{Earlier readings\quad \Go{refHay}{Hayes}, \Go{refJ93}{Jackson} and \Go{refK23}{Kilty}\quad\Go{earlier2}{Guide}\quad\Go{earlier}{Pramāṇa}}\par\vskip 6pt
\bookmark[dest=en2-1,level=2]{1\unichar{8211}6   What counts as a means of knowledge}%
\EnSection{2-1}{What counts as a means of knowledge}%
\ENum{2-1}{1}{1}A means of knowledge is a cognition that doesn’t deceive. Not deceiving means that the thing can do what the cognition shows it can do. This holds even for cognition from words, since it makes known what the speaker means.
\ENum{2-2}{2}{1}A word is a means of knowledge about the meaning that comes to mind as what the speaker intends to say. This doesn’t depend on whether things really are that way.
\NewPara%
\ENum{2-3}{3}{1}We don’t count the conventional judgment that follows seeing as a means of knowledge, since it grasps what’s already been grasped. Cognition serves as a means of knowledge because it takes the lead when we act to avoid or take up a real thing,
\ENum{2-4}{4}{1}and because what we come to know varies with the form the object takes in cognition. As soon as that form is present, so is the corresponding knowledge. A cognition makes its own form known by itself.
\NewPara%
\ENum{2-5}{5}{1}We learn from everyday dealings whether it’s a means of knowledge. A treatise dispels delusion. Or a means of knowledge brings to light something previously unknown. “Then once we’ve come to know a thing’s own form,
\ENum{2-6}{6}{1}cognition of the general would count as a means of knowledge too.” No, I mean cognition of a particular we didn’t know before, since it’s the particular we’re examining.
\bookmark[dest=en2-7,level=2]{7\unichar{8211}9   The Blessed One as a means of knowledge}%
\EnSection{2-7}{The Blessed One as a means of knowledge}%
\ENum{2-7}{7}{1}In the same way, the Blessed One is a means of knowledge. The words “has become” rule out what never came into being. It follows that his being a means of knowledge must depend on what made him one.
\NewPara%
\ENum{2-8}{8}{1}There’s no such thing as a permanent means of knowledge. What serves as a means of knowledge is cognition of what really exists. Since what’s known is impermanent, that cognition can’t last either. And a cognition that arises in a sequence
\ENum{2-9}{9}{1}can’t come from a permanent knower. Nothing can help what’s permanent in any way, so it can’t depend on anything else. Even an impermanent being is no means of knowledge just by nature.
\bookmark[dest=en2-10,level=2]{10\unichar{8211}20   What a shape tells us}%
\EnSection{2-10}{What a shape tells us}%
\ENum{2-10}{10}{1}If you argue from activity after a period of rest, a particular shape, effective action, or the like, you either prove what we already accept, fail to establish what you want to prove in the example, or leave the matter in doubt.
\ENum{2-11}{11}{1}Suppose we know that a certain kind of shape, for instance, occurs when someone directs the work and is absent when no one does. From a shape of that kind we can rightly infer that someone directed the work.
\ENum{2-12}{12}{1}But what’s established for one kind of thing can’t be inferred from a feature that’s the same in name alone. That would be like inferring fire from any pale substance at all.
\ENum{2-13}{13}{1}Otherwise, just because a potter gives clay a particular form, say a pot, we could prove that he made the anthill too.
\NewPara%
\ENum{2-14}{14}{1}Being an effect can itself serve as proof when what’s to be proved holds of every effect. To object that this feature differs just because the things that have it differ is the fault called “the same as an effect.”
\ENum{2-15}{15}{1}A word in common gives us no right to prove of one kind what’s established for another. We might as well prove that speech and the like have horns because the word for “cow” also applies to them.
\ENum{2-16}{16}{1}Since words depend on what the speaker wants to say, where can’t they be used? If using a word were enough to establish a fact, anyone could prove anything.
\NewPara%
\ENum{2-17}{17}{1}This also deals with the arguments of Kapila’s followers and others. For instance, Kapila’s followers infer from impermanence and the like that such things as pleasure lack consciousness. Others infer that trees are conscious because they die when stripped of their bark.
\ENum{2-18}{18}{1}This objection holds when the thing itself hasn’t been established. Once it has, failure to establish a further qualification is no hindrance. Take the claim that sound has space as its support.
\ENum{2-19}{19}{1}Even if we disagree about the word, the proof goes through if the thing itself is established. Take a Buddhist’s proof to a Vaiśeṣika from bodily form and the like.
\ENum{2-20}{20}{1}If that very feature deviates or has some other fault, we must count the proof as faulty even if the word never deviates. For it’s one real thing that establishes another.
\bookmark[dest=en2-21,level=2]{21\unichar{8211}28   An unchanging cause}%
\EnSection{2-21}{An unchanging cause}%
\ENum{2-21}{21}{1}If a thing is exactly the same when it’s a cause as when it isn’t, what grounds have you for calling it a cause and refusing to call it a noncause?
\ENum{2-22}{22}{1}When contact with a blade wounds Caitra and contact with medicine heals him, why not suppose a tree stump unconnected with either is the cause?
\ENum{2-23}{23}{1}Without a change in nature, even starting to act makes no sense. And since a permanent thing is never absent, it’s hard to tell what it can do.
\NewPara%
\ENum{2-24}{24}{1}Suppose an effect follows without fail whenever certain things are present. If we posit something else besides them as its cause, there’ll be no end to the causes we can posit in any case.
\ENum{2-25}{25}{1}Soil and the like cause a shoot to spring up through a change in their own nature. We can see the difference it makes to the shoot when we prepare the soil.
\NewPara%
\ENum{2-26}{26}{1}“An object and a sense together cause a cognition without any change in themselves. It’s the same here.” No, there’s a change in them too.
\ENum{2-27}{27}{1}If things unable to produce a cognition separately gained nothing in their nature, they’d still be unable to do it together. They must therefore gain something.
\ENum{2-28}{28}{0}So things powerless on their own act as causes together when they can acquire a new quality. God and the like can’t do that, since they never change.
\bookmark[dest=en2-29,level=2]{29\unichar{8211}33   What a teacher must know}%
\EnSection{2-29}{What a teacher must know}%
\ENum{2-29}{29}{1}Some say that to be a means of knowledge is to know things beyond direct perception, and that since there’s no means of attaining such knowledge, there’s no practice that will bring it about.
\NewPara%
\ENum{2-30}{30}{1}People afraid of being misled if they follow an ignorant person’s advice look for someone who knows, so they can put what he says into practice.
\ENum{2-31}{31}{1}So let’s examine what he knows about what we should practice. What good does it do us if he knows how many worms there are?
\ENum{2-32}{32}{1}We count someone as a means of knowledge if he knows the truth about what to avoid and what to take up, along with the means in each case. We don’t require him to know everything.
\ENum{2-33}{33}{1}He may or may not see far. Let him see the truth we seek. If seeing far makes someone a means of knowledge, come, let’s worship the vultures!
\bookmark[dest=en2-34,level=2]{34\unichar{8211}46   Compassion and practice over many lives}%
\EnSection{2-34}{Compassion and practice over many lives}%
\ENum{2-34}{34}{1}Compassion is what made him a means of knowledge, and compassion comes from practice. “But the mind depends on the body, so you haven’t established that such practice can continue from life to life.” No, we deny that the body is the mind’s basis.
\NewPara%
\ENum{2-35}{35}{1}At birth, breathing out and in, the senses, and the mind don’t arise from the body alone, independently of earlier instances of their own kind,
\ENum{2-36}{36}{1}for then too much would follow. We’ve seen that these things can continue their own series. What did they have then that’s missing at death, so that they can no longer join on to a new life?
\NewPara%
\ENum{2-37}{37}{1}There’s no part of earth or the other elements where creatures born of moisture and the like don’t arise. Everything, then, has the nature of a seed.
\ENum{2-38}{38}{1}So if the senses and the rest arose independently of their own kind, everything would undergo the same transformation as a body does, since there’d be no difference in the causes.
\NewPara%
\ENum{2-39}{39}{1}Damage to any one of the senses doesn’t impair mental cognition. Yet when mental cognition is disturbed, we see the senses disturbed too.
\ENum{2-40}{40}{1}So there’s something that sustains the mind, rests on mind alone, and causes the senses to arise. Thus the senses come from the mind.
\NewPara%
\ENum{2-41}{41}{1}Let the mind have the same power to bring them forth at death as it had at birth. The mind is said to depend on the body because cognitions of the body help it.
\ENum{2-42}{42}{1}Even if there’s no mind without the senses, there are no senses without the mind either. So even on that assumption each causes the other. From these conditions in turn come body and mind, each conditioned by the other.
\NewPara%
\ENum{2-43}{43}{1}A succession of effects can’t arise from a cause with no succession. Nor can anything unchanging depend on other factors. If cognitions arise one after another from the body, that shows there’s a succession in the body too.
\ENum{2-44}{44}{1}At each moment the mind, senses, and body arise anew. Their cause must be the moment immediately before. So let the cause always be just the kind we observe.
\NewPara%
\ENum{2-45}{45}{1}What prevents the last thought at death from joining on to another thought? And on what grounds do you hold that even an arhat’s last thought, like that one, fails to join on?
\ENum{2-46}{46}{1}Why follow a doctrine whose claim no means of knowledge has established? “The last thought fails to join on because a cause is missing.” Then why didn’t you give that very reason here?
\bookmark[dest=en2-47,level=2]{47\unichar{8211}59   Mental cognition and the senses}%
\EnSection{2-47}{Mental cognition and the senses}%
\ENum{2-47}{47}{1}Mental cognition can’t come from the body equipped with any one sense, for then it would grasp things just as cognition through that sense does. Nor can it come from the body equipped with all the senses together, since they differ in the kinds of cognition they can produce.
\ENum{2-48}{48}{1}Nor can it come from the body without the senses, since that has no sensation. Body and mind stay together because they share a cause, as the senses do, or color and taste. The mind changes through what it takes as its object.
\NewPara%
\ENum{2-49}{49}{1}A cause is something whose presence helps bring about the effect and without which the effect never occurs. Hence the use of the seventh case, the locative, and the expression “from its arising.”
\ENum{2-50}{50}{1}Or grant that the body sometimes helps the stream of mind, as fire, for instance, helps in making a pot or the like. That alone doesn’t mean the stream ends when the body does.
\NewPara%
\ENum{2-51}{51}{1}It would also follow that the mind couldn’t cease as long as the body remained. Breathing out and in occur when the mind is present and are under its control. So they come from the mind. The mind doesn’t come from them.
\ENum{2-52}{52}{1}How could we drive air out and draw it in without mental effort? And if breathing caused the mind, the mind would weaken and grow stronger as those two movements weakened and grew stronger.
\ENum{2-53}{53}{1}The earlier difficulty also arises for both movements of breath. Neither could cease while the body remained. The case is different when mind has mind as its cause, since we admit a further cause that determines how long the mind stays in this body.
\NewPara%
\ENum{2-54}{54}{1}“A body impaired by the humors can no longer act as a cause. Take a damaged wick, for example.” In that case, once the disorder subsided in a dead person, the person should come back to life.
\ENum{2-55}{55}{1}“But the change in the wood remains even after the fire goes out. So too the change that constitutes death remains.” No, consider the use of medical treatment.
\NewPara%
\ENum{2-56}{56}{1}Something may change one thing beyond recovery and another in a way that can be reversed. Consider what fire does to wood and to gold.
\ENum{2-57}{57}{1}In the first case even a slight change can’t be undone. But if the change can be undone, what was changed can return to its former state, as gold regains its hardness.
\NewPara%
\ENum{2-58}{58}{1}Some illnesses are called incurable because a remedy is hard to find or because a person’s lifespan has run out. But if the humors alone were responsible, no illness would be incurable.
\ENum{2-59}{59}{1}Suppose that after someone dies, the poison or the like is removed, or even the bitten part is cut away. Once the cause of the change is gone, why doesn’t the dead person breathe again?
\bookmark[dest=en2-60,level=2]{60\unichar{8211}72   A product and its material cause}%
\EnSection{2-60}{A product and its material cause}%
\ENum{2-60}{60}{1}You can’t change what’s made from a material cause without changing that cause. You can’t change a bowl, for instance, without changing the clay.
\ENum{2-61}{61}{1}For if you can change one thing without changing another, the one left unchanged can’t be the material cause of the one you changed. Take a cow and a wild ox, for example.
\ENum{2-62}{62}{1}So it is with mind and body. They coexist because their causes work together to produce them, as happens with fire and the fluidity of copper.
\NewPara%
\ENum{2-63}{63}{1}The body can’t serve as the mind’s basis, since neither what exists nor what doesn’t exist has such a basis. “A basis is what keeps an existing thing in being.” No, its staying in being is nothing separate from the thing that stays.
\ENum{2-64}{64}{1}Even if the two were separate, the basis would cause only the staying. What would it do for the thing itself? And the thing would never perish. If you hold that its perishing has a cause,
\ENum{2-65}{65}{1}the same difficulty arises there too. Besides, what use is a cause of staying? If you say the basis keeps the thing in being until something comes to destroy it, then perishing
\ENum{2-66}{66}{1}is in the nature of the thing. Once the thing exists, nothing can prevent its perishing. So what use is a cause of staying? “But take a support for water, for instance.” The same reasoning applies here too.
\NewPara%
\ENum{2-67}{67}{1}For things perish at every moment. What helps the stream of things arise again in the same place counts as a basis because it is a cause. Otherwise the idea makes no sense.
\NewPara%
\ENum{2-68}{68}{1}Something can serve as a support for water, for instance, by keeping it from flowing away. What use are supports to qualities, universals, and actions, which don’t move about?
\ENum{2-69}{69}{1}Since there’s no such basis, this rules out inherence, a cause in which its effect inheres, and the restriction of universals and the like to particular individuals.
\NewPara%
\ENum{2-70}{70}{1}If something else makes a thing perish, what need has it of a cause to keep it in being? If it would perish even without anything else, no cause could keep it in being.
\ENum{2-71}{71}{1}Everything with a basis would last, and everything that arises has a basis. So nothing would ever perish.
\ENum{2-72}{72}{1}If a thing is perishable by nature, what else is there to keep it in being? If a thing is not perishable by nature, what else is there to keep it in being?
\bookmark[dest=en2-73,level=2]{73\unichar{8211}79   How the body affects the mind}%
\EnSection{2-73}{How the body affects the mind}%
\ENum{2-73}{73}{1}Depending on how the mind works, wisdom and the like can weaken or grow stronger even if the body neither weakens nor grows stronger.
\ENum{2-74}{74}{1}That doesn’t happen with things that depend on a basis, like the light of a lamp. The body too may foster wisdom and the like, but only by helping the mind.
\NewPara%
\ENum{2-75}{75}{1}Being well nourished, for instance, can sometimes intensify desire and other passions. That increase comes through pleasure and pain. Those two in turn arise from the presence of an inner object, such as a balance of the bodily elements.
\ENum{2-76}{76}{1}This also explains loss of memory and similar effects of a combined disorder of the humors and related illnesses. For it’s the cognition arising from a particular inner object that alters the course of the mind,
\ENum{2-77}{77}{1}just as, in a particularly susceptible stream of mind, hearing of a tiger or seeing blood, for instance, can bring on a faint or a similar reaction.
\NewPara%
\ENum{2-78}{78}{1}So the mind can’t arise without the very thing whose trace it invariably follows. That’s why mind depends on mind.
\ENum{2-79}{79}{1}What we’ve heard, for example, leaves a trace in the mind. In time that trace comes to light in the mind. If mind and body were identical, what brings that trace to light would reveal a quality in the body too.
\bookmark[dest=en2-80,level=2]{80\unichar{8211}90   Attachment and rebirth}%
\EnSection{2-80}{Attachment and rebirth}%
\ENum{2-80}{80}{1}Someone attached to himself, led by no other living being, takes up a lowly abode out of a wish to escape suffering and find happiness.
\ENum{2-81}{81}{1}Two things bind a living being. One is mistaking suffering for happiness. The other is craving. Whoever is free of both is not born again.
\NewPara%
\ENum{2-82}{82}{1}“But we see neither the going to a future life nor the coming from a past one.” We fail to see this because our senses aren’t sharp enough, just as someone with poor vision misses a thin wisp of smoke.
\ENum{2-83}{83}{1}Yet even something with bodily form can be fine enough to pass unhindered through certain things, like water through a pot or quicksilver through gold. Nor does our failure to see such a body prove it doesn’t exist.
\NewPara%
\ENum{2-84}{84}{1}If the body were a single whole identical with its parts, the whole body would have to shake when a hand, for instance, shook. One thing can’t both shake and stay still. Otherwise a motionless whole would have to be there in the very part that shakes, distinct from it.
\ENum{2-85}{85}{1}Cover one part and all would be covered, or else we’d see the uncovered whole right there in the covered part. Dye one part red and all would turn red, or else we’d discern the undyed whole in the dyed part.
\NewPara%
\ENum{2-86}{86}{1}So there’s no single whole made up of the parts. If the whole and the parts are distinct, the same argument applies. “But we couldn’t perceive the atoms together. They’re no different from when they’re apart, and they’re so minute.” You haven’t established
\ENum{2-87}{87}{1}that they’re no different. In their altered state the senses can grasp them. So the mass isn’t an atom. This also disposes of the claim that such things as screening an object from view would be impossible.
\NewPara%
\ENum{2-88}{88}{1}Otherwise, how could we see such things as a mixture of quicksilver and gold or a heated stone? How could a sense and the other factors together give rise to cognition when none could do so on its own?
\ENum{2-89}{89}{1}“Cognition comes from their contact.” The same difficulty arises here too. “What we see is the contact between the gold and the quicksilver.” How could we perceive it without seeing what it rests on?
\ENum{2-90}{90}{1}And it would be a contradiction for contact itself to have taste, color, and the like. “We mean it figuratively.” Then the cognition ought to be different. Or how could we say, “The row is long”?
\bookmark[dest=en2-91,level=2]{91\unichar{8211}102   Words for numbers and properties}%
\EnSection{2-91}{Words for numbers and properties}%
\ENum{2-91}{91}{1}Nor does any form of number, contact, action, or the like appear in cognition apart from the form of what has them and the words we use for them.
\ENum{2-92}{92}{1}A word such as “one” and the corresponding cognition have an object constructed by conceptual thought that follows the differences between real things. So it is with qualities and the like, or with things that have perished or haven’t yet arisen.
\ENum{2-93}{93}{1}If you take this to be a transferred use, why not accept the very ground of that use as the cause of both the word and the cognition in every case?
\NewPara%
\ENum{2-94}{94}{1}“But not every use is transferred.” How do you know that a word is used in its own sense only when the qualifier is a separate thing? “Without a distinct qualifier, the words would have the same meaning.”
\ENum{2-95}{95}{1}Yet words for number and the like, applied to qualities such as whiteness, aren’t synonyms, even though no separate thing accounts for them. If you suppose there’s a separate thing here too,
\ENum{2-96}{96}{1}the distinction between quality and substance would vanish. Words can differ in what they set a thing apart from, even when they don’t stand for separate things. Take “not an action” and “not a substance.”
\NewPara%
\ENum{2-97}{97}{1}And when words for properties present number or the like as though it stood apart from its bearer, what they single out in this way sets one property apart from the others.
\ENum{2-98}{98}{1}When someone wants to know just that one property, an expression can leave all the others out and speak of it as if it were separate, as in “the finger’s contact.”
\ENum{2-99}{99}{1}“The finger in contact” brings in all the other properties, so we call it an expression for their bearer. Though both expressions refer to the same thing, convention has fixed their uses this way.
\NewPara%
\ENum{2-100}{100}{1}Without bringing in the different capacities of color and the rest, the word “pot” rules out whatever fails to produce the result they produce together.
\ENum{2-101}{101}{1}That’s why we can’t say “Color is a pot,” using the two words for one and the same thing. And this is how an expression for a collection differs from one for a universal.
\ENum{2-102}{102}{1}In “the color and other features of the pot,” we bring out their distinct capacities, with what they share serving to qualify them. Other expressions are to be explained in the same way.
\bookmark[dest=en2-103,level=2]{103\unichar{8211}119   Bodily parts and cognition}%
\EnSection{2-103}{Bodily parts and cognition}%
\ENum{2-103}{103}{1}Now if all the atoms of the body together caused cognition, there would be no cognition in a body lacking even one part. If each atom could cause it on its own, many cognitions would arise at once.
\ENum{2-104}{104}{0}Breathing out and in can’t limit us to one cognition at a time, since each consists of many atoms just as the body does. Even if each were one, many cognitions would become manifest at once, since the cause of their manifestation is always present.
\NewPara%
\ENum{2-105}{105}{1}“A breath can’t make many cognitions manifest at once.” Then it can’t do so in succession either, since the breath remains the same. Besides, we grasp many objects in a single breath, so breathing imposes no such limit.
\ENum{2-106}{106}{0}If a single cognition knows many things, let it take in everything there is to grasp all at once, since nothing prevents it. Otherwise it shouldn’t take them in even in succession, since that cognition remains the same.
\NewPara%
\ENum{2-107}{107}{1}If you suppose that many momentary breaths, no two of the same kind occurring at once, cause thoughts of just that sort,
\ENum{2-108}{108}{1}how could the breaths follow one another without a corresponding succession in their cause? If each had to come from an earlier breath of its own kind, there could be no first breath.
\ENum{2-109}{109}{1}There’s no such cause for the first breath. Even if there were, breaths would have to be many, since they occupy different places. So they’d give rise to many cognitions at once.
\NewPara%
\ENum{2-110}{110}{0}If many simultaneous breaths together caused a single act of consciousness, there would be none when even one breath was missing, as in shallow breathing, for instance.
\ENum{2-111}{111}{1}If instead the breaths cause cognition in whatever measure they’re present, cognition too should vary accordingly. For nothing can be the effect of something else unless it varies as that other thing varies.
\NewPara%
\ENum{2-112}{112}{1}One cognition causes just one further cognition because its capacity is restricted. For when absorption in one object leaves a cognition unable to turn elsewhere, we don’t grasp a different object.
\ENum{2-113}{113}{1}“The body produces the first cognition. After that, one cognition of the same kind determines the next.” Why would the body, once capable of producing cognition, stop doing so?
\NewPara%
\ENum{2-114}{114}{1}“If the body isn’t the basis of the mind, the mind should continue on its own when the body ceases.” So it would, if the cause that keeps the stream of mind going
\ENum{2-115}{115}{1}didn’t help set the cause of the next body to work. The five sense bases of this life are what cause another body to arise.
\ENum{2-116}{116}{1}As we’ve said, non-perception can’t establish that the sustaining cause gives no help or that the five sense bases don’t cause another body to arise. Arguments from their being senses and the like also leave something open.
\NewPara%
\ENum{2-117}{117}{1}We’ve seen that earlier senses can produce others of their own kind. The changes we observe in them establish that they arise afresh one after another.
\ENum{2-118}{118}{1}If the senses arose from the body, we’d face the same difficulty as before. If they arise from the mind, let another body arise from that very mind too.
\ENum{2-119}{119}{1}So we can’t say that every last thought at death fails to join on because a cause is missing. That’s why a proof of this kind is said to leave something open.
\bookmark[dest=en2-120,level=2]{120\unichar{8211}132   How far practice can take us}%
\EnSection{2-120}{How far practice can take us}%
\ENum{2-120}{120}{1}“Even if practice brings improvement, it needn’t take us beyond our natural limits. Think of jumping or the heat of water.” If the improvement, once brought about,
\ENum{2-121}{121}{1}required fresh effort each time, and if its support were unstable, it couldn’t keep growing. What has become one’s nature is different.
\ENum{2-122}{122}{1}For the means use up their strength reproducing the gain already made and can do no more to bring about further gains. Nor does the support last forever.
\NewPara%
\ENum{2-123}{123}{1}So even if there’s some growth, it has a limit, since the improvement doesn’t become part of one’s nature. But if it takes no fresh effort to retain what one has gained, a new effort could bring a further gain,
\ENum{2-124}{124}{1}just as fire and the like can in wood, quicksilver, gold, and so on. In the mind, compassion and the like, once they arise from practice, continue of their own accord.
\ENum{2-125}{125}{1}So for those who practice, that good quality, once it arises, becomes their nature. Each new effort then brings a further improvement.
\NewPara%
\ENum{2-126}{126}{1}And since compassion and similar states of mind grow from earlier seeds of their own kind, what could stop them from growing as long as practice continues?
\ENum{2-127}{127}{1}A jump doesn’t come from a previous jump alone in that way. Its two causes, strength and effort, have a fixed capacity, so there’s a limit to how far one can jump.
\ENum{2-128}{128}{1}At first a bodily impediment keeps a person from jumping as far as he can later. When effort has gradually removed the impediment, he reaches the limit of his own strength.
\NewPara%
\ENum{2-129}{129}{1}Compassion springs from its own seed. Unless opposing states that spring from their own seeds hinder it, it becomes wholly the nature of the mind.
\ENum{2-130}{130}{1}For each exercise of a quality of mind, such as compassion, freedom from desire, or understanding, is the root of its greater strength the next time.
\NewPara%
\ENum{2-131}{131}{1}Practice makes compassion part of one’s nature, just as it does disgust, freedom from desire, or passion. When a person’s compassion has reached its height, the suffering of others is more than he can bear. Moved by this,
\ENum{2-132}{132}{1}the compassionate one applies himself to the means of ending suffering. For it’s hard to explain the goal and its cause when both are beyond one’s direct knowledge.
\bookmark[dest=en2-133,level=2]{133\unichar{8211}146   The teacher\unichar{8217}s inquiry}%
\EnSection{2-133}{The teacher’s inquiry}%
\ENum{2-133}{133}{1}He weighs what reasoning and received teaching tell him and examines the cause of suffering. From the characteristics of suffering itself he investigates the impermanence and other features of that cause.
\ENum{2-134}{134}{1}He sees that the result can’t cease as long as its cause remains unchanged. So to do away with the cause, he examines what opposes it.
\ENum{2-135}{135}{1}Once he understands the nature of the cause, he can ascertain what opposes it too. Attachment to conditioned things, born of grasping at a self and at what belongs to it,
\ENum{2-136}{136}{1}is the cause of suffering. Seeing that there’s no self opposes that attachment and drives it out. As he practices this means again and again, in many ways, over a long time,
\ENum{2-137}{137}{1}he sees clearly the faults of the cause and the good qualities of what opposes it. Through this practice and the sharpness of his mind, he gives up even the latent trace of the cause.
\NewPara%
\ENum{2-138}{138}{1}This is what sets the great sage, who acts for the good of others, apart from the rhinoceros and the rest. His very practice of the means counts as teaching because he undertakes it in order to teach.
\NewPara%
\ENum{2-139}{139}{1}These two, wishing others well and being a teacher, are called the cause because they precede the attainment. To have “gone well” is to have abandoned the cause of suffering in three respects. Because this leaves no foothold for
\ENum{2-140}{140}{1}suffering, it is praiseworthy. This abandonment comes from seeing that there is no self, or else from cultivation. Being born again and having faults arise again are the two senses of “coming back.”
\NewPara%
\ENum{2-141}{141}{1}There’s no coming back because he has given up the view of a self, the seed of rebirth. He gives up that view because its nature differs from the truth. What remains, free of affliction and fever,
\ENum{2-142}{142}{1}is an imperfection of body, speech, or mind, or a lack of skill in explaining the way. Through practice he abandons all this without remainder. Some say that speaking and the like show that
\ENum{2-143}{143}{1}no one can have rid himself of faults entirely. But the co-absence of this reason is doubtful. Someone free of faults might still speak, so the reason can fail. Now someone might suppose that faults can’t be eliminated because they’re permanent, because there’s no means of eliminating them,
\ENum{2-144}{144}{1}or because the means is unknown. But the faults have a cause, and practicing what opposes that cause puts an end to them.
\ENum{2-145}{145}{1}And by knowing the nature of that cause, we can also come to know the means of ending it. To protect is to teach the way one has seen for oneself. He speaks no falsehood, since it would gain him nothing.
\ENum{2-146}{146}{1}Besides, he’s compassionate and devotes everything he undertakes to the good of others. That’s why he’s a means of knowledge. Or “protecting” means bringing the four truths to light.
\bookmark[dest=en2-147,level=2]{147\unichar{8211}164   Suffering and the bodily humors}%
\EnSection{2-147}{Suffering and the bodily humors}%
\ENum{2-147}{147}{1}The aggregates that go from birth to birth are suffering. Desire and the rest don’t arise by chance. We see them grow stronger with repetition, and nothing can come into being without a cause.
\ENum{2-148}{148}{1}Nor are they properties of wind and the other humors. There are exceptions. “That’s no objection. People have mixed constitutions.” Then why don’t we also see some other property of the humor in question?
\ENum{2-149}{149}{1}Nor can each of these be a property of every humor. Everyone would then feel the same degree of desire. “That’s no objection. Think of color and the like.” The same objection applies there too
\ENum{2-150}{150}{1}if differences in karma don’t govern those differences in color. Besides, desire and the rest can stay the same even when the humors change. So it hasn’t been shown that changes in the humors produce them.
\NewPara%
\ENum{2-151}{151}{1}No, we’re right to say they can stay the same. A disturbance of any humor can provoke the same reaction of hatred, yet desire and the rest don’t arise from all the humors alike. And it makes no sense for an effect to dwindle as its cause grows stronger.
\ENum{2-152}{152}{1}Take feverish heat, for instance. Even changes in desire and the rest come from pleasure and pain. If you say the pain of an imbalance keeps desire from arising,
\ENum{2-153}{153}{1}you must say what makes it arise. “When the humors are in balance, semen increases, and that gives rise to sexual desire.” Yet we see one man full of desire even when his humors are out of balance, and another free of it even when they’re in balance.
\NewPara%
\ENum{2-154}{154}{1}We see others full of desire even when they’ve spent their semen and discharge blood. Semen isn’t specific to any one woman, so desire wouldn’t be especially intense for just one. “Good looks and the like play a part too.”
\ENum{2-155}{155}{1}No. None of those factors is always present when there’s desire. On your account, desire would always have to be directed at a particular woman. Yet even a man who saw no good qualities in her would feel desire. And if seeing good qualities plays a part too,
\ENum{2-156}{156}{1}everyone would see good qualities in her, since the cause is the same for everyone. And if a man in a certain bodily state is held to be prone to desire, he couldn’t be prone to hatred in that same state,
\ENum{2-157}{157}{0}since desire and hatred differ in nature. Yet we see no such fixed rule. Suppose you hold that desire and the rest arise according to differences in the latent traces
\ENum{2-158}{158}{1}left by previous states of the same kind. Then none of these faults follows. This also rules out taking desire and the rest to be properties of the elements. And since we’ve ruled out a support,
\ENum{2-159}{159}{1}even white and other colors don’t rest on earth and the other elements. The expression “depending on them” means “with them as causes.” And we call the elements a support
\ENum{2-160}{160}{1}because color and the rest never occur apart from them. Otherwise it makes no sense to speak of a support. “But consciousness could be separated from the elements, just as a drink can lose its capacity to intoxicate, for instance.” No.
\NewPara%
\ENum{2-161}{161}{1}A thing’s capacity is nothing separate from the thing itself. The thing itself would perish. What rests on a support doesn’t disappear while the support remains intact. “Then the same holds here.” No. There’s a difference
\ENum{2-162}{162}{1}between the elements and consciousness. We know them by their different appearances. Besides, the mind would stay the same until the body changed,
\ENum{2-163}{163}{1}just like color and the rest. And how does conceptual thought depend on objects at all? But suppose one cognition, independently of the body, awakens the latent trace
\ENum{2-164}{164}{1}for another. That explains why a particular cognition follows from a particular earlier one. And since what lacks consciousness can’t be its material cause, consciousness must come from consciousness alone.
\bookmark[dest=en2-165,level=2]{165\unichar{8211}177   Consciousness as a hidden capacity}%
\EnSection{2-165}{Consciousness as a hidden capacity}%
\ENum{2-165}{165}{1}“We grant that consciousness never arises from what lacks it. Every real thing has the capacity for consciousness.” Who with any sense of shame, apart from a Sāṃkhya brute, would venture to say
\ENum{2-166}{166}{1}that there are a hundred elephants on the tip of a blade of grass, though no one has ever seen them there? The very form now visible wasn’t seen beforehand,
\ENum{2-167}{167}{1}even if you broke the cause into a hundred pieces. How could that form have been there? And if a living being came into existence for the very first time, there’d be no fixed rule about who has desire and the rest.
\NewPara%
\ENum{2-168}{168}{1}If you say everyone has desire and the rest because no one is anything more than the elements, everyone should feel the same degree of desire. “No, in some cases there’s something more in the elements.”
\ENum{2-169}{169}{1}Though the elements all alike make up living beings here, whatever accounts for this difference in desire can diminish by degrees. So in some cases it would leave the elements without desire altogether.
\ENum{2-170}{170}{1}If you say that despite their differences the elements never lose their common nature as a cause of desire and the rest, then desire should be alike everywhere, since its cause is alike.
\ENum{2-171}{171}{1}For the cognition “cow,” arising from a cause of like nature, doesn’t come in degrees from one cow to the next. Nor even on your view does being alive, for instance, come in degrees in earth and the other elements.
\NewPara%
\ENum{2-172}{172}{1}“Heat comes in degrees, yet no fire is ever without heat. So it is here too.” No. We’ve ruled out any difference between fire and heat.
\ENum{2-173}{173}{0}When qualities admit of degrees and belong to something distinct from them, there are cases where they disappear as that thing varies. Take white and other colors.
\ENum{2-174}{174}{1}There’s no fixed rule for desire and the rest as there is for color and the like, which are inseparable from the elements. “The same holds for desire and the rest.” No. Then they’d have to arise together with the elements.
\NewPara%
\ENum{2-175}{175}{1}Nor do external objects determine the arising of desire and the rest, since what these states take as their object is something conceived. Without a cause of their own kind, either there’d be no fixed rule for desire and the rest,
\ENum{2-176}{176}{1}or every cognition would arise all the time, since its cause would be at hand. We perceive these aggregates only at times, so they’re impermanent. Because they depend on faults
\ENum{2-177}{177}{1}and are at the mercy of causes, they are suffering. They are neither a self nor governed by a self. What isn’t a cause can’t govern them. And how could anything permanent bring something into being?
\bookmark[dest=en2-178,level=2]{178\unichar{8211}182   Why suffering must have a cause}%
\EnSection{2-178}{Why suffering must have a cause}%
\ENum{2-178}{178}{1}So a single unchanging cause can’t produce several effects at different times. When an effect fails to arise even though the other causes have come together,
\ENum{2-179}{179}{1}we may infer a further cause. We can’t make that inference for permanent things. The very fact that this suffering occurs only at times establishes that it has a cause,
\ENum{2-180}{180}{1}for anything without a cause depends on nothing else and so would either always exist or never exist. Some say that just as there’s no cause for sharpness and other such properties in thorns and the like,
\ENum{2-181}{181}{1}this suffering too would have no cause. If one thing arises only when another is present, or changes only when that other changes,
\ENum{2-182}{182}{1}people call the latter the cause of the former. Even thorns and the like have such a cause. And since what we can touch helps cause visible form, it does play a part in seeing.
\bookmark[dest=en2-183,level=2]{183\unichar{8211}192   Craving and birth}%
\EnSection{2-183}{Craving and birth}%
\ENum{2-183}{183}{1}We’ve ruled out permanent things as causes because they lack the capacity to act. So suffering can’t arise from God or the like either. Its cause, then, is the wish for existence. For people take possession
\ENum{2-184}{184}{1}of a particular place in the hope of gaining it. That hope is the wish for existence. And since a living being sets out to gain happiness and avoid pain,
\ENum{2-185}{185}{1}these two wishes also count as the wish for sensual pleasure and the wish for nonexistence. And attachment to oneself prompts both kinds of activity in every case
\ENum{2-186}{186}{1}where someone sees happiness in what gives none. So craving is the support of existence. “Some teachers argue that desire causes birth because we never see anyone free from desire take birth.
\ENum{2-187}{187}{1}And since we never see desire without a body, desire arises from the body.” We accept that, since we grant that the body is a contributing cause. What we rule out is its being the material cause.
\ENum{2-188}{188}{1}Yet by accepting the argument that no one free from desire is seen to take birth, our opponent refutes his own view. “Desire merely accompanies birth, since we see it in those who’ve been born.”
\ENum{2-189}{189}{1}Since desire arises from earlier desire of the same kind, we know it was there before birth. Ignorance too is a cause, yet it goes unmentioned. Craving alone is named because it drives the stream on into a new existence.
\ENum{2-190}{190}{1}Craving is also the immediate cause of rebirth. Karma goes unmentioned too, since even where there’s karma there can be no rebirth without craving. This suffering needn’t last forever. Its cause can, among other things, be blocked.
\NewPara%
\ENum{2-191}{191}{1}“Someone who goes from birth to birth can’t be liberated, precisely because that’s what he does.” That’s no objection. We grant the point, since no such person is established. As long as attachment to oneself persists, this stream of suffering is in distress,
\ENum{2-192}{192}{1}superimposing on itself a self that suffers, and can’t rest easy. Even though there’s no one to be liberated, an effort is made to end that false superimposition.
\bookmark[dest=en2-193,level=2]{193\unichar{8211}205   Why those free of desire stay}%
\EnSection{2-193}{Why those free of desire stay}%
\ENum{2-193}{193}{1}Those free from desire stay on out of compassion or on account of karma. Once karma has set a life in motion, we grant that it runs its course. But when the contributing cause is exhausted,
\ENum{2-194}{194}{1}karma can’t set another life in motion for those who’ve gone beyond craving for existence. When someone free of hostility recognizes suffering, earlier traces give rise to
\ENum{2-195}{195}{1}compassion. Its arising is a feature of suffering itself and doesn’t depend on belief in a living being. Desire comes from superimposing on a state a nature it doesn’t have,
\ENum{2-196}{196}{1}whereas compassion arises simply on encountering a stream of suffering. Delusion is the root of the faults. It consists in taking there to be a living being. Without
\ENum{2-197}{197}{1}that belief there’s no hatred for the one who causes harm. So compassion is held to be no fault. And staying on doesn’t preclude liberation. Once the earlier traces are spent, there’s no linking up with another life.
\NewPara%
\ENum{2-198}{198}{1}Those whose earlier traces still have the power to act stay on, free of faults. Since their compassion is slight, others make no great effort to prolong their lives,
\ENum{2-199}{199}{1}but those whose compassion is great do stay on, at the service of others. “Once the view that there’s a self is gone, there should be no further birth even at the very first
\ENum{2-200}{200}{1}stage of the way.” No. The inborn view hasn’t been given up. Or if it has, how could there be another birth? When someone craves, “May I be happy” or “May I not suffer,”
\ENum{2-201}{201}{1}the very thought “I” is the inborn view of a living being. No one feels attached to himself without seeing an “I,”
\ENum{2-202}{202}{1}and without love of himself no one would rush toward a new birth in search of happiness. Bondage consists in causing suffering to arise. How could anything permanent do that?
\ENum{2-203}{203}{1}Liberation consists in no longer causing suffering to arise. How could anything permanent do that? Whatever can’t be described as impermanent can’t cause anything,
\ENum{2-204}{204}{1}so even a person who can’t be called impermanent can neither be bound nor be liberated. The wise call a nature permanent if it never perishes,
\ENum{2-205}{205}{1}so give up this shameful view and call that person permanent. We’ve already described the way. Through practice of it, the basis changes.
\bookmark[dest=en2-206,level=2]{206\unichar{8211}220   How the mind can change}%
\EnSection{2-206}{How the mind can change}%
\ENum{2-206}{206}{1}“Even when the way has become second nature, faults could still arise, just as the way once did.” No. They lack the power. It’s a property of consciousness to grasp an object. It grasps the object as it is,
\ENum{2-207}{207}{1}and the object gives rise to that consciousness in accordance with its actual form. That’s the nature of the two. When consciousness strays from this nature for some other reason,
\ENum{2-208}{208}{1}the error is unstable. For it to cease, some condition is needed, as when you think you see a snake. This mind is luminous by nature. Its stains are visitors.
\NewPara%
\ENum{2-209}{209}{1}So if the stains could be kept from arising even earlier, what power could they have later, when the way has become the very nature of the mind? Like fire on wet ground, even a powerful stain can’t take lasting hold
\ENum{2-210}{210}{1}in a mind with the capacity to bring forth what will drive it out. Once seeing that there’s no self has become second nature, it brings no trouble and takes what’s real as its object. Mistaken views can’t
\ENum{2-211}{211}{1}drive it out, however hard one tries, because the mind takes its side. Desire and anger have a single source, grasping at a self, and each can give rise to the other,
\ENum{2-212}{212}{0}so even though they differ, neither drives the other out. Loving-kindness and the like don’t conflict with delusion, so they can’t put an end to the faults for good,
\ENum{2-213}{213}{1}for all stains are rooted in delusion. And delusion is the view that there’s a self. Ignorance stands opposed to knowledge and, as a mental factor, it grasps an object.
\NewPara%
\ENum{2-214}{214}{1}For these reasons, and because of what the Buddha said, ignorance is a mistaken grasp of its object. No other account makes sense. Any apparent conflict here calls for an explanation. Since the view of emptiness conflicts with the view that there’s a self,
\ENum{2-215}{215}{1}it follows that it conflicts with all the faults that spring from that view of a self. You can’t argue that the faults can never end because, like color and the rest, they’re properties of living beings. You haven’t established that they’re such properties,
\ENum{2-216}{216}{1}and besides, we see the faults give way when they meet their opposite. Nor do they return the way hardness does, because what opposes the faults
\ENum{2-217}{217}{1}can’t disappear once it has become one’s nature. Besides, the argument for a return is inconclusive. Consider ashes. Whoever sees a self is constantly attached to it with the thought “I.”
\NewPara%
\ENum{2-218}{218}{1}That attachment makes him crave pleasures. Craving blinds him to the faults in the means of getting them. He sees their good qualities, craves the pleasure with the thought “Mine,” and takes up the means to get it.
\ENum{2-219}{219}{1}So as long as he clings to a self, he remains in the round of birth. Once he takes there to be a self, the notion of an “other” arises. Dividing self from other makes him hold fast to the one and hate the other.
\ENum{2-220}{220}{1}All the faults arise in dependence on these two. Whoever is attached to the self can’t be free from desire for what belongs to it.
\bookmark[dest=en2-221,level=2]{221\unichar{8211}233   Giving up attachment}%
\EnSection{2-221}{Giving up attachment}%
\ENum{2-221}{221}{1}And if the self has no faults, there’s no reason for attachment to it to fall away. “But attachment itself has faults.” What are we to do about that? “Give it up.”
\ENum{2-222}{222}{1}You can’t give it up as long as you find no fault in its object. What we wish for depends on the good qualities we see, and what we hate on the faults. The way to give up wishes, hatred and the like
\ENum{2-223}{223}{1}is to stop seeing those qualities and faults in the object. We can’t do it the way we give up external things. No good quality of attachment itself makes us attached. Seeing good qualities in its object does.
\NewPara%
\ENum{2-224}{224}{1}When that cause is intact, what can stop the effect? Besides, what fault do you see in attachment? “It’s the basis of suffering.”
\ENum{2-225}{225}{1}Even then you’re no freer from desire for that attachment than you are for the self, since you take the attachment to be your own. “But the self can’t cause suffering without attachment and the rest.” And they can’t cause it without the self either.
\ENum{2-226}{226}{1}On that account neither is at fault, so you can’t become free from desire for either. “You could, by meditating on suffering, just as you might give up a limb bitten by a snake.”
\NewPara%
\ENum{2-227}{227}{1}In that case you give up the limb because you’ve stopped thinking of it as yours. You wouldn’t give it up while you still thought it yours. When you take the senses and the rest as the basis of enjoyment,
\ENum{2-228}{228}{1}what could keep you from thinking of them as yours? How then could you be free from desire for them? Anyone can see this directly. Take hair, for instance. Once it’s fallen from the body,
\ENum{2-229}{229}{1}the thought of it disgusts us. While it’s still attached, we long for it. Now on your account we think of cognition, the senses and the like as ours because of a relation such as inherence.
\ENum{2-230}{230}{1}That relation stays just as it was, so even seeing their faults doesn’t dispel the thought that they’re ours. And even without inherence and the like, they all help us enjoy things.
\NewPara%
\ENum{2-231}{231}{1}“But if what they help bring about is suffering, we won’t think of them as ours, any more than we would a finger bitten by a snake.” Yet they don’t bring suffering alone, though it predominates, as with poisoned food.
\ENum{2-232}{232}{1}Clinging to a better pleasure may free you from desire for something that conflicts with it. Craving a better pleasure, you may give up some lesser pleasure.
\ENum{2-233}{233}{1}But when a man has no hope of anything better, attachment to himself makes him go after whatever he can get. Men who can’t find a captivating woman have been known to lust even after animals.
\bookmark[dest=en2-234,level=2]{234\unichar{8211}246   What love would wish for}%
\EnSection{2-234}{What love would wish for}%
\ENum{2-234}{234}{1}If the self is dear to him, how could he want it to perish? And if the self no longer served as the basis for any experience, everyday dealings or qualities at all,
\ENum{2-235}{235}{1}how could love wish for that? That’s hardly the nature of love. In every way, grasping at a self makes attachment to it all the stronger.
\ENum{2-236}{236}{1}That attachment, the seed of attachment to what’s ours, remains unchanged. However hard we try, attachment to ourselves seizes on the slightest good quality in what’s ours
\ENum{2-237}{237}{1}and keeps us from becoming free from desire for those things, covering up their faults. “But what if we become free from desire even for the self?” On that showing, someone free from desire for what belongs to the self
\ENum{2-238}{238}{1}wouldn’t give it up any more than he gives up the self. Then meditating on suffering would be pointless. Even by meditating on suffering he’d only bring suffering vividly to mind.
\NewPara%
\ENum{2-239}{239}{1}He already perceived suffering directly before he meditated, and even so he isn’t free from desire. Even if seeing a fault in one thing makes him turn away for a moment,
\ENum{2-240}{240}{1}he hasn’t lost all desire even for that, just as a lustful man hasn’t lost his desire for another woman. As long as he distinguishes what to reject from what to take, clinging to even one thing
\ENum{2-241}{241}{1}is the seed from which every kind of clinging can arise in turn. On this account, attachment has a faultless object and is itself faultless. So are the means of enjoyment.
\NewPara%
\ENum{2-242}{242}{1}And that’s the whole world. What’s left for him to lose his desire for? “But attachment and the rest have their faults too.” Then the self has that very same fault.
\ENum{2-243}{243}{1}If he can’t let go of the self, faulty as it is in just that way, what’s left for him to lose his desire for? If attachment arose from seeing good qualities, seeing faults could drive it out.
\ENum{2-244}{244}{1}But attachment to our senses and the like doesn’t arise that way. We see it even in children. It’s there even when our senses are defective and absent even when the senses are excellent
\ENum{2-245}{245}{1}if they belong to someone else. Or take what was once ours. When it’s gone, our attachment falls away. For the very same reason, seeing good qualities isn’t
\ENum{2-246}{246}{1}what makes us think of things as ours, either. So seeing faults doesn’t make us give up that thought. In fact, we see how attachment leads us to superimpose good qualities on things of our own that lack them.
\bookmark[dest=en2-247,level=2]{247\unichar{8211}252   The self and the senses}%
\EnSection{2-247}{The self and the senses}%
\ENum{2-247}{247}{1}How then can a practice that leaves the cause of attachment untouched drive attachment out? People wish for better and better senses and the like and recognize that these arise and perish.
\ENum{2-248}{248}{1}So ordinary people already take the self to be separate from the senses and the rest. Attachment to the senses can’t come from seeing the two as one, either. A person attached to the self
\ENum{2-249}{249}{1}is naturally fond of the senses that serve as the inner means of perceiving. But the revulsion that comes from present suffering is a kind of hatred,
\ENum{2-250}{250}{1}not freedom from desire. Even then he’s still attached, since he wants a different state. This hatred springs from suffering and lasts only as long as the suffering does.
\NewPara%
\ENum{2-251}{251}{1}When that suffering ends, he goes back to his old attachments. But once people stop pushing things away or clinging to them, they’re impartial toward everything.
\ENum{2-252}{252}{1}This impartiality in those to whom an adze and sandalwood are alike is what we call freedom from desire. When the Blessed One taught meditation on suffering, he had in mind the suffering inherent in what’s conditioned.
\bookmark[dest=en2-253,level=2]{253\unichar{8211}261   How liberation comes about}%
\EnSection{2-253}{How liberation comes about}%
\ENum{2-253}{253}{1}For us, that suffering consists in arising from conditions. This is the basis for seeing that there is no self. Liberation comes from seeing emptiness, and the other meditations aim at that insight.
\ENum{2-254}{254}{1}That’s just why he taught that whatever is impermanent is suffering and whatever is suffering is without a self. Anyone who isn’t free from desire is full of craving, takes up every kind of undertaking
\ENum{2-255}{255}{1}and remains bound by affliction and karma. That’s what we mean by someone who goes from birth to birth. But suppose you deny only that anything belongs to the self. Then there’s no one to experience it,
\ENum{2-256}{256}{1}and so, on your view, there’s no self either. For the mark of a self is that it acts and experiences the results. The view of a living being grows from a seed of its own kind in a stream without beginning.
\NewPara%
\ENum{2-257}{257}{1}So, you who seek liberation, tear that view out by the roots. If people see no grounds for thinking that what scripture says is true,
\ENum{2-258}{258}{1}you won’t satisfy them by appealing to scripture alone to support your claim about liberation. A rite that’s proved effective on seeds and the like isn’t enough to keep people from being born again.
\ENum{2-259}{259}{1}Otherwise rubbing people with oil, burning them with fire and the like would also set them free. If a man weighs less after initiation than before, that doesn’t show the rite has removed his evil.
\ENum{2-260}{260}{1}Why couldn’t he simply have lost weight? Evil weighs nothing, since it has no physical form. Intentions bound up with false cognition and with the craving it gives rise to
\ENum{2-261}{261}{1}drive us to a lower state. That’s birth. So someone who cuts off false cognition and craving isn’t born again. Those two alone have the power to bring about birth, since they suffice for it.
\bookmark[dest=en2-262,level=2]{262\unichar{8211}274   Intention and the senses}%
\EnSection{2-262}{Intention and the senses}%
\ENum{2-262}{262}{1}The two intentions are themselves karma, so our account of what causes birth leaves nothing out. “Going where we wish and coming to know things depend on the senses as their instruments. The senses arise from the unseen.
\ENum{2-263}{263}{1}Once initiation destroys the unseen, there’s no going on to another birth. And the unseen is a trace, not an intention.” But the senses arise or fail to arise according as the mind is present or absent. That’s how we see that the power to produce them
\ENum{2-264}{264}{1}belongs to the mind and nothing else. The senses are there in this life. Why wouldn’t they be there in the next? Holding them steady, directing them, disturbing them and checking them all depend on intention.
\ENum{2-265}{265}{1}If the mind lost that power, a man would lose all four abilities the moment he underwent initiation or any such rite. “But at death he’d lose all four because the mind would be gone.” The stains keep the mind going.
\ENum{2-266}{266}{1}If the stains couldn’t keep the mind going then, they couldn’t do it while he was alive either. Faults diminish as what opposes them grows stronger and increase as what favors them grows stronger.
\NewPara%
\ENum{2-267}{267}{1}So each fault continues in a stream from its own seed, unchecked even in someone who’s undergone initiation. A permanent self, depending on nothing else, couldn’t produce things in sequence.
\ENum{2-268}{268}{1}Nor could a self that was just the same whether acting or not acting ever act. If cause and result were both identical with the self, they’d be identical with each other. If both are distinct from the self,
\ENum{2-269}{269}{1}it’s no longer the doer or the one who experiences the result, and we can’t establish that it has any power to act. Nor does it refute us to say that someone else would remember what one person experienced, undergo the consequences of what that person did, and so on.
\NewPara%
\ENum{2-270}{270}{1}For there’s no one who does the remembering. Memory itself arises from experience. We superimpose on the four truths such notions as “lasting,” “pleasant,” “mine” and “I,”
\ENum{2-271}{271}{1}sixteen false aspects in all, and then we crave intensely. Right view follows the true aspects of those very same truths, the opposites of the ones we superimpose.
\ENum{2-272}{272}{1}When thoroughly cultivated, it destroys craving and all that goes with it. Even if karma and the body remain, birth, which has three causes, can’t take place
\ENum{2-273}{273}{1}if one cause is missing, any more than a sprout can grow without a seed. We can’t put an end to karma and the body, both because nothing can counteract them
\ENum{2-274}{274}{1}and because it’s impossible to do so while craving remains. They’ll only arise again. And if we try to exhaust both craving and karma, the effort we spend on karma is wasted.
\bookmark[dest=en2-275,level=2]{275\unichar{8211}279   Austerity and the fruits of action}%
\EnSection{2-275}{Austerity and the fruits of action}%
\ENum{2-275}{275}{1}From the variety of fruits we see, we infer that different actions have different capacities. So the affliction of austerity, all of one kind, can’t exhaust them all.
\ENum{2-276}{276}{1}The fruit of an action might somehow be diminished, but it can’t be of a different kind. “Still, the power of austerity might mix the capacities of past actions or exhaust them,
\ENum{2-277}{277}{1}so that some affliction would dispose of what’s left.” Then all karma should fall away without any affliction or with just a little, if you take austerity to be distinct from affliction. If austerity is itself affliction,
\ENum{2-278}{278}{1}it’s the fruit of karma. So it can’t itself mix the capacities of actions or exhaust them. Even measures that counteract faults by striking them down just as they’re about to arise
\ENum{2-279}{279}{1}can only prevent the actions those faults would produce. How could they undo what’s been done? Faults don’t arise from karma. Someone with faults produces karma. Someone free of them doesn’t.
\bookmark[dest=en2-280,level=2]{280\unichar{8211}285   What the Buddha\unichar{8217}s protection shows}%
\EnSection{2-280}{What the Buddha’s protection shows}%
\ENum{2-280}{280}{1}Without mistaken conceptual thought, even pleasure gives rise to no longing. From the fact that the Buddha protects others we can establish that he has “gone well.” He knows the truth, his knowledge is firm, and no detail escapes him.
\ENum{2-281}{281}{1}For “to go” here means “to know.” In these respects he surpasses outsiders, those in training and those beyond training. From this we infer that he strove to gain that knowledge for the good of others. That is his teaching. From that in turn we infer compassion,
\ENum{2-282}{282}{1}his devotion to the good of others, since even after achieving his own aim he never stops working for them. Out of compassion he tells us what’s good for us. Because he knows, he tells us what’s true. His knowledge comes with the means of attaining it.
\ENum{2-283}{283}{1}And he devotes himself to telling us this. That’s why he’s a means of knowledge. The point of praising him for the reliability of his teaching is to establish from that very teaching
\ENum{2-284}{284}{0}what a means of knowledge is. The Buddha accepts inference too, since he doesn’t rule it out, or because we see him use it in many ways, as in the saying “Whatever has the nature of arising
\ENum{2-285}{285}{1}also has the property of ceasing.” Inference rests on a sign whose mark is that it never occurs without what it proves. He made this clear by showing that what is to be proved pervades the reason.

\bookmark[dest=parten3,level=1]{III   Perception}%
\PageHead{parten3}{Chapter III}{Perception}
\renewcommand{\RightName}{Perception}
\noindent\Small{Earlier readings\quad \Go{refH97}{Hayes}, \Go{refFN14}{Franco and Notake} and \Go{refTosaki01}{Tosaki}\quad\Go{earlier3}{Guide}\quad\Go{earlier}{Pramāṇa}}\par\vskip 6pt
\bookmark[dest=en3-1,level=2]{1\unichar{8211}10   Two means of knowledge}%
\EnSection{3-1}{Two means of knowledge}%
\ENum{3-1}{1}{1}There are two kinds of means of knowledge because there are two kinds of things to be known, those capable of effective action and those incapable of it. Apparent hairs and the like don’t count as objects, since in ordinary dealings we don’t take them to be objects.
\ENum{3-2}{2}{1}We can also draw the distinction by asking whether things are alike or unlike, whether words can express them and whether a cognition of them arises when the other conditions are present but the things themselves are absent.
\ENum{3-3}{3}{1}Here, whatever is capable of effective action exists in the highest sense. Anything else is said to exist by convention. The two are the particular and the general, respectively.
\NewPara%
\ENum{3-4}{4}{1}“Nothing has that capacity.” But we see, for instance, that a seed can produce a sprout. “That capacity is only a matter of convention.” Grant that, however things stand.
\ENum{3-5}{5}{1}“Then everything has that capacity.” No. We don’t see cognition come and go with the general the way visual cognition comes and goes with the eye, color and the other conditions.
\ENum{3-6}{6}{1}This also accounts for our cognitions of a pot, lifting, a universal, a number and so on. They depend on inner factors such as convention and mental effort.
\NewPara%
\ENum{3-7}{7}{1}The apparent hairs and the like don’t count as the general, since we don’t take them to be objects. That difficulty doesn’t arise for absences. We do grasp them as things to be known.
\ENum{3-8}{8}{1}If we do take those hairs as things to be known, we don’t deny that they count as the general. They appear vividly because, as the form a cognition takes, they are real. The thought “hairs,” for instance,
\ENum{3-9}{9}{1}has the general for its object. The cognition in which the hairs appear has no external object. “Then if the general is real as the form of a cognition, it too must be a particular.”
\ENum{3-10}{10}{1}That’s no difficulty. We accept just that. It’s general as the object we take it to be, since it has the same form across all the individuals by virtue of their being set apart from things of other kinds.
\bookmark[dest=en3-11,level=2]{11\unichar{8211}18   Words and their objects}%
\EnSection{3-11}{Words and their objects}%
\ENum{3-11}{11}{1}The general isn’t a real thing, since words express it. Otherwise, what use would our senses be? If a word expressed a name or the like, whether tied to the speaker, the hearer or the thing meant,
\ENum{3-12}{12}{1}or tied to nothing at all, we wouldn’t act on the thing itself. “The two are alike, so we mistake one for the other and act on the thing.” That wouldn’t happen every time,
\ENum{3-13}{13}{1}nor would it explain a mistake about the place. The same objection doesn’t hold when a word expresses a form of cognition. A cognition arises in which we take that form to be outside us. On the other account they don’t admit a cognition
\ENum{3-14}{14}{1}in which an external thing appears. Or if they do, no means of knowledge establishes a name or the like as something apart from consciousness. No one has shown that understanding fails when the supposed name is absent.
\NewPara%
\ENum{3-15}{15}{1}“Every cognition has an object.” That won’t do. Dreams and the like show otherwise. Nor does a dream cognition come from the conditioned factor you propose, since blue and the like appear in it.
\ENum{3-16}{16}{1}It isn’t actual blue or the like, since it offers no resistance. It’s cognition, since you know it yourself while others in a position to see it don’t. That also explains the case of names and the like.
\NewPara%
\ENum{3-17}{17}{1}Why do you allow even the cognition that arises from the eye or another sense to have an object? If it’s because we see that the object can produce it, then the other cognition, the one of the general, turns out to have no object.
\ENum{3-18}{18}{1}If a name or the like has no relation to anything, we still wouldn’t act on the thing. If it’s tied to the thing, words couldn’t express anything past or future, since the name too would be missing when the thing is absent.
\bookmark[dest=en3-19,level=2]{19\unichar{8211}24   Can we grasp a universal alone}%
\EnSection{3-19}{Can we grasp a universal alone}%
\ENum{3-19}{19}{1}“If a word makes us grasp a universal, the senses needn’t be useless after all.” That won’t do. We never grasp a universal on its own. And even if we did,
\ENum{3-20}{20}{1}it would neither be common to the individuals nor be made manifest by them. Since we could grasp it without them and it’s permanent, we’d perceive it all the time. “The individual makes the universal manifest only for perception.”
\ENum{3-21}{21}{0}If that universal can produce a cognition of itself, it can always do so. And if at any time it can’t, it never can.
\ENum{3-22}{22}{1}Since the universal is permanent, there’s no curing it. Who could rid it of the capacity or incapacity it has by nature?
\NewPara%
\ENum{3-23}{23}{1}And we can make out a faint trace of the form of blue or the like accompanying that cognition of a universal. What put it there?
\ENum{3-24}{24}{1}“The senses do serve a purpose. They give us perception.” Then how could something with a single form, such as a sound, give rise to a cognition with two different appearances?
\bookmark[dest=en3-25,level=2]{25\unichar{8211}33   What a universal depends on}%
\EnSection{3-25}{What a universal depends on}%
\ENum{3-25}{25}{1}A universal isn’t the individual form that bears it, for no other individual has that form. Suppose the universal is separate and depends on the individual. To depend on something is to be its effect.
\ENum{3-26}{26}{1}Once an effect has arisen from its own cause, it no longer depends on anything else. Even its relation to its cause is a matter of conception. How could something that isn’t an effect be related at all?
\ENum{3-27}{27}{1}If the universal is a different thing, it’s unrelated to the individual. So it has no nature of its own. It doesn’t follow that just anything nonexistent is a universal of that individual. There’s no dependence between the two.
\NewPara%
\ENum{3-28}{28}{1}So a universal has no form of its own. We construct it on the basis of particular forms. Words bring it to light in order to direct us to those very particulars.
\ENum{3-29}{29}{1}When a form appears in that universal, or we take a thing to be that very universal, that’s an error born of the habit of seeing things that way since time without beginning.
\ENum{3-30}{30}{0}What things have in common is that they’re set apart from other things. That’s what these words express, and it has no form of its own at all.
\NewPara%
\ENum{3-31}{31}{1}In a cognition of the general we see different things under one form, though nothing outside the cognition has that form. Even what we take to be a universal would thus be an error about things. The cognition projects its form onto the individuals
\ENum{3-32}{32}{1}as if it were their own. Since it doesn’t really belong to them, the cognition has no such object. A universal has no nature of its own, so we can’t call it either identical with the individuals or different from them. If you think it’s real because we call it different from another universal,
\ENum{3-33}{33}{1}then it must be possible to say whether it’s identical with the individuals or different from them. That much can always be said of a real thing. Or take it this way. We can’t strictly call one universal different even from another. We speak of a difference in a transferred sense because the individuals they rest on differ.
\bookmark[dest=en3-34,level=2]{34\unichar{8211}40   Words for things past and future}%
\EnSection{3-34}{Words for things past and future}%
\ENum{3-34}{34}{1}Words grounded in a universal apply even to things past and future. How could something that exists be a property of something that doesn’t?
\ENum{3-35}{35}{0}If you mean that in a transferred sense, how is a present pot any closer to one that no longer exists or doesn’t yet exist than it is to, say, a piece of cloth?
\NewPara%
\ENum{3-36}{36}{1}When a word is used in its own sense, cognition always goes smoothly. When the sense is superimposed, it stumbles. Think of calling a lion a lion and then calling a young Brahmin a lion. Even ordinary people say as much.
\ENum{3-37}{37}{0}A word has its own sense wherever people have established its use by custom, even if it has no real object. When they apply it elsewhere because of a likeness, the sense is transferred and cognition stumbles.
\ENum{3-38}{38}{1}For instance, people might give even an existing thing a name for something nonexistent. Or they might use a word like “primal matter,” just as they conceive it, for something powerless or for something with the power to act.
\NewPara%
\ENum{3-39}{39}{1}We find that words give rise to just the same kind of cognition whether a thing has perished or not. That’s not true of cognitions that arise through the ear and the other senses. They have real objects.
\ENum{3-40}{40}{1}“The two cognitions are alike because they grasp only the universal.” We’ve already ruled out grasping a universal by itself.
\bookmark[dest=en3-41,level=2]{41\unichar{8211}50   Can two things share one form}%
\EnSection{3-41}{Can two things share one form}%
\ENum{3-41}{41}{1}How could things that differ from one another have a form that doesn’t differ? Or if a thing has two forms, how could it be one real thing?
\ENum{3-42}{42}{1}If two things had a form in common, that form would be something distinct from both. There would be no relation that made it theirs. Being set apart escapes this difficulty.
\ENum{3-43}{43}{1}So the very fact that a universal is common marks it as unreal. If it’s an effect, there would be many such universals. They would also perish, which you don’t allow.
\ENum{3-44}{44}{1}Perishing goes with the very fact of being real, so nothing real is permanent. If universals aren’t effects, they have no relation to the individuals and no form of their own.
\NewPara%
\ENum{3-45}{45}{1}Also, a cognition that arises by the force of a real thing doesn’t depend on convention. We find no such independence in cognitions of a universal.
\ENum{3-46}{46}{1}Even when you see two real things and take them to be the same without relying on convention, that cognition rests on a closeness between the things.
\ENum{3-47}{47}{1}You admit such a closeness without a universal in the case of the eye and the other conditions that produce a cognition. Or take the closeness by which a universal itself belongs to some things and not to others.
\NewPara%
\ENum{3-48}{48}{1}There’s another reason a universal isn’t real. Its form never appears in cognition in any way. If anyone could see the sense faculties, their form would appear to that person
\ENum{3-49}{49}{1}because they have form. That’s not so with universals. We never see them on their own, and when we grasp an individual we see no universal apart from the individual’s form and the word for it.
\ENum{3-50}{50}{1}For that very reason a universal can’t do even so little as produce a cognition of itself. Since it can’t do that, it has no form of its own. Such incapacity marks what isn’t real.
\bookmark[dest=en3-51,level=2]{51\unichar{8211}58   The three kinds of generality}%
\EnSection{3-51}{The three kinds of generality}%
\ENum{3-51}{51}{1}We call the opposite of what we’ve described the particular. The general is of three kinds, depending on whether it rests on things, on absences, or on both.
\ENum{3-52}{52}{1}“If the general rests on things, our cognition of it must be of a real thing, since it comes and goes with the thing.” No. We’ve answered that already, and things past and future show otherwise.
\NewPara%
\ENum{3-53}{53}{1}“Then the general would cease to be a property of things.” There’s no such difficulty. Cognition of it presupposes that we’ve grasped a thing. Strictly speaking, there’s only one thing to be known, the particular,
\ENum{3-54}{54}{1}since effective action comes from it and it’s what we examine to find out whether it exists or not. Yet we speak of two kinds of things to be known because we come to know the particular through its own form and through another form.
\ENum{3-55}{55}{1}We admit the second way of knowing is mistaken, since it takes things to be other than they are. “But if we know something through another form, that’s an error. And an error can’t be a means of knowledge.”
\ENum{3-56}{56}{1}Even an error can be a means of knowledge if it doesn’t deceive us about what we’re after. We do sometimes come to know a thing even through another form. We’ve already answered the claim that inference grasps the real thing itself.
\NewPara%
\ENum{3-57}{57}{1}One person runs toward the glow of a jewel, another toward the glow of a lamp. Each takes the glow for a jewel. Their cognitions are equally false, yet there’s a difference when it comes to effective action.
\ENum{3-58}{58}{0}So it is with inference and what only looks like inference. Though neither presents the thing as it is, effective action decides which counts as a means of knowledge.
\bookmark[dest=en3-59,level=2]{59\unichar{8211}68   How the sign makes something known}%
\EnSection{3-59}{How the sign makes something known}%
\ENum{3-59}{59}{1}When a thing’s own power makes cognition come and go with its presence and absence, we grasp it independently. Any other object lies beyond the senses.
\ENum{3-60}{60}{1}To know something whose own form we don’t see, we rely on another thing. That other thing serves as a sign only if it’s connected both with what we’re to know and with the subject in which it occurs.
\ENum{3-61}{61}{0}We then know what the sign indicates only under a general form that occurs wherever the sign occurs. So nothing out of sight is ever known in its particularity.
\NewPara%
\ENum{3-62}{62}{1}When we come to know something about a subject from a property connected with what we’re to prove, that’s inference. It’s the sole means of establishing things out of sight.
\ENum{3-63}{63}{0}Whatever is to be known must be either open to perception or out of sight. Since there are two kinds of things to be known, we accept two means of knowledge.
\ENum{3-64}{64}{1}Or showing that there are two kinds of things to be known rules out counting three means of knowledge or just one. “There’s only one, since what doesn’t exist isn’t something to be known.” We too accept that last point.
\NewPara%
\ENum{3-65}{65}{1}But nonexistence is an inconclusive reason for saying something can’t be known. We can be certain even of something’s nonexistence. Or the very means by which we’re certain of that is the second means of knowledge. For no cognition born of the senses
\ENum{3-66}{66}{1}can have an absence for its object, since it arises by the force of its object. If a sense cognition didn’t depend on the object’s power, it would arise even with a screen or the like in the way.
\NewPara%
\ENum{3-67}{67}{1}“The very failure to perceive is certainty of an absence.” That’s a contradiction. Or if that failure displays co-presence and co-absence, it is itself a sign.
\ENum{3-68}{68}{1}The fact that we know others are conscious also establishes that there are two means of knowledge. We show that we do know this by talking to one another and the like.
\bookmark[dest=en3-69,level=2]{69\unichar{8211}75   When a sign can be trusted}%
\EnSection{3-69}{When a sign can be trusted}%
\ENum{3-69}{69}{1}Inference is a means of knowledge because it doesn’t deceive. “We can’t trust it. A sign sometimes fails.” It’s only because you’ve misjudged it that something of that sort looks like a sign.
\ENum{3-70}{70}{1}If a real thing ever establishes what we’re to know about a given subject, that sign must either arise from what it establishes or be one in nature with it.
\ENum{3-71}{71}{1}A thing can’t exist without its own cause or its own nature. The feature we see in those two kinds of sign is the mark in other cases too.
\NewPara%
\ENum{3-72}{72}{1}Or suppose a thing’s own nature or its cause could be seen and all the other conditions for seeing are present, yet we don’t see it. How could the thing that has that nature or cause exist?
\NewPara%
\ENum{3-73}{73}{1}And if cognition of the general weren’t a means of knowledge, you’d have to deny the existence of what lies out of sight, just as you deny life after death. “But we perceive such things through the senses at other times.”
\ENum{3-74}{74}{1}That won’t do either. No sense cognition can ever grasp the power of a sense or anything of that kind. And if we conclude there’s no such power, perceptual cognition would arise without a cause.
\ENum{3-75}{75}{0}Since perception is free of conceptual thought, its object is the particular. Without conceptual thought we can’t grasp the general. So the means of knowing the general is inference.
\bookmark[dest=en3-76,level=2]{76\unichar{8211}84   Does each means have its own object}%
\EnSection{3-76}{Does each means have its own object}%
\ENum{3-76}{76}{1}“If you restricted each means of knowledge to its own object, we couldn’t know that a color is impermanent. Yet we do. So this cognition would be another means of knowledge, since it can arise without a sign.
\ENum{3-77}{77}{1}Likewise, when a sign leads us back to the very particular we saw before, that would be another means of knowledge. We’ve never established a connection between that sign and that particular. Or there could be many
\ENum{3-78}{78}{0}means of knowledge because there are many kinds of things to be known, or because several means apply to one object, as when we identify the very particular we saw before. Or perhaps you can’t rule out counting just one or as many as three,
\ENum{3-79}{79}{1}since each means needn’t be confined to a single kind of object and there could be a further kind of thing to be known.” This difficulty doesn’t arise, since it’s to color in general that we apply impermanence.
\NewPara%
\ENum{3-80}{80}{1}Impermanence isn’t a feature of something unreal. We’ve already shown that it’s the real thing itself that we establish to be impermanent. “Proving this of one thing proves nothing about another.” No. We establish it of that very same thing.
\ENum{3-81}{81}{1}For the thing, just as it is, gives rise to our cognition of the sign. From that cognition comes our cognition of what the sign indicates. So this too concerns a real thing just as it is.
\NewPara%
\ENum{3-82}{82}{1}Our cognitions of the sign and of what it indicates are thus indirectly tied to the real thing. So neither deceives us, even though neither presents its object’s own form.
\ENum{3-83}{83}{0}Yet we call both cognitions mistaken. Though they don’t deceive us about the forms of their objects, they lack those very forms and mistake their own appearances for them.
\ENum{3-84}{84}{1}So when a real thing is to be known, what pervades is either the nature or the cause of what is pervaded. It grounds our cognition of what is pervaded, and that cognition in turn grounds our cognition of what pervades.
\bookmark[dest=en3-85,level=2]{85\unichar{8211}100   What proves an absence}%
\EnSection{3-85}{What proves an absence}%
\ENum{3-85}{85}{1}A denial, on the other hand, is always proved by non-perception. For those who hold that things are established by means of knowledge, their absence follows by implication when those means are lacking.
\ENum{3-86}{86}{1}Even when we deny something by citing a property incompatible with it or with its cause, we’re only pointing out that there’s no means of knowledge for the very thing we deny.
\NewPara%
\ENum{3-87}{87}{1}Otherwise, how could stating that one thing exists tell us that another doesn’t? “Because they conflict.” But how is that conflict itself
\ENum{3-88}{88}{0}established? “They can’t coexist.” How do you know that? “We don’t see something we could have seen.” That’s precisely the lack of a means of knowledge.
\NewPara%
\ENum{3-89}{89}{1}So non-perception proves absence even when we say outright that we don’t perceive the thing. Anyone who denies that non-perception is a means of knowledge can make no denial at all.
\ENum{3-90}{90}{1}That also explains citing an effect of something that conflicts with the thing denied or with its cause. Only the wording differs. The point is the same in every case.
\ENum{3-91}{91}{1}It’s unsound to offer a means of knowledge in support of a denial when you neither establish something incompatible with what you deny nor show how to rule out the thing denied.
\NewPara%
\ENum{3-92}{92}{1}An example is citing speech and the like to deny that someone knows everything or that there’s life after death. No conflict has been established between such grounds and those things beyond the senses.
\ENum{3-93}{93}{1}If speech and awareness were both present, how would either rule the other out? If you say we don’t perceive anyone like that, then give that very non-perception as your proof.
\ENum{3-94}{94}{1}We’ve said that non-perception of this sort gives no certainty. So when something is altogether out of sight, we can’t be certain either that it exists or that it doesn’t.
\NewPara%
\ENum{3-95}{95}{1}The conflicting property we cite may be different from what it rules out or it may be taken to be the same. We cite fire to prove there’s no frost, or existence to rule out coming into being.
\ENum{3-96}{96}{0}Just as only a real thing can serve as proof of real things, so only a real thing, through its own absence, can rule out real things.
\ENum{3-97}{97}{0}That rules out as proof a property imposed by conception alone, such as being either the subject or a similar case. You could devise one for anything you wanted to prove.
\NewPara%
\ENum{3-98}{98}{0}Even among real things, a property that pervades makes known the absence of what it pervades only if we’ve somehow determined that the pervading property itself is absent.
\ENum{3-99}{99}{1}When we cite the lack of a means of knowing a thing as a sign of that very thing’s absence, we do it for the utterly bewildered. Even cowherds know that much.
\ENum{3-100}{100}{1}Only non-perception of this kind yields certainty of absence, and only when a cause or a nature that’s considered fit to be seen isn’t seen.
\bookmark[dest=en3-101,level=2]{101\unichar{8211}109   How we recognize impermanence}%
\EnSection{3-101}{How we recognize impermanence}%
\ENum{3-101}{101}{1}That’s how we grasp impermanence and the like by inference. In the other case the judgment doesn’t count as a means of knowledge at all, since it grasps what’s already been grasped.
\ENum{3-102}{102}{1}The thing’s impermanence is nothing apart from the thing itself, and sense perception has already established the thing. It doesn’t have several forms, nor can words express it. What words express is a property born of conceptual thought.
\ENum{3-103}{103}{1}Once the basis of the general is established, the general itself is already established. If we haven’t recognized the property, inference comes into play to establish that the very same thing has it.
\NewPara%
\ENum{3-104}{104}{1}Sometimes we fail to recognize impermanence because something else just like the first thing arises. We’re misled and miss the difference, as we miss the difference between a conjurer’s balls.
\ENum{3-105}{105}{1}After all, even children can tell just by looking, without any sign, that a lamp or the like is going out when nothing new arises to take its place immediately.
\NewPara%
\ENum{3-106}{106}{1}Even when a capacity is a thing’s very nature, someone who lacks discernment may think it has no such capacity. The result doesn’t follow at once, so it goes unseen.
\ENum{3-107}{107}{1}Inference is explained to dispel just that delusion. People of great intellect judge every aspect of a thing from seeing alone.
\NewPara%
\ENum{3-108}{108}{1}Because the thing is set apart from everything else, cognitions grounded in the ways it’s set apart apply to that undivided thing as if they had different bases,
\ENum{3-109}{109}{1}and so do names, as convention directs. When there’s no cause of error, the thing by its very nature gives rise to judgments that fit it.
\bookmark[dest=en3-110,level=2]{110\unichar{8211}117   The meaning of impermanence}%
\EnSection{3-110}{The meaning of impermanence}%
\ENum{3-110}{110}{1}Or, on another account, even here perishing is established from a sign, namely non-perception. For we call a thing impermanent if it once existed and now no longer does.
\ENum{3-111}{111}{1}If someone takes “impermanence” to mean either existence bounded by two ends or a relation to such existence, what does he take those two ends to be?
\ENum{3-112}{112}{1}If they’re absence before and absence after, why not call that very absence impermanence? If you say the genitive case and the like can’t be used with it, how can you use them with the two ends?
\NewPara%
\ENum{3-113}{113}{0}On this view existence and the relation to it are both permanent, so the two ends can’t qualify either. Even if the ends are the effect and the cause, they still can’t qualify either one.
\ENum{3-114}{114}{1}Our opponent won’t grant that a thing has a prior absence, since there’s no relation between them. But that very qualification enters into calling something an effect or a cause, so he can’t establish either one.
\NewPara%
\ENum{3-115}{115}{1}Something is a cause, they say, because it joins a thing to existence and to the thing’s own cause. But that existence and that relation are both permanent. What, then, is the effect here?
\ENum{3-116}{116}{0}It’s what was absent that could be produced. Yet on that account nothing has a prior absence, since no relation is admitted. So this whole world would be permanent.
\ENum{3-117}{117}{1}It follows that our cognitions, fastening on something unreal, provide the basis for treating things as separate. They distinguish what words express even when the words are taken to refer to the same thing.
\bookmark[dest=en3-118,level=2]{118\unichar{8211}122   Recognition of the same particular}%
\EnSection{3-118}{Recognition of the same particular}%
\ENum{3-118}{118}{1}Recognition of the very same particular is no means of knowledge, since things differ from moment to moment. Or else the particular isn’t its object, since we grasp the present thing by its likeness to what we saw before.
\ENum{3-119}{119}{1}“No universal is grasped because that very thing serves as the example.” But if it’s already established by being the example, what’s left for a means of knowledge to do?
\NewPara%
\ENum{3-120}{120}{1}“That’s no difficulty. We’ve forgotten it.” That’s precisely why it can’t serve as an example. If you say a means of knowledge establishes that this is the very thing we saw before, then to take a different thing
\ENum{3-121}{121}{1}for that very thing is a mistake. And if it’s the same thing, the second cognition is no means of knowledge, since the thing is already established. If perception and inference have the same object, they both establish just one thing.
\NewPara%
\ENum{3-122}{122}{1}When a judgment links up with an earlier perception of the same thing, the wise call it memory. “It can’t be memory, since it depends on a sign of that thing.” No. Such a sign can fail.
\bookmark[dest=en3-123,level=2]{123\unichar{8211}132   Perception without conception}%
\EnSection{3-123}{Perception without conception}%
\ENum{3-123}{123}{1}Perception itself establishes that perception is free of conception. Each of us can tell from our own experience when we’re thinking conceptually, relying on names.
\ENum{3-124}{124}{0}Even when you’ve withdrawn your thoughts from everything and your mind is still, you see form with your eyes. That cognition comes from a sense.
\ENum{3-125}{125}{1}When you think conceptually about something again, you know, “I had a conception like this.” Yet you’re aware of no such conception in the sense cognition of the state just described.
\NewPara%
\ENum{3-126}{126}{1}For the particular seen in one place is never seen anywhere else. And there’s no separate universal over and above it, since we find no such distinction in the cognition.
\ENum{3-127}{127}{1}So every cognition that comes from a sense has a particular as its object. Words can’t possibly apply to particulars,
\ENum{3-128}{128}{1}because particulars don’t recur and so no convention applies to them. And only what words stand for could be joined with them.
\NewPara%
\ENum{3-129}{129}{1}For when we establish a relation by saying “This is the word for that,” the relation holds only between the two things that appear to us then. The object of the sense is no longer there,
\ENum{3-130}{130}{1}since we don’t then discern the object that appeared so vividly. And what distinguishes one thing from another is the difference in how they appear in cognition.
\NewPara%
\ENum{3-131}{131}{1}Even when an object appears to the eye, words are joined only with what someone else points out by saying “This is the word for that.” They’re certainly not joined with the object of the sense,
\ENum{3-132}{132}{1}since the other person’s words alone can’t make you discern that object when your sense is inactive. Nor does a word convey a meaning if no one has told you the connection. Otherwise you’d know the meaning all on your own.
\bookmark[dest=en3-133,level=2]{133\unichar{8211}140   Seeing and thinking at once}%
\EnSection{3-133}{Seeing and thinking at once}%
\ENum{3-133}{133}{1}Two acts of mind, one with conceptual thought and one without, occur at once or else in quick succession. That’s why someone who’s confused takes the two for one.
\ENum{3-134}{134}{1}“Conceptual thought coming in between would interrupt seeing.” Why wouldn’t seeing be interrupted on your account too, when you think about something of a different kind?
\ENum{3-135}{135}{1}“As when we see a whirling firebrand, the moments of seeing outweigh the gaps between them.” The same argument applies to the gaps. Or we’d hear two speech sounds at once.
\NewPara%
\ENum{3-136}{136}{1}When the senses meet all their objects at once, a cognition seems to go on uninterrupted even though, on your account, five others intervene.
\ENum{3-137}{137}{1}Yet that same cognition seems to break off when it’s mixed with a momentary cognition of the last sound of a word. How strange! So let’s allow several cognitions at once.
\ENum{3-138}{138}{0}And how could there be no difference in appearance between cases with and without a gap? Even in an unbroken train of conceptual thought in the mind we’d fail to grasp the sequence.
\NewPara%
\ENum{3-139}{139}{1}When your mind is absorbed in one thing, you may fail to grasp another even though it comes into contact with a sense. Absorption hinders the arising of another cognition. Or, for that matter, the objection faces both sides alike.
\ENum{3-140}{140}{1}When the eye follows a fast-moving firebrand or the like, our sight is impaired and makes us see a circle. That illusion doesn’t come from piecing together separate glimpses.
\bookmark[dest=en3-141,level=2]{141\unichar{8211}148   How children learn conventions}%
\EnSection{3-141}{How children learn conventions}%
\ENum{3-141}{141}{1}Some say perception is free of conception, like a baby’s cognition, because it comes from a sense and for other reasons. They say a baby lacks conceptual thought because it has so little grasp of verbal conventions.
\ENum{3-142}{142}{1}On their view, babies would have only perception, since they’d lack conceptual thought. With no way to learn a convention, they’d never learn one later either.
\NewPara%
\ENum{3-143}{143}{1}Suppose you say a baby has a mind as yet untrained in convention and can learn a convention through it. Then conception could equally well arise in a cognition that comes from a sense. A reason of this kind leaves the question open.
\ENum{3-144}{144}{0}Whatever proves your point in a baby’s case, give that very proof here too, since sense cognitions are alike. This also answers the argument from experience and the rest.
\NewPara%
\ENum{3-145}{145}{1}To know something as qualified, you must grasp the qualifier, what it qualifies, the relation between them and the accepted usage, then put all this together. There’s no other way.
\ENum{3-146}{146}{1}That’s how you recognize a man with a staff. But you can’t discern a universal or the like separately, so you can’t join it to the thing that has it. Hence there’s no conception here either.
\NewPara%
\ENum{3-147}{147}{1}Even in the cognition that recurs, what appears is a word and an individual. Cowhood, after all, is said to lack the form of any color, shape or syllable.
\ENum{3-148}{148}{1}Even if that very form were common to many, we don’t see it in the object before our eyes. We don’t see two appearances. And if one appearance sufficed for both, how could we tell the two cognitions apart?
\bookmark[dest=en3-149,level=2]{149\unichar{8211}158   The cloth and the threads}%
\EnSection{3-149}{The cloth and the threads}%
\ENum{3-149}{149}{1}Since the senses don’t grasp inherence, it’s settled that we don’t see the relation between the universal and its bearer. And expressions like “The cloth is here in the threads” are our own doing.
\ENum{3-150}{150}{0}People say, “The horn is on the cow.” It would be strange to hear, “The cow is in the horn.” We say the first because we see no separation between the horn and the other parts we call “the cow.”
\NewPara%
\ENum{3-151}{151}{0}When we say “This cloth is made from those threads,” we mean an effect that comes later, from the work done on the threads. It can’t possibly be simultaneous with them.
\ENum{3-152}{152}{1}Someone showing what the word “cloth” applies to might call the product “thread,” either by superimposing the cause on it or by singling out one thread.
\ENum{3-153}{153}{1}We call it “cloth” because the threads help one another or simply because we see no separation between them. A word is used in its own sense when it applies to what the original convention covered and we understand it without a stumble.
\NewPara%
\ENum{3-154}{154}{1}Nor can we infer a universal or the like as something distinct from the real thing. For even in calling someone “a man with a staff,” as in every such case, we rely on the staff as a conventional qualifier.
\ENum{3-155}{155}{1}And terms like “real thing” and “row of palaces” don’t depend on any separate qualifier. Even if a house is a contact, what could a row of them be?
\ENum{3-156}{156}{1}If a row is a universal, even a single house should be called a row, just as a single tree is called a tree. And how could we use the same word “row” for many rows, since a universal has no universal of its own?
\NewPara%
\ENum{3-157}{157}{1}They hold that when we call a row large, for instance, we’re using the word in a transferred sense. But we aren’t. We grasp its size just as we do when we use “large” in its own sense.
\ENum{3-158}{158}{1}Even where they think a word is used in its own sense, there’s just as little need for a separate ground. When we call each of the six a “category,” what further ground does the word require?
\bookmark[dest=en3-159,level=2]{159\unichar{8211}164   Convention and the use of words}%
\EnSection{3-159}{Convention and the use of words}%
\ENum{3-159}{159}{1}We use a word in its own sense for what it ordinarily designates. We use it in a transferred sense when we give something else the same name because it resembles the first. After all, even something that exists can be spoken of as absent.
\ENum{3-160}{160}{1}Settled usage follows convention, and convention follows the speaker’s wish. It’s made for everyday dealings, like the names of meters and of parts of words.
\NewPara%
\ENum{3-161}{161}{1}Different things can, by their very nature, give rise to a cognition that recurs. Where that cognition recurs, it takes those things to be one.
\ENum{3-162}{162}{1}Likewise, different cognitions themselves give rise to the judgment that they’re the same. So no single real thing recurs. What recurs is exclusion from things that don’t produce that effect.
\ENum{3-163}{163}{1}That is what real things have in common. So a word used of a real thing rests on that exclusion. Even though the word does not refer directly to what sets an external thing’s capacity apart,
\ENum{3-164}{164}{0}it is tied to images in conceptual thought that do refer to it. Since a word thus rests on the exclusion of what is other, it is said to bring about that exclusion.
\bookmark[dest=en3-165,level=2]{165\unichar{8211}173   What a word expresses}%
\EnSection{3-165}{What a word expresses}%
\ENum{3-165}{165}{1}A word gives rise to a cognition in which the image of a thing appears as if separate from the cognition. That image too is not the thing itself. The error arises from latent traces.
\ENum{3-166}{166}{0}If words expressed that image, what aspect of the thing would we understand? If we could not come to know the thing, it would be pointless to establish a convention for that very purpose.
\NewPara%
\ENum{3-167}{167}{1}“What aspect of the thing does a word express?” We answer that it expresses the exclusion of what is other. The form the cognition takes, though, is absent from the thing. How could a word express the thing by expressing that form?
\ENum{3-168}{168}{1}A word that recurs from case to case needs an object that likewise recurs. But that form, fashioned by repeated seeing, does not recur, for it is no different from the cognition itself.
\NewPara%
\ENum{3-169}{169}{1}Still, by superimposing the thing’s form on the image we come to know the thing as set apart from others. So there is no conflict in saying that the word means that very thing.
\ENum{3-170}{170}{1}Or the cognitions produced by words present a false appearance. Yet words follow this aspect of the thing. In this way too a word brings about exclusion.
\NewPara%
\ENum{3-171}{171}{1}So even when we establish a convention, what we link to the word is the exclusion of what is other, taken as one with the thing we point out and aim to make known.
\ENum{3-172}{172}{1}A convention depends on our seeing a word used in some cases and not seeing it used in others. So what we link to the word is exclusion. This would make no sense for a real thing.
\ENum{3-173}{173}{1}So universals and the like, and connections with them, are absent from the thing. Nor do we join a word to them, since words apply only to what sets the thing apart from others.
\bookmark[dest=en3-174,level=2]{174\unichar{8211}184   Seeing without naming}%
\EnSection{3-174}{Seeing without naming}%
\ENum{3-174}{174}{1}To join a word to a thing we must remember the convention and bring together the word we learned before and what we see now. How could we do that in visual cognition, which makes no such comparison?
\ENum{3-175}{175}{1}Even when our mind is elsewhere, we see form with the eye. Clearly we do not then recall the convention for it, nor do we form any conception of it based on that recollection.
\ENum{3-176}{176}{1}Conceptions arise about things to which a word has been applied. Suppose words applied to the very objects of the senses. Then sense cognitions would arise at will and would see nothing outside.
\NewPara%
\ENum{3-177}{177}{1}Suppose you see form as “form.” What do you see the cognition of form as? You do experience that cognition. On your view, how could that experience be free of conceptual thought?
\ENum{3-178}{178}{1}Suppose that very cognition experiences itself. Yet we never find two conceptual thoughts at once. This also disposes of the claim that another simultaneous cognition experiences it.
\NewPara%
\ENum{3-179}{179}{0}Once the experience is past, there could only be memory. How could we remember what we never grasped? Besides, knowing our own cognition would be no different in form from determining someone else’s cognition.
\ENum{3-180}{180}{1}And for a past awareness of an object we have neither an example nor a sign. How could we establish it? We have neither perception of it nor inference from a sign.
\NewPara%
\ENum{3-181}{181}{1}“Suppose the very next cognition grasped that awareness by taking on its form, just as a cognition grasps visible form and the like.” Then all the cognitions before that last act of seeing would go ungrasped.
\ENum{3-182}{182}{1}A cognition’s experience of itself is free of conceptual thought. So too is any other cognition whose object admits of no convention.
\NewPara%
\ENum{3-183}{183}{1}Words express what is general, and conception has the same object as words. How could we know a particular unless some cognition were free of conceptual thought?
\ENum{3-184}{184}{1}And if you allow that even one cognition is free of conceptual thought, all those with like causes must be too. Effects differ in nature because their causes differ.
\bookmark[dest=en3-185,level=2]{185\unichar{8211}193   Does seeing require memory}%
\EnSection{3-185}{Does seeing require memory}%
\ENum{3-185}{185}{1}We join a word to a thing by remembering the convention, without depending on an external object. In the same way, visual cognition arises from the capacity of the real thing alone, without depending on a convention.
\ENum{3-186}{186}{1}“Suppose visible form could produce a sense cognition only with the help of a remembered convention and could never do so without it.” Then, like a sign, all it could do would be to prompt a memory.
\ENum{3-187}{187}{0}That memory would arise when we encountered the thing. So sense cognition would come from memory, or it might never arise. It might even arise from that memory some time later, since we can get distracted.
\NewPara%
\ENum{3-188}{188}{1}“The thing causes both in succession.” Then both would occur right at the outset, since the thing is unchanged. “A different moment of it causes the sense cognition.” Memory would serve no purpose then either.
\ENum{3-189}{189}{0}You hold that we remember a convention to establish what we agreed to call by a word. But the particular we are to grasp was never part of that agreement. What use is memory here?
\ENum{3-190}{190}{1}If we grasped only the general, why would we still ask about the particular? Visual cognition, then, arises in dependence on both the eye and visible form.
\NewPara%
\ENum{3-191}{191}{1}“If the object can produce a cognition as directly as the sense can, and the cognition depends on both, why isn’t it named after the object?”
\ENum{3-192}{192}{1}We choose a name with an eye to what it conveys. Naming the cognition after the sense does tell us which cognition it is. Let us use a name that does this.
\ENum{3-193}{193}{1}So in naming it let us use what serves as a sign. Where the property that pervades it is absent, the sign too is absent.
\bookmark[dest=en3-194,level=2]{194\unichar{8211}207   Seeing many things at once}%
\EnSection{3-194}{Seeing many things at once}%
\ENum{3-194}{194}{1}“What is accumulated is a collection. A collection is something general, and sense cognition takes it as its object. But cognition of the general is necessarily bound up with conceptual thought.”
\ENum{3-195}{195}{1}The new atoms that arise through close association with other atoms are the ones called “accumulated.” It is these atoms that give rise to cognition.
\ENum{3-196}{196}{0}The atoms have that distinctive capacity only in the presence of other atoms. The cognition was said to have a general range because it is not restricted to any one atom.
\NewPara%
\ENum{3-197}{197}{1}“We cannot grasp several things at once even within a single sense sphere.” Why, then, do we seem to grasp scattered sesame seeds and the like all at once?
\ENum{3-198}{198}{1}We have already answered the appeal to speed. When those very seeds fall one after another, why don’t we grasp them all at once? And since all cognitions take the same time,
\ENum{3-199}{199}{0}why do some of them seem to occur all at once and others in sequence? It would follow that we seem to grasp everything all at once.
\NewPara%
\ENum{3-200}{200}{1}Or how do we see the many colors of a butterfly, for instance? “That many-colored form is one.” Why, that’s even more of a marvel than the butterfly!
\ENum{3-201}{201}{1}What is many-colored has no single nature, any more than the colors of an array of jewels do. And blue and the other colors appear just the same in a many-colored cloth and the like.
\ENum{3-202}{202}{0}“In the cloth only the colors of the parts appear that way.” What a marvel that in the butterfly you can set aside blue and the rest and see a many-colored form over and above them!
\ENum{3-203}{203}{1}When two cognitions plainly present their objects in the same form and take the same time, why should one grasp many things in succession and the other just one thing all at once?
\ENum{3-204}{204}{0}It is only from the variety of forms in our cognitions that we establish the variety of forms in things. If that counts for nothing, how do we establish any distinctions between things?
\NewPara%
\ENum{3-205}{205}{1}Since on your view things of different kinds cannot form a whole, we could never see a painting, for instance, as many-colored. Contact has no color, so it cannot be many-colored. Nor can we call it that in a transferred sense,
\ENum{3-206}{206}{1}since no one part is many-colored. And once we have grasped the colors one after another, no single cognition could bring them together as a variety of colors. On your view, one cognition cannot grasp many things.
\ENum{3-207}{207}{1}So a single cognition must take in many objects. This too shows that it is free of conceptual thought, since even while we are thinking of one thing we see another as well.
\bookmark[dest=en3-208,level=2]{208\unichar{8211}219   One cognition with many colors}%
\EnSection{3-208}{One cognition with many colors}%
\ENum{3-208}{208}{1}“If things that appear many-colored cannot be one, how, to begin with, can the very cognition that presents all those colors be one?”
\ENum{3-209}{209}{1}The facts themselves bring us to what the wise say. “In whatever way we examine things, in just that way they fall apart.”
\NewPara%
\ENum{3-210}{210}{1}“What if that variety of colors were in a single cognition?” It couldn’t be in that cognition either. But if it pleases things themselves to appear that way, who are we to object?
\ENum{3-211}{211}{1}So the appearance of extension belongs neither to the objects nor to the cognition. Since we have ruled out extension in any one, it is impossible in many as well.
\NewPara%
\ENum{3-212}{212}{1}The act of determining takes place within. The other aspect seems to stand outside. For the appearance of a division in an undivided cognition is a disturbance.
\ENum{3-213}{213}{1}If even one of the two is absent, both fall away. So the truth about cognition too is precisely this emptiness of both.
\ENum{3-214}{214}{0}The distinctions we draw between things rest on that division. If the division is a disturbance, the differences between things are a disturbance too.
\NewPara%
\ENum{3-215}{215}{1}Things have no mark apart from the forms of what is grasped and what grasps. So, being empty of any mark, they were shown to have no nature of their own.
\ENum{3-216}{216}{1}Every specific mark of the aggregates and the rest is defined in terms of an operation. That operation is not ultimately real. On this ground too they lack marks.
\NewPara%
\ENum{3-217}{217}{1}In those disturbed by ignorance, consciousness arises with a false form, depending in each case on its own conditions, as in the eye disease timira and the like.
\ENum{3-218}{218}{1}No one whose vision falls short knows this consciousness as it really is. For in them it cannot arise without the disturbances of what is grasped and what grasps.
\ENum{3-219}{219}{1}So the wise set aside how things really are and, closing their eyes like an elephant, pursue the inquiry into external things solely on the world’s own terms.
\bookmark[dest=en3-220,level=2]{220\unichar{8211}230   Can one color be seen alone}%
\EnSection{3-220}{Can one color be seen alone}%
\ENum{3-220}{220}{1}In a many-colored cognition, blue, for instance, qualifies the cognition in a way we cannot see apart from the other colors. Try to single it out and you find yourself dealing with the object.
\ENum{3-221}{221}{1}A cognition shines in just the way it appears. In this sense we may allow that a many-colored form in the mind is one.
\ENum{3-222}{222}{1}If the color of a cloth or the like were one, we could no more separate its colors than those of the cognition. But set the separate colors aside and you see no further, inseparable color.
\NewPara%
\ENum{3-223}{223}{1}Or what conflict would there be if many atoms, once they had gained a special capacity, caused a cognition all at once, as the sense and the other causes do?
\ENum{3-224}{224}{1}There is no such thing as being grasped apart from being a cause. Of those causes, the one whose form the cognition takes is said to be what it grasps.
\NewPara%
\ENum{3-225}{225}{0}Or how could we grasp a whole and its own parts all at once? We never find anyone taking something for a cow without seeing the dewlap and the rest.
\ENum{3-226}{226}{1}Even if you allow that we can grasp a qualifier and what it qualifies together, we still couldn’t grasp a whole at once with all its parts, or grasp it as having qualities and the like.
\ENum{3-227}{227}{1}For what qualifies what depends on what the speaker wants to say. We grasp the thing as qualified only by what the speaker singles out as its qualifier.
\NewPara%
\ENum{3-228}{228}{1}On your account, one real thing does not differ in itself from another. So if we failed to grasp the qualities and other features that distinguish things, we would take the different things we saw for one.
\ENum{3-229}{229}{1}“We can tell there are many things when we later grasp the differences in their qualities and the like.” Granted. Even so, we would mix up which qualities belonged to which things.
\NewPara%
\ENum{3-230}{230}{1}Sound and the rest are themselves manifold. This establishes that we grasp many things at once, for we cannot grasp a shape without grasping the things that make up that shape.
\bookmark[dest=en3-231,level=2]{231\unichar{8211}238   Words and what we see}%
\EnSection{3-231}{Words and what we see}%
\ENum{3-231}{231}{1}A thing is set apart from everything else. We distinguish different ways of setting it apart according to the other things we contrast it with. That is how one subject comes to have many forms.
\ENum{3-232}{232}{1}Those differences of form are conceived. Varied as they appear, they lie outside the range of a mind free of conceptual thought, which itself takes many forms and arises only on occasion.
\NewPara%
\ENum{3-233}{233}{1}Even if whiteness and the like exist, words do not express them as the senses encounter them. For the two cognitions differ in form.
\ENum{3-234}{234}{1}“The cognitions have the same object but differ in form because their bases differ.” How, then, do you know that the cognitions of the ear and the other senses have different objects?
\ENum{3-235}{235}{1}Grant that the cognitions have different bases. How can the form of one and the same real thing appear so differently?
\NewPara%
\ENum{3-236}{236}{1}Words and conceptual thought operate without reaching what we see. That rules out recognizing a cow, for instance, on sight as the very thing the word had expressed.
\ENum{3-237}{237}{0}This also refutes the inference that a universal or the like is present in the cows we see because the same expression and the same conceptual thought recur from case to case.
\ENum{3-238}{238}{0}As we have explained, the acts of seeing themselves, though different, give rise by their very nature to a single conception called recognition.
\bookmark[dest=en3-239,level=2]{239\unichar{8211}248   What mental perception grasps}%
\EnSection{3-239}{What mental perception grasps}%
\ENum{3-239}{239}{1}“If mental perception grasps what we have already experienced, it is no means of knowledge. If it grasps what we haven’t seen, even the blind and others could see things.”
\ENum{3-240}{240}{1}A thing lasts only a moment, so we cannot see it once it is past. If it lasted longer, we would have to qualify the definition of mental perception.
\NewPara%
\ENum{3-241}{241}{1}Once the action on an object is complete, why count anything as a means, whether a sense cognition or anything else, if it makes no further difference to the object?
\ENum{3-242}{242}{1}And all the cognitions produced by that unchanging thing would arise at once. How could it depend on other causes if they could make no difference to it?
\NewPara%
\ENum{3-243}{243}{1}So mental perception arises from sense cognition as its immediately preceding condition and grasps a different object. Since it depends on sense cognition, it does not give sight to the blind.
\ENum{3-244}{244}{1}Sense cognition can cause mental perception only together with an object that arises from the one the senses grasped. So although mental perception grasps a different object, what it can grasp is held to be fixed.
\NewPara%
\ENum{3-245}{245}{1}“An object exists at the same time as the cognition of it. If it acts at a different time from the sense cognition, how can the two act together as helping causes?”
\ENum{3-246}{246}{1}What does not exist before the effect arises cannot produce it, and once the effect has arisen there is nothing left to do. All causes therefore precede their effects. So an object is not simultaneous with the cognition of it.
\NewPara%
\ENum{3-247}{247}{1}“How can we grasp something that exists at a different time?” Those who understand reasoning know that to be grasped is simply to be a cause capable of imparting its form to the cognition.
\ENum{3-248}{248}{1}For although an effect has many causes, the one it resembles as it arises is said to have imparted its form to the effect and to have been grasped by it.
\bookmark[dest=en3-249,level=2]{249\unichar{8211}267   Awareness of pleasure}%
\EnSection{3-249}{Awareness of pleasure}%
\ENum{3-249}{249}{1}The nature of pleasure and the rest belongs to nothing else, so no convention can be made for it. Their self-awareness, then, is free of words within the mind.
\ENum{3-250}{250}{1}Some say, “How could pleasure and the rest, unaware even of anything else, know their own nature? A cognition that shares their basis is aware of them.”
\NewPara%
\ENum{3-251}{251}{1}Things alike in form arise from causes alike in form, and things unlike in form from unlike causes. Why, then, should pleasure and the rest, which arise from the same causes as cognition, not be cognitions too?
\ENum{3-252}{252}{1}We see pleasure and the rest arise when the appropriate sense is fit, its object is present and the corresponding state of mind is there too. We see cognitions arise in just the same way.
\ENum{3-253}{253}{1}We never see pleasure and the rest, or cognition, arise when these conditions are absent or fail to arise when they are present. So both come from these conditions and nothing else.
\ENum{3-254}{254}{1}Differences in those very causes account for the difference between pleasure, pain and the rest, just as they account for dullness, sharpness and doubt in cognition itself.
\NewPara%
\ENum{3-255}{255}{1}When cognition, pleasure and the rest arise as an object comes into range, how could that cognition leave the object aside and come to know pleasure and the rest alone?
\ENum{3-256}{256}{1}If we grasped the object and the pleasure in succession, our awareness of them would not seem unbroken. “It seems so because of the speed.” But the moments when we miss one or the other pass just as fast. Why, then, shouldn’t we fail to notice the two together?
\ENum{3-257}{257}{1}Nor can one sense cognition know both. It is confined to the external object and arises from it even in the absence of pleasure and the rest. So there is no proof that they can produce it.
\NewPara%
\ENum{3-258}{258}{1}If each of the two could produce a cognition independently, we could grasp pleasure all by itself, as we can blue and the like. Yet how could someone who does not grasp the object that causes the pleasure
\ENum{3-259}{259}{1}be aware of the pleasure? If we grasp it only together with the object, what capacity could pleasure and the rest have to produce a sense cognition when you deny that it arises from them?
\NewPara%
\ENum{3-260}{260}{1}If the eye and the other senses were aware of pleasure and the rest without the object, the eye could never grasp color and the other features that distinguish a woman, for instance.
\ENum{3-261}{261}{1}For with an inner object present and able to produce cognition, the cognition would not see what is outside. If it grasped the external object, there would be no awareness of the pleasure and the rest arising from seeing it.
\ENum{3-262}{262}{0}If two cognitions could arise at once whenever their respective objects were present, then when the causes of pleasure and pain were both present, one cognition would be aware of pleasure and the other of pain at the same time.
\NewPara%
\ENum{3-263}{263}{1}“Pain and the rest arise only when an inner material cause, a cognition, is also present. And this one cause cannot be the material cause of opposites.”
\ENum{3-264}{264}{1}Why should a cognition be the material cause of something that is not cognition? It might exert a governing influence. But we see such an influence even on opposite effects,
\ENum{3-265}{265}{1}just as the very same light at once impairs a night creature’s ability to see forms and leaves another creature’s vision unimpaired.
\NewPara%
\ENum{3-266}{266}{1}So pleasure and the rest are aware of the objects that appear as if transferred into them, and also of themselves. All this amounts to is their arising from those objects.
\ENum{3-267}{267}{0}For what they experience is the form of the object that has become their own form. That is why we speak of experiencing the object. But to take something as an object is just to have its appearance.
\bookmark[dest=en3-268,level=2]{268\unichar{8211}280   Could pleasure be outside us}%
\EnSection{3-268}{Could pleasure be outside us}%
\ENum{3-268}{268}{1}Someone says, “Pleasure and the rest are entirely external, unconscious things to be grasped.” But on this view too, how could we always grasp both the pleasure and its object at once?
\ENum{3-269}{269}{0}“We grasp them together because blue and the like are no different in nature from pleasure and the like.” How can two cognitions with different appearances grasp one and the same thing?
\ENum{3-270}{270}{1}And if the external thing stays the same, the degree of joy or distress we feel should not vary with the extent to which we cultivate a liking or dislike for it.
\NewPara%
\ENum{3-271}{271}{0}“There’s no conflict, since the mind too has the nature of pleasure and the like.” How do you now know that the external thing has that nature?
\ENum{3-272}{272}{1}“Two things of different kinds cannot be what is grasped and what grasps.” Then the person could grasp nothing at all and so could no longer be the one who experiences pleasure and pain.
\ENum{3-273}{273}{1}This also answers the claim that mind and pleasure are effect and cause. They are no such pair, for neither grasps the other. If grasping did establish that causal relation, it would do so elsewhere too.
\NewPara%
\ENum{3-274}{274}{1}So pleasure and the rest are entirely internal. And since we are aware of them, they must be conscious. For an awareness that lacks a thing’s form is no awareness of it.
\ENum{3-275}{275}{1}“An experience of a different nature knows these states of mind.” What mind is there apart from awareness in the form of perception or memory?
\ENum{3-276}{276}{0}With each object we see a single awareness of pleasure, pain or the like arise. We see nothing else between the object and that awareness.
\NewPara%
\ENum{3-277}{277}{0}“We cannot tell mind and awareness apart because they mingle, like an iron ball and fire.” Then we would have no way at all of deciding which real things are the same and which are different.
\ENum{3-278}{278}{1}If what we experience as one is one, we could establish that what we experience differently is distinct. If a single appearance cannot prove identity, neither is it established that different appearances prove difference.
\ENum{3-279}{279}{1}If white, pain and the rest appear different but are one, while mind and awareness appear the same but are distinct, what basis is left for saying things are the same or different?
\ENum{3-280}{280}{1}Even when a more vivid awareness eclipses others at one moment, we can tell them apart because at another point in the stream we see them as distinct.
\bookmark[dest=en3-281,level=2]{281\unichar{8211}287   What cultivation makes vivid}%
\EnSection{3-281}{What cultivation makes vivid}%
\ENum{3-281}{281}{1}We spoke earlier of the cognition of yogins. Born of their cultivation, it shakes off the net of conceptions and appears quite vividly.
\ENum{3-282}{282}{1}People driven mad by longing, grief or fear, or disturbed by dreams of thieves and the like, see even things that aren’t there as if they stood right before them.
\NewPara%
\ENum{3-283}{283}{1}A cognition bound up with conceptual thought does not present its object vividly. On waking we can recall that even in a dream we remembered things, but we do not recall the objects of those memories as vivid in that way.
\ENum{3-284}{284}{1}Even unreal images, such as those of foulness or of everything as earth, are said to appear vividly and without conceptual thought when the force of cultivation produces them.
\ENum{3-285}{285}{1}So whatever we cultivate intensely, real or unreal, yields a vivid cognition free of conceptual thought when that cultivation is complete.
\ENum{3-286}{286}{1}Of these cognitions born of cultivation, one that does not deceive, as in the case of what was established earlier, is accepted as perception and a means of knowledge. The rest are disturbances.
\NewPara%
\ENum{3-287}{287}{1}Insofar as a cognition grasps the meaning of a word, it is conception with respect to that meaning. But its own form is no word’s meaning. With respect to its own form, then, every cognition is perception.
\bookmark[dest=en3-288,level=2]{288\unichar{8211}300   What looks like perception}%
\EnSection{3-288}{What looks like perception}%
\ENum{3-288}{288}{1}What looks like perception comes in four kinds. Three involve conception. The fourth is free of conceptual thought and arises from a disturbance in the sense on which it depends.
\ENum{3-289}{289}{1}Two are listed separately to establish that they do not arise from the senses, since people mistake them for sense cognitions. Inference and the like, already known not to arise from the senses, are mentioned only to prove this about the first two.
\ENum{3-290}{290}{1}One kind of conceptual thought rests on convention. The other superimposes a different object. Since both occur so close to perception, people sometimes mistake them for perception.
\NewPara%
\ENum{3-291}{291}{1}Just as a conception of something beyond perception, as in memory and the like, depends on convention and does not determine the object of perception,
\ENum{3-292}{292}{1}so we cannot judge something to be a pot, for instance, without remembering what we experienced. A cognition that follows what was agreed on or superimposed falls short of perception.
\NewPara%
\ENum{3-293}{293}{1}The fourth is an exception. It covers cognition arising from impairment. Here the eye disease timira simply stands for impairment in general.
\ENum{3-294}{294}{1}Some say, “This too is mental.” But that conflicts with the passage saying that the senses too cause cognitions of blue, of two moons and the like.
\ENum{3-295}{295}{1}“The senses cause it indirectly.” But why bring up mental cognition here, when the question is what sense cognition takes as its object?
\NewPara%
\ENum{3-296}{296}{1}What counts as a sense cognition anyway? “One that comes and goes with the senses.” So does this one. “One that changes when the senses change.” That is precisely the change we have here. Why deny it?
\ENum{3-297}{297}{1}Besides, if this error too were mental, it could clear up while the sense was still impaired, like the mistake of seeing a snake. And it would not clear up just because the disturbance in the sense had ceased.
\ENum{3-298}{298}{1}In just the same way, words describing it could sometimes induce the error in someone else’s stream of thought. It would depend on memory of what had been seen and would not appear so vivid.
\NewPara%
\ENum{3-299}{299}{1}Whether we are asleep or awake, a cognition that appears vividly is free of conceptual thought. In either state, a cognition that lacks that vividness is conceptual.
\ENum{3-300}{300}{1}So although the cognition caused by the eye disease timira is free of conceptual thought, we deny that it is a means of knowledge because it deceives us. That is why what looks like perception was divided into two groups.
\bookmark[dest=en3-301,level=2]{301\unichar{8211}309   What makes cognition a means of knowledge}%
\EnSection{3-301}{What makes cognition a means of knowledge}%
\ENum{3-301}{301}{1}Something that helps bring about an action is not for that reason the means to every action. It is the means to the action that comes about from it.
\ENum{3-302}{302}{1}As mere experience, cognition is alike in every case. Each cognition must have a feature of its own that distinguishes it according to its object.
\ENum{3-303}{303}{1}If the cognition stays the same as the object changes, a difference that lies in the causes and forms no part of the cognition itself cannot determine which object it concerns.
\NewPara%
\ENum{3-304}{304}{1}So a feature of the cognition itself fixes the object of the act of knowing, allowing us to say, “This is knowledge of this object.” That very feature must be the means by which we come to know it.
\ENum{3-305}{305}{1}Even if variations in some other factor affect cognition, only the cognition’s having the form of the object connects this act of knowing with its object.
\ENum{3-306}{306}{1}So the means by which we come to know a thing is the cognition’s having the form of what is to be known. If anything else were the means, we could not establish the relation between the act of knowing and its object.
\NewPara%
\ENum{3-307}{307}{1}Having that form belongs to the very nature of cognition. So the result is nothing apart from the means. In bearing that form within itself, the cognition
\ENum{3-308}{308}{1}seems to perform an operation on its own object by coming to know it. In itself it plays no active part. It seems to do so because the form it bears determines which act of knowing it is.
\ENum{3-309}{309}{1}It is just as when people say that an effect takes on the form of its causes because it arises resembling them, though it does nothing to take on that form.
\bookmark[dest=en3-310,level=2]{310\unichar{8211}319   Which factor is the instrument}%
\EnSection{3-310}{Which factor is the instrument}%
\ENum{3-310}{310}{1}So we do not accept bare seeing, contact between sense and object, or cognition of a qualifier as means of knowledge. Something intervenes between each of them and the act of knowing.
\ENum{3-311}{311}{1}Every factor contributes to an action, but the last one, the one that makes this action distinct, is held to be its most effective means.
\ENum{3-312}{312}{1}No sense makes that final distinction. Each is a cause common to all the cognitions it produces. Even if the senses differ, what lets us say, “This cognition grasps this object,” if it lacks the object’s form?
\NewPara%
\ENum{3-313}{313}{1}That accounts for the other proposals too. Without the qualifier’s form we could not even tell a cognition of the qualifier from a cognition of what it qualifies. Or if the form does distinguish it, the same is true of the other cognition.
\ENum{3-314}{314}{1}Nor does anyone accept that an action and its means have different objects. If the two cognitions have the same object, there is no point in having two, and they could not arise one after the other.
\ENum{3-315}{315}{1}If the two cognitions arose at once, one could not be the means of bringing about the other. We distinguish result and means in two aspects of a single cognition because one aspect lets us determine the other.
\NewPara%
\ENum{3-316}{316}{1}Though a thing is in contact with the sense in every respect, we know it only by certain properties. If contact were the means, there could be no such restriction, since the contact itself makes no distinction.
\ENum{3-317}{317}{1}So whatever accounts for this difference in knowing when the contact is the same is the means of knowledge. “The difference comes from a trace left by an earlier cognition.” No, without the object’s form we could not even tell which trace it was.
\NewPara%
\ENum{3-318}{318}{1}“An action and its instrument cannot be one.” There is no conflict. We grant that the properties differ. What we hold to be one is the real thing itself.
\ENum{3-319}{319}{1}This is how we distinguish any action and the factors in it. We superimpose these roles even on things we take to be distinct.
\bookmark[dest=en3-320,level=2]{320\unichar{8211}325   Awareness of an object}%
\EnSection{3-320}{Awareness of an object}%
\ENum{3-320}{320}{1}What is awareness of an object? “Just this awareness, distinct in each case, that’s directly evident to us.” What makes it awareness of an object? “It has the object’s form.” But that test can fail.
\ENum{3-321}{321}{1}“Then what does this cognition experience?” That’s just what we’re examining. And in what respect could those atoms make a cognition resemble them when what appears in it is extended?
\ENum{3-322}{322}{1}So the cognition doesn’t have the object’s form. Even if it did, that likeness could fail as a test. It couldn’t establish that this is awareness of that object.
\NewPara%
\ENum{3-323}{323}{1}If what we’re aware of is defined as that which our cognition resembles and arises from, we’d be aware of the cognition just before whenever the two had the same object.
\ENum{3-324}{324}{1}“It’s the thing you judge you’ve seen or heard that you experience.” But what we’re examining is that very closeness
\ENum{3-325}{325}{1}between what can be seen and the seeing, the closeness that makes us take this to be the seeing of that particular thing. The person who sees bases that judgment on the relation between the two.
\bookmark[dest=en3-326,level=2]{326\unichar{8211}332   How cognition shines}%
\EnSection{3-326}{How cognition shines}%
\ENum{3-326}{326}{1}That experience of the cognition is its own nature. It isn’t an experience of anything else. To say that we’re directly aware of the cognition in each case is just to say that its very nature is immediate experience.
\ENum{3-327}{327}{1}So the cognition experiences nothing else, and there’s no further experience of the cognition either. The same objection would apply to that too. The cognition therefore shines of itself.
\ENum{3-328}{328}{1}The cognition has the form of blue, for instance, by its very nature, and that nature is experience. So although it experiences its own form, we call it an experience of blue.
\ENum{3-329}{329}{1}Just as light, in shining, is said to light up its own form because that’s its nature, so a cognition is said to be aware of itself.
\NewPara%
\ENum{3-330}{330}{1}If a cognition were aware of something other than itself, it would be hard to account for the two sides, what is experienced and what experiences it. So it has neither form. But to people in error it appears
\ENum{3-331}{331}{1}distorted into two forms with distinct marks, what is grasped and what grasps. It’s like the apparent difference between hairs and the seeing of them. When we describe cognition that way,
\ENum{3-332}{332}{1}there’s no point in pressing us to say what marks off what is grasped from what grasps. In that case, since there’s no awareness of anything else, we take self-awareness to be the result.
\bookmark[dest=en3-333,level=2]{333\unichar{8211}341   Experiencing something external}%
\EnSection{3-333}{Experiencing something external}%
\ENum{3-333}{333}{1}“What would be wrong with experiencing something external?” Nothing at all. But what would it even mean to say we experience that external thing?
\ENum{3-334}{334}{1}If you mean that cognition has the object’s form, I grant that a form enters cognition. Whether this cognition arises from something external or from something else is a question worth examining.
\ENum{3-335}{335}{1}We never grasp blue apart from the seeing of it, and we grasp blue when we grasp that seeing. So it’s the seeing that has the appearance of blue. There is no separate external object.
\ENum{3-336}{336}{1}Only a particular cognition awakens the inner trace for a given cognition. That’s what determines which cognition arises, without any dependence on external objects.
\ENum{3-337}{337}{1}So there is one cognition with two forms, since that’s how we experience it and remember it. The result is awareness of this cognition in both its aspects.
\NewPara%
\ENum{3-338}{338}{1}Suppose something distinct from consciousness is its object and cause. The object may be wanted or unwanted without being either by nature. Our experience of that consciousness takes the same form.
\ENum{3-339}{339}{1}Or when a cognition has an object because one of its own aspects counts as the object, the very experience it has of itself amounts to determining the object.
\ENum{3-340}{340}{1}If the cognition’s own nature is experienced in the form of something wanted or in the opposite form, that’s how the object comes to be known as wanted or unwanted.
\ENum{3-341}{341}{1}Even if an external object exists, we judge its nature strictly by how we experience it, not by its own form. Otherwise it would have to have many natures.
\bookmark[dest=en3-P1,level=2]{P1   A question from Praj\unichar{241}\unichar{257}karagupta}%
\EnSection{3-P1}{A question from Prajñākaragupta}%
\ENum{3-P1}{P1}{1}“If nothing external existed, what would awareness be of? If you say it’s of its own form because you see no alternative, why not say it’s of the external thing itself?”
\bookmark[dest=en3-342,level=2]{342\unichar{8211}344   What determines our response}%
\EnSection{3-342}{What determines our response}%
\ENum{3-342}{342}{1}Even if we grant the object many natures, two people still wouldn’t experience it differently. “They would, because an unseen force screens one aspect from view.” Then surely it isn’t the object that determines their cognition.
\ENum{3-343}{343}{1}If that unseen force shows a thing with many natures as having only one, how on earth can it be what shows us the thing?
\ENum{3-344}{344}{1}“Our conceptions present things as wanted or unwanted. Sense cognition doesn’t.” But even sense cognitions can fail to match their objects, as we see in signs of approaching death and the like.
\bookmark[dest=en3-345,level=2]{345\unichar{8211}352   Self-awareness as the result}%
\EnSection{3-345}{Self-awareness as the result}%
\ENum{3-345}{345}{1}So even if what is to be known is external, we can rightly take the cognition’s experience of itself as the result. For we judge the object strictly according to the cognition’s own nature.
\ENum{3-346}{346}{1}In that case the means of knowledge is simply the cognition’s having the appearance of the object. Its grasping aspect is present too, but we don’t rely on it for external objects, since it is directed at the cognition itself.
\ENum{3-347}{347}{1}For we judge the object according to the way its form has entered cognition, and we know from self-awareness that it has entered in just this way.
\ENum{3-348}{348}{1}That’s why self-awareness itself counts as awareness of the object, since we don’t see the object’s own nature. The form of the object in cognition is the means to that awareness, and the awareness is the action of that means.
\ENum{3-349}{349}{1}For self-awareness manifests itself just as the object enters cognition. Since coming to know the object consists in this, what is in fact self-awareness counts as awareness of the object.
\ENum{3-350}{350}{1}So the means of knowledge and its result don’t differ in their object either. In the discussion of what awareness of the object is, self-awareness was called the result, since awareness of the object consists in just that.
\NewPara%
\ENum{3-351}{351}{1}On that view the thing itself helps cause the cognition that appears this way, whether the thing resembles the appearance or not. So they count the thing as what is to be known.
\ENum{3-352}{352}{1}“But how could that cognition, as it appears to us, grasp the thing unless the thing’s form appeared in some way?” True. I don’t know how it could either.
\bookmark[dest=en3-353,level=2]{353\unichar{8211}362   An apparent division}%
\EnSection{3-353}{An apparent division}%
\ENum{3-353}{353}{1}Cognition is undivided by nature. Yet to those whose vision is distorted it seems to divide into what is grasped, what grasps, and awareness,
\ENum{3-354}{354}{1}just as people whose senses are disturbed by mantras and the like see pieces of clay and similar things in a quite different form, one they don’t really have,
\ENum{3-355}{355}{1}since people whose eyes are undisturbed don’t see them that way. Or consider how even a small thing in the desert looks large from far off.
\NewPara%
\ENum{3-356}{356}{0}We follow appearances in assigning these roles. What is grasped is what is to be known, what grasps is the means of knowledge, and awareness is the result. The division itself has no real existence.
\ENum{3-357}{357}{1}Otherwise, when one thing appears in many forms, how could all those aspects be real? It would no longer be one.
\ENum{3-358}{358}{1}Nor can those aspects be one. What was distinct would lose its distinctness, and we see no single form. A cognition judges things to be one when it sees no difference in their form.
\ENum{3-359}{359}{1}The form in which we discern things doesn’t really exist, since they have neither one form nor many.
\NewPara%
\ENum{3-360}{360}{1}“Ordinarily, error arises when we see a similarity and take something to have a nature it doesn’t have. Here we can’t see any such similarity,
\ENum{3-361}{361}{1}since nowhere in this world do we see even one thing with that nature.” That kind of error exists too. But the kind that springs from a disturbance within
\ENum{3-362}{362}{1}arises from a fault and by its very nature gives a false appearance. It needn’t depend on seeing a similarity or anything of the kind. Take an error caused by the eye disease timira, for example.
\bookmark[dest=en3-363,level=2]{363\unichar{8211}366   Fitness for self-awareness}%
\EnSection{3-363}{Fitness for self-awareness}%
\ENum{3-363}{363}{1}Here the way cognition determines its object is taken to be its grasping aspect. The result is self-awareness, since self-awareness consists in that very act of determining. So determining the object is the means to self-awareness.
\ENum{3-364}{364}{1}In the experience of desire and the like, the means of knowledge has itself as its object. We should apply the same distinction between the means of knowledge, what is to be known, and the result in every case.
\ENum{3-365}{365}{1}Desire and the like are themselves experiences, so they too are fit to be aware of themselves. That fitness is the means of knowledge, their own nature is what is to be known, and self-awareness is the result.
\ENum{3-366}{366}{1}What we call the grasping aspect, the fact that cognition by nature determines its object, is just this fitness for awareness of itself. That’s why self-awareness has been called a means of knowledge.
\bookmark[dest=en3-367,level=2]{367\unichar{8211}377   How an object imparts its form}%
\EnSection{3-367}{How an object imparts its form}%
\ENum{3-367}{367}{1}For every cognition that arises from objects takes the form of its object in some way, even though other things are causes too,
\ENum{3-368}{368}{0}just as food, time, and the like all contribute to a child’s birth, yet the child takes the form of one of its parents and of nothing else.
\ENum{3-369}{369}{1}The object is on a par with the other causes of cognition, but what makes it the object is that it imparts its form. Without that, it wouldn’t count as the object.
\NewPara%
\ENum{3-370}{370}{1}When the object is present, one might still suspect that the mind lacks the object’s form. But when we grasp a past object, both the mind’s having two forms and its self-awareness are established.
\ENum{3-371}{371}{1}Since the cognition presents distinct appearances of blue and so on, a universal lacking those features can’t be its object. If impermanent, it wouldn’t be a universal. If permanent, how could it produce the cognition?
\ENum{3-372}{372}{1}We’ve already ruled out names and the like as objects. Cognitions of present objects don’t arise at will like this. When a thought follows our wishes alone, we can’t establish that an object has the power to produce it.
\ENum{3-373}{373}{0}A cognition of this kind is memory, and memory comes from experience. If the experience lacked the object’s form, how could memory have it now?
\ENum{3-374}{374}{1}Memory can’t come directly from the object, since the object is gone by then. If it did, experience too would have that form. Besides, the form in memory doesn’t belong to the object, since it differs from the vivid form in experience.
\NewPara%
\ENum{3-375}{375}{1}If the thing appearing in that form were separate from cognition, someone else would come to know it in the same way. And if it were permanently tied to you alone, no one else could know it even if you told them.
\ENum{3-376}{376}{1}If each had a separate object, the minds of speaker and hearer couldn’t meet in taking their object to be one and the same.
\ENum{3-377}{377}{0}“They treat the two objects as one because they’re alike.” How could the two minds grasp objects of different natures when no such difference appears to them? Their cognition of a single object would then have no object.
\bookmark[dest=en3-378,level=2]{378\unichar{8211}386   Remembering an experience}%
\EnSection{3-378}{Remembering an experience}%
\ENum{3-378}{378}{1}Now the original experience is followed by a cognition of it, a memory that takes in both aspects of the experience and adds one form of its own.
\ENum{3-379}{379}{0}Otherwise, if the experience lacked the object’s form, how could it appear with both forms in memory? In this way each cognition that takes the preceding one as its object has one more form.
\ENum{3-380}{380}{1}For a third cognition distinguishes three forms in the second. Two make up the second cognition’s object, and the third is the second cognition’s own form.
\NewPara%
\ENum{3-381}{381}{1}“When we remember a cognition, we also remember its object because the cognition is an effect of that object. By mistake we blend the two.” Then we should remember light and attention as well.
\ENum{3-382}{382}{0}In that case we’d grasp every effect along with its causes, so we could never remember a pot apart from the potter and the rest.
\ENum{3-383}{383}{1}What special feature lets us blend a cognition with its object in memory? What else but likeness? We see the same thing happen with twins and the like.
\NewPara%
\ENum{3-384}{384}{1}For if the first cognition didn’t have both forms, the second too would be confined to a single form. A third, reflecting on the second, couldn’t tell it apart from the first.
\ENum{3-385}{385}{1}So the second cognition, bound up with the object’s form, takes as its object the first cognition appearing before it as blue or the like.
\ENum{3-386}{386}{1}Otherwise memory could link only the first cognition to the object, since that cognition arose from it. It couldn’t link the later ones to the original object, for we see no such causal relation.
\bookmark[dest=en3-387,level=2]{387\unichar{8211}391   The object and its cognition together}%
\EnSection{3-387}{The object and its cognition together}%
\ENum{3-387}{387}{1}We’re invariably aware of an object and its cognition at the same time. How, then, can the object be established as different from that cognition?
\ENum{3-388}{388}{1}A mistaken cognition could still show us a difference, just as we can see two moons where there’s only one. With two different things, blue and yellow, there’s no fixed rule that we must be aware of them together.
\ENum{3-389}{389}{1}We never find an object given in experience without awareness of it, or awareness without the appearance of an object. The two, then, aren’t separate.
\ENum{3-390}{390}{1}So there’s no escaping the conclusion that the object as it appears at the time of cognition is inseparable from that cognition. “But we could infer a further cause
\ENum{3-391}{391}{1}from the absence of sense cognitions even when the other causes are present.” We could, if the immediately preceding cognition didn’t explain what determines their arising.
\bookmark[dest=en3-392,level=2]{392\unichar{8211}397   What smoke tells us about fire}%
\EnSection{3-392}{What smoke tells us about fire}%
\ENum{3-392}{392}{1}A seed produces a sprout. Smoke makes the presence of fire known. What if even these relations of producing and making known, which rest on external things,
\ENum{3-393}{393}{1}were conceived on the basis of cognitions that present those very forms and follow one another in that fixed order? What conflict would there be in that?
\NewPara%
\ENum{3-394}{394}{1}“Then fire wouldn’t produce smoke, so this would no longer be an inference from effect to cause. Or if the cognition of smoke is the cause, how could we know its effect for certain?”
\ENum{3-395}{395}{1}Even on that account, the cognition in which smoke appears would lead us only to a cognition in which fire appears, once the latent trace for it is fully awake. It would not lead us to fire itself.
\ENum{3-396}{396}{1}Only a stream of mind carrying a latent trace capable of producing that appearance of fire brings forth a cognition in which smoke appears. That is why we say smoke comes from fire.
\NewPara%
\ENum{3-397}{397}{1}This is indeed a doctrine of the wise. But the two forms of cognition are explained on the assumption of an external object. They’re established by the fact that we’re invariably aware of the object and its cognition together.
\bookmark[dest=en3-398,level=2]{398\unichar{8211}406   Changes in appearance}%
\EnSection{3-398}{Changes in appearance}%
\ENum{3-398}{398}{1}We find that cognition of one and the same object varies in appearance with the condition of the sense. It may be sharp, dim, hazy, and so on.
\ENum{3-399}{399}{1}If a cognition didn’t derive its appearance of the object from the object, every cognition of that object would have the same form, since the object’s form stays the same.
\ENum{3-400}{400}{1}But a cognition that arises in dependence on an object and reproduces its form could still vary in some respect owing to another cause.
\ENum{3-401}{401}{1}A son, for instance, owes his birth to his father and resembles him, yet something else may make him differ from his father in some respect.
\NewPara%
\ENum{3-402}{402}{1}Around a lamp or the like, people with weak eyes see a halo gleaming blue and red, shaped like the eye on a peacock’s tail.
\ENum{3-403}{403}{1}If that halo really were there on the lamp, what grudge would it have against someone with clear eyes? And if the person who sees it sees something real, how is his sight impaired?
\ENum{3-404}{404}{1}Clearly the eye disease timira has cleared his sight, since he sees what lies beyond the senses! How is it, then, that this same eye can’t see clearly what others can see?
\NewPara%
\ENum{3-405}{405}{1}Besides light, the sense, and attention, we know of only one thing capable of producing this cognition, the lamp. So the halo is no cause of it. How could something that isn’t a cause be its object?
\ENum{3-406}{406}{1}If the halo alone caused the cognition, why would the halo depend on the lamp? Nor can the two together be the cause, since the lamp alone suffices for the cognition to arise.
\bookmark[dest=en3-407,level=2]{407\unichar{8211}415   Near and far}%
\EnSection{3-407}{Near and far}%
\ENum{3-407}{407}{1}Nor could the object itself be clear or unclear simply because it was near or far away. “The difference lies in the light.” Then, depending on whether the light is blocked or not,
\ENum{3-408}{408}{1}either no one would see the thing or everyone would see it alike. If you say the difference comes from some fine part of it being invisible in dim light,
\ENum{3-409}{409}{1}how could an external object that’s one have a part we can see and a part we can’t? And if it’s many, divided atom by atom, how could there be atoms we can see and atoms we can’t?
\NewPara%
\ENum{3-410}{410}{1}“Cognition varies with the strength of the light.” Why should an unchanged thing appear different when it’s something else that has changed?
\ENum{3-411}{411}{1}And what makes the light itself dim? “Something screens it.” Why isn’t it screened here, close by? “Because the screen is thin here.” So is the light. Farther away neither is thin.
\ENum{3-412}{412}{1}And very close to the eye the light should be quite clear, so the object should appear exceptionally vivid. If you say that here too an unseen force gives rise to a different form,
\ENum{3-413}{413}{1}the light would then be blocked because the forms screen each other. Everyone would see just one and the same form. If nothing were screened, one person would see at once
\ENum{3-414}{414}{1}both the clear form and the unclear one. If you say the unseen force screens one of them, why would it do something that brings neither benefit nor harm?
\ENum{3-415}{415}{1}So awareness, arising in dependence on an object, takes on different appearances according to its causes. The rest is poor reasoning by poor minds.
\bookmark[dest=en3-416,level=2]{416\unichar{8211}421   A cause already gone}%
\EnSection{3-416}{A cause already gone}%
\ENum{3-416}{416}{1}Momentary things such as cognitions, sounds, and lamps come first, since they produce perception or the other kind of cognition. By the time that cognition arises, they’ve perished.
\ENum{3-417}{417}{1}How could the cognition make them manifest when they no longer exist? If it could make something else manifest that arises alongside it but does nothing to help produce it, it could make anything manifest. If you say it’s restricted to what shares its cause,
\ENum{3-418}{418}{1}that proposal won’t work for cognition either. But a cognition produced by an object may be said to make it manifest even when it’s gone, because the cognition has the object’s appearance.
\ENum{3-419}{419}{1}A different object arising at the same time as the cognition doesn’t give the cognition its own form, since it does nothing to help produce it. How could the object be made manifest without giving the cognition its own form?
\NewPara%
\ENum{3-420}{420}{1}If an object such as a diamond or a stone were lasting, it would depend on nothing else and so would produce cognitions of itself in everyone in the world all at once.
\ENum{3-421}{421}{1}If those cognitions arise one after another because other causes help the object, they show that it differs from moment to moment. So the same fault applies here too.
\bookmark[dest=en3-422,level=2]{422\unichar{8211}434   What memory establishes}%
\EnSection{3-422}{What memory establishes}%
\ENum{3-422}{422}{1}No one disputes that awareness has the nature of experience. What remains to be established is that it has the form of its object. Memory establishes that too.
\ENum{3-423}{423}{1}If we didn’t experience this awareness as different from case to case, if its own objects didn’t distinguish one awareness from another, memory couldn’t tell us “This one was like that” or “This one certainly wasn’t.”
\ENum{3-424}{424}{1}No difference in mere experiencing lets us tell the cognitions apart. And when the difference is unclear, memory can’t distinguish them either, as with twins and the like.
\NewPara%
\ENum{3-425}{425}{1}Proving that cognition has two forms has already gone a long way toward establishing self-awareness. For we find that as soon as the cognition arises we’re aware of the appearance that is its very form.
\ENum{3-426}{426}{1}Once a cognition has ceased, how could another cognition that lacks its form experience it? On your account the second cognition doesn’t know its own form either. That wipes out all experience.
\ENum{3-427}{427}{1}Moreover, the cognition that bears an object’s appearance seems to face outward. A cognition that grasps a cognition always faces inward, toward itself.
\NewPara%
\ENum{3-428}{428}{1}It also follows that a cognition wouldn’t know the very object whose appearance it bears. “But what awareness could there be other than having the object’s form?”
\ENum{3-429}{429}{1}If so, all things that resemble one another would be aware of one another. “It’s a cognition resembling the object that knows it.” Then likeness alone no longer accounts for awareness.
\ENum{3-430}{430}{0}The cognition has that experience by its very nature. Likeness doesn’t cause it. But likeness could explain how, in everyday life, we distinguish the act of experiencing from its object.
\ENum{3-431}{431}{1}We call blue and the like “experienced” because we mistakenly superimpose on them our awareness of a form that belongs to the very nature of cognition. It isn’t because we experience something distinct from cognition.
\NewPara%
\ENum{3-432}{432}{1}If cognition has the form of blue and the like, what means of knowledge establishes an external object? If cognition lacks the form of blue and the like, how can it be the experience of that object?
\ENum{3-433}{433}{0}If a cognition’s being awareness doesn’t depend on likeness, it’s established by the cognition’s own nature. What, then, does the object contribute?
\ENum{3-434}{434}{1}For if cognition resembled its object in every respect, it would cease to be cognition. If resemblance in any one respect sufficed, every cognition would be awareness of everything.
\bookmark[dest=en3-435,level=2]{435\unichar{8211}447   Experiencing an experience}%
\EnSection{3-435}{Experiencing an experience}%
\ENum{3-435}{435}{1}A cognition counts as an experience of blue and the like because it has their form. By the same reasoning, a later cognition should be an experience of the earlier one because it has the form of experience.
\ENum{3-436}{436}{1}“There’s no fault here. Unlike the case of an object, we don’t judge that an experience was experienced.” Even with an object we don’t always make that judgment.
\ENum{3-437}{437}{1}And why should we lack that judgment about an experience when the grounds for it are present? Again, when people see white or the like, what appears to them
\ENum{3-438}{438}{1}is a clear awareness in which white or the like becomes manifest. Is that awareness different in nature from the manifestation of white, or is it that very manifestation?
\NewPara%
\ENum{3-439}{439}{0}If it’s different, how can white be manifest when its manifestation doesn’t itself shine forth? Cognition is the manifestation. If that isn’t manifest, the whole world remains unmanifest,
\ENum{3-440}{440}{1}since we’d still face a difficulty even if one manifestation were made manifest by another. And how can you qualify a thing as “seen” if you don’t know its relation to the act of seeing?
\ENum{3-441}{441}{1}For on that view, when we know either the object or our cognition of it, we don’t see the other. We could judge “I’ve seen it” only if we saw the two in relation to each other.
\NewPara%
\ENum{3-442}{442}{1}“A thing is called ‘seen’ when another thought sees an act of seeing that resembles the thing.” Once you grant that resemblance, you’ve established that the act of seeing is aware of itself.
\ENum{3-443}{443}{1}But if cognition doesn’t know its own form, how could it be aware of anything else’s form? We’ve already explained why we speak of awareness on the strength of likeness.
\ENum{3-444}{444}{0}You can see a likeness only between two things you’ve seen. Yet you haven’t seen the object beforehand. How can you judge that it resembles the act of seeing it?
\ENum{3-445}{445}{1}Anyone who won’t even admit likeness can see neither object nor cognition. Then that’s the end of all talk of “object” and “cognition” and of both being known.
\NewPara%
\ENum{3-446}{446}{1}But if that awareness is the cognition’s own form, the cognition shines of itself. For if it didn’t shine, the object would remain in the dark.
\ENum{3-447}{447}{1}We’ve shown that if cognition doesn’t know itself, we see no object at all. That also answers those who say cognition can’t be perceived directly.
\bookmark[dest=en3-448,level=2]{448\unichar{8211}459   Another person\unichar{8217}s pleasure and pain}%
\EnSection{3-448}{Another person’s pleasure and pain}%
\ENum{3-448}{448}{1}Pleasure, pain, longing, and the rest vary in how they arise, depending on differences in their bases, their objects, and past practice. They’re themselves cognitions
\ENum{3-449}{449}{1}that we perceive directly. We find nothing apart from them that could be our cognition of them. If awareness of such a feeling came through another cognition, someone else too would feel it.
\NewPara%
\ENum{3-450}{450}{1}“Only a cognition that arises from the feeling or bears its appearance knows it.” But someone else’s cognition must have both features if it takes the feeling as its object.
\ENum{3-451}{451}{1}If that person’s cognition neither arises from the feeling nor bears its appearance, it turns out to have no object. And unless you grasp that particular feeling, the universal
\ENum{3-452}{452}{0}escapes you too, as we’ve already said. Nor is the universal anything real. So the appearance of the object is no different from the cognition itself. It follows that
\ENum{3-453}{453}{1}cognition is directly perceptible and aware of itself. “But someone else grasps the feeling without perceiving it.” Why should two cognitions differ in this respect when they have the same object?
\ENum{3-454}{454}{1}If you say an unseen force, a connection with the same thing, or the like confines this awareness to one person, no one else could grasp the feeling at all. And we’ve already ruled out a difference in awareness.
\NewPara%
\ENum{3-455}{455}{1}Some hold that yogins know another person’s pleasure, pain, and the rest by perception. On that view the yogins would share that person’s experience. They too would suffer just as that person does.
\ENum{3-456}{456}{0}“The yogins’ senses don’t come into contact with the object, so the pain that comes from that contact doesn’t arise in them.” But surely the mere arising of pain
\ENum{3-457}{457}{1}isn’t what it means to feel pain. To feel pain is for a cognition of pain to arise. After all, pain can’t hurt us or pleasure comfort us unless we’re aware of them.
\ENum{3-458}{458}{1}If what hurts is pain itself appearing in its own form, and a cognition that takes pain as its object doesn’t hurt, that consequence doesn’t follow.
\ENum{3-459}{459}{1}So in every cognition there’s a difference between having an object and being aware. Having an object consists in resembling the thing. Awareness is the cognition’s own nature, clear of itself.
\bookmark[dest=en3-460,level=2]{460\unichar{8211}477   Inferring cognition from a sign}%
\EnSection{3-460}{Inferring cognition from a sign}%
\ENum{3-460}{460}{1}Again, if we couldn’t perceive cognition, we’d have to know it by a sign. That sign could be the sense faculty, the object, a cognition, or an earlier act of attention.
\ENum{3-461}{461}{1}Nothing else in this whole set of causes and effects is connected with the cognition, since we see nothing else capable of indicating it. The sense faculty won’t do as a sign. It can be present without the cognition.
\ENum{3-462}{462}{1}The same goes for the object. Cognition and attention are themselves cognitions, so neither has yet been established. What hasn’t been established can’t serve as a sign. If you take the manifestation of the object
\ENum{3-463}{463}{1}as the sign, isn’t that manifestation the very cognition in question? This also rules out taking the manifest object as the sign, for how can we be sure the object is manifest unless we experience the manifestation?
\NewPara%
\ENum{3-464}{464}{0}“But manifestation is some distinctive feature of the object itself.” An object that neither arises nor passes away can’t have any such feature.
\ENum{3-465}{465}{1}Or if you admit such a distinctive feature, it follows that with each cognition the object perishes from one moment to the next. Would the feature serve as a sign when known or when unknown? If it’s a sign when known,
\ENum{3-466}{466}{1}how could we judge “This is known” without first identifying the cognition? And if we haven’t even established that the thing is known, how could it make anything known to us?
\NewPara%
\ENum{3-467}{467}{1}For if we haven’t seen the act of seeing, we never see that another observer has seen the thing. Yet that feature would be there even when someone else saw it. That would let us infer our own cognition even from someone else’s seeing.
\ENum{3-468}{468}{1}So we can’t infer a cognition from a property of the object alone, independently of any property of our own. Yet what property of our own, apart from our own cognition,
\ENum{3-469}{469}{1}could we perceive directly and use as a reason to infer that cognition? If this property arises from the same cause as the cognition, how can the two differ? If it arises from another cause, it could occur without the cognition.
\NewPara%
\ENum{3-470}{470}{1}Set aside the five objects such as visible form, the sense faculties, and apprehension itself. We apprehend no other effect of that cognition.
\ENum{3-471}{471}{1}Of these, two are beyond the reach of the senses. Among the five objects we don’t see a single one that arises from seeing form and couldn’t arise otherwise.
\NewPara%
\ENum{3-472}{472}{1}How extraordinary to call something a sign when you don’t even know whether it can occur without the cognition! Even granting such a sign, if we’d never seen the cognition together with it,
\ENum{3-473}{473}{1}how could we know the cognition from the sign? A sign can’t bring to light what we’ve never seen. If you say we’ve already established the cognition by that very sign,
\ENum{3-474}{474}{1}then that earlier inference would itself need proof from another example, and so on without end. Thus cognition establishes the object. The object can in no way establish cognition,
\ENum{3-475}{475}{1}since the object itself remains unestablished until we establish the cognition. And it’s by observing our own directly perceptible cognition and the movements, speech, and so on that follow from it
\ENum{3-476}{476}{1}that we infer another person’s mind. Without seeing the connection in ourselves, we couldn’t do that either. And how could we infer a mental cognition when no object is established as a sign of it?
\NewPara%
\ENum{3-477}{477}{1}Or how, on your view, could one cognition light up another? If both are alike in that neither shines by nature, how can one make the other manifest?
\bookmark[dest=en3-478,level=2]{478\unichar{8211}483   Two lamps and a pot}%
\EnSection{3-478}{Two lamps and a pot}%
\ENum{3-478}{478}{1}“How, then, does an object become manifest?” Its form passes into the light of cognition. And that light, bearing the object’s form, shines of itself.
\ENum{3-479}{479}{1}If you admit that one cognition’s form passes into another in this way, you’ve established that the second cognition is self-aware. Otherwise even the object has the same property as the cognition.
\ENum{3-480}{480}{1}So on our view cognition is light by nature and shines of itself. Something else shines by becoming light as its form passes into cognition.
\ENum{3-481}{481}{1}Even when two cognitions resemble each other, we don’t hold that one lights up the other, since the other shines of itself. An object shines in the form of the cognition.
\ENum{3-482}{482}{1}The first case is like two lamps. The second is like a lamp and a pot. That’s the basis for our everyday way of speaking of what’s made manifest and what makes it manifest.
\ENum{3-483}{483}{1}The object and the sense faculty alone don’t let us judge “I’ve seen it.” So we must grant that we also see what gives rise to that judgment, something distinct from both.
\bookmark[dest=en3-484,level=2]{484\unichar{8211}493   Hearing a long vowel}%
\EnSection{3-484}{Hearing a long vowel}%
\ENum{3-484}{484}{1}Memory too establishes self-awareness. If we knew a cognition by another cognition, we couldn’t grasp a long vowel or the like, since a cognition doesn’t last through several measures of sound.
\ENum{3-485}{485}{1}If a single cognition lasted, all those measures would appear in it at once, without sequence. The speech sound would then have no sequence and wouldn’t be long. And how could the successive
\ENum{3-486}{486}{1}parts of a speech sound, which never overlap, help produce a cognition with no sequence? If each earlier part lasted until the last, the sound would grow louder from the first part on.
\ENum{3-487}{487}{1}And if we grasped them all at once at the end, we’d have no cognition of a sequence. Nor could the cognition itself last beyond the moment when it grasped one part, since its object wouldn’t last beyond that moment.
\ENum{3-488}{488}{1}If the cognition lasted on its own, nothing would be different later, so it wouldn’t perish then either. The same fault arises if speech sounds come into being all at once, without sequence, and persist.
\ENum{3-489}{489}{1}And since a single effort would produce the sounds, each further effort would be pointless. The same fault follows even if the sounds are only made manifest.
\NewPara%
\ENum{3-490}{490}{1}“When several cognitions grasp the sound, it’s the last cognition we experience.” But that one doesn’t grasp the long vowel. So we couldn’t remember having a cognition of a long vowel.
\ENum{3-491}{491}{1}And if we were aware of those cognitions one by one, our hearing of the sound wouldn’t seem continuous. We’ve already ruled out piecing them together.
\ENum{3-492}{492}{1}If we heard a sound with breaks in it and still mistook it for a continuous sound, we’d make the same mistake when someone pronounced two short vowels.
\ENum{3-493}{493}{0}And if our perception through a sense faculty is interrupted, the same faculty can’t superimpose continuity on it. Otherwise all sense cognitions would be false.
\bookmark[dest=en3-494,level=2]{494\unichar{8211}501   A blink of the eye}%
\EnSection{3-494}{A blink of the eye}%
\ENum{3-494}{494}{1}For even the shortest speech sound lasts as long as a blink of the eye. That span comes to an end only as the eyelid passes many atoms in succession.
\ENum{3-495}{495}{1}The shortest time, the time it takes to pass a single atom, is held to be a moment. Since each cognition lasts only a moment, it takes a succession of cognitions to grasp speech sounds.
\ENum{3-496}{496}{1}It follows that with speech sounds, visible form, and the rest, every cognition that appeared continuous despite interruptions by another cognition would misrepresent its object.
\NewPara%
\ENum{3-497}{497}{1}Except in an error of the senses, what joins things together as one is memory. It’s conceptual and goes wrong because it misses the difference between them.
\ENum{3-498}{498}{1}How could that thought give us such a vivid appearance, bound up as it is with speech? We’ve already shown that words can’t be joined to what the senses grasp.
\NewPara%
\ENum{3-499}{499}{1}“Even if our senses present an object to us only at intervals, conception joins those impressions together.” But the object and our awareness of it both appear continuous,
\ENum{3-500}{500}{1}and no sound reasoning refutes that appearance. On what grounds do you say there’s a break? “Because a cognition’s capacity is limited.” What reason do you have to assume that limit?
\ENum{3-501}{501}{1}“Because we never see two cognitions arise at once.” That’s the very point we’re examining. The limit might apply to their capacity to produce a cognition of the same kind.
\bookmark[dest=en3-502,level=2]{502\unichar{8211}509   Recognizing the same thing}%
\EnSection{3-502}{Recognizing the same thing}%
\ENum{3-502}{502}{1}For we can see clearly that conceptual thoughts occur one after another. This also answers anyone who takes recognition, the conception that an object before us is the very one we saw before,
\ENum{3-503}{503}{1}to be a perception with a vivid appearance. For even in the case of hair, a ball, a lamp, and the like, the appearance is vivid
\ENum{3-504}{504}{0}even though we know the things are different. How could a cognition that takes them to be the same be perception? So recognition can’t make us certain that a speech sound or the like is one and the same.
\ENum{3-505}{505}{1}We couldn’t think “This is that very thing” without remembering what we experienced before and superimposing its property on what’s before us now. How could either happen in a cognition born of a sense faculty?
\NewPara%
\ENum{3-506}{506}{1}Nor could two distinct acts of awareness, one of the object and one of its cognition, arise at once, since we don’t discern two separate appearances, one of the object and one of the cognition.
\ENum{3-507}{507}{1}For we don’t see both a cognition bearing the object’s appearance and a bare external object. And if a thought with a single form grasped both, there would be no difference between them.
\ENum{3-508}{508}{1}If in awareness we didn’t discern a clear difference between the object and the cognition of it, how could we remember the two separately afterward?
\ENum{3-509}{509}{0}Even if we experienced the object and the mind grasping it one after the other, it would be hard to escape the same objection. There would still be two appearances.
\bookmark[dest=en3-P2,level=2]{P2   Praj\unichar{241}\unichar{257}karagupta on the two appearances}%
\EnSection{3-P2}{Prajñākaragupta on the two appearances}%
\ENum{3-P2}{P2}{1}First there would be awareness of the object, then awareness of the cognition in which the object appears. For bare awareness couldn’t be awareness of an object.
\bookmark[dest=en3-510,level=2]{510\unichar{8211}517   One appearance of blue}%
\EnSection{3-510}{One appearance of blue}%
\ENum{3-510}{510}{1}For we observe one form, such as blue, and one awareness. We don’t observe a further awareness of the awareness in which blue appears.
\NewPara%
\ENum{3-511}{511}{1}Suppose we experience a cognition by means of a second cognition. We find that we remember the second one too. What makes us aware of it? If it too requires yet another cognition, what produces this
\ENum{3-512}{512}{0}unbroken chain of cognitions, each aware of the one before it? If you say each link is produced by the preceding cognition itself, we could never move on to another object.
\ENum{3-513}{513}{1}How could the next cognition grasp something else without grasping the cognition that produced it, right at hand and meeting the conditions for being grasped?
\NewPara%
\ENum{3-514}{514}{1}And if that inner factor is bound by its nature to produce a cognition of itself, what outer factor could possibly hinder it?
\ENum{3-515}{515}{1}For even an external object close at hand can’t hinder it. Otherwise no one would experience a cognition whenever an object was present.
\ENum{3-516}{516}{1}And there’s never a time when no object is present. That wipes out the root of our memory of a cognition and wipes out the memory too. What a brilliant doctrine!
\ENum{3-517}{517}{1}And when we think of something past or the like, the object of that thought isn’t present. With nothing to make us turn to such an object, we couldn’t think about it at all.
\bookmark[dest=en3-518,level=2]{518\unichar{8211}525   Turning to another object}%
\EnSection{3-518}{Turning to another object}%
\ENum{3-518}{518}{0}You may say we move on to another object as a cognition’s power to produce a further cognition of itself gradually wears out. But where could the cognition of that new object come from
\ENum{3-519}{519}{1}once the earlier cognition’s power was spent? For no cognition arises without an earlier one. When absorption elsewhere leaves the mind unable to produce a cognition of the object in question, we see no such cognition arise.
\ENum{3-520}{520}{1}Even if cognitions of different kinds can arise at once, a single stronger thought can impair the storehouse consciousness so that no cognition of another object arises from it.
\ENum{3-521}{521}{1}Otherwise a new state of mind wouldn’t depend on an even balance of attention in the preceding one. That mental cognitions arise one after another also proves this dependence.
\NewPara%
\ENum{3-522}{522}{1}“A second cognition doesn’t arise because there’s only one mind, and while it’s attached to one sense faculty it can’t go to another.” That won’t do. Cognitions sometimes arise together.
\ENum{3-523}{523}{1}And when nothing draws the mind more one way than another, we’d never come to know another object, since all are on an equal footing. Cognitions arising solely from contact between self and mind would all arise at once.
\ENum{3-524}{524}{1}“Only one action can come from one thing.” Then how can so many people see a single lamp? Nor could the mind produce the cognitions one after another, since it would be no different later on.
\ENum{3-525}{525}{1}That answers the same proposal about the body and the person. If you say a trace restricts cognitions to arising in succession, what gives rise to that trace later on? “The preceding cognition.” So be it. That’s just what we accept.
\bookmark[dest=en3-526,level=2]{526\unichar{8211}532   What makes something an object of cognition}%
\EnSection{3-526}{What makes something an object of cognition}%
\ENum{3-526}{526}{1}For something to be grasped by a cognition is just for it to produce that cognition. Producing the cognition is the mark of what it grasps. When light produces a cognition, the light itself is surely grasped. And a cognition has no parts, so it can’t be too fine to grasp or elude us in similar ways.
\ENum{3-527}{527}{1}“The capacity to be grasped might be lost while the other capacity, to produce a cognition, remains.” But in what bears the mark of being grasped, producing the cognition is surely no different from being grasped by it.
\ENum{3-528}{528}{1}For visible form and the like can’t directly help a cognition in any other way. What besides that mark of being grasped could determine that the cognition grasps this particular thing?
\ENum{3-529}{529}{1}A cognition too has that mark, so it too counts as something grasped. Two things mark a state of mind as grasped. It serves as the material cause of the cognition that grasps it, and it is itself awareness.
\NewPara%
\ENum{3-530}{530}{1}We’ve been asking what makes visible form and the like, and the mind itself, objects of cognition. This inquiry applies to someone whose cognition is still impure. How yogins come to know is beyond the reach of thought.
\ENum{3-531}{531}{1}In the first case, a visible form or the like might cease to be grasped if it became too fine, for instance. But in the case of cognition, what’s there now that wasn’t there before?
\ENum{3-532}{532}{1}So if one cognition of ours is grasped by another, what makes the first a thing grasped is precisely that it’s the immediate cause of the second. We could never move on to another object.
\bookmark[dest=en3-533,level=2]{533\unichar{8211}539   One cause and many effects}%
\EnSection{3-533}{One cause and many effects}%
\ENum{3-533}{533}{1}As we’ve said, a thing by its very nature produces one effect or many, even without one or many capacities separate from it. “But many effects can’t come from a single cause.”
\ENum{3-534}{534}{1}Even a single effect can’t come from one cause alone. Every effect arises from a full set of causes. One thing can belong to two such sets. That’s why we say it produces many effects.
\NewPara%
\ENum{3-535}{535}{1}“Suppose a later cognition grasps both the object now present and the earlier cognition.” Then when we think something over, for instance, the earlier and later objects would both appear in a single cognition,
\ENum{3-536}{536}{1}so two speech sounds we hear in sequence would always appear together. And each would appear twice, since both the sound itself and the cognition of it would appear.
\NewPara%
\ENum{3-537}{537}{1}If we moved on to another object without experiencing the last cognition, we’d experience nothing at all, any more than we can have someone else’s experience.
\ENum{3-538}{538}{1}“We perceive what we experience ourselves. We don’t perceive what others experience.” How have you established that experience of our own so as to be able to say this?
\ENum{3-539}{539}{1}If you hold that a thing is manifest, you may leave the cause of its manifestation unestablished. You can’t leave the manifestation itself unestablished. If a thing could be manifest even then, this whole world would be manifest.

\bookmark[dest=parten4,level=1]{IV   Inference for others}%
\PageHead{parten4}{Chapter IV}{Inference for others}
\renewcommand{\RightName}{Inference for others}
\noindent\Small{Earlier readings\quad \Go{refTi00}{Tillemans} and \Go{refK92}{Katsura}\quad\Go{earlier4}{Guide}\quad\Go{earlier}{Pramāṇa}}\par\vskip 6pt
\bookmark[dest=en4-1,level=2]{1\unichar{8211}8   Whose reason counts as proof}%
\EnSection{4-1}{Whose reason counts as proof}%
\ENum{4-1}{1}{1}Some say, “Since it is the other party we have to convince, what they have seen can serve as proof even if we haven’t seen it ourselves.” To rule that out, the Master speaks of “what one has seen oneself.”
\ENum{4-2}{2}{1}Where inference applies, we do not accept words as a means of knowledge, since we accept what they say only after testing it. If words alone settled the matter, what would be left to infer?
\NewPara%
\ENum{4-3}{3}{1}If you offer a proof to refute the other party’s scripture, that scripture can no longer count as a means of knowledge. So nothing it was supposed to establish stands established.
\ENum{4-4}{4}{0}“But the reason is established for someone who accepts that scripture.” Which scripture belongs to whom? How can it stand when a means of knowledge refutes it?
\ENum{4-5}{5}{0}And how could that very scripture lead someone to accept the opposite of what it teaches? If someone accepts the other view, the scripture they must then give up is no means of knowledge.
\NewPara%
\ENum{4-6}{6}{1}Why not give the proof that convinced you? And why shouldn’t the reasoning that led you to accept a scripture lead the other person to accept it too?
\ENum{4-7}{7}{1}The proofs that first led you, while still an ordinary person, to take up the practice and gain direct perception will suffice to show the other person what that practice can do.
\ENum{4-8}{8}{1}Where the connection between two things is so remote that we cannot grasp it even in broad outline, there is no question of examining which is the means and which the end.
\bookmark[dest=en4-9,level=2]{9\unichar{8211}14   What a sign can prove}%
\EnSection{4-9}{What a sign can prove}%
\ENum{4-9}{9}{1}If people could decide at will what counts as a reason and what does not, the distinction between a reason and what only looks like one would vanish. Wishes need not follow the facts.
\ENum{4-10}{10}{1}Something real can prove a point if we know of it. Merely thinking of something unreal proves nothing. Even if the point is true, arriving at it without a real sign to go by is like arriving at something unreal.
\ENum{4-11}{11}{0}Only three things can serve as a sign tied to what is to be proved. They are a thing’s nature, an effect, and failing to see what can be seen. If the sign is established in fact, why isn’t it established for you too?
\NewPara%
\ENum{4-12}{12}{1}Nor could the other party reasonably infer the point from anything else. We use the other party’s own assumptions to draw an unwanted consequence. Given the connection between the reason and the consequence, if the consequence fails, they must give up the reason.
\ENum{4-13}{13}{1}The Master says “a real thing” to make it clear that what owes its nature to words or conception alone is no sign. For we establish one real thing from another.
\ENum{4-14}{14}{1}Conception and scripture follow their maker’s wishes alone, and real things may be otherwise. So reasons drawn from conception or scripture can lead us astray.
\bookmark[dest=en4-15,level=2]{15\unichar{8211}27   Stating the thesis}%
\EnSection{4-15}{Stating the thesis}%
\ENum{4-15}{15}{0}Since we come to know one real thing from another, neither stating the thesis nor stating the reason can directly make the point known. So neither statement is a proof in its own right.
\ENum{4-16}{16}{0}Stating the thesis, then, gives us a means of knowing what the speaker intends. Since it leaves us in doubt about the point at issue, it provides no direct proof.
\ENum{4-17}{17}{0}It cannot prove the point even indirectly, since it states only what is to be proved. Stating the reason cannot prove the point by itself either, but it does point to something that can.
\NewPara%
\ENum{4-18}{18}{0}In saying that the statement of the thesis concerns what the reason aims to prove, the Master indicated that the statement cannot prove it. “But doesn’t it too help prove the point by prompting someone to state the reason?”
\ENum{4-19}{19}{1}Then the questioner’s doubt and the desire to know that springs from it would count as proof too, since they prompt the discussion. Even accepting the opposite could do as much. There would be no end to what counted as part of a proof.
\ENum{4-20}{20}{1}But the power to prove the point lies in the three features of the sign alone. Only a statement of those features can call that power to mind.
\NewPara%
\ENum{4-21}{21}{1}“But unless we say what is to be proved, the reason cannot come into play. So the statement of the thesis helps establish the point just by identifying it.”
\ENum{4-22}{22}{1}Even without stating the thesis, we would understand by implication that sound perishes, whether we gave the pervasion first or simply said, “Sound is made. Everything of that kind is impermanent.”
\ENum{4-23}{23}{1}Leaving the thesis unstated is no obstacle to proving the point. That is why a proof is called incomplete only if it fails to state one or another of the three features of the reason.
\NewPara%
\ENum{4-24}{24}{1}Or suppose the Master defines the thesis as a statement of what is to be proved. He is open to no objection on that score. What only looks like a reason is offered as proof, so the definition cannot extend to it.
\ENum{4-25}{25}{1}Even an unqualified expression leaves room for doubt only among things of the same kind. Otherwise every statement of something to be accomplished would count as a thesis.
\ENum{4-26}{26}{1}“But the other side is equally free of fault, since proof consists in stating what is already established.” How then can stating what still needs proof be part of a proof?
\ENum{4-27}{27}{1}What a pointless farce, raising and answering objections that begin with “because it has a counterfeit”! We have already indicated why this is no way to argue.
\bookmark[dest=en4-28,level=2]{28\unichar{8211}33   Four marks of a thesis}%
\EnSection{4-28}{Four marks of a thesis}%
\ENum{4-28}{28}{1}Even though we can gather by implication what a statement of the thesis would tell us, the Master defines it to avoid confusion. He gives four marks of what is to be proved in the expressions “in its own form,” the particle “only,” “intended,” and “oneself.”
\ENum{4-29}{29}{1}These pick out, in turn, what is unestablished, what is not offered as proof, what is implied, and what the debater himself accepts. Even an unstated point counts as something to be proved if his intention extends to it, as when something serves the purpose of a self.
\ENum{4-30}{30}{1}Even though “intended” already excludes whatever others alone intend, the Master says in his commentary that “oneself” removes a possible doubt. That is just why he put it there.
\NewPara%
\ENum{4-31}{31}{1}What counts as needing proof is the particular qualification of the property or the subject that this intention singles out. Even when the intention goes unstated, we can gather it from the context.
\ENum{4-32}{32}{1}One fault, then, is the lack of co-presence in the example. As has been said, “If ‘another’ means a self, that is not established in the example.” And where there is co-presence, the reason defeats the very point intended.
\ENum{4-33}{33}{1}If we are not trying to prove the very point in dispute that led us to offer a proof, what are we trying to prove? Otherwise we either establish something we do not want or offer a proof that serves no purpose.
\bookmark[dest=en4-34,level=2]{34\unichar{8211}41   Having a second}%
\EnSection{4-34}{Having a second}%
\ENum{4-34}{34}{1}This also explains how arguments about “having a second” can lack co-presence or prove the opposite. “But suppose we mean to prove only that something has a second, without specifying which one.”
\ENum{4-35}{35}{1}Even that general claim fails. Unless you establish that the body is the person in question, there is no second thing. What a dull-witted notion these people have dreamed up, babbling words with nothing to refer to!
\NewPara%
\ENum{4-36}{36}{0}“But the same goes for perishing, if we distinguish the perishing of a sound from the perishing of a pot.” No. Perishing is already established in general. What we prove is that sound is subject to it.
\ENum{4-37}{37}{0}Likewise, if there were a distinct second thing, we could prove that the pot too has a second. “But impermanence qualified by sound is not co-present in the example.” No. That qualification only rules out a lack of connection.
\ENum{4-38}{38}{1}For there are two ways of ruling something out. We can rule out a lack of connection or a connection with something else. When we rule out a lack of connection, it does not follow that co-presence fails.
\ENum{4-39}{39}{0}So what we have to prove is the general property alone. Yet we are not proving something already established, and qualifying that property by the subject in this way leaves co-presence intact.
\NewPara%
\ENum{4-40}{40}{1}That answers anyone who rejects both the property qualified by the subject and the subject qualified by the property. Neither is what we set out to prove of the subject.
\ENum{4-41}{41}{1}For there is no inconsistency in speaking of refuting the combination. We do not mean to prove that the combination itself belongs to the subject. All we mean to prove of the subject here is the property.
\bookmark[dest=en4-42,level=2]{42\unichar{8211}52   Accepting a treatise}%
\EnSection{4-42}{Accepting a treatise}%
\ENum{4-42}{42}{1}A treatise may assign many properties to one subject. The Master included “oneself” to show that only the property the debater himself means to prove needs proof.
\NewPara%
\ENum{4-43}{43}{0}Suppose that simply by accepting a treatise a debater took on all its claims, so that if his reason refuted even one of them, there would be a fault in the reason or the thesis.
\ENum{4-44}{44}{1}Then in a proof that sound perishes, the reason would be contradictory because it undermines the claim that smell is a quality of earth. “No, that point is not at issue.” The same goes for the other claim about sound.
\ENum{4-45}{45}{0}“But in the case of sound the subject is at issue, and the reason refutes a teaching of the treatise about that subject.” Or you might argue that the debater means to prove that teaching, on such grounds as its being a property of the subject.
\NewPara%
\ENum{4-46}{46}{1}The circumstances that give rise to an intention also tell us what it is. To dictate to the debater, “This is what you intend,” is plainly lording it over him!
\ENum{4-47}{47}{1}If you claim to infer that intention from a sign that is not its effect, cases where the sign occurs without the intention refute you. And what harm is there to the point we set out to prove if someone refutes a claim it doesn’t depend on?
\NewPara%
\ENum{4-48}{48}{1}As we have said, inference in its own sphere does not depend on scripture. What inference establishes there is firmly established. At that point we do not look to a treatise.
\ENum{4-49}{49}{1}“Then the debater would be abandoning his position.” No. He has not taken on that further claim as something to prove here. This very inquiry is how we decide what to accept. Even a prior acceptance plays no part in it.
\NewPara%
\ENum{4-50}{50}{1}Once the treatise has passed this test in both domains, the time has come for anyone who wishes to accept it to do so. Then the treatise can serve to refute a claim.
\ENum{4-51}{51}{1}For it makes no sense to go against a treatise in examining matters established on its authority. It is when the inquiry moves into the third domain that it is reasonable to accept a treatise.
\ENum{4-52}{52}{1}Even then, we must avoid refuting what the property to be proved cannot occur without. There is no such requirement for other properties. That would lead to an infinite regress.
\bookmark[dest=en4-53,level=2]{53\unichar{8211}64   A rule for every inquiry}%
\EnSection{4-53}{A rule for every inquiry}%
\ENum{4-53}{53}{1}Who laid down the rule that we must accept a treatise in every inquiry? Now people who subscribe to no school’s doctrine cannot even infer fire from smoke!
\ENum{4-54}{54}{1}A creature comes into the world empty, with no eye yet for merits or faults. Alas, who set these fierce spirits on him to possess him, these doctrines of the schools?
\ENum{4-55}{55}{0}“A proof counts as a proof only if you can show everything the treatise teaches in the example of that one proof.” What a rule, beyond anything in this world!
\NewPara%
\ENum{4-56}{56}{0}If an unrelated property goes unproved, why should that keep us from proving the point at issue? And if we do prove it, what is wrong with the reason we gave to prove it?
\ENum{4-57}{57}{1}People infer consciousness from speech, fire from smoke, and so on, without bringing all the subject’s properties into the example.
\ENum{4-58}{58}{1}A thing that unfailingly establishes a nature or a cause does not lose its own nature when someone’s doctrine is refuted.
\ENum{4-59}{59}{0}And if the other party sees that this reason cannot occur without the very things we want to prove, how could the reason fail to make those things known to him?
\NewPara%
\ENum{4-60}{60}{1}If the reason conflicts with the treatise whether anyone states it or not, how is the debater to blame? The reason didn’t come to refute the treatise through any fault in his wording.
\ENum{4-61}{61}{1}“His fault lies in stating a reason that refutes the treatise.” If he had kept quiet, wouldn’t the reason still refute it? How is he to blame if he has done nothing unreasonable?
\ENum{4-62}{62}{1}In other cases, when he offers what only looks like a reason, he is at fault for saying something pointless. It fails to prove the very point he means to prove. Here it does prove his point, so he is blameless.
\NewPara%
\ENum{4-63}{63}{0}If there is something unsound in some treatise, you silence a man even when he makes a perfectly sound point about something else. That is the rule at a king’s court!
\ENum{4-64}{64}{1}If we put all the claims of the treatise on the same footing, we cannot give a proof at all. That would do away everywhere with the distinction between what needs proof and what proves it.
\bookmark[dest=en4-65,level=2]{65\unichar{8211}75   When two reasons point opposite ways}%
\EnSection{4-65}{When two reasons point opposite ways}%
\ENum{4-65}{65}{1}Two contradictory properties cannot belong to one subject. So let us grant that a reason leading unfailingly to the opposite conclusion refutes the claim. There is no such conflict here.
\ENum{4-66}{66}{1}“Even if neither of the two rules out the other, undermining a teaching of the treatise refutes even an unrelated claim.” Then everything would refute everything.
\ENum{4-67}{67}{1}“There is a connection, since the reason refutes a claim about that very subject.” That will not do. We must judge the merits and faults of every reason in relation to the point it is meant to prove.
\ENum{4-68}{68}{1}The connection required is one of necessity. The point to be proved must depend on the claim in question. We see no such connection here. The only fault alleged is that the treatise suffers, and it suffers just as much at the hands of another reason.
\NewPara%
\ENum{4-69}{69}{1}If accepting a treatise makes everything found in it something to be proved, then stating an unestablished example or reason would count as a thesis.
\ENum{4-70}{70}{0}“But the definition says ‘intended,’ so the example and the reason do not count as things to be proved when they are offered as proof.” If it follows by reasoning that they need proof, words alone will not change that.
\ENum{4-71}{71}{0}If what the debater has no intention of proving needs no proof, the same goes for any other property he has no intention of proving. How can a reason be contradictory for refuting something he does not have to prove?
\NewPara%
\ENum{4-72}{72}{1}The word “oneself” would be pointless too, since its meaning would fall outside the definition of a thesis. If you say it lets us choose for ourselves which treatises to adopt, who ever doubted we could?
\ENum{4-73}{73}{1}Who can stop the debater from accepting a treatise if no means of knowledge bars him from doing so? If a means of knowledge does bar him, who can get him to accept it with a word?
\ENum{4-74}{74}{1}He chose his school’s doctrine of his own free will in the first place. Why shouldn’t he be free to adopt another later, for one reason or another?
\ENum{4-75}{75}{1}The Master saw the disagreements on this point and included “oneself” to show that what the debater means to prove remains untouched, that what the treatise alone accepts need not be proved, and that the alternative leads to an infinite regress.
\bookmark[dest=en4-76,level=2]{76\unichar{8211}83   Other readings of \unichar{8220}oneself\unichar{8221}}%
\EnSection{4-76}{Other readings of “oneself”}%
\ENum{4-76}{76}{1}Someone else said, “The word ‘oneself’ directs us to take the generally accepted subject, setting aside the subject as qualified by the doctrine of a school.”
\ENum{4-77}{77}{0}The very fact that we are inquiring already shows that we take the generally accepted subject as our basis. No one debates things with qualifications dreamed up at will.
\NewPara%
\ENum{4-78}{78}{0}Or suppose the Master used “oneself” to mean “established,” to show that the subject isn’t what needs proof. We already learn that from “to be stated only in its own form.”
\ENum{4-79}{79}{0}For one could state something as already established or offer it as proof. That gives the requirement “to be stated only as what is to be proved” a point.
\ENum{4-80}{80}{1}Besides, the Master has explained that inference deals with the general. Even if he hadn’t used “oneself” here in the proposed sense, there would be nothing wrong with the thesis.
\NewPara%
\ENum{4-81}{81}{1}“But then someone could make the subject the very thing to be proved.” What of it? “It can’t be done.” Why? “There’d be no reason and no co-presence.” But wouldn’t those be faults of the reason and the example?
\ENum{4-82}{82}{1}We don’t count a fault that depends on a later part of the proof as a fault of the thesis. Otherwise faults of the reason or the other parts would also count as faults of the thesis,
\ENum{4-83}{83}{1}since they all undermine the thesis. So only faults that attach to the thesis alone count as faults of the thesis. Conflict with perception and the like is one such fault.
\bookmark[dest=en4-84,level=2]{84\unichar{8211}90   The limits of a definition}%
\EnSection{4-84}{The limits of a definition}%
\ENum{4-84}{84}{0}Leaving aside what the definitions of the reason and the other parts rule out, we define the thesis so that the definition neither falls short nor reaches too far.
\ENum{4-85}{85}{1}“Oneself,” the particle “only,” and the word “form,” together with “not refuted,” keep the definition from reaching too far. “Intended” keeps it from falling short.
\ENum{4-86}{86}{1}A thesis is defined as what one accepts as needing proof. None of the cases just excluded counts as a thesis. Refutation disqualifies whatever has been refuted, and the definition doesn’t apply to the rest.
\NewPara%
\ENum{4-87}{87}{1}“What one intends oneself” already implies the restriction “only.” But because “intended” goes with the gerundive “to be stated,” the Master spells out the restriction to exclude intentions at other times.
\ENum{4-88}{88}{1}For that reason the participial ending on “intended” doesn’t fix the time here. On “wished for,” however, it does. It rules out an unestablished reason and the like as things now to be proved.
\NewPara%
\ENum{4-89}{89}{1}Nor can “oneself” mean that one is free to choose a treatise. The word doesn’t say that. So “what one intends oneself” means what the debater himself intends, independently of any treatise. What he intends is what has to be proved.
\ENum{4-90}{90}{1}So even if someone refutes the intended claim in combination with one the debater didn’t mean to prove, the claim as he meant to prove it stands unrefuted. Neither the thesis nor the reason is at fault.
\bookmark[dest=en4-91,level=2]{91\unichar{8211}108   What refutes a thesis}%
\EnSection{4-91}{What refutes a thesis}%
\ENum{4-91}{91}{1}What we accept as needing proof must be something neither of the two means of knowledge has ruled out. We give a reason for something in doubt. What has already been ruled out affords no basis for a reason.
\ENum{4-92}{92}{1}By distinguishing kinds of inference, the Master makes refutation fourfold. In refutation by what one accepts, the sign is an effect. In refutation by common usage, the sign is a thing’s nature.
\ENum{4-93}{93}{1}We count someone as trustworthy, whether ourselves or another, if we take the speaker’s words to spring from certainty about what is real. Our own words and a treatise are classed together because they are alike in this respect.
\NewPara%
\ENum{4-94}{94}{1}Just as a statement carries no weight if the speaker himself isn’t a means of knowledge, an inquiry into something known from a treatise can’t proceed without relying on that treatise.
\ENum{4-95}{95}{0}The Master mentions the treatise together with our own words to bring out the parallel. His point is that a treatise can refute a claim when it’s the basis on which we’ve entered the discussion.
\ENum{4-96}{96}{1}So the Master gave the same example for both cases. If there are no means of knowledge, neither a treatise nor an assertion makes sense.
\ENum{4-97}{97}{1}That’s a clear example of conflict with one’s own words. For conflict with scripture it only points the way. A case in point there would be “Merit brings no happiness after death.”
\NewPara%
\ENum{4-98}{98}{1}But even a follower of a treatise may contradict it on a matter established independently of it. In that case there’s no refutation. The two claims stand in each other’s way, since they’re on equal terms,
\ENum{4-99}{99}{1}just as conflicting statements of his own would. For at that point the treatise counts as his own statement too. If a means of knowledge supports one of the two claims, that claim refutes the other.
\ENum{4-100}{100}{1}Otherwise how could a thesis unsupported by reasoning refute another thesis on an equal footing with it, let alone an inference that accords with the facts?
\NewPara%
\ENum{4-101}{101}{1}We’ve already ruled out taking scriptures as means of knowledge in their own right. So conflict with them counts as a fault only in inquiries based on what one has accepted.
\ENum{4-102}{102}{1}What we accept can refute a claim, so it too falls within inference. The Master listed it separately to show the difference in scope.
\ENum{4-103}{103}{1}Otherwise the list would grow out of bounds, or a separate entry would serve no purpose. There’s a distinction to make for one’s own words too. A bare assertion can stand in its own way.
\NewPara%
\ENum{4-104}{104}{1}“Since the debater accepts the treatise as a means of knowledge, it can refute a claim about anything at all.” But if he didn’t accept it, could it still refute a claim?
\ENum{4-105}{105}{1}If you call that a conflict with one’s own words, there’d be no difference between contradicting oneself and contradicting a treatise. And what a perfect means of knowledge a man’s wishes would make of that treatise!
\NewPara%
\ENum{4-106}{106}{1}So there’s no harm in giving up a treatise on matters independently established. But on matters beyond the reach of the senses and inference, inquiry can’t even begin unless we accept scripture.
\ENum{4-107}{107}{1}Even here, testing consists mainly in bringing contradictions to light. Take the claims “Desire and the like are the root of demerit” and “Ritual bathing washes away demerit.”
\ENum{4-108}{108}{1}We inquire, then, on the principle that we should accept a treatise if sound reasoning doesn’t refute it on matters seen and its own words don’t refute it even on matters unseen.
\bookmark[dest=en4-109,level=2]{109\unichar{8211}119   What a name can mean}%
\EnSection{4-109}{What a name can mean}%
\ENum{4-109}{109}{1}Nothing prevents us from calling anything by a word of our choice. It’s up to us. In this matter we can rely on ordinary speakers, whose words go unchallenged.
\ENum{4-110}{110}{1}By “generally accepted” the Master means the property that arises from such usage. Likewise, he transfers the names of the means of knowledge to what perception and the rest make known.
\ENum{4-111}{111}{1}Everything is by nature fit to be named by the words people devise, whether or not a convention has yet been fixed for them. The words apply as people wish, with nothing to bar their use.
\ENum{4-112}{112}{1}Anyone who denies that fitness is refuted by it. A thing needs no special feature to be fit for a name, whether the naming lies in the future or in the past.
\ENum{4-113}{113}{1}Every word is in fact linked to this very fitness. So even when a word isn’t known to denote a thing, the thing’s fitness to bear that name counts as established through words.
\NewPara%
\ENum{4-114}{114}{1}Otherwise the reason offered here to disprove that fitness wouldn’t be unshared. Any denial of the fitness would have to rest on inference, since the senses don’t operate on what a word means.
\ENum{4-115}{115}{1}The Master’s point in citing “existence” as a reason is that where even existence shows no co-presence, every reason is unshared.
\ENum{4-116}{116}{1}Words depend on convention, and convention on choice alone. So there is no object that lacks the properties words establish, such as fitness to bear a name. Hence the expression “generally accepted through words.”
\NewPara%
\ENum{4-117}{117}{1}Since common understanding of this kind is itself an inference, the Master shows that in matters to be proved by inference there can be no reason that leads unfailingly to the opposite conclusion.
\ENum{4-118}{118}{1}Or he may be saying that the people making the claim have no inference to support it. What follows? Common understanding concerns a different range of objects from inference grounded in things themselves.
\ENum{4-119}{119}{1}This shows how fitness to bear a name differs from inference. Inference depends on whether real things exist or not. Whether a name can apply depends on a person’s choice, independently of the things themselves.
\bookmark[dest=en4-120,level=2]{120\unichar{8211}130   What can be called \unichar{8220}moon\unichar{8221}}%
\EnSection{4-120}{What can be called “moon”}%
\ENum{4-120}{120}{1}If a debater won’t accept that the hare-marked one can be called “moon,” what common understanding does he want? That’s why in his case the reason is held to lack an example and to be unshared.
\ENum{4-121}{121}{1}This doesn’t apply just to this one example. It’s a definition, and the same refutation applies if someone says, “The myrobalan can’t be called ‘tree.’”
\ENum{4-122}{122}{1}Even in the first example, people actually use “moon” by convention for camphor, silver, and the like. How could anyone then appeal to uniqueness to call the reason unshared?
\NewPara%
\ENum{4-123}{123}{1}If, on his view, only certain things could be called “moon,” that would have to be established by the force of the things themselves. For if he accepts what common understanding establishes, he can’t rule the name out even for something other than the hare-marked one.
\ENum{4-124}{124}{1}If the name rests on a real feature, you can’t rule it out for the hare-marked one either, provided it has that feature. If it lacks the feature, there’s no fault in denying it the name on those grounds.
\ENum{4-125}{125}{1}So all things are fit to bear the properties that words confer by convention. Real things don’t dictate the convention, for nothing stands in the way of our choice.
\NewPara%
\ENum{4-126}{126}{1}Anyone who denies that fitness is refuted by the inference called “common understanding.” The inference concerns that very fitness and arises because nothing bars us from establishing a convention.
\ENum{4-127}{127}{0}It follows that words governed by convention have no fixed objects of their own. It’s contradictory to deny that they can name the thing we’ve chosen.
\ENum{4-128}{128}{1}This also shows that the same argument doesn’t refute someone who denies that a word applied on a particular ground has the object claimed for it, or that words have a truly real object.
\NewPara%
\ENum{4-129}{129}{1}So common understanding too falls within inference. As before, the Master listed it separately to show the difference in scope.
\ENum{4-130}{130}{1}To show why he listed those two separately when they were already accounted for under inference, the Master gave the grounds for refutation by what one accepts and by common understanding. He gave no such grounds for refutation by inference and perception.
\bookmark[dest=en4-131,level=2]{131\unichar{8211}135   What the ear takes in}%
\EnSection{4-131}{What the ear takes in}%
\ENum{4-131}{131}{1}Now take refutation by perception. Though people generally accept that sound has many forms, the very form that appears to the ear
\ENum{4-132}{132}{1}is undivided. We never find a cognition arising here with a variegated appearance. The Master uses “object” to point to that form. Only the denial of this very form is refuted by perception.
\ENum{4-133}{133}{1}That form alone is the object here. All the rest is general, defined by what sets it apart. It lacks the form of a real thing and so lies beyond the senses.
\ENum{4-134}{134}{1}Since general properties thus prove to be imperceptible, even denying them is no ground for refutation by perception. The Master brought that out by using the word “audible.”
\ENum{4-135}{135}{1}By “audible” he meant to point to the object of hearing. No words can express its own form directly. We rely on sensory cognition to establish it, and that same cognition refutes its denial.
\bookmark[dest=en4-136,level=2]{136\unichar{8211}148   Refuting a claim about a subject}%
\EnSection{4-136}{Refuting a claim about a subject}%
\ENum{4-136}{136}{1}In every case the debater intends to prove some particular property. To refute the thesis, one must refute the claim that the subject has that property. Refuting a claim about a different property won’t do.
\ENum{4-137}{137}{1}Otherwise, how could refuting a claim about another subject affect this one? The definition already implies this, but the Master adds “its own subject”
\ENum{4-138}{138}{0}to make clear that refuting the subject itself can also refute the thesis. What conflicts with the basis conflicts with what rests on it.
\ENum{4-139}{139}{0}Otherwise, since the Master calls a property of this kind what’s to be proved, one might think that only refuting that property counts. That’s why he mentions “its own subject.”
\NewPara%
\ENum{4-140}{140}{1}“But doesn’t that follow by implication too?” True. Yet some have held that the thesis is faulty even when the subject alone is ruled out.
\ENum{4-141}{141}{1}Suppose someone argues, “Take space and the like. It isn’t true that nothing else can give them a new form, for they don’t produce sound and the like all at once.” A critic replies,
\ENum{4-142}{142}{1}“By the same reasoning, the subject itself, space and the like considered as real, doesn’t exist either.” That still doesn’t refute any part of what the speaker means to prove.
\NewPara%
\ENum{4-143}{143}{0}For “its own subject” shows that even when the subject and property together are what we mean to prove, refuting the subject counts as refuting the thesis only if it rules out the property to be proved.
\ENum{4-144}{144}{1}The subject too needs proof only as qualified in this way, never on its own. “In that case we would have a refutation here. As before, we deny that no other factor could give a new capacity
\ENum{4-145}{145}{1}to pleasure and the like, since these don’t cause sound and the like all at once.” There would indeed be a contradiction here if the reason conclusively proved the opposite.
\ENum{4-146}{146}{1}Acting in sequence is compatible with impermanence. Since it’s doubtful whether the reason is absent from the dissimilar cases, this is held to be a kind of reason that leaves something open.
\NewPara%
\ENum{4-147}{147}{0}Since what needs proof is the property the debater himself intends, the subject must be refuted as the basis of that property. Refuting the bare subject or the subject as the basis of another property won’t do.
\ENum{4-148}{148}{1}“Oneself” tells us that refuting other properties doesn’t refute the thesis. Likewise, “its own subject” tells us that refuting another subject doesn’t refute the thesis either.
\bookmark[dest=en4-149,level=2]{149\unichar{8211}151   Faults of the thesis}%
\EnSection{4-149}{Faults of the thesis}%
\Small{\Go{excerpt}{Proofs for Others\enspace Earlier AI edition of IV.149–286}}\par\nobreak\vskip 3pt\noindent%
\ENum{4-149}{149}{1}Any fault in a proof gets in the way of establishing the thesis itself. Even so, only a fault that arises from the statement of the thesis alone counts as a fault of the thesis.
\ENum{4-150}{150}{1}As we have said, a fault that depends on a later member of the proof belongs to that member. So if the basis for the reason is unestablished, that and similar faults do not belong to the thesis.
\NewPara%
\ENum{4-151}{151}{1}The same example shows how to refute a particular feature of the subject or of the property, or the very nature of the subject, when these form part of what is to be proved.
\bookmark[dest=en4-152,level=2]{152\unichar{8211}163   Weighing the whole and its parts}%
\EnSection{4-152}{Weighing the whole and its parts}%
\ENum{4-152}{152}{1}A brief illustration will make the point clear. “When parts come together, there is another visible thing with the defining mark of a substance.”
\ENum{4-153}{153}{1}It would be pointless to assert the existence of something imperceptible with no further qualification. After all, one accepts a whole on seeing an effect impossible for imperceptible things.
\NewPara%
\ENum{4-154}{154}{1}And to prove that there is something else, without saying how it differs, is to prove what is already established. If the whole had weight and moved downward, the scale would sink still farther.
\ENum{4-155}{155}{1}So the whole has neither qualities nor motion and thus cannot be a cause in which they inhere. For that very reason it cannot be visible, since we see neither its effect nor the whole itself.
\NewPara%
\ENum{4-156}{156}{1}This, then, refutes a further feature inseparable from the difference to be proved. “Since we weigh the whole series of substances together, starting with the tiniest, we can no more detect
\ENum{4-157}{157}{1}the weight of the extra substance than that of a single fiber falling on a load of cotton,” someone else said. On his account, a heap of dust formed a little at a time and one formed all at once
\ENum{4-158}{158}{1}would differ in weight. So the count in units such as suvarṇas and māṣakas couldn’t be the same when we weigh the pieces separately and when we weigh them together.
\NewPara%
\ENum{4-159}{159}{1}If you say that the weight of the series of effects goes entirely undetected, though it increases at every step from a mustard seed to a great heap,
\ENum{4-160}{160}{1}then the tiny weights from a mustard seed on down would be hardest of all to detect. Since the weight of the effects goes undetected, what we weigh would have to be their cause.
\NewPara%
\ENum{4-161}{161}{1}But we do not see that whole the way we see a fiber. Nor do we see any effect of it. Since we can no more detect any of its qualities than we can its weight,
\ENum{4-162}{162}{1}a māṣaka, for instance, is nothing over and above its parts. The scale’s failure to sink any farther is just one example, for no sense detects a growing excess in the quality it perceives, whether color or anything else.
\NewPara%
\ENum{4-163}{163}{1}A thesis can also be refuted by what one has accepted, by one’s own words and so on. Further examples can be understood along the same lines.
\bookmark[dest=en4-164,level=2]{164\unichar{8211}172   What counts as a thesis}%
\EnSection{4-164}{What counts as a thesis}%
\ENum{4-164}{164}{1}But a gerundive ending can refer to past, present or future. If a speaker presents something to an opponent as having a character it lacks, it too counts as “what is to be proved” even then, though the speaker does not intend it as the thesis.
\ENum{4-165}{165}{1}For when the aim is to convince someone, “what is to be proved” covers everything in the proof that is still unestablished. It fails to single out the point the speaker intends.
\ENum{4-166}{166}{1}That is why an unestablished example and an unestablished reason were cited as cases in point. Otherwise anything at all that was unestablished, even a hare’s horn, would count as “what is to be proved.”
\NewPara%
\ENum{4-167}{167}{1}And since every member of the proof can be unestablished in some respect, replies that appeal to distinctions like that between the object of an action and its instrument fail to single out the thesis.
\ENum{4-168}{168}{1}“The member to be proved” will not do either. Before we have a definition, we have yet to settle which member that is. And they all qualify equally as tenets, since what makes something a tenet is that one accepts it.
\NewPara%
\ENum{4-169}{169}{1}Even if you take the combination as a whole to be what is to be proved, you still have to prove both subject and property, each qualifying the other. The definitions of a reason and an example would then fail.
\ENum{4-170}{170}{1}If, because the reason cannot be a property of the combination, you take “what is to be proved” to mean the subject, then enough of the treatise! Let people decide for themselves as each case requires.
\NewPara%
\ENum{4-171}{171}{1}The very act of giving a proof tells us that what the thesis states is to be proved. And there is no danger of mistaking the proof for the thesis, since the statements defining the reason and the other members already cover it.
\ENum{4-172}{172}{1}So if “only” qualifies the first term, the definition of a thesis serves no purpose. It follows that the statement must cover every case. Every statement of what is to be proved counts as a thesis.
\bookmark[dest=en4-173,level=2]{173\unichar{8211}179   Contradiction between reason and thesis}%
\EnSection{4-173}{Contradiction between reason and thesis}%
\ENum{4-173}{173}{1}For a reason to contradict a thesis is for it to have no connection with the property one means to prove. Either it does nothing to establish that property or the two cannot occur together. On the first reading, every fault of the reason would count as a fault of the thesis,
\ENum{4-174}{174}{1}yet we have shown that a fault depending on another member is no fault of the thesis. On the second reading, if the reason cannot occur in the intended case, it is unestablished. The property at issue would be refuted in this way
\ENum{4-175}{175}{1}only if the speaker said “Everything is impermanent” to establish the impermanence of sound and gave a reason for it. But what can the statement be doing here except giving an example?
\NewPara%
\ENum{4-176}{176}{1}Once you have made a different claim for a particular case, the general statement that follows does not cover that case. Otherwise, what point would there be in speaking in general terms?
\ENum{4-177}{177}{1}That is why the Master said that only impermanence established in sound itself would refute its permanence. In saying that the opposite holds of other things, the speaker puts sound outside the scope of “all.”
\NewPara%
\ENum{4-178}{178}{1}But there is no such distinction, since the general does not exclude its particular cases. Just as we might say in a certain context, “Dalbergias aren’t the only trees,”
\ENum{4-179}{179}{1}so we might deny that “all” applies to sound alone. That hardly puts sound outside “all.” If every particular fell outside it, there could be no “all.”
\bookmark[dest=en4-180,level=2]{180\unichar{8211}188   When the subject serves as reason}%
\EnSection{4-180}{When the subject serves as reason}%
\ENum{4-180}{180}{1}What makes something known must differ from what it makes known. When the subject itself is offered as the reason, its power to make the point known has yet to be established. So the subject is not an established reason for proving itself.
\ENum{4-181}{181}{1}“But then the same fault arises everywhere. In no case has a property been established as separate from its subject.” No. We distinguish them by convention.
\ENum{4-182}{182}{1}When we examine what is real in the highest sense, we deny both sameness and difference of things conceived by convention, since they are not established as we conceive them.
\NewPara%
\ENum{4-183}{183}{1}But when we speak of the sign we infer from and the thing we infer, we draw that distinction in thought on the basis of a difference established in cognition.
\ENum{4-184}{184}{1}In cognitions that each rest on a distinct way of setting something apart, the subject and its properties appear separate. Our usage rests on that appearance.
\ENum{4-185}{185}{1}Here, however, the very subject our usage presents as what is to be proved is made to serve as the proof, with no change in how we conceive it. That is why it was shown to be unestablished as a reason.
\NewPara%
\ENum{4-186}{186}{1}The specific and the general, then, differ as properties, so the general can serve as a reason for the specific. For instance, “Sound that arises from effort is impermanent because it arises from effort.”
\ENum{4-187}{187}{1}Even if the reason is part of the thesis, it is not unestablished, since nothing rules it out in the subject it identifies. For instance, “This horned figure is no horse, since it has horns.”
\ENum{4-188}{188}{1}Or else, by the time we come to prove our point, the qualifier has already done its work of identifying the subject and is no longer part of the thesis. Even a distinctive feature cannot count as part of what the thesis asserts, since the properties differ.
\bookmark[dest=en4-189,level=2]{189\unichar{8211}201   The reason as the subject\unichar{8217}s property}%
\EnSection{4-189}{The reason as the subject’s property}%
\ENum{4-189}{189}{1}To make the section on reasons easy to grasp, the rules are summarized by classifying the ways a property of the subject can occur.
\NewPara%
\ENum{4-190}{190}{1}A restrictive particle rules out a property’s failure to belong to a subject, its belonging to other subjects, or the very impossibility of its belonging,
\ENum{4-191}{191}{1}depending on whether it goes with the qualifier, the word being qualified or the verb. Even when the particle is left out, we understand its force from what the speaker intends,
\ENum{4-192}{192}{1}since a sentence serves to rule something out. Take “Caitra is an archer,” “Pārtha is an archer,” or “A lotus is blue.”
\ENum{4-193}{193}{1}In each case we understand that only the alternative at issue is ruled out. We know this from established usage, the force of the expression and the way speech follows the speaker’s intention.
\ENum{4-194}{194}{1}So the subject qualifies the property by ruling out its failure to belong to that subject. Qualifying the property in this way leaves it open to no charge of lacking co-presence.
\NewPara%
\ENum{4-195}{195}{1}Two reasons and two that prove the opposite are given to establish that a thing’s nature and an effect can each serve as a reason. The dispute accounts for two more cases, one of an unshared property and one of a shared property. The rest show that the reason must be absent from dissimilar cases.
\ENum{4-196}{196}{1}For only a reason drawn from a thing’s nature can itself pervade what it makes known. A cause can occur without its effect, so the effect is present in some similar cases and absent in others.
\NewPara%
\ENum{4-197}{197}{1}If a sound existed beforehand, there would be no fixed rule that our cognition of it follows immediately upon an effort. For the effort would do nothing at all to remove an obstruction, affect our sense of hearing or alter the sounds themselves.
\ENum{4-198}{198}{1}What depends on nothing else could never fail to produce its effect. So a cognition of this kind must be the effect of a sound that occurs only at certain times, and is a sign of that sound.
\NewPara%
\ENum{4-199}{199}{1}Even though this example alone would do for a reason drawn from a thing’s nature, a separate example is given. If the only example were the one shared with an effect, someone might think that every reason drawn from a thing’s nature occurred in only some similar cases.
\ENum{4-200}{200}{1}The reason has already been explained under inference for oneself. We take it up again here for the learner’s sake. Here we distinguish its varieties, but the definition stays the same.
\ENum{4-201}{201}{1}Thus the sign that is an effect here also illustrates a reason drawn from a thing’s nature that occurs in only some similar cases. The same example serves for both, since what follows an effort may be our hearing a sound or the sound’s coming into being.
\bookmark[dest=en4-202,level=2]{202\unichar{8211}207   The tie between a reason and its conclusion}%
\EnSection{4-202}{The tie between a reason and its conclusion}%
\ENum{4-202}{202}{1}The point of the distinction is to show when a reason will never deviate from what it proves. Either it cannot exist without what it proves, or the two are inseparable by the reason’s very nature.
\ENum{4-203}{203}{1}That is why it was said that among things in contact and the like, those that lack such a tie cannot serve as reasons, since they may deviate.
\ENum{4-204}{204}{1}Or if there is such a tie, let that very tie be what makes the other thing known. That the reason never occurs without what it proves is a fixed rule, and what is not fixed cannot serve as proof.
\NewPara%
\ENum{4-205}{205}{1}To say that one thing never occurs without another is to say that the first is invariably absent wherever the second is absent. There is no such certainty without a tie. That same tie alone establishes co-presence too.
\ENum{4-206}{206}{1}For we can establish co-absence only if we can show that what is to be proved is the reason’s own nature or its cause. So with an unshared property as the reason we can establish neither co-absence nor co-presence.
\ENum{4-207}{207}{1}When co-absence alone was ascribed to such a reason, the sole ground was that no one had seen it in a dissimilar case. That is why the Master called the reason inconclusive. Otherwise it would make the point known.
\bookmark[dest=en4-208,level=2]{208\unichar{8211}217   Breath as evidence of a self}%
\EnSection{4-208}{Breath as evidence of a self}%
\ENum{4-208}{208}{1}“The absence of breath and the like pervades the absence of a self. So if the self were absent, breath and the like would have to be absent too.” That will not do,
\ENum{4-209}{209}{1}because the absence of one thing cannot by itself entail the absence of another. “But breath and the like are of the very nature of the self or arise from it.” No. We could establish such a causal relation only if, on perceiving a self,
\ENum{4-210}{210}{1}we also perceived breath and the like, and on failing to perceive a self we failed to perceive them too. Neither seeing nor failing to see in that sense can be established for something wholly beyond perception.
\NewPara%
\ENum{4-211}{211}{1}Or how do you know that a self is absent from a pot and the like when you have never seen one elsewhere? If you cannot establish that the self is absent, how can you establish that the absence of breath and the like pervades the absence of a self?
\ENum{4-212}{212}{1}Because we have seen breath and the like in some cases, we can tell when they are present and when they are absent. If we could see a self in the same way, we could tell when it too was present or absent.
\NewPara%
\ENum{4-213}{213}{1}If the cause whose absence explains why we see no breath in a pot were also absent from a body, we would be right to conclude that there could be no breath in that body.
\ENum{4-214}{214}{1}If a slight resemblance between different things lets you infer that they are alike in another respect, why not infer that pots and the like have a self because they too are things we can know?
\ENum{4-215}{215}{1}“Because we don’t accept that.” But a means of knowledge is the ground for everything we accept. Without one, who can settle what exists and what does not?
\NewPara%
\ENum{4-216}{216}{1}Breathing, blinking and the like come from memory, desire and effort. These in turn come from objects, the senses and the mind. Cognitions arise from earlier cognitions of their own kind,
\ENum{4-217}{217}{1}each depending in turn on the other conditions it needs. This living individual shows co-presence and co-absence with just these causes. To suppose yet another cause would lead to an infinite regress.
\bookmark[dest=en4-218,level=2]{218\unichar{8211}224   A reason based on absence alone}%
\EnSection{4-218}{A reason based on absence alone}%
\ENum{4-218}{218}{1}Breath and the like are on a par with audibility, since they too can deviate. “No. Audibility can deviate even though it shows co-absence.” How do the two differ?
\ENum{4-219}{219}{1}“Audibility is absent from more than just the dissimilar cases.” But that amounts to saying that no similar case can be found in which it occurs. And the same goes for breath and the like.
\ENum{4-220}{220}{1}To say “absent from dissimilar cases alone” implies that the reason occurs in at least one similar case. That is just why the Master said that showing either co-absence or co-presence with its proper restriction shows both.
\ENum{4-221}{221}{1}So for a reason that lacks co-presence, we cannot establish in this way that it never deviates. And how does denying a denial differ from affirming?
\NewPara%
\ENum{4-222}{222}{1}“There is no similar case, so the reason cannot be absent from it. That leaves only the dissimilar cases from which it is absent.” But when you say “there is no such absence,” how can you allow that very absence of an absence in a case that does not exist?
\ENum{4-223}{223}{1}Absence of an absence is an affirmation. It means the thing is present. So on your view the reason can be present even in a nonexistent case, yet it cannot be absent from it! Just look at this display of dullness!
\ENum{4-224}{224}{1}If the reason is not absent there, do you admit that it is present? “I don’t admit that either.” But that very denial is what it means for the reason to be absent. Why deny its absence, then?
\bookmark[dest=en4-225,level=2]{225\unichar{8211}236   What words affirm and deny}%
\EnSection{4-225}{What words affirm and deny}%
\ENum{4-225}{225}{0}All we can do with words is affirm or deny. If we can do neither about things that do not exist, we are reduced to silence about them.
\ENum{4-226}{226}{0}We cannot deny what exists. On your view we cannot deny what does not exist either. By this reasoning the very meaning of “not” has vanished from the world!
\NewPara%
\ENum{4-227}{227}{1}“We deny a thing’s presence only at a particular place or time.” Where or when it exists, we do not deny it. Where or when it does not exist, on your view we cannot deny it either.
\ENum{4-228}{228}{1}So we hold that here all affirmation and denial rest on the meaning of a word. That meaning is the basis for both presence and absence, though it rests on no external thing.
\ENum{4-229}{229}{1}That meaning is the subject. Even when there is no such thing, the subject appears to be connected with affirmation and denial. Since we apply words to it, we accept that in everyday dealings we speak of it too as existing.
\NewPara%
\ENum{4-230}{230}{1}Otherwise, in affirming or denying one property of a thing we would be affirming or denying its whole nature,
\ENum{4-231}{231}{1}since all the properties would be of one nature with their subject. If the properties were separate from the subject, affirmation and denial could no more come together in a single subject than if we affirmed one thing and denied another.
\NewPara%
\ENum{4-232}{232}{1}Consider a single subject in which many properties reside. When we affirm one property, we treat the subject as though it had that one and leave the others out of account.
\ENum{4-233}{233}{1}When we deny it, we take the subject to be free of that property and dependent on others. This is how thought fashions a usage whose object is unreal.
\ENum{4-234}{234}{1}Those who accept this usage just as thought fashions it, without examining it further, do not call into question what words ordinarily mean. This usage rests on distinctions between things and springs from latent traces that have no beginning.
\NewPara%
\ENum{4-235}{235}{1}One and the same thing produces this effect but not that one and so differs from one thing and from another. Various disturbances based on these differences seem to add properties to it or take them away.
\ENum{4-236}{236}{1}Through some connection they bring it before our eyes in this guise, though it has no such distinct properties and gains or loses nothing. That is why those who go about their business are themselves unaware of the disturbance.
\bookmark[dest=en4-237,level=2]{237\unichar{8211}247   Doubt about similar cases}%
\EnSection{4-237}{Doubt about similar cases}%
\ENum{4-237}{237}{1}Besides, the very fact that a proof is offered for the existence of a self shows that the matter is in doubt. We cannot say there is no similar case. Nor does that follow from what the opponent accepts if his acceptance is no means of knowledge.
\ENum{4-238}{238}{1}Even granting that a reason can be absent from what does not exist, we are unsure whether it is absent from the similar case, since that case is itself in doubt. This in turn leaves us unsure whether it is absent from the dissimilar case.
\NewPara%
\ENum{4-239}{239}{1}Once we know that a reason occurs only in one group, we know it is absent from the other. But even if there are just two groups, failing to see it in the cases we have examined in one group still leaves room for doubt about the rest.
\ENum{4-240}{240}{1}Some properties occur in a kind without pervading all its individual members. Not seeing a property in some cases gives us no fixed rule. Take something of the earth that iron cannot scratch.
\NewPara%
\ENum{4-241}{241}{1}Since we see no conflict between breathing and having no self, who could dispel the doubt? What could an indirect conflict amount to but a restriction of breath to things with a self? And that would require breath to be an effect of the self or to have its nature.
\ENum{4-242}{242}{1}So it remains doubtful whether breath and the like are absent even from things without a self. Grant that they are. Even then, ruling out the absence of a self does not establish a self,
\ENum{4-243}{243}{1}for our opponent does not grant that denying absence amounts to asserting presence. Thus he does not admit that breath and the like are present in a similar case even though he denies that they are absent from it.
\ENum{4-244}{244}{1}If breath counts as a reason and is not absent from the similar case, then by that very rule it has co-presence. If its not being absent does not give it co-presence, then “not without a self” does not make the body “endowed with a self” either.
\NewPara%
\ENum{4-245}{245}{1}Suppose we have established from cases where a thing occurs that by its very nature it cannot occur without something else. That other thing alone rules it out when absent and brings it about when present.
\ENum{4-246}{246}{1}That inseparability too needs proof. In the case of an effect, we see it when the cause is present and do not see it when the cause is absent. Those two together are what it means to be effect and cause.
\ENum{4-247}{247}{1}Breath gives us no knowledge of a distinct thing, the self, since there is no fixed rule that the self must be present when breath is. We could never find breath and the like absent in the absence of something that is always present.
\bookmark[dest=en4-248,level=2]{248\unichar{8211}259   How effects differ with their causes}%
\EnSection{4-248}{How effects differ with their causes}%
\ENum{4-248}{248}{1}Effects owe their different natures to their causes. How could something that arose from another source, without those causes, have the form they produce?
\ENum{4-249}{249}{1}Real things take many forms because different full sets of causes have different capacities. If the set of causes made no difference to the effect, the whole world would have a single form.
\NewPara%
\ENum{4-250}{250}{1}If one set of causes both made a difference to the effect and made none, it would have different natures, a contradiction. If a single thing could have several natures, the two in this case would be fire and what is not fire.
\ENum{4-251}{251}{1}So if the other set of causes has the nature that produces smoke, that set itself is fire. If it lacks that nature, how could smoke arise from it?
\ENum{4-252}{252}{1}Thus the natures of cause and effect are fixed in relation to each other. So when we see the effect, we know the cause just as we do when we see the cause itself.
\NewPara%
\ENum{4-253}{253}{1}“How, then, can the same effect come from different causes? Either milk or water will soften rice.” What softens the rice is the capacity they have as liquids, and in that respect the capacity is the same in both.
\ENum{4-254}{254}{1}“Is milk, then, by nature both different from water and the same?” Different. “Then how can you say their fluidity is the same?” Because in both cases the cognition takes the same form.
\NewPara%
\ENum{4-255}{255}{1}So too, fires differ, yet a fire produces smoke by the very aspect that grounds our cognition of it as fire. In that same respect we know it from the smoke.
\ENum{4-256}{256}{1}Smoke arises only from what grounds our cognition of fire, with the help of other conditions. So smoke never occurs without fire. The same holds for any other effect and its own cause.
\ENum{4-257}{257}{1}We call something fire because it produces smoke and transforms fuel. If the source is not fire, what rises from it is not smoke. If it gives off smoke, it is fire.
\NewPara%
\ENum{4-258}{258}{1}When the reason is a thing’s nature, we must establish its inseparability from what is to be proved by the argument appropriate to each case, as explained earlier for perishing and being produced.
\ENum{4-259}{259}{1}The Master spoke of being audible to show how the cases are alike. From that example we can work out the whole argument that co-absence alone does not make a reason.
\bookmark[dest=en4-260,level=2]{260\unichar{8211}269   What non-perception can prove}%
\EnSection{4-260}{What non-perception can prove}%
\ENum{4-260}{260}{1}Non-perception was included, though not separately. Its example was already implicit in the explanation that the absence of a thing follows from the very absence of its cause or of a nature that pervades it.
\ENum{4-261}{261}{1}Here too the Master called breath and the like grounds for doubt. Since the self is imperceptible, we cannot rule out breathing where a self is lacking. In this way he indicated that non-perception proves absence only for something that could be perceived.
\NewPara%
\ENum{4-262}{262}{1}Even when the subject is a real thing, non-perception proves a bare denial without affirming anything real in its place. The first two reasons deny by affirming something else.
\ENum{4-263}{263}{1}For things that would be perceived if present, to exist is just to be perceived. So a single example of failing to perceive the thing itself, which amounts to its absence, is given for someone who has missed the point.
\NewPara%
\ENum{4-264}{264}{1}Here the absence of the object leaves us no grounds for thinking “It is there,” saying “It is there,” or wondering whether it is there. For instance, we can tell that something is not fire because it burns nothing.
\ENum{4-265}{265}{1}Likewise, for things that would be perceived if present, to be absent is just to go unperceived. So that non-perception warrants the thought and the words “It is not there,” since both rest on it.
\ENum{4-266}{266}{1}For we already say “It is not there” when we do not see what we would see if it were there. Once that failure to see is established, there is no doubt that the thought and the words apply, even though they are its effects.
\NewPara%
\ENum{4-267}{267}{1}Someone may be confused and fail to say so here even when the circumstances call for it. We merely remind him of the convention by pointing to the likeness to an established case,
\ENum{4-268}{268}{1}just as we establish the relation of cause and effect from what we see and what we do not see. For words like “effect” were devised so we could speak of those two observations.
\ENum{4-269}{269}{1}Here we establish an effect from a cause. This falls under the reason drawn from a thing’s nature. That is why no separate example was given in the account of the kinds of reason.
\bookmark[dest=en4-270,level=2]{270\unichar{8211}279   How we tell cognitions apart}%
\EnSection{4-270}{How we tell cognitions apart}%
\ENum{4-270}{270}{1}From the experience of perceiving just one thing comes a conceptual judgment, either “I do not perceive that” or “I do perceive this.”
\ENum{4-271}{271}{1}We know that things differ only through a difference in awareness. We recognize that difference in turn because each awareness knows itself in its own distinct form.
\ENum{4-272}{272}{1}Thus two cognitions themselves establish the difference between them, and through them we establish the difference between their objects. Otherwise an infinite regress would keep us from establishing any difference at all.
\NewPara%
\ENum{4-273}{273}{1}So ruling out something else is nothing over and above experiencing a distinct form. To perceive what is distinct from the thing ruled out is at the same time not to perceive that thing.
\ENum{4-274}{274}{1}Thus this non-perception is itself known through perception. By itself it warrants treating the thing as absent.
\ENum{4-275}{275}{1}Otherwise one non-perception would show that the thing was absent, another that perception of the thing was absent, and so on in an infinite regress.
\NewPara%
\ENum{4-276}{276}{1}In the other case, when we do not perceive something that cannot be seen, we cannot be certain it is absent. What we can rule out is treating its presence as established. Without a sign, for instance, we cannot establish that another living being has a particular conceptual thought or the like.
\ENum{4-277}{277}{1}This kind of non-perception leaves us uncertain, so it cannot prove absence. We use the first kind for that. A reason can prove a point only when its absence from dissimilar cases is certain.
\NewPara%
\ENum{4-278}{278}{1}When non-perception itself is used in a proof, we either state it directly or point to something incompatible with what we want to rule out. We can establish the conflict because one thing, though present, disappears when the other appears,
\ENum{4-279}{279}{1}or because we know that each excludes the other, as with lasting forever and perishing, or because another means of knowledge rules out their coexistence, as with depending on something further and being bound to happen.
\bookmark[dest=en4-280,level=2]{280\unichar{8211}285   The cause of perishing}%
\EnSection{4-280}{The cause of perishing}%
\ENum{4-280}{280}{1}If a property arises from a different cause, what ensures it will be present? If it arises from the very cause of the thing, why take the trouble to go the long way around?
\ENum{4-281}{281}{1}On your account, that cause destroys the thing by first producing something else to destroy it. What would be wrong if it simply produced the thing itself as perishable?
\NewPara%
\ENum{4-282}{282}{1}Once a thing exists with its nature fully established, what could contribute anything to that nature? And what could the thing depend on that contributes nothing to it?
\ENum{4-283}{283}{1}If a thing needs nothing else to perish, how could it ever fail to be perishable? Compare what you yourself grant. That very thing perishes without delay once its destroyer has appeared.
\NewPara%
\ENum{4-284}{284}{1}“If a thing needs nothing else to perish, it won’t exist even for a moment.” But it is an existing thing that is perishable. How could a thing be perishable if it didn’t exist?
\ENum{4-285}{285}{1}For whatever needs nothing else to have a given property is bound to have it, just as a full set of causes that nothing can obstruct is bound to produce its effect.
\bookmark[dest=en4-286,level=2]{286   The fate of the teaching}%
\EnSection{4-286}{The fate of the teaching}%
\ENum{4-286}{286}{1}Even a mind of no small power has yet to venture into the depths of my teaching. Even the greatest efforts have failed to reveal the heart of its ultimate truth. Finding no one in this world fit to receive it, it will grow old in my own body, like the waters of the ocean in the ocean itself.

\bookmark[dest=notes0,level=0]{Notes}%
\PageHead{notes0}{Notes}{Opening verses}
\renewcommand{\RightName}{Notes\quad Opening verses}
\Para{The number in the margin leads to the English. The letter S leads to the Sanskrit. Unless a different place is given, an explanation attributed to a commentator is found at the verse under discussion. For the numbering and the texts used here see \Go{sources}{Sources}.}\vskip 4pt
\Note{o1}{O.1}{Who is Samantabhadra? Manorathanandin reads the name both as an epithet of the Buddha, from whom every good comes, and as the name of the bodhisattva. Both readings also occur in the text of Karṇakagomin (p. 2), the second partly in a marginal addition. The light is the teaching that shows things as they are. We follow the Tibetan in letting the one addressed shake off the net. Manorathanandin applies all three descriptions to his forms. \Go{refMN64}{Mookerjee and Nagasaki} (1964, opening homage and p. 4) keep the name Samantabhadra and speak of several bodies. \Go{refHG}{Hayes and Gillon} (1991, pp. 2, 13–14) and \Go{refHay}{Hayes} (2004, pp. 5–6) translate the epithet. In \Go{refYi}{Yiannopoulos and Dunne}’s translation the form itself shakes off the net (Yiannopoulos 2020, p. 1, numbered I.1).}
\Note{o2}{O.2}{Manorathanandin supplies “the one who says it” and takes the denial with “occurs to me.” The Tibetan too puts the negative outside the thought. His explanation and Karṇakagomin (p. 3) give ciraṃ, “for a long time,” where the verse printed with Manorathanandin has tataḥ, “then.” \Go{refHG}{Hayes and Gillon} (1991, pp. 2, 14–15) and \Go{refHay}{Hayes} (2004, pp. 6–7) take the sayings themselves as the object of hatred and understand the author to think his work will do no good. Karṇakagomin (pp. 3–4) records a further reading. The speaker fears that Dignāga’s work has been of little help and longs to explain it. On the unnamed audience see \Go{refFrancoXu}{Franco, “Xuanzang’s Silence,”} p. 129 and n. 37.}

\bookmark[dest=notes1,level=1]{I   Inference for oneself}%
\PageHead{notes1}{Notes on chapter I}{Inference for oneself}
\renewcommand{\RightName}{Notes\quad Inference for oneself}
\Note{1-1}{I.1}{Wherever the reason holds, what it proves must hold. In his commentary Dharmakīrti gives three examples. Smoke tells us there is fire. A śiṃśapā is by nature a tree. We see no pot where we would see one if it were there. These are reasons from an effect, from a thing’s nature and from non-perception. For the opening pair, I.1–10 and the accompanying prose see \Go{refHG}{Hayes and Gillon} (1991, pp. 2–13). On the subject of the inference see their pp. 24–29. On restricting the tie to these three kinds see \Go{refSt09}{Steinkellner}, “Further Remarks,” pp. 195–201. \Go{refTosaki04}{Tosaki} (1965, part 4, p. 143 n. 16) discusses the two positive cases in the commentary.}
\Note{1-2}{I.2}{Dharmakīrti also asks which features of the effect warrant the inference. Only those that require the cause can serve as reasons. As Manorathanandin explains, smoke as such proves fire, but it takes a distinctive smoke to prove that sandalwood is burning. His explanation treats both senses of kāraṇe, “in the cause” and “with respect to the cause.” The verse printed with him has kāryavat, “like an effect,” and lacks the second line. Compare \Go{refHG}{Hayes and Gillon} (1991, pp. 5–6, 51–56) and \Go{refSt09}{Steinkellner}, “Further Remarks,” pp. 196–197 nn. 12–13, 16. For different ways of taking the second line see \Go{refDTs}{Dunne’s Tsadra workshop} translation (2014, pp. 2–4).}
\Note{1-3}{I.3}{The first result concerns how we think, speak and act. Manorathanandin includes things so remote in place, time or nature that we cannot perceive them. For these purposes, he says, they are just like things that are absent. To conclude that a thing is absent we must have been able to perceive it had it been there. Dharmakīrti and Manorathanandin both explain the two results, though the middle of the verse is missing from the verse text printed with Manorathanandin. See \Go{refHG}{Hayes and Gillon} (1991, pp. 6–8, 59–65).}
\Note{1-4}{I.4}{In his commentary Dharmakīrti gives examples. Fire rules out cold, and so does smoke, since it indicates fire. No fire means no smoke. Nor is there smoke where we would see it and do not. In the verse the condition of perceptibility stands next to the last pair. In the prose it holds throughout. Compare \Go{refTosaki04}{Tosaki}’s Japanese translation (1965, part 4, pp. 142–141, nn. 17–21). \Go{refMN64}{Mookerjee and Nagasaki} (1964, pp. 30–31) give further examples from the commentary, including how the absence of trees rules out a śiṃśapā. \Go{refHG}{Hayes and Gillon} (1991, pp. 8–10, 65–67) trace the expansion of these four cases into eight forms of argument.}
\Note{1-5}{I.5}{Dharmakīrti gives the example of firewood. Seeing wood here is no proof that it is not cold. The verse printed with Manorathanandin makes the absence of incompatibility itself the thing that deviates. His explanation agrees with Dharmakīrti’s commentary in making the proposed reason the one that can fail. See \Go{refHG}{Hayes and Gillon} (1991, p. 10). \Go{refMN64}{Mookerjee and Nagasaki} (1964, p. 31 and n. 1), citing Karṇakagomin, point out that fuel can lie beside snow. Fuel actually producing fire is a different case.}
\Note{1-6}{I.6}{Manorathanandin points out that the ashes tell us about the spot when the fire burned there. Compare \Go{refHG}{Hayes and Gillon} (1991, pp. 10–11).}
\Note{1-7}{I.7}{The verse speaks of the arising of the effect. Dharmakīrti explains that what follows from having all the causes is the capacity to produce the effect. Hence “can arise.” Compare \Go{refHG}{Hayes and Gillon} (1991, pp. 11, 67–69).}
\Note{1-8}{I.8}{Pratibandha here means an obstacle. Dharmakīrti allows an interval in which the activity of the causes can be interrupted. See \Go{refHG}{Hayes and Gillon} (1991, pp. 11–12, 68–69). Compare the closing words as translated by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 367 n. 151).}
\Note{1-9}{I.9}{The words rūpāde rasato mean “of color and so on, from taste.” The same letters divided as rūpāder asato would speak of color that does not exist. The Tibetan “from taste” and Dharmakīrti’s explanation in I.10 decide the division. For I.9–10 and the accompanying prose see \Go{refHG}{Hayes and Gillon} (1991, pp. 12–13, 69).}
\Note{1-10}{I.10}{Taste tells us about its cause and hence about color, which arises along with taste. Dharmakīrti expressly excludes future effects. Like Karṇakagomin (p. 49), he explains tat separately as “so.” Manorathanandin takes it with “effect,” meaning the effect of the common cause. The verse printed with him ends “arises from the effect as sign.” On Dharmakīrti’s return in the prose to the three kinds of reason in I.1 see \Go{refSt09}{Steinkellner}, “Further Remarks,” pp. 196 and 198, nn. 14 and 17.}
\Note{1-11}{I.11}{The verse printed with Manorathanandin repeats “the arising of an effect” from I.7. Dharmakīrti gives “the effect” here and says that the incomplete set cannot establish even the fitness to produce it. Even the body, senses and intellect together do not warrant the inference. Desire requires clinging to a self and what belongs to it. For I.11–38 with Dharmakīrti’s commentary see \Go{refGH08}{Gillon and Hayes} (2008, pp. 2–23 in the authors’ copy dated February 23, with discussion on pp. 24–70). On I.11–14 see \Go{refPe}{Pecchia}, “Is the Buddha Like ‘a Man in the Street’?”, pp. 180–181 nn. 58–60.}
\Note{1-12}{I.12}{\Go{refGH08}{Gillon and Hayes} (2008, pp. 5, 36–41, 70 n. 1) discuss whether kāryasāmānya is an effect common to several cases or a feature common to effects. Speech indicates a wish to speak. Desire here means attachment, beyond the mere wish. Even someone free of desire might speak out of compassion. For the verse \Go{refPe}{Pecchia} (pp. 165–168, especially p. 166 n. 6) follows \Go{refTaberPe}{John Taber}’s “Did the Buddha Have Desires?” She lists it as forthcoming on p. 192. In the commentary she distinguishes two replies (pp. 185–186). First the opponent calls the wish to speak desire, then compassion itself. On the prose see also \Go{refEl18}{Eltschinger} (2011, translated by Prévèreau, pp. 54–55 nn. 56, 60 and p. 59 nn. 79–80). \Go{refKa03}{Kataoka} (2003, p. 24 n. 35 of the author’s copy) applies the example of speech to the Buddha’s teaching.}
\Note{1-13}{I.13}{Dharmakīrti explains that even after we have found many cooked grains, we need to know that the others are alike in nature and have had the same conditions for cooking. The rice recurs at I.331. See \Go{refEKT}{Eltschinger, Krasser and Taber} (2012, p. 62 n. 125 and p. 63) and \Go{refPe}{Pecchia} (p. 181, where the example is cited as I.14).}
\Note{1-14}{I.14}{Co-absence means that wherever what is to be proved is absent the reason too is absent. What is left open in śeṣavat is whether the reason might after all occur in a dissimilar case. See \Go{refEKT}{Eltschinger, Krasser and Taber} (2012, p. 63 n. 127) and \Go{refPe}{Pecchia} (pp. 180–181).}
\Note{1-15}{I.15}{Manorathanandin names Dignāga as the Master and pairs the three features with the three faults. On Dharmakīrti’s reading of his teacher see \Go{refGH08}{Gillon and Hayes} (2008, pp. 42–43, §4.2.9). The reason must belong to the subject, or it is unestablished. Certainty of co-presence rules out a reason proving the opposite. Certainty of co-absence rules out a reason that deviates.}
\Note{1-17}{I.17}{The verse printed with Manorathanandin has “and this” in place of “the reasoning.” His explanation names the reasoning, as do the Tibetan and Dharmakīrti himself.}
\Note{1-18}{I.18}{Manorathanandin reads adṛṣṭau, “when it is not seen.” The instrumental adṛṣṭyā asks whether failure to see is itself the ground for exclusion. The fault at issue is leaving co-absence in doubt. Both parties must be sure of it. Dharmakīrti considers an argument for a self in a living body. Pots, taken to be without selves, do not breathe. Does that establish that nothing without a self can breathe? See \Go{refER}{Eltschinger and Ratié} (2013, pp. 126, 129 n. 46) on I.18c and the accompanying prose. The fruit example in \Go{refGH08}{Gillon and Hayes} (2008, pp. 2, 9) comes from the commentary. For our last two quarters compare their §§18.5 and 18.7.}
\Note{1-19}{I.19}{Take the audibility of sound. We find it neither in other things known to be permanent nor in other things known to be impermanent. Would that rule out both permanence and impermanence for sound? The verse printed with Manorathanandin divides the end as nāsti tādṛśaḥ, “there is no such thing.” The same sounds give nāstitā adṛśaḥ, “absence from failure to see.” His explanation and the Tibetan support this second sense.}
\Note{1-20}{I.20}{Manorathanandin identifies a Vaiśeṣika argument for air. Where does a touch neither hot nor cold and not produced by heating belong? Dignāga objects to ruling out earth and the other observed substances wholesale. Dharmakīrti points to the different feel of cotton, stone and a young leaf, all classed as earth. Compare \Go{refGH08}{Gillon and Hayes} (2008, pp. 49–52). Avirodhinī makes the exclusion unobjectionable on the assumption just tested. The Tibetan calls it free from error.}
\Note{1-21}{I.21}{The taste and strength of an herb can vary with its field, the season and the way it is prepared. Dharmakīrti allows inference where there is no cause for variation. Two people can both speak without sharing all their mental qualities. For this application in Dharmakīrti’s commentary and the explanation by Karṇakagomin see \Go{refPe}{Pecchia (2009)}, pp. 179–180 nn. 53–57.}
\Note{1-22}{I.22}{Manorathanandin assigns the unseen self to the Vaiśeṣikas, consciousness in clay to the Cārvākas and a further example, curds in milk, to the Sāṃkhyas. The question presses each school on its own assumptions. Compare \Go{refER}{Eltschinger and Ratié} (2013, pp. 146–147, especially n. 99, and p. 151 n. 114), who bring out the power ascribed to earth.}
\Note{1-23}{I.23}{No tree, no śiṃśapā. No fire, no smoke. A thing’s nature ties the first pair together, cause and effect the second. Compare \Go{refGH08}{Gillon and Hayes} (2008, pp. 3, 14–16, 56–57), who take bhāvam first as the nature and then as the thing itself.}
\Note{1-24}{I.24}{The verse printed with Manorathanandin asks whether doubt about horses also raises doubt about livestock. His explanation instead asks whether a man without horses must lack cows. We read gomatāpi, “having cows too,” with Karṇakagomin (p. 75) and the Digital Sanskrit Buddhist Canon, for gamatāpi in Ono’s text. Compare the reversal in I.25.}
\Note{1-26}{I.26}{Once the tie between the properties is known, “Where there is no fire there is no smoke” need name no particular place. The verse printed with Manorathanandin ends in tadgatiḥ, “one grasps this.” The ending tadgateḥ in Dharmakīrti’s commentary explicitly gives the reason. The Tibetan does so too. On the two kinds of example in I.26–28 see \Go{refGH08}{Gillon and Hayes} (2008, pp. 15–18, 58–60).}
\Note{1-28}{I.28}{“Where there is smoke there is fire” recalls “Where there is no fire there is no smoke,” and conversely. Compare \Go{refSt22}{Steinkellner} (2022, pp. xx–xxi n. 34) on the definition of cause and effect in the accompanying prose.}
\Note{1-29}{I.29}{The Tibetan says “for proving something.” The Sanskrit specifies a denial. Dharmakīrti distinguishes proving absence from showing that we may treat a thing as absent. For the thing itself, non-perception under the right conditions already amounts to its absence. What remains to justify is how we treat it. We read yuktopalambhasya with the verse printed with Manorathanandin and the Digital Sanskrit Buddhist Canon.}
\Note{1-30}{I.30}{The three objects are the cause, the pervading property and the thing itself. I.4 distinguishes four ways of presenting the reason. Dharmakīrti and Manorathanandin pair the three objects with failure to perceive them, their opposites with perception. Another possibility is to perceive the effect of something incompatible with one of the three. The Digital Sanskrit Buddhist Canon lacks gati, “perception.” We follow the verse printed with Manorathanandin in reading itīyaṃ trividhoktāpy. The commentary also allows itīyaṃ trividhāpy uktā, with the same concession.}
\Note{1-31}{I.31}{Dharmakīrti calls I.31–32 a pair of intervening verses. They distinguish what binds the terms from the observations that help us recognize the bond. Manorathanandin applies “determining” to both alternatives. Even a reason that deviates may have gone unseen in dissimilar cases and been observed in similar ones. For the distinction between the tie and what fixes it see \Go{refIw}{Iwata} (2002, p. 244 n. 42), reporting \Go{refSt97Iw}{Steinkellner}’s reading of avinābhāvaniyama (1997, pp. 627 ff.). \Go{refSt09}{Steinkellner} translates both verses in “Further Remarks,” p. 197 n. 16. He takes both the relation and the nature to determine where the tie holds.}
\Note{1-32}{I.32}{\Go{refSt09}{Steinkellner} (“Further Remarks,” p. 197 n. 16) takes the first question to concern different properties of an effect and its cause. In the second, knowing that something is cloth does not tell us it is yellow. He gives the example of dyeing with saffron.}
\Note{1-33}{I.33}{Where the Tibetan has “just so,” the Sanskrit reads anya eva, “quite distinct.” Manorathanandin explains that the dyeing comes later than the cloth and has a different cause. Dharmakīrti also asks whether impermanence could arise later than the thing itself. He distinguishes this from becoming certain of impermanence later. See \Go{refGH08}{Gillon and Hayes} (2008, pp. 19–20, 62–65).}
\Note{1-34}{I.34}{Dharmakīrti describes the test. What was not perceived appears when the causes come together and fails to appear when even one is missing. This is how he identifies smoke as an effect of fire. If smoke could occur without fire, might it have another cause? Dharmakīrti considers this objection next. \Go{refGH08}{Gillon and Hayes} (2008, pp. 4, 21) take the verse to deny that fire could then be the cause and discuss the stronger consequence, no cause at all, in §34.2. On the test in the prose see \Go{refInami99}{Inami (1999)}, p. 135, quoted by \Go{refEl21}{Eltschinger (2021)}, p. 104 n. 42.}
\Note{1-35}{I.35}{“Always” applies to absence as well as presence. The first half recurs at II.180. See \Go{refSa}{Sakai}, “Dharmakīrti’s Interpretation of the Causelessness of Destruction,” pp. 193 n. 16, 195. The Digital Sanskrit Buddhist Canon and Manorathanandin read “and what occurs at certain times can arise.” We follow Dharmakīrti and Karṇakagomin (p. 102) in reading hi, “for,” and kādācitkatva, the fact of occurring only at certain times. Compare \Go{refEl21}{Eltschinger (2021)}, pp. 99–101 nn. 18–21, with the related discussion in the commentary.}
\Note{1-36}{I.36}{Manorathanandin on I.36 explains “Śakra’s head” as an anthill. In his account the smoke comes from an unnoticed fire there. Śakra is another name for Indra. \Go{refGH08}{Gillon and Hayes} (2008, pp. 4, 22) put the anthill directly in the verse.}
\Note{1-38}{I.38}{In his discussion of I.37 Dharmakīrti takes the cooperating causes together. Things that look alike need not be alike in the precise respect relevant to the inference. See \Go{refGH08}{Gillon and Hayes} (2008, pp. 23, 69–70). The Tibetan takes taddhetuḥ as “having that as cause.” Manorathanandin separates tad and hetuḥ, “that is the cause.” The Tibetan adds “This is a summary verse,” which occurs in the Sanskrit prose immediately following.}
\Note{1-39}{I.39}{The Digital Sanskrit Buddhist Canon has tadbhāve, “when it is present.” Dharmakīrti, Manorathanandin and the Tibetan require “when it is absent.” The longer reading also restores the meter. Dharmakīrti raises an objection. If being produced and being impermanent are really one, doesn’t the reason simply repeat part of the thesis? I.40–42 distinguish the ways we set one thing apart.}
\Note{1-40}{I.40}{Svabhāva does three jobs here. It means “by nature,” then each thing’s own nature, then things of its own kind, as Manorathanandin and the Tibetan explain. On I.40–41 see \Go{refBal14}{Balcerowicz} (2016, p. 439 and n. 7, his III.40–41). He makes being set apart the ground for being fixed in one’s own nature. We take the ablative svasvabhāvavyavasthiteḥ with Karṇakagomin (pp. 108, 110) in the opposite direction. For an English translation of I.40–91 with the commentary see \Go{refETMR18}{Eltschinger}, Taber, Much and Ratié (2018).}
\Note{1-41}{I.41}{Manorathanandin takes viśeṣa here as a particular. Karṇakagomin (pp. 111–112) takes it as a distinction within that particular. The same sound is produced by contrast with what is unproduced and impermanent by contrast with what is permanent. \Go{refBal14}{Balcerowicz} (2016, p. 439 and n. 7) takes the universals to apply to particulars. For a Digambara objection in Karṇakagomin’s account of I.40, see his pp. 445–446 n. 25.}
\Note{1-42}{I.42}{As Manorathanandin explains, we may know that sound is produced and still need proof that it is impermanent. In the following prose Dharmakīrti gives a reason why a thing does not merge with another. We take aparatva with Karṇakagomin (p. 115) to mean that the other would cease to be other. Compare \Go{refBal14}{Balcerowicz} (2016, pp. 439 and 444 with nn. 6 and 21), who has the first thing become another.}
\Note{1-44}{I.44}{Dharmakīrti on I.44 distinguishes what we see from what we take it to be. We see the distinctive form of the shell itself, yet take it for silver.}
\Note{1-46}{I.46}{Ruling out one mistaken attribution leaves others still to be ruled out. That is why a second inference can do work the first has left undone. Where the Digital Sanskrit Buddhist Canon and the verse printed with Manorathanandin say “one grasps everything,” Dharmakīrti and the Tibetan specify all the properties.}
\Note{1-47}{I.47}{The verse printed with Manorathanandin asks what further means of proof there is. Dharmakīrti asks what remains unproved. Karṇakagomin (p. 127) quotes that wording, and the Tibetan also has “unproved.”}
\Note{1-48}{I.48}{In Manorathanandin’s example the judgment “blue” excludes what is not blue. We need never have mistaken it for another color. The verse printed with him asks how cognition arising without a sign can have exclusion as its object. Dharmakīrti poses that question in the following prose. His verse and the Tibetan specify that no contrary aspect has been superimposed.}
\Note{1-50}{I.50}{The verse printed with Manorathanandin calls the objects “different exclusions.” His explanation applies this to judgments and words alike. The wording “that is why they have different ranges” follows Dharmakīrti’s commentary and the Tibetan.}
\Note{1-51}{I.51}{The verse printed with Manorathanandin does not name a word in the first line. His explanation, Dharmakīrti’s commentary and the Tibetan give the two alternatives, a single word or a single cognition.}
\Note{1-52}{I.52}{Manorathanandin includes the followers of Nyāya among those who hold this view. He gives being a substance as an example of a qualification. The verse printed with him speaks of grasping with certainty. The Sanskrit of Dharmakīrti’s commentary and the Tibetan begin with a concession to someone who holds the view.}
\Note{1-53}{I.53}{Dharmakīrti compares an owner and what is owned. We read upakāryasya ko bhedaḥ, “which of the qualifications it helps,” with the Digital Sanskrit Buddhist Canon. The Tibetan and Manorathanandin’s explanation support upakāryasya. The verse printed with him repeats “when grasped.” The electronic text of the autocommentary gives upakārasya ko bhedakaḥ, “what differentiates the help,” with an extra syllable.}
\Note{1-55}{I.55}{We read the plural upakārās with the Digital Sanskrit Buddhist Canon and ye, “which,” with Dharmakīrti’s commentary. The singular upakāras in the electronic text of the commentary would leave the plural “others” and “which” without an expressed noun. Karṇakagomin (pp. 138–139) and Manorathanandin understand the different capacities for helping.}
\Note{1-56}{I.56}{Karṇakagomin (pp. 139–140) makes the first cognition here a judgment. Compare the distinction between perceiving and judging at I.58.}
\Note{1-57}{I.57}{The verse printed with Manorathanandin speaks of the field where the contrary is superimposed. His explanation says that judgment does not occur there. Dharmakīrti and the Tibetan give the positive reason, then start a new question at “besides.” What perception grasps can appear to us even when we are uncertain about it. A judgment grasps just what it settles.}
\Note{1-58}{I.58}{Viśeṣa first means a particular, then a distinction. For pratyakṣaḥ, “perceptible,” in the electronic text of the autocommentary we read pratyayaḥ, “condition,” with the Digital Sanskrit Buddhist Canon and the verse printed with Manorathanandin. The Tibetan agrees. Karṇakagomin (p. 141) specifies a contributing condition. On the role of habit in the prose see \Go{refPe}{Pecchia (2009)}, p. 172 nn. 21–22. For the example of a woman seen in three different ways in the same prose passage see \Go{refH97}{Hayes} (1997, p. 9 n. 8). Hayes imagines an attractive woman. Karṇakagomin (p. 142) specifies a dead one. Dharmakīrti goes on to describe seeing someone who is both father and teacher. One thinks “Here comes my father” without thinking “Here comes my teacher.” \Go{refPr17}{Prueitt} (2017, n. 18) takes the condition itself as what we recognize. In Dharmakīrti’s example what we recognize is the one aspect for which the conditions are present.}
\Note{1-59}{I.59}{Manorathanandin’s text has “follow the ground” where the autocommentary gives “follow convention.” He identifies that ground as the convention itself. Karṇakagomin (p. 143) and the Tibetan also name convention.}
\Note{1-60}{I.60}{Consider the “of” in “the cowness of a cow.” Dharmakīrti uses “cow” and “cowness,” and Manorathanandin singles out the genitive. The Tibetan speaks of a difference in what is expressed, using a word for “other.” We follow leśa, “a little,” with Dharmakīrti. Manorathanandin explains the difference as slight, though the verse printed with him lacks that word. Compare \Go{refER}{Eltschinger and Ratié} (2013, p. 91 n. 140).}
\Note{1-61}{I.61}{One can say “a white cow.” Calling the cow white leaves it a cow. Calling its cowness white would be quite another matter. See Dharmakīrti and Manorathanandin on I.61.}
\Note{1-62}{I.62}{\Go{refTT26}{Tillemans} (“Dharmakīrti,” §2.2 n. 35) translates this verse under I.61. It begins bhedo ’yam, as here.}
\Note{1-63}{I.63}{Dharmakīrti compares pācakatva, “being a cook,” formed from the word for a cook, with pāka, “cooking,” formed from the root meaning “to cook.”}
\Note{1-64}{I.64}{On the view that a word denotes the bearer of a universal, the word expresses the universal first and reaches the individual through it. But in “a white cow,” it is the cow that is white. What would let “white” and “cow” pick out the same thing? The verse printed with Manorathanandin speaks of “that fault.” His explanation and Karṇakagomin (p. 153) identify the view at issue. The longer reading tadvatpakṣa names this view and fits the meter.}
\Note{1-67}{I.67}{Sanskrit dārāḥ is plural even for one wife, while ṣaṇṇagarī is a singular collective for six cities. The second question returns to the genitive of I.65. The Tibetan suggests a lack of real difference. The Sanskrit asks about difference and lack of difference, which Manorathanandin relates to plural and singular. \Go{refInami13}{Inami} (part 13, p. 92) translates I.67 and I.66 in that order. He takes “spaceness” as specifying what the nature of space is. We read ca, “and,” as joining two expressions.}
\Note{1-68}{I.68}{The verse printed with Manorathanandin begins with the second line here and ends by calling this cognition a “covering.” Dharmakīrti uses the noun in I.69 and explains it in his prose on I.70.}
\Note{1-69}{I.69}{The Sanskrit plays on “covers,” “covered” and “covering.” The electronic text of the autocommentary and Karṇakagomin (p. 166) give nānārthāḥ, the various things. The Digital Sanskrit Buddhist Canon and Manorathanandin give nānātvāḥ, their diversity. We follow the latter with the Tibetan. Dharmakīrti’s explanation on I.70 speaks of their differences being covered. Karṇakagomin (p. 168) too uses “diversity” in glossing this explanation.}
\Note{1-71}{I.71}{Dharmakīrti allows two readings of “another thing.” The same form cannot pass from a cognition into an external thing, or from one cognition into a second cognition of a different individual. The verse printed with Manorathanandin has vā, “or,” introducing the question as an alternative.}
\Note{1-73}{I.73}{Dharmakīrti on I.73 names the eye, the visible object, light and attention. All four contribute to a single act of seeing.}
\Note{1-75}{I.75}{Dharmakīrti asks how a changeless universal could contribute to an effect at one time more than at another. Manorathanandin stresses the other side of the difficulty. What never changes cannot receive help from other causes.}
\Note{1-76}{I.76}{Dharmakīrti explains in the prose on I.75 that experiencing the particular leaves a trace from which conceptual thought arises. The verse printed with Manorathanandin describes a thought that conceives that nature. His explanation instead places the thought after the grasp of the particular. We read grahād, “from grasping,” with the Digital Sanskrit Buddhist Canon. The longer grahaṇāt in the electronic autocommentary gives the same sense but adds a syllable.}
\Note{1-77}{I.77}{Karṇakagomin (p. 190) explains the test. Only what is capable of effective action enters into the examination.}
\Note{1-78}{I.78}{Dharmakīrti’s commentary gives yato … tena, “because … therefore.” The Tibetan also has “therefore.” Karṇakagomin (p. 190) explains tena as “through that form.” The Digital Sanskrit Buddhist Canon and the verse printed with Manorathanandin have “thus” and “and” in place of “because” and “therefore.”}
\Note{1-79}{I.79}{Manorathanandin gives the example of a blue lotus. We first take different things alike as lotuses, then distinguish a lotus from what is not blue. Both words apply to the same subject.}
\Note{1-80}{I.80}{The verse printed with Manorathanandin adds “those that do and do not produce that effect.” It moves the reference to reaching a real thing into the next stanza, where Dharmakīrti gives the condition for reaching it.}
\Note{1-81}{I.81}{Mistake a jewel’s gleam for the jewel and you can still find the jewel. Make the same mistake about lamplight and you cannot. Dharmakīrti gives both cases in the prose on I.75.}
\Note{1-82}{I.82}{Manorathanandin and Karṇakagomin (p. 191) explain pratāryate as “is brought into.” We take vyavahāram, “everyday usage,” as what things are brought into. The Digital Sanskrit Buddhist Canon and the verse printed with Manorathanandin make usage the subject.}
\Note{1-83}{I.83}{Manorathanandin on I.83 describes one lamp as giving light, dispelling darkness and burning the wick. Each description draws a different contrast.}
\Note{1-84}{I.84}{Karṇakagomin (p. 191) applies “we follow common usage” both to a word’s meaning and to the application of two terms to one subject.}
\Note{1-87}{I.87}{The one negative covers both verbs. Karṇakagomin (p. 192) repeats the negative before each and gives both verbs in the plural. We read bhidyante, “split,” with him, the Digital Sanskrit Buddhist Canon and the verse printed with Manorathanandin, for the singular bhidyate in the electronic autocommentary.}
\Note{1-88}{I.88}{Tasyaiva, “of that very thing,” could refer back to the object as conceived. Karṇakagomin (p. 192) and Manorathanandin both ask how we ascribe different properties to the particular and take the pronoun to refer to it.}
\Note{1-89}{I.89}{Manorathanandin hears an echo of Dignāga here. On his reading, the particular is what we take the object of thought to be. This does not make it what the thought actually grasps.}
\Note{1-92}{I.92}{The particular before us when we learn a word is no longer there when we use it. See Dharmakīrti on I.92.}
\Note{1-93}{I.93}{The verse printed with Manorathanandin and the Digital Sanskrit Buddhist Canon have abhidhākriyāḥ, “acts of naming.” Karṇakagomin (p. 194) quotes abhidhāyakāḥ, “expressions,” and explains this as “words.” Manorathanandin also speaks of words.}
\Note{1-94}{I.94}{Dharmakīrti gives examples in the prose on I.93. A universal will neither carry a load nor give milk. In the question about a direct link he takes sa, “it,” as the word. For Manorathanandin it is the individual. Both ask why the universal has to intervene. For these examples see also \Go{refEl07}{Eltschinger (2007)}, pp. 257–258 n. 174, on Dharmakīrti’s commentary. He quotes \Go{refFrw32}{Frauwallner (1932)}, pp. 275–276, and refers to \Go{refVO82}{Vora and Ōta (1982)}, pp. 16–19.}
\Note{1-96}{I.96}{The verse printed with Manorathanandin repeats “would act.” Dharmakīrti’s version instead names what is to be distinguished by the word, “this” as against “those.” Manorathanandin supplies that distinction in his explanation.}
\Note{1-98}{I.98}{The Tibetan mentions the individuals here and omits the example. All three Sanskrit texts begin with jñānādi, “cognition and the like.” Manorathanandin explains cognition as the first example of what these things can bring about. \Go{refD06}{Dunne} (2006, p. 502, and \Go{refD11}{2011}, p. 91) translates I.98–99ab with the commentary. He takes the words to set these things apart from those unable to perform the same action. He also translates part of the prose on I.98–99ab and Śākyabuddhi’s comment on it (\Go{refD20}{2020}, appendix 1, pp. 584–585).}
\Note{1-99}{I.99}{For Dharmakīrti, recognizing something as the same goes beyond spotting the same feature elsewhere. If two people carry the same staff in turn, we recognize the staff without taking one person for the other. The verse printed with Manorathanandin makes the comparison with what was seen before explicit. His explanation preserves “can” and “even,” as in Dharmakīrti’s verse.}
\Note{1-101}{I.101}{Read tadvattāniścaya as “certainty that it has that universal.” The same sounds could include aniścaya, “uncertainty,” but that would reverse what Manorathanandin, Karṇakagomin (p. 213) and the Tibetan say.}
\Note{1-104}{I.104}{The verse printed with Manorathanandin has sāmānyāt, “from the universal.” His explanation instead reads sāmarthyam, “capacity,” as do Dharmakīrti and Karṇakagomin (p. 215). Dharmakīrti has already raised an objection in the prose on I.103. We can still see colors when one is missing. Does that show the missing color contributes nothing when present?}
\Note{1-105}{I.105}{Dharmakīrti illustrates the objection with a weaver. A weaver may do without any particular loom and still need a loom. Karṇakagomin (p. 216) quotes anyatamāpekṣam, “depending on some individual.” The verse printed with Manorathanandin reads anyatamāpekṣyam. Dharmakīrti explains the dependence with ekāṃ kāṃcid apekṣya.}
\Note{1-107}{I.107}{Karṇakagomin (p. 224) quotes dhiyām and expands it as “of general cognitions.” The Tibetan also has a possessive construction. Manorathanandin and the Digital Sanskrit Buddhist Canon have dhiyā, “by cognition.” Dharmakīrti asks what we would say if there were only one appearance. We would say “the very same thing” instead of “alike.”}
\Note{1-108}{I.108}{Manorathanandin and the Tibetan make likeness the condition in the opening question. It is also possible to ask how things grasped in different cognitions can be alike. The second objection turns the proposed definition of likeness against the reply. \Go{refD11}{Dunne} (2011, pp. 95, 97) translates the objection beginning with nanu, “but,” and the reply at I.109, together with the accompanying explanations.}
\Note{1-111}{I.111}{The first line has no counterpart in the Tibetan verse here. The Digital Sanskrit Buddhist Canon and the verse printed with Manorathanandin give the full line ending in śrutiḥ, “a word.” In the autocommentary prose intervenes before śrutiḥ. The purpose of acting belongs with the convention in I.110. “A word” is the subject through I.112. Karṇakagomin (p. 230) and Manorathanandin read akāryakṛti separately, “in what cannot produce the effect,” referring to the cognition’s own image.}
\Note{1-112}{I.112}{The verse says a word contributes to avoiding what cannot produce the effect. The electronic text of the accompanying prose has a negative here, aṅgābhāvāt. The positive aṅgabhāvataḥ in the verse agrees with the Tibetan and Manorathanandin’s explanation, “because it is a cause.”}
\Note{1-113}{I.113}{The first sentence completes the account of the word in I.111–112. The objection begins in the second half of this verse.}
\Note{1-114}{I.114}{The objection is circularity. How can we know what to rule out as a non-tree before we know what a tree is? Manorathanandin names the followers of Jaimini.}
\Note{1-115}{I.115}{The Tibetan asks how non-trees could be known without grasping the meaning of “tree.” The Sanskrit adds a point of time, prāk, “beforehand.” Manorathanandin specifies “before the convention.”}
\Note{1-117}{I.117}{Karṇakagomin (pp. 235–236) reports a reading with two negatives, avidhāyāniṣidhyānyat, “without affirming or denying anything else.” He prefers a single negative. Pointing out the tree already affirms something. The speaker denies only that one first rules out something else to make that affirmation.}
\Note{1-119}{I.119}{The speaker and listener can each make this distinction before agreeing on a word. See Manorathanandin on I.119–121.}
\Note{1-120}{I.120}{Karṇakagomin (p. 239) carries “as if” through all three descriptions. In the third he takes the things that appear in thought to seem one in form with the things outside it. He takes svayam, “for himself,” with understanding after the convention is made. For Manorathanandin the speaker himself sees things that really differ as having one form.}
\Note{1-121}{I.121}{The verse printed with Manorathanandin describes a conceptual cognition. Dharmakīrti gives “grasping” here and calls the cognition conceptual in his prose. We follow Karṇakagomin (p. 239) and Manorathanandin in reading īkṣate, “sees,” for īkṣyate, “is seen,” in the electronic autocommentary.}
\Note{1-122}{I.122}{Dharmakīrti gives the example “Bring water in a pot” in his discussion of I.123. If cupped hands will do just as well, why say “in a pot”?}
\Note{1-123}{I.123}{Dharmakīrti allows the alternative to be a listener’s mistaken suspicion. No unknowable object need exist.}
\Note{1-124}{I.124}{The verse printed with Manorathanandin says “because that is set aside” where the autocommentary gives “having set it aside.” His explanation takes the latter construction. The Tibetan mentions a cause here, for which the Sanskrit has no separate word.}
\Note{1-125}{I.125}{Manorathanandin and Karṇakagomin (pp. 249, 251) attribute the saying to the Master, Dignāga. Karṇakagomin takes ca here as emphatic and explains sa cāyam as “that very one,” in agreement with the Tibetan.}
\Note{1-126}{I.126}{The verse printed with Manorathanandin speaks of something “bearing a distinction.” His explanation, like Dharmakīrti’s verse, says “qualified by something.”}
\Note{1-127}{I.127}{The electronic autocommentary has asan, “unreal.” We follow the Digital Sanskrit Buddhist Canon and both commentators in reading asau, “this,” referring to the difference. Karṇakagomin (p. 250) takes the preceding iti as giving the reason why the word does not do two jobs. Expressing a meaning already sets it apart from other meanings.}
\Note{1-128}{I.128}{We take anyathā as an invitation to suppose otherwise, with Karṇakagomin (p. 255). If the difference were this tree’s own form, another tree could not differ in the same way from non-trees. If it were a further thing, we would have to explain how this tree differs from that too. See Dharmakīrti and Manorathanandin on I.128.}
\Note{1-129}{I.129}{For instance, “impermanent” cuts off the association with permanence. See Manorathanandin on I.129.}
\Note{1-130}{I.130}{Dharmakīrti identifies the single support as an appearance in cognition.}
\Note{1-131}{I.131}{Karṇakagomin (p. 261) takes tena as “by the word ‘blue’” and sa as what is set apart from non-lotuses. In “blue lotus,” what “lotus” singles out falls under “blue” and we think of one thing. The pronouns could also refer to the two exclusions themselves. The verse printed with Manorathanandin says na bhāsate, “does not appear.” His explanation agrees with the positive ca bhāsate in the autocommentary.}
\Note{1-133}{I.133}{Manorathanandin takes “one real thing” here as the proposed universal, which on this account should be visible. The verse printed with him has sati tattve, “when the reality is there.” His explanation, like Karṇakagomin’s (p. 262), picks up sa and tatra of the autocommentary and locates what is distinguished in the thing.}
\Note{1-134}{I.134}{Karṇakagomin (p. 262) applies “that range over the general” specifically to cognitions. He takes “they” to mean words and conceptual thoughts. Manorathanandin reads the last clause differently, “since universals such as blueness cannot exist in a real thing.” Compare \Go{refTosaki02}{Tosaki} (1964, part 2, p. 82) on the first three quarters. He supplies Dignāga as the speaker on Karṇakagomin’s authority.}
\Note{1-135}{I.135}{Suppose a universal were identical with an individual. The universal would recur in a second individual, while the first individual would be absent from the second. See Dharmakīrti on I.135.}
\Note{1-136}{I.136}{In his commentary Dharmakīrti asks how words with different meanings could lead us to think of one object. Take “blue lotus” again. If each word names a separate universal, how do we understand the two as describing one thing? See Karṇakagomin, p. 264.}
\Note{1-137}{I.137}{The verse printed with Manorathanandin has bhāveṣu, “among things.” Karṇakagomin (p. 265) comments on bhedeṣu, “among distinct instances,” the wording in the autocommentary. \Go{refInami13}{Inami} (part 13, pp. 85–86 n. 24) translates I.137–138 and I.141–142. He takes the elders of I.138 to be people of good judgment.}
\Note{1-138}{I.138}{Manorathanandin takes bhāve to mean the particular. Karṇakagomin (p. 266) understands a universal existing as a real thing. Either way, each thing has a nature of its own. The verse printed with Manorathanandin makes this explicit with svasvabhāva, “each one’s own nature.”}
\Note{1-139}{I.139}{The names distinguish two animals of the same kind. The Tibetan uses descriptions, “spotted” and “tawny.” Karṇakagomin (p. 273) spells the first name Śāvaleya and explains the names as indicating offspring of two cows called Śavalā and Bahulā.}
\Note{1-140}{I.140}{The Tibetan appears to reverse the wording of the first claim. It says a difference in words requires a difference in what is meant.}
\Note{1-141}{I.141}{Dharmakīrti gives one list of these causes in the prose on I.142. They are the eye, form, light and attention. The verse printed with Manorathanandin speaks of the several factors in visual cognition. The autocommentary specifies their single result, as does the Tibetan.}
\Note{1-142}{I.142}{Compare II.102. In the commentary here Dharmakīrti explains how the one word “pot” can refer to several things that work together to hold water. See \Go{refInami13}{Inami, part 13}, pp. 85–86 n. 24, and \Go{refD20}{Dunne (2020)}, p. 576 and p. 589 nn. 20–21.}
\Note{1-143}{I.143}{The Tibetan rten can mean the support. Dharmakīrti gives the example of fruit in a bowl. What is in question is being supported, ādheyatā.}
\Note{1-144}{I.144}{Dharmakīrti treats the fruit as momentary. The bowl works with the preceding moment of the fruit to produce its next moment in the same place. The Tibetan agrees with the negative in na ādhāraḥ, “no support,” but reads rtags, “sign,” where the Sanskrit speaks of what is permanent.}
\Note{1-146}{I.146}{The fitness belongs to the thing’s own nature. Giving it that fitness means producing it with that nature. Compare \Go{refEl07}{Eltschinger} (2007, p. 192 n. 23), who translates I.146 and refers to \Go{refFrw33}{Frauwallner} (1933, p. 72) and \Go{refVe64}{Vetter} (1964, p. 103) for I.146–147.}
\Note{1-147}{I.147}{“Then” follows Manorathanandin. The same Sanskrit word tat could refer back to fitness, giving “How could an unchanging universal get that fitness from the individual that has it?” For Dharmakīrti’s conclusion in prose see \Go{refEl07}{Eltschinger} (2007, p. 194 n. 25).}
\Note{1-148}{I.148}{The verse printed with Manorathanandin reads akṣasya na bhavet, “there would be no preparation of the eye,” and specifies “cognition of it” in the next line. Dharmakīrti’s commentary speaks of the sense faculty.}
\Note{1-149}{I.149}{We read pradīpādiḥ prakāśakaḥ with Dharmakīrti’s commentary. The wording in the verse printed with Manorathanandin could make the lamp what is illuminated, but his explanation makes the lamp give the light.}
\Note{1-150}{I.150}{“New” may mean newly encountered or newly arisen. The example in I.152 concerns a newly made pot.}
\Note{1-151}{I.151}{For “what we saw” we follow dṛṣṭasya in Dharmakīrti’s commentary and the Tibetan. The verse printed with Manorathanandin has tatsato instead. His explanation speaks of what has the very nature of that one individual.}
\Note{1-152}{I.152}{Suppose a universal exists only in the individuals that have it. Where was potness at the site of a new pot before that pot was made? Dharmakīrti raises the question in the prose on I.151. \Go{refTT26}{Tillemans} (“Dharmakīrti,” §1.1 n. 7) takes the second time negatively too. Dharmakīrti’s own explanation separates asti paścāt, “it is there afterward,” from the next negative. Karṇakagomin (pp. 302–303) specifies the moment when the new individual has come into being. Where the Tibetan gives rgyu, “cause,” the Sanskrit has santatiḥ, “succession.”}
\Note{1-153}{I.153}{Dharmakīrti’s commentary and the Tibetan make the praise ironic. The text printed with Manorathanandin reads ayuktimat, “unreasonable.” Dharmakīrti calls this and the next stanza a pair of intervening verses.}
\Note{1-155}{I.155}{The Sanskrit plays on two related words, vyaktā, “made manifest,” and vyaktyā, “by an individual.” The verse printed with Manorathanandin puts “since it is the same” after “we should see it everywhere.” Dharmakīrti’s commentary puts it earlier. Both texts deny dependence on the individual.}
\Note{1-156}{I.156}{Dharmakīrti compares a lamp and the pot it reveals. Here the individual is supposed to reveal the universal, yet we are supposed to recognize the individual by way of the universal. The Tibetan and the verse printed with Manorathanandin say “not properly perceived.” Dharmakīrti’s commentary has sampratīyate, “is perceived,” preceded by the negative na.}
\Note{1-158}{I.158}{The universal of the action would explain the word “cooking.” We still call someone a cook when the cooking is over. The verse printed with Manorathanandin says the action is no ground for the word where Dharmakīrti says the action does not last. We read śabdakāraṇam, “cause of the word,” with the autocommentary, for śabdakāraṇāt, “from the cause of the word,” in the Digital Sanskrit Buddhist Canon and the verse printed with Manorathanandin. Manorathanandin confirms that the repeated negatives rule out the universal as the ground for the word.}
\Note{1-159}{I.159}{Dharmakīrti has in mind an act of cooking already past or still to come.}
\Note{1-160}{I.160}{Here the proposed universal belongs to the cook, as distinct from the universal belonging to the action in I.157–158. “From the outset” means from the moment the person comes into existence.}
\Note{1-161}{I.161}{The verse printed with Manorathanandin lacks nāpekṣā, “has no such need.” His explanation gives it, as do the verse and the explanation in Dharmakīrti’s own commentary. The next clause starts at atiśaye, “if there is a further gain.” Manorathanandin explains the challenge. On this account the agent would have to last beyond the moment of arising in order to act.}
\Note{1-162}{I.162}{Dharmakīrti marks this as a verse inserted in the course of his explanation. The word sā, “that,” points back to the closeness between individuals, as Manorathanandin makes clear.}
\Note{1-163}{I.163}{Manorathanandin attributes the objection to the Sāṃkhyas and gives the example of a seed and soil. How can they both produce the same sprout?}
\Note{1-164}{I.164}{Where the verse printed with Manorathanandin has vā, “or,” Dharmakīrti’s commentary has saḥ, “that very nature.” His explanation repeats the pronoun. The Digital Sanskrit Buddhist Canon has both words and an extra syllable.}
\Note{1-166}{I.166}{On the criterion in the first half see \Go{refEKT}{Eltschinger, Krasser and Taber} (2012, p. 68 n. 137).}
\Note{1-167}{I.167}{The verse printed with Manorathanandin puts api, “even,” after ātmanā, “in nature.” Dharmakīrti puts it after bhede, “in differing.” We take tena separately as “so,” as Manorathanandin does. In the prose between “That is their nature” and “But if there were no difference,” Dharmakīrti explains that each cause gets its nature from its own causes, in a series with no beginning. Compare his example of fire and water there, translated by \Go{refD11}{Dunne} (2011, pp. 107–108 n. 29).}
\Note{1-169}{I.169}{Dharmakīrti considers the objection that the dilemma of I.168 applies equally to exclusion.}
\Note{1-170}{I.170}{The Digital Sanskrit Buddhist Canon reads asty abhedo ’pi, “there is also something the same,” as in the Tibetan. In Dharmakīrti’s commentary the first api opens the question and the second means “also.” Karṇakagomin (p. 329) quotes the first api and explains the sense by “there is.”}
\Note{1-171}{I.171}{Where the Tibetan says “set apart from others,” the Sanskrit says “the others are ways it is set apart.” Manorathanandin takes “the others” to be its other properties.}
\Note{1-172}{I.172}{The first tat, “that,” points back to the particular. As in the verse printed with Manorathanandin and in the Tibetan, the very same thing is called both effect and cause.}
\Note{1-173}{I.173}{Manorathanandin explains the first half from the Sāṃkhya position that all things are alike as primal matter. Dharmakīrti’s explanation, Manorathanandin’s explanation and the Tibetan agree in setting sameness against difference. The verse printed with Manorathanandin repeats “sameness,” while the Digital Sanskrit Buddhist Canon repeats “difference.”}
\Note{1-175}{I.175}{The letters in akriyātaś can mean “because of inaction” or “hence inaction.” Dharmakīrti explains that difference is the reason for the failure to act, as in the Tibetan. Karṇakagomin (p. 332) explicitly makes difference the cause of inaction, though the preceding sentence in his text speaks of action.}
\Note{1-176}{I.176}{Manorathanandin explains the two extremes. If the particular is by nature universal, only the universal is left. If the universal is by nature particular, only the particular is left. Karṇakagomin (p. 333) introduces the second alternative by supposing that the two differ in some respect.}
\Note{1-180}{I.180}{In Manorathanandin’s example, if fire had the very nature of water, someone seeking water would go to fire too.}
\Note{1-181}{I.181}{“The shameless ones” is Dharmakīrti’s taunt. Manorathanandin identifies the targets as Digambara Jainas. Karṇakagomin (p. 339) concedes that they do not themselves say everything both has and lacks the nature of everything. The verse printed with Manorathanandin has ayuktam, “unreasonable,” in place of aślīlam, “unseemly.” Dharmakīrti uses both words in his explanation. For I.181–185 and the accompanying prose compare \Go{refBal}{Balcerowicz}’s conference preprint, §1.1, pp. 1–6, §§181.1–185.2. See also \Go{refBal14}{Balcerowicz} (2016, pp. 438 nn. 2–3, 442, 457, 469) on the polemic and the possibility that the doctrine took a different form at the time.}
\Note{1-182}{I.182}{Here “both” means the thing’s own form and the other thing’s form, as Manorathanandin explains. Karṇakagomin (pp. 340–341) also connects the example with the universal and the particular. The Tibetan says “Drink the curds.” The Sanskrit says “Eat,” which Dharmakīrti repeats in his explanation. Compare \Go{refBal14}{Balcerowicz} (2016, pp. 440 and 444 with nn. 11–12 and 20, his III.182), who translates dadhi as yogurt.}
\Note{1-183}{I.183}{The verse printed with Manorathanandin says “That very feature is absent elsewhere.” Dharmakīrti’s verse first identifies the feature with the curds, as do his explanation and the Tibetan. Karṇakagomin (p. 341) explains “elsewhere” as “in the camel” and param as “simply.” Manorathanandin takes param to mean “other,” as does \Go{refBal14}{Balcerowicz} (2016, p. 444 and n. 20). On that reading each thing is altogether other than the other one. The Tibetan ends with a further negative, “not other.”}
\Note{1-184}{I.184}{To combine two forms one must first distinguish them. Dharmakīrti and Karṇakagomin (pp. 341–342) ask how, on this hypothesis, one could ever make the distinction. The verse printed with Manorathanandin has tadabhedāt, “because those cognitions and words are undifferentiated,” for tadabhāvāt, “because those distinctions are absent.” \Go{refBal14}{Balcerowicz} (2016, pp. 447–448 and n. 29) takes the distinction to be between cognition and speech. For the subsequent prose on what things have in common and on words for absences compare his pp. 439–442, 448–450 and 457. At pp. 448–449, nn. 30–32, he takes nirupākhyāḥ to be particulars beyond the reach of words. Here we understand the question to concern absences, such as the absence of heat in Karṇakagomin’s explanation (pp. 342–343). Even without a common nature, some things can have the same effect.}
\Note{1-185}{I.185}{In the intervening discussion Dharmakīrti asks how we could deny that a pot is here without thinking of its absence here. The verse printed with Manorathanandin has dravyābhāvāt, “for lack of a substance,” and adds ataḥ, “therefore.” His explanation speaks of the lack of a form of its own. We follow him and Karṇakagomin (p. 347) in taking te, “they,” as words for absences. \Go{refFr12}{Franco} (2012, p. 60 n. 35) gives te ’to vyavacchedavācakāḥ and understands te as “for you,” referring to the person addressed. Only in the following prose does Dharmakīrti extend the conclusion to all words.}
\Note{1-186}{I.186}{Dharmakīrti returns to the question of I.39–42. Calling something an effect implies that something else acted to produce it. Saying that it exists adds no such qualification.}
\Note{1-187}{I.187}{The verse printed with Manorathanandin asks “How is that existence proved?” We read na, “not,” with the Tibetan and Dharmakīrti’s own question at 93,17–18. His “failure of particulars to recur” in the second line also appears in Manorathanandin’s explanation, although the verse printed there says “because there is no recurrence, given the difference.”}
\Note{1-188}{I.188}{Upādāna here means a qualification. Manorathanandin imagines someone who wants to establish the existence of primal matter. Proving only that something exists would get that person nowhere.}
\Note{1-189}{I.189}{We read bhavet, “would be,” with the verse printed with Manorathanandin and with Karṇakagomin, p. 350. Ono’s transcription has bhavad. In his commentary Dharmakīrti distinguishes proving that there is fire in a given place. Smoke goes with fire wherever we find it. The place specifies where to infer fire without making that fire a special kind that occurs nowhere else.}
\Note{1-191}{I.191}{Dharmakīrti gives “not having bodily form” as a property of the second kind. The mere denial of bodily form needn’t commit us to the existence of anything.}
\Note{1-192}{I.192}{In Dharmakīrti’s explanation these are two ways to express a single connection. Wherever the sign occurs, the property it establishes occurs too. Where that property is absent, so is the sign. The verse printed with Manorathanandin has svanivṛttau, “when it is itself absent,” and omits “or,” as does the Tibetan. See also Karṇakagomin, p. 357, on tasya ayam, “this … that.”}
\Note{1-193}{I.193}{Dharmakīrti on I.193 and I.195 explains that things arise from their own causes already liable to perish. No further cause makes them perish. Compare \Go{refSa}{Sakai (2011–2012)}, pp. 188–189, nn. 4–5, on the expression for causelessness, and pp. 196–198, nn. 25 and 28, on the commentary.}
\Note{1-194}{I.194}{In the verse printed with Manorathanandin the abundance of causes is raised as an objection. His explanation adds that a cause may still be missing. Dharmakīrti’s own version states the reply directly.}
\Note{1-195}{I.195}{Dharmakīrti calls this an intervening verse. He distinguishes a proposed cause that may meet an obstacle from the full set of causes immediately preceding the effect.}
\Note{1-196}{I.196}{The verse printed with Manorathanandin has eva, “indeed,” for eṣa, “this,” referring to perishing. The Tibetan supports eṣa. Manorathanandin’s hammer produces potsherds. Does it also produce the pot’s absence? We take asmāt to introduce the inference, since Dharmakīrti sees no relevant difference between cases. “Elsewhere than in that case” is also possible. Compare \Go{refEl07}{Eltschinger (2007)}, p. 202 n. 49, on the supposed cause’s lack of power.}
\Note{1-197}{I.197}{Dharmakīrti explains bhāva here as a thing’s own nature. The verse printed with Manorathanandin says “that inference is of just two kinds.” The Tibetan, like the verse in Dharmakīrti’s commentary, marks the inference with “so.”}
\Note{1-198}{I.198}{Dharmakīrti explains pravṛtti, “activity,” here as the use of words. Refraining from saying a thing exists leaves open the question whether it exists. To settle it we might, for instance, know that we would have perceived the thing had it been there. See I.203.}
\Note{1-199}{I.199}{If a treatise has no occasion to discuss something, its silence tells us nothing about that thing’s existence. At I.339 Dharmakīrti will grant for argument’s sake that a text has universal scope. See \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 75–76, nn. 162 and 167, on the connection.}
\Note{1-201}{I.201}{We read abhāvasya, “absence,” with Dharmakīrti’s commentary and the verse printed with Manorathanandin. The Digital Sanskrit Buddhist Canon text lacks the initial a, reversing the sense and leaving the line a syllable short. The cause must be absent at the time the effect would arise. Dharmakīrti allows that what we call the effect may still be there after its cause is gone.}
\Note{1-202}{I.202}{Dharmakīrti and Manorathanandin both apply the proviso to the two cases. The second turns on pervasion. If there are no trees, there is no śiṃśapā, since every śiṃśapā is a tree.}
\Note{1-203}{I.203}{The verse printed with Manorathanandin has the noun anupalambha, “non-perception.” His explanation, like the verse in Dharmakīrti’s commentary, uses anupalabdha, “unperceived,” of the thing itself.}
\Note{1-205}{I.205}{We read dharmaḥ, “property,” with Dharmakīrti’s commentary and Manorathanandin. Vācaspati, Nyāyavārttikatātparyaṭīkā, p. 453, and the Digital Sanskrit Buddhist Canon text have dharmī, “subject.” The meaning does serve as a subject in I.206. Manorathanandin illustrates the three cases with cloth, a hare’s horn and primal matter. \Go{refTi98}{Tillemans} (1998, pp. 117–118, nn. 13–14) translates I.205–206 and explains the third case by distinguishing existence in thought from existence outside it. \Go{refFr12}{Franco (2012)}, pp. 58–59, nn. 24 and 30, questions this example. Perhaps the point is that I.206 still leaves us free to ask whether primal matter exists. \Go{refY85ii}{Yaita} (“On anupalabdhi,” II, 1985, pp. A1–A5) translates I.205–212 with the commentary. At I.205 he takes the threefold property to belong to the word’s object. We follow Karṇakagomin (p. 384) and Manorathanandin in taking the object itself as the property here.}
\Note{1-206}{I.206}{Vācaspati, p. 453, has bāhyānupādāne, “no external basis,” for bhāvānupādāne, “no basis in a real thing.” Dharmakīrti’s example is what we have in mind when we say “primal matter.”}
\Note{1-207}{I.207}{Dharmakīrti calls this verse and the next a pair of summaries. Manorathanandin points to the incompatible properties different schools ascribe to the same thing.}
\Note{1-209}{I.209}{Absence in general is beyond dispute. The question is whether what we call “primal matter” has a basis in reality. To ascribe absence to primal matter we must at least allow “primal matter” as a subject.}
\Note{1-210}{I.210}{\Go{refY85ii}{Yaita} (part II, p. A13 n. 29) questions whether hi gives a reason here. We read “for” with the Tibetan and the explanations of Karṇakagomin (p. 387) and Manorathanandin.}
\Note{1-211}{I.211}{Dharmakīrti asks what can relieve the cold. The thought of a fire cannot warm us. We divide arthakriyā and asamarthasya, “incapable of effective action,” as in Hemacandra’s Pramāṇamīmāṃsāvṛtti, p. 25. Both Sanskrit commentaries and the Tibetan make the negative clear. The Tibetan speaks of several people without specifying their sex. For discussion of the second question see \Go{refD11}{Dunne} (2011, p. 106 nn. 13–14) and \Go{refYi}{Yiannopoulos} (2020, p. 9 n. 17).}
\Note{1-212}{I.212}{The teacher of reasoning is Dignāga, whom Manorathanandin here calls the Master. Dharmakīrti explains the failure to establish a real basis in terms of non-perception. We read ukto with dharmaḥ, “property,” as does Karṇakagomin (p. 388). The verse printed with Manorathanandin gives uktā, agreeing with asiddhiḥ, “failure to establish.” \Go{refY85ii}{Yaita} (part II, p. A14 n. 37) cites Śākyamati’s report that other commentators took the participle as feminine.}
\Note{1-213}{I.213}{Could the silence of scripture show that something doesn’t exist? Dharmakīrti replies that even a speaker who says something may be mistaken. See I.336–339. For an English translation of I.213 see \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 75 n. 162. \Go{refEl07}{Vincent Eltschinger} translates I.213–268 and Dharmakīrti’s commentary into French in Penser l’autorité des Écritures (2007), pp. 217–385. See pp. 217–218 for this verse.}
\Note{1-214}{I.214}{“We call it inference because we find the same freedom from deception in the word of someone reliable.” This line precedes I.214 in the Tibetan, the Digital Sanskrit Buddhist Canon text and the text printed with Manorathanandin. Dharmakīrti quotes it in the preceding discussion and uses it again in I.216. \Go{refEl07}{Eltschinger (2007)}, p. 219 n. 10, identifies it as Dignāga’s Pramāṇasamuccaya II.5ab. The three tests here decide what deserves examination. Examining a crow’s teeth, says Dharmakīrti, serves no purpose. See I.334, Eltschinger, pp. 219–221, and \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 70 nn. 144–145.}
\Note{1-215}{I.215}{We read abādhanam, “absence of refutation,” with Manorathanandin and Karṇakagomin, p. 393. Ono’s transcription has abādhakam, “not refuting,” but Dharmakīrti’s explanation immediately uses the noun. Manorathanandin takes the last words to refer to what the teaching says. \Go{refEl07}{Eltschinger (2007)}, pp. 221–224, especially n. 22, takes them to refer to what perception and inference can each test. Inference can be independent of scripture or draw on its premises. If desire is itself wrongdoing and gives rise to wrongdoing, can ritual bathing put an end to it? All that we can settle in these ways must stand the test. Compare \Go{refER}{Eltschinger and Ratié}, p. 33 n. 117, \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 43 n. 48 and pp. 63–64 nn. 129–131, and Dunne on the commentary at 109,3–4, cited through \Go{refKr12}{Krasser} by \Go{refFrancoXu}{Franco, “Xuanzang’s Silence,”} p. 121.}
\Note{1-216}{I.216}{The Master, Dignāga, calls this inference. Dharmakīrti’s explanation supplies the comparison with the teaching’s reliability in other cases. \Go{refEl07}{Eltschinger (2007)}, pp. 224–225, supplies a comparison with inference. The verse in Dharmakīrti’s commentary reads parokṣe ’pi, “even about matters out of sight,” with the Tibetan. These matters lie beyond ordinary inference as well. The Digital Sanskrit Buddhist Canon text and the verse printed with Manorathanandin have niṣiddhāpi, “though denied.” On that reading the name “inference” is used even though it does not strictly apply.}
\Note{1-217}{I.217}{Dharmakīrti has in mind the four truths. Manorathanandin pairs suffering with its origin and the ceasing of suffering with the way to bring it about. On either account in I.216–217, says Dharmakīrti, we rely on the teaching for want of a better guide to action. We can still go wrong. This limit on our grounds for trust needn’t limit what the teacher knows. Compare II.31, \Go{refEl07}{Eltschinger (2007)}, pp. 225–227, the translated terms and gloss by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 14 and nn. 25–27), and \Go{refFrancoXu}{Franco, “Xuanzang’s Silence,”} pp. 121–122 and 131.}
\Note{1-218}{I.218}{Manorathanandin includes the Nyāya school among those who appeal to a speaker’s ability to see and report things as they are. The verse printed with his commentary has pratyetuṃ śakyaḥ, “could be recognized.” His explanation uses jñātum, “to know,” as does the verse in Dharmakīrti’s commentary. On I.218–219 see \Go{refEl07}{Eltschinger (2007)}, pp. 227–230, and \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 75–76 n. 164.}
\Note{1-219}{I.219}{We divide anyadoṣā nirdoṣatā with Manorathanandin, who applies durbodhā, “hard to know,” to both alternatives. The Tibetan makes the contrast explicit. \Go{refEl07}{Eltschinger (2007)}, p. 229, takes durlabha to mean that the means of knowledge cannot be found. His n. 63 qualifies “hard to know.” Ordinary people cannot tell the difference, though those with extraordinary powers of knowledge can. Dharmakīrti points out that someone can deliberately vary what they do and say.}
\Note{1-220}{I.220}{We take “all” with “defilements,” as Manorathanandin does. He takes “someone” to mean a particular stream of mind. The verse in Dharmakīrti’s commentary could also give a general rule for everything that grows weaker or stronger. Dharmakīrti compares a flame. The verse printed with Manorathanandin separates śritaḥ, “subject to,” from “decrease and increase” and gives it a different ending from the genitive śritām read here. For āsravāḥ, “defilements,” compare Jayanta, Nyāyamañjarī II, p. 449. Ono’s transcription has āśravāḥ. See \Go{refEl07}{Eltschinger (2007)}, pp. 230–232.}
\Note{1-221}{I.221}{The effort would be to bring the faults back. Manorathanandin asks who would try to imagine a snake once they had seen that what they took for a snake was a rope. These lines recur at II.210cd–211ab. See \Go{refEl07}{Eltschinger (2007)}, pp. 232–235, especially n. 77, and his discussion of the mind’s inclination in “\Go{refEl18}{Compassion},” translated by Raynald Prévèreau, pp. 55–56 n. 63.}
\Note{1-222}{I.222}{Jāti means both “kind” and “birth.” Dharmakīrti spells out the move from “I” to “mine.” We take tatra with Manorathanandin to mean “when one holds this view.” \Go{refEl07}{Eltschinger (2007)}, pp. 236–237, especially n. 96, takes it to point to what one regards as oneself or one’s own. \Go{refTa}{Taber}, “Dharmakīrti, svataḥ prāmāṇyam, and Awakening” (p. 87 n. 30), citing Eltschinger, speaks of the view that there is a person. See also \Go{refER}{Eltschinger and Ratié}, p. 4 nn. 10–12, for the lines up to “ignorance.”}
\Note{1-223}{I.223}{Dharmakīrti allows several contributing conditions. He singles out the one whose removal puts an end to the faults. We read ata eva, “for that very reason,” with his commentary and Manorathanandin’s explanation. The verse printed with the latter has atra eva, “right here,” paired with “elsewhere.” \Go{refEl07}{Eltschinger} (2007, pp. 237–239) takes ata eva to introduce the conclusion. In their later translation \Go{refER}{Eltschinger and Ratié} (p. 5 n. 16) supply two sūtras as the contexts and leave ata eva untranslated.}
\Note{1-224}{I.224}{Manorathanandin identifies the speakers as followers of Jaimini. The speech in question is the Veda. The proposed inference rules out the effect by ruling out its cause. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 239–240, and \Go{refTa}{Taber}’s account, p. 84.}
\Note{1-225}{I.225}{Manorathanandin identifies those who reply as Buddhists. As \Go{refEl07}{Eltschinger (2007)}, p. 240 n. 112, reports, Śākyabuddhi and Karṇakagomin take Dharmakīrti himself to be speaking through others. We read satyatva, “truth,” to match “falsity” above, with the Tibetan, Manorathanandin, Karṇakagomin, p. 405, and Jayanta’s parallel in the Nyāyamañjarī I, p. 435. Ono’s transcription has satyārtha, “true in meaning.” In his commentary Dharmakīrti allows a further possibility. Without people to fix their meaning, the words might mean nothing at all. See Eltschinger, pp. 240–243, \Go{refTa}{Taber}, p. 84 n. 20, and I.291.}
\Note{1-226}{I.226}{Even if people had no part in producing the words, they would still have a part in fixing their meaning. See \Go{refEl07}{Eltschinger (2007)}, pp. 242–244.}
\Note{1-227}{I.227}{Manorathanandin illustrates the proposal. Convention might reveal a preexisting relation as a lamp reveals a pot. He takes asamarthā, “pointless,” with anyakalpanā, “supposing something else.” Dharmakīrti distinguishes the link between words and the speaker’s intention from the convention that tells us of that link. See \Go{refEl07}{Eltschinger (2007)}, pp. 244–250, and, for the later discussion at 113,23–25, \Go{refSt22}{Steinkellner (2022)}, p. xviii n. 29. Compare I.328 and \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 60–61 n. 119.}
\Note{1-228}{I.228}{Manorathanandin asks how anyone seeking heaven could act if the statement that the Agniṣṭoma sacrifice leads there could also convey the opposite. Sanskrit sambhavaḥ marks a possibility. The Tibetan simply says that the words make the opposite meaning apparent. See \Go{refEl07}{Eltschinger (2007)}, pp. 250–252.}
\Note{1-229}{I.229}{We understand the first line to concern the relation in I.227. \Go{refEl07}{Eltschinger (2007)}, pp. 252–254, supplies the Veda. The verse printed with Manorathanandin has a locative, “if it is not made by a person.” Dharmakīrti’s version makes that very claim the object of the pointless supposition. On the second line see \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 59 n. 113, and I.336.}
\Note{1-230}{I.230}{An elephant washes off the mud and smears itself with it again, says Manorathanandin. People have been left out of the relation between word and meaning only to be called back to fix the convention. The verse printed with him and the Tibetan say “like an elephant’s bath.” We read idam, “this,” with the verse in Dharmakīrti’s commentary. See \Go{refEl07}{Eltschinger (2007)}, pp. 254–255.}
\Note{1-231}{I.231}{The first line can grant that words themselves are permanent. Between the two lines, the verse text printed with Manorathanandin and the Digital Sanskrit Buddhist Canon text add “What is permanent cannot be helped, and what does nothing is no support.” Dharmakīrti makes this point in his prose. The Tibetan goes straight to the relation formed in thought. See \Go{refEl07}{Eltschinger (2007)}, pp. 256–259, and \Go{refSt22}{Steinkellner (2022)}, p. xviii n. 29, on the explanation at 115,24–116,2.}
\Note{1-232}{I.232}{On the assumption that words are permanent, how could a word go from having no relation to a new thing to having one? See Dharmakīrti’s explanation and \Go{refEl07}{Eltschinger (2007)}, pp. 259–262.}
\Note{1-233}{I.233}{Where the verse in Dharmakīrti’s commentary and the Tibetan say “like a universal,” the verse printed with Manorathanandin has sammataḥ, “accepted.” His explanation gives both, “if it is accepted that, as with a universal, it does not perish.” See \Go{refEl07}{Eltschinger (2007)}, pp. 262–263.}
\Note{1-234}{I.234}{Could a support make a permanent relation manifest? Consider what happens when light makes a pot visible. In the next moment the pot arises capable of producing a cognition of it. We read “causes that produce a cognition” with Dharmakīrti and Karṇakagomin, pp. 422–423. The verse printed with Manorathanandin has jñānotpādena, “by the arising of cognition.” \Go{refEl07}{Eltschinger (2007)}, pp. 191–192 n. 22 and 263–264, also joins the beginning of I.235 to this verse.}
\Note{1-235}{I.235}{We read kṛtaḥ with the Digital Sanskrit Buddhist Canon text and “done” in the Tibetan. The verse in Dharmakīrti’s commentary and the one printed with Manorathanandin have kutaḥ, “from where?” Manorathanandin asks where any benefit could come from. Karṇakagomin, p. 423, asks what benefit has been conferred. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 263–266.}
\Note{1-236}{I.236}{The proviso comes from Dharmakīrti’s explanation. We should then see three things. He goes on to ask whether a relation beyond the senses could be inferred, as a sense faculty can be inferred from its effects. The Tibetan ends “there is no other thing.” The Sanskrit has gatiḥ, “way,” and Dharmakīrti explains why the alternatives are exhaustive. See \Go{refEl07}{Eltschinger (2007)}, pp. 266–273.}
\Note{1-237}{I.237}{Following \Go{refEl07}{Eltschinger (2007)}, pp. 273–274 n. 235, we adopt Karṇakagomin’s division of the two questions (p. 429). Dharmakīrti explains sat, “what exists,” first, then takes dravya, “substance,” to mean a thing’s own nature. Manorathanandin takes “an existing substance” as the subject of both questions. Eltschinger also reports a third reading in Śākyabuddhi, asking first about a dependent thing as a relation and then about a third thing causing a union. If a third thing joined two others, what would join it to them?}
\Note{1-238}{I.238}{Manorathanandin asks why the same sounds in a different order fail to convey the same meaning. Heard one after another, the sounds are taken together in thought as a word. See I.301 on order and III.494–495 on how many moments it takes to hear even a short sound. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 275–281 and 207–208 n. 63, the latter on nirarthaka, “without meaning.”}
\Note{1-239}{I.239}{Dharmakīrti questions both the premise and the inference. People do name makers of the mantras. Would we dismiss reports of the authorship of poems in the same way? And even when no one remembers who made something, a person may have made it. What others repeat here is the argument itself. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 281–286, especially nn. 266 and 270.}
\Note{1-240}{I.240}{Manorathanandin applies the argument to the teacher, the teacher’s teacher and so on. See \Go{refEl07}{Eltschinger (2007)}, pp. 286–287, nn. 288–289.}
\Note{1-241}{I.241}{The others are those who recite the work. Its composer is a different person. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 287–288.}
\Note{1-242}{I.242}{The verse in Dharmakīrti’s commentary puts “from that” first and “no different” later. The Tibetan, the Digital Sanskrit Buddhist Canon text and the verse printed with Manorathanandin put “no different” first and finish with “is understood to arise from that.” Dharmakīrti’s own explanation speaks more generally of fuel. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 288–290.}
\Note{1-243}{I.243}{The comparison is between Vedic and ordinary speech. We follow \Go{refEl07}{Eltschinger (2007)}, pp. 290–291, especially p. 290 n. 302, in taking the resemblance to explain why no difference has been shown. In Karṇakagomin, pp. 443–444, the resemblance seems to explain why the reasons fail. He also considers reasons drawn from what all cases of reciting the Veda share. Dharmakīrti compares a traveler’s fire (see Eltschinger, pp. 291–294). Whether lit from a flame or started by rubbing fire sticks, it needs fuel. Being a traveler’s fire doesn’t establish that it came from an earlier flame.}
\Note{1-244}{I.244}{Dharmakīrti compares children playing in the dirt. A practice could always have been learned by watching earlier generations and still depend on people. See \Go{refEl07}{Eltschinger (2007)}, pp. 309–311. The conclusion here concerns the absence of a first recitation.}
\Note{1-245}{I.245}{“Barbarians” renders mleccha, a disparaging term for outsiders. Dharmakīrti gives denial of the unseen efficacy of a rite and of another world as examples of disbelief. Manorathanandin adds denial of the fruits of karma. The Sanskrit reads santati, “continuous succession.” Tibetan rgyu, “cause,” differs by one final letter from rgyun, “continuity.” See \Go{refEl07}{Eltschinger (2007)}, pp. 312–314.}
\Note{1-246}{I.246}{The change of supposition comes from Dharmakīrti’s explanation between the two lines. He first grants the claim for all these practices, then tries restricting it to the statements of the Veda. Even in a single sentence, roots and suffixes can each have more than one meaning. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 314–317.}
\Note{1-247}{I.247}{The same question arises for single words. Dharmakīrti asks what we hear in the name Devadatta over and above its successive sounds. See \Go{refEl07}{Eltschinger (2007)}, pp. 317–323, on the scope of vākya, “sentence,” here.}
\Note{1-248}{I.248}{Dharmakīrti’s example is attributing the nature of a lion to a young man. The very act of attributing meaning would already involve a person. See \Go{refEl07}{Eltschinger (2007)}, pp. 323–324.}
\Note{1-249}{I.249}{See \Go{refEl07}{Eltschinger (2007)}, pp. 324–325, on the consequence that each part would itself be a complete statement.}
\Note{1-250}{I.250}{Manorathanandin identifies the indivisible sentence with the sphoṭa, a single unit supposed to become manifest through a sequence of sounds. Where the Tibetan uses the same verb twice, the Sanskrit distinguishes hearing, śruti, from grasping, gati. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 325–329.}
\Note{1-251}{I.251}{The Sanskrit can also be read as saying that an unobstructed perception is possible. As Manorathanandin explains, if something permanent could be perceived even once, its nature would always allow it. Dharmakīrti adds that nothing could block this power without changing its nature. See \Go{refEl07}{Eltschinger (2007)}, pp. 333–340, especially n. 468.}
\Note{1-252}{I.252}{The verse printed with Manorathanandin has uktiḥ, “a statement,” in place of astu, “let it be.” We follow the concession in Dharmakīrti’s commentary, Manorathanandin’s explanation and Karṇakagomin, p. 475. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 340–342.}
\Note{1-253}{I.253}{Manorathanandin takes sarveṣām, “of all,” to mean all sounds. Karṇakagomin, p. 478, applies it to the listeners, in agreement with the Tibetan “by all.” Dharmakīrti’s explanation includes both. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 342–344, especially n. 504.}
\Note{1-254}{I.254}{The verse distinguishes preparing a sound to be heard from preparing the ear to hear it. Where Dharmakīrti’s version has hi, “indeed,” the verse printed with Manorathanandin and the Digital Sanskrit Buddhist Canon text have syāt, “there might be.” The Tibetan states a condition, “if the sense is prepared.” Dharmakīrti’s explanation makes the same assumption. Compare Karṇakagomin, p. 479, and \Go{refEl07}{Eltschinger (2007)}, pp. 344–345.}
\Note{1-255}{I.255}{What matters about the hubbub is that we hear the sounds simultaneously. Dharmakīrti contrasts the successive notes of a flute. See \Go{refEl07}{Eltschinger (2007)}, pp. 345–348.}
\Note{1-256}{I.256}{The same syllables can also be divided as śraddhā iyam, giving two exclamations, “That’s a matter of faith! This goes too far!” We take śraddheyam, “to be believed,” with the Tibetan and Manorathanandin’s explanation. The verse printed with him has avivakṣitam, “not intended,” for atibahv idam, “this is too much.” Compare \Go{refEl07}{Eltschinger (2007)}, pp. 348–349.}
\Note{1-257}{I.257}{Dharmakīrti speaks of the other speakers stopping, as do Manorathanandin and Karṇakagomin, p. 482. We take the other sounds to have ceased, as does \Go{refEl07}{Eltschinger (2007)}, pp. 349–352. The line can also mean “while the other sounds remain.” The people would then have fallen silent but their sounds, assumed permanent, would still exist.}
\Note{1-258}{I.258}{How could sounds heard one after another make a whole expression manifest? If any one part did it on its own, the others would serve no purpose. Dharmakīrti also asks whether we need a separate whole to understand a hand signal made up of successive movements. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 352–357.}
\Note{1-259}{I.259}{Dharmakīrti’s examples are agni, “fire,” and gagana, “sky.” If there is only one a and one g, and a must precede g, we could say the first word but never the second. The Tibetan has no clear equivalent for vākyam, “sentence,” which Dharmakīrti repeats in his explanation. See \Go{refEl07}{Eltschinger (2007)}, p. 181 §6.0 and pp. 357–360.}
\Note{1-260}{I.260}{Think of a line of ants for order in space and of a seed followed by a sprout for order in time. See I.251ab and I.253ab for the separate objections to impermanence and failure to pervade all space. \Go{refEl07}{Eltschinger (2007)}, pp. 360–362, prints a negative with “impermanent” on p. 361, but his next paragraph and n. 564 agree with Dharmakīrti’s explanation of the two alternatives.}
\Note{1-261}{I.261}{We read nityavyaktinirākṛteḥ, “because manifestation of what is permanent has been ruled out,” with the verse printed with Manorathanandin and Karṇakagomin, p. 491. Ono’s transcription ends the word in -taḥ. Manorathanandin points to I.234–235, Karṇakagomin to the discussion of a universal at I.146–147. For karaṇānām, “of the organs,” the Digital Sanskrit Buddhist Canon text has kāraṇānām, “of the causes.” As at I.259, the Tibetan has no clear equivalent for “sentence.” See \Go{refEl07}{Eltschinger (2007)}, pp. 190–192 and 362–366, especially n. 567.}
\Note{1-262}{I.262}{The lamp lets us see a pot already there. The potter makes the pot. Dharmakīrti explains that an earlier stage of the pot needn’t have had the capacity to produce the present perception. Sanskrit svajñānena means “through cognition of it,” here the lamp. The Tibetan rab shes pas leaves this less clear. Compare \Go{refEl07}{Eltschinger (2007)}, p. 190 n. 19 and pp. 366–371.}
\Note{1-263}{I.263}{Light by itself is no guarantee we will see a pot. See \Go{refEl07}{Eltschinger (2007)}, pp. 371–374.}
\Note{1-264}{I.264}{On this proposal the organs of speech would have to produce the very absence of an obstacle. Dharmakīrti denies that an absence can be an effect. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 373–375.}
\Note{1-265}{I.265}{Manorathanandin’s example is a potter who, on the same reasoning, would simply make a pot manifest. We read śabdāviśeṣāt, “because there is no difference from sounds,” with the Tibetan and Karṇakagomin, p. 503. A short vowel in the Digital Sanskrit Buddhist Canon text gives “because of a difference.” The verse printed with Manorathanandin says “all producers” for “all causes.” See \Go{refEl07}{Eltschinger (2007)}, pp. 375–377.}
\Note{1-266}{I.266}{Manorathanandin illustrates the argument about use with a cutting tool. Only something already there can be put to use, it is claimed. The proof needs an example in which the very same thing persists. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 377–381 and 197–201.}
\Note{1-267}{I.267}{The first sentence concludes the discussion of permanence. Now suppose that a sound’s manifestation is our cognition of it. Dharmakīrti appeals to the other side’s acceptance of cognition as a quality of a person, to perception and to inference. We take pratyakṣapratīta, “known by perception,” as a unit with Manorathanandin and Karṇakagomin, pp. 508–509. The Tibetan can also be read as listing a fourth ground, common acceptance. \Go{refEl07}{Eltschinger (2007)}, pp. 381–383, n. 649, reports that Śākyabuddhi finds this ground implicit.}
\Note{1-268}{I.268}{The Tibetan gsal bar can mean “clearly.” The Sanskrit sphoṭena refers back to the argument about the indivisible verbal unit, the sphoṭa. Karṇakagomin, p. 509, quotes I.247cd on a unit distinct from sounds. Manorathanandin points to I.250cd on its indivisibility. See \Go{refEl07}{Eltschinger (2007)}, pp. 383–385, especially n. 651.}
\Note{1-269}{I.269}{\Go{refSa}{Sakai (2011–2012)}, p. 197 n. 27, translates the opening reason. See also \Go{refTosaki02}{Tosaki (1964, part 2)}, p. 98, on the first line and the commentary, in his discussion of III.44. Dharmakīrti asks whether the perishing fire produces is distinct from the wood or identical with it. He takes the second case at I.273. The electronic text with Manorathanandin lacks the line about seeing the wood. The verse in Dharmakīrti’s commentary, the Digital Sanskrit Buddhist Canon text and the Tibetan include it. Compare Jñānaśrīmitra, Kṣaṇabhaṅgādhyāya 1.4, p. 135.}
\Note{1-270}{I.270}{The Tibetan ’di yis gives “by this.” With Dharmakīrti’s own explanation we read asya, “of this,” referring to the wood.}
\Note{1-272}{I.272}{Two negatives meet in na amaraṇatvataḥ. The first rejects the comparison. The second distinguishes the killer from Caitra’s death. The Tibetan expresses just the latter. Dharmakīrti compares the killer to the fire. For Caitra to live again it is his death that would have to cease.}
\Note{1-273}{I.273}{We read sattvāt, “since it exists,” with the verse in Dharmakīrti’s commentary. The Tibetan and the verse printed with Manorathanandin suggest “since it does not exist,” perhaps referring to a separate perishing. The Digital Sanskrit Buddhist Canon text has tattvāt, possibly “because they are identical.” Both commentaries and Karṇakagomin, p. 518, explain that the wood already exists before the fire reaches it.}
\Note{1-274}{I.274}{Dharmakīrti denies the existence of a separate thing called perishing. Only a real thing can be permanent or impermanent. Compare I.195 and \Go{refSa}{Sakai (2011–2012)}, pp. 195–196, nn. 22 and 24.}
\Note{1-275}{I.275}{The opening negative in abhāvanāśitva applies to the whole expression “things perish.” See Karṇakagomin, p. 520. Dharmakīrti explains that the thing itself lasts only a moment. No further thing called “perishing” has to act on it.}
\Note{1-276}{I.276}{The text with Manorathanandin spells out two negatives. The thing needs nothing else to perish, a-parāpekṣa, and the state is said to have no cause, avasthā ahetuḥ. The Tibetan confirms both. Compare \Go{refER}{Eltschinger and Ratié}, pp. 89–90 n. 139, who state explicitly that it is an error to take the state as separate.}
\Note{1-277}{I.277}{The alternatives are those of I.269 and I.273. Dharmakīrti denies that the thing acquires a further property called perishing. He distinguishes a simple denial from one that implies an affirmation of something else. Compare \Go{refER}{Eltschinger and Ratié}, pp. 92–93 nn. 142–143.}
\Note{1-278}{I.278}{We take vidhi as “activity,” with \Go{refER}{Eltschinger and Ratié}, pp. 94–95 n. 145, especially subnote a, on the first line. Dharmakīrti explains that coming into being requires something that comes into being. Karṇakagomin, p. 526, makes the connection explicit. “Affirmation” is also possible, as in the discussion of denial just before this. The verse printed with Manorathanandin and the Digital Sanskrit Buddhist Canon text end in na, “not.” We read api, “even,” with Dharmakīrti’s commentary, Karṇakagomin, p. 530, and Jñānaśrīmitra, Kṣaṇabhaṅgādhyāya 1.4, p. 139.}
\Note{1-279}{I.279}{We read the passive apekṣyeta, “would be depended on,” with the verse in Dharmakīrti’s commentary. The verse printed with Manorathanandin has apekṣeta, “would depend.” For vidyeta, “if there were,” we follow the latter text and Karṇakagomin, p. 531, where Ono’s transcription has vidyata.}
\Note{1-281}{I.281}{Manorathanandin explains resistance as preventing something else from arising in the same place. A pot does this, a cognition does not. The proposed exception to perishing includes sound, assumed here to have no origin.}
\Note{1-282}{I.282}{Dharmakīrti asks what would distinguish causes that produce perishable things from causes that produce imperishable ones. Manorathanandin takes the comparison to concern things that are produced. But what about things said never to have arisen? Karṇakagomin, pp. 533–534, points to Dharmakīrti’s further argument, which applies to both cases. Consider things that were once known but are no longer known. If their very nature enables them to produce cognition, how could they stop doing so while remaining just as they were?}
\Note{1-283}{I.283}{Dharmakīrti considers the claim that a word’s fitness to convey meaning is something distinct from the word. Compare the argument about relations at I.231–237.}
\Note{1-284}{I.284}{Dharmakīrti’s example is a lamp under which a blue lotus looks different from the way it really is. The utterance at issue is the Veda. Compare \Go{refTa}{Taber (2015–2018)}, pp. 81–82 and 84–85, who names it in the translation and cites Karṇakagomin for details about color.}
\Note{1-285}{I.285}{After nityebhyo we can hear vastusāmarthyāt, “by real power,” or avastusāmarthyāt, which could suggest a lack of real power. The Tibetan, Manorathanandin’s explanation and Karṇakagomin, p. 538, support the first division. How could an unchanging word produce a cognition at one time and fail to produce it at another? Compare \Go{refTa}{Taber}’s discussion, p. 82 and n. 14.}
\Note{1-286}{I.286}{Dharmakīrti gives space as an example of something held to be permanent. Manorathanandin instead takes “there” to refer to an uttered word. The Tibetan has “some … from that” where all three Sanskrit texts give tatra kevalam, “there … only.” See \Go{refTa}{Taber}, p. 82.}
\Note{1-287}{I.287}{The proposed conclusion is that the utterance is true. The reason is that it is unmade. The speaker claims that every false utterance is made. See \Go{refTa}{Taber}, pp. 82–83, nn. 15–17, and p. 85.}
\Note{1-288}{I.288}{The verse printed with Manorathanandin lacks anukte, “unless stated.” His explanation includes it, as do the verse in Dharmakīrti’s commentary and the Tibetan. Dharmakīrti gives impermanence as a property shared by opposites. It applies both to what follows immediately on effort and to what does not. Compare \Go{refTa}{Taber}, p. 83 n. 19.}
\Note{1-289}{I.289}{We follow Manorathanandin in taking sarvataḥ to cover all dissimilar cases. \Go{refTa}{Taber}, pp. 83–84 n. 19, takes it with the failure to perceive in any way. Dharmakīrti points out what may escape an observer because of its nature or its distance in space or time. Here the question is whether every false utterance is one that someone made.}
\Note{1-290}{I.290}{Manorathanandin expressly requires certainty about all three features. Co-presence concerns similar cases, co-absence dissimilar ones, and the third feature concerns the subject under discussion.}
\Note{1-291}{I.291}{We read ato ’nvayī, “therefore has co-presence,” with Dharmakīrti’s commentary, the Tibetan and Karṇakagomin, p. 546. The electronic text with Manorathanandin twice has ananvayī, “lacks co-presence.” If the opposite is simply the absence of the property to be proved, ruling out that absence establishes the property. But ruling out a false meaning would still leave open a third possibility for the Veda. The words might have no meaning at all. See Karṇakagomin, pp. 548 and 551, and compare I.225 and \Go{refTa}{Taber}, pp. 83–84, especially n. 20.}
\Note{1-292}{I.292}{Dharmakīrti imagines someone undertaking to secure a particular result for whoever uses the mantra in the prescribed way. The verse printed with Manorathanandin has kāryadarśanam, “seeing a result,” where his explanation supports kāryasādhanam, “bringing about a result.” He takes anyathā, “otherwise,” to mean using the mantra differently. Dharmakīrti’s version has anyatra, “elsewhere.”}
\Note{1-293}{I.293}{Manorathanandin takes dependence on the ritual to show that the mantra lacks power on its own. Dharmakīrti asks what power the ritual could have to change anything permanent. The verse printed with Manorathanandin has apekṣyate, “is required,” where his explanation agrees with apekṣaṇe, “if it depends on something,” in Dharmakīrti’s version and the Tibetan.}
\Note{1-294}{I.294}{We read yadīdṛśī as yadi īdṛśī, “if it is such,” with the Tibetan and Karṇakagomin, p. 556. Dharmakīrti opens his explanation with the same “if.” Ono’s transcription divides yad īdṛśī. “Everyone” includes the sponsor of the sacrifice and anyone else.}
\Note{1-295}{I.295}{Dharmakīrti argues that calling one person a Brahmin and another a Śūdra establishes no difference in their natures that would make a mantra work for only one of them. Someone laying down a convention could draw such a distinction. The position of na could suggest “not by convention,” but the Tibetan and both Sanskrit explanations put the negative with the appeal to the mantra’s own power.}
\Note{1-297}{I.297}{Dharmakīrti argues that the listener, too, plays a causal part in the cognition of the mantra. We read śrotuḥ, “of the listener,” with the Digital Sanskrit Buddhist Canon text and the verse printed with Manorathanandin. Ono’s transcription has śrotaḥ.}
\Note{1-298}{I.298}{Manorathanandin distinguishes recitation with a slight movement of the organs of speech from recitation by thought alone.}
\Note{1-299}{I.299}{The first reply, missing in the Tibetan, concerns thoughts about what the words mean. We read te ’pi, “they too,” with the verse in Dharmakīrti’s commentary and the Digital Sanskrit Buddhist Canon text. This gives the quarter an extra syllable. The verse printed with Manorathanandin has the metrically regular te, “they.” His explanation and Karṇakagomin, pp. 563–564, include “too.”}
\Note{1-300}{I.300}{Dharmakīrti distinguishes the sound heard by the ear from the general form that appears in thought. A convention that treats them as one can cover mental recitation too.}
\Note{1-301}{I.301}{The Sanskrit reads saro rasa iti. Allowing for the changes in sound where the words meet, the pair is saraḥ, “lake,” and rasaḥ, “taste.” The sounds s and r exchange places. The Tibetan gives the meanings in reverse order. For this illustration compare \Go{refEl07}{Eltschinger (2007)}, p. 204 §6.4.1 and pp. 207–208 n. 61.}
\Note{1-302}{I.302}{In saraḥ the thought that produces s gives rise to the thought that produces a. The listener hears a as following s. See Dharmakīrti on I.304, Karṇakagomin, pp. 567–568, and \Go{refEl07}{Eltschinger (2007)}, pp. 205–206 n. 55, on this verse and the next.}
\Note{1-303}{I.303}{Apaṭu here means “slow.” The Tibetan likewise describes hearing that is not quick. Karṇakagomin, p. 568, explains the bearing of slow pronunciation on hearing the individual sounds. Keeping their order in memory requires remembering the first sound as well.}
\Note{1-304}{I.304}{We follow Karṇakagomin, pp. 567–568 and 571, and \Go{refEl07}{Eltschinger (2007)}, pp. 206–207, nn. 56–60. The two parts of taddhetugrāhicetasām refer to the speaker’s thoughts and the listener’s cognitions. The sounds themselves are successively effects in relation to the first and causes in relation to the second. We read varṇeṣu, “in the speech sounds,” with Dharmakīrti’s commentary and Manorathanandin’s explanation. The verse printed with the latter has varṇe hi.}
\Note{1-305}{I.305}{We read padaṃ padam, “word by word,” with the verse in Dharmakīrti’s commentary. The other Sanskrit versions have pade pade with the same force. Karṇakagomin, pp. 571–572, takes the producer here to be the thought itself. When a single conception takes in the successive sounds, different sequences convey different meanings. See \Go{refEl07}{Eltschinger (2007)}, pp. 207–208, nn. 61–63.}
\Note{1-306}{I.306}{Where we read “comes from the person who arranges them,” the verse printed with Manorathanandin repeats the words about cognitions from I.304. His explanation explicitly says “from the person.” Dharmakīrti contrasts the order of mountain ranges in space and of seed and sprout in time. We can’t reverse those orders at will. See \Go{refEl07}{Eltschinger (2007)}, pp. 208–209, nn. 64–66.}
\Note{1-307}{I.307}{Even a fire whose fuel we cannot see requires fuel. Compare I.242. Manorathanandin and Karṇakagomin, p. 573, include the sequences in the Veda. \Go{refEl07}{Eltschinger (2007)}, pp. 209–212, translates Dharmakīrti’s explanation here.}
\Note{1-308}{I.308}{Dharmakīrti asks how someone could tell in advance which sequence of sounds would counteract poison. He takes this as an example of knowledge of what is out of sight. The verse printed with Manorathanandin says more generally “people who compose sequences.” We keep mantrākhya, “called mantras,” with his explanation, the verse in Dharmakīrti’s commentary and the Tibetan.}
\Note{1-309}{I.309}{The verse printed with Manorathanandin has mantravidaḥ, “those who know mantras.” The Tibetan supports tantravidaḥ, “those who know the tantras,” in the verse in Dharmakīrti’s commentary.}
\Note{1-310}{I.310}{The Tibetan gsal ba yin suggests “is made clear.” All three Sanskrit texts read nirākṛtam, “is refuted,” as both Sanskrit commentaries confirm.}
\Note{1-311}{I.311}{What would rule out one person’s having a capacity others lack? They may all have minds and senses and be able to speak, yet differ in this respect. Dharmakīrti calls this doubt about co-absence. Compare II.142–143, III.92–94 and \Go{refPe}{Pecchia (2009)}, p. 181 n. 61 and pp. 182–183 nn. 65–68.}
\Note{1-312}{I.312}{Vincent Eltschinger, Helmut Krasser and John Taber translate I.312–340 with Dharmakīrti’s commentary in \Go{refEKT}{Can the Veda Speak? (2012)}, pp. 33–78. See p. 33 nn. 1–3 here. In his comment on I.313 Dharmakīrti imagines the Vedic words themselves calling out to the Brahmins. His asmākam, “our,” helps distinguish the pronoun naḥ before iti from the two negatives na in this verse.}
\Note{1-313}{I.313}{The verse printed with Manorathanandin opens with sa ekaḥ, “that one,” as in the Tibetan. His explanation instead has tatra ekaḥ, “one among them,” as in Dharmakīrti’s commentary. He gives Jaimini as an example. If he could know what the Veda means where the senses cannot reach, why rule out another person’s acquiring such knowledge through practice? Compare \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 33–34, nn. 4–5 and 9–12.}
\Note{1-314}{I.314}{The verse printed with Manorathanandin has pramāṇam avisaṃvādi, which can describe a statement as itself a reliable means of knowledge. We read pramāṇasaṃvādi with Dharmakīrti’s commentary and Karṇakagomin, pp. 586–587. The next verse repeats it. The question is whether perception or another means could independently confirm what the interpreter says. Compare \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 34–36, nn. 15–19.}
\Note{1-315}{I.315}{Tatkṛtaṃ vacaḥ can mean “words made by that person.” We follow the interpretation in \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 37 n. 24. Manorathanandin glosses kṛta with saṃskṛta. Karṇakagomin, p. 588, explains the act as declaring that a means of knowledge supports the meaning of the statement. The interpreter thus vouches for an interpretation of the Vedic words.}
\Note{1-316}{I.316}{See \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 38 nn. 26–27, on how the proposed test would commit the other side to recognizing just such a knower.}
\Note{1-317}{I.317}{The Sanskrit plays on three forms of one root, vetti, “knows,” vedayati, “makes known,” and Veda, “knowledge.” \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 39–53, identify parallels to I.317–320 in the Pramāṇaviniścaya II.35–38. See p. 39 nn. 28–31 on this verse.}
\Note{1-318}{I.318}{Dharmakīrti contrasts pouring ghee into the fire with eating dog meat. What could rule out the latter interpretation if there were no speaker whose intentions governed the words? The verse printed with Manorathanandin and Jayanta’s quotation in the Nyāyamañjarī II, pp. 220–221, have śavamāṃsa, “flesh of a corpse.” Manorathanandin’s explanation instead has śvamāṃsa, “dog meat,” as do the Tibetan, Karṇakagomin, p. 591, and the Siddhiviniścayaṭīkā, p. 654. For other forms of this familiar injunction see \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 40–41, especially n. 35.}
\Note{1-319}{I.319}{See \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 44–45, nn. 52–55, on the proposal to settle the meaning by ordinary usage.}
\Note{1-320}{I.320}{In ordinary speech heaven is a place and Urvaśī a celestial nymph. Manorathanandin gives the rival senses as unsurpassed joy unmixed with pain, and a fire stick or a vessel. \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 49–53, nn. 77–78, 84 and 88–89, point to a ritual in which the priest addresses the lower fire stick as Urvaśī. They could not trace this interpretation to an explicit Mīmāṃsā passage. They take “other words” to refer to explanatory passages. Dharmakīrti asks how such passages could help if their meaning were equally unsettled.}
\Note{1-321}{I.321}{We read dviṣṭakāmitam with Dharmakīrti’s explanation and the Tibetan. The other Sanskrit versions have dviṣṭha in the first part, which could suggest two positions. Dharmakīrti asks how the same thing can be both hated and wanted. On I.321–323 and the parallel in the Pramāṇaviniścaya II.40–42 see \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 53–55, especially nn. 89–92.}
\Note{1-322}{I.322}{The Tibetan asks “What ground is there?” twice. The Sanskrit first states the objection, “There is no ground,” then turns it back on the objector as a question. \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 54, put the objection as a condition.}
\Note{1-323}{I.323}{See \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 54–55, on usage itself as the source of doubt.}
\Note{1-324}{I.324}{Dharmakīrti marks this as an intervening verse. We divide anyathā asambhava-abhāvāt with the Tibetan. Karṇakagomin, p. 603, explains the double negative. The division anyathā sambhavābhāvāt would suggest that there was no other possibility. On I.324–329 and the parallel in the Pramāṇaviniścaya II.45–50 see \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 55–61, especially n. 98 here.}
\Note{1-325}{I.325}{A man who credits a stump with giving directions still gives them himself. Dharmakīrti compares him to Jaimini attributing his own interpretation to the Veda. We follow the Tibetan in taking sthāṇu as a stump. \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 56–57, nn. 100–105, take it as a post.}
\Note{1-326}{I.326}{The second question grants for argument’s sake that a meaning is fixed. Who could know which one? We supply “meanings” with Manorathanandin and Karṇakagomin, p. 605. The Tibetan speaks of determining the speaker’s intention. Sanskrit vacana refers to a statement of it, as Manorathanandin explains. \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 57–58, nn. 106–108, give the restrictions themselves as an example of what lies beyond the senses.}
\Note{1-327}{I.327}{Dharmakīrti explains that convention reveals what the speaker intends. Manorathanandin says it reveals how the meaning is restricted. Compare \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 58–59, nn. 111–114.}
\Note{1-328}{I.328}{The Tibetan spells out what convention reveals. Its extra phrase corresponds to Dharmakīrti’s prose just before the last question, “a particular nature through convention.” Compare \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 59–61, nn. 115–119.}
\Note{1-329}{I.329}{Dharmakīrti calls this an intervening verse, as he did at I.324. See \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 61 n. 120.}
\Note{1-330}{I.330}{With \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 61–62, nn. 121–124, we take yasmāt to look back to the difficulties just raised. The new argument drops the requirement that no person made the text. Manorathanandin attributes it to earlier Mīmāṃsakas. Dharmakīrti gives the example in a different form, with fire as a remedy for cold. The other statements at issue are ones whose truth we cannot check directly.}
\Note{1-331}{I.331}{Manorathanandin identifies the teacher as Dignāga. Dharmakīrti’s commentary supplies the fruits and rice. As at I.14, śeṣavat describes an inference that leaves open whether the reason can occur without what it is meant to prove. \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 62–63, nn. 125–127, take the resemblance of the fruits to be one of color.}
\Note{1-332}{I.332}{Dharmakīrti has in view a permanent self acting in succession and universals held to be directly perceptible. He asks how an unchanging cause could begin to act with outside help, how a support sustains a finished thing and how something else makes it perish. Compare I.340 on agency, \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 65–69, nn. 133–141, and \Go{refER}{Eltschinger and Ratié}, pp. 18–20, nn. 78 and 80–81, on the opening phrase and its explanation.}
\Note{1-333}{I.333}{The Tibetan gsal ba suggests a clear object. All three Sanskrit versions read vyastagocaram, an object that has been ruled out. For the other test Dharmakīrti cites the claim that a fire offering cleanses wrongdoing. Manorathanandin asks how the rite could remove the effect while desire and the other causes remain. See I.215 and \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 65 and 69–70, nn. 133 and 142–143.}
\Note{1-334}{I.334}{The man who declares the Veda true is the one who argued from the example of fire at I.330. As at I.214, the question is how the statements fit together, what end they serve and whether they offer suitable means to that end. In Dharmakīrti’s story a wife caught by her husband reproaches him for trusting his own eyes more than he trusts her. Compare Karṇakagomin, p. 610, and \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 65 and 70–72, nn. 144–151.}
\Note{1-335}{I.335}{A single true utterance is enough for the proposed test. See \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 72–73, nn. 152–154. \Go{refFrancoXu}{Franco, “Xuanzang’s Silence,”} pp. 134–136, translates the second half of this verse as quoted by Kamalaśīla, taking ekam as one word. Here Dharmakīrti’s own explanation speaks of one statement. Prajñākaragupta has a similar saying about someone who thinks a great deal.}
\Note{1-336}{I.336}{A speaker’s intention can produce the sound even when the thing spoken of is absent. Compare I.213 and II.1–2. \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 73 n. 156, explain the causal force of vaktari, “in the speaker.”}
\Note{1-337}{I.337}{The proposal would make a thing the indirect cause of the words, through seeing it and wanting to speak. Dharmakīrti asks how different teachings could then describe one and the same sound as both permanent and impermanent in the same respect. Compare \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 74 nn. 157–161.}
\Note{1-338}{I.338}{The verse printed with Manorathanandin and the Digital Sanskrit Buddhist Canon text have a second “not” before the verb. With the verse in Dharmakīrti’s commentary we take the sentence to contain a single denial, as in Manorathanandin’s explanation. Compare \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 75–76, nn. 162–164, who emphasize the practical purpose of seeking guidance.}
\Note{1-339}{I.339}{This returns to I.198–200. Even granting that scripture covers everything, Dharmakīrti denies that the failure of perception, inference and scripture can settle the absence of a remote object. We read asat-niścaya, “certainty of absence,” with the Digital Sanskrit Buddhist Canon text and the verse printed with Manorathanandin, supported by the Tibetan and Dharmakīrti’s explanation. Ono’s asaṃniścaya would give “uncertainty.” The Sanskrit makes non-perception the subject. The Tibetan says “by non-perception.” Compare \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 76–77, nn. 165–168.}
\Note{1-340}{I.340}{This closing verse appears in the Sanskrit with Dharmakīrti’s commentary and in the Tibetan. The Digital Sanskrit Buddhist Canon text and the electronic text with Manorathanandin end at I.339. The Sanskrit leaves the agent unspecified. Compare the permanent person in I.332. \Go{refEKT}{Eltschinger, Krasser and Taber}, pp. 77–78, nn. 169–175, report that Śākyabuddhi understands a permanent self or the like. Karṇakagomin, pp. 618–619, takes kasyacit to refer to the holder of a view, such as a follower of Nyāya, and the view to be that Īśvara is the maker. He illustrates the fourth sign by the boast “I am a Brahmin” whatever one’s conduct, and the fifth by fasting. He takes the loss of discernment to qualify dullness itself. The Tibetan applies it to the person. \Go{refER}{Eltschinger and Ratié}, pp. 18–19, nn. 77–79, quote the translation by Eltschinger, Krasser and Taber. For both readings of the second sign see also \Go{refK11}{Kataoka} (2011, part 2, p. 25), quoted by \Go{refH16}{Ham} (2016, p. 95 n. 180).}

\bookmark[dest=notes2,level=1]{II   Establishing a means of knowledge}%
\PageHead{notes2}{Notes on chapter II}{Establishing a means of knowledge}
\renewcommand{\RightName}{Notes\quad Establishing a means of knowledge}
\Note{2-1}{II.1}{Manorathanandin allows that we may never act on the cognition or that an obstacle may intervene. What matters is the capacity for effective action, such as burning or cooking. Both Sanskrit commentaries quote śābde, “in cognition from words,” where Ono’s text has śabde, “in a word.” The Tibetan favors śābde. Prajñākaragupta also allows cognition of a sound. Compare \Go{refHay}{Hayes (2004)}, pp. 9–11, and \Go{refTa}{Taber}, pp. 78–79 n. 3. The draft by Hayes counts the two opening verses first. His verses 3–59 correspond to II.1–57, but his translation leaves out the second half of II.53. See also Hayes (\Go{refH97}{1997}, p. 2, his 1.3) on inference as a guide to action.}
\Note{2-2}{II.2}{Manorathanandin takes this to be the mind of the speaker intending to say something, as does \Go{refHay}{Hayes (2004)}, p. 11. Prajñākaragupta says the intended meaning appears in the listener’s mind. So too \Go{refF97r}{Franco} in his review of Jackson, p. 117. For Jackson’s account of why he orders the clauses differently, see \Go{refJ97}{his reply}, pp. 139–140. On inferring the intention from its expression compare \Go{refEKT}{Eltschinger, Krasser and Taber}, p. 59 n. 113, and \Go{refTa}{Taber, p. 78}.}
\Note{2-3}{II.3}{Manorathanandin gives the example of thinking “This is a pot” after seeing it. In this case the judgment merely repeats what sight has already given us. Compare \Go{refHay}{Hayes (2004)}, pp. 12–13, and \Go{refTa}{Taber}, p. 78. Hayes (\Go{refH97}{1997}, p. 9, PV 1.5) takes dhī as thought. He applies the first half to recollection of past lives (p. 7 n. 7).}
\Note{2-4}{II.4}{For Manorathanandin a cognition with the form of blue is itself the apprehension of blue. Having an eye by itself guarantees no such apprehension. Compare \Go{refD04}{Dunne}’s rendering of II.4abc (2004, p. 268), quoted in \Go{refYi}{Yiannopoulos (2020)}, p. 216 n. 94. On the distinction between knowing the form of a cognition and knowing whether it is a means of knowledge, see \Go{refHay}{Hayes (2004)}, pp. 12–13, and \Go{refTa}{Taber}, pp. 78–81.}
\Note{2-5}{II.5}{Manorathanandin offers two readings. Success in action can settle a doubt about a cognition. Or everyday practice itself supplies the standard by which we count a cognition as a means of knowledge. The two definitions require each other. Seeing a second moon may be new, but it deceives us. Compare \Go{refTa}{Taber}, pp. 77–81, 95, and \Go{refHay}{Hayes (2004)}, pp. 13–15. On II.4d–5a see also \Go{refF97r}{Franco’s review of Jackson}, pp. 115–116, and \Go{refJ97}{Jackson’s reply}, pp. 138–139. Jackson reconsiders how to render the Tibetan commentary on establishing validity.}
\Note{2-6}{II.6}{Manorathanandin and Prajñākaragupta both supply “a means of knowledge” in the objection. \Go{refF97r}{Franco’s review of Jackson}, p. 118 n. 10, likewise takes II.5d–6a as an objection. \Go{refHay}{Hayes (2004)}, pp. 15–16, takes the inclusion of cognition of the general as an assertion. His explanation brings out a qualification also found in Manorathanandin. An inference can teach us something new about a particular, for instance that it is impermanent.}
\Note{2-7}{II.7}{Dharmakīrti is commenting on Dignāga’s salutation to the one who “has become a means of knowledge.” For Manorathanandin the Blessed One makes the four truths known without deceiving and so meets both tests. Compare \Go{refFrancoXu}{Franco, “Xuanzang’s Silence,”} p. 131 nn. 44–45. The Tibetan and one explanation by Prajñākaragupta take tadvat as “possessing that.” Prajñākaragupta also reads bhūtokti as speaking the truth. \Go{refHay}{Hayes (2004)}, pp. 16–17, understands sādhana as the proof required for the Buddha’s authority. Here II.34 points to what made him a means of knowledge.}
\Note{2-8}{II.8}{The verses printed with both Sanskrit commentaries have vastusaṃgateḥ, “agreement with the thing.” We read vastusadgateḥ with the Digital Sanskrit Buddhist Canon text, in keeping with the Tibetan and both commentators’ explanations. The last phrase is singular in Ono’s text and Prajñākaragupta’s explanation. The text printed with Manorathanandin, the Tibetan and \Go{refHay}{Hayes (2004)}, pp. 19–20, use the plural, “cognitions arising in sequence.”}
\Note{2-9}{II.9}{For Manorathanandin the last clause concerns an impermanent series that supposedly needs no means to make it a means of knowledge. Prajñākaragupta considers a lord supposed to be impermanent. He also offers another reading, that there is no means of knowing that such a lord exists. He returns to this reading after II.20. See \Go{refMo}{Moriyama (2021)}, p. 76, and \Go{refMo22}{(2022)}, p. 156. Compare \Go{refHay}{Hayes (2004)}, pp. 19–20.}
\Note{2-10}{II.10}{These are proposed signs of an intelligent maker. Both commentators take sthitvā pravṛtti as activity after rest. They allow a role for intentional action. A pot, though, offers no example of a single permanent maker. Manorathanandin says it is the very property to be proved that is missing from the example. Compare \Go{refHay}{Hayes (2004)}, pp. 20–22, and \Go{refMo}{Moriyama (2021)}, p. 77 with n. 2. On intention in Manorathanandin see \Go{refPe}{Pecchia}, p. 183 n. 69.}
\Note{2-11}{II.11}{Manorathanandin imagines seeing a pot made and then finding another of that shape without seeing its maker. The Sanskrit names the person directing the work, where the Tibetan speaks of the direction. Prajñākaragupta also allows “of that kind” to qualify the person. Compare \Go{refMo}{Moriyama (2021)}, pp. 84 and 99 n. 2, who translates the verses with Prajñākaragupta’s commentary through II.16, and \Go{refHay}{Hayes (2004)}, p. 22. For earlier translations by \Go{refInami03}{Inami (1994)} and Krasser see Moriyama’s nn. 5, 10, 19, 33, 65 and 68.}
\Note{2-12}{II.12}{Smoke is pale, but paleness alone is no sign of fire. For Manorathanandin the same mistake would take us from a pot to a maker of mountains. The verses printed with Manorathanandin and in the older edition of Prajñākaragupta add “and the like” in pāṇḍudravyādivad. We read pāṇḍudravyād iva with Prajñākaragupta’s explanation and the manuscript reading reported by \Go{refMo}{Moriyama (2021)}, pp. 84–85 and 99 n. 6. The Tibetan skye bo’i, “a person’s,” may stand for skya bo’i, “pale.” Compare \Go{refHay}{Hayes (2004)}, pp. 22–23.}
\Note{2-13}{II.13}{What has gone wrong in this argument? For Manorathanandin it is enough to point out that being made of clay is too broad a reason. Prajñākaragupta asks what follows if we demand only that no one has disproved the inference. Compare \Go{refMo}{Moriyama (2021)}, p. 86 nn. 18–19, and \Go{refHay}{Hayes (2004)}, pp. 23–24.}
\Note{2-14}{II.14}{Manorathanandin gives the inference from being made to impermanence. The subject and the example can differ without that difference affecting the inference. In II.13 the proposed reason had never been shown to suffice. For the faulty rejoinder called kāryasama see \Go{refMo}{Moriyama (2021)}, pp. 89–90 nn. 32–35, and compare \Go{refHay}{Hayes (2004)}, pp. 24–25.}
\Note{2-15}{II.15}{The word go can mean both “cow” and “speech.” Ono’s text has śabda, “sound” or “word,” and the older print of Prajñākaragupta has śaśa, “hare.” \Go{refMo}{Moriyama (2021)}, pp. 97 and 106 nn. 65, 67, reports vāc, “speech,” in both verse and gloss in the manuscript of Prajñākaragupta. The same commentator returns to speech in explaining II.17. Where Moriyama prints viṣāṇavat, we read viṣāṇivat with Manorathanandin, who explains the comparison as proving possession of horns. Compare \Go{refHay}{Hayes (2004)}, p. 25 and n. 1.}
\Note{2-16}{II.16}{Manorathanandin quotes and explains the indicative sidhyati. \Go{refMo}{Moriyama (2021)}, pp. 97–98 and 106 n. 69, reports an imperative in the manuscript of Prajñākaragupta. This would give “Then let anyone prove anything.” For the application to “die” in II.17 see \Go{refMo22}{Moriyama (2022)}, p. 149. Compare \Go{refHay}{Hayes (2004)}, p. 26.}
\Note{2-17}{II.17}{Manorathanandin supplies the subjects of the inferences. Here Kapila’s followers take impermanence to mean disappearance from view, the Buddhists to mean perishing without remainder. In the Digambara argument about trees, does drying up count as death in a sense that would already imply consciousness? Both Sanskrit commentators speak of removing all the bark. \Go{refHay}{Hayes (2004)}, pp. 26–27, reverses the order of stripping and death. For the two arguments in Prajñākaragupta see \Go{refMo22}{Moriyama (2022)}, pp. 146–150, with the Sanskrit of II.17 on p. 167. Moriyama also directs readers to \Go{refInami04}{Inami’s Japanese translation} (1995), pp. 43–50, for passages from II.17 to II.28.}
\Note{2-18}{II.18}{The Digital Sanskrit Buddhist Canon text has siddhe, “when established,” twice. The Tibetan and both Sanskrit commentarial editions support asiddhe, “when unestablished,” in the first case. As Manorathanandin explains, we hear sound and can infer that it was produced. Whether it is a quality of space is another question. Compare \Go{refHay}{Hayes (2004)}, pp. 27–28.}
\Note{2-19}{II.19}{Manorathanandin identifies the Aulūkya as a Vaiśeṣika. For him “bodily form” refers to the dimensions of a substance that doesn’t pervade all space. The Buddhist uses it for tangibility. The two can agree that atoms are tangible. Both Sanskrit commentators take the Buddhist to argue from this to the impermanence of atoms. \Go{refHay}{Hayes (2004)}, p. 28, has a Buddhist give the proof in his translation, but in his explanation it is Aulūkya who argues that atoms are impermanent. See also \Go{refMo22}{Moriyama (2022)}, pp. 154 and 170 nn. 36–38, who reads mūrtyādi in place of the manuscript’s maurttyādi.}
\Note{2-20}{II.20}{The short final vowel of avyabhicāriṇi matches śabde, “even when the word never deviates.” The verse printed with Manorathanandin and Prajñākaragupta’s explanation support that reading. Ono’s text and the older print of Prajñākaragupta have long ī. \Go{refMo22}{Moriyama (2022)}, p. 170 n. 43, reports short i in the manuscript of Prajñākaragupta.}
\Note{2-21}{II.21}{Before this verse the Tibetan adds four lines. They appear to pair “because it goes” and “because it has a hand” with attempts to prove “horned” and “elephant,” then appeal to established usage over what someone wants to say. These lines are absent from the Sanskrit texts compared here. On II.21 itself Manorathanandin asks what distinguishes a maker during creation from that maker before creation. Compare \Go{refER}{Eltschinger and Ratié}, p. 176 nn. 186–187, and \Go{refHay}{Hayes (2004)}, p. 29. Prajñākaragupta also compares two permanent things. Why should a lord create the world and space have no part in it? See \Go{refMo22}{Moriyama (2022)}, pp. 156–158 nn. 53, 57, citing \Go{refInami04}{Inami (1995)}, pp. 59–60 n. 27.}
\Note{2-22}{II.22}{The word śastra, “weapon,” appears with a short first vowel in both commentarial editions. Ono’s text has śāstra, “treatise.” The Tibetan adds “and the like” to the pair. Both the Tibetan and Manorathanandin distinguish the wounding from the healing. Compare \Go{refHay}{Hayes (2004)}, p. 29. So too Ravigupta’s explanation as reported by \Go{refMo22}{Moriyama (2022)}, p. 160 n. 68. \Go{refF17}{Franco (2017)}, p. 305, quoted there, takes the blade and the herbs as alternative treatments of one wound.}
\Note{2-23}{II.23}{Manorathanandin asks what happens to the effect when its supposed cause is absent. A permanent cause offers no such test. Compare II.269, \Go{refER}{Eltschinger and Ratié}, pp. 177–178 nn. 191–192, and \Go{refHay}{Hayes (2004)}, p. 30 nn. 2–3. On another reading, what we need to see is a difference in the effect, like the shape a potter gives to a pot. See \Go{refMo22}{Moriyama (2022)}, p. 161 n. 73, on Prajñākaragupta.}
\Note{2-24}{II.24}{The Tibetan and the verse printed with Manorathanandin support sarvatra, “in any case.” The verse printed with Prajñākaragupta has “all” qualifying the causes. He explains that there would be no end to all the causes of a single effect. Compare \Go{refHay}{Hayes (2004)}, pp. 30–31. For the variants and the parallel in Pramāṇaviniścaya III.82 see \Go{refMo22}{Moriyama (2022)}, p. 173 nn. 79–81.}
\Note{2-25}{II.25}{Manorathanandin on II.25 explains the difference by the greater vigor of a shoot after the ground has been tilled.}
\Note{2-26}{II.26}{The Tibetan has “from that” for the Sanskrit tatrāpi, “there too.” The objection extends the analogy to an unchanging creator. Compare \Go{refHay}{Hayes (2004)}, pp. 31–33, vv. 28–30, on II.26–28. Is it the object and the sense that change, or is the difference in the cognition they produce? Manorathanandin favors the first. \Go{refMo22}{Moriyama (2022)}, p. 163 n. 83, sees both in Jayanta and favors the second for Prajñākaragupta.}
\Note{2-27}{II.27}{Manorathanandin supplies the reason for the last step. A cognition does arise. \Go{refMo22}{Moriyama (2022)}, pp. 163 n. 85 and 174 n. 87, reports santāna, “continuum,” in a manuscript and the older print of Prajñākaragupta’s commentary where the Tibetan verse and the other Sanskrit texts compared here support svabhāva, “nature.” Prajñākaragupta returns to this line in his explanation in the same edition, p. 175.}
\Note{2-29}{II.29}{Manorathanandin attributes the objection to followers of Jaimini. With him we read tatsādhanasya, “of the means to that,” against yat for tat in the Digital Sanskrit Buddhist Canon. Prajñākaragupta asks both how someone might come to know and how we could tell. On the second reading, without proof of such knowledge there is no ground for acting on the teaching. Compare \Go{refHay}{Hayes (2004)}, pp. 35–36, v. 31, and \Go{refPe}{Pecchia}, p. 164 n. 2. \Go{refHay93}{Hayes (1993)}, pp. 3–5 in his online copy, translates II.29 through the first half of II.35 as his 1.31–37ab. He takes the objection here to concern proof that the hidden things exist.}
\Note{2-30}{II.30}{Ono divides ajñopadeśa with ajñā first. The Tibetan and the contrast with “someone who knows” favor ajña, “someone ignorant.” For “look for,” mṛgyate, compare Manorathanandin’s anviṣyate. \Go{refPe}{Pecchia}, p. 176 n. 40, reports mṛśyate in one edition. For II.30–32 see her translation there and \Go{refHay}{Hayes (2004)}, pp. 36–37, vv. 32–34. \Go{refFrancoXu}{Franco, “Xuanzang’s Silence,”} pp. 123–124, translates II.30 and compares Bhāviveka’s Madhyamakahṛdayakārikā V.9. Franco (p. 123 n. 18) points to \Go{refMo14b}{Moriyama}, Omniscience and Religious Authority (2014), p. 251.}
\Note{2-31}{II.31}{Kīṭa can also mean “insect.” The issue is the value of knowing the answer, leaving open whether the teacher knows it. Compare \Go{refFrancoXu}{Franco, “Xuanzang’s Silence,”} p. 121 and n. 12, and \Go{refYi}{Yiannopoulos}, p. 211 beside n. 84. \Go{refHay93}{Hayes (1993)}, p. 3, argues that the Buddha could not know the number, though his translation too asks what use the knowledge would be.}
\Note{2-32}{II.32}{Manorathanandin pairs suffering with its origin and cessation with the path. This explains the two opposite directions in heya and upādeya. \Go{refHay93}{Hayes (1993)}, p. 4, v. 34, keeps the distinction but leaves the means unstated in English. In his \Go{refHay}{2004 draft}, p. 37, he takes both actions negatively. The verse printed with Prajñākaragupta reads hānyupāyasya, “of the means of abandoning.” His gloss covers both pairs, and \Go{refPe}{Pecchia}, p. 176 n. 40, reports sābhyupāyasya, “together with the means,” in the manuscript. She takes vedakaḥ as one who makes known, in keeping with Prajñākaragupta’s vedayitā. “Knows” continues the inquiry of II.30–31.}
\Note{2-33}{II.33}{The Tibetan states that he sees the truth. The Sanskrit repeats the imperative paśyatu, “let him see.” Manorathanandin takes the invitation as mockery. Compare \Go{refHay}{Hayes (2004)}, pp. 37–38, v. 35, and, for the last half, the translation by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 211 with n. 84.}
\Note{2-34}{II.34}{Manorathanandin separates karuṇā and abhyāsāt, answering two questions. What made the Blessed One a means of knowledge? What gave rise to compassion? So too \Go{refEl18}{Eltschinger}, translated by Prévèreau, p. 65 nn. 117–119. Prajñākaragupta also allows one compound, “from practicing compassion.” \Go{refHay93}{Hayes (1993, p. 4)} has compassion establish the Buddha as a source of knowledge. In his later draft (\Go{refHay}{2004}, pp. 38–39) it demonstrates his authority. So too \Go{refF97r}{Franco in his review} of Jackson, pp. 121–125. For the distinction between attaining that authority and proving it see \Go{refJ97}{Jackson’s reply}, pp. 140–142. Both Sanskrit commentaries support sā, “it,” for compassion against Ono’s sa. Manorathanandin identifies the objector as a Cārvāka. In the Tibetan with goms pas the objection can deny that practice establishes compassion. On asiddho ’bhyāsaḥ, practice itself is in question. Compare goms pa in the Tibetan of the commentaries cited in Franco’s review of Jackson, p. 121 n. 12, and \Go{refInami06}{Inami, part 6}, pp. 11–12 and 17–19, especially n. 9. For II.34–72 compare \Go{refF97}{Eli Franco}’s annotated translation with Prajñākaragupta’s commentary in Dharmakīrti on Compassion and Rebirth, pp. 159–321. He too separates compassion from practice. For him compassion proves the Buddha’s authority because it entails his other attributes (pp. 22–25, 159–161).}
\Note{2-35}{II.35}{The Tibetan puts “at birth” first. Manorathanandin takes janmaparigrahe with the next verse. If we grant that they arise that way, too much follows. Prajñākaragupta allows this construction too. Both \Go{refInami06}{Inami, part 6}, pp. 12–13 and 23–25, nn. 15–16 and 19–21, and \Go{refHay}{Hayes (2004)}, pp. 39–40, take the words as a supposition. \Go{refF97}{Franco}, pp. 166–167, takes janmaparigrahe with what precedes. He points out that the argument leaves room for the body to contribute.}
\Note{2-36}{II.36}{For Manorathanandin, if the elements alone sufficed, living things would arise everywhere. He takes the question to concern the capacity of breath, the senses and mind to produce their own successors. Prajñākaragupta marks the turn from a previous life to the next. \Go{refF97}{Franco}, p. 173, leaves the subject of the question open. If it is the body, the question could be why the same life would ever end.}
\Note{2-37}{II.37}{The proposal under attack is that only some matter can generate life, just as only some rocks yield gold. Manorathanandin takes sarvam, “everything,” as the subject. The verse printed with Prajñākaragupta joins the words, allowing “having the nature of every seed.” Compare \Go{refInami06}{Inami, part 6}, pp. 13 and 25–27, and \Go{refHay}{Hayes (2004)}, pp. 40–41, on II.37–38. In \Go{refHay93}{Hayes (1993)}, p. 7, v. 39, the Sanskrit has both negatives, but only one appears in the English. His 2004 translation gives both. \Go{refF97}{Franco}, p. 180, also takes sarvam as the subject. He reports the compound in some manuscripts of Śānti Sūri’s quotation.}
\Note{2-38}{II.38}{Manorathanandin supplies “a body” and “the causes.” He understands the transformation as acquiring the power to produce breath, the senses and consciousness. Compare \Go{refInami06}{Inami, part 6}, pp. 26–27 nn. 26–28, on the alternative of turning into a living being. \Go{refHay93}{Hayes (1993)}, p. 7, understands the causes of the same kind as nonmaterial causes. In his \Go{refHay}{2004 draft}, p. 41, he retains the reference to kind.}
\Note{2-39}{II.39}{Manorathanandin calls this conceptual cognition. He gives fear and grief as examples of disturbance, contrasting them with the enlivening effect of joy. “Any one” takes pratyekam strictly. Compare \Go{refInami06}{Inami, part 6}, pp. 14 and 28–29 nn. 31–35, and the discussion of losing all the senses together in \Go{refHay93}{Hayes (1993)}, pp. 7–8, and \Go{refHay}{(2004)}, pp. 41–42. \Go{refF97}{Franco}, p. 186, takes bhaṅga to mean destruction in the verse. In his translation of Prajñākaragupta, p. 188, it includes a change brought on by fear or grief.}
\Note{2-40}{II.40}{Manorathanandin describes the support as something of the same kind as mind. Prajñākaragupta identifies it as action in the form of intention. See \Go{refInami06}{Inami, part 6}, pp. 14 and 29–30 nn. 36–37, and \Go{refHay}{Hayes (2004)}, p. 42. For the latter gloss compare \Go{refPe}{Pecchia}, p. 183 n. 69. \Go{refF97}{Franco}, pp. 192–193, takes kaścit with the support of the mind. In Prajñākaragupta’s account only certain acts of will give rise to senses.}
\Note{2-41}{II.41}{Manorathanandin supplies both times and understands the mind at death to bring about a new set of senses and cognitions in another body. He explains the second half by the pleasure or energy that cognitions of the body can give the mind. See \Go{refInami06}{Inami, part 6}, pp. 14–15 and 30–31 nn. 38–40, and \Go{refHay}{Hayes (2004)}, pp. 42–43.}
\Note{2-42}{II.42}{Both Sanskrit commentators supply body and mind for the final pair. Prajñākaragupta takes one set of conditions to produce another and extends the argument to the time before and after this life. \Go{refInami06}{Inami, part 6}, pp. 15 and 32 n. 43, reports that Devendrabuddhi retains the senses and mind as the pair. Compare \Go{refHay}{Hayes (2004)}, pp. 43–44. \Go{refF97}{Franco}, pp. 197–199, follows Devendrabuddhi in keeping the senses and mind as the pair. He takes tataḥ to mean “for that reason.” We read “from this” in light of Prajñākaragupta’s account of successive sets of conditions.}
\Note{2-43}{II.43}{Read apekṣā, “dependence,” with aviśeṣiṇaḥ, “of what doesn’t change.” The negative is clear in the Tibetan and in both Sanskrit commentaries. Manorathanandin asks what help an unchanging cause could await if nothing could make any difference to it. Compare \Go{refInami06}{Inami, part 6}, pp. 15 and 32–34 nn. 44–47, and \Go{refHay}{Hayes (2004)}, pp. 44–45, who prints apekṣyāviśeṣiṇaḥ. \Go{refF97}{Franco}, p. 200, takes the singular dhīḥ to cover a succession of cognitions. A single unchanging cause would produce them all at once.}
\Note{2-44}{II.44}{Manorathanandin supplies the three things that arise anew and takes “always” to include the first moment of this life and of the next. We observe successive moments in the course of a life. Compare \Go{refInami06}{Inami, part 6}, pp. 15 and 34 nn. 48–49, and \Go{refHay}{Hayes (2004)}, p. 45, whose verse makes the cause always observable.}
\Note{2-45}{II.45}{The opponent would use the arhat’s last thought as evidence that no last thought leads to another. How, asks Manorathanandin, can the opponent cite an arhat without acknowledging that there are arhats? Even granting the example, what rules out rebirth in that case is freedom from the afflictions. Both Sanskrit commentaries and the Tibetan support “arhat” and the negative in asandhānam, lost in the Digital Sanskrit Buddhist Canon. For tadvad, “like that,” \Go{refInami07}{Inami, part 7}, pp. 14–15 nn. 2 and 4, adopts the conjecture tad yad suggested by Miyasaka. The Tibetan supports a relative clause. Compare \Go{refHay}{Hayes (2004)}, p. 46, on the challenge. \Go{refF97}{Franco}, pp. 208–209, takes both questions to challenge that inference but finds it hard to separate api, “even,” from tadvad. He reads tad yad.}
\Note{2-46}{II.46}{Manorathanandin gives breathing and the keenness of the senses as examples of bodily conditions the opponent might claim are missing. Read na uditam, “wasn’t stated.” On other analyses in Prajñākaragupta see \Go{refInami07}{Inami, part 7}, pp. 12 and 21–22 nn. 9–11. \Go{refHay}{Hayes (2004)}, pp. 46–47, links the means of knowledge with reaching the conclusion. Here the Tibetan and the objection about the arhat favor attaching it to “has established.” For Prajñākaragupta’s three readings see also \Go{refF97}{Franco}, pp. 213–216. In one he divides noditam as no ditam and asks whether the claim that a cause is missing hasn’t itself been cut to pieces.}
\Note{2-47}{II.47}{Manorathanandin explains that merely thinking of a color would then give as clear a grasp of it as seeing it. Each sense has its own field, while mental cognition is free to range over all of them. See \Go{refInami08}{Inami, part 8}, pp. 9 and 11–14 nn. 1–5, and \Go{refHay}{Hayes (2004)}, pp. 47–48. \Go{refF97}{Franco}, pp. 217–219, follows Manorathanandin in dividing the reasons between the two cases. For the first comparison he favors another possibility in Prajñākaragupta. Mental cognition would be confined to the same objects as that sense.}
\Note{2-48}{II.48}{To assume the absence of mental cognition would beg the question. Manorathanandin gives hair and nails, which have no sensation of touch, as examples. He calls the shared cause karma. A blow can disturb the mind by becoming an object of awareness, as in II.41. Compare \Go{refInami08}{Inami, part 8}, pp. 9–10 and 16 nn. 12–15, and \Go{refHay}{Hayes (2004)}, pp. 48–49. On the shared cause and the two comparisons see also \Go{refHay93}{Hayes (1993)}, p. 6, 1.50bc. \Go{refF97}{Franco}, pp. 217 and 220, takes the body itself to be the object here. A change in the body can affect the mind by coming to our notice.}
\Note{2-49}{II.49}{The question is what sort of cause could serve as a basis for the stream of mind. An occasional helper can be absent while the thing it helps is still there. Compare II.50. Both Sanskrit commentators take upakāriṇī, “helpful,” with sattā, “presence,” despite the ending in the verse printed with Manorathanandin. His example puts “this” in the locative in “When this is present, that comes to be.” He also takes tasmād as an ablative, “from that.” Here we read “hence” with the Tibetan. For the ablative “from its arising,” Prajñākaragupta cautions against inferring a time sequence from the cases alone. See \Go{refInami08}{Inami, part 8}, pp. 17–24 nn. 17–21. Compare \Go{refHay}{Hayes (2004)}, pp. 49–50, on the direction of dependence. In his translation \Go{refF97}{Franco, pp. 227–229}, attaches nityam, “always,” to the help the cause gives. We take it with the effect’s dependence on that cause. On Prajñākaragupta’s reading of the cases see also Franco’s study in the second edition, pp. 398–401.}
\Note{2-50}{II.50}{In Manorathanandin’s example the fire bakes the pot. The pot lasts after the fire goes out. Compare \Go{refInami08}{Inami, part 8}, pp. 11 and 24–25 nn. 22–24, and \Go{refHay}{Hayes (2004)}, p. 50.}
\Note{2-51}{II.51}{Manorathanandin takes the first consequence to follow if the body alone produces mind. The next suggestion is that breathing too is needed and fails at death. For II.51–53 compare \Go{refInami09}{Inami, part 9}, pp. 17–18 and 21–22 nn. 1–2, and \Go{refHay}{Hayes (2004)}, pp. 50–51, vv. 53–55. \Go{refHay93}{Hayes (1993)}, pp. 8–9, discusses the first point and translates the second half and II.52.}
\Note{2-52}{II.52}{Manorathanandin describes the effort as a kind of mental activity. The question concerns the power of the mind over breathing. On the objection that a sleeping person still breathes, see \Go{refF97}{Franco}, pp. 237–238. In his translation of Prajñākaragupta, drawing here on the Tibetan, the answer appeals to earlier mental activity.}
\Note{2-53}{II.53}{Manorathanandin explains that if breathing itself comes from the body, adding it as a cause of mind leaves the difficulty of II.51 in place. He identifies the further cause with karma. Compare \Go{refInami09}{Inami, part 9}, p. 18. \Go{refHay}{Hayes (2004)}, p. 51, v. 55, prints the whole verse in Sanskrit and Tibetan. His English speaks of life caused by consciousness and stops before the explanation about a further cause. \Go{refF97}{Franco}, pp. 240–242, distinguishes the cause that determines duration from yet another cause. He suggests lifespan and, more tentatively, bodily heat. With the Sanskrit commentators we take the two expressions to describe one further cause.}
\Note{2-54}{II.54}{A damaged wick can no longer produce a flame. Manorathanandin takes the disorder of the humors to subside after death. Prajñākaragupta reads samīkṛte, “when balance has been restored,” for śamīkṛte, “when it has subsided.” Compare \Go{refInami09}{Inami, part 9}, pp. 18 and 25–26 n. 17. \Go{refHay}{Hayes (2004)}, pp. 51–53, vv. 56–59, reaches II.57. \Go{refHay93}{Hayes (1993)}, p. 10 with n. 3, translates II.54 and discusses II.55–59 with Manorathanandin. \Go{refF97}{Franco}, pp. 259–260, follows the reading about balance. He questions the Tibetan wording that favors subsiding.}
\Note{2-55}{II.55}{Prajñākaragupta describes death itself as the change brought about by the humors. Manorathanandin singles out the cessation of consciousness and other functions. \Go{refHay}{Hayes (2004)}, p. 52, supplies disease in the verse but discusses its effects in his explanation. The reply asks how treatment could work if such effects were irreversible. See \Go{refInami09}{Inami, part 9}, pp. 19 and 26–27 nn. 18–20. \Go{refF97}{Franco}, p. 262, takes the reply to refer to treating the living. The question is why the changes ascribed to the humors should be reversible in one case alone.}
\Note{2-56}{II.56}{In apunarbhāva, what fails to return is the earlier state of the thing changed. \Go{refHay}{Hayes (2004)}, pp. 52–53, speaks in the verse of fire returning, but his explanation contrasts permanent discoloration with reversible melting. Compare \Go{refInami09}{Inami, part 9}, pp. 19 and 27 n. 21, on II.56–57.}
\Note{2-57}{II.57}{Ono and the verse printed with Prajñākaragupta give anyo ’pi, “even another one.” The Tibetan and Manorathanandin support alpo ’pi, “even a slight one.” Prajñākaragupta too gives the example of wood barely blackened. He asks why a slight change due to the humors could be reversed if a severe one of the same kind could not. \Go{refF97}{Franco}, p. 264, also reads alpo. On p. 265 n. 6 he proposes a corresponding change in Prajñākaragupta’s explanation.}
\Note{2-58}{II.58}{Manorathanandin has in mind a medicine that acts at once. Prajñākaragupta mentions both medicine and physician. For the limit to a life see II.53. Compare \Go{refInami09}{Inami, part 9}, pp. 19–20 and 27–29 nn. 22–26.}
\Note{2-59}{II.59}{We read taddaṃśacchedataḥ as one expression for cutting off the bitten part. Prajñākaragupta distinguishes removal by a formula from excision once the poison has collected at the bite. \Go{refInami09}{Inami, part 9}, pp. 20 and 29 n. 29, takes saṃhāra as that gathering, as in Manorathanandin. The Tibetan speaks of a dead person’s poison. With Manorathanandin we take mṛte to mean “after someone dies.” \Go{refF97}{Franco}, pp. 278–279, takes it to indicate the person for whom the poison is removed. He draws on both Sanskrit and Tibetan for the difficult wording of Prajñākaragupta’s explanation (p. 279 n. 2).}
\Note{2-60}{II.60}{The question is whether the body is the material cause of mind. Read śakyā followed by avikāreṇa, “without a change,” with Manorathanandin. The verse printed with Prajñākaragupta divides the words differently, but his explanation too denies that the bowl changes while the clay stays unchanged. See \Go{refInami09}{Inami, part 9}, pp. 20 and 29–30 n. 30.}
\Note{2-61}{II.61}{The wild ox is the gavaya. Compare \Go{refInami09}{Inami, part 9}, pp. 20 and 30 nn. 31–33. \Go{refF97}{Franco}, pp. 283–284, takes yad vastu as the subject of avikṛtya, the thing that doesn’t change. We take it as the object, the thing one leaves unchanged.}
\Note{2-62}{II.62}{Manorathanandin gives fear and grief as changes in the mind that need no change in the body to produce them. He takes a previous moment of mind and an earlier state of the body to be the cooperating causes. At II.48 the two share a cause. On the distinction see \Go{refInami09}{Inami, part 9}, pp. 20–21 and 31–34, especially n. 36. Prajñākaragupta adds that taking away the fire ends the copper’s fluidity. The copper remains. Manorathanandin takes kāryajanmanaḥ to mean “because the effects arise.” \Go{refF97}{Franco}, pp. 286–287, understands it to indicate what the assistance is for, the production of an effect. We take the singular “cause” to apply to each in turn.}
\Note{2-63}{II.63}{Manorathanandin supplies the proposal that the body serves as the mind’s basis. Something that already exists has already been produced. What doesn’t yet exist could have a cause, but what would there be for a basis to support? For II.63–67 compare \Go{refER}{Eltschinger and Ratié}, pp. 21–22 n. 83, and \Go{refInami10}{Inami, part 10}, pp. 1–3. On the break after nāśrayaḥ and other divisions see his pp. 7–8 nn. 2–3. Eltschinger and Ratié start the objection with the na of nāśrayaḥ. The objector then proposes that a basis keeps something in being. \Go{refHay93}{Hayes (1993)}, pp. 11–13, translates II.63 through the first half of II.66 and then II.70–72. He begins by denying that anything can serve as a support. \Go{refF97}{Franco}, pp. 296–297, also starts the objection with sthitikāraṇam. He distinguishes this from the division in Devendrabuddhi, who begins the objection with the preceding negative.}
\Note{2-64}{II.64}{We take “that” in taddhetuḥ to mean the staying, as does Vibhūticandra in his gloss printed in Sāṅkṛtyāyana’s edition of Manorathanandin, p. 34 n. 3. \Go{refF97}{Franco}, pp. 296 and 298–300, takes it to refer to the thing that stays. Manorathanandin supplies an intervening reply. Suppose that staying, once produced, can itself keep the thing in being. What would ever put an end to it? Compare \Go{refInami10}{Inami, part 10}, p. 9 nn. 8–9.}
\Note{2-65}{II.65}{Manorathanandin applies the same test to perishing. If perishing is a separate thing, producing it leaves the original thing untouched. If they are one, the thing already exists. What needs a blow to destroy it can last on its own until the blow comes. If it needs support even until then, it must already be perishable by nature. Read ā nāśakāgamāt, “until the destroyer comes.” The verse printed with Prajñākaragupta begins this phrase with short a, but his explanation also gives the temporal limit. In both this verse and II.66 the Sanskrit question concerns a cause of staying. \Go{refHay93}{Hayes (1993)}, p. 12, v. 67, asks here about a cause of perishing. He returns to the cause of staying in the discussion that follows. For II.65–66 compare \Go{refF97}{Franco}, pp. 303–308. He too takes tataḥ to refer to what keeps the thing in being.}
\Note{2-66}{II.66}{Read sati and abādhaḥ, as Prajñākaragupta explains, against the division satya and bādhaḥ in Ono’s electronic text. Manorathanandin and Prajñākaragupta in his first explanation take sati to mean “when the thing exists.” For Manorathanandin what nothing can hinder is its perishing. \Go{refHay93}{Hayes (1993)}, p. 12, v. 68ab, takes the thing itself to be safe from harm while it exists. For the last analogy Manorathanandin compares the body supporting mind with a pot holding water. \Go{refF97}{Franco}, pp. 305–307, also takes perishing to be unobstructed. In his reading of Prajñākaragupta’s second explanation, it is the thing itself that nothing hinders. Here sati means “if so.”}
\Note{2-67}{II.67}{We separate sa and hetutvāt, “that, because it is a cause.” Read as one word, the expression could mean “because it has a cause.” The Tibetan and Manorathanandin’s explanation support the division. For him each new moment of the stream arises where its material cause was. A vessel can help bring this about for the water in it. \Go{refF97}{Franco}, pp. 309–310, also separates sa from hetutvāt. He points out that sa answers to yo, “what,” in Manorathanandin’s explanation.}
\Note{2-68}{II.68}{The list includes actions. Even if an action consists in movement, is the action itself something that moves from place to place? For II.68–72 see \Go{refER}{Eltschinger and Ratié}, pp. 21–23 n. 83, and \Go{refInami10}{Inami, part 10}, pp. 3–4 and 15–18 nn. 23–39. Prajñākaragupta applies the question to consciousness under each of these three descriptions. See \Go{refF97}{Franco}, p. 316.}
\Note{2-69}{II.69}{Manorathanandin illustrates inherence by a universal’s being in an individual. A cause in which its effect is said to inhere is a self that produces a cognition. His last example concerns the claim that cowhood occurs only in certain individuals. Prajñākaragupta also considers the narrower claim that a universal must remain confined to a single individual. The Tibetan here has gsal ba, “clear,” where bsal ba, “removed,” would agree with nirastam and both Sanskrit explanations. For the restriction to certain individuals see \Go{refF97}{Franco, p. 317}, quoted by \Go{refLo18}{Lo}, p. 158 n. 363. On Prajñākaragupta’s alternative and the application to a new body see Franco, p. 319.}
\Note{2-70}{II.70}{Manorathanandin introduces II.70–72 as a summary. The verse printed with his commentary has aśaktāḥ, “powerless,” for na śaktāḥ, “not able.” For II.70–72 compare \Go{refF97}{Franco}, pp. 320–321. Prajñākaragupta too groups the three verses as a summary.}
\Note{2-71}{II.71}{\Go{refInami10}{Inami, part 10, p. 4}, takes the first clause the other way round, “everything that lasts has a basis.” We follow the Tibetan. In his English \Go{refHay93}{Hayes (1993)}, pp. 12–13, also argues from having a basis to lasting, though his Sanskrit has nāśrayaḥ where we read sāśrayaḥ. Manorathanandin traces the bases back to things the opponent takes to be permanent. Pleasure rests directly on a permanent self. A composite thing rests on its parts, and the series of parts leads back to atoms. Permanence would thus extend all the way up the series. We retain sarvotpattau, literally “at the arising of all,” taking the scope from the Tibetan and Manorathanandin’s argument. His wording here is uncertain. \Go{refER}{Eltschinger and Ratié}, p. 22 n. 83, and Inami print sarvotpattā, “everything that arises.” \Go{refF97}{Franco}, pp. 320–321, takes the first clause as we do but prints sarvotpattā and proposes a corresponding change in Manorathanandin’s explanation. Inami, part 10, p. 17 nn. 31 and 36, cites him and finds this part of the commentary manuscript unclear.}
\Note{2-72}{II.72}{The two questions are word for word the same. In the first case, says Manorathanandin, nothing else has the power to keep the thing in being. In the second there’s no need. \Go{refHay93}{Hayes (1993)}, p. 13, v. 74, gives the two answers in his translation.}
\Note{2-73}{II.73}{Manorathanandin takes the difference in mental activity to be a difference in practice. His other examples are friendliness, compassion, and freedom from passion. \Go{refInami10}{Inami, part 10}, pp. 4 and 19 nn. 41–42, reports that the stray negative in the printed explanation is absent from a manuscript.}
\Note{2-74}{II.74}{The words citte ’nupakāriṇi can also be taken together, “when the mind doesn’t help.” Manorathanandin describes both steps. Good health favors a cheerful state of mind, and the mind, through practice, improves wisdom. The Tibetan and Prajñākaragupta suggest that the mind receives the help in this clause. See \Go{refInami10}{Inami, part 10}, pp. 4–5 and 20–21, especially n. 47.}
\Note{2-75}{II.75}{Manorathanandin pairs desire with pleasure and hatred with pain. The “inner object” is something felt within the body through the sense of touch. Compare \Go{refInami10}{Inami, part 10}, pp. 5 and 21–23 nn. 48–50.}
\Note{2-76}{II.76}{Ono and the verse printed with Prajñākaragupta have abhyantara for “inner.” With the text printed with Manorathanandin we read hi, “for,” and antarartha, the same term for “inner object” as in II.75. The Tibetan also gives a reason here. Compare \Go{refInami10}{Inami, part 10}, pp. 5 and 23–24 nn. 51–53.}
\Note{2-77}{II.77}{Prajñākaragupta gives the example of someone who need only hear the word “tiger.” Manorathanandin includes fright and hair standing on end among the reactions. He treats the tiger and the blood as objects of cognition, distinct from material causes of mind. Compare \Go{refInami10}{Inami, part 10}, pp. 5–6 and 24–25 n. 54.}
\Note{2-78}{II.78}{The printed verses with both commentaries read svasyaiva, “its own.” For yasyaiva, “whose,” compare the Tibetan and Prajñākaragupta’s later quotation of the opening words. \Go{refInami10}{Inami, part 10}, pp. 25–26 nn. 55–56, reports this relative in a manuscript of Manorathanandin’s commentary and in the verse quoted in a manuscript of Prajñākaragupta’s commentary. The second half, missing in Ono’s electronic text, is present in both commentarial editions, the Digital Sanskrit Buddhist Canon and the Tibetan.}
\Note{2-79}{II.79}{Manorathanandin takes tataḥ, “from that,” to mean the condition that awakens the trace. Anyone looking at the body should then see it. Prajñākaragupta asks why we can’t see a person’s skill as readily as we see how thin they are. \Go{refInami10}{Inami, part 10}, p. 6, prints tathā, “so too,” as in the Tibetan, but on p. 27 n. 62 he chooses tato and reports it in a Prajñākaragupta manuscript.}
\Note{2-80}{II.80}{Both Sanskrit commentators identify the lowly abode as the womb. Manorathanandin explains that attachment leads someone to take a source of suffering for a source of happiness. See \Go{refInami11}{Inami, part 11}, pp. 125 and 128 nn. 1–4. For this verse and the next see also \Go{refEl21}{Eltschinger (2021)}, p. 108 nn. 62–65.}
\Note{2-81}{II.81}{The Tibetan speaks of a cause of birth where the Sanskrit speaks of what binds a living being. \Go{refInami11}{Inami, part 11}, pp. 125 and 129–130 nn. 6–9, reads janminaḥ, “of a living being,” but reports janmanaḥ, “of birth,” in a manuscript of Manorathanandin’s commentary. Manorathanandin takes craving to include attachment to oneself. \Go{refEl21}{Eltschinger (2021)}, p. 108, takes janminaḥ to specify the living being in the negative condition. We take it with bondage.}
\Note{2-82}{II.82}{Gati means going and āgati coming. In the example agati means failure to perceive. After the vowel at the end of the word for smoke, agati sounds just like āgati. One explanation in the commentaries gives the unseen traveler a subtle body in the interval between lives. Compare \Go{refInami11}{Inami, part 11}, pp. 125–126 and 130–132 nn. 10–13.}
\Note{2-83}{II.83}{The four Sanskrit verse texts compared here have aśaktimat, “lacking power.” We read asaktimat, “unimpeded,” with the Tibetan and Manorathanandin’s explanation. He supplies the pot. \Go{refInami11}{Inami, part 11}, pp. 132–134 nn. 15–19, reports this reading in one verse edition and in a manuscript of Manorathanandin’s commentary. The manuscript also supports nādṛṣṭer asad, “not nonexistent because unseen.” Prajñākaragupta considers another way to divide the sentence. “Or perhaps there is no such body at all, since it is not seen.” On that account there need be no intervening journey.}
\Note{2-84}{II.84}{Manorathanandin introduces two proposals about the body as a material cause of mind. Is it one whole or a collection of atoms? The first proposal divides again. Is the whole identical with the parts or something distinct from them? See \Go{refInami11}{Inami, part 11}, pp. 126–127 and 134–136 nn. 20–31.}
\Note{2-85}{II.85}{The first consequence in each pair assumes identity, the second a distinct whole present in the very part covered or dyed. Read āvṛti, “covering,” with the verse printed with Manorathanandin, against Ono’s double t. At the end the same edition has vā ’gatiḥ, “or failure to discern.” The Tibetan, the text printed with Prajñākaragupta and the manuscript of Manorathanandin’s commentary reported by \Go{refInami11}{Inami, part 11}, p. 138 n. 36, support vā gatiḥ, “or discernment.”}
\Note{2-86}{II.86}{Manorathanandin applies the same test to a distinct whole. Failure of the predicted result rules out the supposition. \Go{refInami11}{Inami, part 11}, pp. 138–139 n. 41, follows that division in his translation but favors beginning the objection one clause earlier. For Prajñākaragupta the alternative is a body consisting of many atoms. For Devendrabuddhi the atoms would be as imperceptible together as they were before combining.}
\Note{2-87}{II.87}{Aṇu can mean an atom or something extremely small. The perceptible collection can have another name, just as threads woven together are called cloth. Read aindriyatvam, “perceptibility to the senses,” with the Tibetan and the verse printed with Manorathanandin. Prajñākaragupta’s verse has indriyatvam, “being a sense.” For II.86c–87 compare \Go{refInami12}{Inami, part 12}, pp. 90 and 94–96 nn. 4–8.}
\Note{2-88}{II.88}{Manorathanandin asks how the opponent can account for a visible mixture when the individual atoms are invisible and parts of different kinds can’t form a single substance. Where the Tibetan has rdo tshon, “mineral pigment,” all four Sanskrit texts have taptopala, “heated stone.” See \Go{refInami12}{Inami, part 12}, pp. 90 and 96–98 nn. 9–11.}
\Note{2-89}{II.89}{If the senses and the rest can’t produce cognition singly, what lets them produce contact together? In the second exchange the things in contact are the atoms. Manorathanandin asks who has ever seen two invisible spirits touch. His verse and \Go{refInami12}{Inami, part 12}, p. 91, read adṛśyāśraye, “when its basis is invisible.” We read adṛṣṭāśraye, “when its basis is unseen,” with Ono and the verse printed with Prajñākaragupta. The Tibetan allows “visible through contact,” but Sanskrit dṛśyaḥ saṃyogaḥ calls the contact visible.}
\Note{2-90}{II.90}{Read viruddha, “contradictory,” with Ono and the verse printed with Prajñākaragupta. The Tibetan and Manorathanandin’s explanation support it against saṃyoga, “contact,” in the verse printed with him and the Digital Sanskrit Buddhist Canon. On this account contact is a quality, and a quality can’t have qualities. Would the taste of a mixed drink be any less evident than the taste of milk? And no one bird has the length of the row. \Go{refInami12}{Inami, part 12}, pp. 91–92 and 102–103 nn. 20–23, reports pakṣiṣu, “in the birds,” twice in a manuscript of Manorathanandin’s commentary where the printed editions have “in the rows.”}
\Note{2-91}{II.91}{The Tibetan and Manorathanandin take tadvat in tadvatsvarūpataḥ to mean “what has them.” With a break after tadvat it could mean “likewise.” Compare \Go{refInami12}{Inami, part 12}, pp. 92 and 103–105 nn. 24–27.}
\Note{2-92}{II.92}{Manorathanandin supplies “one.” We can count things that no longer exist or have yet to come into being. Where would a separate quality of number reside in those cases? Compare \Go{refInami12}{Inami, part 12}, pp. 92 and 105–106 nn. 28–30.}
\Note{2-93}{II.93}{Read yannibandhanaḥ as one word. Manorathanandin asks whether the ground of the transferred use accounts for words and cognitions generally. Prajñākaragupta instead asks whether the transfer itself accounts for them. Compare \Go{refInami12}{Inami, part 12}, pp. 92–93 and 106–107 n. 31.}
\Note{2-94}{II.94}{Without a separate qualifier, what keeps “one,” “large,” and “pot” from being synonyms? The Tibetan and both Sanskrit explanations support abhinnārthatā, “sameness of meaning.” \Go{refInami12}{Inami, part 12}, pp. 93 and 107–110 nn. 32–35, reports a mark for the elided negative vowel in a manuscript of Manorathanandin’s commentary.}
\Note{2-95}{II.95}{Here the text has the singular aparyāyaḥ, literally “absence of synonymy.” \Go{refInami12}{Inami, part 12}, pp. 93 and 110–111 nn. 36–39, prints aparyāyāḥ, “not synonyms,” and reports the plural in a manuscript of Manorathanandin’s commentary.}
\Note{2-96}{II.96}{Both Sanskrit commentators give “a substance is not an action” and “an action is not a substance.” \Go{refInami12}{Inami, part 12}, pp. 93–94 and 111–113 nn. 40–44, also records Devendrabuddhi’s example. A quality such as number is neither an action nor a substance.}
\Note{2-97}{II.97}{Read saṃkhyādi, “number and the like,” separately from tadvataḥ, “from its bearer.” “The oneness of the pot” lets us consider its oneness while leaving its whiteness aside. \Go{refInami13}{Inami, part 13}, pp. 71–72 and 75 nn. 2–6, reports “words for properties” in a manuscript of Manorathanandin’s commentary where two editions have “words for substances.” Devendrabuddhi too takes the words to name properties. Compare Prajñākaragupta’s “white cow” and “whiteness of the cow,” and the contrast in II.98–99.}
\Note{2-98}{II.98}{Ono and the verse printed with Prajñākaragupta divide the words after jijñāsoḥ differently, beginning na vā, “or not.” The Tibetan and Manorathanandin support one adjective, anākṣiptākhilāparā, describing an expression that leaves all the other properties out. See \Go{refInami13}{Inami, part 13}, pp. 72 and 75–76 nn. 7–8. His n. 8 also points to a Japanese translation of II.98–102 by \Go{refKatsura02}{Katsura (2002)}, p. 269.}
\Note{2-99}{II.99}{Manorathanandin explains the difference by what the listener wants to know. The contact alone can be singled out, or the finger can be spoken of as having that property along with its others. Like \Go{refInami13}{Inami, part 13}, pp. 72 and 76–77 nn. 9–13, we join khyātā to the preceding words. He suggests in n. 12 that Ravigupta instead connects khyātā, “well known,” with the last clause about usage.}
\Note{2-100}{II.100}{Manorathanandin gives fetching water as the common result. Prajñākaragupta also speaks of holding water. Color has a power of its own, for instance to color something. Compare \Go{refInami13}{Inami, part 13}, pp. 72–73 and 78–80 nn. 14–16, also pp. 85–88 n. 24, and Dharmakīrti’s own commentary on Chapter I, ed. Gnoli, p. 68 lines 6–18.}
\Note{2-101}{II.101}{Manorathanandin distinguishes “pothood” from “pot.” Prajñākaragupta compares “tree” and “forest.” Each tree can be called a tree. The collection is called a forest. In the second half read ato, “hence,” with the verse printed with him, the Tibetan and the quotation in the Tarkarahasya, ed. Yaita, p. 24*, line 5. The verse with Manorathanandin has īdṛśaḥ, “of this kind.” \Go{refInami13}{Inami, part 13}, pp. 80–81 n. 17, tentatively prefers a third reading, “this distinction is also recognized.” He reports mato and the ending abhidhānayoḥ in a manuscript of the verses and one of Prajñākaragupta’s commentary.}
\Note{2-102}{II.102}{Manorathanandin takes “of the pot” to qualify the color by the universal “pothood.” His parallel is “the scent of sandalwood.” \Go{refInami13}{Inami, part 13}, pp. 73, 83–84 n. 21 and 86 n. 24, takes the reference to be to the constituents together. Compare Dharmakīrti’s commentary on Chapter I, ed. Gnoli, p. 68 lines 12–18. “Of the pot” singles out the color that helps make this particular way of holding water possible.}
\Note{2-103}{II.103}{Manorathanandin resumes the question of the body made of atoms from II.86. Prajñākaragupta takes the loss of an ear or a nose as the test. \Go{refHay93}{Hayes (1993)}, p. 9, paraphrases the two alternatives here as his v. 105 and sketches the analogous test of breathing.}
\Note{2-105}{II.105}{Prajñākaragupta on II.105–106 gives the example of a long exhalation. The next proposal is that a single cognition grasps several objects in succession.}
\Note{2-107}{II.107}{Ono and the verse printed with Prajñākaragupta end the first half with asvajātīyakāḥ kila, without an explicit reference to time. The Tibetan and the text with Manorathanandin support asvajātīyakālikāḥ. For him the proposed thoughts too are many, momentary, and successive.}
\Note{2-108}{II.108}{The requirement of succession in the cause recalls II.43.}
\Note{2-109}{II.109}{Read taddhetuḥ as a compound. Manorathanandin takes this to mean the cause of the first breath in this body. The opponent can’t appeal to a breath from an earlier life. Even granting a prior cause leaves the question of the parts of breath in different places.}
\Note{2-111}{II.111}{Read yad yasya, “which” and “of which,” as in the verse with Manorathanandin. They answer to tat tasya, “that” and “of that.” The Tibetan supports the pair. Ono divides yady asya, “if its.”}
\Note{2-112}{II.112}{Manorathanandin explains that repeated attention to one object keeps the preceding cognition from giving rise to a cognition of a different object. The negative in anarthāntaragraha applies to the whole act of grasping another object. The Tibetan confirms this. The Digital Sanskrit Buddhist Canon puts the negative directly before “grasping.” In the first half the translation by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 184 n. 40, adds that the two cognitions are of the same kind. The passage is numbered II.114ab there.}
\Note{2-113}{II.113}{Manorathanandin understands sakṛt here as “at first.” The Tibetan can suggest “all at once.”}
\Note{2-114}{II.114}{We read cittasantānasthitikāraṇam as a single compound with both commentarial editions. Ono’s electronic text separates cittasantānam. Prajñākaragupta supplies the unspoken answer, “So it would,” to go with the condition in II.115.}
\Note{2-115}{II.115}{Manorathanandin identifies the sustaining cause as karma and the five bases as the five bodily senses. He gives birth in the formless realm as a case in which mind continues without a body.}
\Note{2-116}{II.116}{On Manorathanandin’s reading we couldn’t see the links at issue in the first place. A further argument would say that these senses can’t join on to senses in another body simply because they are senses. The next verse asks what we actually observe senses doing.}
\Note{2-117}{II.117}{The Tibetan has “from their own kind.” The Sanskrit svajātiṣu goes with the earlier senses’ capacity. Manorathanandin understands this as their power to produce later senses of their own kind. He points to changes in sharpness during a single life.}
\Note{2-118}{II.118}{At II.103 the question was whether all the bodily atoms together or each one separately would have to act. Manorathanandin takes “another body” here to mean its five sense bases.}
\Note{2-119}{II.119}{The argument returns to II.45–46. Prajñākaragupta distinguishes the claim that a cause is missing from the mere fact that this is a thought at death. That fact alone leaves the possibility of a further thought open. For Devendrabuddhi on the link between II.34 and II.120 see \Go{refEl18}{Eltschinger}, translated by Prévèreau, pp. 44–45 nn. 3–4.}
\Note{2-120}{II.120}{The question of compassion at II.34 returns. Can it come to operate on its own, free of contrary tendencies? Manorathanandin points out that heated water doesn’t become fire. See \Go{refEl18}{Eltschinger}, translated by Prévèreau, pp. 46–48 nn. 10–20. Compare \Go{refFrancoXu}{Franco, “Xuanzang’s Silence,”} p. 136, for the objection ending at iti cet.}
\Note{2-121}{II.121}{The jumper has to exert himself again even to repeat the same jump. Boiling water itself dwindles. The verse printed with Manorathanandin joins the two conditions with ca, “and.” Ono and the verse printed with Prajñākaragupta omit the conjunction. The Tibetan has “or.” Compare \Go{refEl18}{Eltschinger}, p. 48 nn. 20–25.}
\Note{2-122}{II.122}{Read viśeṣān uttarān, “further improvements.” The Tibetan confirms the sense “later.” Ono’s division would give anuttarān, “unsurpassed.” On the need to repeat the effort compare \Go{refEl18}{Eltschinger}, p. 48 n. 20.}
\Note{2-123}{II.123}{Manorathanandin supplies a limit to growth in the first case. Compare \Go{refEl18}{Eltschinger}, p. 48 nn. 20 and 23–24, who supplies the need to renew the effort.}
\Note{2-124}{II.124}{Manorathanandin explains that wood already scorched needn’t be scorched all over again before fire can turn it to charcoal. He also mentions the treatment of quicksilver and the refining of gold by heating. The earlier change lasts, allowing the next to go further. The Tibetan puts the comparison last. Compare \Go{refEl18}{Eltschinger}, pp. 49–50 nn. 26–29, and \Go{refPe}{Pecchia}, p. 174 n. 27, who relate it to spontaneous continuance.}
\Note{2-125}{II.125}{The Tibetan has “arisen from these” and a negative, “is not a quality.” Manorathanandin takes the acquired quality to become part of the mind’s nature. See \Go{refEl18}{Eltschinger}, p. 50 nn. 30–34.}
\Note{2-126}{II.126}{For Manorathanandin the earlier seed is the immediately preceding condition, bearing a trace of past experience. Where the Sanskrit asks why growth should stop, the Tibetan asks where. Compare \Go{refEl18}{Eltschinger}, pp. 50–51 nn. 35–38.}
\Note{2-127}{II.127}{The point is that the earlier jump alone can’t produce the next one. Practice can still help a jumper. Compare \Go{refEl18}{Eltschinger}, pp. 52–53 nn. 41–49, on II.127–128.}
\Note{2-128}{II.128}{Manorathanandin gives heaviness from phlegm as an example of a bodily impediment.}
\Note{2-129}{II.129}{Manorathanandin gives hatred as an example. Where Ono’s text has cet te, repeating “if,” the editions with both commentaries have citte, “in the mind.” The Tibetan supports that reading but has no separate word for “wholly.” See \Go{refEl18}{Eltschinger}, pp. 50–51 nn. 35–39, on II.129–130.}
\Note{2-130}{II.130}{Both Sanskrit commentators make earlier practice responsible for the strength of the quality when it recurs. It can arise in the first place without that practice. The verse printed with Manorathanandin begins tathāpi, “even so.” His explanation instead begins tathā hi, “for,” like the verse printed with Prajñākaragupta.}
\Note{2-131}{II.131}{The Tibetan goes straight from the comparison to “the compassionate one” in II.132. For the second half here we follow the text printed with Prajñākaragupta, who turns from compassion to the role of the teacher. Both descriptions apply to the compassionate one. The Digital Sanskrit Buddhist Canon separates the first description as “the height of compassion has been reached.” \Go{refEl18}{Eltschinger (2011)}, p. 51 n. 40 and p. 68 n. 132, translates the first half, then takes up dayāvān, our II.132a, which he numbers II.131c.}
\Note{2-132}{II.132}{Manorathanandin identifies the compassionate one as the bodhisattva, the goal as the cessation of suffering, and its cause as the path. Both he and Prajñākaragupta understand the bodhisattva to work at ending his own suffering so that he can help others. See \Go{refEl18}{Eltschinger (2011)}, pp. 68–69 nn. 132–134, his II.131cd–132ab. \Go{refD06}{Dunne (2006)}, p. 506 with n. 22, translates II.132–137 and makes the bodhisattva’s own suffering explicit here. \Go{refH97}{Hayes} (1997, pp. 3–4, his 1.134–144c) translates II.132–142c. He places the goal beyond the senses. Here the teacher has yet to know both the goal and its cause directly. On this verse through the first half of II.136 see also \Go{refEl21}{Eltschinger (2021)}, pp. 117–118.}
\Note{2-133}{II.133}{Manorathanandin takes the two guides to be inference and teaching that accord with each other. In one of Prajñākaragupta’s explanations the teaching first draws attention to a matter and reasoning then establishes it. \Go{refD06}{Dunne (2006)}, p. 506 n. 23, allows āgama to include oral instruction. Manorathanandin singles out the fact that suffering occurs only at times. He includes among the other features to be investigated whether its cause can be removed. \Go{refEl18}{Eltschinger}, p. 68 n. 132, quotes the first half in Sanskrit.}
\Note{2-134}{II.134}{The Tibetan can be read “he does not see the result cease.” Sanskrit puts the negative before iti, within what he sees to be the case.}
\Note{2-135}{II.135}{Manorathanandin explains sādhyate here as “is ascertained.” For the description of attachment through the first word of II.136 compare \Go{refER}{Eltschinger and Ratié}, p. 8 n. 27. They take saṃskāra as a conditioning factor. Here “conditioned things” includes both the aggregates within and what supports them outside, as in Manorathanandin’s explanation. \Go{refH97}{Hayes (1997, p. 3)} speaks of what becomes part of one’s character. Here gocara specifies the objects of attachment.}
\Note{2-136}{II.136}{The verse printed with Manorathanandin joins hetu to virodhi, “opposed to the cause.” His explanation takes hetuḥ, “the cause,” with attachment in II.135 and virodhi, “opposed,” with seeing that there is no self. The Tibetan and Prajñākaragupta’s text support this division.}
\Note{2-137}{II.137}{Read vāsanātaḥ as two words, vāsanā, “trace,” and ataḥ, “from this.” Both Sanskrit commentators and the Tibetan support this division. Manorathanandin describes a residual capacity of grasping at a self and craving to produce imperfections in body, speech, or mind. Compare \Go{refPe}{Pecchia}, p. 177 n. 44, her II.137ab, and the discussion in \Go{refEl18}{Eltschinger (2011)}, pp. 65 and 70. \Go{refH97}{Hayes (1997, p. 3)} assigns both good and bad qualities to the cause. Manorathanandin distributes them between the remedy and the cause.}
\Note{2-138}{II.138}{The rhinoceros stands for one who finds the way alone. Manorathanandin identifies the great sage as the Buddha and includes disciples among the others. Practice is given the name of its intended result, teaching. Read parārtha, “the good of others,” with the Tibetan and both Sanskrit commentarial editions. Compare \Go{refPe}{Pecchia}, p. 177 n. 44, her II.137cd. She reports padārtha, “thing,” in Miyasaka, as in Ono’s text. \Go{refH97}{Hayes (1997, p. 4)} takes śāsana as education. The point here is why practicing can already count as teaching.}
\Note{2-139}{II.139}{The two senses of “cause” differ. The attainment here is becoming a sugata, one who has “gone well.” Its causes are wishing others well and being a teacher. The cause abandoned is the origin of suffering. On II.139–142 both Sanskrit commentators distinguish three senses of “well” in sugata. The going is praiseworthy, admits of no return, and is complete. For Prajñākaragupta on the passage from the second half of this verse through “That’s why he’s a means of knowledge” in II.146 see \Go{refMo24}{Moriyama (2024)}, pp. 64–76. His II.139 begins at hetoḥ, “of the cause.” \Go{refH97}{Hayes (1997, p. 4)} reads the Buddha’s coming into being as due to the perfection of these two qualities. Here the two count as causes because they come first.}
\Note{2-140}{II.140}{After “seeing that there is no self” the verse with Manorathanandin has ca, “and,” where Ono and Prajñākaragupta have tad, “this.” Prajñākaragupta distinguishes afflictions removed by seeing from those removed by cultivation, one of his explanations of yukti here. On II.145–146 he also speaks of discerning the way by reasoning, as Manorathanandin does here. Prajñākaragupta also takes yukti as union, which he connects with seeing that there is no duality. See \Go{refMo24}{Moriyama (2024)}, pp. 57–58, 65 and 76 n. 53. Compare \Go{refH97}{Hayes (1997, p. 4)} for yukti as reasoning and for taking both forms of return as rebirth.}
\Note{2-141}{II.141}{Manorathanandin calls the view itself the seed of successive births. The compound can also mean “the seed of the view of a self,” as the Tibetan suggests. Read tad separately for the giving up of that view. In Prajñākaragupta’s explanation, seeing that there’s no self is true and differs from the view of a self. See \Go{refMo24}{Moriyama (2024)}, pp. 60 and 67–68 n. 15. Ono and the older print of Prajñākaragupta have aśeṣam, “without remainder,” and nirjaram, “free of aging.” We follow Manorathanandin and the Tibetan in reading śeṣam, “what remains,” and nirjvaram, “free of fever.” Prajñākaragupta too asks what remains. Moriyama (2024), p. 79 nn. 15–16 and 20, reads śeṣam and reports nirjvaram in the manuscript in both verse and explanation.}
\Note{2-142}{II.142}{Manorathanandin gives the example of someone who still uses an insulting expression from habit, even though the pride that once prompted it has gone. Compare \Go{refEl18}{Eltschinger}’s discussion, p. 70, and \Go{refPe}{Pecchia}, pp. 177–178 nn. 47–49, starting at her II.141cd. A new objection begins with uktyādeḥ, “from speaking and the like.” Manorathanandin gives the objection general force. Pecchia, p. 178, and \Go{refMo24}{Moriyama (2024)}, p. 70, apply it to the teacher himself.}
\Note{2-143}{II.143}{Manorathanandin attributes the objection to followers of Jaimini. Read sandigdho vyabhicāry ataḥ. It’s doubtful that speech is invariably absent when faults are absent, so the reason can fail. The compound sandigdhāvyabhicārī in Ono can describe a reason whose reliability is doubtful. Prajñākaragupta too denies that the reason establishes the claim. Compare \Go{refPe}{Pecchia}, pp. 178 and 181 nn. 49–52 and 61. \Go{refMo24}{Moriyama (2024)}, pp. 70 n. 26 and 79 n. 24, reads sandigdho in the manuscript but notes uncertainty about a possible erasure of the vowel sign. On the three grounds that follow Moriyama (2024), p. 73 n. 40, draws on Pecchia.}
\Note{2-144}{II.144}{Read iti vā with Ono and the verse printed with Prajñākaragupta, against api vā, “or again,” in the verse with Manorathanandin. The answers follow the order of the objections. For Manorathanandin faults are impermanent because they have a cause. Cultivating the opposite of the view of a self provides a way to end them. The third answer follows. Compare \Go{refPe}{Pecchia}, pp. 178–179 nn. 51–52, who speaks of cultivating a cause opposed to the faults. \Go{refMo24}{Moriyama (2024)}, pp. 73 and 80 nn. 33–34, follows Prajñākaragupta in speaking of what opposes the cause. He prints vipakṣasya where we read viruddhasya. Both he and Pecchia, p. 178 n. 52, report vipakṣayasya in the manuscript.}
\Note{2-145}{II.145}{Manorathanandin explains the title “protector” by the effect of teaching the way. The speaker has seen for himself that it removes the cause of suffering. Compare \Go{refPe}{Pecchia}, pp. 178–179, her II.144cd, and for our second half \Go{refF97}{Eli Franco (1997)} as quoted by Pecchia, p. 184 n. 71, her II.145ab. See also the discussion in \Go{refEl18}{Eltschinger (2011)}, p. 70. Compare \Go{refEl21}{Eltschinger (2021)}, p. 98 n. 14, from the second half here into II.146.}
\Note{2-146}{II.146}{Manorathanandin connects these two readings of “protecting” with two accounts of a means of knowledge. The teacher speaks truly about a way he has seen and brings to light what others have yet to learn. Compare \Go{refF97}{Franco (1997)}, pp. 26, 32, as quoted by \Go{refPe}{Pecchia}, p. 184 n. 71, on her II.145cd–146ab, and \Go{refEl18}{Eltschinger} (2011, translated by Prévèreau), p. 70. As Pecchia notes, the Tibetan would fit either tataḥ here or tasmāt in the verse printed with Manorathanandin. Both mean “therefore.” For another way to connect the reasons see \Go{refMo24}{Moriyama (2024)}, p. 75 n. 49, following Prajñākaragupta and \Go{refVe90}{Vetter}. Compassion explains why the teacher devotes everything he undertakes to the good of others.}
\Note{2-147}{II.147}{Manorathanandin names the five aggregates as form, feeling, recognition, formations and consciousness. He takes the aggregates themselves to pass from life to life. Compare \Go{refER}{Eltschinger and Ratié}, p. 11 n. 48, on their II.146c. This prompts a question. Without a separate being passing from life to life, might desire arise by chance?}
\Note{2-148}{II.148}{Manorathanandin gives the proposed pairings as wind with delusion, bile with hatred, and phlegm with desire. The reply asks why other signs of the supposed humor fail to appear. The verse printed with him has ca, “and.” His explanation and the Tibetan support cet, “if,” marking the objection as in II.149.}
\Note{2-149}{II.149}{The objection appeals to colors. Even if they all come from the same elements, they can still vary in intensity. The reply extends the demand for a cause of the variation to color itself.}
\Note{2-150}{II.150}{After the first half, the Tibetan has another stanza. If desire and the rest belong to every constitution, none lacks the power to produce them. Why then should the effects differ? A close Sanskrit parallel occurs in Prajñākaragupta’s commentary here, stanza 648. Whether the stanza belongs to the root text is uncertain.}
\Note{2-151}{II.151}{The initial “No” answers an objection that Manorathanandin supplies. It isn’t established that desire and the rest stay the same, since we see them grow with an excess of phlegm and the like. Both commentators explain that the pain of an excess of any humor can bring on hatred. The verse printed with Prajñākaragupta has vartamāne, “while present.” Both explanations and the Tibetan support vardhamāne, “while increasing.”}
\Note{2-152}{II.152}{In Manorathanandin’s example the heat increases when bile increases. The question is why desire should diminish when its supposed cause increases. The Tibetan spells out the pair “pleasure and pain” for sukhādi, literally “pleasure and so on.”}
\Note{2-153}{II.153}{Here and in the next verse Manorathanandin glosses mada as semen. The Tibetan makes the same choice.}
\Note{2-154}{II.154}{We divide tena ekasyām, “therefore toward one woman,” with Manorathanandin’s explanation. The objection rests on a conjecture. We restore the nasal ending of aṅgaṃ, “a factor,” missing from the Sanskrit texts compared here. The Tibetan makes beauty a factor, and II.155 has the same construction. With aṅgarūpādi one could understand “the appearance of the limbs and so on.”}
\Note{2-155}{II.155}{The last two consequences test the proposal in opposite directions. It would exclude desire without a particular object and predict desire even in a man who sees nothing attractive in the woman before him.}
\Note{2-156}{II.156}{We read sarvaḥ, “everyone,” with the verse printed with Manorathanandin. It supplies a subject for guṇagrāhī, “one who sees good qualities.” The Tibetan likewise makes everyone the observer. The reading sarvāṃ in the verse printed with Prajñākaragupta would give a feminine object.}
\Note{2-158}{II.158}{Manorathanandin explains the latent traces as capacities left by repeated desire and other such states, each capable of giving rise to a later state of its own kind. The verse printed with him reads niścayasya, “of certainty.” His own explanation has niśrayasya, “of a support,” joined to “since we’ve ruled out” in the next verse.}
\Note{2-159}{II.159}{The question behind this distinction is how the Buddhist formula can speak of form arising “depending on” the elements if nothing rests on them. Manorathanandin glosses upādāya as hetūkṛtya, “taking them as causes.”}
\Note{2-160}{II.160}{We reconstruct āśrayo ’yuktam anyathā from āśrayā’yuktam anyathā in the verse printed with Prajñākaragupta. The Tibetan supports a noun, “support,” followed by “otherwise it makes no sense.” The verse printed with Manorathanandin reads rūpāder āśrayo ’pi vā, “or they are the support of color and the rest.” He illustrates the objection with liquor that has gone bad.}
\Note{2-161}{II.161}{The Sanskrit denies that what depends on a support can disappear while the support remains intact. The Tibetan speaks instead of its perishing when its support is impaired. In the proposed analogy the elements endowed with consciousness would perish, giving way to other elements without it.}
\Note{2-162}{II.162}{The long first vowel in āvikāram gives a limit, “until a change.” The text with Manorathanandin has a short vowel, but his explanation also speaks of the time until the body changes.}
\Note{2-163}{II.163}{The suggested reply, supplied by Manorathanandin, is that objects can change even when the body stays the same. The question concerns thoughts that arise without their objects being present.}
\Note{2-164}{II.164}{The verse printed with Prajñākaragupta reads kadācit, “sometimes.” His editor also records kutaścit, “from a particular one” (p. 127 n. 9). This agrees with the Tibetan and Manorathanandin’s explanation of which cognition follows which. Both commentators supply the conclusion about consciousness.}
\Note{2-165}{II.165}{The neuter iṣṭam, “accepted,” picks up the claim that consciousness cannot arise from what lacks it. Manorathanandin supplies “nonarising” here. Prajñākaragupta, just before his stanza 691, explains how an opponent can grant this and still deny that it proves an earlier life. Consciousness would already be latent in everything.}
\Note{2-166}{II.166}{The hundred elephants illustrate what it would mean to claim that something already exists though no one has seen it there. The verse printed with Prajñākaragupta has jātaṃ, “come into being,” where we follow yātam, “reached,” with dṛśyatām, “visibility.” His own illustration in stanza 691 is the form of curds sought in their cause.}
\Note{2-167}{II.167}{Manorathanandin explains the supposition. No stream of mental events has come from an earlier life. Some might then have no desire at all, just as some are born without eyes.}
\Note{2-168}{II.168}{The verse printed with Manorathanandin has anatikrāntaḥ, describing a person who has not passed beyond the nature of the elements. We read anatikrānteḥ, “because no one goes beyond,” with his explanation and the Tibetan.}
\Note{2-169}{II.169}{The same joined syllables can mean “difference” or “absence of difference” in being alive. Manorathanandin and the Tibetan read the latter. The contrast is with the difference in desire. We read yadāśrayaḥ as a compound describing that difference, literally “resting on what.”}
\Note{2-170}{II.170}{We take the closing word of the first line as kṣayaḥ, “loss.” The opening na denies the loss. The elements are assumed to retain the same power to cause desire.}
\Note{2-171}{II.171}{Manorathanandin identifies the position under discussion as the Cārvāka view. The verse printed with Prajñākaragupta has samānārthabhuvaḥ, “arising from a like object.” We read samānātmabhuvaḥ with Manorathanandin and the Tibetan, continuing the argument of II.170 about like causes.}
\Note{2-172}{II.172}{The proposal is that every living being has some desire, just as every fire has some heat. Manorathanandin draws the distinction. Without heat there would be no fire, but the elements can be present without desire.}
\Note{2-174}{II.174}{White may be absent, but the argument treats color as such as inseparable from the elements. Manorathanandin takes the last line to mean that desire would have to arise as soon as the elements themselves did. Prajñākaragupta speaks here of arising with the body.}
\Note{2-175}{II.175}{Compare \Go{refPe}{Pecchia}, pp. 171–172, on her II.174cd. She points to Dharmakīrti’s commentary on I.58, where people see the same form yet judge it differently. Manorathanandin’s explanation of the next line allows for differences of place, time and nature.}
\Note{2-176}{II.176}{With “these aggregates” the argument returns to the suffering of II.147. Manorathanandin distinguishes four aspects here and in the next verse. The aggregates are impermanent, they are suffering, they are empty of a self that governs them, and they are no self. The faults here are desire and the rest.}
\Note{2-177}{II.177}{The verse printed with Manorathanandin asks how something permanent could be a cause, kāraṇam. We read janakam, “productive,” with the verse printed with Prajñākaragupta. The Tibetan likewise speaks of producing something.}
\Note{2-178}{II.178}{If that one cause could produce them all and never changed, what would keep it from producing them all at once? This is Manorathanandin’s explanation of the first line.}
\Note{2-179}{II.179}{Manorathanandin’s example is seeing. If the color, light and attention are all there but one still can’t see, one can infer the need for something further, the eye. A permanent cause, by hypothesis, could never be absent. With “this suffering” the discussion turns to the second truth, the origin of suffering. \Go{refEl21}{Eltschinger (2021)}, pp. 99–116, translates the argument from “The very fact” through the first half of II.190, his II.179–189.}
\Note{2-180}{II.180}{The first line recurs at I.35. As there, nityam applies to both alternatives. Compare \Go{refSa}{Sakai (2011–2012)}, p. 193 n. 16, on I.35. We follow anyānapekṣaṇāt, “depends on nothing else,” also supported by the Tibetan. The verse printed with Manorathanandin reads bāhyānapekṣaṇāt, “depends on nothing external.” On the two sets of examples see \Go{refEl21}{Eltschinger (2021)}, p. 101 nn. 27–28. Devendrabuddhi includes the parts of a lotus alongside thorns, and such properties as color and texture alongside sharpness.}
\Note{2-181}{II.181}{Manorathanandin and, as \Go{refEl21}{Eltschinger} reports on p. 101 n. 23, Devendrabuddhi identify the speakers as those who explain things by their own nature.}
\Note{2-182}{II.182}{Manorathanandin points to the seed, water and soil on which thorns depend. The last line answers a different objection. A tangible quality might seem to accompany seeing without causing it. Its role, he says, is indirect, through visible form. Prajñākaragupta, after his stanza 736, also asks whether we could show that sight fails without a tangible quality while visible form is still present. Prajñākaragupta identifies what we can touch with the elements from which visible form derives. Compare \Go{refEl21}{Eltschinger (2021)}, pp. 105–106 nn. 46–50, on Devendrabuddhi and Kamalaśīla.}
\Note{2-183}{II.183}{The question is whether suffering arises from God or another permanent cause. Read parigrahaḥ, “taking possession,” with “of a particular place” in II.184. Compare \Go{refER}{Eltschinger and Ratié}, pp. 15–16 n. 72, from hetuḥ here through the first half of II.186, their II.183–185. They make explicit that the wish is for renewed existence. \Go{refEl21}{Eltschinger (2021)}, pp. 106–107 nn. 51 and 59, compares Devendrabuddhi’s and Manorathanandin’s accounts of the permanent causes under discussion and of the wish for rebirth.}
\Note{2-184}{II.184}{Manorathanandin applies the example to taking up a place in the womb. We join tatprāptyāśākṛtaḥ, “brought about by the hope of gaining it,” with “taking possession.” Prajñākaragupta identifies the craving for a place with the wish for existence. Manorathanandin draws “that wish for existence” into the following argument. For the link between taking a place and rebirth compare II.80 and \Go{refEl21}{Eltschinger (2021)}, pp. 107–110, especially nn. 57–60, 65 and 71.}
\Note{2-185}{II.185}{Manorathanandin explains how one craving can stand for three. The wish for existence includes both the wish to gain happiness and the wish to escape pain. The verb sampravartate has no explicit subject. It could also mean that craving arises in every case. \Go{refEl21}{Eltschinger (2021)}, pp. 110–111, takes craving as the subject of sampravartate. Compare the earlier rendering with \Go{refER}{Ratié}, pp. 15–16 n. 72.}
\Note{2-186}{II.186}{The objector cites the teachers’ argument as a parallel to his own. Manorathanandin names Gautama among the teachers. Devendrabuddhi names Vasubandhu, as \Go{refEl21}{Eltschinger (2021)}, p. 111 n. 80, reports. Both Manorathanandin and Prajñākaragupta allow the possibility of birth out of compassion.}
\Note{2-187}{II.187}{Manorathanandin takes nimitta here to mean a contributing cause. He identifies the opponent as a Cārvāka in explaining II.188. See \Go{refEl21}{Eltschinger (2021)}, p. 112 nn. 86–87. For Manorathanandin the material cause of desire is an earlier desire. The body can contribute without supplying that cause.}
\Note{2-188}{II.188}{We divide yuktim anvicchan, “accepting this argument,” with Manorathanandin. He identifies it as the argument from II.186. If desire causes birth and the body in turn causes desire, the two would form just the succession of births the opponent means to deny. Compare \Go{refEl21}{Eltschinger (2021)}, pp. 112–114 nn. 83–95, on the two arguments. The second would deprive the body as well as desire of causal priority.}
\Note{2-189}{II.189}{Why single out craving as the origin of suffering when ignorance and karma also play a part? Manorathanandin takes the stream to be the succession of the five aggregates. The Tibetan has srid pa, “existence,” twice. It makes ignorance a cause of existence and then uses srid pa where the Sanskrit has tṛṣṇā, “craving.” \Go{refEl21}{Eltschinger (2021)}, p. 115 n. 100, joins bhave, “into existence,” with the impetus given to the stream. He also discusses the Tibetan construction “though ignorance too is a cause of existence.”}
\Note{2-190}{II.190}{We read na karmāpi with the Tibetan and Prajñākaragupta. The verse printed with Manorathanandin has ca, “and,” but he supplies the negative. His explanation allows for craving itself to be blocked or for a contributing cause such as ignorance to be lacking. The Tibetan here calls suffering lasting. We retain the Sanskrit negative in anātyantikam because the reason that follows allows for an interruption. \Go{refEl21}{Eltschinger (2021)}, pp. 115–116 nn. 100–102, prints ca and takes karma too to be unmentioned. His II.189 ends halfway through this verse. In Devendrabuddhi’s explanation the immediate link is between desire and action.}
\Note{2-191}{II.191}{We divide neṣṭatvāt as na, “no,” and iṣṭatvāt, “because we grant it.” The answer grants that no enduring traveler is freed. On Manorathanandin’s reading, suffering continues while its causes remain and ceases when they are gone. Compare \Go{refPe}{Pecchia}, p. 185 n. 74, on her II.190cd. \Go{refH97}{Hayes} (1997, p. 8, PV 1.193cd–194) translates from the second half of this verse through II.192. He speaks of a person in distress where Manorathanandin supplies a stream of suffering.}
\Note{2-192}{II.192}{The Tibetan can be read as projecting suffering. Manorathanandin takes duḥkhitam as an adjective and supplies the self that suffers. He compares the effort to avoiding a rope mistaken for a snake. One can act on what one takes to be there. \Go{refH97}{Hayes (1997, p. 8)} extends the argument to the status of nirvāṇa itself. Here the words deny that there is someone to be freed.}
\Note{2-193}{II.193}{Read avasthā, “staying on,” as a word in its own right. Manorathanandin takes the life already set in motion to be the present body. Prajñākaragupta names craving as the missing condition for the next birth.}
\Note{2-194}{II.194}{We take aviruddhasya personally, as does \Go{refPe}{Pecchia}, p. 173 n. 24, on her II.194ab. Manorathanandin explains it by freedom from hatred. The Tibetan also allows “because there’s no conflict with the knowledge of suffering.” Pecchia takes pūrvasaṃskāravāhinī to mean that the arising of compassion carries earlier traces with it. For Manorathanandin compassion springs from earlier practice. \Go{refEl18}{Eltschinger} (2011, translated by Prévèreau), pp. 54–55 nn. 58–61, takes it the same way. He prints aviruddhasya but expressly leaves it untranslated. His II.195–196 span the second half of this verse through the first half of II.196.}
\Note{2-195}{II.195}{We divide vastudharmo dayotpattiḥ. Manorathanandin takes vastu, “the real thing,” to be suffering as an object of compassion. He illustrates ātmāntara with permanence attributed to what is impermanent. For “a different nature” compare \Go{refPe}{Pecchia}, p. 173 nn. 24–25, and \Go{refER}{Eltschinger and Ratié}, p. 8 n. 31, under II.196ab. \Go{refEl18}{Eltschinger (2011)}, pp. 54–55, takes it to mean that a distinct self is projected onto the aggregates. The negative in atadātmake marks the mismatch.}
\Note{2-196}{II.196}{Manorathanandin explains “encountering” as seeing. Compare \Go{refEl18}{Eltschinger (2011)}, pp. 54–55, who takes compassion to have been cultivated already, as in II.194. On the second half through sattvagrahaḥ see \Go{refER}{Eltschinger and Ratié}, p. 5 n. 13, also under II.196ab. What may be absent is belief in a being over and above the stream of suffering. Compare \Go{refPe}{Pecchia}, pp. 173–174 nn. 25–26.}
\Note{2-197}{II.197}{We follow \Go{refPe}{Pecchia}, p. 174 n. 26, on her II.196cd, in reading aghahetau. The Tibetan points to a cause of harm and Manorathanandin speaks of the person who does harm. With ādyahetau in Ono and the verse printed with Prajñākaragupta we might understand “the one who started it.” Where the verse printed with Prajñākaragupta repeats dveṣa, “hatred,” his explanation confirms doṣa, “fault,” the second time. Manorathanandin takes the earlier traces here and in II.198 to be the continuing force of past karma. For “another life” he supplies further suffering. Compare \Go{refEl18}{Eltschinger (2011)}, p. 63 nn. 106–110, on his II.198ab.}
\Note{2-198}{II.198}{Manorathanandin speaks first of fully awakened Buddhas, then of disciples. The verse names neither. See \Go{refEl18}{Eltschinger (2011)}, p. 53 n. 50 and p. 63 nn. 106–110, and \Go{refPe}{Pecchia}, p. 174 n. 28. The Sanskrit uses dayā in II.193–196, kṛpā in II.197 and karuṇā here. Pecchia, p. 173 n. 24, distinguishes dayā as “sympathy.” We translate all three as “compassion” because Manorathanandin himself explains dayā in terms of kṛpā.}
\Note{2-199}{II.199}{Manorathanandin explains parādhīnāḥ, literally “dependent on others,” as having put themselves at others’ service. Compare \Go{refPe}{Pecchia}, p. 174 n. 28, on her II.198cd, and \Go{refEl18}{Eltschinger (2011)}, pp. 53, 63–64 nn. 50, 106, 112–113. On the objection beginning in the next line and the reply through na in II.200 see \Go{refER}{Eltschinger and Ratié}, p. 17 n. 75, on their II.199.}
\Note{2-200}{II.200}{Manorathanandin distinguishes a view acquired through reflection from one present from birth. He calls the first stage the way of seeing. The acquired view is given up there, the inborn view through cultivation. In sahajāhāneḥ we take the final word to be ahāni, “failure to give up.” Compare hānau, “if it has been given up,” in the same line.}
\Note{2-201}{II.201}{The verse and the Tibetan make seeing an “I” necessary for attachment to oneself. So does Manorathanandin. One sentence in the transmitted explanation of Prajñākaragupta (p. 140) appears to reverse the two cases, even though his further argument links the inborn view with attachment.}
\Note{2-202}{II.202}{Manorathanandin understands “rush toward” as rushing toward a place in the womb. The example is someone born again despite having given up the acquired view of a self. On bondage and liberation here and in the first half of II.203 compare \Go{refER}{Eltschinger and Ratié}, pp. 29 n. 99 and 111 n. 204, their II.202. They print duḥkhotpādanahetutvam where we read duḥkhotpādasya hetutvam. Both make causing suffering to arise the mark of bondage.}
\Note{2-203}{II.203}{The negative in aduḥkhotpādahetutvam can fall in two places. \Go{refER}{Eltschinger and Ratié}, pp. 29 n. 99 and 111 n. 204, understand liberation as causing suffering not to arise. The Tibetan also suggests this. We follow the question Manorathanandin asks on p. 80. How could what once caused suffering later cease to cause it while remaining the same throughout? Prajñākaragupta, p. 140, likewise asks whether a self that produced suffering by nature could ever be otherwise. The next line turns to a different proposal. Compare Eltschinger and Ratié, p. 112 n. 208 and pp. 113–114, on their II.203ab.}
\Note{2-204}{II.204}{The proposal is that a person can be called neither impermanent nor permanent. Compare \Go{refER}{Eltschinger and Ratié}, p. 112 nn. 207–209. We follow na vidyete, “there are no such states,” with Prajñākaragupta and the Tibetan. Manorathanandin has na yujyete, “they are untenable.” The next line has yaḥ svabhāvaḥ, “a nature that.” The Tibetan could mean “whose nature.”}
\Note{2-205}{II.205}{We read ato nityaḥ with Prajñākaragupta and the Tibetan. Denying impermanence leaves permanence. Manorathanandin reads ato ’nityaḥ, “therefore impermanent,” so bondage and liberation are possible. \Go{refER}{Eltschinger and Ratié}, p. 114 n. 212, print ato sa nitya ucyatām, which rules out the negative. They take tyaktvā, “having given up,” with the wise in II.204. We take it with the instruction, as in the Tibetan. From “We’ve already described the way” through the first half of II.209 compare \Go{refTa}{Taber}, pp. 85–87, his II.205–208. Taber, p. 86 n. 28, says that he follows the study he lists as \Go{refEl05b}{Eltschinger (2005b)} for the most part and also draws on \Go{refPec15}{Pecchia (2015)}. On p. 85 he names \Go{refF97}{Franco (1997)} as well. On the change in the basis see also \Go{refPe}{Pecchia (2009)}, p. 180 n. 56.}
\Note{2-206}{II.206}{The objection reverses the transformation. If practice brought the way to a mind in which faults had become second nature, why couldn’t faults return once the way has become second nature? Compare \Go{refTa}{Taber}, pp. 86–87 nn. 27–30, on his II.205cd–206ab.}
\Note{2-207}{II.207}{Manorathanandin takes the object to produce the cognition. In the next line tat resumes the cognition that can depart from its nature. We take asyāḥ, “from this,” with skhalat, “straying.” \Go{refTa}{Taber}, p. 87 n. 31, reports that \Go{refPec15}{Pecchia (2015)}, p. 230, takes the causes to differ from this mode of cognition. On the object’s actual form see Taber, p. 90 n. 40.}
\Note{2-208}{II.208}{Manorathanandin’s example is a rope mistaken for a snake. Seeing the rope for what it is dispels the error. He compares the mind’s stains to darkness and mist in the sky. The causes of error can include ignorance within the mind. For this example and the preceding line compare \Go{refTa}{Taber}, pp. 87–88 nn. 31–33, his II.207, and p. 94 n. 50. For the second half see also \Go{refPr17}{Prueitt (2017)}, n. 40.}
\Note{2-209}{II.209}{We separate tat, “so,” as in the Tibetan. Prajñākaragupta sets the earlier time, when one studies and reflects, against the later time, when the way has become second nature. Manorathanandin’s explanation also allows us to take tatprāk as “before that,” before seeing that there is no self. At first the stains are only held in check. Later they lack the causes they need. Compare \Go{refTa}{Taber}, p. 87, whose II.208cd is the question here.}
\Note{2-210}{II.210}{Manorathanandin takes the “real thing” in this comparison to be the stream of mind, capable of giving rise to the insight that there is no self. The next two lines, from nirupadrava through tatpakṣapātataḥ in II.211, repeat I.221. Compare \Go{refEl07}{Eltschinger (2007)}, pp. 232–235, especially n. 77, on I.221, and \Go{refEl18}{Eltschinger (2011)}, p. 56 n. 63, on his II.210.}
\Note{2-211}{II.211}{Manorathanandin illustrates the two directions of causation. Love for someone can turn to hatred of whoever harms them. Hatred can give rise to liking for whoever harms the person one hates.}
\Note{2-213}{II.213}{Compare \Go{refER}{Eltschinger and Ratié}, p. 5 n. 14, on their II.212cd. The question that follows is whether ignorance could be a mere lack of knowledge. Manorathanandin argues that, as a mental factor, it must have an object and present it in some form.}
\Note{2-214}{II.214}{We conjecture ajñānam ukteś, “ignorance … because of what was said,” on the evidence of the Tibetan and Manorathanandin’s appeal to the Buddha. The verse printed with him reads ajñānaṃ yukteś, appealing to reasoning, and ends the line with yuktimat, “reasonable,” where his explanation requires ayuktimat, “unreasonable.” The apparent conflict concerns the teaching that ignorance accompanies a view. Can a view accompany itself? Manorathanandin compares a forest with palāśa trees. The general term can be distinguished from the particular. For the second half and the first line of II.215 compare \Go{refER}{Eltschinger and Ratié}, p. 5 n. 16 and p. 10 n. 41, on their II.214.}
\Note{2-215}{II.215}{We take tanmayaiḥ in II.214 to mean “caused by that,” as Manorathanandin does. The suffix could also express the nature of the faults. Compare the discussion of Śākyabuddhi in \Go{refER}{Eltschinger and Ratié}, p. 10 n. 41. Prajñākaragupta’s commentary marks the passage from nākṣayaḥ here through bhasmavat in II.217 as “two intervening stanzas.” The label alone does not settle their authorship.}
\Note{2-216}{II.216}{We conjecture tyāgasya darśanāt, “because we see them give way.” Shortening one vowel in tyāgasyādarśanāt, printed with Manorathanandin, gives the construction of II.25. With the long vowel we could read “because we do not see them give way.” The Tibetan speaks of seeing them recede. Sāṅkṛtyāyana renders it with a compound of the same sense in his edition of Prajñākaragupta (p. 146 n. 2). The main text there has tyāgasaṃsarjanāt. Manorathanandin speaks of a temporary check, though the wording of his gloss is difficult. He illustrates the objection with copper, which loses its hardness when heated and hardens again as it cools. Where the Sanskrit speaks of what opposes the faults, the Tibetan speaks of the faults’ cessation.}
\Note{2-217}{II.217}{We join doṣavirodhinaḥ at the end of II.216 to anapāyatvāt here, “because what opposes the faults can’t disappear.” In Manorathanandin’s comparison heat leaves the copper, but the insight opposed to the faults stays in place. And ashes don’t turn back into wood. At “Whoever sees a self” three stanzas in āryā meter begin. They end halfway through II.220. We follow \Go{refER}{Eltschinger and Ratié}, p. 13 n. 56, in reading tatrāsyāham. The pronoun asya, “his,” in the verse printed with Manorathanandin gives the line its full thirty morae. The verse printed with Prajñākaragupta has tatrāham, two morae short.}
\Note{2-218}{II.218}{The verse printed with Prajñākaragupta appears to say that craving fixes faults in place. Yet he speaks of hiding faults just before commenting on guṇadarśī, as do the other texts and the Tibetan here. He links “Mine” to taking up the means. We follow Manorathanandin, who connects it with the pleasure. Compare \Go{refER}{Eltschinger and Ratié}, p. 13 n. 56 and pp. 14–15 n. 69. They report that Śākyabuddhi takes the faults to be birth, aging and death.}
\Note{2-219}{II.219}{Compare \Go{refER}{Eltschinger and Ratié}, p. 11 n. 49 and p. 12 nn. 53–54, on their II.218cd–219ab. We take “as long as” to limit the force of “constantly” in II.217. Manorathanandin explicitly matches holding fast with oneself and hatred with the other.}
\Note{2-220}{II.220}{“These two” are holding fast and hating, as both commentators explain. Compare \Go{refER}{Eltschinger and Ratié}, p. 12 n. 53 and pp. 208–209 nn. 82–85, on their II.219cd–220ab.}
\Note{2-221}{II.221}{The last two words of Sanskrit, tasya varjanam, could continue the question. Prajñākaragupta explicitly puts giving up attachment forward as the proposal Dharmakīrti answers. Compare \Go{refER}{Eltschinger and Ratié}, pp. 208–210 nn. 84–85, 87–93.}
\Note{2-222}{II.222}{Manorathanandin matches wishes with the object’s good qualities and hatred with its faults. Compare \Go{refER}{Eltschinger and Ratié}, p. 210 nn. 90–93, on their II.221cd–222ab. They return to the passage extending into II.223 in translating an objection in Devendrabuddhi on p. 271.}
\Note{2-223}{II.223}{All four Sanskrit texts compared here have adṛṣṭiḥ, “failure to see.” Manorathanandin takes this to be the means of giving up the attitudes. An external possession, he explains, can be given up at will. \Go{refER}{Eltschinger and Ratié}, pp. 210–213 nn. 93, 100–101, read adṛṣṭeḥ, “by ceasing to see,” in accord with the Tibetan. On what causes attachment see their pp. 213–214 nn. 102–105.}
\Note{2-224}{II.224}{The question tests whether attachment can stop while one still sees good qualities in its object. The Tibetan and Manorathanandin identify “the basis of suffering” as an interlocutor’s answer to the second question. Compare \Go{refER}{Eltschinger and Ratié}, pp. 214–216 nn. 102–111.}
\Note{2-225}{II.225}{Manorathanandin also connects the idea of ownership to the self. One remains attached to the self even though it produces the idea of ownership that gives rise to suffering. “The rest” includes cognition and the senses. Compare \Go{refER}{Eltschinger and Ratié}, pp. 215–217 nn. 109, 112–115.}
\Note{2-226}{II.226}{We read dvayam, “both,” referring to the self on one side and attachment and the rest on the other. Compare dvayoḥ, “of both,” in the same line and the two references to “both” in the Tibetan. The verse printed with Prajñākaragupta has duḥkham, “suffering.” See also \Go{refER}{Eltschinger and Ratié}, p. 216 n. 113 and p. 219 nn. 120–122.}
\Note{2-227}{II.227}{Compare \Go{refER}{Eltschinger and Ratié}, p. 220 nn. 124–129, on their II.226cd–227ab. The decisive point in the example is the loss of the thought “This is mine.”}
\Note{2-228}{II.228}{The verse printed with Prajñākaragupta has sattvadhīḥ, “the thought of a being.” His explanation, like Manorathanandin’s and the Tibetan, supports svatvadhīḥ, the thought of something as one’s own. Compare \Go{refER}{Eltschinger and Ratié}, p. 220 nn. 126–129.}
\Note{2-229}{II.229}{We read saghṛṇā, “full of disgust,” with the Digital Sanskrit Buddhist Canon, parallel to saspṛhā, “full of desire.” Ono’s transcription of Miyasaka has sā ghṛṇā. For “in the other case” Manorathanandin specifies hair still in place. \Go{refER}{Eltschinger and Ratié}, pp. 220–222 n. 134, report that Devendrabuddhi denies that the fallen hair is still thought of as one’s own. They find ownership mentioned in both cases in Manorathanandin’s text, including the manuscript they cite, and tentatively suggest a negative in the first. On the relations at issue compare their pp. 222–223 nn. 137–143. Manorathanandin gives pleasure inhering in the self and the body being in contact with it.}
\Note{2-230}{II.230}{The verse printed with Manorathanandin leaves “relation” understood and names the faults. The one with Prajñākaragupta names the relation but leaves what is seen to be supplied. Both explanations mention faults. For Manorathanandin it’s the thought of ownership that persists. For Prajñākaragupta it’s the attachment. Compare \Go{refER}{Eltschinger and Ratié}, pp. 223–225 nn. 140–143. On pp. 226–228 nn. 155–158, following Devendrabuddhi, they hear a defender of the self replying to a Sāṃkhya in the second half. Prajñākaragupta introduces this as an answer to someone who might reject inherence and announces the opponent only afterward.}
\Note{2-231}{II.231}{The Sanskrit takes up the previous word for “help.” The Tibetan speaks of producing suffering. Manorathanandin points out that poisoned food can give pleasure at first. We keep the example in Dharmakīrti’s reply, as both Sanskrit commentaries suggest. \Go{refER}{Eltschinger and Ratié}, pp. 229–231 nn. 160–166, 172–173, follow Devendrabuddhi in giving the defender of the self another turn, from “though it predominates” through the first half of II.232.}
\Note{2-232}{II.232}{Prajñākaragupta introduces both claims together. Manorathanandin illustrates the better pleasure with food free of poison, beneficial both now and later. Compare \Go{refER}{Eltschinger and Ratié}, pp. 231–232 nn. 177–178, on their II.232ab.}
\Note{2-233}{II.233}{We follow \Go{refER}{Eltschinger and Ratié}, pp. 232–233 n. 174, in reading nairāśye, “when there’s no hope.” They report that Vibhūticandra knew this reading. The Tibetan and the repeated references to what one can get favor it. All four Sanskrit verse texts compared here have nairātmye, “when there is no self,” as both commentators explain. Manorathanandin compares the woman’s walk to that of an elephant in rut. Compare Eltschinger and Ratié, pp. 232, 236 nn. 177, 192, on the line also quoted by Udayana.}
\Note{2-234}{II.234}{The proposed liberation leaves the self in isolation. Manorathanandin asks what difference remains between that state and destruction. For the three items in the compound compare Śākyabuddhi’s explanation as reported by \Go{refER}{Eltschinger and Ratié}, p. 232 n. 176, on their II.234ab. See also their p. 239.}
\Note{2-235}{II.235}{Love itself is the subject of icchet, “would wish.” For the two halves compare \Go{refER}{Eltschinger and Ratié}, p. 232 nn. 175–177 and p. 242 nn. 206–209.}
\Note{2-236}{II.236}{We read tat, “that,” with the verse printed with Prajñākaragupta and the Tibetan. Manorathanandin’s text has tu, “but,” and he calls grasping at a self the seed. We follow Devendrabuddhi as cited by \Go{refER}{Eltschinger and Ratié}, p. 242 nn. 208–209, in taking the seed to be attachment to the self. Prajñākaragupta’s stanza 827 likewise traces attachment to what one owns through attachment to the self. In the next line we follow Manorathanandin in locating the good quality in what we take as ours. Devendrabuddhi locates it in the self (Eltschinger and Ratié, p. 243 n. 212).}
\Note{2-237}{II.237}{We read cen nedānīm with the verse printed with Prajñākaragupta. The negative carries over to “give it up” in II.238. The verse printed with Manorathanandin has ced idānīm, omitting the negative, though his explanation supplies it. The Tibetan suggests “Then there’s no one now who becomes free from desire.” Prajñākaragupta discusses both constructions, after his stanzas 836 and 841. Compare \Go{refER}{Eltschinger and Ratié}, pp. 243–245 nn. 213–223.}
\Note{2-238}{II.238}{The Tibetan has ’dod, “want,” close in spelling to ’dor, “give up.” The Sanskrit texts agree on tyajati, “gives up.” Compare \Go{refER}{Eltschinger and Ratié}, p. 244 nn. 218–219 and p. 247 nn. 227–231, on their II.237cd–238ab.}
\Note{2-239}{II.239}{Prajñākaragupta gives the example of the pain of parting from someone dear. We read tatkṣaṇam as a compound marking the brief duration of the change of mind. Compare \Go{refER}{Eltschinger and Ratié}, p. 247 nn. 228–232, pp. 249–250 nn. 237–238 and p. 251 n. 247.}
\Note{2-240}{II.240}{Prajñākaragupta explains that desire even for the first woman can return. Compare Devendrabuddhi as cited by \Go{refER}{Eltschinger and Ratié}, p. 251 n. 248. We read viraktaḥ, describing the man, where the verse printed with Prajñākaragupta has viraktau. With Manorathanandin and the Tibetan we take bhede as a condition. The other reading, bhedena, gives “through the distinction.” For “one thing” we follow Manorathanandin, who allows either what we want or what we reject. Eltschinger and Ratié, p. 250 n. 242, follow Devendrabuddhi in taking only what we want.}
\Note{2-241}{II.241}{For Manorathanandin, clinging takes in both favoring and opposing. Each can lead to further likes and dislikes, according to what helps or harms its object. On what counts as faultless compare \Go{refER}{Eltschinger and Ratié}, pp. 250–252 nn. 243–248, on their II.240cd–241ab.}
\Note{2-242}{II.242}{For Manorathanandin “the whole world” here comes down to three things, the self, attachment to it and the means of enjoyment. Prajñākaragupta asks how being a source of suffering could count against the body and its objects without also counting against the self. Ono’s transcription has tatra twice. The verse printed with Manorathanandin has it only after tasya, the one with Prajñākaragupta only before it. Either order gives a regular line. Compare \Go{refER}{Eltschinger and Ratié}, pp. 250–251 nn. 245–247 and pp. 253–254 nn. 255–262.}
\Note{2-243}{II.243}{We take taddoṣe to describe the self as having that same fault, with Śākyabuddhi as reported by \Go{refER}{Eltschinger and Ratié}, p. 254 n. 261. Prajñākaragupta too repeats the question of II.242, though he can be read as speaking of attachment even to the fault itself. Manorathanandin asks how one can give up the fault while remaining attached to the self. In the next line we follow Prajñākaragupta and Eltschinger and Ratié, p. 255 n. 269, in reading bādheta doṣadṛk, “seeing faults could drive it out.” The reading bādhitadoṣadṛk leaves no clear verb for the object sneham, “attachment.” The question now is whether seeing good qualities, the explanation given in II.223, accounts for attachment even to our own senses.}
\Note{2-244}{II.244}{We read darśanāt, “because we see it,” with the Tibetan and the verse printed with Prajñākaragupta. \Go{refER}{Eltschinger and Ratié}, p. 257 n. 276, report darśanāt in \Go{refVe90}{Vetter} but prefer sambhavāt, “because it occurs,” on the evidence of the commentators. Prajñākaragupta’s explanation does speak of its occurrence. In the next line we follow their reading abhāvāt, “because it is absent” (see also p. 258 n. 278). The verses printed with both commentaries have svabhāvāt, “by nature.” But Prajñākaragupta’s explanation explicitly speaks of absence in someone else’s case, as does the Tibetan. Manorathanandin gives the example of someone else’s healthy eye.}
\Note{2-245}{II.245}{Manorathanandin gives the examples of hair, nails and a severed finger. Prajñākaragupta includes what is still to come alongside what is past. Compare \Go{refER}{Eltschinger and Ratié}, pp. 257–258 nn. 274–276 and pp. 259–260 nn. 283–285, 292–293.}
\Note{2-246}{II.246}{We follow Manorathanandin in taking aguṇa here as a fault. He locates the imagined good qualities in what one takes as one’s own. Compare \Go{refER}{Eltschinger and Ratié}, p. 260 nn. 284–292, who note that the passage could also refer to the attachment itself.}
\Note{2-247}{II.247}{The long vowel in tatkāraṇābādhī preserves the negative. The verse printed with Manorathanandin lacks it, but his explanation and the Tibetan require it. He names seeing a self as the cause and includes initiation and meditation on suffering among the practices. Compare \Go{refER}{Eltschinger and Ratié}, p. 260 nn. 289–292, who understand vidhi as an injunction. Both Sanskrit commentators introduce the Sāṃkhya account of liberation in the next line. Distinguishing the conscious person from primal matter is supposed to bring freedom.}
\Note{2-248}{II.248}{“From the senses” follows the Tibetan and the verse printed with Prajñākaragupta. The verse with Manorathanandin has “in the case of the senses,” which can go with the preceding recognition of their rise and fall. He contrasts wishing for better eyes with wishing for a different self. Devendrabuddhi says that people take the self to endure even as parts of the body come and go (\Go{refER}{Eltschinger and Ratié}, pp. 263–265 nn. 305–310).}
\Note{2-249}{II.249}{Manorathanandin explains prakṛtyā here as “by nature.” Compare \Go{refER}{Eltschinger and Ratié}, pp. 264–266 n. 306. On revulsion and the Nyāya account of detachment see their pp. 266–268 nn. 315–325.}
\Note{2-250}{II.250}{We retain asya, “his,” found in all four Sanskrit texts. \Go{refER}{Eltschinger and Ratié}, p. 267 n. 321, print asti, “there is,” in accord with the Tibetan. Manorathanandin supplies both. We follow Eltschinger and Ratié in restoring avasthāntaraiṣaṇāt for avasthāntareṣaṇāt, joining avasthāntara, “another state,” to eṣaṇa, “seeking.” For the limit on the duration of hatred compare their n. 317 and Prajñākaragupta’s stanza 854.}
\Note{2-251}{II.251}{We read tasmin nivṛtte with the verse texts in both commentaries. Manorathanandin takes the subject of “goes back” to be the person. \Go{refER}{Eltschinger and Ratié}, p. 267 nn. 318–321, also allow attachment itself to recover its earlier form. On impartiality compare their pp. 269–270 nn. 327–332.}
\Note{2-252}{II.252}{Manorathanandin stresses freedom from both favor and hostility. Devendrabuddhi pictures one hand rubbed with sandalwood and the other cut off, in the tentative translation of \Go{refER}{Eltschinger and Ratié}, pp. 270–271 n. 332. In their own translation (p. 269) they compare the dispassionate person to a sandalwood tree facing an axe. On p. 270 n. 332 they cite K. R. \Go{refNo60}{Norman (1960)}, pp. 270–271, through \Go{refVe90}{Vetter (1990)}, p. 146 n. 1. In one of Norman’s examples the tree scents the blade that cuts it. Both Sanskrit commentators identify the teacher as the Blessed One. The next line concerns dependence on conditions, as distinct from simply feeling pain. Compare Eltschinger and Ratié, pp. 271–274 nn. 333–341.}
\Note{2-253}{II.253}{Ono’s transcription and the verse printed with Prajñākaragupta read yuktiḥ, “reasoning.” We read muktiḥ, “liberation,” with Prajñākaragupta’s explanation, the Tibetan and Manorathanandin. For Manorathanandin, emptiness here means the absence of a self. The other meditations, on such things as impermanence and suffering, lead up to seeing that absence. Compare \Go{refER}{Eltschinger and Ratié}, pp. 272–276 nn. 335–337, 341, 345–348.}
\Note{2-254}{II.254}{The verse printed with Prajñākaragupta has ittham, “thus,” in place of the first duḥkham. Yet both commentators illustrate the steps with the Buddha’s questions to the monks. Is form permanent? If it changes and brings suffering, can one look on it as mine, as what I am, or as my self? Compare \Go{refER}{Eltschinger and Ratié}, pp. 275–279 n. 348 and nn. 353–361. At the turn to craving Manorathanandin has in mind someone who sees a self. Devendrabuddhi speaks of someone who meditates on suffering. See Eltschinger and Ratié, p. 278 nn. 357–358.}
\Note{2-255}{II.255}{We take necchet as a refusal to admit that anything belongs to a self, as Prajñākaragupta puts the objection. The self itself is still supposed to exist. Manorathanandin understands asya as “of it,” referring to what belongs to the self. \Go{refER}{Eltschinger and Ratié}, pp. 279–281 nn. 362–363, 365–367, take the pronoun to refer to the objector. On his account there is no one who experiences.}
\Note{2-256}{II.256}{Manorathanandin takes each earlier instance of this view to give rise to the next. The Tibetan here has rgyu, “cause.” Devendrabuddhi’s explanation has rgyun, “stream,” corresponding to the Sanskrit santāna (\Go{refER}{Eltschinger and Ratié}, p. 280 n. 364). We retain the ending bījikām given by all four Sanskrit texts. They print bījakām in n. 365. On acting and experiencing compare their pp. 280–282 nn. 365–373.}
\Note{2-257}{II.257}{The Tibetan names the view that there is a self. We retain sattvadṛṣṭim, “the view of a living being,” translated at the end of II.256. The corresponding satkāyadṛṣṭim would add a syllable. Compare \Go{refER}{Eltschinger and Ratié}, p. 280 nn. 364–365, on their II.256.}
\Note{2-258}{II.258}{Manorathanandin and Prajñākaragupta supply the missing step. A seed subjected to the rite fails to sprout. The proponent of initiation argues that someone initiated will likewise have no further birth.}
\Note{2-259}{II.259}{Oil and fire too can keep seeds from sprouting. The next test compares a person’s weight on the scales before and after initiation, as Manorathanandin explains on II.259.}
\Note{2-260}{II.260}{The Sanskrit says literally “Let his weight alone be gone.” Manorathanandin takes this as a possible explanation of what the scales show. He distinguishes two intentions, one associated with false cognition and the other with the craving it produces.}
\Note{2-261}{II.261}{How can these two suffice if karma too is needed? The next verse counts the intentions associated with the two as karma in their own right. On II.262 Manorathanandin also allows a supporting role to traces of past actions.}
\Note{2-262}{II.262}{On intention and karma from II.261 through the first half of this verse compare \Go{refPe}{Pecchia}, p. 183 n. 69, on her II.261. We follow Manorathanandin’s karaṇāni, “instruments.” Ono’s transcription and the verse printed with Prajñākaragupta have kāraṇāni, “causes,” but Prajñākaragupta too gives the eyes as an example of instruments. Manorathanandin explains the objection in terms of merit and demerit. They leave an unseen trace on the self. Initiation is supposed to destroy it, preventing passage to a new birth.}
\Note{2-263}{II.263}{Manorathanandin says the senses arise in connection with one place after another. He understands “no going” as no going to the place of birth.}
\Note{2-264}{II.264}{We read tāni santi na santi kim, repeating “are there,” with Prajñākaragupta. His explanation suggests the contrast between now and a new birth. The verse printed with Manorathanandin has santi tāni nayanti kim. His explanation separates na yanti, “do not go.” It suggests, like the Tibetan, another question. If the mind is there, why don’t the senses go on to the next birth?}
\Note{2-265}{II.265}{The stains include false cognition and attachment to the self, according to Manorathanandin. They account for the mind’s continuing even at death.}
\Note{2-266}{II.266}{Manorathanandin supplies “the mind” as the subject of sandhīyate, “continues,” in II.265. Here we retain the genitive buddheḥ, “of the mind.” It can indicate what the stains would be powerless to sustain or go with “stains” in II.265, as Prajñākaragupta’s explanation suggests. Both commentators give seeing that there is no self as what opposes the faults, and attending to things in the wrong way as what favors them.}
\Note{2-267}{II.267}{Manorathanandin asks what could make a permanent self produce its effects at different times. If nothing else can affect it, the same cause is always there. Compare \Go{refER}{Eltschinger and Ratié}, pp. 174–175 nn. 180–182, on the second half, their II.267ab.}
\Note{2-268}{II.268}{Manorathanandin takes acting as the cause and experiencing the fruit as the result. The verse printed with him has the dual kriyayoḥ in place of kriyā ca, “and acting,” and states that the two roles are distinct from the self. We follow Prajñākaragupta’s text and the Tibetan in making that distinction a hypothesis whose consequence follows in II.269. Mokṣākaragupta quotes kālayoḥ, “at the two times,” in his Tarkabhāṣā, p. 58. Manorathanandin also speaks of two times in his explanation. Compare \Go{refER}{Eltschinger and Ratié}, pp. 174–177 nn. 182, 186, 188–190.}
\Note{2-269}{II.269}{Ono’s transcription repeats “isn’t established” from the preceding line. Both commentaries and the Tibetan instead deny that the proposed consequences refute the argument. A permanent self could never be absent, so how could we test its power by seeing what happens in its absence? Compare II.23 and \Go{refER}{Eltschinger and Ratié}, pp. 177–179 nn. 190–200.}
\Note{2-270}{II.270}{Both commentators deny a self that remembers. Prajñākaragupta explains that the particular causal connection determines which experience gives rise to a memory. Compare \Go{refER}{Eltschinger and Ratié}, pp. 179–181 nn. 199–204, on their II.269cd, and pp. 8–9 nn. 32–35 on their II.270, corresponding to II.270cd–271ab here. The order “mine” and “I” is reversed in Tibetan.}
\Note{2-271}{II.271}{Manorathanandin assigns four false aspects to each truth. All four named here distort the truth of suffering. For “follows the true aspects” he explains artha, “object,” and anurodhinī, “conforming to.” Ono’s transcription has ātma in place of artha. The verse with Prajñākaragupta has ātma too, and avarodhinī in place of anurodhinī. The Tibetan speaks of understanding these aspects.}
\Note{2-272}{II.272}{The three causes of birth here are craving, karma and the body. Compare II.260–262, where the intentions bound up with false cognition and craving themselves count as karma.}
\Note{2-273}{II.273}{We read sambhavaḥ, “arising,” with the verses printed with Manorathanandin and Prajñākaragupta and with the Digital Sanskrit Buddhist Canon. This gives the sprout a verb in English. “Birth” has to be understood with “having three causes” in II.272, as in Manorathanandin’s explanation. Ono’s transcription has janmanaḥ, “of birth,” here and leaves us to supply “arising” in the comparison.}
\Note{2-274}{II.274}{“Both” now refers to a different pair. As Manorathanandin and Prajñākaragupta explain, eliminating craving alone would suffice.}
\Note{2-275}{II.275}{The proposal examined here is that suffering through austerity uses up past karma by letting the practitioner experience its fruit. Manorathanandin on II.275 contrasts this single kind of experience with the many kinds of pleasure and pain that actions can bring.}
\Note{2-276}{II.276}{Manorathanandin says that regretting a gift or an injury can lessen the fruit of either act. It can’t turn pleasure into pain or pain into pleasure. A line about experiencing the fruit in the Tibetan has a parallel in Prajñākaragupta’s explanation. None of the Sanskrit verse texts has this line.}
\Note{2-277}{II.277}{Manorathanandin on II.277 draws two consequences. If austerity exhausts the capacities, no pain should be needed. If it mixes them, a little should suffice. Prajñākaragupta gives the example of plucking a single hair. The compressed phrase can also be read “without a trace of affliction.”}
\Note{2-278}{II.278}{The line divides after nirghātād, “by striking down.” The following ye, “those that,” introduces the measures whose effectiveness is at issue in II.279.}
\Note{2-279}{II.279}{Manorathanandin and Prajñākaragupta distinguish preventing a future action by removing its cause from canceling a past action. Manorathanandin takes the final denial to mean that a person free from faults produces no karma. Prajñākaragupta describes someone who craves a result and acts to obtain it.}
\Note{2-280}{II.280}{Here the argument turns back through Dignāga’s words of praise in reverse order. Both commentators explain that the Buddha protects by teaching the four truths. From that Dharmakīrti infers that he has “gone well,” the meaning of Sugata.}
\Note{2-281}{II.281}{Manorathanandin pairs the three excellences with the three groups in order. The Buddha sees the truth, never falls back and leaves no detail unknown. “Teaching” here extends to the practice that made his teaching possible. Ono’s transcription and the verse with Prajñākaragupta put dayā, “compassion,” before tataḥ, “from that.” The other Sanskrit texts and the Tibetan reverse the order.}
\Note{2-282}{II.282}{The final words could mean that he teaches what is true together with the means to it. Both commentators take the means with his knowledge. For Manorathanandin this recalls the practice that made him a teacher. The verse with Prajñākaragupta has bhūtam, “what is actual,” where the others have satyam, “what is true.”}
\Note{2-283}{II.283}{Manorathanandin takes “this” to mean the four truths. He draws together four grounds for the praise. The Buddha has compassion, has gone well, is a teacher and protects. Prajñākaragupta includes the means just mentioned in what the Buddha undertakes to teach. The Tibetan mentions teaching only once. The Sanskrit mentions it twice. Following Manorathanandin we read the second occurrence in the compound tadupadeśataḥ, “from his teaching.”}
\Note{2-285}{II.285}{In this example arising is the reason, and being subject to ceasing is what must be proved. The last line has neuter tat, “that,” which can refer to the sign. \Go{refK86}{Katsura (1986)}, p. 100, takes it to refer to inference. Manorathanandin asks how the Buddha taught inference and answers that he had to identify the sign. The verse with Prajñākaragupta has masculine sa, which can refer to the necessary connection. Manorathanandin’s explanation too singles out that connection as what the Buddha made clear.}

\bookmark[dest=notes3,level=1]{III   Perception}%
\PageHead{notes3}{Notes on chapter III}{Perception}
\renewcommand{\RightName}{Notes\quad Perception}
\Note{3-1}{III.1}{The two means are perception and inference. For the apparent hairs caused by an eye disorder, see III.7. We read pramāṇa and meya with the verse printed with Prajñākaragupta. The shorter māna and longer viṣaya, “object,” in the verse with Manorathanandin also fit the meter. Compare \Go{refTosaki01}{Tosaki’s} Japanese translation of III.1–24, part 1, pp. 140–172, especially p. 143 on this pairing, and \Go{refFr12}{Franco (2012}, pp. 52–54, especially p. 52 n. 4), who follows \Go{refInami02}{Inami}, Notake, Hayashi and Moriyama (2002) here. \Go{refYi}{Yiannopoulos and Dunne} translate the opening claim in Yiannopoulos (2020, p. 64 and n. 105). Compare Richard P. \Go{refH97}{Hayes (1997}, author’s copy, pp. 1–2), whose II.1–3 are our III.1–3. He takes the last phrase to deny that anyone would pursue the hairs as a goal. We follow Manorathanandin, who asks whether we judge them to be objects. For III.1–63 see \Go{refFN14}{Franco and Notake (2014)}. \Go{refLo18}{Lo (2018}, p. 46 n. 129) cites their p. 29 on the opening words.}
\Note{3-2}{III.2}{We read dhīsadasattvataḥ, “because of the presence or absence of cognition,” with the verse printed with Prajñākaragupta. The verse with Manorathanandin separates dhīḥ, but his explanation gives the same relation. He includes knowing a word’s convention among the other conditions. Compare \Go{refTosaki01}{Tosaki, part 1}, pp. 141–143.}
\Note{3-3}{III.3}{The Tibetan says “in the highest sense” of both the capacity and existence. The Sanskrit says it only of existence. We take proktaṃ, “is said,” with the second case, following Manorathanandin. \Go{refFr12}{Franco (2012}, p. 53 n. 6) prints the dual prokte. The words following the verse in Prajñākaragupta’s commentary mark it as an intervening stanza.}
\Note{3-4}{III.4}{\Go{refTosaki01}{Tosaki (part 1}, pp. 145, 148) identifies the objector as a Mādhyamika on the evidence of a marginal note to Manorathanandin and the commentary of Śākyabuddhi. The verse leaves the speaker unnamed.}
\Note{3-5}{III.5}{The quotation in the Tarkarahasya (p. 65, lines 27–28) supports adṛṣṭeḥ, “because we don’t see,” as does Manorathanandin. The verse printed with Prajñākaragupta has adṛṣṭaś, “unobserved.” The eye and visible form here are conditions of seeing.}
\Note{3-6}{III.6}{Manorathanandin takes the pot as a whole, lifting as an action and number as a quality. The question is whether each has to exist separately for us to think of it. Compare \Go{refTosaki01}{Tosaki, part 1}, p. 151.}
\Note{3-7}{III.7}{The verse with both commentators and the quotation in Jñānaśrīmitra’s Nibandhāvalī (p. 402) have anarthābhiniveśataḥ. Ono’s arthānabhiniveśataḥ makes explicit what the Tibetan and Manorathanandin’s explanation suggest. We do not take the hairs to be objects. For Manorathanandin we can know an absence by inferring it from non-perception. Prajñākaragupta also calls the absence an object. Compare \Go{refFr12}{Franco (2012}, pp. 54–55) and \Go{refTosaki01}{Tosaki, part 1}, pp. 151–152. For Prajñākaragupta on III.7–9ab see \Go{refWatanabe25}{Watanabe (2025}, pp. 79–80, 88–90).}
\Note{3-8}{III.8}{Manorathanandin distinguishes the vivid appearance, a particular event in cognition, from a further thought that takes the appearance as its object. For III.8–10 compare \Go{refTosaki01}{Tosaki, part 1}, pp. 152–155, and the translations by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 144 n. 133 and pp. 133–134 nn. 112–113). On p. 134 Yiannopoulos quotes Devendrabuddhi in \Go{refD04}{Dunne’s translation} (2004, p. 130 n. 124). See n. 114.}
\Note{3-9}{III.9}{“External” follows Manorathanandin’s explanation that there are no corresponding hairs outside the cognition. He also supplies the objector’s conclusion that the general would have to be a particular. \Go{refD06}{Dunne (2006}, p. 513, and \Go{refD11}{2011, p. 104}) takes the general as the subject of the objection. \Go{refWatanabe26}{Watanabe (2026}, p. 96 n. 1) takes it to concern these apparent hairs considered as general.}
\Note{3-10}{III.10}{For Manorathanandin exclusion explains the sameness of form. Compare \Go{refD06}{Dunne (2006}, p. 513, and \Go{refD11}{2011, p. 104}). \Go{refWatanabe26}{Watanabe (2026}, pp. 96–99 nn. 2, 8, 13) takes sameness of form and exclusion as two parallel reasons, as the Tibetan also suggests. He explains how Prajñākaragupta takes rūpa here to mean shaping the object in thought.}
\Note{3-11}{III.11}{The verse printed with Manorathanandin lacks the negative in avastu, “no real thing.” His explanation expressly denies that the general is a real thing. The negative fits the meter and agrees with the text with Prajñākaragupta and the Tibetan. Why would we need our senses if a word gave us the very thing we see? The next proposal distinguishes a word, a separate entity called a name and the thing meant. Compare \Go{refTosaki01}{Tosaki, part 1}, pp. 155–157, and \Go{refYi}{Yiannopoulos and Dunne} on the opening words in Yiannopoulos (2020, p. 134 n. 113).}
\Note{3-12}{III.12}{Manorathanandin compares twins. Sometimes we mistake one for the other, but we needn’t do so every time.}
\Note{3-13}{III.13}{Why go to a pot elsewhere if what the word gives us is a name located in the speaker or hearer? Both commentaries carry the preceding denial over to the mistake about place. On the strength of the Tibetan, \Go{refTosaki01}{Tosaki (part 1}, p. 164) proposes tan na, “that is not so,” for tatra, “there.” We keep tatra with the three Sanskrit texts he reports. The refusal to admit such a cognition already supplies a reason for the contrast.}
\Note{3-14}{III.14}{Manorathanandin asks whether someone who knows the convention ever hears the word without understanding because the name is missing. This is the test of co-absence, as in III.5. \Go{refTosaki01}{Tosaki (part 1}, pp. 159–160, 164–165) takes vyatireka here to concern the failure to establish a separate existence.}
\Note{3-15}{III.15}{According to Manorathanandin, the proposed factor is separate from the mind and has no color or shape. A dream can show us both. Compare \Go{refTosaki01}{Tosaki, part 1}, p. 160.}
\Note{3-16}{III.16}{In Manorathanandin’s example, someone asleep in a room with the door shut dreams of a herd of elephants. The dream elephants take up no room. Read tad with jñānam, “it’s cognition.” The next words refer to other people who are there with the dreamer. Compare \Go{refTosaki01}{Tosaki, part 1}, pp. 160–161.}
\Note{3-17}{III.17}{The verse with Manorathanandin has smṛtā, “held to be,” where the verse with Prajñākaragupta has matā, “accepted.” Manorathanandin himself uses matā in explaining the question. See \Go{refTosaki01}{Tosaki, part 1}, pp. 161–162 and 165, and compare III.224.}
\Note{3-18}{III.18}{The Digital Sanskrit Buddhist Canon reads “one would act.” Both commentaries and the Tibetan support the negative. After “past or future” Manorathanandin supplies “names.” With Devendrabuddhi, as reported by \Go{refTosaki01}{Tosaki (part 1}, pp. 162, 165–166), we supply “things.” Consider Manorathanandin’s examples, “There was a Māndhātṛ” and “There will be a universal monarch named Śaṅkha.” How could we speak of either now?}
\Note{3-19}{III.19}{The objection looks back to III.11. The Tibetan asks whether a word can express a universal on its own. The Sanskrit asks whether we can grasp one on its own. On this view, as Manorathanandin explains, the individual makes the universal manifest. Compare \Go{refTosaki01}{Tosaki, part 1}, pp. 166–168 and 171.}
\Note{3-20}{III.20}{Vyaktir vyakteḥ puts two senses of the same word side by side, “manifestation” and “individual.” On the proposed account, the individual makes the universal perceptible, but one can think of it without the individual. See Manorathanandin on III.20 and compare \Go{refTosaki01}{Tosaki, part 1}, pp. 168–169, 171–172.}
\Note{3-22}{III.22}{The verse printed with Manorathanandin has api kiṃ tasya, “what of it?” His explanation, the text with Prajñākaragupta and Kamalaśīla’s quotation in the Tattvasaṅgrahapañjikā (p. 257) support acikitsyasya, “of what cannot be cured.” The ablative nityatvāt gives permanence as the reason. Compare \Go{refTosaki01}{Tosaki, part 1}, pp. 169 and 172, especially the note on the Tibetan.}
\Note{3-23}{III.23}{We read anurundhan with both commentaries and \Go{refTosaki01}{Tosaki (part 1}, pp. 169–170). Manorathanandin explains that the trace accompanies the cognition as its object. Ono gives anubandhan, “connected with.”}
\Note{3-24}{III.24}{Manorathanandin puts sound alongside smell and taste. How could one unvarying object appear one way in perception and another way in thought? We take śabda as “sound” here, as does \Go{refTosaki01}{Tosaki (part 1}, pp. 170–172). The Tibetan also allows “word.”}
\Note{3-25}{III.25}{A permanent universal cannot be produced as an effect. Manorathanandin supplies the proposal that dependence would connect a separate universal to an individual. Compare \Go{refFr12}{Franco (2012}, pp. 55–56). For III.25–50 see \Go{refTosaki02}{Tosaki’s} Japanese translation, part 2, pp. 73–105.}
\Note{3-26}{III.26}{The verse printed with Prajñākaragupta has svahetunā, “with its own cause,” attached to “is related.” Here svahetutaḥ goes with the effect’s arising “from its own cause,” as in the Tibetan. See \Go{refTosaki02}{Tosaki, part 2}, pp. 76–77.}
\Note{3-27}{III.27}{Where other texts have jātiprasaṅga, “it would follow that it is a universal,” Prajñākaragupta’s has atiprasaṅga, “the consequence would extend too far.” We read apekṣābhāva as the absence of dependence, with his text and the Tibetan. Compare \Go{refFr12}{Franco (2012}, p. 56 n. 15) and \Go{refTosaki02}{Tosaki, part 2}, pp. 78–79. Nothing ties a hare’s horn to this cow. Manorathanandin’s explanation also allows the positive sense of the same letters, the dependence of the cow and its exclusion from what is not a cow on one another.}
\Note{3-28}{III.28}{We read āśrayeṇa, “on the basis of,” with Prajñākaragupta, the Tibetan and Manorathanandin’s explanation. \Go{refTosaki02}{Tosaki, part 2}, pp. 80–81, also rejects the negative nāśrayeṇa. Where this text has avagāha, “going into,” Prajñākaragupta has avatāra, “entry.” Both point to the particulars on which we act. Compare \Go{refFr12}{Franco (2012}, p. 56) on the basis of a universal.}
\Note{3-29}{III.29}{Manorathanandin takes tattvena to mean “as that very universal.” The verse with Prajñākaragupta speaks of repeated latent impressions, vāsanā. We follow darśana, “seeing,” as in the Tibetan. Compare \Go{refTosaki01}{Tosaki, part 1}, p. 164 and \Go{refTosaki02}{part 2, pp. 80–81}, \Go{refFr12}{Franco (2012}, p. 56 nn. 16–17) and the translation by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 111 n. 68).}
\Note{3-31}{III.31}{The verse printed with Manorathanandin has avīkṣaṇāt, “from not seeing.” His explanation and the Tibetan support api īkṣaṇāt, “even … because we see.” The Tibetan also allows “an error about the object or an absence.” For Manorathanandin the form in the cognition is itself a particular. The error lies in taking it to belong to the things. \Go{refTosaki02}{Tosaki, part 2}, pp. 82–84, makes the cognition itself the error. Compare \Go{refFr12}{Franco (2012}, pp. 56–57 n. 18) on how the form extends to the individuals.}
\Note{3-32}{III.32}{Manorathanandin supplies the alternatives of identity and difference. The objection turns on distinguishing one universal from another, for instance cowhood from horsehood. Compare \Go{refFr12}{Franco (2012}, p. 57 and p. 60 n. 34) and \Go{refTosaki02}{Tosaki, part 2}, pp. 84–85.}
\Note{3-33}{III.33}{The verse with Prajñākaragupta has vastu na, “a real thing … not,” where the verse with Manorathanandin reads vastuni, “in a real thing.” We keep the negative with Manorathanandin’s explanation and the Tibetan. Manorathanandin supplies the consequence for the relation to the individuals. His second answer singles out difference. \Go{refFr12}{Franco’s} translation extends the denial here to both identity and difference between universals. Manorathanandin illustrates the bases of our thoughts with individual animals. Compare Franco (2012, p. 56 n. 15 and p. 60 n. 34) and \Go{refTosaki02}{Tosaki, part 2}, p. 85.}
\Note{3-34}{III.34}{Manorathanandin gives the examples “There was a pot” and “There will be a pot.” Both he and Prajñākaragupta take sat, “something that exists,” as the subject of the question. Compare III.18 on a name, and \Go{refTosaki02}{Tosaki, part 2}, pp. 85–86.}
\Note{3-36}{III.36}{Only “without stumbling” is explicit here. Manorathanandin and Prajñākaragupta supply the opposite for the young Brahmin. Manorathanandin adds that we have no such hesitation about calling a past or future pot a pot. Compare \Go{refTosaki02}{Tosaki, part 2}, pp. 87–88.}
\Note{3-38}{III.38}{Manorathanandin imagines calling a useless son “a barren woman’s son.” Conversely, pradhāna, “chief,” is the Sāṃkhya term for primal matter, here treated as powerless, and can be transferred to a highly capable person. The Tibetan links “powerless” to the first example. Compare \Go{refTosaki02}{Tosaki, part 2}, p. 89.}
\Note{3-39}{III.39}{Manorathanandin asks us to close our eyes. The word “pot” brings the same pot to mind whether the pot is still there or has been destroyed.}
\Note{3-40}{III.40}{Sāmānya means both “universal” and “likeness” here. The two cognitions are the ones words evoke before and after the thing perishes. See III.19–20 and Manorathanandin on this verse. Compare \Go{refTosaki02}{Tosaki, part 2}, pp. 92–93.}
\Note{3-41}{III.41}{The two forms would be what marks this thing out and what it shares with another. The verse with Prajñākaragupta ends the first question with rūpam, “form.” The verse with Manorathanandin begins the second with tathā, “in that case.” His explanation supplies “form” in the first question. See III.25 and \Go{refTosaki02}{Tosaki, part 2}, pp. 93–95.}
\Note{3-42}{III.42}{The second tayor, “of the two,” puts the possessive itself in question. Manorathanandin explains that being set apart from other things needn’t be a further thing alongside the two individuals.}
\Note{3-43}{III.43}{Ono’s electronic text has ca and omits the final na. Reading cet and na with the verse accompanying Manorathanandin gives both the condition and the rejection. Each individual would produce its own universal. On the view under examination, a universal is one and permanent. Compare \Go{refTosaki02}{Tosaki, part 2}, pp. 96–97.}
\Note{3-44}{III.44}{The Tibetan tsam and the verse in both Sanskrit commentaries support mātra, “mere.” Ono’s electronic text reads sattā, “existence.” Compare I.269, where perishing follows from the very existence of a sound. \Go{refTosaki02}{Tosaki, part 2}, p. 98, draws attention to this parallel.}
\Note{3-45}{III.45}{Ono and the text with Prajñākaragupta read the passive apekṣyate. We take apekṣate with Manorathanandin, with the cognition as subject and convention as object. In his explanation what matters is whether one has to recall the convention. Compare \Go{refTosaki02}{Tosaki, part 2}, pp. 99–100.}
\Note{3-46}{III.46}{For Manorathanandin we see one cow, then a different cow, and think “It’s the very same one.” The closeness lies in their power to give rise to the same kind of cognition.}
\Note{3-47}{III.47}{Manorathanandin gives two examples. The eye, its object, light and attention all help produce one visual cognition. And on the other side’s account, cowhood belongs to cows alone. Neither case needs a further universal to explain the grouping. Compare \Go{refTosaki02}{Tosaki, part 2}, pp. 101–102.}
\Note{3-48}{III.48}{An objection is implicit. We don’t see the sense faculties either, yet we admit that they exist. Manorathanandin explains that we infer them because even with an object and attention present, cognition sometimes arises and sometimes doesn’t. Compare \Go{refTosaki02}{Tosaki, part 2}, pp. 102–103.}
\Note{3-49}{III.49}{The pause after rūpavattvāt, “because they have form,” follows Prajñākaragupta. In tacchabdarūpāt we distinguish the word and the individual’s form, as the Tibetan does. \Go{refTosaki02}{Tosaki, part 2}, p. 104, follows Devendrabuddhi on this point. He takes Manorathanandin to mean instead “the form of the individual’s name.”}
\Note{3-50}{III.50}{Manorathanandin calls producing a cognition of itself the least a thing can do. For him the mark of unreality is the inability to do anything at all. Compare \Go{refFr12}{Franco (2012}, p. 57 n. 20) and \Go{refTosaki02}{Tosaki, part 2}, pp. 104–105.}
\Note{3-51}{III.51}{Manorathanandin illustrates the three cases with being produced, failing to perceive what would have been seen if present, and being knowable. Compare I.205. \Go{refFr12}{Franco (2012}, pp. 57–59) discusses two readings in Prajñākaragupta. One applies the division specifically to reasons in inference. For the opening half of the verse see \Go{refTosaki02}{Tosaki, part 2}, p. 90.}
\Note{3-52}{III.52}{Compare III.34 and \Go{refFr12}{Franco (2012}, p. 58 n. 25) on past and future things.}
\Note{3-53}{III.53}{Both Manorathanandin and Prajñākaragupta supply the qualification paramārthataḥ, “strictly speaking.” For the end of III.53 and the second half of III.54 see \Go{refTosaki01}{Tosaki, part 1}, p. 144 and \Go{refTosaki04}{part 4, p. 148}, and \Go{refFr12}{Franco (2012}, p. 54 n. 8 and pp. 58–59 n. 26).}
\Note{3-54}{III.54}{Manorathanandin explains the division in III.1. Perception gives the particular in its own form. Inference reaches that same particular through a general form. Where the Sanskrit gives the inquiry into existence as a second reason, the Tibetan speaks of effective action for those who inquire whether a thing exists.}
\Note{3-55}{III.55}{Manorathanandin and Prajñākaragupta give the opening statement to Dharmakīrti. One could also take the whole verse as an objection. The “second way” is inference.}
\Note{3-56}{III.56}{Manorathanandin takes the last claim to be that inference grasps the very thing in its own form. He refers back to the argument beginning at III.11.}
\Note{3-57}{III.57}{Only the first runner can get a jewel by following the light. Ono and the verse alongside Prajñākaragupta have the singular abhidhāvataḥ. The quotation in the Siddhiviniścayaṭīkā, p. 606, has the dual abhidhāvatoḥ and aviśeṣe, “though there is no difference.” Prajñākaragupta too says that the errors do not differ, despite viśeṣe in the accompanying verse. Compare \Go{refFr12}{Franco (2012}, pp. 58–59 nn. 27–29). His n. 28 also points to \Go{refMcC11}{Laurence McCrea’s} translation (2011, p. 321).}
\Note{3-59}{III.59}{To grasp something independently here is to grasp it without relying on another object to make it known. See Manorathanandin on III.59–60.}
\Note{3-60}{III.60}{The verse speaks of a connection “with its basis.” Manorathanandin and Prajñākaragupta bring out two requirements. The sign must be a property of the subject, and it must be tied to what is to be proved. The separate words artha āśrayaḥ in the texts accompanying both commentaries give the line its full meter where Ono has arthāśrayaḥ.}
\Note{3-62}{III.62}{With Ono and the Tibetan we read gatir dharmiṇi jāyate, “knowledge arises about the subject.” Prajñākaragupta’s verse has varttate, “occurs,” and the verse with Manorathanandin has bhūtir dharmiṇi jñāyate, “the occurrence in the subject is known.” In the second line the Tibetan and Manorathanandin support ekāntenaiva, “exclusively,” where Ono divides ekaṃ tenaiva.}
\Note{3-64}{III.64}{Manorathanandin takes “one” in the objection to mean one means of knowledge, perception. He grants the premise about what doesn’t exist, but points out that what we know under a general form is the particular, which does exist. In Prajñākaragupta’s account the objection counts one object of knowledge. The reply identifies it as the particular, known in two ways, as in III.53–54. \Go{refTosaki04}{Tosaki, part 4}, p. 148 nn. 3 and 5, takes “one” to mean one object but assigns this reading to Manorathanandin, whose Sanskrit here explicitly names perception. See Tosaki, part 4, pp. 149–139, for III.64–75.}
\Note{3-65}{III.65}{Ono’s asadbhāvasyāpi niścayāt gives the reason, “because we can be certain even of nonexistence.” Prajñākaragupta’s text and the Tibetan agree in sense. The verse with Manorathanandin has the nominative viniścayaḥ, “certainty.” He points out that even a Cārvāka claims certainty that there’s no next world and admits some means of reaching that certainty. Denying that something can be known also involves certainty about an absence. Compare \Go{refTosaki04}{Tosaki, part 4}, pp. 147–146 n. 6.}
\Note{3-66}{III.66}{Ono and the verse with Prajñākaragupta give jāte. The ablative jāteḥ in Manorathanandin’s explanation agrees with the Tibetan “because it arises.” This gives the reason a sense cognition cannot have absence as its object. See \Go{refTosaki04}{Tosaki, part 4}, p. 146 n. 9.}
\Note{3-67}{III.67}{The nominative vinivṛttiḥ in the Sanskrit text identifies the failure to perceive with the certainty. \Go{refTosaki04}{Tosaki, part 4}, p. 146 n. 10, reads “from the failure of perception.” He reports this ablative in the first of his Sanskrit texts. The Tibetan and Prajñākaragupta’s explanation agree in sense. How can we ascribe to perception itself a judgment made when perception fails? For the conditions of using such a failure as a sign, see III.72.}
\Note{3-68}{III.68}{Manorathanandin explains that we know the connection between our thoughts and our actions. We infer thought in others from their actions. Prajñākaragupta’s text has vyāhāra, “speech,” as does the Tibetan. Vyavahāra, “dealings,” in Ono and the verse with Manorathanandin adds a syllable. Compare \Go{refTosaki04}{Tosaki, part 4}, p. 145 n. 11.}
\Note{3-69}{III.69}{Prajñākaragupta’s verse reads durdṛṣṭer etad, “this, owing to misjudgment.” The Tibetan also gives a reason. Ono reads durdṛṣṭer atad, which can mark what is mistaken for a sign as something that is no sign. Compare \Go{refTosaki04}{Tosaki, part 4}, pp. 145–144 n. 12.}
\Note{3-70}{III.70}{Manorathanandin gives two examples. Smoke is a sign of fire because it comes from fire. A śiṃśapā is a sign of a tree because a śiṃśapā is by nature a tree. Compare \Go{refTosaki04}{Tosaki, part 4}, p. 144 n. 13.}
\Note{3-71}{III.71}{The feature in question is the sign’s necessary tie to what we infer from it. The texts with Manorathanandin and Prajñākaragupta use different cases with vinā, “without,” the ablative and accusative respectively. Both give the same sense. Compare \Go{refTosaki04}{Tosaki, part 4}, pp. 144–143 nn. 14–16.}
\Note{3-72}{III.72}{With Manorathanandin we distinguish dṛśye, “capable of being seen,” from adṛśye, “unseen.” Prajñākaragupta’s verse has dṛśyadarśanahetuṣu, “among the conditions for seeing a visible thing.” Where smoke would be visible, failure to see it rules it out. Failure to see fire when it would be visible also rules out smoke, which needs fire. Likewise, where there’s no tree there’s no śiṃśapā. Compare I.4 and \Go{refTosaki04}{Tosaki, part 4}, pp. 142–141 nn. 17–21.}
\Note{3-73}{III.73}{Manorathanandin gives the example of someone whose father is away in another region. He doesn’t deny that his father exists simply because he can’t see him now. Ono’s akṣaiś cet, “if by the senses,” introduces an objection. The verse with Manorathanandin reads akṣais tat, “that by the senses,” but he also treats this as an objection. Compare \Go{refTosaki04}{Tosaki, part 4}, p. 140 n. 22.}
\Note{3-74}{III.74}{The Tibetan distinguishes the senses and powers. Manorathanandin takes the faculty itself as a power. He gives the power of food to relieve hunger as another example. For buddhijanma, “the arising of cognition,” his text has the equivalent buddher janma. Compare \Go{refTosaki04}{Tosaki, part 4}, pp. 140–139 n. 23.}
\Note{3-76}{III.76}{The objection combines a particular color, such as this blue, with impermanence, which is general. How could either perception or inference alone give us both? See Manorathanandin on this verse. His example and the Tibetan give “color” for varṇa here and in III.79.}
\Note{3-77}{III.77}{Manorathanandin imagines someone who saw a fire and later, seeing smoke, judges “That’s the very same fire.” Smoke indicates fire, but what establishes its tie to this particular fire? The verse with Prajñākaragupta has apratītitaḥ, “because the connection is not known,” for aprasiddhitaḥ, “because it has not been established.” Later the Tibetan reads “because there is nothing to be known” where the Sanskrit texts give meyabahutvāt, “because there are many things to be known.”}
\Note{3-79}{III.79}{The texts with both commentaries and the Digital Sanskrit Buddhist Canon have prasajyate under the negative, “doesn’t arise.” With the optative prasajyeta in Ono’s transcription we would have “wouldn’t arise.”}
\Note{3-80}{III.80}{Manorathanandin explains avasturūpam as “a feature of something unreal,” with impermanence understood. He distinguishes the general form that appears in thought from the real thing we judge to be impermanent. The verse printed with him has siddhe, but his explanation takes siddheḥ, “of its establishment,” as in the verse with Prajñākaragupta.}
\Note{3-81}{III.81}{The verse alongside Prajñākaragupta has liṅgadhīḥ, “cognition of the sign.” The alternative liṅgidhīḥ recorded there on p. 228 n. 2 agrees with Manorathanandin and the Tibetan. It names the second cognition, that of what the sign indicates.}
\Note{3-82}{III.82}{For a quotation of this verse see Kamalaśīla’s Tattvasaṅgrahapañjikā, p. 428.}
\Note{3-84}{III.84}{Manorathanandin gives two cases. Impermanence pervades being produced. Fire pervades smoke. What is pervaded serves as the sign.}
\Note{3-85}{III.85}{The qualification from III.72 matters here. Failure to perceive something that would have been perceptible can establish absence. Compare III.88 and III.94.}
\Note{3-86}{III.86}{Manorathanandin cites fire to rule out cold, or to rule out the presence of someone whose hair stands on end from the cold. The second argument rules out the cause.}
\Note{3-87}{III.87}{The verse with Manorathanandin reads dharmasya svabhāvoktyā, “by stating the nature of one property.” His explanation speaks of stating its existence. We read bhāvasya sadbhāvoktyā with Ono and the text accompanying Prajñākaragupta. The Tarkarahasya, p. 60, combines dharmasya with sadbhāvoktyā.}
\Note{3-89}{III.89}{For Manorathanandin, one can state the non-perception directly or imply it by naming what conflicts with the thing denied. Prajñākaragupta takes “its own word” to be the name of the conflicting thing, such as fire. In yasyāpramāṇam we divide yasya apramāṇam, “for whom it is no means of knowledge.” The Tibetan and both Sanskrit explanations confirm the negative.}
\Note{3-90}{III.90}{Prajñākaragupta traces the steps. Smoke indicates fire. Fire rules out cold.}
\Note{3-91}{III.91}{The Sanskrit pairs two verbs that sound alike, “without establishing” and “without closing off.” Manorathanandin explains the latter as excluding the possibility of perceiving what is denied. Ono and the verse alongside Prajñākaragupta have nyāyānusāriṇī, “in accord with sound reasoning.” The form sāmnāyānusāriṇī in the text with Manorathanandin could instead give “in accord with tradition.”}
\Note{3-92}{III.92}{We join sarvavit and pretyabhāva in a single compound with pratiṣedha, “denial.” Compare \Go{refPe}{Pecchia (2009}, pp. 174–175 nn. 33–34). Manorathanandin gives each denial its own ground. A person is said to lack knowledge of everything because he speaks, and to have no existence after death because he is human. \Go{refKa03}{Kataoka (2003}, p. 25 n. 36 of the author’s copy) translates III.92–94, citing \Go{refTosakiBook}{Tosaki (1979)}. He supplies a soul as the subject of existence after death.}
\Note{3-93}{III.93}{\Go{refPe}{Pecchia (2009}, p. 175 n. 35) reports the division yad yukti in Miyasaka’s Sanskrit text. That would bring in “reasoning.” We read yady ukti, “if speech,” with Manorathanandin’s explanation. The person in question would be someone who speaks and knows everything.}
\Note{3-94}{III.94}{A thing might exist and still escape detection. For “of this sort” we adopt \Go{refTosakiBook}{Tosaki’s} īdṛkṣānupalambhanam as reported by \Go{refPe}{Pecchia (2009}, p. 175 n. 36). The Siddhiviniścayaṭīkā, p. 530, quotes that reading. The verses printed with both Sanskrit commentaries have īdṛk kva, which would introduce “where?” In the second line tan na, “so there is no,” agrees with Manorathanandin and the Tibetan against tatra, “there,” in Ono and the printed text with Prajñākaragupta. Pecchia (p. 175 n. 37) also reports the negative in a manuscript of Prajñākaragupta’s commentary. For the passage beginning at III.93cd she refers in n. 38 to translations by Tosaki (1979, pp. 167–169) and \Go{refKa03}{Kataoka (2003}, p. 61 n. 36).}
\Note{3-95}{III.95}{Manorathanandin takes the second example as a challenge to the Sāṃkhya account. In the very respect in which something already exists, how can it come into being?}
\Note{3-99}{III.99}{Manorathanandin limits the example to a thing one could see if it were present. The sign tells us when to speak and act on its absence. Ono and the verse with Manorathanandin have asaṃvṛtteḥ. We read asaṃvṛteḥ, “because it is no secret,” with the verse accompanying Prajñākaragupta. Manorathanandin explains it in just this sense.}
\Note{3-100}{III.100}{Manorathanandin and Prajñākaragupta distinguish three cases. We fail to perceive the thing itself, a cause it requires, or a property that must be present wherever it is. As in III.72, adṛśye here means “unseen.”}
\Note{3-101}{III.101}{The argument returns to III.76 and III.79. In inference we attribute impermanence to color in general. In Manorathanandin’s other case we see a particular color, itself impermanent, and then judge it to be impermanent. Prajñākaragupta too refers back to III.79.}
\Note{3-102}{III.102}{The texts accompanying Manorathanandin and Prajñākaragupta read caindriyāt. Manorathanandin supplies “perception” after “sensory.” Ono divides ca indriyāt, “and from the sense faculty.” With Manorathanandin we take the negative in the second line to apply twice. The line can also be read “Words can’t express the thing as having several forms.”}
\Note{3-103}{III.103}{For Manorathanandin a person can see the color and still fail to recognize its impermanence. The text accompanying Prajñākaragupta ends with anumānasya siddhaye, “for the establishment of inference.” Its variant on p. 236 n. 3 agrees with Manorathanandin’s anumānaṃ pravartate, “inference comes into play.” The Tibetan makes the purpose explicit.}
\Note{3-104}{III.104}{Manorathanandin imagines a conjurer showing two similar balls in such quick succession that we take them for one. The Tibetan mentions the balls alone. For III.104–107 compare the translation by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, pp. 206–207 nn. 72–75).}
\Note{3-105}{III.105}{We read dīpādiṃ nāśinam, “a lamp or the like as it perishes,” with the texts alongside both Sanskrit commentaries. The Tibetan speaks of seeing the perishing of the lamp. Manorathanandin takes this to be an actual break in the succession, when no similar thing arises immediately afterward. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 206 n. 74) on distinguishing a lamp from its successor.}
\Note{3-106}{III.106}{Manorathanandin gives the example of a seed. We can miss its power to produce a sprout because no sprout appears at once.}
\Note{3-107}{III.107}{Manorathanandin takes the delusion to be mistaking a succession for a single thing, as in III.104. He identifies the people of great intellect as yogins. For vyavasyanti, “judge,” compare the quotation in the Tarkarahasya, p. 40, line 23.}
\Note{3-108}{III.108}{Ono’s vyāvṛtteḥ, “because it is set apart,” agrees with the causal wording of the Tibetan. Manorathanandin takes vyāvṛtte with “the thing,” describing it as set apart from everything else.}
\Note{3-109}{III.109}{Manorathanandin explains pratibhāḥ as judgments. Compare the translations of the last three quarters by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 232 n. 7 and p. 282 n. 120). They speak of appearances in the first passage and cognitions in the second.}
\Note{3-110}{III.110}{Manorathanandin attributes this account to other teachers. Here perishing means that a succession has come to an end. Compare the lamp in III.105.}
\Note{3-111}{III.111}{Manorathanandin here reads “a relation to existence.” The Tibetan gives two alternatives. Both Manorathanandin and Prajñākaragupta on III.113 distinguish existence from the relation to it.}
\Note{3-112}{III.112}{The sixth case in Sanskrit is the genitive. If the lack of a relation bars us from speaking of “the absence of a thing,” how can we use the genitive for the two ends? In Manorathanandin’s example, existence is the interval between two absences. He puts “the two absences” in the genitive, abhāvayoḥ.}
\Note{3-114}{III.114}{Manorathanandin explains that to call something an effect presupposes it wasn’t there before. A cause in turn is what produces an effect. The Tibetan takes the opening words “since there’s no relation” with the preceding argument.}
\Note{3-115}{III.115}{Prajñākaragupta explains “the thing’s own cause” as the cause in which the effect inheres. Compare the quotation in Kamalaśīla’s Tattvasaṅgrahapañjikā, p. 33.}
\Note{3-117}{III.117}{The relation expressed in “the prior absence of a thing” is one we set up in thought. See Manorathanandin on this verse and the challenge about the genitive at III.112.}
\Note{3-118}{III.118}{This answers the example of the fire at III.77–78. Manorathanandin supplies “is no means of knowledge” and takes na vā as introducing an alternative. Prajñākaragupta reads the first line as denying that we recognize the very same particular. His verse continues na ca, “nor,” as does the Tibetan.}
\Note{3-119}{III.119}{The example would be the very thing the inference is meant to establish. The Tibetan explicitly asks what use another means of knowledge would be.}
\Note{3-120}{III.120}{The text alongside Prajñākaragupta gives sadbhāvasiddhiḥ, “establishing existence.” With Manorathanandin we read tadbhāvasiddhiḥ, “establishing that it is the very same thing.” Prajñākaragupta’s explanation too asks whether the later object can be the earlier one.}
\Note{3-121}{III.121}{The Tibetan gives the last clause as “when one is established, both are established.” The Sanskrit speaks of establishing one thing in both cases. See Manorathanandin on III.120–121.}
\Note{3-122}{III.122}{For Manorathanandin either the sign’s connection with that very thing is established already, or we lack assurance that it holds. Another possible reading is that reliance on a sign doesn’t exclude memory. The verse with Prajñākaragupta has cihna where this text has liṅga. Manorathanandin uses both words for “sign.”}
\Note{3-123}{III.123}{Manorathanandin understands this perception as self-awareness. If conceptual thought were present, we would be aware of it. For III.123–124 compare the translation by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 132 nn. 107–110). In her translation of Prajñākaragupta on III.123–132, \Go{refBae21}{Bae (2021}, pp. 115–116 n. 9) also gives the converse reading of nāmasaṃśrayaḥ. Names depend on conceptual thought.}
\Note{3-125}{III.125}{Where Ono has icchā, “wish,” we read vetti, “knows,” as in the texts accompanying both Sanskrit commentaries. The Tibetan also has “knows.” Sāṅkṛtyāyana’s edition of Prajñākaragupta has vo, “your,” and iti vetti. The variant on p. 246 n. 1 supports me, “my,” and vetti ceti. \Go{refBae21}{Bae (2021}, p. 129 nn. 16–17) prints me and iti vetti. She reports an uncertain reading for the pronoun in the manuscript of the commentary. For me compare the quotations in the Siddhiviniścayaṭīkā, pp. 43–44.}
\Note{3-126}{III.126}{Manorathanandin explains the test in his comment on III.127. If we perceived a separate universal as well as a particular, two forms would appear in the cognition.}
\Note{3-127}{III.127}{Ono’s electronic text repeats saṃketasyāpravṛttitaḥ from III.128. With the verse accompanying Manorathanandin we read pravṛttāv asti sambhavaḥ, governed by the preceding na. \Go{refBae21}{Bae (2021}, p. 132 n. 46) also reads pravṛttāv. She reports pravṛtter in Sāṅkṛtyāyana’s edition of Prajñākaragupta and in a manuscript of the commentary. The Tibetan likewise denies the possibility of words applying to particulars.}
\Note{3-128}{III.128}{Manorathanandin explains that we establish a convention so we can understand a word later. The particular seen when we learned the word is gone by then.}
\Note{3-129}{III.129}{The Tibetan ends “that is not an object of the senses.” With Manorathanandin we take tadā to mean “then” and supply “is no longer there.” The same adverb recurs in III.130.}
\Note{3-130}{III.130}{\Go{refBae21}{Bae (2021}, p. 133 n. 55) reads hi, “for,” with Sāṅkṛtyāyana’s edition and a manuscript of Prajñākaragupta. We read ca, “and,” with the verse accompanying Manorathanandin.}
\Note{3-131}{III.131}{The Sanskrit repeats asya, “of that,” from III.129. Manorathanandin explains that what the speaker singles out is the object as distinguished in thought from everything else.}
\Note{3-132}{III.132}{Sāṅkṛtyāyana’s edition of Prajñākaragupta has avicāraṇāt, “because one does not examine.” The variant on p. 248 n. 2, avibhāvanāt, gives “because one does not discern,” as in Manorathanandin’s explanation. \Go{refBae21}{Bae (2021}, p. 134 n. 65) reports avibhāvanāt in a manuscript of Prajñākaragupta. Following Manorathanandin’s explanation, we take anudita to mean that no one has stated the connection. In the first reading of the reply, Bae (p. 127) takes the second line to deny an intrinsic connection between word and object. The Tibetan speaks of a connection that has not been made.}
\Note{3-133}{III.133}{The quotation in the Siddhiviniścayaṭīkā, p. 36, and Manorathanandin’s explanation support the dual manasoḥ, “of two acts of mind.” The verses printed with both Sanskrit commentaries have manaso, which here would be singular. Manorathanandin takes quick succession as a concession to someone who rules out simultaneous cognitions. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 120 n. 90).}
\Note{3-134}{III.134}{Manorathanandin gives the example of someone looking at a cow while thinking of a horse. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 122 n. 93).}
\Note{3-135}{III.135}{For Manorathanandin, if speed could make the flashes merge, why couldn’t it do the same for the gaps between them? Prajñākaragupta instead takes the reply to mean that the proposed explanation is equally available to those who hold perception to be free of conception. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 123 n. 94).}
\Note{3-136}{III.136}{The argument tests the claim that only one cognition can occur at a time. With the five senses and thought all active, each would have to wait for the other five. The verse printed with Manorathanandin reads śabdārtheṣu, but his explanation speaks of all the objects, sarve ’rthāḥ, agreeing with the other Sanskrit texts and the Tibetan. For excerpts from III.136–137 compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 127 n. 100).}
\Note{3-137}{III.137}{As Manorathanandin and Prajñākaragupta point out, we hear the sounds of a rapidly spoken word in sequence, even without five other cognitions coming between them. See also \Go{refYi}{Yiannopoulos} (2020, p. 116).}
\Note{3-139}{III.139}{Ono gives vā etad, “or this,” introducing a second answer. The verse with Prajñākaragupta has ca etad, “and this,” and the one with Manorathanandin has vai tad, “indeed that.” All three make the objection common to both sides.}
\Note{3-140}{III.140}{Ono and the text accompanying Prajñākaragupta read dṛśā dhatte, “produces through sight.” With Manorathanandin we read dṛg ādhatte, “sight produces.” The preceding adjective then describes sight impaired by following the firebrand. For Manorathanandin the vivid circle appears in sight itself. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos (2020, p. 128 n. 101), who use the instrumental dṛśā.}
\Note{3-141}{III.141}{Manorathanandin names Śaṅkarasvāmin among those who argue this way. The baby is meant to provide an example both sides accept.}
\Note{3-142}{III.142}{Manorathanandin takes the means of learning a convention to be reflection.}
\Note{3-143}{III.143}{With the Tibetan and Prajñākaragupta we read mano ’vyutpannasaṃketam, a mind untrained in convention. Manorathanandin reads vyutpanna and takes the training to date from a previous birth. The quotation in the Dharmottarapradīpa, p. 12, has the negative with a correction to the positive. Prajñākaragupta asks what would then prevent sense cognition, too, from becoming conceptual later. We join the sounds of syāt and śeṣavat as in the verse printed with Prajñākaragupta. Compare I.18.}
\Note{3-145}{III.145}{Manorathanandin includes in accepted usage both what qualifies what and the customary order of the words. The Nyāyamañjarī, I, p. 238, quotes sakalaṃ caitat, “all this.” Saṃkalayyaitat, “having put this together,” adds a distinct act after the separate apprehensions. Compare the Tarkarahasya, p. 25.}
\Note{3-146}{III.146}{The staff, the man and the relation between them can all be grasped before one judges that the man has a staff. Manorathanandin explains why a universal cannot play the part of the staff.}
\Note{3-147}{III.147}{For Manorathanandin what appears is the word “cow” and the color and shape of an individual animal.}
\Note{3-148}{III.148}{The form recalled in thought is indistinct, the appearance in sight vivid. Manorathanandin asks how perception and thought could be distinguished if one appearance served for both. With the verse accompanying his commentary we read netragocare, “in the object before our eyes,” where Ono has netragocaram.}
\Note{3-149}{III.149}{Inherence is the relation supposed to bind a universal to its bearer or a whole to its parts. The cloth is the whole, the threads its parts. The verse with Prajñākaragupta has samavāyagrahāt, “from grasping inherence.” His explanation denies that the senses grasp it. This supports samavāyāgrahāt, “from failing to grasp inherence,” with Manorathanandin and the Tibetan. Manorathanandin names the universal and its bearer, jātitadvatoḥ, as the pair in the first line. \Go{refLo18}{Lo (2018}, pp. 157–158 n. 362) supplies the object and the cognition.}
\Note{3-152}{III.152}{We read ekāpoddhārataḥ, “by picking one out,” with the texts accompanying both Sanskrit commentaries. Ono has ekāpodhārataḥ. Manorathanandin explains that one thread is singled out in thought. With him we take darśayann āśrayam to mean “showing the basis” for the word “cloth.” The same sequence of sounds can give darśayan na āśrayam, “without showing a basis,” as the Tibetan suggests.}
\Note{3-153}{III.153}{We emend vicchedād dṛṣṭiḥ, “seeing because of separation,” in the Sanskrit verses to vicchedādṛṣṭiḥ, “seeing no separation.” Prajñākaragupta uses this form in his explanation. The Tibetan has chad med, “no break,” and Manorathanandin too speaks of the threads as unseparated. Compare III.150. Both commentators supply the reference to calling the threads “cloth.”}
\Note{3-154}{III.154}{Prajñākaragupta points out that simply having a man and a staff in contact would leave it open which of the two qualified the other.}
\Note{3-155}{III.155}{On the view under examination, a house can be treated as a contact between its materials. A further contact between contacts poses a difficulty, since contact is a quality and qualities cannot have qualities. The verse with Prajñākaragupta has kiṃ na, “why not?” We follow kiṃ nu, “what then?” For III.155–157 compare Kamalaśīla’s quotation in the Tattvasaṅgrahapañjikā, p. 216.}
\Note{3-156}{III.156}{The edition accompanying Prajñākaragupta, p. 258 n. 3, reports an omission of the second line. Prajñākaragupta explains it, Kamalaśīla quotes it, and it stands in the Derge translation of the verses.}
\Note{3-157}{III.157}{Manorathanandin compares a large row of palaces with a large mountain. In neither case do we hesitate over the word “large.” Compare III.153.}
\Note{3-158}{III.158}{The six Vaiśeṣika categories are substance, quality, action, universal, particularity and inherence. What other ground for the common name could lie outside all six? Ono and the verse with Manorathanandin give ṣaṭkam, “the group of six.” We read ṣaṭsu, “in the six,” as in the verse with Prajñākaragupta. The Tibetan and Manorathanandin’s explanation also use the locative. Compare Tattvasaṅgraha 744. For the first line see also \Go{refInami12}{Inami, part 12}, p. 107 n. 31.}
\Note{3-159}{III.159}{Manorathanandin gives the case of a bad son. One might say, “He’s no son of mine.” Compare III.37–38.}
\Note{3-160}{III.160}{Manorathanandin gives Gāyatrī as the name of a meter and a base and suffix as examples of parts of a word.}
\Note{3-161}{III.161}{Ono’s tajjñānāt tat gives “from that cognition, that.” We follow tajjñānaṃ tāṃs. The cognition grasps several things, as Manorathanandin explains. For III.161 through the first half of III.163 see the quotation in the Tarkarahasya, p. 64, lines 11–15. \Go{refKimura25}{Kimura (2025}, pp. 132–134 and p. 145 n. 2) also reads tān, here tāṃs before tathā. He reports tās in Sāṅkṛtyāyana’s edition of Prajñākaragupta and in the manuscript he calls MsB.}
\Note{3-162}{III.162}{Manorathanandin distinguishes two steps. Different things prompt the same kind of cognition. The cognitions in turn prompt a judgment that treats them as one. Ono and Sāṅkṛtyāyana’s edition of Prajñākaragupta begin the second line ity etat. We read ity atat with Manorathanandin, the Tibetan and the text of the Tarkarahasya, p. 64, which also records a variant beginning ity etat. The negative marks things that do not produce that effect. \Go{refKimura25}{Kimura (2025}, p. 145 n. 3) reports the negative in MsB.}
\Note{3-163}{III.163}{The exclusion in III.162–164 sets things apart from those that do not produce the same effect. The Tibetan speaks of a lack of contact. Prajñākaragupta also says the conception a word produces does not touch the external thing.}
\Note{3-165}{III.165}{Manorathanandin compares the hairs that seem to be outside the eye of someone with the disorder called timira. The Tibetan has “image of another” for “image of a thing.” Where we read vāsanodbhavā, “arising from latent traces,” the verse printed with Prajñākaragupta has vāsanāmayī, “made of latent traces.”}
\Note{3-167}{III.167}{Where the verse printed with Prajñākaragupta has arthāṃśakam, his explanation separates kam, “which,” as do Manorathanandin and the Tibetan. Both commentators take the form here to be the one in cognition.}
\Note{3-168}{III.168}{In III.168 the Sanskrit makes the recurring word require a recurring object. The Tibetan reverses the grammatical roles of word and object. Manorathanandin takes the point to concern what a word must accomplish in use.}
\Note{3-169}{III.169}{The letters of vacane na, “in saying … there is no,” could also be read as vacanena, “by saying.” Manorathanandin puts other words between vacane and na, and the Tibetan denies any conflict. Manorathanandin also allows “the word means that very image” in a transferred sense, when the image is taken for the thing.}
\Note{3-170}{III.170}{The subject of “follow” could be the cognitions. Both Manorathanandin and Prajñākaragupta supply “words.” The verse printed with Manorathanandin has vā, “or,” in the last clause. His explanation and the verse printed with Prajñākaragupta support ca, “also.”}
\Note{3-171}{III.171}{The Tibetan says “because” and speaks of seeing. The Sanskrit says “joined” and speaks of making known. We read sambadhyate, “is linked,” with the verse printed with Manorathanandin and both commentators’ explanations. The verse printed with Prajñākaragupta has sambandhyate.}
\Note{3-172}{III.172}{Manorathanandin gives the example of learning where “tree” is used. If the word simply presented a real thing, why would its absence elsewhere matter? We read anyatrādṛṣṭyapekṣatvāt, which makes the two conditions parallel. The verse printed with Prajñākaragupta has anyatrādṛṣṭarūpatvāt, “because it does not appear elsewhere.”}
\Note{3-173}{III.173}{Manorathanandin takes “in the thing” with the first denial. The Tibetan allows a different division. Universals and connections with them do not exist, and a word is linked neither to them nor to the thing. For saṃyojyate, “is joined,” the verse printed with Prajñākaragupta has sambadhyate, “is linked,” as in III.171–172.}
\Note{3-174}{III.174}{Manorathanandin takes the eye as an example. The point holds for any of the senses.}
\Note{3-175}{III.175}{Manorathanandin supplies “is absent” at the end, as does the Tibetan. What fails to arise is a conception of the form we see, even if we are thinking of something else. For the bearing of III.175, 178 and 185 on what can occur simultaneously, see \Go{refYi}{Yiannopoulos}, p. 130 n. 103.}
\Note{3-176}{III.176}{Manorathanandin supplies the supposition. If seeing were a matter of choice like thinking, we would not need the thing itself to be there.}
\Note{3-177}{III.177}{The challenge is to someone who takes all cognition to be conceptual. The Tibetan has “by it” where the Sanskrit has “of it.” The next question asks whether the cognition can itself be what experiences it.}
\Note{3-178}{III.178}{For tasyaiva, “of that very one,” in Motoi Ono’s text, we read tayaiva, “by that very cognition,” with the verses printed in both commentaries and with the Tibetan. Manorathanandin distinguishes thinking “form” from thinking “my experience of form.”}
\Note{3-180}{III.180}{For arthavedanam, “awareness of an object,” in the verses printed with both commentaries, Motoi Ono’s text reads arthadarśanam, “seeing an object.” If cognition is never perceived, there is no observed instance of the connection needed to infer it. Manorathanandin points out that trying to establish each instance by inference would set off an infinite regress.}
\Note{3-181}{III.181}{Imagine a long stretch of seeing. If the next cognition afterward took just the last act of seeing as its object, how would we know of all the earlier ones? Both Manorathanandin and Prajñākaragupta discuss this difficulty.}
\Note{3-182}{III.182}{We read anyad apy avikalpakam, with both “other” and “free of conceptual thought” qualifying “cognition.” The verse printed with Prajñākaragupta has astu, “let it be,” for api, “also,” asking us to grant the parallel. Motoi Ono’s text has a masculine ending on the last word where the construction calls for a neuter.}
\Note{3-183}{III.183}{The verse printed with Prajñākaragupta says that words have the general as their object. It asks “from what source?” where we read “how?” The Tibetan asks “by what means?”}
\Note{3-184}{III.184}{Manorathanandin gives the example of the eye, visible form and attention. The argument concerns cognitions that arise from causes of the same kind.}
\Note{3-185}{III.185}{We read anapekṣitabāhyārthā with the verse printed with Manorathanandin. It describes the association as independent of an external object. The verse printed with Prajñākaragupta and Motoi Ono’s text have a compound ending in yojanā. Prajñākaragupta’s explanation makes much the same distinction. \Go{refYi}{Yiannopoulos}, p. 130 n. 103, draws a further conclusion about voluntary control of thought.}
\Note{3-186}{III.186}{For śakyam, “possible,” in Motoi Ono’s text, we read śaktam, “capable,” with both commentaries’ verses. A sign brings to mind its relation to what it indicates. As Manorathanandin explains, visible form would first have to be grasped before it could prompt a memory of the convention.}
\Note{3-188}{III.188}{Manorathanandin takes “a different cause” in light of the view that things last only a moment. One moment prompts the memory and another produces the sense cognition.}
\Note{3-190}{III.190}{When someone says “a cow,” we still ask “What kind of cow?” Both Manorathanandin and Prajñākaragupta give this example. The first line could also mean that grasping the general alone would give us no reason to depend on a particular. In the second line we read rūpaṃ, the regular neuter, with both commentaries’ verses. Motoi Ono’s text has rūpāṃ.}
\Note{3-191}{III.191}{Pratyakṣa, “perception,” contains akṣa, “sense.” We take the whole verse as a question with cet, “if,” also supported by the Tibetan. Manorathanandin’s explanation takes the first half as Dharmakīrti’s own statement and puts the objection in the second half.}
\Note{3-192}{III.192}{Where Motoi Ono’s text and the verse printed with Manorathanandin read na gṛhyate, “is not adopted,” we follow niyujyate, “is used,” in the Digital Sanskrit Buddhist Canon text. Manorathanandin’s explanation and the Tibetan support the affirmative. As Prajñākaragupta points out, the same object can also give rise to a mental cognition.}
\Note{3-193}{III.193}{We take niyojyatām twice as “let us use.” Manorathanandin’s explanation and the Tibetan suggest understanding both endings in terms of niyojyatā, “fitness for use.” A name’s fitness is a sign that it conveys the distinction in question. When it cannot do so, it is unfit for use. For avyāpakasya, “of what does not pervade,” in Motoi Ono’s division, we take vyāpakasya with Manorathanandin, Prajñākaragupta’s explanation and the Tibetan.}
\Note{3-194}{III.194}{Manorathanandin recalls two statements behind the objection. The five kinds of sense cognition take what is accumulated as their object. They are also said to have a general range because they arise from many things. With both commentaries’ verses we read sa, “it,” after “collection” and anubadhyate, “is bound up with.” Motoi Ono’s text lacks sa and has anubudhyate, “is understood.” Compare Alexander \Go{refYi}{Yiannopoulos and John Dunne}’s translation in Yiannopoulos, p. 241 n. 33, which cites \Go{refTosakiBook}{Tosaki 1979}, p. 297. See also \Go{refTosakiS3}{Tosaki (1965}, p. 630) and \Go{refInami13}{Inami (part 13}, p. 89 n. 24) on III.194–196. Inami’s text omits sa but retains anubadhyate.}
\Note{3-195}{III.195}{“New” compares these atoms with those from which they arose. In III.195–196 compare John \Go{refD04}{Dunne 2004}, pp. 396–397, as quoted by \Go{refYi}{Yiannopoulos}, p. 247 and nn. 46–47. There “general” refers to the group. Here the next verse explains why the range earns that name.}
\Note{3-197}{III.197}{Blue and yellow fall within the same sphere because both are seen. For dṛśyate, “is seen,” in Motoi Ono’s text and the verse printed with Manorathanandin, we take gṛhyate, “is grasped,” with Prajñākaragupta’s verse and the Tibetan. Manorathanandin restates the objection with this verb. The Tarkarahasya, 42.15, quotes dṛśyate. For III.197–199 compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 260 nn. 67–69, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 298–300. They supply particles as the things to be grasped.}
\Note{3-198}{III.198}{The suggestion is that we grasp one seed at a time, so quickly that we seem to grasp them all at once. Manorathanandin recalls hearing two speech sounds together. \Go{refYi}{Yiannopoulos} (p. 260) also refers back to the whirling firebrand in III.135.}
\Note{3-200}{III.200}{Citra means both “many-colored” and “marvelous.” Dharmakīrti plays on the two senses again in III.202. For III.200–201 compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 267–268 nn. 87–89. They give the retort a modern turn by using a word for a striking visual experience.}
\Note{3-201}{III.201}{Manorathanandin imagines several jewels arranged together. We read naikasvabhāvam, “of no single nature,” with the Digital Sanskrit Buddhist Canon text. In the second line we keep pratibhāsa, “appearance,” with the Sanskrit verses and Manorathanandin’s explanation. In the text with Prajñākaragupta, the verse has this word too, but his explanation uses pravibhāga, “distinction.” The Tibetan supports the latter. \Go{refYi}{Yiannopoulos}, p. 268 nn. 88–89, adopts this reading, quotes \Go{refTosakiBook}{Tosaki (1979}, pp. 301–302) and cites the Tibetan of Devendrabuddhi.}
\Note{3-203}{III.203}{Manorathanandin compares seeing an imitation butterfly with seeing a live one. His explanation and the Tibetan take the likeness as recognized, reading the junction as tvena followed by upa, with no negative. For dvayoḥ, “of the two,” in the verse printed with Manorathanandin, we take dhiyoḥ, “of the cognitions,” with Prajñākaragupta’s verse. We follow the former in reading kramavaty ekā, with both words describing the first cognition.}
\Note{3-205}{III.205}{On the view being tested, pigments of different kinds cannot produce a single new substance. Their contact is a quality, and a quality cannot itself have another quality, such as color. The verse printed with Manorathanandin moves the negative and reads citradhīḥ for vicitradhīḥ, with the same effect.}
\Note{3-206}{III.206}{From the second quarter through III.207 compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 262 n. 73, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 306–307. The first quarter belongs with the previous verse. The argument then turns the assumption in III.197 against the proposal to take the colors in succession.}
\Note{3-207}{III.207}{Where Motoi Ono’s text has siddhānto, “the conclusion,” we read siddhā ato, “established from this,” with the verses printed with both commentaries. The feminine adjective refers to the cognition.}
\Note{3-208}{III.208}{For III.208–210 compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 270–271 nn. 93–96, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 309–311. The objection turns the denial of unity in the butterfly against the account of seeing it. Compare \Go{refPr17}{Prueitt (2017}, nn. 13–16) on III.208–215. \Go{refInami21}{Inami (2021}, p. 145 n. 5) distinguishes two replies. III.209–219 calls unity and multiplicity alike into question. III.220–221 defends unity by asking whether we can divide the experience.}
\Note{3-209}{III.209}{Manorathanandin takes the wise to be the Buddhas and the force of the facts to be that of an unfailing sign. Things fail to hold together whether examined as one or as many. Compare the account of Devendrabuddhi in \Go{refYi}{Yiannopoulos}, p. 271 nn. 94–95 and p. 275 n. 106. \Go{refInami21}{Inami (2021}, pp. 145–146 nn. 6–7) understands the saying to come from the Buddhas’ own experience. He reports vivicyante, “are distinguished,” for viśīryante, “fall apart,” in a manuscript of Prajñākaragupta (p. 192 n. 5). The Tibetan verse has the difficult rnam ’brel, “are connected.” The similar spelling rnam ’bral would suit the sense. Inami reports rnam bral in the Derge translation of the commentary and rnam gral in the Peking.}
\Note{3-210}{III.210}{Manorathanandin assigns the opening question to the objector. It could also be Dharmakīrti’s own question, “How could that variety be in a single cognition?” In the retort, \Go{refYi}{Yiannopoulos and Dunne} take the joke to be about what pleases the interlocutor. See Yiannopoulos, p. 271 n. 96 and p. 274 n. 103. We follow Manorathanandin, who speaks of what pleases blue and the other colors themselves. \Go{refInami21}{Inami (2021}, pp. 147–148) takes the second form of the question and then denies that there could be such variety in many cognitions either.}
\Note{3-211}{III.211}{Manorathanandin applies the argument both to individual atoms and to the aspects of a cognition. Taken together they are still those same items, none of which has extension on its own. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 280 n. 116, citing \Go{refTosakiBook}{Tosaki 1979}, p. 312.}
\Note{3-212}{III.212}{Manorathanandin identifies the inward aspect with what grasps, the seemingly outward one with what is grasped. His verse has the dual abhedinau bhinnau, two distinct aspects inseparable from cognition. We follow Prajñākaragupta’s verse and the Tibetan in speaking of the apparent division of an undivided cognition. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 284 n. 122, citing \Go{refTosakiBook}{Tosaki 1979}, p. 313. See also Yiannopoulos, p. 149 n. 145 and p. 306 n. 31.}
\Note{3-213}{III.213}{The two are what is grasped and what grasps. Each depends on the other. Compare the second line in \Go{refYi}{Yiannopoulos and Dunne}’s translation in Yiannopoulos, p. 305 n. 28.}
\Note{3-215}{III.215}{Manorathanandin takes this as a reference to the teaching of the Buddhas. The preceding argument has already ruled out both proposed marks. Compare III.215–218 in \Go{refYi}{Yiannopoulos and Dunne}’s translation in Yiannopoulos, p. 277 n. 109, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 314–316. They take lakṣaṇa as a definition. “Mark” brings out the features by which we could distinguish things.}
\Note{3-216}{III.216}{Manorathanandin includes the elements and the sense spheres among “the rest.” He explains the aggregates in terms of things gathering into a heap. Prajñākaragupta calls the preceding verses antaraślokāḥ, “intervening stanzas.” He introduces the discussion of emptiness in III.214–216 separately and then returns to the question of teaching about external things. Compare \Go{refInami21}{Inami (2021}, pp. 161–162 n. 36) on the denial that the operation has any reality.}
\Note{3-217}{III.217}{Manorathanandin compares the false appearance of what grasps and what is grasped to seeing two moons. We read yathāsvaṃ with his verse and his explanation, taking the conditions to vary from case to case. See also \Go{refYi}{Yiannopoulos}, p. 154 n. 154, on III.217–218. \Go{refInami21}{Inami (2021}, pp. 163–164 n. 39) relates the conditions to the disturbance by ignorance. He also records the reading of Devendrabuddhi and Manorathanandin, who relate them to the arising of consciousness.}
\Note{3-218}{III.218}{The first line could also refer to “all other views.” The Tibetan speaks of those who do not see beyond. Manorathanandin says their vision falls short precisely because they see the division into what grasps and what is grasped. Where \Go{refYi}{Yiannopoulos and Dunne} speak of reality as unknown, we take sā, “it,” with Manorathanandin as the consciousness of III.217. Compare Yiannopoulos, pp. 277 n. 109 and 306 n. 30.}
\Note{3-219}{III.219}{Manorathanandin identifies the teachers with the wise of III.209, the Buddhas. \Go{refTosakiS3}{Tosaki (1965}, p. 632) and \Go{refInami21}{Inami (2021}, pp. 164–165 n. 41) stress that these teachers know the truth. Inami cites Jayanta and Manorathanandin for this reading of upekṣita. We take the word to mean that they set the truth aside. The elephant can see on both sides but closes its eyes as if it saw nothing. \Go{refYi}{Yiannopoulos and Dunne} specify one eye, following \Go{refD04}{Dunne 2004}, p. 410 n. 19. See Yiannopoulos, p. 279 nn. 114–115, citing \Go{refTosakiBook}{Tosaki 1979}, p. 316. The verse does not count eyes. The Tibetan has “some” where Sanskrit kevalam and eva both insist on the restriction.}
\Note{3-220}{III.220}{Manorathanandin offers another answer to the challenge at III.208. If I cover the blue part of a cloth, I can still see the yellow. In the experience of both colors together I cannot remove one and still have that experience. He takes ananyabhāk to mean “alone.” It could also mean “having no other support.” The Tibetan has a phrase meaning “at that time” where the Sanskrit has taṃ hi, pointing back to blue.}
\Note{3-221}{III.221}{The verse printed with Prajñākaragupta agrees with the Tibetan on two points. For prakāśate, “shines,” it reads anubhūyate, “is experienced,” and for cetasi, “in the mind,” it has cetasaḥ, “of the mind.” Manorathanandin also explains the shining in terms of experience. For the reading with Prajñākaragupta compare \Go{refInami21}{Inami (2021}, pp. 170–171 nn. 52, 55). He includes concession among the possible senses of nāma.}
\Note{3-222}{III.222}{Both commentaries’ verses have vivekīni nirasya, “setting aside the separate ones,” followed by the difficult anyadā viveki. We conjecturally shorten ā to read anyad aviveki, “something else inseparable,” matching the Tibetan and the contrast in the first line. Prajñākaragupta’s verse has “is not seen” where Manorathanandin’s has “one does not see.” Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 258 n. 62, which quotes \Go{refTosakiBook}{Tosaki 1979}, p. 318, with the long vowel and the passive.}
\Note{3-223}{III.223}{We read sakṛt, “at once,” and nāmendriyādivat, “as the sense and the rest do,” with the Tarkarahasya, 42.17–18, and the Tibetan. Vācaspati Miśra, Nyāyavārttikatātparyaṭīkā, p. 349, agrees on the comparison but has pṛthak, “separately,” as in the verse printed with Manorathanandin. Prajñākaragupta’s verse has sakṛt. Both commentaries’ verses read nātmendriyādivat, which brings in a self. Prajñākaragupta gives examples both with and without a self. For the atoms’ new capacity see III.195–196. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 267 nn. 83–86, citing \Go{refTosakiBook}{Tosaki 1979}, p. 319. They take simultaneity with the atoms’ arising. Compare \Go{refTosakiS3}{Tosaki (1965}, p. 631), who takes the atoms to act together.}
\Note{3-224}{III.224}{Manorathanandin identifies what is grasped here as the atoms taken together. Although the eye also helps to produce the cognition, the cognition does not take the form of the eye. The verse printed with Manorathanandin has yadākārā, “whose form it takes,” where Prajñākaragupta’s has yadābhāsā, “whose appearance it presents.” Compare Tosaki’s Japanese renderings of this verse in \Go{refTosaki01}{part 1, p. 165}, and \Go{refTosaki02}{part 2, p. 100}. Both make the further selection by form. See also \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 283 n. 121, citing \Go{refTosakiBook}{Tosaki 1979}, p. 320.}
\Note{3-226}{III.226}{Guṇa can mean something subordinate or a quality. Manorathanandin gives the example of a cow described as horned. Picking out the horns need not tell us anything about the cow’s color or movement.}
\Note{3-227}{III.227}{The roles reverse when we go from “the horned cow” to “the cow’s horn.” This is Manorathanandin’s example.}
\Note{3-228}{III.228}{On the view at issue, a thing by itself is neither a cow nor a noncow. What makes it a cow is its connection with the universal shared by cows. We take ekabuddhiḥ, a cognition of oneness, with Manorathanandin and the Tibetan. The verse printed with Prajñākaragupta reads “a cognition of difference,” but his explanation too says that we would take the things for one.}
\Note{3-229}{III.229}{If things first appear as one, which of them should we assign a quality to later? As Manorathanandin points out, even a difference in place would itself be one more qualification to assign. The Tibetan suggests “seeking a connection” where Sanskrit sambandhisaṃkara means confusion about which things go together.}
\Note{3-230}{III.230}{According to Manorathanandin, this argument starts from the Sāṃkhya view that sound and the other objects of the senses consist of pleasure, pain and delusion. His example of shape is a fist. To grasp its shape we must grasp the fingers.}
\Note{3-231}{III.231}{Manorathanandin distinguishes seeing a thing from sorting it into a subject and its properties. We read the feminine bhedā sā with his verse, in agreement with “setting apart” and “having many forms.” The verse printed with Prajñākaragupta has the masculine bhedo ’sau.}
\Note{3-232}{III.232}{We take rūpabhedāḥ, “differences of form,” as the subject with Motoi Ono. Manorathanandin reads rūpabhedāt, “because of a difference in form,” taking “they” to mean the subject and its properties. The edition of Prajñākaragupta puts the final d of the ablative in parentheses (p. 301). A second negative in the Tibetan yields “a mind which itself displays no such variety.” The variant on p. 301 n. 2 of the edition with Prajñākaragupta can be divided as na avicitrasya. Prajñākaragupta himself says that perception has a single form. We retain na vicitrasya, allowing variety in perception as in III.221, without the conceptual division into subject and properties.}
\Note{3-233}{III.233}{Manorathanandin explains the difference in terms of vividness. We see the white of the cloth vividly. The word does not give us that same vivid appearance.}
\Note{3-234}{III.234}{We follow Manorathanandin and the Tibetan in reading śrotrādicittāni, “the cognitions of the ear and the other senses.” Prajñākaragupta’s verse has śrotrādibhinnāni, “differing according to the ear and the rest.” For a discussion of III.234–235 see \Go{refYi}{Yiannopoulos}, p. 259 n. 64.}
\Note{3-235}{III.235}{Prajñākaragupta’s verse has āśrayād anyaḥ, “different from the basis.” The Digital Sanskrit Buddhist Canon text separates anyo ’nyaḥ, “one and another,” and the Tibetan likewise distinguishes the two bases.}
\Note{3-236}{III.236}{Manorathanandin sets out the sequence from first hearing “cow” to seeing a cow. We take aparāmarśena in the negative sense despite a difficult expression in his explanation. At III.237 he says that word and thought do not touch the thing. III.238 explains what recognition can still amount to.}
\Note{3-239}{III.239}{The question concerns a mental perception supposed to follow immediately upon seeing. As Manorathanandin explains, a means of knowledge must make something previously unknown known to us. For III.239–248 compare Alexander \Go{refYi}{Yiannopoulos and John Dunne}’s translation in Yiannopoulos, appendix C, pp. 563–564 nn. 125–137, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 340–347. See also Yiannopoulos, pp. 100–102 nn. 44–49.}
\Note{3-240}{III.240}{Both Manorathanandin and Prajñākaragupta take the qualification to admit mental perception as a means of knowledge even if its object is already known. The verse leaves this open. We read darśanasya with Prajñākaragupta’s verse where the verse printed with Manorathanandin has darśane ca. Compare \Go{refYi}{Yiannopoulos}, p. 563 n. 126.}
\Note{3-241}{III.241}{Manorathanandin gives an axe as an example. Once it has done the cutting, what would we still need it to do?}
\Note{3-242}{III.242}{The compound tadapekṣāvirodhataḥ could hide a negative, yielding “because there is no conflict.” Manorathanandin separates the words to mean “because dependence on them is incompatible.” The Tibetan agrees. Compare the explanation in \Go{refYi}{Yiannopoulos}, p. 563 n. 129.}
\Note{3-243}{III.243}{The verse printed with Manorathanandin has vijñānāntara, suggesting “another cognition.” His explanation agrees with Prajñākaragupta’s verse in taking sense cognition itself as the immediately preceding condition, anantarapratyaya.}
\Note{3-244}{III.244}{Manorathanandin explains anvaya here as arising. Mental perception grasps just the next moment in the succession of objects. It cannot reach arbitrarily far into the past or future. Compare \Go{refYi}{Yiannopoulos}, pp. 102 n. 49 and 564 n. 132, on continuity.}
\Note{3-245}{III.245}{\Go{refYi}{Yiannopoulos and Dunne} speak of a helping cause of sense cognition. We follow Manorathanandin here and at the end of III.246. The object and the sense cognition would have to cooperate to produce mental perception. Compare Yiannopoulos, pp. 106–107 n. 60 and p. 564 n. 133. See also \Go{refTosakiS2}{Tosaki (1964}, p. 188), who sets out the competing sequences of causes and effects.}
\Note{3-246}{III.246}{For Manorathanandin the second reason rules out even a cause that arises together with its effect. We join the reasons with ca, “and,” as in his verse and the Tibetan. Prajñākaragupta’s verse has vā, “or.” Compare \Go{refYi}{Yiannopoulos}, pp. 106–107 nn. 59–60, p. 233 and p. 564 nn. 134–135.}
\Note{3-247}{III.247}{Manorathanandin contrasts this way of grasping with picking up an iron ball in a pair of tongs. Compare III.224 and the discussion of III.247–248 in \Go{refYi}{Yiannopoulos}, pp. 106–107 n. 60, pp. 233–234 and, for III.247, p. 320 n. 57.}
\Note{3-248}{III.248}{Manorathanandin compares a son taking after his father. His verse reads tenāpy atra, which allows the form itself to be grasped. His explanation, like Prajñākaragupta’s verse with tenārpita, also speaks of imparting it. \Go{refKobayashi21}{Kobayashi (2021}, p. 212 n. 3) reads tenārpita but takes the form imparted to be what the cognition grasps.}
\Note{3-249}{III.249}{The verses printed with both commentaries have rāgādīnām, “desire and the rest.” We read sukhādīnām, “pleasure and the rest,” with Vācaspati Miśra’s Nyāyakaṇikā, p. 135, Anantavīrya’s Siddhiviniścayaṭīkā, p. 62, and the Tibetan. Prajñākaragupta’s explanation begins with pleasure, and Manorathanandin includes both examples. \Go{refYi}{Yiannopoulos and Dunne} also read “pleasure” but infer from the impossibility of a convention that no one else enjoys that state. We follow Manorathanandin’s reasoning in the other direction. See Yiannopoulos, p. 415 nn. 53–54, citing \Go{refTosakiBook}{Tosaki 1979}, p. 348. \Go{refLo18}{Lo (2018}, p. 34 n. 87) takes ananyabhāk to express independence. Here the point is that no one else shares that very experience.}
\Note{3-250}{III.250}{Manorathanandin names the Nyāya school among those who take this view. The common basis for the pleasure and the cognition of it is the self. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 426 n. 79, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 349–350. Their wording allows the same object to be understood as the basis.}
\Note{3-251}{III.251}{\Go{refYi}{Yiannopoulos and Dunne} take the cause itself to be cognition. See Yiannopoulos, pp. 426–427 n. 81, citing \Go{refTosakiBook}{Tosaki 1979}, p. 350. With Manorathanandin we understand that pleasure and cognition have the same set of causes. The next verse names them. In the edition of Prajñākaragupta the verse occurs twice, first with sukhādi, “pleasure and the rest,” then with rūpādi, “form and the rest.”}
\Note{3-252}{III.252}{For III.252–254 compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 420–421 nn. 67–68 and 70, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 351–352. They specify the immediately preceding cognition, as does Manorathanandin in his explanation of the state of mind.}
\Note{3-253}{III.253}{Manorathanandin applies “we never see” to two cases in turn. The Tibetan mentions seeing arising and nonarising without this outer negative. The conclusion that both arise from these conditions alone is also quoted in the Tarkarahasya, 32.20–21.}
\Note{3-254}{III.254}{The verses printed with both commentaries end in saṃśrayāḥ, suggesting distinctions based on dullness and sharpness. We read saṃśayāḥ, “doubts,” with the Tarkarahasya, 32.22–23, which repeats the example at 33.5–6. The Tibetan also names doubt as a third case, as do \Go{refYi}{Yiannopoulos and Dunne} (in Yiannopoulos, p. 421 and n. 68).}
\Note{3-255}{III.255}{\Go{refYi}{Yiannopoulos and Dunne} take nipātena to describe cognition and pleasure falling upon the object. See Yiannopoulos, p. 433 n. 95, citing \Go{refTosakiBook}{Tosaki 1979}, p. 353. We follow Manorathanandin’s gloss sannidhānena, “by the presence” of the object. The Tibetan also speaks of its proximity.}
\Note{3-256}{III.256}{The verse printed with Manorathanandin has atha in place of na, “not.” His explanation restores the negative, as do the Tibetan and Prajñākaragupta’s verse. For Manorathanandin the question concerns awareness of the two together. Prajñākaragupta points out that the moments when one fails to grasp each of them go by just as fast.}
\Note{3-257}{III.257}{Could one sense cognition grasp both an external thing and the pleasure associated with it? On the account under discussion, pleasure is a quality of the self. Manorathanandin explains that the senses do not grasp such qualities. To say that pleasure and cognition arise from the same conditions, as in III.252–253, does not make pleasure a cause of cognition. Compare \Go{refLo18}{Lo (2018}, p. 43 n. 116) on the first half.}
\Note{3-258}{III.258}{The Tibetan mentions “pleasure and the rest” where the Sanskrit singles out pleasure. The question begins with the person who fails to grasp its cause and continues into III.259.}
\Note{3-259}{III.259}{In Prajñākaragupta’s text the words dṛṣṭam iṣṭaṃ ca kasyacit, “seen and accepted by anyone,” follow the first quarter. He takes up “if grasped only together with the object” later in his explanation. The other Sanskrit texts and the Tibetan give the shorter sequence here.}
\Note{3-260}{III.260}{We read akṣṇā, “by the eye,” with Manorathanandin’s verse and the Tibetan. Prajñākaragupta’s verse has the difficult ending bhedoktyā and places the negative after the verb.}
\Note{3-261}{III.261}{We read śakte with Manorathanandin, describing the inner object as capable of producing cognition. Motoi Ono’s text and Prajñākaragupta’s verse have śakteḥ, “of the power.” For Manorathanandin the inner object would have the advantage of needing no eye or light. If the one available cognition is occupied with the external thing, by the time another cognition arises the pleasure is gone.}
\Note{3-263}{III.263}{Manorathanandin identifies the material cause with the immediately preceding cognition. The expression concerns what a state arises from and need not imply anything physical.}
\Note{3-264}{III.264}{Manorathanandin explains that a material cause must be of the same kind as its effect. A helping cause can influence effects of opposite kinds. We read avijñānasya, “of what is not cognition,” with Prajñākaragupta’s verse and Motoi Ono’s text. The verse printed with Manorathanandin and the Digital Sanskrit Buddhist Canon text have tad ajñānasya. Manorathanandin takes tad with vijñānam, “that cognition,” and explains ajñānasya as referring to pleasure and pain considered as something other than cognition.}
\Note{3-265}{III.265}{Prajñākaragupta gives the example of an owl. Manorathanandin gives a human being as an example of the other kind.}
\Note{3-266}{III.266}{\Go{refYi}{Yiannopoulos and Dunne} take kevalam to mean that these states arise solely from their objects. We follow Manorathanandin, who rules out any further act of grasping. Compare the several conditions in III.252. For III.266–267 see Yiannopoulos, p. 437 nn. 104–105, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 361–362. Between the two halves the Tibetan adds that people speak of experiencing the object because of this experience, though what they directly experience is no external object. On the parallel in Devendrabuddhi see Yiannopoulos, p. 438 n. 107, crediting Dunne.}
\Note{3-268}{III.268}{Manorathanandin identifies this as the Sāṃkhya position. Why could we not sometimes experience the pleasure of a color without seeing the color? On what counts as external in the position attributed to this school see \Go{refYi}{Yiannopoulos}, p. 437 n. 103.}
\Note{3-270}{III.270}{We take na with “should vary,” as Manorathanandin does. The line could also be taken to allow variation in cognition while denying it in the joy and distress themselves.}
\Note{3-272}{III.272}{We read pumān, “person,” with both commentaries’ verses and the Tibetan. Motoi Ono’s text lacks the word. As Manorathanandin explains, the conscious person differs in kind from the unconscious objects of experience. The proposed restriction would deprive that person of experience altogether. Compare \Go{refYi}{Yiannopoulos}, p. 437 n. 103.}
\Note{3-273}{III.273}{In the first line we read akāryakāraṇe, “not effect and cause.” In the second, the end of the compound can give either the presence or the absence of a relation between what grasps and what is grasped. After the final ā, bhāva and abhāva sound alike. Prajñākaragupta discusses both. His last explanation, like Manorathanandin’s and the Tibetan, gives the absence. Manorathanandin takes the last point back to the person in III.272. If grasping proved that the grasper was an effect of what it grasped, the person too would be an effect of the things experienced.}
\Note{3-274}{III.274}{The Tibetan lacks the first negative in the second line. We keep both with the Sanskrit verses. Manorathanandin takes the point to be that awareness must have the form of its particular object. Prajñākaragupta asks how awareness of blue could be awareness of yellow.}
\Note{3-275}{III.275}{The question is whether a mind containing feelings can be distinguished from the experience of them. We take sann avaiti with Manorathanandin, who explains the verb as “knows.” Prajñākaragupta discusses both knowing and the reading samavaiti, on which the experience inheres in the states.}
\Note{3-278}{III.278}{We read the locative aikye with Prajñākaragupta’s verse, taking oneness as a condition, as in the Tibetan. The verse printed with Manorathanandin gives aikyam, “oneness,” as a direct assertion.}
\Note{3-279}{III.279}{On the view being tested, even a color and a feeling could count as one, whereas mind and awareness would be two. See also \Go{refYi}{Yiannopoulos}, p. 437 n. 103, on the attribution of this view.}
\Note{3-280}{III.280}{Manorathanandin and Prajñākaragupta compare the stars. We can tell them apart at night even though sunlight hides them by day. Neither grants that we ever see mind and awareness separately in this way. The junction ekadābhedadarśanāt permits two readings. Manorathanandin marks “seeing no difference” at one time. Prajñākaragupta and the Tibetan support “seeing a difference” in the course of the series. His verse speaks of mind and its accompanying states.}
\Note{3-281}{III.281}{Manorathanandin takes “their” to refer to the yogins. \Go{refYi}{Yiannopoulos and Dunne} supply the four truths as the object of cultivation. Compare their rendering of III.281 and III.283–286 in Yiannopoulos, pp. 61–63 nn. 94–97 and 100–104, based on \Go{refD06}{Dunne 2006}, p. 516, with Sanskrit citations from \Go{refTosakiBook}{Tosaki 1979}, pp. 376 and 378–380.}
\Note{3-282}{III.282}{Manorathanandin takes longing, grief and fear as causes of madness. Caurasvapna could also be divided into two items, thieves and dreams. Compare \Go{refD06}{John Dunne’s} translation, 2006, p. 516, quoted in \Go{refYi}{Yiannopoulos}, p. 62 n. 99, with the Sanskrit from \Go{refTosakiBook}{Tosaki 1979}, p. 378. \Go{refH97}{Hayes (1997}, author’s copy, p. 9) translates this verse under the number II.182 and likewise takes the thieves to figure in the dreams.}
\Note{3-283}{III.283}{Manorathanandin distinguishes seeing something vividly in a dream from remembering something in that dream. The second line could also be read as speaking only of memory within the dream. We retain na ca, “and not,” with his verse. Motoi Ono’s text lacks na and Prajñākaragupta’s lacks ca. The two commentaries’ verses express vivid appearance differently in the first line, with the same sense.}
\Note{3-284}{III.284}{For the contemplation of foulness, Manorathanandin mentions a discolored corpse, a festering one and a skeleton. The other example is imagining everything as earth. Prajñākaragupta’s verse and the Tibetan say that such images “are seen.” Compare \Go{refYi}{Yiannopoulos}, p. 62 nn. 100–102.}
\Note{3-285}{III.285}{We follow atibhāvyate, “is cultivated intensely,” in the Digital Sanskrit Buddhist Canon text and the Tarkarahasya, 39.8–10. Both commentaries’ verses have abhibhāvyate. Manorathanandin’s explanation also stresses intensity, as does the Tibetan. \Go{refD06}{Dunne (2006}, p. 514 n. 46, and \Go{refD11}{2011, p. 108 n. 42}) gives abhibhāvyate. The Sanskrit quoted in \Go{refYi}{Yiannopoulos} (p. 62 n. 102) has adhibhāvyate. In sphuṭākalpadhī we hear akalpa, “free of conceptual thought.” The Tibetan and the explanation in the Tarkarahasya support this division.}
\Note{3-286}{III.286}{Manorathanandin gives the four truths as the earlier example and contrasts the two contemplations in III.284. Vividness alone cannot tell us whether a cognition is a means of knowledge. The translation by \Go{refYi}{Yiannopoulos and Dunne} specifies sixteen features of the four truths. See Yiannopoulos, p. 63 nn. 103–104. We read tad separately as the counterpart of yat, following Manorathanandin’s explanation and the quotation in Jñānaśrīmitra’s Yoginirṇayaprakaraṇa, p. 324.}
\Note{3-287}{III.287}{Even a conceptual thought is perceptual in its awareness of itself. Manorathanandin distinguishes this from the thought’s relation to what its words mean. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 135 n. 118, citing \Go{refTosakiBook}{Tosaki 1979}, p. 381.}
\Note{3-288}{III.288}{Manorathanandin identifies the basis, āśraya, with the sense involved. For III.288–300 compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, appendix C, pp. 564–566 nn. 138–150, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 383–393. See also Yiannopoulos, pp. 75 n. 3 and 83. \Go{refD20}{John Dunne} and Alexander Yiannopoulos also translate this sequence in Dunne (2020, appendix 2, pp. 585–586), following their translation of Dignāga’s Pramāṇasamuccaya I.7cd–8ab.}
\Note{3-289}{III.289}{Manorathanandin identifies the list as Dignāga’s. Inference and memory depend on recalling a previous connection. \Go{refYi}{Yiannopoulos and Dunne} take what is established in the last line to be that the cognitions are conceptual. We follow Manorathanandin in carrying forward “do not arise from the senses.” Compare Yiannopoulos, pp. 87–88 n. 25 and pp. 564–565 n. 139.}
\Note{3-290}{III.290}{We read pratyakṣāsannavṛttitvāt, “because they occur so close to perception,” as quoted in Anantavīrya’s Siddhiviniścayaṭīkā, p. 604. The Tibetan agrees. Manorathanandin explains pratyakṣānuvṛttitvāt. For him, judging “This is a pot” or taking a mirage for water can follow so quickly upon seeing that we take the judgment for the seeing itself. Both the SARIT text of his commentary and the Digital Sanskrit Buddhist Canon text begin the second line of the verse with na. This gives the line its full measure, but taken as a negative it would reverse the sense of his explanation. The latter text ends the first line with vikalpe in place of the dual vikalpane. Compare \Go{refYi}{Yiannopoulos}, pp. 87–88 n. 25 and p. 565 n. 140.}
\Note{3-291}{III.291}{Manorathanandin’s verse has “consisting in memory” in place of “memory and the like” in Prajñākaragupta’s verse. His explanation too includes other cases. Both readings of the verb, pratyavasyati and adhyavasyati, concern the judgment we make.}
\Note{3-292}{III.292}{\Go{refYi}{Yiannopoulos and Dunne} take the cognition to follow the recollection itself. See Yiannopoulos, pp. 88 n. 25 and 565 n. 141. We follow Manorathanandin in taking tat to mean the content supplied by convention or superimposition in III.290. The Tibetan has no explicit counterpart of “follows.” \Go{refD20}{Dunne (2020}, p. 590 n. 42) points out that tat and smaraṇam, “recollection,” are both neuter, while artha, “object,” in Manorathanandin’s explanation is masculine. We take tat to stand on its own and the noun phrase to explain it.}
\Note{3-293}{III.293}{As Manorathanandin explains, this cognition is free of conceptual thought. That alone would make the definition too broad. Perception must also be free of error. Compare \Go{refYi}{Yiannopoulos}, pp. 83 n. 20, 145 n. 136 and 565 n. 142. “Impairment” can extend to senses other than sight.}
\Note{3-294}{III.294}{Manorathanandin locates the discussion of the object of sense cognition in the debate over the Vādavidhi. Compare Dignāga’s commentary on I.15. \Go{refYi}{Yiannopoulos and Dunne} understand blue as the apparent color of distant snow. See Yiannopoulos, pp. 83–84 nn. 19–21 and p. 565 nn. 143–144.}
\Note{3-295}{III.295}{For III.295–296 compare \Go{refYi}{Yiannopoulos}, p. 140 nn. 122–123 and pp. 565–566 nn. 145–146. Yiannopoulos and Dunne supply the mind as the direct cause in the objection.}
\Note{3-296}{III.296}{Manorathanandin takes the last change to be the appearance of something that is not there. As \Go{refYi}{Yiannopoulos} observes (p. 566 n. 145), vikriyā can mean either a change or an impairment. Think of seeing two moons when something goes wrong with the eye.}
\Note{3-297}{III.297}{In dim light we might take a rope for a snake. Thinking it over could correct that mistake. If seeing two moons were the same kind of error, reflection could dispel it while the eye was still impaired, and curing the eye alone would not suffice. Compare Manorathanandin and \Go{refYi}{Yiannopoulos}, pp. 141 n. 126 and 566 n. 147. Prajñākaragupta explains that the opponents take this error to be conceptual because it is mental. \Go{refD20}{Dunne and Yiannopoulos} make conceptuality the explicit condition in their translation in Dunne (2020, p. 586).}
\Note{3-298}{III.298}{We read arpyeta, “might be induced,” with Manorathanandin, where Motoi Ono’s text can be read as api eta, “might also go.” Manorathanandin compares the effect of calling out “A snake! A snake!” He points out that seeing two moons can begin as soon as one opens one’s eyes. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 566 n. 148, and the discussion on p. 141 nn. 127–128.}
\Note{3-299}{III.299}{Compare the account of dreams in III.283 and \Go{refYi}{Yiannopoulos}, pp. 61 n. 98, 142 n. 129 and 566 n. 149. III.300 shows why vividness alone cannot guarantee that we are right.}
\Note{3-300}{III.300}{Manorathanandin explains the two groups in Dignāga’s account. The first three kinds in III.288 involve conception. The fourth can deceive us even without it. See also \Go{refYi}{Yiannopoulos}, pp. 143 n. 130 and 566 n. 150.}
\Note{3-301}{III.301}{We take karman here with Manorathanandin as “action,” and in III.302 as its object. He understands the means as bringing about the action directly. Prajñākaragupta’s verse has tasyāḥ, referring to the action, where Manorathanandin’s has tasya, referring to karman. \Go{refYi}{Yiannopoulos and Dunne} read tasyāḥ but take karman here as the object acted on. For III.301–319 see their translation in Yiannopoulos, appendix C, pp. 567–570 nn. 151–168. Compare pp. 163 nn. 7–8 and 567 nn. 151–152, citing \Go{refTosakiBook}{Tosaki 1979}, p. 396. For the opening phrase in Devendrabuddhi see \Go{refKe}{Kellner 2010}, p. 179.}
\Note{3-302}{III.302}{How do we tell an experience of blue from one of yellow? Devendrabuddhi, like Manorathanandin, explains pratikarma by reference to each object. See \Go{refKe}{Kellner 2010}, p. 179 nn. 51–52. We read vibhajyate, “is distinguished,” with Manorathanandin’s verse and the Tibetan. Prajñākaragupta’s has virudhyate, “is opposed.” Compare \Go{refYi}{Yiannopoulos}, pp. 185 n. 43 and 567 n. 153.}
\Note{3-303}{III.303}{The senses are examples of such causes. On the bearing of this verse on III.305 and III.312 see \Go{refKe}{Kellner 2010}, pp. 190 and 192–193 n. 81. Compare \Go{refYi}{Yiannopoulos}, pp. 187 n. 46 and 567 n. 154.}
\Note{3-304}{III.304}{We follow Manorathanandin’s ātmabhedāt, “from a distinction within the cognition.” Motoi Ono’s text and Prajñākaragupta’s verse give the nominative ātmabhedaḥ. Prajñākaragupta also has avagati for adhigati, “coming to know.” Compare \Go{refKe}{Kellner 2010}, pp. 189 n. 69 and 190, and \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 190 n. 49 and 567 n. 155.}
\Note{3-305}{III.305}{Sharper sight may affect how clearly we see without deciding whether we see blue or yellow. We read svabhedāt with Manorathanandin. Birgit \Go{refKe}{Kellner (2010}, p. 174 and pp. 187–191 nn. 61–74) infers the same reading from the Tibetan translation of Devendrabuddhi’s commentary. The verse printed with Prajñākaragupta also has it, but his explanation supports svabhāvaḥ. Kellner reports forms of svabhāva in both manuscripts of his commentary, one known to her through a transcript. On that reading no other intrinsic feature of cognition, such as direct realization, can connect the act with its object. The Tibetan translation of the verse too speaks of cognition’s nature. Kellner leaves the priority of the readings open. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 214 nn. 89–90 and 567 n. 156, citing \Go{refTosakiBook}{Tosaki 1979}, p. 399.}
\Note{3-306}{III.306}{Manorathanandin reads tatkarmasambandha, the relation between the act and its object. The Tibetan agrees. Prajñākaragupta’s verse gives the difficult tatkarmasadartha. As \Go{refKe}{Kellner 2010}, pp. 188–190 and 192, explains, the Pramāṇaviniścaya I.34 combines the opening of III.305 with the first line here, reading pramāṇam for sādhanam. It is the following prose that gives the example of sharp and dull senses. Compare \Go{refYi}{Yiannopoulos}, pp. 214 n. 90 and 567 n. 157.}
\Note{3-307}{III.307}{The result is our coming to know the object. Manorathanandin takes the initial sā to refer to coming to know, the later tām to having the object’s form. We take both as referring to having that form, as Prajñākaragupta’s first explanation suggests. Compare \Go{refYi}{Yiannopoulos and Dunne} on III.307–309 in Yiannopoulos, p. 568 n. 158, citing \Go{refTosakiBook}{Tosaki 1979}, pp. 400–401. See also Yiannopoulos, p. 222 nn. 100–101. \Go{refTosakiS1}{Tosaki (1963}, pp. 188–190 n. 9) follows Devendrabuddhi in taking sā to refer to having the object’s form.}
\Note{3-308}{III.308}{The operation is only apparent. Manorathanandin takes the form the cognition bears to determine which act of knowing it is. Compare \Go{refYi}{Yiannopoulos}, p. 222 n. 101 and p. 568 n. 158, where the translation with Dunne emphasizes the role of the form in establishing the cognition as an instrument.}
\Note{3-309}{III.309}{Manorathanandin again gives the example of a son who takes after his father. We read loke ’kriyāvattve with the elided negative explicit in his verse and in a variant recorded with Prajñākaragupta’s. Both explanations support the negative. Compare \Go{refYi}{Yiannopoulos}, pp. 176 n. 30 and 222 n. 101.}
\Note{3-310}{III.310}{Manorathanandin explains the three proposals. Merely seeing a thing is supposed to lead to a judgment about its kind, contact with it to seeing it, and knowledge of a qualifier to knowledge of what it qualifies. In each case he says the likeness to the object intervenes. Compare \Go{refYi}{Yiannopoulos}, pp. 191 nn. 50–52 and 568 nn. 159–160.}
\Note{3-311}{III.311}{For Manorathanandin the last factor is the one that acts without another factor intervening. On the definition of the instrument in Pāṇini’s Aṣṭādhyāyī I.4.42 see \Go{refKe}{Kellner 2010}, pp. 191–192 n. 79. Compare \Go{refYi}{Yiannopoulos}, pp. 163 n. 9, 191 n. 52 and 568 n. 161.}
\Note{3-312}{III.312}{With Manorathanandin we read atadrūpasyāsyedam. \Go{refKe}{Kellner (2010}, pp. 191–192 nn. 75–80) infers the same reading from the Tibetan translation of Devendrabuddhi’s commentary. We take īdṛśam, “such,” to refer to the factor that makes the final distinction in III.311, as Kellner suggests. Devendrabuddhi and Manorathanandin take it to refer to being the most effective means. The verse printed with Prajñākaragupta has abhinnasya tasyedam. How could a uniform experience be assigned to one object? The Tibetan translation of the verse too speaks of no difference. Prajñākaragupta also asks the converse question. How could the same unchanged sense be assigned to one particular experience? On his two explanations and possible influence from the Pramāṇaviniścaya see Kellner, pp. 193–196. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 191 n. 52 and 568 n. 162, citing \Go{refTosakiBook}{Tosaki 1979}, p. 404.}
\Note{3-313}{III.313}{Manorathanandin takes vā, “or,” to introduce an alternative. If one cognition has the form of its object, so can the other. Each could then serve as both means and result. The Tibetan also allows “Other cognitions too would be indistinguishable.” Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 191 n. 51 and 569 n. 163. On atādrūpye and the reading of III.312 see \Go{refKe}{Kellner 2010}, pp. 192 and 195–196.}
\Note{3-314}{III.314}{Prajñākaragupta asks us to picture an ax striking one tree and the cut appearing in another. His verse has viṣayaccheda, a division of objects. We follow viṣayabheda, “difference of objects,” in Manorathanandin and the Tibetan. Manorathanandin adds that if one object can already produce both cognitions, it cannot produce one now and the other later. For III.314–315 compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 569 n. 164.}
\Note{3-315}{III.315}{Manorathanandin distinguishes bringing something about from determining what it is. The form the cognition bears does not produce a second cognition. It tells us what we have come to know. We take dhiyo ’ṃśayoḥ, “in two aspects of a cognition,” with the second statement. On a corrected repetition of dhiyo in a manuscript of Prajñākaragupta see \Go{refKe}{Kellner 2010}, p. 199, item 1, and p. 203.}
\Note{3-316}{III.316}{Manorathanandin gives an example. We see that the thing is blue. We do not see that it is a collection of atoms. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 205 n. 71 and 569 n. 165.}
\Note{3-317}{III.317}{Manorathanandin takes the contact to be unchanged. Prajñākaragupta allows the object itself to remain unchanged. As he points out, identifying a trace presupposes knowing what we experienced. The Tibetan has a direct negative and a term for “conditioned” where the Sanskrit introduces the proposal about a trace. Compare \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 215 n. 91 and 569 n. 166. \Go{refKe}{Kellner 2010}, p. 199, item 2, reports that the first line is missing from one transcript of Prajñākaragupta and supplied in the margin of another witness.}
\Note{3-318}{III.318}{Manorathanandin takes the real thing to be the cognition. For the separate predicate abhinnam, “undivided,” compare the Tarkarahasya, 45.7–8. For III.318–319 see \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, pp. 227 nn. 108–110 and 569–570 nn. 167–168, citing \Go{refTosakiBook}{Tosaki 1979}, p. 411.}
\Note{3-319}{III.319}{We read bhāveṣu bhinnābhimateṣv api, “even among things taken to be distinct,” with Prajñākaragupta’s explanation and the Tarkarahasya, 45.10. The Tibetan agrees. Prajñākaragupta’s verse has abhinnābhimateṣu, “taken to be undivided.” Manorathanandin’s verse begins this line with the singular bhāvasya. His example is wood and an ax. The cut is the wood split in two. In calling the ax the instrument, we single out its contribution among the causes. For the verse division within bhinnābhimateṣu see \Go{refKe}{Kellner 2010}, pp. 191–192 n. 78.}
\Note{3-320}{III.320}{Manorathanandin casts a Yogācāra as questioner and a Sautrāntika as respondent. He takes prativedanam to distinguish cases by what appears, such as blue, or by whose stream of awareness it is. We take tad with the second question, “What makes that awareness of an object?” Joining tadarthavedanam would give “awareness of that object.” For III.320–366 compare the translation by Alexander \Go{refYi}{Yiannopoulos and John Dunne} in Yiannopoulos (2020), appendix C, pp. 570–579. They put arthavedanam in the first answer and take prativedanam to refer to the individual alone. See p. 570 n. 169 and pp. 231–232, 235–236. See also \Go{refKe}{Kellner (2010)}, pp. 186, 196, on the turn in the argument. Compare \Go{refK17}{Kellner (2017}, nn. 21, 30, 33) on the reference of tad and the two restrictions. For III.320–329 with Prajñākaragupta see \Go{refKobayashi21}{Kobayashi (2021}, pp. 217–234, \Go{refKobayashi22}{2022, pp. 197–198}, and \Go{refKobayashi23}{2023, pp. 153–158}).}
\Note{3-321}{III.321}{Kva asks where the experience finds its object. The Tibetan asks where it comes from. Sarūpayanti, “make resemble,” in the verses printed with both Sanskrit commentaries makes the atoms responsible for imparting a form to the cognition. How can they impart an extension they lack? Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 570 n. 170 and p. 269 n. 91, on the converse question of the atoms’ conformity to the appearance. \Go{refKobayashi21}{Kobayashi (2021}, pp. 219–221) likewise asks how the atoms resemble the cognition.}
\Note{3-322}{III.322}{We read satyāṃ vā vyabhicāriṇī with Manorathanandin’s explanation and the sense of the Tibetan. \Go{refKobayashi21}{Kobayashi (2021}, p. 242 n. 32) reports this reading in a manuscript of Prajñākaragupta. He prints saty api, “even if present,” following the explanation. Ono’s satyārthāvyabhicāriṇī suggests unfailing agreement with a real object. For Manorathanandin the test fails when we see two moons though there are no two moons. \Go{refK17}{Kellner (2017}, nn. 34–36) reports that Devendrabuddhi looks ahead to the preceding cognition in III.323. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 570 n. 171.}
\Note{3-323}{III.323}{The previous cognition would pass both tests. It helps produce the next cognition and, when they have the same object, shares its form. See Manorathanandin on III.323. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 570 n. 172 and p. 319 n. 56.}
\Note{3-324}{III.324}{The Digital Sanskrit Buddhist Canon reads na, “not,” for sa, “that.” We follow the affirmative claim in the verses printed with both Sanskrit commentaries. As Manorathanandin explains, we do not judge that it was the preceding cognition we saw or heard. The reply begins at saiva, “that very.” Compare \Go{refYi}{Yiannopoulos and Dunne}, pp. 570–571 and pp. 321–322. \Go{refA08}{Arnold (2008}, pp. 10–11 nn. 22–23) takes pratyāsatti to concern succession. For the close relation between the two terms in III.325 compare \Go{refK17}{Kellner (2017}, n. 40).}
\Note{3-325}{III.325}{For “seeing,” darśanam, the verse transmitted with Prajñākaragupta has sādhanam, “means of establishing.” Its Tibetan equivalent comes at the end of III.324. With Manorathanandin we hear “seeing” repeated from “what can be seen and the seeing.” See \Go{refKe}{Kellner (2010)}, pp. 199, 203. Dunne proposes yayā to agree with “closeness” in III.324, in \Go{refYi}{Yiannopoulos}, p. 571 nn. 173–174. Manorathanandin explains the transmitted yena as “through the existence of that closeness.” The judgment presupposes the relation it was to explain.}
\Note{3-326}{III.326}{Tasya does double duty, “experience of it” and “its own nature.” Compare Dunne’s observation in \Go{refYi}{Yiannopoulos}, p. 571 nn. 175–176 and p. 370 nn. 157–158. Manorathanandin supplies “cognition” and understands “anything else” as an external object. See also \Go{refKe}{Kellner (2010)}, pp. 196–197, on the neuter reference to cognition.}
\Note{3-327}{III.327}{In tat svayaṃ tat prakāśate Manorathanandin explains the first tat as “therefore” and the second as “that cognition.” The verse printed with his commentary has svayaṃ saiva prakāśate, “that very cognition shines of itself,” as in \Go{refSt07}{Steinkellner’s edition} of the Pramāṇaviniścaya I.38 quoted by \Go{refKe}{Kellner (2010}, p. 197 and n. 100). \Go{refKobayashi23}{Kobayashi (2023}, p. 153 n. 2 and p. 165 n. 3) distinguishes a reading in the commentarial tradition of that work, svayaṃ saivaṃ prakāśate, “it appears thus of itself.” The Tibetan has no separate word here for “therefore.” We follow the neuter sequence preferred by Kellner (2010), pp. 196–198, 203. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 571 nn. 177–179 and p. 371 nn. 159–162, who take the shining reflexively.}
\Note{3-328}{III.328}{We read nīlādyanubhavaḥ with Ono. The earlier printed editions of the two commentaries have the ablative nīlādyanubhavāt, “because of the experience of blue and so on.” Prajñākaragupta’s explanation instead asks how it comes to be called an experience of blue. \Go{refKobayashi23}{Kobayashi (2023}, p. 166 n. 13) restores the nominative in that commentary, reporting the shorter nīlādyanubhaḥ in the manuscript. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 571 n. 180.}
\Note{3-329}{III.329}{Manorathanandin on III.329 takes the expression figuratively. Light needs no further light to shine, and a cognition needs no further cognition. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 572 nn. 181–182 and p. 373 nn. 166–169.}
\Note{3-330}{III.330}{With Manorathanandin we take avedyavedakākārā, “having neither form,” as the conclusion of the preceding argument. Compare \Go{refTosakiBook}{Tosaki (1985)}, pp. 14–15, as reported by \Go{refYi}{Yiannopoulos}, p. 572 n. 185. Following Devendrabuddhi, Yiannopoulos and Dunne carry it forward to qualify the cognition that people see in error. Compare p. 572 nn. 183–186 and pp. 374–375 nn. 170–173.}
\Note{3-331}{III.331}{The same sounds can give either tathā kṛta-, “described in that way,” or tathā akṛta-, “not described in that way.” The Tibetan and Manorathanandin support the affirmative reading. His example is the person with impaired vision who sees hairs where there are none. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 572 nn. 185–186.}
\Note{3-332}{III.332}{The question would demand real marks where only an appearance distinguishes the two sides. The Tibetan has “its own result.” The Sanskrit svasaṃvit phalam, “self-awareness is the result,” answers the preceding denial of awareness of anything else. Manorathanandin repeats both terms. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 572 n. 187.}
\Note{3-333}{III.333}{Ono has the optative anubhūyeta in both lines, as does \Go{refPr17}{Prueitt (2017}, n. 5). We follow the present anubhūyate in the second line with the two commentaries. The reply asks what the assertion itself means. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 573 n. 188 and p. 324 n. 64. The translation of III.333–335 in \Go{refT10}{Taber (2010}, pp. 291–292) asks why one would make the assertion. Taber credits his Vienna seminar of 2006, especially Birgit Kellner, with contributions from Shinya Moriyama, Yasutaka Muroya and Cristina Pecchia (p. 291 n. 42). For III.333–339 see also \Go{refA08}{Arnold (2008}, pp. 12–20), who quotes \Go{refD04}{Dunne’s earlier translation}.}
\Note{3-334}{III.334}{The image of a form entering cognition, ākāraniveśinī in the verse printed with Prajñākaragupta, recurs at III.347–349. Manorathanandin has ākāraviśeṣiṇī, “distinguished by a particular form,” such as blue. The alternative cause he offers is a latent trace. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 573 n. 189 and p. 326 n. 68, who follow the latter reading. \Go{refK17}{Kellner (2017}, n. 59) prints ākāraviśeṣiṇī but reports ākāraniveśinī in the transcript of a manuscript of Prajñākaragupta.}
\Note{3-335}{III.335}{We read kevalaḥ with Ono and the verse printed with Prajñākaragupta. It qualifies the object as separate. As \Go{refK17}{Kellner (2017}, n. 59) points out, the Tibetan yan gar conveys separation but does not decide the Sanskrit ending. The verse printed with Manorathanandin has kevalam, which can mean “simply,” giving “there simply is no external object.” Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 573 nn. 190–191 and p. 328 nn. 72–73.}
\Note{3-336}{III.336}{With the four Sanskrit transcriptions we read antar-, “inner,” of the latent trace. Manorathanandin places it in the immediately preceding cognition. He supplies “cognition” twice for “something” and “of something,” and points to dreams. The Tibetan has “here,” as does atra in \Go{refYi}{Yiannopoulos} (p. 573 n. 192), who cites \Go{refTosakiBook}{Tosaki (1985}, p. 20). \Go{refPr17}{Prueitt (2017}, n. 6) cites the same page but gives antar-. Compare Yiannopoulos, p. 332 nn. 79–80.}
\Note{3-337}{III.337}{Manorathanandin on III.337 distinguishes three roles. The aspect of what is grasped is what is to be known, the grasping aspect is the means of knowledge, and self-awareness is the result. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 573 n. 193 and p. 382 n. 195.}
\Note{3-338}{III.338}{We divide yadā aniṣpanna-, “when … not settled,” with support from the Tibetan ma grub pa. \Go{refYi}{Yiannopoulos and Dunne} likewise take the negative. For Tibetan evidence in both directions and \Go{refTosakiBook}{Tosaki’s} positive reading (1985, p. 22), see Yiannopoulos, p. 574 nn. 194–196 and p. 463 nn. 147–149. The same Sanskrit sounds allow yadā niṣpanna-. Manorathanandin takes the character of being wanted or unwanted to have been fixed by cultivation. He and Prajñākaragupta treat III.339 as a second case. Both cases could also share the conclusion of III.339. \Go{refD04}{Dunne’s earlier translation} takes the positive reading, as quoted by \Go{refA08}{Arnold (2008}, p. 20 n. 49).}
\Note{3-339}{III.339}{Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 574 n. 197 and p. 464 nn. 150–151. Prajñākaragupta describes the case of someone who posits no further, external thing.}
\Note{3-340}{III.340}{The printed verses have ātmā syād, “the nature would be.” We take ātmā asyāḥ, “the nature of this cognition,” with Manorathanandin’s explanation. Prajñākaragupta also explains the phrase with a possessive, but in the neuter. See \Go{refKe}{Kellner (2010)}, pp. 199, 201 n. 113. The Tibetan ends with a negative where the Sanskrit affirms that we know the object in accordance with our experience. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 574 n. 198.}
\Note{3-341}{III.341}{As Manorathanandin explains on III.341, one person may want the very thing another doesn’t want. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 575 nn. 199–200.}
\Note{3-P1}{III.P1}{Prajñākaragupta poses this challenge in his commentary, p. 392, then answers that awareness of one’s own form is evident in experience. We need not accept it merely for lack of an alternative. Sāṅkṛtyāyana’s edition with Manorathanandin includes this as stanza 342 on p. 222, with a note that the commentator does not explain it. For its attribution, its absence from the Tibetan text of the verses and the parallel case at III.P2 see \Go{refKe}{Kellner (2010)}, p. 164 n. 11, citing \Go{refTosakiBook}{Tosaki, vol. II}, pp. 27, 192. \Go{refTosakiS5}{Tosaki (1968}, p. 73 n. 5) also notes the lack of explanation in Manorathanandin, Devendrabuddhi and Ravigupta.}
\Note{3-342}{III.342}{This resumes III.341. As Manorathanandin explains, each person should experience both aspects. The “unseen” is past karma that brings pleasure or pain. With syāc cet, the objector explains why each person sees just one aspect. With no cet, in the verse printed with Prajñākaragupta and echoed by the Tibetan, the objector denies that both appear. Compare \Go{refKe}{Kellner (2010)}, p. 200 item 5, and \Go{refYi}{Yiannopoulos and Dunne}, p. 575 nn. 201–203, who adopt the reading in \Go{refTosakiBook}{Tosaki’s} note (1985, p. 28 n. 97).}
\Note{3-343}{III.343}{Ono and the verse printed with Prajñākaragupta have vedakam, “what makes known.” We read darśakam, “what shows,” with Manorathanandin, preserving the repetition in the Tibetan as well. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 575 n. 204.}
\Note{3-344}{III.344}{The Tibetan supports ariṣṭādau, “in signs of approaching death,” in the verse printed with Prajñākaragupta. For asandhānam we follow Manorathanandin’s explanation, a failure to conform to the object. He reads aniṣṭādau, “in what is unwanted,” and adds the example of jaundice. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 575 n. 205 and pp. 422–423 nn. 72–74, on severe illness and discontinuity among cognitions.}
\Note{3-345}{III.345}{The verse printed with Prajñākaragupta has svānubhāvaḥ, which could mean “its own power.” We read svānubhavaḥ, “experience of itself,” with the other texts and the Tibetan. Compare \Go{refYi}{Yiannopoulos and Dunne}, pp. 575–576 nn. 206–213, on III.345–349. Yiannopoulos (n. 211) points to \Go{refM08}{Shinya Moriyama’s} translation of III.347 through the opening of III.350. With his notes Moriyama covers III.346–350 (2008, pp. 208–209 nn. 9–12). See also \Go{refTosakiS5}{Tosaki (1968}, pp. 70–73) on III.345–352, his verses 346–353.}
\Note{3-346}{III.346}{We read tadā, “in that case,” with the verse printed with Prajñākaragupta and the Tibetan. Manorathanandin understands tat as “therefore.” He takes aparārthatvāt, literally “because it has no other object,” to mean that the grasping aspect has the cognition itself as its object. Compare \Go{refM08}{Moriyama (2008}, pp. 208–209 n. 9), who stresses independence from external things, and \Go{refTosakiS5}{Tosaki (1968}, p. 73 n. 8) on the support for tadā in Devendrabuddhi.}
\Note{3-347}{III.347}{“From self-awareness” follows Manorathanandin’s explanation of ātmasaṃvidaḥ. The Tibetan makes self-awareness itself what settles how the form has entered cognition. For repetition of the Sanskrit word where verse and commentary meet see \Go{refKe}{Kellner (2010)}, p. 200 item 6. For Manorathanandin this explains why the object’s appearance is the means of knowledge. \Go{refTosakiS5}{Tosaki (1968}, p. 73 n. 9) reports that Devendrabuddhi takes the reason to concern what counts as the object to be known.}
\Note{3-348}{III.348}{Manorathanandin takes yataḥ to give a reason. \Go{refYi}{Yiannopoulos and Dunne}, following their understanding of Devendrabuddhi, take it to mean that we never see the nature of the object apart from this awareness. See p. 576 nn. 209–211 and p. 473 nn. 175–176. We read tasyāḥ, “of that awareness,” with Ono and the verse printed with Prajñākaragupta. The Tibetan also has a possessive. Manorathanandin reads tasmāt, “therefore.” \Go{refM08}{Moriyama (2008}, p. 209) and \Go{refTosakiS5}{Tosaki (1968}, p. 71) also take yataḥ to give a reason. Tosaki (p. 73 n. 11) chooses the possessive. Moriyama distinguishes the object itself here from its form in cognition in III.347. Yiannopoulos (p. 576 nn. 210–211) prints buddhiniveśyarthaḥ and reports the reading we adopt, buddhiniveśyārthaḥ, “the object that enters cognition,” from \Go{refTosakiBook}{Tosaki (1985}, p. 33 n. 124).}
\Note{3-349}{III.349}{The feminine pronoun sā refers to self-awareness, as Manorathanandin explains. The verse printed with Prajñākaragupta, p. 394, makes the object itself shine forth. \Go{refKe}{Kellner (2010}, p. 200, items 7–8 and nn. 109–110) identifies the latter wording as a reconstruction by Sāṅkṛtyāyana. She reports yataḥ sā prathate tathā in the margin of one manuscript of the commentary and in other witnesses. We read it with Manorathanandin and keep his order of the last two quarters, also found in the Tibetan. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 576 nn. 212–213 and p. 479 nn. 187–188.}
\Note{3-350}{III.350}{For the pair in the first sentence we follow Manorathanandin, who names the means of knowledge and its result. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 577 nn. 214–215 and p. 480 n. 191, who supply awareness of the object and self-awareness. \Go{refM08}{Moriyama (2008}, p. 209 n. 10) and \Go{refTosakiS5}{Tosaki (1968}, pp. 70–72) take “was called” to recall Dignāga’s account of the result.}
\Note{3-351}{III.351}{Manorathanandin on III.351 ascribes this explanation to the Sautrāntikas. He has in mind the appearance of a thing as wanted or unwanted. Dunne observes that the argument would also apply to colors. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 577 nn. 216–217 and p. 480 nn. 190–191.}
\Note{3-352}{III.352}{Read tasya … muktvā, “of that cognition … without,” with Manorathanandin and the Tibetan. Ono’s electronic text has nāsya … yuktyā, which supplies a negative and “by reasoning,” and lacks the second line. Both Sanskrit commentaries and the Tibetan preserve the question about grasping the thing and the reply. Manorathanandin connects yathā kathaṃcit, “in some way,” with the appearance of the thing’s form, as wanted or unwanted, for instance. Compare \Go{refTosakiS5}{Tosaki (1968}, pp. 72–73). Manorathanandin gives the question to a Sautrāntika and the answer to a Yogācāra. With him we hear assent in satyam, “True.” So does \Go{refA08}{Arnold (2008}, p. 21 nn. 53–56), whose verse 353 is our III.352. \Go{refYi}{Yiannopoulos and Dunne} take it as a profession of candor. See p. 577 nn. 218–219 and pp. 481–482 nn. 194–195.}
\Note{3-353}{III.353}{We read buddhyātmā, “the nature of cognition,” as the subject. The verse printed with Prajñākaragupta joins it to what follows, but his own explanation takes it with “undivided.” The Tibetan supports this division. Compare \Go{refYi}{Yiannopoulos and Dunne} on III.353–359, p. 578 nn. 220–227 and pp. 492–495.}
\Note{3-354}{III.354}{Manorathanandin gives the example of clay appearing to be gold. \Go{refYi}{Yiannopoulos and Dunne}, p. 578 n. 221, suggest elephants. \Go{refInami21}{Inami (2021}, p. 190 n. 95) gives a snake. The verse leaves the form open. Compare \Go{refPr17}{Prueitt (2017}, n. 24) on III.354–355. \Go{refD20}{Dunne (2020}, pp. 573, 588 n. 11) quotes her translation through the first half of III.355. In n. 9 he refers to \Go{refEl05b}{Eltschinger (2005)}, pp. 167–168, for a French translation of III.354–357.}
\Note{3-355}{III.355}{With Ono, the verse printed with Manorathanandin and the Tibetan we read adarśanāt, “because they do not see.” The Digital Sanskrit Buddhist Canon has darśanāt, “because they see.” Manorathanandin’s explanation emphasizes the undisturbed observer’s seeing the clay as clay.}
\Note{3-357}{III.357}{The one thing at issue is cognition, as Manorathanandin explains. For the possibility of reading rūpa as color here compare \Go{refYi}{Yiannopoulos and Dunne}, p. 578 nn. 223–226.}
\Note{3-358}{III.358}{We take both reasons to tell against identifying the distinct appearances. Manorathanandin uses the same “no” twice, first against taking cognition as many, then against taking the distinct appearances as one. His explanation and the Tibetan support the negative in arūpadarśanāt, “since we see no single form.” His printed verse has rūpadarśanāt, “since we see the form,” and rūpābhede ’pi, “even when the form is undivided.” With his explanation we take rūpābhedam as what cognition sees. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 578 n. 226 and p. 494 n. 12, who attach the first reason to III.357.}
\Note{3-359}{III.359}{We take tad rūpam as “that form,” answering to “the form in which.” In the second line ca, “and,” brings both one and many under the same denial, as in the Tibetan and the verses printed with both commentaries. Ono has vā, “or.”}
\Note{3-360}{III.360}{Manorathanandin introduces an objection here and takes “that” in neha tat to mean seeing a similarity. Compare the continuous explanation by \Go{refYi}{Yiannopoulos and Dunne} in Yiannopoulos, p. 579 nn. 228–229 and p. 496 nn. 14–15.}
\Note{3-361}{III.361}{With Manorathanandin we take astīyam api as conceding one kind of error before introducing another. \Go{refYi}{Yiannopoulos and Dunne} (in Yiannopoulos, pp. 496 and 579) take the phrase to introduce the error due to a disturbance within. The Tibetan places it later, in the account of the second kind. Compare \Go{refPr17}{Prueitt (2017}, nn. 25–26) and \Go{refD20}{Dunne (2020}, pp. 573–574) on the two kinds of error. For “that nature” Yiannopoulos (p. 579 n. 228) gives Manorathanandin’s gloss as bhūtākārasya, “having a real form.” The Sanskrit text of the commentary used here reads tadātmano ’bhūtākārasya, “of that nature, having an unreal form.”}
\Note{3-362}{III.362}{Manorathanandin compares the appearance of the two sides of cognition to a visual disturbance. He takes “by its very nature” with the origin of the error in a fault. We follow the Tibetan in connecting the phrase with the false appearance. See also III.293. Compare \Go{refPr17}{Prueitt (2017}, n. 26) on the false appearance and \Go{refD20}{Dunne (2020}, p. 574) on the origin in a fault.}
\Note{3-363}{III.363}{Manorathanandin supplies “result” and takes the second possessive as feminine tasyāḥ, referring to self-awareness. The stanza printed with his commentary has tasya. Our final tataḥ, “so,” follows his explanation and the Tibetan. \Go{refKe}{Kellner (2010}, p. 200, item 9) reports matam, “is held to be,” in a manuscript of Prajñākaragupta’s commentary and in a transcript of another. \Go{refMiyo21}{Miyo (2021}, pp. 254–255 nn. 2–5 and p. 265 n. 2) adopts tataḥ. With Jayanta she takes “here” to mean in the case of error. On III.363–366 compare \Go{refYi}{Yiannopoulos and Dunne}, p. 579 nn. 230–234 and pp. 497–498. They take determining to have self-awareness as its nature. We understand the relation the other way around with Manorathanandin.}
\Note{3-364}{III.364}{The verse printed with Prajñākaragupta and the Tibetan reverse the first two terms in the list, as at III.356. The roles stay the same. We take “has itself as its object” with the example. \Go{refMiyo21}{Miyo (2021}, p. 255 n. 8) compares Ravigupta and Manorathanandin and discusses the alternative of taking this as a condition on the rule.}
\Note{3-365}{III.365}{Yogyatā is the capacity in question. Compare the image of being yoked in \Go{refYi}{Yiannopoulos and Dunne}, p. 579 nn. 232–233 and p. 498 nn. 20–21. They also allow the sense of suitability. For “they” we understand desire and the like with Manorathanandin. Prajñākaragupta speaks instead of blue and the like. Compare \Go{refMiyo21}{Miyo (2021}, pp. 258–259, 266).}
\Note{3-366}{III.366}{Manorathanandin distinguishes two uses of “self-awareness.” As a means it is the fitness for awareness of oneself, as a result the awareness itself. This stanza is absent from the two Sanskrit witnesses to Prajñākaragupta’s commentary examined by \Go{refKe}{Kellner} and from its Tibetan translation. Sāṅkṛtyāyana supplied it in his edition from a manuscript of the verses. See p. 401 n. 3 and Kellner (2010), pp. 200–201. For Ravigupta’s explanation of the stanza see \Go{refMiyo21}{Miyo (2021}, pp. 263–264 n. 48).}
\Note{3-367}{III.367}{Manorathanandin asks why the eye, which also helps cause a visual cognition, never appears in it as the object does. Ono’s kathaṃ syād gives a question, “How could it have the form of its object?” We take the line as a statement with Manorathanandin and the Tibetan. For III.367–397 compare Hiromasa \Go{refTosaki18}{Tosaki’s} Japanese translation, no. 18, pp. 85–109, stanzas 368–398. At pp. 85–86 Tosaki takes all cognition to arise from objects. We restrict the claim to cognitions arising from objects. Compare \Go{refMiyo22}{Miyo (2022}, p. 222 and p. 236 n. 13), who reports kathañcid, “in some way,” in a manuscript of Prajñākaragupta and in the manuscript of the verses she calls H, fol. 36b5.}
\Note{3-369}{III.369}{Both Sanskrit commentaries read tadanyair viṣaye, comparing the object with other causes. Ono’s compound tadanyaviṣayam obscures that comparison. Manorathanandin takes the initial tad as “therefore” and “by that feature” as imparting a form. \Go{refTosaki18}{Tosaki, no. 18}, p. 87, takes the first phrase as “as a cause of it” and has the object become part of cognition in the sense that it appears there. \Go{refMiyo22}{Miyo (2022}, p. 224 n. 23 and p. 236 nn. 20–21) reports tadanyair in H. The leaf is damaged at aṃśena, which she finds in a manuscript of Prajñākaragupta.}
\Note{3-370}{III.370}{When the object is present, what appears might be the thing itself. When we recall a past object, it is gone. Its form must be in the cognition. See Manorathanandin on III.370. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 87–88.}
\Note{3-371}{III.371}{The suggestion in Manorathanandin on III.371 is that a universal might still be there to serve as the object after the individual thing is gone. \Go{refTosaki18}{Tosaki, no. 18}, pp. 88–89, denies that the universal is impermanent. We take na jātiḥ syāt conditionally, “it would not be a universal.” \Go{refMiyo24}{Miyo (2024}, pp. 103–104) also takes impermanence as a hypothesis. The cognition in question is memory. Compare Jayanta as quoted by \Go{refMiyo26}{Miyo (2026}, p. 157 n. 1).}
\Note{3-372}{III.372}{\Go{refTosaki18}{Tosaki, no. 18}, p. 89, takes the earlier denial to concern the existence of names and the like. Manorathanandin specifies what has been ruled out, namely their serving as objects here. Compare \Go{refMiyo24}{Miyo (2024}, pp. 104–105 nn. 6–8) on this restriction.}
\Note{3-374}{III.374}{Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 90–91, on III.373–374. The second form is less vivid. Tosaki takes the denial of its belonging to the object as a denial that the object directly supplies it. For “that” in the first line Manorathanandin supplies the form of the object where \Go{refMiyo24}{Miyo (2024}, p. 108 n. 13) supplies arising from the object.}
\Note{3-375}{III.375}{Ono gives tam ākāram, “that form,” as in the Tibetan. The verses printed with both Sanskrit commentaries have tadākāram. We take this as “a thing with that form” with Prajñākaragupta. \Go{refMiyo24}{Miyo (2024}, p. 110 nn. 22–23) allows this reading but takes the form itself as what someone else would grasp. She reports tam ākāram in a manuscript of Manorathanandin’s explanation, which specifies another person in a position to see it. She also reports ca na at the end of the verse in a manuscript of Prajñākaragupta (p. 119 n. 18). Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 91–94, on III.375–377.}
\Note{3-376}{III.376}{Manorathanandin on III.376 gives the thought on either side. “I understood the very thing the speaker said.” “The listener understood the very thing I said.” \Go{refMiyo24}{Miyo (2024}, p. 119 n. 21) records abhisambandhe, “if each is connected,” in a manuscript of Prajñākaragupta and in H, fol. 37r2.}
\Note{3-378}{III.378}{Anubadhyate, “is followed by,” accords with Prajñākaragupta and Manorathanandin’s explanation. The verse printed with Manorathanandin has anubudhyate, “is apprehended,” closer to the Tibetan. We follow one of Prajñākaragupta’s readings, p. 407. The memory takes in the blue and the experience of blue and adds its own form. \Go{refTosaki18}{Tosaki, no. 18}, pp. 94–95, follows Manorathanandin in taking the extra form here to be that of the object in the original experience. \Go{refMiyo26}{Miyo (2026}, p. 158 nn. 4–7) takes the extra form to be memory’s own. She reports aṃśa, “aspect,” in one manuscript of Prajñākaragupta where the other has aṅga, “part,” and anubadhyate in both (p. 168 nn. 2–3).}
\Note{3-380}{III.380}{The verse printed with Prajñākaragupta has ākāro vānyākāraś, suggesting one form and another. His explanation and Manorathanandin’s count two on the object side and add the cognition’s own form. The Tibetan explicitly says “two.” The Sanskrit leaves room for taking the last form as the third cognition’s own. On the count here the third takes in all three forms of the second and adds a fourth. On III.379–380 compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 96–97.}
\Note{3-381}{III.381}{Light and attention can also help produce a cognition. For sā, “it,” Manorathanandin supplies “the recollection,” as does \Go{refTosaki18}{Tosaki, no. 18}, pp. 97–98, who follows the consequence through the example in III.382. Prajñākaragupta, p. 407, supplies “the mistake.” On that reading, we would mistakenly include light and attention in the remembered cognition.}
\Note{3-383}{III.383}{The example turns on mistaking one twin for the other. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 98–99.}
\Note{3-384}{III.384}{We read ekarūpe, “to a single form,” with Ono and Manorathanandin’s explanation. The verses printed with both commentaries have ekarūpam, describing the second cognition itself as having only one form. Compare \Go{refTosaki18}{Tosaki, no. 18}, p. 99.}
\Note{3-385}{III.385}{We take puras as “before it,” with the Tibetan. Prajñākaragupta takes it to mean “earlier.” Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 99–100.}
\Note{3-386}{III.386}{The argument returns to the proposal at III.381. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 100–101.}
\Note{3-387}{III.387}{Sakṛt, “at once,” and saha, “together,” concern a single occasion of awareness. Niyamena makes their conjunction invariable. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 101–105, and \Go{refYi}{Yiannopoulos and Dunne}, pp. 348–350, on III.387–391. See also \Go{refK17}{Kellner (2017}, pp. 21–22 of the preprint). \Go{refPr17}{Prueitt (2017}, n. 41) stresses immediacy and asks how the cognition could be shown to differ from the object.}
\Note{3-388}{III.388}{Ono and the verse printed with Prajñākaragupta have bhrāntivijñānaiḥ, “through mistaken cognitions.” Manorathanandin reads bhrāntavijñānaiḥ and understands this as “by those whose cognition is mistaken.” The moon shows how a difference can appear in error. Blue and yellow need not appear together. See \Go{refTosaki18}{Tosaki, no. 18}, p. 102, and \Go{refYi}{Yiannopoulos and Dunne}, p. 348 n. 112.}
\Note{3-389}{III.389}{Ono and the verse printed with Prajñākaragupta have anarthasyāpi, “even of what is not an object.” We read anarthaṃ vāpi with Manorathanandin. Even a mistaken cognition can present the form of an object. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 349 nn. 113–115. Compare also \Go{refT10}{Taber (2010}, p. 292 n. 46), whose III.390 is this verse. We supply “appearance” with Manorathanandin’s arthākāra, “form of the object.”}
\Note{3-390}{III.390}{The conclusion concerns the object as it appears. A new question begins with hetubhedānumā, the inference of a further cause. Manorathanandin says the other speaker takes this to be an external object. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 103–104, and \Go{refYi}{Yiannopoulos and Dunne}, pp. 349–350.}
\Note{3-391}{III.391}{Manorathanandin speaks of a fixed order of arising. A latent trace awakened in the immediately preceding cognition could explain it. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 104–105, and \Go{refYi}{Yiannopoulos and Dunne}, pp. 350–351, on the circumstances determining a particular appearance.}
\Note{3-392}{III.392}{The seed produces its effect. Smoke makes its cause known. Manorathanandin voices the worry that without external things both relations would disappear. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 105–106, and \Go{refYi}{Yiannopoulos and Dunne}, p. 356 n. 132, on III.392–393. The same note points to translations by Shinya \Go{refMo13a}{Moriyama (2013}, p. 59) and Daniel \Go{refMcN19}{McNamara (2019}, pp. 79–80).}
\Note{3-393}{III.393}{In Manorathanandin’s explanation of III.393, a cognition of a seed gives rise to a cognition of a sprout, and a cognition of smoke to one of fire. The second sequence invites the next objection.}
\Note{3-394}{III.394}{Read tat kāryāt kāraṇe gatiḥ with the single negative na syāt in the next line, as in Manorathanandin’s explanation, the verse printed with Prajñākaragupta and the Tibetan sense. The verse printed with Manorathanandin has an elision mark before gatiḥ, giving agatiḥ and a second negative. On the second proposal the order of production is reversed. A cause alone is no guarantee of its effect. See I.7–8. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 106–107, and \Go{refYi}{Yiannopoulos and Dunne}, p. 361 n. 140.}
\Note{3-395}{III.395}{What do we infer and what do we then experience? According to Prajñākaragupta, p. 414, the appearance of smoke lets us infer the presence of a latent trace capable of producing the appearance of fire. When awakened, that trace gives rise to the appearance. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 107–108. We take the trace to be potent through awakening, with Manorathanandin. \Go{refYi}{Yiannopoulos and Dunne}, pp. 362–363 nn. 143–144, take it to be ready to awaken.}
\Note{3-396}{III.396}{Prajñākaragupta, p. 415, gives each appearance its own main cause. The trace of smoke produces the appearance of smoke with the help of the trace of fire. The appearance of smoke in turn helps awaken the trace of fire, which produces the appearance of fire, again with help from the trace of smoke. Compare \Go{refTosaki18}{Tosaki, no. 18}, pp. 108–109, and \Go{refYi}{Yiannopoulos and Dunne}, p. 364 nn. 145–146. For Śākyabuddhi’s explanation see Yiannopoulos, p. 367 n. 153.}
\Note{3-397}{III.397}{Manorathanandin attributes the preceding account to the Yogācāras. He takes Dignāga to be explaining the two forms here on the assumption accepted by the Sautrāntikas. Prajñākaragupta, p. 416, says that Dignāga takes this approach for the sake of others. In III.387–390 joint awareness told against separating the object as it appears from cognition. Here it establishes two forms in cognition. Compare \Go{refTosaki18}{Tosaki, no. 18}, p. 109, and \Go{refYi}{Yiannopoulos and Dunne}, p. 368 n. 156.}
\Note{3-398}{III.398}{For III.398–424 compare \Go{refTosaki19}{Tosaki’s} Japanese translation, no. 19, pp. 2–24, stanzas 399–425. He reports at p. 2 n. 2 that Devendrabuddhi comments on III.398–399 in the reverse order. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 446 nn. 115–116.}
\Note{3-399}{III.399}{We connect arthāt, “from the object,” with having its appearance, as in Manorathanandin. The view under examination gives cognition no form of its own in which the object appears. If only the object itself appeared, what could account for seeing it clearly one time and dimly another? See also Prajñākaragupta on III.399 and \Go{refTosaki19}{Tosaki, no. 19}, pp. 2–3. \Go{refYi}{Yiannopoulos and Dunne}, p. 446 nn. 115–116, take the phrase with the arising of the cognition.}
\Note{3-400}{III.400}{The extra cause might be a latent trace, as Manorathanandin suggests, or the condition of a sense, as \Go{refTosaki19}{Tosaki, no. 19}, p. 3 n. 7, proposes following Ravigupta. On III.400–401 compare \Go{refYi}{Yiannopoulos and Dunne}, p. 450 n. 121.}
\Note{3-401}{III.401}{Manorathanandin gives karma as one possible cause. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 3–4. In III.368 the child’s resemblance distinguished one cause from the rest.}
\Note{3-402}{III.402}{Prajñākaragupta, p. 417, describes a lamp with a halo around it. Compare \Go{refTosaki19}{Tosaki, no. 19}, p. 4, and \Go{refYi}{Yiannopoulos and Dunne}, p. 452 nn. 126–127.}
\Note{3-403}{III.403}{Manorathanandin takes akṣamā as a grudge the halo bears. The Tibetan allows “inability.” \Go{refTosaki19}{Tosaki, no. 19}, pp. 4–5, asks why a clear eye could not see the halo. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 453 n. 129, who locate the difficulty with the clear-sighted person.}
\Note{3-404}{III.404}{Compare \Go{refTosaki19}{Tosaki, no. 19}, p. 5, and \Go{refYi}{Yiannopoulos and Dunne}, p. 453 n. 130. The irony turns on vyaktam, “clearly,” and avyaktam, “unclear.”}
\Note{3-405}{III.405}{Manorathanandin identifies the remaining cause as the lamp and the proposed additional cause as the halo. On III.405–406 compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 5–7, and \Go{refYi}{Yiannopoulos and Dunne}, p. 454 nn. 132–134 and p. 350 n. 119.}
\Note{3-406}{III.406}{“The lamp alone” contrasts the lamp with the lamp plus an external halo. The other conditions named in III.405 are still understood. With Ono and the verse printed with Prajñākaragupta we read sadbhāvāt, “because it occurs.” Manorathanandin’s dhībhāvāt specifies that it is the cognition that arises. See \Go{refTosaki19}{Tosaki, no. 19}, p. 6 n. 16. \Go{refYi}{Yiannopoulos} (p. 454 n. 134) also gives dhībhāvād.}
\Note{3-407}{III.407}{Manorathanandin states the assumption under examination. The form we see belongs to the object alone and the cognition has no form of its own. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 7–9 n. 17. \Go{refYi}{Yiannopoulos}, p. 454 before n. 135, summarizes the question of distance.}
\Note{3-408}{III.408}{The verses printed with both commentaries have ca, “and,” which would make the fine part visible. Both commentators explain that it remains unseen. We read na, “not,” with Ono and the Tibetan. See \Go{refTosaki19}{Tosaki, no. 19}, p. 9.}
\Note{3-409}{III.409}{Manorathanandin on III.409 explains that the atoms themselves don’t divide into coarse ones and fine ones. Compare \Go{refTosaki19}{Tosaki, no. 19}, p. 10.}
\Note{3-410}{III.410}{Manorathanandin takes bhāsaḥ to refer to the light, as in the next question. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 10–11.}
\Note{3-411}{III.411}{A shorter path means less dust or mist in the way, but less light too. We read tanutvāt, “because it is thin,” with Ono, the verse printed with Prajñākaragupta and Manorathanandin’s explanation. The verse printed with Manorathanandin has tanutvam, “thinness.” Manorathanandin takes anyatra to mean “elsewhere,” at a distance. \Go{refTosaki19}{Tosaki, no. 19}, p. 11 n. 30, takes it to mean “in the other,” the light.}
\Note{3-412}{III.412}{Manorathanandin on III.412 gives the example of a slender rod held too close to the eye to see clearly. He takes the unseen force here and in III.414 to be merit and demerit. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 12–13.}
\Note{3-413}{III.413}{We read the ablative anyonyāvaraṇāt, “because they screen each other,” with the Sanskrit editions. \Go{refTosaki19}{Tosaki, no. 19}, p. 13 n. 39, proposes anyonyāvaraṇam, making mutual screening a separate assertion, on the evidence of the Tibetan and his reading of the commentaries.}
\Note{3-414}{III.414}{Manorathanandin takes ekaḥ, “one,” to mean one observer who sees both forms. The Tibetan connects “one” instead with the proposal that the unseen force screens one form. In Manorathanandin’s account, benefit or harm is the fruit of past conduct. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 13–15. On adṛṣṭa see also \Go{refYi}{Yiannopoulos}, p. 454 n. 135.}
\Note{3-415}{III.415}{Manorathanandin explains the variation by the awakening of latent traces. The other proposals invoked the light and the unseen effects of conduct. \Go{refTosaki19}{Tosaki, no. 19}, pp. 15–16, notes that the connection between the traces and distance remains unclear. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 455 n. 136.}
\Note{3-416}{III.416}{Manorathanandin on III.416 takes the other kind to be a cognition that isn’t perception. The question is whether cognition could reveal an object without bearing its form. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 16–19, on III.416–418.}
\Note{3-417}{III.417}{Manorathanandin on III.417 gives the example of a sound that produces both a cognition and the next moment of sound. Could the cognition reveal that next moment instead?}
\Note{3-418}{III.418}{Manorathanandin on III.418 objects that a cognition would then also reveal a sense faculty arising alongside it from the same causes. Prajñākaragupta also considers the case where a cognition itself is what is to be known.}
\Note{3-419}{III.419}{The negative in anākārayan, “without giving it form,” belongs with the participle. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 19–20.}
\Note{3-420}{III.420}{We read samam, “together,” with Manorathanandin. The verse printed with Prajñākaragupta has svayam, “itself,” as in the Tibetan and \Go{refTosaki19}{Tosaki, no. 19}, p. 20. Both readings include sakṛt, “all at once.”}
\Note{3-421}{III.421}{The Tibetan makes the premise conditional, as does Prajñākaragupta’s explanation, p. 424. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 21–22. Manorathanandin points back to III.416–417. If the supposedly lasting thing differs from moment to moment, the moment that produced a cognition is gone by the time the cognition arises.}
\Note{3-422}{III.422}{The same sounds can give either siddhā, “established,” or asiddhā, “not established.” The Tibetan and both Sanskrit commentaries support the second. Memory now supplies what was missing. Compare \Go{refTosaki19}{Tosaki, no. 19}, pp. 22–23.}
\Note{3-423}{III.423}{Manorathanandin’s example is remembering which cognition grasped a pot. The words can also give one recollection that affirms one description and rejects another. \Go{refTosaki19}{Tosaki, no. 19}, p. 23, puts the quoted contrast in the original experience. On either reading the distinction must already have been experienced.}
\Note{3-424}{III.424}{Prajñākaragupta, pp. 425–426, considers whether differences among the causes of cognition might account for distinct memories. A difference inferred from the causes need not be apparent in experience. Compare \Go{refTosaki19}{Tosaki, no. 19}, p. 24, on differences in the senses.}
\Note{3-425}{III.425}{For III.425–484 compare \Go{refLo18}{King Chung Lo’s} annotated translation (2018, pp. 191–282). Here we understand that we find ourselves aware of the appearance. Lo (pp. 191–192 n. 428) follows Manorathanandin in taking saṃvedanekṣaṇāt to mean that awareness makes the appearance evident.}
\Note{3-426}{III.426}{The Tibetan allows “another cognition that has its form.” Manorathanandin and Prajñākaragupta take dhiyā atadrūpayā, “a cognition that lacks its form.” In either case the earlier cognition is gone. At the end we read akhilaḥ, “all,” with Manorathanandin and the Tibetan. Ono’s arthinaḥ would qualify the person whose experience is lost. \Go{refLo18}{Lo (2018}, pp. 193–195 nn. 429–431) compares the two divisions and reports katham, “how,” for kutaḥ in a manuscript of the verses. He also reports akhilaḥ in that witness and in a manuscript of Prajñākaragupta.}
\Note{3-427}{III.427}{Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 149 n. 146 and p. 325 n. 66, on the outward direction in the opening phrase. See also \Go{refMo10}{Moriyama (2010)}, p. 274 n. 44.}
\Note{3-428}{III.428}{Manorathanandin draws this consequence from denying self-awareness. For “it follows” we read prāptam with ity api, as in his explanation. Compare the opening of III.429. \Go{refLo18}{Lo (2018}, pp. 196–197 n. 434) reports prāptam in manuscripts of both commentaries and in the verse printed with Prajñākaragupta in 1935. He also lists a manuscript of the verses, though his inventory on p. 19 omits the quarter containing this word. For the verse printed with Manorathanandin, the electronic text has prāptāṃ where Lo reports prāptā. Ono and the 1953 edition with Prajñākaragupta also have prāptā, perhaps anticipating the feminine saṃvit, “awareness.” With the Tibetan we give the whole question to the other speaker. Manorathanandin gives the question to Dharmakīrti and takes only “from likeness” as the reply. Compare the two readings in Lo (pp. 199–200 n. 436).}
\Note{3-429}{III.429}{Read vit sarūpikā as two words. Manorathanandin argues that likeness cannot be the defining mark of awareness. Otherwise, twins would have to be aware of each other simply because they look alike. The Tibetan puts it in terms of a cause, “awareness does not come from likeness.”}
\Note{3-431}{III.431}{The mistaken projection is of awareness onto external things. We follow Manorathanandin’s explanation in taking saṃvid, “awareness,” as part of the compound ending in āropaviplavāt. \Go{refLo18}{Lo (2018}, p. 206 n. 445) points to the oblique forms of saṃvid in both Sanskrit explanations. He reports that \Go{refTosakiBook}{Tosaki (1985}, p. 113) ends a sentence after saṃvid.}
\Note{3-432}{III.432}{\Go{refLo18}{Lo (2018}, pp. 208–209 n. 450) takes both questions to be Dharmakīrti’s, as do the two Sanskrit commentators. He reports that Devendrabuddhi gives the first to the other speaker and the second to Dharmakīrti in reply.}
\Note{3-434}{III.434}{We follow the two conditions in the verse printed with Prajñākaragupta and in the Tibetan. The verse printed with Manorathanandin begins instead by denying complete likeness on the ground that cognition would cease to be cognition. His explanation brings out both consequences. Complete likeness would make cognition as insentient as the object. If one shared feature sufficed, being real would do. See \Go{refKe}{Kellner (2010)}, p. 180 n. 54 and pp. 200–201 n. 111. Compare the first line quoted by \Go{refYi}{Yiannopoulos}, p. 562 n. 124, in a note on Jinendrabuddhi. Compare \Go{refLo18}{Lo (2018}, pp. 210–211 n. 453) and \Go{refK17}{Kellner (2017}, nn. 41–42) on the alternatives in the first line.}
\Note{3-435}{III.435}{Manorathanandin supplies “earlier” and “later.” He takes tasyāpi, “of that too,” to refer to the earlier experience. The verse printed with Prajñākaragupta has tulyo ’pi, “a similar one too.” \Go{refLo18}{Lo (2018}, p. 211 n. 454) reports tasyāpi in a manuscript of Prajñākaragupta, fol. 218a1.}
\Note{3-436}{III.436}{Manorathanandin on III.436 points out that when we look steadily at something, we don’t judge at every moment that we’ve seen it.}
\Note{3-437}{III.437}{Manorathanandin on III.437 takes the grounds to be resemblance and arising from the thing in question. A later cognition can bear both relations to the earlier one.}
\Note{3-438}{III.438}{We read puṃsām, “to people,” with Ono and the verse printed with Prajñākaragupta. Manorathanandin has the singular, “to a person.” The two possible answers are taken up in turn at III.439 and III.446. \Go{refLo18}{Lo (2018}, p. 217 n. 460) reads the singular but reports the plural in a manuscript of Prajñākaragupta, fol. 218a7.}
\Note{3-440}{III.440}{The Tibetan names the difficulty. If one manifestation needs another to make it manifest, what makes that further one manifest? Manorathanandin on III.440 also spells out this infinite regress. Our Sanskrit has api doṣaprasaṅgataḥ, “since a difficulty would follow even then.” \Go{refLo18}{Lo (2018}, p. 219 n. 465) adopts anavasthāprasaṅgataḥ, “since an infinite regress would follow,” a proposal he credits to Frauwallner and \Go{refTosakiBook}{Tosaki (1985}, p. 122 n. 55).}
\Note{3-441}{III.441}{The verse printed with Prajñākaragupta lacks na, “not.” His explanation, like the Tibetan and Manorathanandin’s account, supports the negative. When you see the object, you haven’t yet seen your cognition of it. By the time you see the cognition, the object is gone.}
\Note{3-442}{III.442}{We read tatra cet with the verse printed with Prajñākaragupta and the Tibetan. The verse printed with Manorathanandin has iti na cet, adding a negative absent from his explanation. For him the form of the object is vivid at the very moment of seeing. If the form belongs to the act of seeing, that act must itself be immediately apparent.}
\Note{3-443}{III.443}{See III.429–431. Likeness alone cannot account for awareness, though it may explain a way of speaking. For pratipāditā, “explained,” Manorathanandin has prativarṇitā, which he takes as a rejection, citing III.429. \Go{refLo18}{Lo (2018}, pp. 224–226 nn. 478–481) takes the line as a rejection and changes the Tibetan gsal to bsal. We refer the explanation to ordinary usage in III.430–431.}
\Note{3-445}{III.445}{The opponent has already rejected self-awareness. Manorathanandin on III.445 explains that without likeness there is no awareness of the object, and without self-awareness there is no awareness of the cognition.}
\Note{3-446}{III.446}{This takes up the second answer to the question in III.438. Manorathanandin on III.446 identifies the clear awareness in which white becomes manifest with the cognition’s own form. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 345 n. 104, on the second line.}
\Note{3-447}{III.447}{Manorathanandin names the followers of Jaimini. In his account they postulate a cognition because otherwise they cannot explain seeing the object. Dharmakīrti questions whether they could see the object at all on those terms. The verse printed with Prajñākaragupta lacks a negative syllable in anātmavitpakṣe, “if cognition doesn’t know itself.” His preceding explanation confirms it.}
\Note{3-448}{III.448}{For “bases” Manorathanandin gives the sense faculties. \Go{refMo10}{Moriyama (2010}, pp. 267–274) discusses III.448–459 and translates III.448–450 and III.453b–459. For a summary see \Go{refYi}{Yiannopoulos}, p. 345 n. 104.}
\Note{3-449}{III.449}{The singular enām follows the verse printed with Prajñākaragupta. Manorathanandin has etān, “them,” meaning pleasure, pain, and the rest. \Go{refLo18}{Lo (2018}, p. 231 n. 495) chooses etān because the feminine enām does not agree with the word for pleasure. We take it to refer to one such cognition, buddhi, a feminine noun in III.448. The question is whether knowing someone else’s pleasure would make you feel it too. \Go{refMo10}{Moriyama (2010}, p. 267 n. 20) prefers a third reading, enān, “them,” in a manuscript of Prajñākaragupta’s commentary (220a3). He reports the singular in a transcript of another (82,28).}
\Note{3-450}{III.450}{The Tibetan joins the two conditions with “and.” The reply works either way. On the proposed account even someone else’s cognition would meet both conditions.}
\Note{3-451}{III.451}{Manorathanandin on III.451–452 supplies a further reply. You might grasp pleasure in general without grasping the particular pleasure someone else feels. The last line begins Dharmakīrti’s answer.}
\Note{3-453}{III.453}{Read samārthayoḥ, “of two cognitions with the same object,” with Manorathanandin and the Tibetan. Manorathanandin’s gloss ekaviṣayayoḥ, “having one object,” supports taking the compound as sama and artha. Ono and the verse printed with Prajñākaragupta have samarthayoḥ, “of two that are capable.” For “the feeling” we read tat, “it,” with Ono and the electronic text of the verse with Manorathanandin. The 1953 edition with Prajñākaragupta reads tān, “them,” and records tat as a variant (p. 439 n. 1). Manorathanandin’s explanation has tān. \Go{refLo18}{Lo (2018}, pp. 235–236 nn. 500–503) reports tān also for the verse with Manorathanandin. He reads tān and prints samarthayoḥ, though he too compares the objects of the two cognitions. \Go{refMo10}{Moriyama (2010}, p. 269 n. 30) reads tān but takes samārthayoḥ with a long vowel. He reports the long vowel in a transcript of one manuscript of Prajñākaragupta’s commentary and the short in another manuscript.}
\Note{3-454}{III.454}{Manorathanandin on III.454 explains the unseen force in terms of merit and demerit. He takes the connection to be inherence in the same self and the difference in awareness to concern how distinctly one and the same thing appears. The Derge Tibetan has gsal, indicating that the difference has been made clear. \Go{refLo18}{Lo (2018}, p. 236) reads bsal, “ruled out,” with the Peking. The Sanskrit apoditaḥ means “ruled out,” as Manorathanandin confirms. Lo (pp. 238–240 n. 508) also considers Kedrup’s interpretation of “another” as a later cognition of the same person. For what has been ruled out compare III.407 and III.412–414.}
\Note{3-455}{III.455}{The example here expressly concerns perception, pratyakṣeṇa. It takes the case of someone else’s pain, as Manorathanandin explains. For the consequence for yogins see \Go{refMo10}{Moriyama (2010)}, pp. 270–271, who follows Eli Franco here (p. 271 n. 34, work listed as forthcoming on p. 276).}
\Note{3-457}{III.457}{We read duḥkhasya vedanam, “feeling pain,” with the negative in III.456. Ono and the verse printed with Prajñākaragupta have duḥkhāsaṃvedanam, adding a second negative. His explanation still makes awareness necessary for feeling pleasure. Sāṅkṛtyāyana’s edition with Prajñākaragupta, p. 440 n. 1, records the other reading. \Go{refLo18}{Lo (2018}, p. 242 n. 512) reports duḥkhasaṃvedanam in a manuscript of Prajñākaragupta, fol. 221a7. Like our reading it leaves just one negative in the sentence. \Go{refMo10}{Moriyama (2010)}, pp. 270–271 n. 33, also puts the turn at III.458. He reports that Devendrabuddhi and \Go{refTosakiBook}{Tosaki (1985}, p. 140) begin the defense half a verse earlier.}
\Note{3-458}{III.458}{Manorathanandin explains the change of standpoint. The difficulty at III.455 arose on the assumption in III.449 that a further cognition makes us aware of a feeling. If pain is itself a cognition, a yogin can take someone else’s pain as an object without being in pain. We read prasajyate, “follows,” with the verse printed with Prajñākaragupta, the Tibetan and the quotation in the Tarkarahasya (Yaita, 30*, lines 25–26). Ono and the verse printed with Manorathanandin have prayujyate, “applies.” \Go{refLo18}{Lo (2018}, p. 244) takes the first negative to mean that the yogin has no cognition with that pain as its object. We supply the predicate “is not itself pain” with Manorathanandin. Compare also the denial of suffering in Devendrabuddhi as quoted by Lo (n. 517). \Go{refMo10}{Moriyama (2010}, p. 272) likewise distinguishes the pain itself from a cognition that takes it as its object without causing distress.}
\Note{3-459}{III.459}{We take ātmā and vittiḥ separately with Manorathanandin. The feminine sphuṭā describes awareness as clear of itself. Ono and the verse printed with Prajñākaragupta use the masculine sphuṭaḥ, describing the cognition’s own nature. The Tibetan can also be read as “Self-awareness is clear of itself.” For the competing forms and the masculine reading compare \Go{refLo18}{Lo (2018}, pp. 244–246 nn. 518–521). \Go{refMo10}{Moriyama (2010}, pp. 273–274 n. 43) takes the masculine with ātmā. In a transcript of another manuscript of Prajñākaragupta’s commentary he also reports the compound ātmavittiḥ followed by svayaṃ sphuṭaḥ.}
\Note{3-460}{III.460}{Manorathanandin specifies an immediately adjacent cognition. Prajñākaragupta on III.462 explains the earlier act of attention as itself an earlier cognition. See \Go{refYi}{Yiannopoulos}, pp. 345–346 n. 104, for the translation of the opening by Yiannopoulos and Dunne and a summary of the proposed signs.}
\Note{3-461}{III.461}{We divide sambandhi nāparam as “nothing else connected,” with the Tibetan and Manorathanandin’s explanation. The electronic text of the verse printed with him has nāparām. \Go{refLo18}{Lo (2018}, p. 246 n. 522) reports Frauwallner’s correction of this form to nāparam. Ono’s division would obscure the negative. Manorathanandin mentions contact with a self as a further candidate. Lo (p. 247 nn. 524–525), citing Ravigupta, takes the capacity in question to be that of a sign whose presence and absence go with those of the cognition.}
\Note{3-462}{III.462}{As Manorathanandin on III.462 explains, if cognition itself has to be inferred, a further cognition or an act of attention would need to be established in turn before it could serve as evidence.}
\Note{3-463}{III.463}{Manorathanandin distinguishes two proposals. The manifestation cannot be the sign because it is what the sign was meant to establish. He takes varṇitaḥ, “explained,” to mean that this also disposes of the proposal to use the manifest object as a sign. Prajñākaragupta likewise gives both alternatives. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 346 n. 104.}
\Note{3-465}{III.465}{The objection concerns a feature acquired in being known. As Manorathanandin on III.465 explains, each cognition would have to end the object’s previous state and bring a new one into being.}
\Note{3-466}{III.466}{Ono has jñāte, referring to what is known. With the texts of both commentaries we read jñāne, “the cognition.” For the second question compare \Go{refKe}{Kellner (2010)}, pp. 178–179, on the verse and prose renderings of “not established as known” in two Tibetan editions of Devendrabuddhi’s commentary. \Go{refLo18}{Lo (2018}, pp. 254–255 nn. 542–543) takes the proposed sign in the second question to be the feature of being known. We take it to be the thing itself with Manorathanandin.}
\Note{3-467}{III.467}{The Digital Sanskrit Buddhist Canon and the verse printed with Manorathanandin have anyena draṣṭrā, “by another observer.” The verse printed with Prajñākaragupta instead repeats the word for “seen.” Both explanations concern seeing that another person has seen the thing. If seeing left a mark in the thing, someone else’s seeing could give me evidence of a cognition of my own even when I hadn’t looked. \Go{refLo18}{Lo (2018}, p. 255 n. 546) follows the repetition, citing \Go{refTosakiBook}{Tosaki (1985}, p. 149). He considers whether draṣṭrā belongs to Manorathanandin’s explanation alone.}
\Note{3-468}{III.468}{Manorathanandin contrasts a property of the object with a property of the person who draws the inference. \Go{refLo18}{Lo (2018}, p. 261 n. 553) takes svadharma to be the cognition’s own property. We understand aparaḥ, “other,” after svadhiyaḥ. The Sanskrit glosses and the Tibetan make this a question about a property distinct from one’s own cognition.}
\Note{3-469}{III.469}{The verse printed with Manorathanandin has pratyakṣādhigato hetuḥ, “a reason known by perception.” The verse printed with Prajñākaragupta and the Tibetan make explicit what we would infer, our cognition. Prajñākaragupta considers pleasure as an example of a property that might arise from the same causes as cognition.}
\Note{3-470}{III.470}{Manorathanandin on III.470 lists form, sound, smell, taste, and touch. The verse surveys the places one might look for an effect that would serve as a sign.}
\Note{3-471}{III.471}{Manorathanandin on III.471 identifies the two as the sense faculties themselves and cognition. The latter is beyond the senses on the view under examination.}
\Note{3-472}{III.472}{The verse printed with Manorathanandin calls this atilaukikam, “beyond ordinary experience.” Ono reads apy alaukikam, “quite out of the ordinary.” The verse printed with Prajñākaragupta has atisāhasam, “extremely rash,” close to the Tibetan bab chol. The Tibetan also makes explicit the connection one would have to see.}
\Note{3-473}{III.473}{Manorathanandin separates the question ending in pratītiḥ, “how could we know?” from the explanation beginning with liṅgam, “a sign.” The verse printed with Prajñākaragupta has pratītiliṅgam, possibly “a sign of cognition.” What is missing is an established connection between sign and cognition. For the statement about a sign see \Go{refYi}{Yiannopoulos and Dunne}, p. 346 n. 104. Yiannopoulos applies it there to external objects.}
\Note{3-474}{III.474}{For “that too” Manorathanandin supplies the inference used to establish the connection. \Go{refLo18}{Lo (2018}, p. 270 n. 567) takes it to be the example, following Devendrabuddhi and Ravigupta.}
\Note{3-475}{III.475}{We read ceṣṭā, “movement,” with Manorathanandin, the Tibetan and the quotation in the Tarkarahasya (Yaita, 71*, lines 26–27). Ono divides ca iṣṭa-, “and desired.” As both Sanskrit commentators explain, once we’ve seen the connection in ourselves, we can infer another person’s state of mind from that person’s movements or words.}
\Note{3-476}{III.476}{Prajñākaragupta on III.476 supplies the question “How could we infer it?” He considers memory. Manorathanandin discusses conceptual thought and raises the possibility of inferring it from a further cognition.}
\Note{3-477}{III.477}{The verse printed with Prajñākaragupta and Ono’s transcription read sā syāt, “could there be that relation?” With Manorathanandin and the Tibetan we read sāmyāt, “since they are alike.” \Go{refLo18}{Lo (2018}, p. 275 n. 572) reports sāmyād in a manuscript of Prajñākaragupta.}
\Note{3-478}{III.478}{For Manorathanandin on III.478 the form’s passing into cognition means that cognition comes to resemble the object.}
\Note{3-479}{III.479}{Manorathanandin on III.479 takes the shared property to be that neither shines of itself. On that assumption, what would keep the object from lighting up the cognition just as well as the reverse?}
\Note{3-480}{III.480}{Manorathanandin reads san prakāśate, “shines by being light.” Ono’s transcription instead repeats the single verb samprakāśate, “shines,” from the first line. The Tibetan supports the participle.}
\Note{3-481}{III.481}{The verse printed with Prajñākaragupta puts a break after svayaṃ prakāśanāt, “since it shines of itself.” Manorathanandin’s prakāśamānā, “itself shining,” also refers to the other cognition. We could instead take the reason with what follows. Because cognition shines of itself, an object shines in its form.}
\Note{3-482}{III.482}{Both lamps shine of themselves. With a lamp and a pot, one lights up the other. The verse printed with Manorathanandin has bhedena, “by distinguishing” what makes manifest and what is made manifest. With the text printed with Prajñākaragupta we read bhāvena, referring to their roles in the relation. The Tibetan verse supports bhāvena. \Go{refLo18}{Lo (2018}, pp. 278–279 n. 579) reads bhedena and compares the Tibetan commentaries.}
\Note{3-483}{III.483}{Manorathanandin identifies the further factor as cognition itself. Where the Tibetan says that seeing it is unavoidable, the Sanskrit vācyam says one must admit it.}
\Note{3-484}{III.484}{A measure here is the time of a short vowel. Manorathanandin on III.484 asks how we could hear a long vowel if a further cognition had to intervene after each brief apprehension of sound. \Go{refYi}{Yiannopoulos}, p. 110 n. 66, extends the example to sequences of speech sounds and musical notes. \Go{refLo18}{Lo (2018}, pp. 281–282 nn. 583–585) too connects jñānasya, “of a cognition,” with the conditional clause. He takes what does not last to be the first syllable heard in a long sentence. We follow Manorathanandin in taking it to be the cognition.}
\Note{3-485}{III.485}{Read akramo ’dīrghaḥ, “without sequence and not long.” Without the elision mark we might read dīrghaḥ, “long.” The Tibetan and both Sanskrit explanations support the negative. We follow Manorathanandin in asking what happens if a single cognition lasts. Prajñākaragupta instead introduces the argument by asking what happens if the measures of sound last. Hearing them all together would cancel the very succession that gives the sound its length.}
\Note{3-486}{III.486}{All four Sanskrit verse texts read pūrvasthitād, which could mean “after the part already present.” We conjecture the locative pūrvasthitau, “if the earlier part lasts,” following Manorathanandin’s explanation and the Tibetan. Manorathanandin takes ūrdhvam, “after,” separately, counting from the first part of the sound. Each new part would be added to all the earlier ones.}
\Note{3-487}{III.487}{Ono’s transcription and the verse printed with Prajñākaragupta put the line about grasping everything at once before the line about increasing loudness. We follow the order in the Tibetan and the text printed with Manorathanandin. Sāṅkṛtyāyana’s note to Prajñākaragupta’s text, p. 449 n. 1, reports the line about grasping everything at once missing in B and the two lines transposed in M. For “at the end” we read ante with the text printed with Manorathanandin and the Digital Sanskrit Buddhist Canon. The final line, absent from Ono’s transcription, is present in the other texts. It answers a new suggestion, that one cognition lasts and grasps the parts in turn.}
\Note{3-488}{III.488}{The Tibetan mentions the sounds arising together. The Sanskrit adds that they persist, a point Prajñākaragupta develops in his explanation.}
\Note{3-489}{III.489}{Manorathanandin on III.489 takes the efforts to include moving the palate and expelling breath. Even if speech sounds already exist and breath merely brings them out, what would the later efforts do?}
\Note{3-490}{III.490}{Manorathanandin on III.490 says that the last cognition grasps only the last part. On this proposal, none of the earlier cognitions would itself have been experienced.}
\Note{3-491}{III.491}{With the Digital Sanskrit Buddhist Canon and the variant reported in Sāṅkṛtyāyana’s note on the verse printed with Prajñākaragupta (p. 451 n. 1), we read taddhvaniśruteḥ, “of hearing that sound.” Separating dhvaniḥ, “sound,” leaves its role unclear. Manorathanandin locates the breaks after each cognition of part of the sound, when another cognition would intervene to grasp the first. He and Prajñākaragupta both refer back to III.135. At the end the Tibetan suggests that the joining is “made clear.” The Sanskrit consistently says that it is ruled out.}
\Note{3-492}{III.492}{The Tibetan uses the word for seeing here. The Sanskrit śṛṇvataḥ, “hearing,” fits the example of someone pronouncing two short vowels.}
\Note{3-494}{III.494}{Manorathanandin on III.494 takes “the shortest” to be a vowel of one measure, such as short a. He takes the sound to end as the eyelid completes its passage. The pronoun could equally refer to the blink.}
\Note{3-495}{III.495}{For the sequence of sounds compare \Go{refYi}{Yiannopoulos}, p. 110 n. 67.}
\Note{3-496}{III.496}{“By another cognition” follows anyayā with Manorathanandin’s explanation and the Tibetan. The Digital Sanskrit Buddhist Canon Input Project text has anyathā, “otherwise,” which leaves the interruption unexplained.}
\Note{3-497}{III.497}{Manorathanandin on III.497 contrasts thinking “This is the very same thing” with seeing a circle when someone whirls a firebrand. He treats the latter as a sensory error independent of conception. Compare III.140 and \Go{refYi}{Yiannopoulos and Dunne}, p. 108 n. 64.}
\Note{3-498}{III.498}{Compare \Go{refYi}{Yiannopoulos and Dunne}, pp. 113–114 nn. 74–75, on III.498–499.}
\Note{3-499}{III.499}{We take akṣaiḥ, “with the senses,” with “seeing,” as does Manorathanandin. For him the proposed breaks would occur when another cognition intervened to grasp each cognition of the object. \Go{refYi}{Yiannopoulos and Dunne}, p. 114 and n. 75, take the interruptions to come from cognitions of other senses. The verse itself leaves their source open.}
\Note{3-500}{III.500}{Manorathanandin reads the dual vicchinne, applying the interruption to both object and awareness. For him the proposed limit is that a cognition can produce only one cognition at a time. This would prevent the simultaneous arising of a cognition and a second one that grasps it. He takes the final question to challenge that denial of simultaneous arising. With Prajñākaragupta we take it to ask how we know there is such a limit. \Go{refYi}{Yiannopoulos and Dunne}, p. 114 and n. 75, ask why the limit should establish an interruption.}
\Note{3-501}{III.501}{Manorathanandin on III.501–502 allows a conceptual thought and a sense cognition to occur together. He also gives sight and hearing as two different kinds of sense cognition. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 115 nn. 77–79 and p. 116 n. 82.}
\Note{3-502}{III.502}{Manorathanandin on III.502–503 explains the link. A conceptual act of recognition can accompany a vivid sense cognition. The vividness of one might then be attributed to the other.}
\Note{3-503}{III.503}{Manorathanandin on III.503 gives three examples of apparent sameness. Hair grows back after a haircut, a magician shows a ball, and a lamp changes from moment to moment. In the Sanskrit “vivid” and “perceptual” both describe the proposed act of recognition. The Tibetan makes the vivid appearance a reason for counting recognition as perception.}
\Note{3-505}{III.505}{The Tibetan asks how that could be born of the senses. We follow the Sanskrit locative akṣaje. Manorathanandin asks how remembering and superimposing could occur in a cognition born of a sense faculty. Compare \Go{refYi}{Yiannopoulos and Dunne}, p. 117 n. 84.}
\Note{3-506}{III.506}{Manorathanandin considers the suggestion that if both acts arose together, hearing a vowel could be continuous. The issue here is whether we discern two appearances in this case, even if cognitions of different kinds can arise together as proposed in III.501. We read yataḥ, “since,” and pratibhāsau dvau, “two appearances,” with him. The verse printed with Prajñākaragupta has mataḥ, “accepted,” under a negative, as in the Tibetan. That Sanskrit text continues in the singular, “an appearance.”}
\Note{3-507}{III.507}{Manorathanandin on III.507 takes the second half as a reply to the suggestion that a later thought might merge two appearances. The Tibetan allows one continuous sentence. A thought with a single form couldn’t grasp both the cognition and the bare object, for then there would be no difference between them.}
\Note{3-508}{III.508}{We read sūpalakṣeṇa, “clear,” with the verses printed with both commentaries. Ono has sūpalakṣyeṇa. In the next line the dual form arthārthapratyayau names the pair picked out by “the two” and the verb “remember.”}
\Note{3-P2}{III.P2}{Prajñākaragupta, p. 455, explains the difficulty in III.509. The second awareness would have to grasp the first as awareness of this very object. The object would appear twice. Arthābhāsavedanam could also mean “awareness of the appearance of the object.” Sāṅkṛtyāyana’s edition with Manorathanandin, p. 271, includes this as stanza 511. An editorial note, damaged in the electronic text, appears to say that Manorathanandin leaves it unexplained. On its absence from the Tibetan text of the verses and its attribution see \Go{refKe}{Kellner (2010)}, p. 164 n. 11, citing \Go{refTosakiBook}{Tosaki, vol. II}, p. 192. Compare III.P1.}
\Note{3-510}{III.510}{Manorathanandin distinguishes a single form grasped and a single awareness that grasps it. Prajñākaragupta offers another reading of “one.” The form of blue is one with the awareness, and the awareness one with the form of blue. The Tibetan allows “or” where the Sanskrit has “and.”}
\Note{3-511}{III.511}{We read ca, “and,” with the verses printed with both commentators. \Go{refLo18}{Lo (2018}, pp. 103–104 nn. 233–234) compares Dignāga’s Pramāṇasamuccaya I.12 and reports that Sāṅkṛtyāyana found hi, “for,” in another manuscript (1938 verse edition, p. 94 n. 7). If every cognition needs a further one to make us aware of it, what keeps the chain going? And if each cognition produces the next, how could we ever turn to another object?}
\Note{3-513}{III.513}{The Tibetan has “those cognitions.” The Sanskrit dhiyam, “the cognition,” and the words describing it are all singular. Compare \Go{refLo18}{Lo (2018}, p. 127 and n. 302), who takes “something else” to be an external object.}
\Note{3-514}{III.514}{All four Sanskrit verse texts have bahiraṅge, “in the case of an outer factor.” We conjecture the nominative bahiraṅgaḥ on the evidence of the Tibetan and Manorathanandin’s explanation. He makes the outer factor the possible hindrance. In this account a cognition needs no help to produce its own knower. An external object needs the eye, attention, and so on. Sāṅkṛtyāyana’s note to Prajñākaragupta’s text, p. 456 n. 1, reports the stanza absent from the source he calls B.}
\Note{3-515}{III.515}{The verses printed with both commentators have participial forms where Ono reads vibandhum, “to hinder.” Manorathanandin explains the phrase with an infinitive, “cannot obstruct.” Compare IV.215, where prabhuḥ goes with kartum, “to do.”}
\Note{3-516}{III.516}{With the Tibetan and the verse printed with Manorathanandin we keep both negatives. Some object is always present. Ono and the verse printed with Prajñākaragupta would deny that an object is ever present. Manorathanandin identifies the root of memory as having experienced that cognition in the first place. His text has “torn up by the roots” where ours repeats the idea of destruction.}
\Note{3-517}{III.517}{The proposal in III.514–517 is that an object close at hand might divert the mind. As Manorathanandin on III.517 observes, a past object cannot be there to do that.}
\Note{3-519}{III.519}{The Tibetan adds “there would be no shift to an object.” Prajñākaragupta’s explanation has a closely corresponding phrase, nārthāntarasañcāraḥ, between the first two quarters. We leave it out of the Sanskrit verse. Manorathanandin takes agati here to mean that we don’t observe the cognition arise.}
\Note{3-520}{III.520}{Manorathanandin expands ālaya, “storehouse,” to ālayavijñāna, the consciousness from which several kinds of cognition can arise together. Compare \Go{refYi}{Yiannopoulos}, p. 130 n. 102 and p. 275 n. 105, on the term, and p. 361 n. 141 on turning to a new object.}
\Note{3-521}{III.521}{Both Sanskrit commentators take mano ’ntaram, “a new state of mind,” as the subject of “depend.” The Tibetan could make it the object. Manorathanandin understands an even balance to mean that the mind is free of absorption elsewhere.}
\Note{3-522}{III.522}{Manorathanandin on III.522 describes a view on which the mind is a single permanent thing the size of an atom. He gives the example of watching a dancer when several senses are at work.}
\Note{3-523}{III.523}{The same expression can refer to going elsewhere or to coming to know something else. Manorathanandin on III.523 asks what would move the mind to another sense faculty if nothing drew it there. He gives cognitions of pleasure and the like as examples in the second line.}
\Note{3-524}{III.524}{The four Sanskrit verse texts read ekaḥ syāt. This could put “one” with the lamp, “Would one lamp be seen by many?” We follow ekasmāt, “from one thing,” reported in Sāṅkṛtyāyana’s note to Prajñākaragupta’s text, p. 458 n. 1. The Tibetan and Manorathanandin’s explanation support it. If an unchanging mind lacks the power to produce a cognition now, how could it acquire that power later?}
\Note{3-525}{III.525}{Manorathanandin on III.525 takes “person” here to be the self. The concession returns us to III.519. If a cognition depends on the trace left by a preceding cognition, the dependence in question has been granted.}
\Note{3-526}{III.526}{Both Sanskrit commentators introduce a suggestion here. Could the earlier cognition produce the later one without itself being grasped by it? Manorathanandin considers the case of light. Some part of a light might be too small, too close, or hidden from view even as the light produces a cognition. He answers that a cognition has no such parts.}
\Note{3-527}{III.527}{Prajñākaragupta on III.527 expressly rejects the first suggestion before giving the second line. Manorathanandin instead takes both lines as Dharmakīrti’s answer, beginning “A cognition that produces another couldn’t lose its capacity to be grasped.”}
\Note{3-528}{III.528}{The qualification “directly” matters. Manorathanandin observes that if indirect help sufficed, we would grasp the causes of the visible form as well. In Sāṅkṛtyāyana’s edition of Prajñākaragupta, p. 459, the second half of III.528 and the first of III.529 together bear the label antaraśloka, “intervening stanza.” A similar label follows III.532 on p. 460. Both passages are also in the Tibetan and in the text with Manorathanandin.}
\Note{3-529}{III.529}{The theory under examination makes one cognition the object of the next. With Ono and the verse printed with Prajñākaragupta we read tattve, “as such,” where other texts have sattve, “in existence.” In the second line the Digital Sanskrit Buddhist Canon Input Project text, II.531, has grāhyupādāna, which we divide as grāhi-upādāna, “material cause of the grasper.” The Tibetan and Manorathanandin’s explanation support this. Ono and the verse with Prajñākaragupta have grāhyopādāna, which would point to what is grasped. The ending of saṃvittī marks a pair.}
\Note{3-530}{III.530}{The Digital Sanskrit Buddhist Canon Input Project text (its II.532) lacks the initial a of aviśuddha, “impure.” That would reverse the sense and leave the line a syllable short. Both Sanskrit commentaries and the Tibetan support the negative. Jñānaśrīmitra in his Yoginirṇayaprakaraṇa (p. 331) and Ratnakīrti in his Sarvajñasiddhi (p. 22) quote grāhyagrāhakacintā, “inquiry into the grasped and the grasper.” We keep grāhyalakṣaṇacintā, “inquiry into what marks something as grasped,” with the Sanskrit verse texts and the Tibetan. This resumes the wording of III.526–529. Manorathanandin gives examples of what lies outside this inquiry, including a yogin’s knowledge of things too fine or too well hidden for ordinary observers and of another person’s mind.}
\Note{3-531}{III.531}{With the verse printed with Manorathanandin we separate rūpādi from buddheḥ and take “visible form and the like” with the first clause. Read together, the words would give “What has arisen since in a cognition of visible form or the like that wasn’t there before?” On the Tibetan rendering of agrāhyatāṃ vrajet, “might cease to be grasped,” see \Go{refKe}{Kellner (2010)}, pp. 200–201 n. 111, comparing III.434.}
\Note{3-532}{III.532}{Manorathanandin supplies “by another.” We read “being grasped” with the Sanskrit texts where the Tibetan suggests “grasping.” On the theory under examination, if each cognition had to grasp the preceding one, the chain in III.512 could never break.}
\Note{3-533}{III.533}{Manorathanandin on III.533 explains the suggestion at issue. A cognition might lose one capacity and keep another if capacities were things distinct from the cognition itself.}
\Note{3-534}{III.534}{We read sarva, “every,” as do the passages quoted in Vācaspati Miśra’s Nyāyavārttikatātparyaṭīkā (p. 112) and Śāntarakṣita’s Vādanyāyaṭīkā (p. 39). The text with Prajñākaragupta and the Tibetan say “an effect.” Manorathanandin explains how one factor belongs to two sets. A visible form can be the material cause of the next moment of visible form and a contributing cause of a visual cognition. Compare \Go{refYi}{Yiannopoulos}, p. 254 n. 55, on III.533–534.}
\Note{3-535}{III.535}{Ono’s transcription and the verse printed with Prajñākaragupta put the reason before the consequence. The Digital Sanskrit Buddhist Canon Input Project text reverses the order. Manorathanandin too explains the consequence first. He explicitly speaks of “one mind,” here a single act of cognition, where the Tibetan has “one object.”}
\Note{3-536}{III.536}{Prajñākaragupta’s text reads neṣṭam, “is not admitted,” where the other Sanskrit texts read nityam, “always.” The Tibetan supports “always.” Sāṅkṛtyāyana’s notes there (p. 462 nn. 1–2) record the different order of the lines discussed at III.535 and the alternative taddhiyoḥ for tadvidoḥ. Both refer here to cognition of the sound. As Prajñākaragupta explains, first a sound appears in its own right. It appears again when the next cognition grasps the cognition of that sound.}
\Note{3-537}{III.537}{With the text printed with Prajñākaragupta we read parānubhūtivat, “like someone else’s experience.” The text with Manorathanandin has parānubhūtavat, “like what someone else has experienced.” Both explanations support the negative in sarvānanubhūtiḥ, “no experience at all.” For Manorathanandin the last cognition is the one that experiences the cognition of the object. Prajñākaragupta traces the consequence back through the series. If the last cognition goes unexperienced, so does the one before it, and so on back to the first.}
\Note{3-538}{III.538}{The question rests on kuto, “on what grounds?” Both Sanskrit commentary editions have this reading, which Manorathanandin repeats in his explanation. The Tibetan also asks a question. Ono has kṛto.}
\Note{3-539}{III.539}{Manorathanandin distinguishes the eye, which helps cause a visible thing to appear, from the cognition in which it appears. We needn’t see the eye in order to see the thing. Can we say the same about the cognition? The text with Prajñākaragupta has vyaktim, “manifestation,” where the other texts read vyaktam, “a manifest thing.” The reading Sāṅkṛtyāyana reports for B (p. 463 n. 1) also points to the latter form. Manorathanandin supplies “thing” explicitly. For the second half compare \Go{refLo18}{Lo (2018}, p. 48 n. 133).}

\bookmark[dest=notes4,level=1]{IV   Inference for others}%
\PageHead{notes4}{Notes on chapter IV}{Inference for others}
\renewcommand{\RightName}{Notes\quad Inference for others}
\Note{4-1}{IV.1}{The Master is Dignāga. Compare \Go{refIw}{Iwata (2002}, p. 225 nn. 1–2) on the definition of inference for others. Manorathanandin takes “seen” to refer to the sign on which the inference rests and attributes the opening view to the Sāṃkhyas. The issue is whether the opponent’s acceptance alone suffices. For an English translation of IV.1–148 see \Go{refTi00}{Tillemans (2000)}, vol. 1. \Go{refER}{Eltschinger and Ratié (2013)} quote his translations at IV.29cd, IV.32 and IV.33. \Go{refV21}{Watanabe (2021)} cites his Sanskrit readings at IV.93–94.}
\Note{4-2}{IV.2}{Manorathanandin takes “words” here to be those of scripture. If the mere statement were enough, stating a reason and an example would serve no purpose.}
\Note{4-3}{IV.3}{In Manorathanandin’s example the Sāṃkhya borrows a premise from Buddhist scripture to refute the claim, taught in that very scripture, that pleasure and the like are forms of consciousness.}
\Note{4-6}{IV.6}{The text with Prajñākaragupta plays on the verb “accept” twice, as does the Tibetan. The verse printed with Manorathanandin has parasyāpi ca, “for the other person too,” in place of grāhikāsyāpi, “leading the other person to accept it too.”}
\Note{4-7}{IV.7}{What if only a yogin can see the truth of the claim? Manorathanandin takes the two stages here to be undertaking the practice and gaining that perception. The Tibetan speaks of understanding and a faculty.}
\Note{4-8}{IV.8}{The same pair of words also denotes what is to be proved and what proves it. Here Manorathanandin has the practice and its result in view.}
\Note{4-9}{IV.9}{Read vastvasamāśrayāt with the Tibetan and most of the Sanskrit texts. The verse printed with Prajñākaragupta has vastu samāśrayāt, which would make wishes depend on the facts. His own explanation makes the distinction between good and bad reasons independent of our wishes.}
\Note{4-10}{IV.10}{Manorathanandin contrasts real smoke with imagined smoke. We read vastvasaṃśliṣṭā, “unconnected with a real thing,” with his verse text and the Tibetan. The verse with Prajñākaragupta has the positive vastusaṃśliṣṭā. Its edition also records the negative, which fits his explanation about the lack of a real sign. In the comparison asadgatyā, “like arriving at something unreal,” is an editorial reconstruction. Most Sanskrit verse texts have asaṃgatyā. Prajñākaragupta’s edition has saṅgatyā preceded by an elision mark in parentheses. Manorathanandin gives the sense adopted here but quotes the form asadgatyā in reporting a different interpretation, “like faulty cognition.” The Tibetan can also suggest “like no understanding at all.”}
\Note{4-12}{IV.12}{Manorathanandin gives an example. If one universal were present in many individuals in different places, it would have to be many. Refusing that consequence costs the opponent the claim about its presence in many. The verse printed with Manorathanandin has ekāpāye, “if one fails,” in place of ekābhāve, “if one is absent.” The text with Prajñākaragupta has prasaṅge, “in an argument from a consequence,” for prasaṅgo, “a consequence.” Both explanations work back from the conclusion to the reason.}
\Note{4-13}{IV.13}{The word artha occurs four times. It gives the Master’s term for a thing, marks the purpose of mentioning it, then names both the thing we reason from and the thing we establish.}
\Note{4-14}{IV.14}{We take anyathābhāvāt as anyathā bhāvāt, “since things may be otherwise.” Read tatkṛtā, “made by them,” with both commentators’ verse texts. Ono has kalpitā, “imagined,” also reported in the edition of Prajñākaragupta and supported by the Tibetan.}
\Note{4-19}{IV.19}{Even the claim that sound is permanent could prompt someone to give a proof that sound is impermanent. This is Manorathanandin’s example of accepting the opposite.}
\Note{4-20}{IV.20}{The reason belongs to the subject, occurs in similar cases and is absent from dissimilar cases. Manorathanandin takes the reminder to concern the sign’s power to prove. He separates tadvacasi and eva, “in the statement of those alone.” The Tibetan also makes the restriction explicit.}
\Note{4-21}{IV.21}{In the verse with Prajñākaragupta the objector says that identifying the subject matter alone gives the statement its force. His explanation adds that its power is thereby established. Manorathanandin takes siddhau to specify what it helps establish, namely the point to be proved.}
\Note{4-22}{IV.22}{The pervasion here is the rule that everything made is impermanent. The example puts the rule second. We read vyāptipūrve, “with the pervasion first,” with Ono and the Tibetan. At the end of the line we read the plural īdṛśāḥ, “of that kind,” with the verse printed with Manorathanandin, his explanation and the Tibetan. Ono and the verse printed with Prajñākaragupta have the singular. The verse with Manorathanandin begins uktam atra, “We have answered this here.” Prajñākaragupta uses those words in his explanation and goes on to discuss putting the rule first.}
\Note{4-23}{IV.23}{The fault here lies in what the speaker leaves unsaid. Compare \Go{refWa97}{Watanabe (2020)}, pp. 156–158, on Dignāga and p. 162 n. 16 for a close parallel in Dharmakīrti’s Pramāṇaviniścaya III.}
\Note{4-24}{IV.24}{An unestablished reason might itself need proof. As Manorathanandin explains, it is still offered as a reason. Ono’s hetvābhāsaprasaṅgataḥ would let the definition extend to an apparent reason. The long vowel in hetvābhāsāprasaṅgataḥ preserves the negative, supported by the other Sanskrit texts and the Tibetan.}
\Note{4-25}{IV.25}{The word for “what is to be proved” can also mean “what is to be made.” Manorathanandin gives the example “He makes a pot.”}
\Note{4-26}{IV.26}{The verse with Prajñākaragupta and the Tibetan both mark a supposition with “if.” In the text printed with Manorathanandin, “and” takes its place. His explanation still introduces an objection.}
\Note{4-27}{IV.27}{Manorathanandin reports the proposal that stating the thesis is proof because it has a counterfeit. Perception too has a counterfeit. Adding “being a statement” still leaves refutations, which also have counterfeits. The Tibetan has “the other” where the Sanskrit speaks of an answer. Manorathanandin describes an objection and its reply and uses “explained” where the verse here reads “indicated.”}
\Note{4-28}{IV.28}{Ono’s electronic text includes iṣṭa, “intended.” The verse printed with each Sanskrit commentary instead has nipāteṣu, leaving the third of the four marks unexpressed. Prajñākaragupta’s explanation lists it, and the Tibetan includes it after “oneself.” See \Go{refOn86}{Ono (1986}, pp. 849 and 847 n. 8) on IV.28cd–29ab and \Go{refTi94}{Tillemans (1994}, p. 299 n. 12) on IV.28–29. Both read nipāteṣṭa here. Tillemans credits \Go{refFrw57}{Frauwallner} for the correction.}
\Note{4-29}{IV.29}{In the fourth mark we read abhyupagama, “acceptance,” as does \Go{refOn86}{Ono (1986}, p. 849). \Go{refTi94}{Tillemans (1994}, p. 299 n. 12) has abhyupagata, “accepted.” In Manorathanandin’s example the Sāṃkhya argues that the eyes and the other senses serve another because they are composite, like beds and seats. What he wants to establish is that they serve a self. On the second half compare \Go{refTi00}{Tillemans (2000)}, p. 48, quoted by \Go{refER}{Eltschinger and Ratié (2013)}, p. 155 n. 126.}
\Note{4-30}{IV.30}{Must someone who accepts a treatise defend every claim it makes? That, says Manorathanandin, is the doubt. His verse text has svayaṃśrutena, “by the word ‘oneself.’” Here svayaṃśruteḥ makes the removal of doubt the function of that word.}
\Note{4-31}{IV.31}{In the example at IV.29 the context is a dispute about the existence of a self.}
\Note{4-32}{IV.32}{Manorathanandin attributes the objection to Vasubandhu. If “another” means a composite user of a bed or seat, the example works against the intended conclusion. We take yathoditaḥ with “fault.” The verse with Manorathanandin has yathoditam, introducing the quotation directly. Compare \Go{refTi00}{Tillemans (2000)}, p. 55, quoted by \Go{refER}{Eltschinger and Ratié (2013)}, pp. 158–160 nn. 135–136, 141. “Where there is co-presence” follows Manorathanandin’s more specific reading of tatra, “there.”}
\Note{4-33}{IV.33}{Both Sanskrit commentary editions divide vivāde na, “in the dispute … not.” We read vivādena, “on account of the dispute.” The Tibetan treats the proof as given, and Prajñākaragupta asks what happens if the disputed point itself is left unproved. Compare \Go{refTi00}{Tillemans (2000)}, p. 57, quoted by \Go{refER}{Eltschinger and Ratié (2013)}, p. 164 n. 152.}
\Note{4-34}{IV.34}{In the argument Prajñākaragupta attributes to the Cārvākas the pot’s second is either the pot or a person understood as a body displaying consciousness. The example is a wall. Being paired with a pot would work for the wall, but the pot cannot count as its own second.}
\Note{4-35}{IV.35}{Read vācyaśūnyam, “empty of anything to refer to,” with the Tibetan and Manorathanandin’s explanation. The verse with Prajñākaragupta separates vācyaṃ śūnyam, “an empty thing to express.” At the end we follow its jāḍyacintitam, “thought up in dullness.” The same edition reports valgitaṃ, suggesting a boast or outburst. The verse with Manorathanandin speaks of a display of dullness, and the Tibetan suggests confusion.}
\Note{4-38}{IV.38}{Prajñākaragupta contrasts “Only sound is impermanent” with “Sound too is impermanent.” The Sanskrit with the two commentaries has “when lack of connection is to be ruled out.” Ono’s text instead mentions a connection “with another,” as the Tibetan does. Both readings allow the property in another subject. Compare IV.190–194.}
\Note{4-40}{IV.40}{Neither “sound’s impermanence” nor “impermanent sound” is a further property we set out to prove of sound. The property is impermanence. The verses printed with both commentaries have a dual, pratyākhyātau, which would make the two qualified terms the objects of the refutation. We read the singular pratyākhyātaḥ with the Digital Sanskrit Buddhist Canon text. Both commentators explain that the person who rejects those terms is himself answered.}
\Note{4-41}{IV.41}{Manorathanandin takes the combination to be the thesis overturned by a contradictory reason. Prajñākaragupta explains that disproving the property in the subject suffices to overturn the two together.}
\Note{4-42}{IV.42}{Compare the question about “oneself” at IV.30.}
\Note{4-44}{IV.44}{The other claim is that sound is a quality of space. According to Manorathanandin, the proposed reason, being made, would undermine both claims. Neither is what the debater set out to establish. The Tibetan here reads dri za’i, “of a gandharva.” Reading dri sa’i would give smell and earth. Both the Sanskrit and Manorathanandin’s explanation speak of smell as a quality of earth.}
\Note{4-46}{IV.46}{The word for a lord, īśvara, can also mean God. The joke turns on claiming power over someone else’s intentions.}
\Note{4-47}{IV.47}{We divide vadann akāryaliṅgām, taking the negative with kārya, “effect.” For the second question Manorathanandin returns to sound. It can be impermanent without being a quality of space.}
\Note{4-48}{IV.48}{See IV.2. The issue is when we can appeal to a treatise in testing a claim. Manorathanandin takes the inference here to rest on the force of things themselves. Compare \Go{refTi94}{Tillemans (1994}, p. 303 n. 17).}
\Note{4-49}{IV.49}{The similar words upāya and abhyupāya here mean the means of deciding and the acceptance that follows. Prajñākaragupta identifies the means as examination itself.}
\Note{4-50}{IV.50}{The first two domains cover what we can perceive and what we can infer. On IV.50–51 Manorathanandin distinguishes a third, matters beyond the reach of either test, such as heaven.}
\Note{4-51}{IV.51}{Manorathanandin and Prajñākaragupta take “that” to mean the treatise itself. Read nyāyyaḥ, “reasonable,” with their verse texts and the Tibetan. Ono has nyāyaḥ, “a rule.” The apparatus to the quotation in Prabhācandra’s Nyāyakumudacandra (p. 685) also records this variant.}
\Note{4-52}{IV.52}{The verse with Prajñākaragupta reads “refuting something connected with it.” That edition also reports nāntarīyaka, the reading in the text with Manorathanandin. This and the Tibetan specify something the property cannot occur without. In Manorathanandin’s example, to undermine the absence of a self would undermine momentariness too.}
\Note{4-53}{IV.53}{The Sanskrit repeats grāhya for accepting a treatise and grasping from smoke that there is fire. The next verse turns the idea of grasping against the doctrines themselves.}
\Note{4-54}{IV.54}{The Tibetan has ring por, “for a long time,” where the Sanskrit has riktasya, “empty.” A school’s doctrine, says Manorathanandin, is hardly something you’re born with like ears or a nose. Once it takes hold, it is hard to shake off.}
\Note{4-57}{IV.57}{The Tibetan text has dung, “conch,” where the Sanskrit has dhūma, “smoke.” Manorathanandin illustrates the inference to fire with the case of a kitchen.}
\Note{4-58}{IV.58}{Manorathanandin pairs a śiṃśapā with being a tree and smoke with the fire that causes it.}
\Note{4-60}{IV.60}{The verse with Manorathanandin calls the reason itself a refuter. The version with Prajñākaragupta asks what follows if the reason conflicts with the treatise. In either case it has that force whether the debater mentions it or keeps silent.}
\Note{4-61}{IV.61}{We divide akurvann ayuktam, “doing nothing unreasonable.” The Tibetan places one negative on what would be improper and one on doing it.}
\Note{4-62}{IV.62}{The Tibetan lacks the first negative in this verse. The Sanskrit and Manorathanandin’s explanation contrast failure to prove the intended point with success in proving it.}
\Note{4-64}{IV.64}{The verse printed with Manorathanandin reads succhannā, “completely hidden.” We read utsannā, “done away with,” as in the verse with Prajñākaragupta and the Tibetan.}
\Note{4-65}{IV.65}{The rival arguments make sound impermanent because it is produced and permanent because it is audible. But impermanence is compatible with not being a quality of space. See Manorathanandin here and compare IV.117. Prajñākaragupta, p. 509, distinguishes arguments resting equally on accepted teachings from inference grounded in things. On Dignāga’s example see \Go{refMo14}{Moriyama, “A Comparison”} (2014), pp. 122–127, especially p. 127 n. 8, and \Go{refIw}{Iwata (2002)}, pp. 246–250. We divide viruddhaikāntike nātra, taking the locative followed by na with the Tibetan and Manorathanandin. Reading an instrumental ending in -ena instead would lose the denial of conflict.}
\Note{4-66}{IV.66}{For sarvabādhanam, “a refutation of everything,” Ono has sarvabādhakam, “what refutes everything.” Both make the consequence universal.}
\Note{4-67}{IV.67}{With tatraiva, “about that very subject,” we follow the text with Prajñākaragupta. The verse with Manorathanandin has tasyaiva, “of that very property.” The Tibetan can also be taken to reverse the argument, with a connection as the ground for refutation.}
\Note{4-68}{IV.68}{We take sādhye separately with Manorathanandin. It names what cannot hold if the condition fails. The other reason could be one that refutes the claim about smell in IV.44.}
\Note{4-69}{IV.69}{The long ā where two words meet stands for the end of pratijñā, “thesis,” and the negative a of asiddha, “unestablished.” The Tibetan and both Sanskrit explanations apply the negative to the example and the reason. Compare \Go{refTi94}{Tillemans (1994}, pp. 301–304, especially p. 301 nn. 14–15). Prajñākaragupta ascribes the view to a commentator on Dignāga’s work. Tillemans suggests Īśvarasena.}
\Note{4-72}{IV.72}{The proposed reading would give the debater a choice of treatises. On the reading in IV.42 it is the property to be proved that the debater chooses. Devendrabuddhi and Vibhūticandra explain that at the time of debate one might adopt a different treatise from the one accepted earlier. See \Go{refTi94}{Tillemans (1994}, p. 302 n. 16).}
\Note{4-73}{IV.73}{Manorathanandin takes the word in question to be “oneself.”}
\Note{4-74}{IV.74}{The verse with Manorathanandin asks about adopting something different, perhaps in just one respect. Here kathaṃcit asks about adopting another doctrine for one reason or another. Both deny that the original choice binds the speaker for good. The verse with Prajñākaragupta has an additional negative in place of sa, “he,” but its edition also reports sa.}
\Note{4-75}{IV.75}{The Tibetan says that the word was included to remove misconceptions. Manorathanandin gives both the occasion, seeing disagreement, and the purpose, clearing it away.}
\Note{4-76}{IV.76}{For Manorathanandin this means taking sound as the subject without first treating it as a quality of space. For IV.76–77 see \Go{refTi94}{Tillemans (1994}, p. 304 n. 19). The other speaker remains unnamed.}
\Note{4-80}{IV.80}{According to Manorathanandin, treating the particular subject itself as what we infer would conflict with the restriction to the general.}
\Note{4-81}{IV.81}{If the subject itself still needs proof, one cannot establish a reason in it. And the particular subject cannot occur again in an example to show co-presence. The verse printed with Manorathanandin ends in a denial, “nor is it a fault even of those two.” We follow nanu in the text with Prajñākaragupta and the question in the Tibetan. Manorathanandin opens his explanation of IV.82 with that very question about the reason and the example.}
\Note{4-82}{IV.82}{For IV.82–83 as quoted in Prajñākaragupta’s commentary on IV.150, see \Go{refY22}{Yokoyama (2022}, pp. 259 and 262, verses 269–270) and his \Go{refYd23}{dissertation (2023}, pp. 273 and 297).}
\Note{4-83}{IV.83}{Ono and the verse printed with Prajñākaragupta here have liṅginaḥ, suggesting something marked by the thesis alone. We read saṅginaḥ, “attached to it,” with the Tibetan and Manorathanandin’s explanation. Prajñākaragupta’s text has saṅginaḥ when it repeats the verse after IV.150. See \Go{refY22}{Yokoyama (2022}, p. 262 n. 32) and \Go{refInami20}{Inami (2020}, p. 212 n. 46) on the reference back to IV.82–83. Compare IV.149–150.}
\Note{4-85}{IV.85}{“Intended” includes a point the debater has left unstated when the discussion makes his intention clear. With Manorathanandin and the Tibetan we attach “not refuted” to the first group. Prajñākaragupta also considers a second reading on which it limits the reach of “intended,” preventing that word from admitting a refuted claim.}
\Note{4-86}{IV.86}{Manorathanandin contrasts Dignāga’s definition in the Compendium of the Means of Knowledge with the shorter one in his Nyāyamukha. The latter speaks of what one wishes to prove and what no contrary fact has refuted.}
\Note{4-87}{IV.87}{Manorathanandin illustrates the effect of a gerundive with “Devadatta, once arrived, is to be seen.” His arrival may still lie in the future.}
\Note{4-88}{IV.88}{Here “intended” translates iṣṭa and “wished for” translates īpsita. We follow Manorathanandin on the force of the two endings. We take tena, “for that reason,” with the first clause. He takes it with the second, supplying “because there is no connection with a gerundive.” In the Nyāyamukha the ending of īpsita thus marks a present wish. One may want to prove a reason later. We read tayā, “by that ending,” with both commentators’ verse texts. Ono has tathā, “in that way.” Prajñākaragupta also discusses an inverted construction in which anaṅga, literally “not a member,” applies to the ending in īpsita and marks its principal role.}
\Note{4-89}{IV.89}{The argument returns to the proposal at IV.72. Where we read tadabhīṣṭasya, “of what he intends,” the verse with Manorathanandin reads tadvādīṣṭasya, naming the debater explicitly.}
\Note{4-90}{IV.90}{In Manorathanandin’s example the debater means to prove only that sound is impermanent. Someone who refutes this in conjunction with the view that sound is a quality of space has yet to refute its impermanence.}
\Note{4-91}{IV.91}{The two means of knowledge are perception and inference. For Prajñākaragupta the question need only be open to doubt. A doubt need not actually have arisen. For a Japanese translation see \Go{refV21}{Watanabe (2021}, p. 278 n. 1) and for IV.92–94 his pp. 278–280.}
\Note{4-92}{IV.92}{Manorathanandin counts perception and three uses of inference. The two singled out here add refutation by accepted statements and by common usage to refutation by ordinary inference. Prajñākaragupta (p. 524) says the words of a trusted speaker resemble an effect as a sign, and common usage resembles a thing’s nature. See \Go{refV21}{Watanabe (2021}, p. 279 n. 5) and IV.105, IV.118–119.}
\Note{4-93}{IV.93}{We read ātmā paro vā, “oneself or another,” with the Tibetan and a manuscript of Prajñākaragupta’s commentary as reported by \Go{refV21}{Watanabe (2021}, pp. 286–287 nn. 6–9). Compare Dharmakīrti’s own Pramāṇaviniścaya III, p. 30, lines 1–2 and 4, quoted there. The text with Manorathanandin has the difficult compound ātmāparodhābhimataḥ. The printed verse with Prajñākaragupta has ātmāparodhābhimate. Prajñākaragupta explains that we accept someone as trustworthy for want of an alternative. We read caikam, “as one,” with the verse printed with Manorathanandin and the Tibetan. Watanabe also adopts this reading, correcting caivam, “and so,” in the manuscript and printed text of Prajñākaragupta. Watanabe cites \Go{refTi00}{Tillemans (2000}, p. 129) for the opening words and caikam. The manuscript has samatvataḥ, “because they are alike,” the print samantataḥ, “in every respect,” with samatvataḥ as a variant (p. 524 n. 2).}
\Note{4-94}{IV.94}{Manorathanandin asks what authority our words would have. Prajñākaragupta asks how someone who disowns all authority could even make an assertion. \Go{refV21}{Watanabe (2021}, pp. 280 and 287 n. 15) reads śāstrasiddhe, “established by a treatise,” as in the verse printed with Manorathanandin. He cites \Go{refTi00}{Tillemans (2000}, p. 131) for this reading and points to śāstraprasiddhe, “established by a treatise,” in Prajñākaragupta’s explanation. We keep śāstradṛṣṭe, “seen in a treatise,” as at IV.69. Watanabe reports it in both the manuscript and the printed text of Prajñākaragupta.}
\Note{4-96}{IV.96}{The example is the assertion “There are no means of knowing things.” As Manorathanandin explains, making that assertion to teach someone presupposes that one’s words can give knowledge.}
\Note{4-97}{IV.97}{We separate pretya, “after death,” and mark the negative in dharmo ’sukhapradaḥ. Both Sanskrit commentaries explain the denial and the Tibetan makes it explicit. For Manorathanandin the difference lies in the subject. Scripture itself establishes merit and its fruit in another life. Means of knowledge are known independently of scripture.}
\Note{4-98}{IV.98}{The Sanskrit śāstriṇaḥ specifies a speaker who accepts the treatise. In Manorathanandin’s example a Mīmāṃsā debater argues that sound is impermanent because it is produced. Sound is known through perception. The school’s teaching that sound is permanent cannot by itself decide the issue. Both commentators explain the equality as equality of force.}
\Note{4-99}{IV.99}{Manorathanandin illustrates the impasse with “My mother is barren.” Taken on their own, the two expressions block each other.}
\Note{4-100}{IV.100}{Manorathanandin applies “on an equal footing” to the thesis that would do the refuting. In the verse with Prajñākaragupta the accusative tulyakakṣyām qualifies the thesis it would refute. The Tibetan likewise places the two theses on equal terms, describing the second as equal in force.}
\Note{4-101}{IV.101}{Compare IV.48. The edition of Manorathanandin prints IV.101 but adds “absent from the commentary.” The text with Prajñākaragupta labels IV.99–101 “intervening verses.” The Tibetan includes IV.101. We retain it here.}
\Note{4-102}{IV.102}{On IV.102 Manorathanandin distinguishes inference in general from a treatise, whose power to refute a claim extends only to a subject established on its own authority. Prajñākaragupta stresses the difference between refuting a claim and standing in its way.}
\Note{4-103}{IV.103}{Manorathanandin and Prajñākaragupta give the example “Everything said is false.” Here the very act of making the assertion gets in the way of what it asserts. In a conflict with a treatise, an earlier commitment stands in the way of a later claim.}
\Note{4-104}{IV.104}{Prajñākaragupta and the Tibetan mark the objection after the first mention of refutation. On Manorathanandin’s reading the final question can press the objection too. How could a treatise refute anything if the debater did not accept its authority?}
\Note{4-105}{IV.105}{We read svavāgvirodhe, “if it is admitted that this contradicts one’s own words,” with both commentators’ explanations and the Tibetan. The nominative svavāgvirodhaḥ in the verse with Prajñākaragupta leaves the condition implicit. Manorathanandin hears mockery in the second sentence.}
\Note{4-106}{IV.106}{The matters out of sight here include merit and demerit. Manorathanandin contrasts them with what perception or inference can establish independently. Compare IV.50–51.}
\Note{4-107}{IV.107}{How could bathing remove demerit if it does nothing to remove desire, its cause? This is Manorathanandin’s question. The Tibetan has “demerit” in the first claim but lacks the negative in the second. Both Sanskrit traditions have adharma, “demerit,” twice. The text with Prajñākaragupta speaks of cleansing it away, the one with Manorathanandin of destroying it.}
\Note{4-108}{IV.108}{Manorathanandin matches the two tests with the two objects in order. The Sanskrit also allows both tests to apply together to what is seen and what is unseen.}
\Note{4-109}{IV.109}{The question here is whether a thing can bear a name, even one no one has yet given it. Compare \Go{refInami20}{Inami (2020)}, pp. 187–193, especially p. 188 n. 9. The text with Manorathanandin has abhidheyasya, leaving the line a syllable short. His explanation gives abhidheyatvasya, “of being expressible,” as does the verse with Prajñākaragupta.}
\Note{4-110}{IV.110}{For Manorathanandin the property is fitness to bear a name. Similarly, when perception refutes a claim, what conflicts with the claim is the fact perception makes known. The verse with Prajñākaragupta has prasiddhi, “general acceptance,” where we read prasiddha, “generally accepted.” We read mitāḥ, “made known,” with both commentators. Ono has pratyakṣādim iti, quoting “perception and the rest.” Compare \Go{refInami20}{Inami (2020)}, p. 186 n. 6 and p. 188 n. 9.}
\Note{4-111}{IV.111}{For “whether or not a convention has yet been fixed” see Manorathanandin and compare \Go{refInami20}{Inami (2020)}, p. 188 n. 10. The latter prints icchānurodhād, “in accordance with choice,” with Manorathanandin. We follow icchāvartitvād in the verse with Prajñākaragupta. Both readings leave the choice to the speaker.}
\Note{4-112}{IV.112}{The words for “future” and “past” qualify the fitness. Manorathanandin relates the times to conventions yet to be made or already made. Prajñākaragupta relates them to the object itself, p. 531, verse 180 after IV.113. Compare \Go{refInami20}{Inami (2020)}, p. 188 n. 11.}
\Note{4-113}{IV.113}{Manorathanandin compares calling someone a cook. The name can apply by virtue of the person’s ability, even when no cooking is going on. He takes asyām, “to this,” to refer to fitness. The Tibetan can suggest a link to the thing. Compare \Go{refInami20}{Inami (2020)}, pp. 188–189, especially p. 189 n. 12.}
\Note{4-114}{IV.114}{Manorathanandin gives the argument “The hare-marked one can’t be called ‘moon,’ because it exists.” The hare-marked one is the moon. If anything can bear that name, there is no similar case of a thing that cannot. In this sense the reason is “unshared.” See \Go{refInami20}{Inami (2020)}, pp. 189–191, especially p. 190 n. 14, on whether the reason would then support the opposite claim. The Tibetan reads “would not be shared.” Both Sanskrit commentators support the two negatives in asādhāraṇatā na syāt, “would not be unshared.”}
\Note{4-115}{IV.115}{Existence extends to every thing. If even that reason lacks a similar case, a narrower reason fares no better. See Prajñākaragupta, p. 535. We combine ity apy udāhāro from the Digital Sanskrit Buddhist Canon text with evaṃphalo, “with this result,” from Ono, also supported by the Tibetan and Manorathanandin’s explanation. Both Sanskrit commentary editions print kuto, giving a question. \Go{refInami20}{Inami (2020)}, pp. 190–191 n. 15, has ity asyodāhāro and evaṃphalo.}
\Note{4-116}{IV.116}{We read nāsiddhiḥ as na asiddhiḥ, “no failure to be established,” with the Tibetan. Manorathanandin specifies eligibility for a name in any object. Compare \Go{refInami13}{Inami (2014), part 13}, p. 93, on IV.116a–c. He too stresses the freedom to designate any object. His Japanese has a single negative in the last clause and adds “in the object,” possibly referring to what is established in the thing independently of convention. At the end we follow śābdaprasiddha in the verse with Prajñākaragupta. Manorathanandin has the corresponding noun, “general acceptance through words.”}
\Note{4-117}{IV.117}{Compare IV.65. We read prasādhyeṣu, “in matters to be proved,” with the verse printed with Prajñākaragupta. Manorathanandin has prasiddheṣu, “in matters established.” The final anumātvataḥ gives the reason, “because it is an inference.” Both commentators distinguish inference grounded in things themselves. Compare Prajñākaragupta, p. 536, and the parallel arguments in the Nyāyabindu III.110–114, translated by \Go{refMo14}{Moriyama, “A Comparison”} (2014), p. 126, and the Pramāṇaviniścaya, discussed by \Go{refIw}{Iwata (2002)}, pp. 249–253.}
\Note{4-118}{IV.118}{Manorathanandin thinks of people speaking to someone who denies that the hare-marked one is the moon, “because it exists.” Since anything can bear the name “moon,” no similar case is left for that reason, and it yields no inference. Prajñākaragupta, p. 538, considers the attempt to establish that the name applies. Compare \Go{refInami20}{Inami (2020)}, pp. 191–192 nn. 16–17. The Tibetan proceeds directly to “therefore.” The Sanskrit asks kiṃ tena, “What follows from that?”}
\Note{4-119}{IV.119}{Where we read the ablative atadvaśād, Manorathanandin and \Go{refInami20}{Inami (2020)}, p. 192 n. 17, have atadvaśā, qualifying vṛttiḥ, “application.” Both readings express independence from the things themselves. We follow Manorathanandin in supplying fitness to bear a name. The parallel in the Pramāṇaviniścaya III, p. 38, lines 2–4, quoted by Inami, speaks of the way common understanding operates.}
\Note{4-120}{IV.120}{“Hare-marked” renders śaśin, a name for the moon alluding to the hare seen in its markings. For Manorathanandin no example supports denying the name candra, “moon,” since anything can bear it. For Prajñākaragupta, p. 540, someone who rejects even this use of “moon” will accept no example to show that the name applies. Compare \Go{refInami20}{Inami (2020)}, p. 192 nn. 18–19 and pp. 209–211, including his translation of Manorathanandin.}
\Note{4-121}{IV.121}{The Tibetan and the verse with Prajñākaragupta put the negative on “tree.” Manorathanandin’s text divides the same sounds as tathā vṛkṣo ’dhātrī, “likewise, the tree isn’t a myrobalan.” His discussion then turns to fitness for the word “tree.” Prajñākaragupta, p. 541, illustrates the point with another tree, the śiṃśapā. Compare \Go{refInami20}{Inami (2020)}, pp. 192–193 n. 20.}
\Note{4-122}{IV.122}{The Sanskrit word at issue is candra, “moon.” The Tibetan has dngul, “silver,” for rajata. \Go{refInami20}{Inami (2020}, p. 193 n. 21) translates rajata as gold and credits Kiyokuni Shiga for the suggestion. He notes that candra can mean gold. Compare his discussion of Śāntarakṣita (p. 196 n. 26). We follow the text with Prajñākaragupta in reading abhidhā, the act of calling the reason unshared. Manorathanandin has api vā and asks what could make it unshared at all. The Tibetan is close to the latter.}
\Note{4-123}{IV.123}{We follow the verse printed with Prajñākaragupta in reading anivāraṇāt, “for it cannot be ruled out.” Both Tibetan versions give this reason. Ono and the verse printed with Manorathanandin read anivāraṇam, “it cannot be ruled out,” as at IV.124. The first Tibetan version and both Sanskrit verse texts support aśaśini, “for something other than the hare-marked one.” Manorathanandin’s explanation and the second Tibetan version after IV.125 give “for the hare-marked one.”}
\Note{4-124}{IV.124}{Manorathanandin gives whiteness as a possible ground for applying a name. The conditions concern that ground for the name. They leave the freedom to adopt a convention intact.}
\Note{4-125}{IV.125}{We read dhvani, “word,” with Ono, the text printed with Prajñākaragupta and the Tibetan. Manorathanandin has bala, giving “properties that arise by force of convention.” The Tibetan repeats IV.123 here with “even for the hare-marked one.” Compare the quotation numbered 233 in Prajñākaragupta’s commentary, p. 543.}
\Note{4-126}{IV.126}{The verse with Prajñākaragupta has saṃketapratiṣedhajā, “arising from a ban on convention.” The long vowel in saṃketāpratiṣedhajā gives the opposite sense, “arising because nothing bars a convention,” supported by Manorathanandin and the Tibetan. For pratītākhyā, “called what is commonly understood,” the verse with Manorathanandin has pratītyākhyā, “called common understanding.”}
\Note{4-128}{IV.128}{Manorathanandin distinguishes accepting the use of “quality” from accepting a real quality, or a real relation between a quality and its bearer. His verse text has “he does not deserve to be refuted.” The text with Prajñākaragupta reads na vācyaḥ, “he is not to be reproached.” Its note on the commentary also records bādhya, “to be refuted,” as in the reading followed here.}
\Note{4-129}{IV.129}{Compare IV.102. Here Manorathanandin distinguishes the conceptual object of common understanding from the real thing that is the object of ordinary inference.}
\Note{4-130}{IV.130}{Manorathanandin and Prajñākaragupta contrast the explanations in the two cases just discussed with the bare examples “Sound is inaudible” and “A pot is permanent.”}
\Note{4-131}{IV.131}{For dhvanau, “in the case of sound,” the verse with Prajñākaragupta reads dhvaneḥ. The words then run together across the line, “the form of sound, which is generally accepted as having many forms.”}
\Note{4-132}{IV.132}{Dharmakīrti uses artha twice in succession, first in the sense “for the sake of” and then as the word “object.” For Manorathanandin hearing does not present a subject and a property as two distinct things.}
\Note{4-133}{IV.133}{Where we read avasturūpam, “lacking the form of a real thing,” the verse with Manorathanandin has avastubhūtam, “not a real thing.”}
\Note{4-134}{IV.134}{The Master’s example discussed at IV.130 is “Sound is inaudible.” Manorathanandin singles out what that sentence denies.}
\Note{4-135}{IV.135}{Ono’s text has śravaṇena, “by hearing.” Both Sanskrit commentators speak of the word śrāvaṇa, “audible,” which continues the quotation in IV.134.}
\Note{4-136}{IV.136}{The subject can be the same thing under a different description. A claim about sound as audible differs from one about sound as a quality of space. Compare Manorathanandin here and at IV.147.}
\Note{4-137}{IV.137}{We divide lakṣaṇenāsmin as lakṣaṇena asmin, “though this is understood from the definition.” Manorathanandin and the Tibetan support this division. Splitting after lakṣaṇe would introduce a negative.}
\Note{4-140}{IV.140}{A critic may attack the subject as he understands it and leave the speaker’s claim intact. Compare IV.143 and \Go{refTi98}{Tillemans (1998}, p. 113 n. 4).}
\Note{4-141}{IV.141}{We take apūrva, “new,” within anutpādyāpūrvarūpam. Compare Jñānaśrīmitra’s quotation in the third part of his Kṣaṇabhaṅgādhyāya, p. 105 of the SARIT text. The Tibetan makes both “new” and the separate denial explicit. Manorathanandin explains the test. A cause that never changed would produce all its effects at once. Compare \Go{refTi98}{Tillemans (1998}, p. 119) on IV.141–142.}
\Note{4-142}{IV.142}{Prajñākaragupta gives two readings. The speaker may mean to deny the reality of space, taking our conception of space as the subject. Or he may mean to prove that space is impermanent. Refuting the permanence of space would then leave his claim intact. For both readings and an argument for the second by comparison with IV.144–145, see \Go{refTi98}{Tillemans (1998}, pp. 119–122).}
\Note{4-144}{IV.144}{Prajñākaragupta takes “on its own” of the subject. Manorathanandin says that the property on its own never needs proof and adds that ruling out the subject alone does not refute the thesis.}
\Note{4-145}{IV.145}{Manorathanandin identifies the subject as the Sāṃkhya school’s primal matter, made up of pleasure, pain and delusion. The objection is that overturning its permanence would do away with the very subject whose impermanence one means to prove. The speaker can still mean to prove that pleasure as we experience it is impermanent. See Manorathanandin on IV.146 and compare \Go{refTi98}{Tillemans (1998}, p. 121).}
\Note{4-146}{IV.146}{We read anityatā, “impermanence,” with both commentators and the Tibetan. The Sanskrit could otherwise suggest nityatā, “permanence.” The test is whether the reason proves the opposite of the intended conclusion. An impermanent cause could act in sequence. It would be a dissimilar case for that attempted disproof. In the second line we read eṣa, “this,” with Ono and the Tibetan. The verse with Manorathanandin has nāyaṃ, “this is not.” The commentary supplies “a contradictory reason” after the negative, then expressly accepts the classification as a reason that leaves something open.}
\Note{4-148}{IV.148}{We divide bādhā ’bādhā, “refutation is no refutation,” with Prajñākaragupta’s text and Manorathanandin’s explanation. “Another subject” includes the bearer of another property. For the objection that follows in Prajñākaragupta’s commentary compare \Go{refInami20}{Inami (2020)}, pp. 214–215, item 18 and n. 50.}
\Note{4-149}{IV.149}{In “Sound is impermanent because it is produced, like a pot,” the thesis is “Sound is impermanent.” Being produced is the reason, and the pot is the example. For “arises from” we read bhāvinaḥ with Manorathanandin, who explains it in just this sense. \Go{refY22}{Yokoyama (2022, p. 261 n. 14)} reports saṅginaḥ, “attached to,” in the manuscript of Prajñākaragupta’s commentary. Compare IV.83 and the Tibetan. The printed saṃjñinaḥ in that commentary would suggest a designation. For translations of IV.149–150 with the reading “attached to,” see Masahiro \Go{refInami20}{Inami (2020}, p. 212, item 15) and Akito Yokoyama (2022, pp. 254 and 259). \Go{refYd23}{Yokoyama’s dissertation} (2023, appendix C, pp. 292–345) translates the discussion of IV.149–163, including the verses.}
\Note{4-150}{IV.150}{Compare IV.82–83. As Manorathanandin explains on IV.149, a reason offered to prove that the self is all-pervading would have no accepted basis for a Buddhist who recognizes no self. The fault belongs to the reason. The negative in apakṣadoṣaḥ is essential. Compare Prajñākaragupta, p. 552, the Tibetan and \Go{refY22}{Yokoyama (2022}, p. 262).}
\Note{4-151}{IV.151}{In “Sound is inaudible,” the claim about sound is itself refuted. Manorathanandin asks what happens when the refutation strikes instead at something the claim entails. The next example turns on weight. Compare \Go{refY23}{Yokoyama’s 2023 article} (pp. 179 n. 2 and 205).}
\Note{4-152}{IV.152}{The first line can look back to inaudible sound or ahead to the whole and its parts. See \Go{refY23}{Yokoyama’s 2023 article} (pp. 183–185 nn. 10–11 and p. 206 n. 3). The Sanskrit then states the claim to be tested. The Tibetan denies it. The “other thing” is a whole distinct from the parts. Manorathanandin quotes the Vaiśeṣika definition of a substance as something that moves, has qualities and is a cause in which its effects inhere. For Dignāga’s example see \Go{refYo24}{Yokoyama (2024}, pp. 1085 and 1088–1089 n. 2).}
\Note{4-153}{IV.153}{Manorathanandin gives examples of effects that invisible atoms could not explain, such as blocking the view and offering resistance. We read aviśiṣṭasya, “with no further qualification,” as in the Tibetan. The alternative viśiṣṭasya would allow the general qualification “a substance.” Manorathanandin’s explanation speaks of just that general qualification, although it does not settle which form he read. Compare \Go{refY23}{Yokoyama’s 2023 article} (pp. 185 and 206 nn. 4–5). For “on seeing,” dṛṣṭvā, see his manuscript report (\Go{refY25}{2025}, pp. 183 and 191 n. 7). The verse printed with Prajñākaragupta has dṛṣṭyā, “by sight.”}
\Note{4-154}{IV.154}{According to Manorathanandin, the Buddhist can grant that there is something else beyond the reach of the senses if it need not have the marks of a substance. The disputed claim concerns a visible whole with qualities. Manorathanandin puts two lumps of clay on a scale. Now join them. If a third thing with a weight of its own had come into being alongside the lumps, the pan would go down farther. We read asya, “of this whole,” with Manorathanandin. See \Go{refY25}{Yokoyama (2025}, pp. 185–186 n. 16 and p. 192 n. 10) on the reading asya beside asau.}
\Note{4-155}{IV.155}{Prajñākaragupta distinguishes seeing the whole directly from detecting it by an effect. See \Go{refY25}{Yokoyama (2025}, pp. 186–188 and 192).}
\Note{4-156}{IV.156}{The difference in question is that of the whole from its parts. Weight would follow from its being a further substance of this kind. The objection supposes that from a pair of atoms upward each combination produces a new substance. The last one’s weight is lost among the rest, like the weight of a fiber falling on a load of cotton. See Manorathanandin on IV.156–158 and \Go{refY25}{Yokoyama (2025}, pp. 188–189 and 192, and \Go{refY26}{2026}, pp. 180 and 201 nn. 1–3). Vibhūticandra’s marginal note on “someone else” names Uddyotakara and others (p. 466 n. 5).}
\Note{4-157}{IV.157}{A heap formed in stages ought to weigh more. Each intermediate heap would contribute a weight of its own. For the two ways of answering the argument from the scale, see \Go{refYo24}{Yokoyama (2024}, pp. 1086–1088). For the objection and reply in IV.156–158 compare his translation (\Go{refY26}{2026}, pp. 180–184 and 201–203).}
\Note{4-158}{IV.158}{In Manorathanandin’s second test we weigh pieces of gold, then weigh them as a single lump. The totals do agree. We follow his reading suvarṇa, a unit of weight. Prajñākaragupta takes the two weighings with the preceding argument. His text and the Tibetan give krameṇa, “in sequence,” in place of suvarṇa. He considers a further answer. Suppose the earlier wholes disappear when a new one forms. How can the single lump still count as five māṣakas if the five pieces have ceased to exist? See \Go{refY26}{Yokoyama (2026}, pp. 183–184 n. 11, 189–190 n. 28 and 203 n. 30) for the division and both manuscripts of Prajñākaragupta’s commentary. Devendrabuddhi’s explanation too mentions gold māṣakas. See \Go{refYd23}{Yokoyama’s dissertation} (2023, p. 336 n. 185), quoting the Tibetan of his commentary, D 299b1–5.}
\Note{4-159}{IV.159}{Manorathanandin takes the mustard seed as a unit of weight equal to a quarter of a raktikā. The series consists of the successive wholes that are supposed to come into being. The reading vṛddhimat, “increasing,” agrees with the Tibetan and a manuscript reported by \Go{refY26}{Yokoyama (2026}, pp. 192 and 204 nn. 47–49).}
\Note{4-160}{IV.160}{The order now reverses, going down to a pair of atoms. If none of these wholes contributes any detectable weight, only the atoms are left to weigh. Yet their weight cannot be detected either. We follow \Go{refY26}{Yokoyama (2026}, p. 204 n. 51) in reading durlakṣatamam alpakam. He reports this wording in two manuscripts of Prajñākaragupta’s commentary and one of Manorathanandin’s. The Tibetan also gives “small.” The printed analpakam would mean “no small amount.”}
\Note{4-161}{IV.161}{The Sanskrit could also suggest that the fiber is unseen. Both commentators say we see the fiber even when we cannot detect its weight. No one sees the extra whole alongside its parts. We read nanv adṛṣṭaḥ with Manorathanandin. \Go{refY26}{Yokoyama (2026}, pp. 195 and 205 nn. 76–77) reports na ca dṛṣṭaḥ, “nor is it seen,” in both manuscripts of Prajñākaragupta’s commentary. He follows one of them in reading tadguṇa, “its qualities,” where the printed version refers to weighing.}
\Note{4-162}{IV.162}{Manorathanandin explains why the Master’s example of the scale stands for the test by each sense. If each new whole added color of its own to the color of the parts, that excess too would keep growing. Where the Sanskrit allows “when we do not see” or “because we do not see,” Manorathanandin and the Tibetan give the reason. Compare \Go{refY26}{Yokoyama (2026}, pp. 195 and 205 nn. 78–80).}
\Note{4-163}{IV.163}{The verse printed with Manorathanandin allows “absence of refutation.” His examples, given at the start of IV.164, show how a speaker’s own concessions refute a claim. In the first, the claim that the parts are distinct from the whole conflicts with a feature conceded for the parts, that at least some of them are visible. The second challenges the very subject, a substance supposed to be distinct from its qualities. Compare IV.151. We read abhyupāyasvavāgādibādhāyāḥ with \Go{refY26}{Yokoyama (2026}, pp. 199 and 206 n. 95). The Tibetan also affirms refutation. Yokoyama takes one’s own words as a way of expressing what one accepts. Jayanta, commenting on Prajñākaragupta, lists the two side by side, as here. See \Go{refYd23}{Yokoyama’s 2023 dissertation}, pp. 345–346 n. 209.}
\Note{4-164}{IV.164}{Nyāya defines a thesis as a statement of what is to be proved. Why would that exclude a reason or an example that itself needs proof? One reply is that the speaker will prove these later. Manorathanandin explains that the ending of sādhya, “to be proved,” sets no such time limit. He gives the argument “Sound is permanent because it is corporeal, like cognition.” The speaker has to establish that sound is corporeal and that cognition is permanent. \Go{refOn88}{Ono (1988}, pp. 894–893) reads most of IV.164–172 as a reply to Uddyotakara’s defense of this definition against Dignāga. In IV.171–172 he sees a restatement of Dignāga’s argument.}
\Note{4-165}{IV.165}{We read yasmāt, “for,” with Manorathanandin. His explanation connects it with “that is why” in the next verse. The Tibetan and the text printed with Prajñākaragupta draw the conclusion here with “therefore.”}
\Note{4-166}{IV.166}{See IV.69. If one ignored the context of a proof, even the horn of a hare would qualify. The text printed with Prajñākaragupta (p. 559) has sandigdha, “doubtful,” where we read dṛṣṭānta, “example.” His own quotation of the earlier passage includes the example, as does the Tibetan here.}
\Note{4-167}{IV.167}{In “He eats rice with milk,” rice is the object and milk the means. Could the thesis likewise be the object of proof and the reason merely a means? Manorathanandin replies that a reason still in dispute is itself something the speaker seeks to prove. He takes kathañcit with the negative, “in no way capable.” We follow the Tibetan in taking it with “unestablished.”}
\Note{4-168}{IV.168}{The first line could also reject the proposal “It is the member to be proved because its nature was previously unestablished.” Manorathanandin takes the reason as Dharmakīrti’s own and reads sādhyo ’vayavaḥ, “the member to be proved.” The Tibetan has “a member of what is to be proved,” and later “equally to be proved.” The Sanskrit then turns to tenets. The speaker accepts the reason as well as the thesis.}
\Note{4-169}{IV.169}{Manorathanandin on IV.169 considers “sound as impermanent.” The pot cited as an example does not share the property of being produced as it belongs specifically to impermanent sound. And before the inference, one cannot start from a reason already established for sound so qualified.}
\Note{4-170}{IV.170}{Being produced would here be a property of the subject, sound, taken on its own. The Tibetan ends with a negative. The Sanskrit tells people to proceed on their own judgment. Both explanations printed with Manorathanandin take it that way.}
\Note{4-171}{IV.171}{The Tibetan and the text printed with Prajñākaragupta speak directly of “definitions.” Manorathanandin takes the “statements” to be those that give the definitions. His main explanation takes tadarthe to mean what the thesis states. The alternative explanation printed on p. 472 takes it as the purpose of singling out what remains to be proved.}
\Note{4-172}{IV.172}{Manorathanandin on IV.171–172 contrasts “Only a statement of what is to be proved can be a thesis” with “Every statement of what is to be proved is a thesis.” The first tells us nothing new. The second would make even an unestablished reason a thesis.}
\Note{4-173}{IV.173}{The example discussed by Manorathanandin on IV.173–175 is “Sound is permanent because everything is impermanent.” If “everything” includes sound, the reason seems to contradict the thesis. Which part of the proof bears the fault? The “member” of the proof here is the reason, as in the Tibetan and Manorathanandin’s explanation.}
\Note{4-174}{IV.174}{See IV.82 and IV.150. Prajñākaragupta (p. 564) explains when the reason itself fails. Does it also disprove the claim? We follow the main text printed with Manorathanandin, sa evaṃ, “that, in this way.” His explanation takes “that” to be the property to be proved. The Tibetan likewise says “in this way” twice in succession across the two verses. The alternative text in the starred note to Manorathanandin, p. 472, has sa eva, “that very thing,” as does Prajñākaragupta’s text.}
\Note{4-175}{IV.175}{To refute the claim that sound is permanent, the speaker would have to establish that sound itself is impermanent. But when the statement serves as an example, “everything” means everything else. The speaker points to cases unlike sound in being impermanent. That gives an example by dissimilarity and leaves the reason itself unstated. See Manorathanandin on IV.173–177.}
\Note{4-176}{IV.176}{“Give buttermilk to Kauṇḍinya and curds to the Brahmins.” Kauṇḍinya is a Brahmin, but the special instruction has already settled what to give him. See Manorathanandin and Prajñākaragupta on IV.176.}
\Note{4-177}{IV.177}{Manorathanandin supplies “impermanence,” also explicit in the Tibetan. Both commentators take the compound viruddhaviṣaye to locate the opposite property in other things. The speaker’s example suggests a reason that has yet to be stated, that sound falls outside the scope of “all.”}
\Note{4-178}{IV.178}{The śiṃśapā is a kind of dalbergia. As Manorathanandin explains, denying that it is the only kind of tree leaves it a tree. For “there is no such distinction,” the Tibetan and the text printed with Prajñākaragupta give “the distinction is untenable.”}
\Note{4-179}{IV.179}{The second half is missing from Motoi Ono’s electronic text. It occurs in both editions with commentaries and in the Tibetan. Manorathanandin’s explanation and the double negative in Tibetan make the point clear. Sound has not thereby been excluded from “all.”}
\Note{4-180}{IV.180}{Suppose “all” is defined to mean everything except sound. Then saying that sound falls outside “all” amounts to saying it is sound. “Sound is permanent because it is sound” still needs a reason linking sound with permanence. See Manorathanandin on IV.180 and Vibhūticandra’s marginal note (p. 478 n. 1), which gives that very example. Being sound occurs nowhere else, so no other case could show that it always goes with permanence.}
\Note{4-181}{IV.181}{The Tibetan gives “by exclusion.” Manorathanandin on IV.181 connects the two readings. We distinguish being sound, being produced and being impermanent by what each excludes.}
\Note{4-182}{IV.182}{We read tathābhūtāprasiddhitaḥ, “since they are not established as such,” with the texts printed with both commentaries and with the Tibetan. The short vowel in tathābhūtaprasiddhitaḥ in Ono’s electronic text reverses the sense.}
\Note{4-183}{IV.183}{For Manorathanandin on IV.182–183, the same thing is picked out as sound, as produced and as impermanent. That gives the subject, the reason and what is to be proved. The distinctions are drawn in thought.}
\Note{4-184}{IV.184}{Manorathanandin explains the difference in terms of exclusion. The concept of sound, for instance, sets sound apart from whatever is not sound.}
\Note{4-185}{IV.185}{The Tibetan names the subject directly. The Sanskrit calls it “what is to be proved.” Here Manorathanandin takes this to be sound itself. If “outside all” merely means “sound,” the two descriptions exclude exactly the same things. That leaves no difference between the subject and the alleged reason.}
\Note{4-186}{IV.186}{What needs proof is impermanence in this particular sound. The reason, arising from effort, applies to other things as well. See Manorathanandin on IV.186.}
\Note{4-187}{IV.187}{In a group of figures one can already see which has horns. The horns identify the one in question and supply the reason for ruling out a horse. See Manorathanandin on IV.187.}
\Note{4-188}{IV.188}{Manorathanandin on IV.188 compares the crow that identifies Devadatta’s house. It plays no further part. His next example is audibility. “Audible” excludes what cannot be heard, while “sound” excludes what is not sound. Even though audibility belongs only to sound, the two expressions do different work. Its occurrence in sound is established. The difficulty with using audibility as a reason is that it occurs nowhere else.}
\Note{4-189}{IV.189}{Set aside the subject under discussion when comparing the other cases. A similar case has the property to be proved. A dissimilar case lacks it. Ask whether the proposed reason occurs in all similar cases, in none or in some but not all. Ask the same of dissimilar cases. Together the answers give nine possibilities. See Manorathanandin on IV.189–194 and \Go{refIw}{Iwata (2002}, pp. 225–228, especially p. 226 nn. 3–4) on Dignāga’s classification.}
\Note{4-190}{IV.190}{The particle eva can have the force of “indeed” or “only.” If “a property of the subject” meant that it belonged to this subject alone, how could it occur in any similar case? The three uses correspond in order to the examples in IV.192. Compare \Go{refBal14}{Balcerowicz (2016}, p. 454 n. 52), who supplies other properties for aparaiḥ. Manorathanandin asks whether anyone else has Pārtha’s skill. The alternative he rules out is a rival archer. \Go{refK86}{Katsura (1986, pp. 8–11)} likewise contrasts different bearers of a property. He takes the third denial, literally of a complete lack of connection, to imply that some lotuses are blue. For Japanese translations of IV.190–193 see Katsura (1986, pp. 8–9), and for IV.193 also \Go{refIn90}{Inami (1990}, p. 408).}
\Note{4-191}{IV.191}{For “the word being qualified” we read viśeṣya with Prajñākaragupta’s text and Manorathanandin’s explanation. The verse printed with the latter has viśeṣa, “distinction.” We read aprayoge, “when left out,” with Manorathanandin and the Tibetan. None of the three examples contains eva. For “its force” we follow tasyārtho ’yam with Prajñākaragupta (p. 581), Ono’s text and the Tibetan. The electronic text with Manorathanandin has sarvo ’rtho ’yam, “all this meaning,” also translated by \Go{refBal14}{Balcerowicz (2016}, p. 454 n. 52). His note also records the other reading. Compare the quotation in the Tarkarahasya, ed. Yaita, p. 47*, lines 23–28. Yaita prints viśeṣya but reports viśeṣa in n. 47.25.}
\Note{4-192}{IV.192}{Manorathanandin distinguishes three questions. Can Caitra shoot at all? Can anyone match Pārtha, that is, Arjuna, as an archer? Can a lotus ever be blue? In the last example the Sanskrit gives no verb. The Tibetan supplies one, and Manorathanandin asks whether a blue lotus is possible. The speaker need claim neither that every lotus is blue nor that only lotuses are blue. For a parallel to the opening words in Jinendrabuddhi see the provisional translation by Yiannopoulos and Dunne in \Go{refYi}{Yiannopoulos (2020}, appendix B, pp. 505 and 535 with n. 55).}
\Note{4-193}{IV.193}{When the question is whether Caitra can shoot, saying he is an archer rules out his lacking that skill and leaves his other abilities open. See Manorathanandin on IV.193. Prajñākaragupta (p. 588) asks how the answer would change if the question were whether Caitra has any other skills. Then the same words could rule those skills out. See \Go{refIn90}{Inami (1990}, pp. 408–407).}
\Note{4-194}{IV.194}{“A property of the subject” must belong to that subject. It can still occur in similar cases, just as calling Caitra an archer leaves room for other archers. See Manorathanandin on IV.189–194. Compare I.1 on the reason and IV.39 on what is to be proved. In “a property of the subject,” the phrase “of the subject” qualifies “property,” though it is the property that characterizes the subject. Compare \Go{refIn90}{Inami (1990}, pp. 409–408).}
\Note{4-195}{IV.195}{Number the nine cases of IV.189 across three rows and down the page. Take the rows for similar cases and the columns for dissimilar cases, both in the order all, none, some. In cases 2 and 8, being produced and following effort prove that sound is impermanent. Offered to prove its permanence in cases 4 and 6, they prove the opposite. Can absence from dissimilar cases alone suffice, as with audibility in case 5? Vibhūticandra’s marginal note associates the appeal to co-absence with a Naiyāyika (p. 485 n. 1). Can presence in similar cases alone suffice, as with knowability in case 1? The remaining reasons, 3, 7 and 9, occur on both sides. See Manorathanandin on IV.195–198. Compare \Go{refOno}{Ono (1999}, pp. 306–307 n. 18), \Go{refIw}{Iwata (2002}, p. 228 n. 7), who translates the same verse as Pramāṇaviniścaya III.34, and Eiko \Go{refKd24}{Kodama (2024}, pp. 134–135 n. 5 and p. 148). Kodama notes that Manorathanandin takes hetuviparyayau to mean “contrary reasons,” where the Pramāṇaviniścaya distinguishes “reasons” and “their opposites.” Manorathanandin and Prajñākaragupta restrict the valid reasons here to the two kinds named. For non-perception see IV.260.}
\Note{4-196}{IV.196}{Here the question is whether the reason occurs wherever the property to be proved occurs. Manorathanandin says that whatever is impermanent is produced. Yet even a reason drawn from a thing’s nature need not occur in every similar case. See IV.199–201, \Go{refKd24}{Kodama (2024}, pp. 140 nn. 23–25 and 149) and the parallel in the Pramāṇaviniścaya translated by \Go{refIw}{Iwata (2002}, p. 230 n. 10).}
\Note{4-197}{IV.197}{The suggestion is that sound is permanent and the effort of utterance merely reveals it. Why then, asks Manorathanandin, should we not sometimes hear it without that effort? He explains āvṛti as an obstacle to hearing. Ono’s text and the verse printed with Prajñākaragupta have āvṛtti, which can mean repetition. Compare \Go{refKd24}{Kodama (2024}, pp. 147 nn. 59–61 and 150). In her revised translation (\Go{refKd25}{2025}, pp. 197–198 nn. 4–7) she distinguishes two readings in Prajñākaragupta. On the first, which we adopt, cognition need not follow immediately. On the second it never does. She thinks the second more likely to express Dharmakīrti’s intent (pp. 200–201 and n. 13).}
\Note{4-198}{IV.198}{This is how cognition immediately following an effort can serve as an effect from which to infer the impermanence of sound. Compare IV.195 and \Go{refIw}{Iwata (2002}, p. 230).}
\Note{4-199}{IV.199}{The expression “following immediately upon effort” admits the two readings of IV.201. The separate example is “being produced.” A pot and a flash of lightning are both impermanent and produced, though only the pot is made by effort. See Manorathanandin on IV.189–199. We read etāvataiva siddhe with Manorathanandin. The alternative etenaiva prasiddho would make a masculine noun such as “reason” the subject of the opening clause.}
\Note{4-200}{IV.200}{The earlier discussion concerned a person drawing an inference. The question here is how to state the reason for someone else. The Tibetan and Ono’s text say that only the classification is given. The text with Prajñākaragupta reads “to give only the classification.” We follow Manorathanandin’s “here the classification is given.”}
\Note{4-201}{IV.201}{Manorathanandin distinguishes manifestation and origination. Our hearing the sound is an effect of it. Its arising from effort tells us something about its own nature. See also Prajñākaragupta (p. 601) and the parallel in the Pramāṇaviniścaya translated by \Go{refIw}{Iwata (2002}, p. 230 n. 11).}
\Note{4-202}{IV.202}{In Manorathanandin’s explanation an effect is distinct from its cause but cannot exist without it. In the other case, what is to be proved belongs to the reason’s own nature. We read ātmā svo, “its own nature,” with Prajñākaragupta’s text, Ono’s text and the Tibetan. The verse printed with Manorathanandin has ātmani, “in itself,” though his explanation distinguishes the two words. Compare \Go{refK92}{Katsura (1992}, pp. 1052–1051), who translates IV.202–206.}
\Note{4-203}{IV.203}{Manorathanandin also mentions cases in which one thing inheres in another, or two inhere in a third. Vibhūticandra’s marginal note (p. 487 n. 6) associates the proposal with the Vaiśeṣikas and others.}
\Note{4-204}{IV.204}{Fire can be in contact with smoke without being a reason to infer smoke. Contact goes both ways. The dependence of smoke on fire goes only one way. See Manorathanandin on IV.204. We read astu, “let it be,” as in his explanation, and aniyataḥ, “not fixed,” with both commentaries and the Tibetan. Ono’s electronic text gives anityaḥ, “impermanent.” For the third quarter compare \Go{refK86}{Katsura (1986}, p. 100).}
\Note{4-205}{IV.205}{To infer a self from breath, one would have to be sure that wherever a self is absent breath too is absent. Manorathanandin asks whether the very body under discussion might breathe without having a self. With him we take tata eva, “from that alone,” to refer to the tie. \Go{refK92}{Katsura (1992}, p. 1051) also takes it to refer to the tie. Compare \Go{refER}{Eltschinger and Ratié (2013}, p. 131 n. 55). \Go{refOno}{Ono (1999}, p. 308 n. 22) takes up the certainty of co-absence.}
\Note{4-206}{IV.206}{The Digital Sanskrit Buddhist Canon reads aviśeṣe, suggesting the absence of a distinguishing feature. We follow the other Sanskrit texts and the Tibetan in reading viśeṣe, the unshared feature of case 5 in IV.195. For the difference between failing to find an instance and establishing exclusion, compare \Go{refIw}{Iwata (2002}, pp. 233–235). For “we can establish,” the verse printed with Manorathanandin has the optative sidhyet, as in \Go{refK92}{Katsura (1992}, p. 1051) and \Go{refER}{Eltschinger and Ratié (2013}, p. 131 n. 55). \Go{refOno}{Ono (1999}, p. 308 n. 22) cites the present sidhyati.}
\Note{4-207}{IV.207}{Both commentators explain that the Master, Dignāga, was speaking on the opponent’s terms. Merely failing to see a reason in a dissimilar case cannot settle whether it could occur there. The verse does not name the class. Manorathanandin mentions both classes, speaks of exclusion from similar cases when reporting the claim and turns to exclusion from dissimilar cases when explaining “otherwise.” We follow \Go{refOno}{Ono (1999}, p. 309 and nn. 23–24) in supplying the dissimilar case and distinguishing what was claimed, co-absence alone, from the sole ground for it, failure to observe. The Tibetan likewise distinguishes the claim from its ground.}
\Note{4-208}{IV.208}{This rule would let one infer a self from the presence of breath. At the end of his explanation Manorathanandin puts the two absences in the reverse order. We follow the verse and the opening of his explanation. For IV.208–210 compare \Go{refOno}{Ono (1999}, p. 309 n. 25) and \Go{refER}{Eltschinger and Ratié (2013}, pp. 132–133 n. 59).}
\Note{4-209}{IV.209}{Manorathanandin groups “this” with “no,” dismissing the objection. Prajñākaragupta takes “this” with what follows, as does the Tibetan. Both Sanskrit explanations reject the objection. The noun in tatprasūtiḥ and the alternative participle tatprasūtaḥ both express origin from the self. Vibhūticandra treats the objection as a way to test the two possible ties, without ascribing either view to the opponent. He rules out identity because the self is supposed to be eternal and breath is not (marginal notes, p. 489 n. 2 and p. 490 n. 1).}
\Note{4-210}{IV.210}{We read agatau twice, with the text printed with Manorathanandin and both electronic texts of the verses. Prajñākaragupta’s text (p. 608) has “in non-perception and in perception.” The two negatives name no objects. \Go{refOno}{Ono (1999}, p. 309) and \Go{refER}{Eltschinger and Ratié (2013}, pp. 132–133) start the negative test with failure to perceive breath. We follow Manorathanandin, who starts with the self, the proposed cause, and then takes breath as its effect. Compare IV.246. Only failure to perceive something that would have been perceptible can establish its absence.}
\Note{4-211}{IV.211}{The pot is meant to provide an example of something without a self. But if a self has never been observed even in a living body, failing to see one in a pot cannot settle whether the pot has one. See Manorathanandin on IV.211.}
\Note{4-212}{IV.212}{Manorathanandin contrasts breath seen in a living body with its absence from a corpse. The Tibetan states the result once, the Sanskrit twice. \Go{refER}{Eltschinger and Ratié (2013}, p. 130 n. 50) propose the optative pratīyeta at the end. We keep the repeated pratīyate, also cited by \Go{refOno}{Ono (1999}, p. 310 n. 26). After “if we could see,” the second statement has conditional force. Manorathanandin paraphrases it with the optative.}
\Note{4-213}{IV.213}{If a living body had no self, would it lack breath like a pot? Manorathanandin points instead to thought, the condition of the body and effort as causes a pot lacks. We read dehe na, “not in the body,” with his explanation and the Tibetan. The same letters joined as dehena would mean “by means of the body.” The Digital Sanskrit Buddhist Canon omits the first negative, before “we see.”}
\Note{4-214}{IV.214}{The first likeness would be lack of a self, the second lack of breath. Then a pot could just as well share a self with a living body on the ground that both can be known. See Manorathanandin on IV.214.}
\Note{4-215}{IV.215}{We read aniṣṭeḥ, “because we do not accept it,” with Manorathanandin. Prajñākaragupta’s text has aniṣṭam, “that is not accepted.” Either way the reply turns on what justifies accepting a claim.}
\Note{4-216}{IV.216}{Manorathanandin says the causes vary from case to case. A jujube, for example, can bring its taste to mind. He asks whether a self could produce the cognitions and so account indirectly for breathing. The reply traces the cognitions themselves to earlier ones. The verse printed with Manorathanandin gives citta, “mind.” He supplies the six kinds of cognition for the feminine plural “they.” Ono has citti and the verse printed with Prajñākaragupta has vitti, both meaning cognition and both feminine. Prajñākaragupta also traces each of the three sources to its own series. The Tibetan speaks of opening the eyes where the Sanskrit speaks of closing them.}
\Note{4-217}{IV.217}{Manorathanandin on IV.217 takes “this living individual” to mean the six bases of perception. Each cognition depends on supporting conditions such as a sense. If one adds a cause with no discernible contribution, there is no stopping point.}
\Note{4-218}{IV.218}{As \Go{refKa09}{Kataoka (2009}, p. 310) observes, the verse leaves implicit what audibility is meant to prove. On Manorathanandin’s reading the arguments are “Sound is permanent because it is audible” and “The living body has a self because it breathes.” On the opponent’s view, audibility can fail the test and breath cannot. On Manorathanandin’s reading, we often find audibility absent from impermanent things. Vibhūticandra gives a counterexample to an invariable rule, the passing sound of a finger snap (marginal note, p. 492 n. 4). Manorathanandin gives the closing question to Dharmakīrti. In his translation of IV.218–221, \Go{refOno}{Ono (1999}, pp. 310–311 n. 29) takes it to ask why audibility can deviate. Compare Toshikazu \Go{refW23}{Watanabe (2023}, pp. 222–238, 240–244) on IV.218–224.}
\Note{4-219}{IV.219}{All living bodies are already under discussion, so none can supply an independent instance of breathing. With Manorathanandin and \Go{refOno}{Ono (1999}, p. 310) we take the opening remark to concern audibility. \Go{refW23}{Watanabe (2023}, pp. 222–223 n. 6) considers this reading but translates the objection as a claim about breath. On that reading the opponent argues that breath would never deviate, since it is absent from dissimilar cases alone.}
\Note{4-220}{IV.220}{“Alone” matters. A reason absent from every similar case as well would hardly be absent from the dissimilar cases alone. In reporting Dignāga’s rule we follow ekenobhayadarśanam as quoted by Manorathanandin. \Go{refOno}{Ono (1999}, p. 310 and n. 28, referring to p. 304 n. 11) takes the pair to be the two examples illustrating these relations. See also \Go{refW23}{Watanabe (2023}, pp. 225 n. 21 and 240). On the distinction between simple co-presence and co-absence and the relations restricted by “alone,” compare \Go{refIw}{Iwata (2002}, p. 236 n. 25 and pp. 237–239).}
\Note{4-221}{IV.221}{If the opponent denies that breath is absent from similar cases, that amounts to affirming its presence there. The proposed reason would no longer rely on absence alone. We read ananvayiṣu, “in reasons lacking co-presence,” with Manorathanandin. \Go{refOno}{Ono (1999}, p. 310 n. 29) and \Go{refW23}{Watanabe (2023}, p. 241) read ananvayeṣu. Ono takes this as “in the absence of co-presence.” Watanabe (p. 226) supplies “reasons” in his translation.}
\Note{4-222}{IV.222}{The same objection occurs in the Pramāṇaviniścaya. See \Go{refIw}{Iwata (2002}, p. 235 n. 23). For the reply we follow both commentators in taking nivṛtter with nivṛttiḥ. Can something that does not exist serve as the seat of a second absence if it cannot serve as the seat of the first? Compare \Go{refW23}{Watanabe (2023}, pp. 229 nn. 37–38 and 241).}
\Note{4-223}{IV.223}{We follow \Go{refW23}{Watanabe (2023}, p. 242 n. 20), who reports dhāndhya, “dullness,” in a manuscript of Prajñākaragupta’s commentary. The Tibetan speaks of a fool. The verse printed with Manorathanandin has bāndhya, “barrenness.” His explanation makes the reason itself the thing in question. For Manorathanandin, the reason’s absence in a nonexistent case involves no contradiction. Its presence there would. On the word for dullness see Watanabe (p. 232 n. 55). On what one can affirm about something nonexistent see pp. 231–232, especially p. 232 n. 56.}
\Note{4-224}{IV.224}{Ono’s electronic text asks “Why is it denied?” twice. With the other Sanskrit texts and the Tibetan we first ask whether the speaker accepts the reason’s presence. Only the second question challenges a denial. See \Go{refW23}{Watanabe (2023}, pp. 238 nn. 93–94 and 244). Manorathanandin draws the dilemma out. Admit that breath occurs in similar cases and the argument no longer rests on co-absence alone. Exclude it from both classes and breath is as inconclusive as audibility.}
\Note{4-227}{IV.227}{Consider “There is no pot here now.” A pot could exist elsewhere. The first line ends with “it is denied.” The negative that governs it opens the next line. The text printed with Prajñākaragupta already supplies a negative in the first line.}
\Note{4-228}{IV.228}{Manorathanandin explains that the meaning of a word is conceived as if it were an external thing. What we conceive leaves it open whether anything answering to it is present or absent. The Sanskrit also allows “without an external basis” to describe affirmation and denial themselves.}
\Note{4-229}{IV.229}{We divide khyāty abhāve, “appears even in the absence,” with both commentators and the Tibetan. In the second line the Sanskrit says simply “it too.” Prajñākaragupta (pp. 529 and 615) connects these words with what a word means. Manorathanandin takes this line to say that affirmation and denial themselves exist in ordinary usage. Manorathanandin asks what another word or another means of knowledge could add if the first word already revealed the thing in every respect.}
\Note{4-230}{IV.230}{Manorathanandin on IV.230–231 supplies the first alternative. If each property is identical with the subject, all the properties are identical with one another.}
\Note{4-231}{IV.231}{The opening gives the reason for the last claim in IV.230, and the Tibetan puts it there. We read anānātmatayā with the verses printed with both commentaries. In Ono’s transcription ātma occurs twice, giving an extra syllable.}
\Note{4-232}{IV.232}{IV.232–234 form a single sentence in Sanskrit. We read tadbhājam, “having that,” with Manorathanandin. It describes the subject, as does “free of it” in IV.233. The alternative tadbhājām would describe the others. In Prajñākaragupta’s illustration (p. 620) the subject is sound and the property affirmed is impermanence.}
\Note{4-233}{IV.233}{The contrast turns on upekṣaka and apekṣaka. In affirming one property we can disregard the rest. In denying it we still rely on others. The Tibetan speaks of thought showing this usage. The Sanskrit says it fashions it.}
\Note{4-234}{IV.234}{Prajñākaragupta (pp. 620–621) quotes the phrase again with avikalpya, “without examining.” Someone who gets the desired result has little reason to press the inquiry further. The Tibetan supports this reading. Compare the quotation in the Tarkarahasya, ed. Yaita, p. 22*, lines 7–12 and n. 22.11. The Digital Sanskrit Buddhist Canon reads avikalpārthabhedāśrayam without the y. The electronic text with Manorathanandin likewise lacks the y but has the irregular avikalpārthaṃ-bhedāśrayam. We follow his explanation in taking the distinctions to be exclusions and the latent traces to give rise to usage. The final description could also apply to what words convey in ordinary speech.}
\Note{4-235}{IV.235}{Manorathanandin gives the example of sound. It brings about hearing and so differs from a smell. It does not bring about seeing and so differs from a color. Thought treats these differences as distinct properties of the one sound.}
\Note{4-236}{IV.236}{With Prajñākaragupta (p. 622) we take “through some connection” with the way the thing comes into view. Manorathanandin takes the phrase with people’s failure to notice the disturbance. The imagined properties are connected with the thing closely enough for people to get the result they want. Both commentators take “they too” in the last clause to refer to those who act on these distinctions.}
\Note{4-237}{IV.237}{The argument from breath to a self resumes here. A similar case would be something else with a self. Manorathanandin on IV.237 takes the doubt to concern first the self and then the existence of such a case. If the other speaker’s denial of a self were itself a means of knowledge, the proposed proof would be futile.}
\Note{4-238}{IV.238}{We follow Manorathanandin in reading vyatireke, allowing a reason to be absent from a nonexistent case. Ono’s electronic text, the text printed with Prajñākaragupta and the Tibetan make the opposite concession, avyatireke. Neither tells us whether there are similar cases at all. For the two doubts compare \Go{refIw}{Iwata (2002}, pp. 235–236 and 254, especially p. 236 n. 26).}
\Note{4-239}{IV.239}{Manorathanandin distinguishes the cases we have seen from the reason we have not seen in them. Even if pots lack a self and never breathe, what rules out breath in other things without a self that lie beyond our observation? Ono’s text, Prajñākaragupta’s text and the Tibetan explicitly describe the remaining cases as unseen.}
\Note{4-240}{IV.240}{Manorathanandin counts wood, stone and diamond alike as things of the earth. The first two can be scratched with iron, the diamond cannot. Ono’s text and the text printed with Prajñākaragupta read “from seeing.” We follow “from not seeing,” as in the Tibetan and Manorathanandin’s explanation. Vibhūticandra’s marginal note gives the tempting inference that iron can scratch a diamond because a diamond is of the earth, just as wood is (p. 498 n. 1).}
\Note{4-241}{IV.241}{An indirect conflict would run through a third term. If breath could occur only where there was a self, it could never occur where a self was absent. The tie required for this step is just what needs proof. See Prajñākaragupta on IV.241 and Manorathanandin on IV.241–242. We read adṛṣṭeḥ, “since we see no conflict,” with Manorathanandin. Prajñākaragupta’s text has adṛṣṭau, “if we see no conflict.”}
\Note{4-242}{IV.242}{The last step tests the other speaker’s own position. In IV.222–224 he refused to infer the presence of breath in a similar case from the denial of its absence there.}
\Note{4-243}{IV.243}{The second line has na twice, in nāvyatireke and after prāṇādiḥ. We take the repeated negative to express a single refusal to affirm presence, following Manorathanandin’s explanation and the Tibetan. The verse printed with Prajñākaragupta (p. 623) has just one na here. A variant in his edition (n. 2), sapakṣe prāṇanādikaḥ, “breathing and the like in a similar case,” also avoids the repetition. Which wording is earlier remains uncertain.}
\Note{4-244}{IV.244}{Co-presence here would mean that breath occurs in a similar case. The proponent wants his reason to work by absence from dissimilar cases alone. See Manorathanandin on IV.244.}
\Note{4-245}{IV.245}{Manorathanandin on IV.245 takes fire as what produces smoke and whose absence rules smoke out. The claim that a cause acts when present differs from a claim that its presence alone proves the effect. Compare IV.196.}
\Note{4-246}{IV.246}{Manorathanandin supplies the two conditions. The point is to see how the effect depends on the presence and absence of the cause. Merely recording what one saw in a few similar and dissimilar cases will not do. The dual te, “those two,” agrees with the Tibetan and Prajñākaragupta (p. 624). The Digital Sanskrit Buddhist Canon has a singular pronoun. The verse printed with Manorathanandin ends in hitā, though his explanation takes both together. Compare \Go{refOno}{Ono (1999}, pp. 311–312 nn. 32–33).}
\Note{4-247}{IV.247}{A permanent self would never be absent. So there would be no occasion to test whether breath would be absent if the self were absent. We read bhāvāniyamataḥ, “because its presence is not fixed,” with the Digital Sanskrit Buddhist Canon. The verses printed with both commentaries mark an additional negative before “presence.” Manorathanandin’s explanation supports the sense adopted here.}
\Note{4-248}{IV.248}{In Prajñākaragupta’s commentary (p. 625) the two verses IV.248–249 occur in this order but bear the numbers 249 and 248 respectively.}
\Note{4-249}{IV.249}{The full set includes the supporting conditions. For smoke, see the example of fuel in IV.256.}
\Note{4-250}{IV.250}{Could something other than fire, such as an anthill, produce smoke? It would then have the nature of fire as well as a nature different from fire. Manorathanandin calls that a contradiction. A different division, vyāhatā abhinnarūpatā, supported by the Tibetan, gives “it would lose its single nature.”}
\Note{4-251}{IV.251}{The spelling tasyājananam could conceal a negative. We read tasyā jananam in both lines with Manorathanandin, who explains this as the other set of causes producing smoke. The last “that” in the Sanskrit refers to the smoke.}
\Note{4-252}{IV.252}{Manorathanandin takes the cause to be fire. Even when it is hidden, seeing smoke gives us knowledge of it.}
\Note{4-253}{IV.253}{Manorathanandin on IV.253 supplies the rice. Cooked in milk it differs in taste and other respects from rice cooked in water. If we count both effects as one because the rice softens, the same consideration allows us to count both liquids alike.}
\Note{4-254}{IV.254}{The Tibetan adds “because each remains in its own nature.” Manorathanandin gives a similar explanation. The two liquids remain different even when we judge both to be fluid. The reading bhinno ’tha lets us hear a short reply followed by another question. The text printed with Prajñākaragupta has bhinne ca, “and when different.”}
\Note{4-255}{IV.255}{Smoke shows the aspect by which we recognize fire, leaving the differences among individual fires open. With Manorathanandin we read ādadhat, “producing.” The same letters in combination could give adadhat, “not producing.”}
\Note{4-256}{IV.256}{Manorathanandin names damp fuel as a helping condition. It is smoke that cannot occur without fire. For tadvat, “just like smoke,” Ono’s text has siddham, “established,” also recorded with Prajñākaragupta (p. 627 n. 3).}
\Note{4-257}{IV.257}{What rises from the supposed anthill may simply look like smoke. Manorathanandin suggests vapor. We take sadhūmaḥ to describe the source as giving off smoke. Reading sa dhūmaḥ gives “if that is smoke,” as in the Tibetan. Both Manorathanandin and the Tibetan identify the source itself as fire in that case. We divide the last words as sa pāvakaḥ, “it is fire.” Ono’s electronic text joins them as sapāvakaḥ, “it has fire.” Compare the example of Śakra’s head in I.36.}
\Note{4-258}{IV.258}{What has been produced must perish. If its perishing depended on something further, it would not be inevitable. This is the earlier argument recalled by Manorathanandin. Compare \Go{refOno}{Ono (1999}, p. 312 n. 34) and see IV.280–285.}
\Note{4-259}{IV.259}{The Master is Dignāga. Audibility belongs to sound alone. Its absence elsewhere cannot decide whether sound is permanent. Manorathanandin takes this as the pattern for the argument about breath. Compare Prajñākaragupta (p. 629), \Go{refOno}{Ono (1999}, p. 311 n. 30) and \Go{refIw}{Iwata (2002}, pp. 234–236).}
\Note{4-260}{IV.260}{Where the cause is absent the effect is absent. Where a pervading property is absent so is the property it pervades. Compare IV.195 and \Go{refI24}{Inami (2024}, pp. 160 and 173 n. 16), who connects the examples to cases 2 and 8 in Dignāga’s Pramāṇasamuccaya III.22ab. The verse printed with Manorathanandin has nivṛtti twice for vyāvṛtti, “absence.” The Digital Sanskrit Buddhist Canon joins the first half of IV.260 to the second of IV.261. Both Sanskrit editions with commentaries and Ono’s text preserve the intervening lines.}
\Note{4-261}{IV.261}{The “person” here is the self. With \Go{refI24}{Inami (2024}, pp. 160, 177 and 221 n. 14) we take the question to be whether breath can be excluded from dissimilar cases, bodies without a self. He suggests (p. 177 n. 25) that Devendrabuddhi may have read “in the case of something imperceptible.” There non-perception would leave us in doubt. The Sanskrit here and Prajñākaragupta’s explanation say when it can settle the question.}
\Note{4-262}{IV.262}{“There is no pot here” affirms nothing in the pot’s place. In contrast, an effect or a thing’s nature can rule something out by affirming the opposite. To establish fire is to rule out what is not fire. This is paryudāsa. See Manorathanandin and Prajñākaragupta (p. 632) and compare \Go{refI24}{Inami (2024}, pp. 160, 180 n. 28 and 221).}
\Note{4-263}{IV.263}{Manorathanandin distinguishes being perceived, said of the object, from perceiving, said of the observer. Someone may see that the pot is missing yet fail to say it is absent. The example teaches the use of that denial. For the reading upalabhyeṣu and the scope of the example compare \Go{refI24}{Inami (2024}, pp. 181 n. 30, 183, 189 n. 48 and 222–223).}
\Note{4-264}{IV.264}{Manorathanandin imagines someone taking a guñjā seed for fire. What we reject is the claim that the name applies. Someone can still call the seed fire by mistake. He takes the thought, the statement and the doubt together. The reading jñānābhidhānasandeham reported by \Go{refI24}{Inami (2024}, p. 223 n. 34) from a manuscript of Prajñākaragupta’s commentary supports this construction. The printed jñānābhidhāne sandeham separates the doubt. Inami (pp. 191–193) discusses another reading of the commentary in which the doubt concerns the thought and the statement.}
\Note{4-265}{IV.265}{The letters tajjñāna can mean “knowledge of it.” With the Tibetan we take tat separately in the sense “therefore.” See \Go{refI24}{Inami (2024}, pp. 161, 195 n. 56 and 224) for this division and Devendrabuddhi’s explanation.}
\Note{4-266}{IV.266}{A cause need not always produce its effect. Here the question is what one is entitled to think and say. The same ground that warrants the words in one case warrants them in another. See IV.196, Manorathanandin on IV.266 and \Go{refI24}{Inami (2024}, pp. 161 and 201 n. 65).}
\Note{4-267}{IV.267}{What is present here is the ground for the denial. The thing would be seen if it were there, and it is not seen. We read api, “even when,” with Manorathanandin and the Tibetan. For hi, “for,” see Ono’s text and \Go{refI24}{Inami’s report} on Prajñākaragupta (2024, pp. 209 n. 69 and 225 n. 53).}
\Note{4-268}{IV.268}{Compare IV.246. Manorathanandin explains “cause” and “effect” as a short way of speaking about the pattern of presence and absence we observe. See also \Go{refI24}{Inami (2024}, pp. 211 n. 71 and 225).}
\Note{4-269}{IV.269}{The cause here is non-perception. \Go{refI24}{Inami (2024}, pp. 162 and 217–218) takes the effect to be the practice of saying that the thing is absent. Manorathanandin stresses what entitles one to say this. We read ākhyāne na, “in the account … no,” with Manorathanandin and the parallel Pramāṇaviniścaya III.44 (quoted by Inami, p. 218). The single word ākhyānena printed with Prajñākaragupta (p. 635) would lose the negative. Inami (p. 226 n. 57) notes that the Tibetan translation of this commentary places the verse elsewhere.}
\Note{4-270}{IV.270}{The place and a pot on it would be perceived together. Seeing the place alone can prompt either judgment, “I do not perceive the pot” or “I perceive the place.” See Manorathanandin and compare \Go{refI25}{Inami (2025}, pp. 215, 222 n. 3 and 266 n. 2). The Tibetan and Inami’s translation give the judgments in the opposite order.}
\Note{4-271}{IV.271}{We read ātmasaṃvitti, “self-awareness,” with Prajñākaragupta’s text. The verse printed with Manorathanandin has ātmasaṃpatti, “having such a nature,” which he explains by the way awareness makes itself directly manifest. For the shorter reading bhedadhīhetur asya ca beside a longer manuscript reading see \Go{refI25}{Inami (2025}, pp. 231 n. 28 and 267 nn. 10–11).}
\Note{4-272}{IV.272}{If telling two cognitions apart required a second pair, we would need a third pair to distinguish the second, and so on. See Manorathanandin on IV.272. Compare \Go{refI25}{Inami (2025}, pp. 236 n. 44 and 268).}
\Note{4-273}{IV.273}{Seeing the place as bare is itself the non-perception of the pot. The verse printed with Manorathanandin reads anyathā, “otherwise,” and leaves the negation unexpressed. His explanation supplies “is not.” Prajñākaragupta’s text and the Tibetan make the denial explicit. See \Go{refI25}{Inami (2025}, pp. 241 n. 58 and 269).}
\Note{4-274}{IV.274}{Manorathanandin takes perception here to be awareness of one’s own cognition. For the emphasis on what warrants treating something as absent we follow \Go{refI25}{Inami (2025}, pp. 215–216 and 245 n. 74). Compare Prajñākaragupta (p. 637) and \Go{refOno}{Ono (1999}, p. 312 n. 33).}
\Note{4-275}{IV.275}{Compare \Go{refI25}{Inami (2025}, pp. 250 n. 78 and 270) on the further non-perception that would be needed.}
\Note{4-276}{IV.276}{Without a sign we can neither ascribe a particular thought to another person nor deny it. For anyatra we follow Manorathanandin’s contrast between two kinds of non-perception. \Go{refI26}{Inami (2026}, pp. 218 and 224 n. 1) takes it to mean “elsewhere,” beyond our sight. Where we read bādhyate, “is ruled out,” Prajñākaragupta’s text has vāryate, “is barred,” as in Pramāṇaviniścaya III.49 (quoted by Inami 2026, p. 254 n. 1).}
\Note{4-277}{IV.277}{Manorathanandin calls the first kind non-perception of what could be perceived. Dharmottara agrees on the parallel Pramāṇaviniścaya III.50 (\Go{refI26}{Inami 2026}, p. 228 n. 2). Manorathanandin himself invokes the cause and the pervading property to explain exclusion from dissimilar cases. Prajñākaragupta (p. 639) and Inami (2026, p. 229 n. 6) refer specifically to the cause and the pervading property in IV.260. We read niścitenaiva sādhane with Manorathanandin. Vibhūticandra’s marginal note (p. 510 n. 1) identifies what must be ascertained as the third mark of a reason. Inami (pp. 218 and 254 nn. 2–3) reports niścayenaiva sādhane, “in proving, through certainty alone,” from two manuscripts of Prajñākaragupta’s commentary. In his outline of the verses he follows a manuscript that has niścitenaiva sādhanāt, “for only what is certain can establish the point.” In his text of the commentary he prints niścayenaiva sādhanāt, combining “through certainty alone” with the latter ending.}
\Note{4-278}{IV.278}{One can say that the thing itself, its cause or a property it must have is not perceived. Or one can argue that there is no sensation of cold here because there is fire. The test is that cold disappears when fire comes, although all the conditions for cold are still present. See Manorathanandin and compare \Go{refI26}{Inami (2026}, pp. 234 n. 11 and 255).}
\Note{4-279}{IV.279}{The same word, dhruvabhāva, first means lasting forever and then happening without fail. In the last example there is a step in between. What is bound to happen needs nothing further to bring it about. Both commentators explain this pair. \Go{refI26}{Inami (2026}, pp. 241–242 n. 36 and 255 n. 14) reports another example in a manuscript of the verses. It also occurs in the Tarkarahasya, ed. Yaita, p. 61*, line 2. The reading kādācitkānapekṣavat pairs happening only sometimes with needing nothing further.}
\Note{4-280}{IV.280}{Manorathanandin gives the example of dye on cloth. The causes that produce cloth do not guarantee that it will be dyed. The second question supposes that the causes of the thing also produce a property called impermanence that then destroys it. We read samutthasya, “arising,” with both commentators and the Tibetan. Ono’s text asks about the presence of “a set of other causes.” For niyamaḥ, “fixed rule,” and a translation of IV.280–282 see Masamichi \Go{refS21}{Sakai (2021}, pp. 298–300 and 315).}
\Note{4-281}{IV.281}{The readings nāśakaḥ and nāśanaḥ both designate what destroys the thing. We follow the former with Manorathanandin. See \Go{refS21}{Sakai (2021}, p. 315) for the latter.}
\Note{4-282}{IV.282}{Manorathanandin asks what the supposed destroyer could contribute to the thing. Vibhūticandra draws the conclusion in the margin (p. 511 n. 1). There is no need to posit a cause of destruction. All the Sanskrit texts compared here repeat kaḥ syāt, “what could … be?” The Tibetan puts the second alternative as a condition, “if it contributes nothing.” \Go{refS21}{Sakai (2021}, pp. 300 and 315) supplies a condition in his Japanese translation while printing both questions in Sanskrit.}
\Note{4-283}{IV.283}{With Manorathanandin we read udbhūtanāśakaḥ of a thing whose destroyer has appeared. On the other side of the comparison, a thing perishable by nature need never wait for a destroyer. \Go{refS22}{Sakai (2022}, p. 272 n. 7 and p. 286 n. 8) reads udbhūtanāśanaḥ with a manuscript of Prajñākaragupta’s commentary and its printed text. He translates this as a thing that perishes as soon as it arises. In discussing Jayanta’s explanation he also considers the opponent’s example of a pot that perishes the moment a stick strikes it. The Tibetan speaks of it as on the point of perishing.}
\Note{4-284}{IV.284}{The objection treats the first moment like the second. In Manorathanandin’s explanation, to be perishable is to come into being and cease before another moment. \Go{refS22}{Sakai (2022}, pp. 272–273, especially p. 272 n. 10, and pp. 286–287) suggests that Prajñākaragupta takes “even for a moment” twice. If a thing need not wait even a moment to perish, it cannot exist even for a moment.}
\Note{4-285}{IV.285}{For the comparison “just as,” we follow the manuscript reading asambhavadvibaṃdheva reported by \Go{refS22}{Sakai (2022}, pp. 275 and 288 n. 30). The editions with both commentaries have ca, “and.” The Tibetan marks a comparison, and both commentators explain the full set of causes as an example. Manorathanandin applies the rule to perishing. Since a thing needs nothing further to perish, it lasts only a moment.}
\Reserve{21\baselineskip}
\Note{4-286}{IV.286}{We follow Ono’s electronic text, including paya iva, “like water,” which gives the last line its full seventeen syllables. The text with Manorathanandin and the Digital Sanskrit Buddhist Canon end at IV.285. Ānandavardhana quotes the stanza in the Dhvanyāloka, on III.40 in the electronic text, with tattvam, “reality,” for sāram, “heart.” He uses it to support attributing a preceding stanza to Dharmakīrti. Stanza 47 at the end of the commentary on the Vādanyāya attributed to Śāntarakṣita echoes the second line with sāram (p. 143). The last two lines there are different. Abhinavagupta’s Locana treats the present stanza as Dharmakīrti’s. The same word, avagāhana, suggests both understanding and plunging into water. The Locana says no one has even resolved to plunge in and hears a play on grāha, a water creature, in pratigrāhaka, “recipient.” Compare Prajñākaragupta’s own closing verses (p. 648, nos. 618 and 621) on who can grasp the teaching and who can receive a treasure of gems. \Go{refBal14}{Balcerowicz (2016}, p. 476 and n. 100), citing III.41, takes the third line to say what the teaching enables one to understand. The Bālapriyā and the Tibetan support the sense of a fitting recipient. We take svadehe to mean “in my own body.” It could also mean “in its own body.” The Tibetan compares the teaching to a river disappearing into the ocean and adds four lines of praise with no counterpart in this Sanskrit text.}

\bookmark[dest=terms,level=0]{Glossary}%
\PageHead{terms}{Glossary}{A guide to the vocabulary}
\Para{Look up a form in the index below. It leads to a short account of the choice of English, with one or more passages to test it against. Follow a verse number to the English and use the number there for the Sanskrit. The notes explain disputed readings.}
\Para{Related forms share an entry. Some occur only in compounds or in the wording that a commentator supplies. A verse may illustrate a distinction without using the headword. English equivalents are given in their simplest form. In the text a noun may become a verb or a phrase.}
\Para{The references in smaller type lead to studies and translations in English. Some treat the same passage, others the idea or a parallel use of the word. They make it possible to compare the choice made here with an alternative terminology. For the scope of each translation see \Go{earlier}{Earlier translations}.}
\Subhead{Index of Sanskrit forms}
\begingroup\fontsize{10.4}{14.8}\selectfont\RaggedRight
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}a}\hskip 3mm}
\mbox{\Go{g248}{aṃśa}}\quad
\mbox{\Go{g17}{akṣa}}\quad
\mbox{\Go{g262}{agni}}\quad
\mbox{\Go{g184}{ajñāna}}\quad
\mbox{\Go{g72}{aṇu}}\quad
\mbox{\Go{g72}{aṇutva}}\quad
\mbox{\Go{g131}{atiśaya}}\quad
\mbox{\Go{g116}{atīndriya}}\quad
\mbox{\Go{g27}{adarśana}}\quad
\mbox{\Go{g115}{adṛśya}}\quad
\mbox{\Go{g27}{adṛṣṭi}}\quad
\mbox{\Go{g217}{adhigati}}\quad
\mbox{\Go{g264}{adhiṣṭhātṛ}}\quad
\mbox{\Go{g10}{adhyavasāya}}\quad
\mbox{\Go{g46}{adhyāropa}}\quad
\mbox{\Go{g126}{anantarapratyaya}}\quad
\mbox{\Go{g141}{anapekṣa}}\quad
\mbox{\Go{g225}{anavasthā}}\quad
\mbox{\Go{g225}{anavasthiti}}\quad
\mbox{\Go{g137}{anitya}}\quad
\mbox{\Go{g26}{anupalabdhi}}\quad
\mbox{\Go{g26}{anupalambha}}\quad
\mbox{\Go{g26}{anupalambhana}}\quad
\mbox{\Go{g23}{anubhava}}\quad
\mbox{\Go{g269}{anubhāvya}}\quad
\mbox{\Go{g74}{anumā}}\quad
\mbox{\Go{g74}{anumāna}}\quad
\mbox{\Go{g108}{anaikāntika}}\quad
\mbox{\Go{g108}{anaikāntikatā}}\quad
\mbox{\Go{g47}{anyāpoha}}\quad
\mbox{\Go{g97}{anvaya}}\quad
\mbox{\Go{g141}{apekṣā}}\quad
\mbox{\Go{g47}{apoha}}\quad
\mbox{\Go{g194}{apauruṣeya}}\quad
\mbox{\Go{g60}{abhāva}}\quad
\mbox{\Go{g43}{abhijalpa}}\quad
\mbox{\Go{g41}{abhidhāna}}\quad
\mbox{\Go{g41}{abhidhāyaka}}\quad
\mbox{\Go{g41}{abhidheya}}\quad
\mbox{\Go{g52}{abhinna}}\quad
\mbox{\Go{g244}{abhiprāya}}\quad
\mbox{\Go{g250}{abhimata}}\quad
\mbox{\Go{g43}{abhilāpa}}\quad
\mbox{\Go{g51}{abheda}}\quad
\mbox{\Go{g155}{abhyāsa}}\quad
\mbox{\Go{g89}{abhyupagama}}\quad
\mbox{\Go{g247}{abhyupāya}}\quad
\mbox{\Go{g210}{artha}}\quad
\mbox{\Go{g4}{arthakriyā}}\quad
\mbox{\Go{g239}{arthāntara}}\quad
\mbox{\Go{g255}{arthāpatti}}\quad
\mbox{\Go{g256}{arhat}}\quad
\mbox{\Go{g35}{alāta}}\quad
\mbox{\Go{g212}{avabhāsa}}\quad
\mbox{\Go{g226}{avayava}}\quad
\mbox{\Go{g226}{avayavin}}\quad
\mbox{\Go{g10}{avasāya}}\quad
\mbox{\Go{g58}{avastu}}\quad
\mbox{\Go{g184}{avidyā}}\quad
\mbox{\Go{g101}{avinābhāva}}\quad
\mbox{\Go{g2}{avisaṃvāda}}\quad
\mbox{\Go{g2}{avisaṃvādin}}\quad
\mbox{\Go{g107}{avyabhicāra}}\quad
\mbox{\Go{g258}{aśaikṣa}}\quad
\mbox{\Go{g234}{asambandha}}\quad
\mbox{\Go{g70}{asādhāraṇa}}\quad
\mbox{\Go{g70}{asādhāraṇatā}}\quad
\mbox{\Go{g271}{asādhya}}\quad
\mbox{\Go{g87}{asiddha}}\quad
\mbox{\Go{g232}{ahrīka}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}ā}\hskip 3mm}
\mbox{\Go{g211}{ākāra}}\quad
\mbox{\Go{g192}{āgama}}\quad
\mbox{\Go{g93}{ācārya}}\quad
\mbox{\Go{g170}{ātman}}\quad
\mbox{\Go{g281}{ātmabhāva}}\quad
\mbox{\Go{g19}{ātmasaṃvitti}}\quad
\mbox{\Go{g19}{ātmasaṃvid}}\quad
\mbox{\Go{g173}{ātmīya}}\quad
\mbox{\Go{g132}{ādhāra}}\quad
\mbox{\Go{g201}{ānupūrvī}}\quad
\mbox{\Go{g196}{āpta}}\quad
\mbox{\Go{g196}{āptavāda}}\quad
\mbox{\Go{g212}{ābhāsa}}\quad
\mbox{\Go{g46}{āropa}}\quad
\mbox{\Go{g216}{ālambana}}\quad
\mbox{\Go{g133}{āśraya}}\quad
\mbox{\Go{g183}{āsrava}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}i}\hskip 3mm}
\mbox{\Go{g17}{indriya}}\quad
\mbox{\Go{g90}{iṣṭa}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}ī}\hskip 3mm}
\mbox{\Go{g190}{īśvara}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}u}\hskip 3mm}
\mbox{\Go{g106}{utpatti}}\quad
\mbox{\Go{g85}{udāharaṇa}}\quad
\mbox{\Go{g130}{upakāra}}\quad
\mbox{\Go{g130}{upakārin}}\quad
\mbox{\Go{g89}{upagama}}\quad
\mbox{\Go{g237}{upacāra}}\quad
\mbox{\Go{g34}{upaplava}}\quad
\mbox{\Go{g34}{upapluta}}\quad
\mbox{\Go{g280}{upalakṣaṇa}}\quad
\mbox{\Go{g25}{upalabdhi}}\quad
\mbox{\Go{g25}{upalambha}}\quad
\mbox{\Go{g123}{upādāna}}\quad
\mbox{\Go{g56}{upādhi}}\quad
\mbox{\Go{g247}{upāya}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}e}\hskip 3mm}
\mbox{\Go{g122}{eva}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}k}\hskip 3mm}
\mbox{\Go{g218}{karaṇa}}\quad
\mbox{\Go{g162}{karuṇā}}\quad
\mbox{\Go{g187}{karman}}\quad
\mbox{\Go{g36}{kalpanā}}\quad
\mbox{\Go{g149}{kāya}}\quad
\mbox{\Go{g219}{kāraka}}\quad
\mbox{\Go{g114}{kāraṇa}}\quad
\mbox{\Go{g113}{kārya}}\quad
\mbox{\Go{g265}{kāryasama}}\quad
\mbox{\Go{g275}{kṛtya}}\quad
\mbox{\Go{g162}{kṛpā}}\quad
\mbox{\Go{g32}{keśa}}\quad
\mbox{\Go{g138}{krama}}\quad
\mbox{\Go{g218}{kriyā}}\quad
\mbox{\Go{g181}{kleśa}}\quad
\mbox{\Go{g134}{kṣaṇa}}\quad
\mbox{\Go{g134}{kṣaṇika}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}kh}\hskip 3mm}
\mbox{\Go{g257}{khaḍga}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}g}\hskip 3mm}
\mbox{\Go{g240}{gati}}\quad
\mbox{\Go{g84}{gamaka}}\quad
\mbox{\Go{g84}{gamya}}\quad
\mbox{\Go{g227}{guṇa}}\quad
\mbox{\Go{g230}{gurutva}}\quad
\mbox{\Go{g209}{gocara}}\quad
\mbox{\Go{g237}{gauṇa}}\quad
\mbox{\Go{g230}{gaurava}}\quad
\mbox{\Go{g215}{graha}}\quad
\mbox{\Go{g215}{grahaṇa}}\quad
\mbox{\Go{g214}{grāhaka}}\quad
\mbox{\Go{g214}{grāhya}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}gh}\hskip 3mm}
\mbox{\Go{g261}{ghaṭa}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}c}\hskip 3mm}
\mbox{\Go{g164}{catuḥsatya}}\quad
\mbox{\Go{g145}{citta}}\quad
\mbox{\Go{g220}{citra}}\quad
\mbox{\Go{g246}{cintā}}\quad
\mbox{\Go{g145}{cetas}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}j}\hskip 3mm}
\mbox{\Go{g153}{janman}}\quad
\mbox{\Go{g260}{jāḍya}}\quad
\mbox{\Go{g66}{jāti}}\quad
\mbox{\Go{g208}{jātivāda}}\quad
\mbox{\Go{g208}{jātivādāvalepa}}\quad
\mbox{\Go{g147}{jñāna}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}t}\hskip 3mm}
\mbox{\Go{g15}{tattva}}\quad
\mbox{\Go{g106}{tadutpatti}}\quad
\mbox{\Go{g197}{tantra}}\quad
\mbox{\Go{g189}{tapas}}\quad
\mbox{\Go{g105}{tādātmya}}\quad
\mbox{\Go{g213}{tādrūpya}}\quad
\mbox{\Go{g161}{tāya}}\quad
\mbox{\Go{g161}{tāyin}}\quad
\mbox{\Go{g31}{timira}}\quad
\mbox{\Go{g231}{tulānati}}\quad
\mbox{\Go{g177}{tṛṣṇā}}\quad
\mbox{\Go{g31}{taimirika}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}d}\hskip 3mm}
\mbox{\Go{g162}{dayā}}\quad
\mbox{\Go{g24}{darśana}}\quad
\mbox{\Go{g188}{dīkṣā}}\quad
\mbox{\Go{g222}{dīpa}}\quad
\mbox{\Go{g165}{duḥkha}}\quad
\mbox{\Go{g115}{dṛśya}}\quad
\mbox{\Go{g85}{dṛṣṭānta}}\quad
\mbox{\Go{g24}{dṛṣṭi}}\quad
\mbox{\Go{g149}{deha}}\quad
\mbox{\Go{g152}{doṣa}}\quad
\mbox{\Go{g282}{dravatā}}\quad
\mbox{\Go{g282}{dravaśakti}}\quad
\mbox{\Go{g227}{dravya}}\quad
\mbox{\Go{g179}{dveṣa}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}dh}\hskip 3mm}
\mbox{\Go{g79}{dharma}}\quad
\mbox{\Go{g78}{dharmin}}\quad
\mbox{\Go{g260}{dhāndhya}}\quad
\mbox{\Go{g146}{dhī}}\quad
\mbox{\Go{g262}{dhūma}}\quad
\mbox{\Go{g40}{dhvani}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}n}\hskip 3mm}
\mbox{\Go{g277}{nañartha}}\quad
\mbox{\Go{g136}{naśvara}}\quad
\mbox{\Go{g102}{nāntarīyaka}}\quad
\mbox{\Go{g102}{nāntarīyakatā}}\quad
\mbox{\Go{g135}{nāśa}}\quad
\mbox{\Go{g137}{nitya}}\quad
\mbox{\Go{g122}{nipāta}}\quad
\mbox{\Go{g236}{nibandhana}}\quad
\mbox{\Go{g236}{nimitta}}\quad
\mbox{\Go{g104}{niyata}}\quad
\mbox{\Go{g104}{niyama}}\quad
\mbox{\Go{g168}{nirodha}}\quad
\mbox{\Go{g212}{nirbhāsa}}\quad
\mbox{\Go{g185}{nirmokṣa}}\quad
\mbox{\Go{g119}{nivṛtti}}\quad
\mbox{\Go{g9}{niścaya}}\quad
\mbox{\Go{g117}{niṣedha}}\quad
\mbox{\Go{g223}{nīla}}\quad
\mbox{\Go{g174}{nairātmya}}\quad
\mbox{\Go{g92}{nyāya}}\quad
\mbox{\Go{g254}{nyūnatā}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}p}\hskip 3mm}
\mbox{\Go{g76}{pakṣa}}\quad
\mbox{\Go{g270}{pakṣadoṣa}}\quad
\mbox{\Go{g94}{pakṣadharma}}\quad
\mbox{\Go{g199}{pada}}\quad
\mbox{\Go{g54}{paramārtha}}\quad
\mbox{\Go{g54}{paramārthasat}}\quad
\mbox{\Go{g75}{parārtha}\enspace\Go{g163}{2}}\quad
\mbox{\Go{g217}{pariccheda}}\quad
\mbox{\Go{g140}{pariṇāma}}\quad
\mbox{\Go{g116}{parokṣa}}\quad
\mbox{\Go{g238}{paryāya}}\quad
\mbox{\Go{g121}{paryudāsa}}\quad
\mbox{\Go{g153}{punarbhava}}\quad
\mbox{\Go{g195}{puruṣa}}\quad
\mbox{\Go{g221}{prakāśa}}\quad
\mbox{\Go{g191}{prakṛti}}\quad
\mbox{\Go{g77}{pratijñā}}\quad
\mbox{\Go{g240}{pratipatti}}\quad
\mbox{\Go{g103}{pratibandha}}\quad
\mbox{\Go{g212}{pratibhāsa}}\quad
\mbox{\Go{g268}{prativedana}}\quad
\mbox{\Go{g117}{pratiṣedha}}\quad
\mbox{\Go{g154}{pratisandhāna}}\quad
\mbox{\Go{g154}{pratisandhi}}\quad
\mbox{\Go{g240}{pratīti}}\quad
\mbox{\Go{g16}{pratyakṣa}}\quad
\mbox{\Go{g33}{pratyakṣābha}}\quad
\mbox{\Go{g29}{pratyabhijñāna}}\quad
\mbox{\Go{g125}{pratyaya}}\quad
\mbox{\Go{g55}{pratyavamarśa}}\quad
\mbox{\Go{g266}{pratyāsatti}}\quad
\mbox{\Go{g222}{pradīpa}}\quad
\mbox{\Go{g191}{pradhāna}}\quad
\mbox{\Go{g1}{pramāṇa}}\quad
\mbox{\Go{g5}{pramāṇatā}}\quad
\mbox{\Go{g6}{prameya}}\quad
\mbox{\Go{g272}{prayatnotthatā}}\quad
\mbox{\Go{g120}{pravṛtti}}\quad
\mbox{\Go{g91}{prasaṅga}}\quad
\mbox{\Go{g204}{prasiddha}}\quad
\mbox{\Go{g204}{prasiddhi}}\quad
\mbox{\Go{g150}{prāṇa}}\quad
\mbox{\Go{g150}{prāṇāpāna}}\quad
\mbox{\Go{g5}{prāmāṇya}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}ph}\hskip 3mm}
\mbox{\Go{g7}{phala}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}b}\hskip 3mm}
\mbox{\Go{g186}{bandha}}\quad
\mbox{\Go{g88}{bādhaka}}\quad
\mbox{\Go{g88}{bādhana}}\quad
\mbox{\Go{g88}{bādhā}}\quad
\mbox{\Go{g71}{bāhya}}\quad
\mbox{\Go{g249}{bīja}}\quad
\mbox{\Go{g146}{buddhi}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}bh}\hskip 3mm}
\mbox{\Go{g158}{bhagavat}}\quad
\mbox{\Go{g153}{bhava}}\quad
\mbox{\Go{g248}{bhāga}}\quad
\mbox{\Go{g59}{bhāva}}\quad
\mbox{\Go{g21}{bhāvanā}}\quad
\mbox{\Go{g52}{bhinna}}\quad
\mbox{\Go{g151}{bhūta}}\quad
\mbox{\Go{g51}{bheda}}\quad
\mbox{\Go{g11}{bhrānta}}\quad
\mbox{\Go{g11}{bhrānti}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}m}\hskip 3mm}
\mbox{\Go{g146}{mati}}\quad
\mbox{\Go{g18}{manas}}\quad
\mbox{\Go{g197}{mantra}}\quad
\mbox{\Go{g182}{mala}}\quad
\mbox{\Go{g259}{mahāmuni}}\quad
\mbox{\Go{g18}{mānasa}}\quad
\mbox{\Go{g169}{mārga}}\quad
\mbox{\Go{g279}{māṣaka}}\quad
\mbox{\Go{g251}{mithyā}}\quad
\mbox{\Go{g185}{mukti}}\quad
\mbox{\Go{g237}{mukhya}}\quad
\mbox{\Go{g6}{meya}}\quad
\mbox{\Go{g185}{mokṣa}}\quad
\mbox{\Go{g13}{moha}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}y}\hskip 3mm}
\mbox{\Go{g92}{yukti}}\quad
\mbox{\Go{g139}{yugapad}}\quad
\mbox{\Go{g20}{yogin}}\quad
\mbox{\Go{g129}{yogya}}\quad
\mbox{\Go{g129}{yogyatā}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}r}\hskip 3mm}
\mbox{\Go{g178}{rāga}}\quad
\mbox{\Go{g63}{rūpa}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}l}\hskip 3mm}
\mbox{\Go{g235}{lakṣaṇa}}\quad
\mbox{\Go{g157}{laṅghana}}\quad
\mbox{\Go{g83}{liṅga}}\quad
\mbox{\Go{g205}{loka}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}v}\hskip 3mm}
\mbox{\Go{g198}{varṇa}}\quad
\mbox{\Go{g58}{vastu}}\quad
\mbox{\Go{g200}{vākya}}\quad
\mbox{\Go{g42}{vācaka}}\quad
\mbox{\Go{g42}{vācya}}\quad
\mbox{\Go{g252}{vāda}}\quad
\mbox{\Go{g252}{vādin}}\quad
\mbox{\Go{g143}{vāsanā}}\quad
\mbox{\Go{g37}{vikalpa}}\quad
\mbox{\Go{g246}{vicāra}}\quad
\mbox{\Go{g246}{vicāraṇa}}\quad
\mbox{\Go{g50}{viccheda}}\quad
\mbox{\Go{g67}{vijāti}}\quad
\mbox{\Go{g67}{vijātīya}}\quad
\mbox{\Go{g148}{vijñāna}}\quad
\mbox{\Go{g118}{vidhāna}}\quad
\mbox{\Go{g118}{vidhi}}\quad
\mbox{\Go{g135}{vināśa}}\quad
\mbox{\Go{g96}{vipakṣa}}\quad
\mbox{\Go{g242}{viparīta}}\quad
\mbox{\Go{g242}{viparyaya}}\quad
\mbox{\Go{g34}{viplava}}\quad
\mbox{\Go{g180}{virakta}}\quad
\mbox{\Go{g180}{virāga}}\quad
\mbox{\Go{g110}{viruddha}}\quad
\mbox{\Go{g111}{viruddhāvyabhicārin}}\quad
\mbox{\Go{g112}{virodha}}\quad
\mbox{\Go{g45}{vivakṣā}}\quad
\mbox{\Go{g241}{viveka}}\quad
\mbox{\Go{g241}{vivekin}}\quad
\mbox{\Go{g69}{viśeṣa}}\quad
\mbox{\Go{g56}{viśeṣaṇa}}\quad
\mbox{\Go{g57}{viśeṣya}}\quad
\mbox{\Go{g209}{viṣaya}}\quad
\mbox{\Go{g3}{visaṃvāda}}\quad
\mbox{\Go{g193}{veda}}\quad
\mbox{\Go{g267}{vedaka}}\quad
\mbox{\Go{g22}{vedana}}\quad
\mbox{\Go{g267}{vedya}}\quad
\mbox{\Go{g180}{vairāgya}}\quad
\mbox{\Go{g68}{vyakti}}\quad
\mbox{\Go{g203}{vyaṅgya}}\quad
\mbox{\Go{g203}{vyañjaka}}\quad
\mbox{\Go{g98}{vyatireka}}\quad
\mbox{\Go{g98}{vyatirekitā}}\quad
\mbox{\Go{g274}{vyatirekin}}\quad
\mbox{\Go{g107}{vyabhicāra}}\quad
\mbox{\Go{g49}{vyavaccheda}}\quad
\mbox{\Go{g10}{vyavasāya}}\quad
\mbox{\Go{g245}{vyavasthā}}\quad
\mbox{\Go{g245}{vyavasthiti}}\quad
\mbox{\Go{g8}{vyavahāra}}\quad
\mbox{\Go{g100}{vyāpaka}}\quad
\mbox{\Go{g243}{vyāpāra}}\quad
\mbox{\Go{g99}{vyāpta}}\quad
\mbox{\Go{g99}{vyāpti}}\quad
\mbox{\Go{g100}{vyāpya}}\quad
\mbox{\Go{g48}{vyāvṛtta}}\quad
\mbox{\Go{g48}{vyāvṛtti}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}ś}\hskip 3mm}
\mbox{\Go{g128}{śakti}}\quad
\mbox{\Go{g38}{śabda}}\quad
\mbox{\Go{g276}{śabdārtha}}\quad
\mbox{\Go{g149}{śarīra}}\quad
\mbox{\Go{g159}{śāsana}}\quad
\mbox{\Go{g159}{śāstṛ}}\quad
\mbox{\Go{g14}{śāstra}}\quad
\mbox{\Go{g175}{śūnyatā}}\quad
\mbox{\Go{g109}{śeṣavat}}\quad
\mbox{\Go{g258}{śaikṣa}}\quad
\mbox{\Go{g273}{śrāvaṇatva}}\quad
\mbox{\Go{g39}{śruti}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}s}\hskip 3mm}
\mbox{\Go{g44}{saṃketa}}\quad
\mbox{\Go{g233}{saṃkhyā}}\quad
\mbox{\Go{g263}{saṃniveśa}}\quad
\mbox{\Go{g229}{saṃyoga}}\quad
\mbox{\Go{g2}{saṃvādin}}\quad
\mbox{\Go{g22}{saṃvitti}}\quad
\mbox{\Go{g22}{saṃvid}}\quad
\mbox{\Go{g53}{saṃvṛti}}\quad
\mbox{\Go{g22}{saṃvedana}}\quad
\mbox{\Go{g12}{saṃśaya}}\quad
\mbox{\Go{g142}{saṃskāra}}\quad
\mbox{\Go{g263}{saṃsthāna}}\quad
\mbox{\Go{g245}{saṃsthiti}}\quad
\mbox{\Go{g139}{sakṛt}}\quad
\mbox{\Go{g171}{satkāyadarśana}}\quad
\mbox{\Go{g171}{satkāyadṛṣṭi}}\quad
\mbox{\Go{g61}{sattā}}\quad
\mbox{\Go{g61}{sattva}}\quad
\mbox{\Go{g172}{sattvadarśana}}\quad
\mbox{\Go{g172}{sattvadṛṣṭi}}\quad
\mbox{\Go{g251}{satya}}\quad
\mbox{\Go{g164}{satyacatuṣṭaya}}\quad
\mbox{\Go{g144}{santāna}}\quad
\mbox{\Go{g12}{sandeha}}\quad
\mbox{\Go{g154}{sandhi}}\quad
\mbox{\Go{g95}{sapakṣa}}\quad
\mbox{\Go{g126}{samanantara}}\quad
\mbox{\Go{g44}{samaya}}\quad
\mbox{\Go{g228}{samavāya}}\quad
\mbox{\Go{g278}{samavāyi kāraṇam}}\quad
\mbox{\Go{g46}{samāropa}}\quad
\mbox{\Go{g234}{sambandha}}\quad
\mbox{\Go{g279}{sarṣapa}}\quad
\mbox{\Go{g124}{sahakārin}}\quad
\mbox{\Go{g224}{sahasaṃvitti}}\quad
\mbox{\Go{g53}{sāṃvṛta}}\quad
\mbox{\Go{g156}{sātmatā}}\quad
\mbox{\Go{g156}{sātmatva}}\quad
\mbox{\Go{g156}{sātmībhāva}}\quad
\mbox{\Go{g156}{sātmya}}\quad
\mbox{\Go{g218}{sādhakatama}}\quad
\mbox{\Go{g81}{sādhana}}\quad
\mbox{\Go{g80}{sādhya}}\quad
\mbox{\Go{g127}{sāmagrī}}\quad
\mbox{\Go{g128}{sāmarthya}}\quad
\mbox{\Go{g66}{sāmānya}}\quad
\mbox{\Go{g65}{sāmānyalakṣaṇa}}\quad
\mbox{\Go{g213}{sārūpya}}\quad
\mbox{\Go{g87}{siddha}}\quad
\mbox{\Go{g253}{siddhānta}}\quad
\mbox{\Go{g166}{sukha}}\quad
\mbox{\Go{g160}{sugata}}\quad
\mbox{\Go{g279}{suvarṇa}}\quad
\mbox{\Go{g167}{skandha}}\quad
\mbox{\Go{g245}{sthiti}}\quad
\mbox{\Go{g73}{sthūla}}\quad
\mbox{\Go{g207}{snāna}}\quad
\mbox{\Go{g176}{sneha}}\quad
\mbox{\Go{g30}{spaṣṭa}}\quad
\mbox{\Go{g30}{sphuṭa}}\quad
\mbox{\Go{g202}{sphoṭa}}\quad
\mbox{\Go{g28}{smṛti}}\quad
\mbox{\Go{g67}{svajāti}}\quad
\mbox{\Go{g62}{svabhāva}}\quad
\mbox{\Go{g63}{svarūpa}}\quad
\mbox{\Go{g206}{svarga}}\quad
\mbox{\Go{g64}{svalakṣaṇa}}\quad
\mbox{\Go{g19}{svavid}}\quad
\mbox{\Go{g19}{svasaṃvitti}}\quad
\mbox{\Go{g19}{svasaṃvid}}\quad
\mbox{\Go{g19}{svasaṃvedana}}\quad
\mbox{\Go{g75}{svārtha}}\quad
\par\addvspace{4pt}\leavevmode\llap{\textbf{\color{Ochre}h}\hskip 3mm}
\mbox{\Go{g82}{hetu}}\quad
\mbox{\Go{g86}{hetvābhāsa}}\quad
\par\endgroup\clearpage\renewcommand{\RightName}{Glossary\qquad\Go{terms}{Index of forms}}
\bookmark[dest=g248,level=1]{a   a\unichar{7747}\unichar{347}a}%
\Gloss{248}{\SA{अंश}\allowbreak\hskip .5em\relax \SA{भाग}}{aṃśa, bhāga}{part, aspect}{What could be left unseen when we see a thing? A further question is what aspect of it we can put into words.}{\Go{en1-43}{I.43}\enspace \Go{en3-167}{III.167}\enspace \Go{en3-170}{III.170}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 195}}
\Gloss{72}{\SA{अणु}\allowbreak\hskip .5em\relax \SA{अणुत्व}}{aṇu, aṇutva}{atom, minute}{Could atoms too small to see separately explain why we see something extended? One proposal gives them a special capacity when other atoms are present.}{\Go{en2-86}{II.86}\enspace \Go{en3-196}{III.196}\enspace \Go{en3-321}{III.321}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 34}}
\Gloss{131}{\SA{अतिशय}}{atiśaya}{distinguishing feature, something more, increase}{A difference can be what makes us act differently, as when we choose curds over a camel. Paired with a decrease, the word means an increase.}{\Go{en1-161}{I.161}\enspace \Go{en1-182}{I.182}\enspace \Go{en1-183}{I.183}\enspace \Go{en1-220}{I.220}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 418}}
\Gloss{116}{\SA{अतीन्द्रिय}\allowbreak\hskip .5em\relax \SA{परोक्ष}}{atīndriya, parokṣa}{beyond the senses, out of sight}{Smoke can make a fire known even if it is out of sight. A thing beyond the senses for which we also lack a sign presents a different difficulty.}{\Go{en1-199}{I.199}\enspace \Go{en2-132}{II.132}\enspace \Go{en3-61}{III.61}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 453}}
\Gloss{27}{\SA{अदर्शन}\allowbreak\hskip .5em\relax \SA{अदृष्टि}}{adarśana, adṛṣṭi}{not seeing}{Mere failure to see a counterexample leaves open whether one is possible.}{\Go{en1-13}{I.13}\enspace \Go{en1-31}{I.31}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 87}}
\Gloss{264}{\SA{अधिष्ठातृ}}{adhiṣṭhātṛ}{someone who directs, what governs}{The example starts with a person directing work. When the discussion turns to the self the issue is what could govern the course of events.}{\Go{en2-11}{II.11}\enspace \Go{en2-177}{II.177}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 84}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 17}}
\Gloss{225}{\SA{अनवस्था}\allowbreak\hskip .5em\relax \SA{अनवस्थिति}}{anavasthā, anavasthiti}{infinite regress, going on without end}{Suppose we need an inference to establish the example in a proof. If that inference requires another example needing the same kind of proof, we will have to go on without end.}{\Go{en2-24}{II.24}\enspace \Go{en3-474}{III.474}\enspace \Go{en4-217}{IV.217}\enspace \Go{en3-473}{III.473}\enspace\textperiodcentered\enspace \Go{refSt22}{Steinkellner (2022), p. xxxvi}}
\Gloss{26}{\SA{अनुपलब्धि}\allowbreak\hskip .5em\relax \SA{अनुपलम्भ}\allowbreak\hskip .5em\relax \SA{अनुपलम्भन}}{anupalabdhi, anupalambha, anupalambhana}{non-perception}{A ground for inferring absence when what we fail to perceive would have been perceptible. The chapters distinguish several ways this reasoning can work.}{\Go{en1-3}{I.3}\enspace \Go{en1-4}{I.4}\enspace \Go{en1-30}{I.30}\enspace \Go{en4-260}{IV.260}\enspace \Go{en4-261}{IV.261}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 345}}
\Gloss{23}{\SA{अनुभव}}{anubhava}{experience}{What it is to undergo a cognition. Experience is common to cognitions even though their objects differ.}{\Go{en3-302}{III.302}\enspace \Go{en3-326}{III.326}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 370}}
\Gloss{269}{\SA{अनुभाव्य}}{anubhāvya}{what is experienced}{If an experience required a second experience to make it known, what would make the second known? The argument ends by letting the first shine of itself.}{\Go{en3-327}{III.327}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 571}\enspace\textperiodcentered\enspace \Go{refKe}{Kellner, p. 196}}
\Gloss{74}{\SA{अनुमान}\allowbreak\hskip .5em\relax \SA{अनुमा}}{anumāna, anumā}{inference}{We know something about a subject from a sign connected with what we seek to prove. Smoke, for example, can tell us of a fire out of sight.}{\Go{en3-62}{III.62}\enspace \Go{en4-2}{IV.2}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 68}}
\Gloss{108}{\SA{अनैकान्तिक}\allowbreak\hskip .5em\relax \SA{अनैकान्तिकता}}{anaikāntika, anaikāntikatā}{inconclusive}{Even a full set of causes can leave us in doubt whether the effect will actually occur. We can grant the capacity to produce an effect while allowing that something may intervene.}{\Go{en1-7}{I.7}\enspace \Go{en1-8}{I.8}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 80}}
\Gloss{97}{\SA{अन्वय}}{anvaya}{co-presence}{A reason occurs in cases like the one to be proved. The restriction to such cases is crucial. When we know the connection, stating co-presence can call co-absence to mind.}{\Go{en1-28}{I.28}\enspace \Go{en1-290}{I.290}\enspace \Go{en4-220}{IV.220}\enspace\textperiodcentered\enspace \Go{refIw}{Iwata, p. 236}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 156}}
\Gloss{141}{\SA{अपेक्षा}\allowbreak\hskip .5em\relax \SA{अनपेक्ष}}{apekṣā, anapekṣa}{dependence, depending on nothing else}{A thing may have to wait for something else before it acts. Why should there be any delay if it needs nothing further?}{\Go{en1-194}{I.194}\enspace \Go{en2-9}{II.9}\enspace \Go{en4-283}{IV.283}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 26}}
\Gloss{47}{\SA{अपोह}\allowbreak\hskip .5em\relax \SA{अन्यापोह}}{apoha, anyāpoha}{exclusion, exclusion of what is other}{A word such as “cow” sets what it applies to apart from what is other than a cow. A sign, too, settles a question by ruling something out.}{\Go{en1-47}{I.47}\enspace \Go{en1-113}{I.113}\enspace \Go{en3-164}{III.164}\enspace \Go{en3-169}{III.169}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 65}}
\Gloss{194}{\SA{अपौरुषेय}}{apauruṣeya}{made by no person}{An argument for the truth of the Veda traces false speech to faults in people. If nobody composed the words, could there still be a source of error?}{\Go{en1-224}{I.224}\enspace \Go{en1-226}{I.226}\enspace \Go{en1-239}{I.239}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 175}}
\Gloss{60}{\SA{अभाव}}{abhāva}{absence, nonexistence}{To say that a pot is absent rules out a pot. What form could the absence itself present? The question matters for what words can convey.}{\Go{en1-185}{I.185}\enspace \Go{en3-65}{III.65}\enspace\textperiodcentered\enspace \Go{refSa}{Sakai (2011–2012), p. 199}}
\Gloss{41}{\SA{अभिधान}\allowbreak\hskip .5em\relax \SA{अभिधायक}\allowbreak\hskip .5em\relax \SA{अभिधेय}}{abhidhāna, abhidhāyaka, abhidheya}{expression, what expresses, what is expressed}{We assign expressions to things so that someone who understands can act. What the word expresses need not itself be a thing capable of acting.}{\Go{en1-93}{I.93}\enspace \Go{en3-11}{III.11}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 58}}
\Gloss{244}{\SA{अभिप्राय}}{abhiprāya}{what someone means, intention}{Understanding a word can tell us what the speaker means. We may still have to ask whether things are as the speaker says.}{\Go{en1-213}{I.213}\enspace \Go{en2-1}{II.1}\enspace \Go{en2-6}{II.6}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 57}}
\Gloss{250}{\SA{अभिमत}}{abhimata}{taken to be}{We can treat two things as distinct and still assign them roles, such as agent and instrument, that depend on how we describe an action.}{\Go{en3-319}{III.319}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 64}}
\Gloss{43}{\SA{अभिलाप}\allowbreak\hskip .5em\relax \SA{अभिजल्प}}{abhilāpa, abhijalpa}{speech, words within the mind}{We can put a pleasure into words. The awareness of the pleasure itself does not have to come with words.}{\Go{en2-91}{II.91}\enspace \Go{en3-249}{III.249}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 526}}
\Gloss{155}{\SA{अभ्यास}}{abhyāsa}{practice, repetition}{Repeated effort can improve a jump. Does the example show that the cultivation of compassion must also have a limit? That is what the argument tests.}{\Go{en2-34}{II.34}\enspace \Go{en2-120}{II.120}\enspace \Go{en2-131}{II.131}\enspace\textperiodcentered\enspace \Go{refEl18}{Eltschinger (2011), p. 46}}
\Gloss{89}{\SA{अभ्युपगम}\allowbreak\hskip .5em\relax \SA{उपगम}}{abhyupagama, upagama}{acceptance, what one accepts}{Committing oneself to the point under discussion and accepting the whole contents of a treatise are different acts. What has the disputant actually granted?}{\Go{en4-5}{IV.5}\enspace \Go{en4-43}{IV.43}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 227}}
\Gloss{210}{\SA{अर्थ}}{artha}{thing, object, meaning, purpose}{What a speaker means can differ from how things stand. At IV.13 forms of this one word do three jobs, naming a real thing, expressing a purpose and saying what we establish from what.}{\Go{en2-2}{II.2}\enspace \Go{en3-320}{III.320}\enspace \Go{en4-13}{IV.13}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 74}}
\Gloss{4}{\SA{अर्थक्रिया}}{arthakriyā}{effective action}{The work a thing can do. A jewel can serve a purpose for which the glow of a lamp is useless, even when both look alike at a distance.}{\Go{en2-1}{II.1}\enspace \Go{en3-3}{III.3}\enspace \Go{en3-57}{III.57}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 533}}
\Gloss{239}{\SA{अर्थान्तर}}{arthāntara}{another thing, a separate thing}{Suppose the destruction of a piece of wood were a thing produced alongside it. What would keep us from seeing the wood after the fire?}{\Go{en1-71}{I.71}\enspace \Go{en1-269}{I.269}\enspace \Go{en2-161}{II.161}\enspace\textperiodcentered\enspace \Go{refSa}{Sakai (2011–2012), p. 196}}
\Gloss{255}{\SA{अर्थापत्ति}}{arthāpatti}{what follows from what was said}{Once we know the connection, stating co-presence can remind us of co-absence and conversely. This is what “follows” here.}{\Go{en1-28}{I.28}\enspace\textperiodcentered\enspace \Go{refGH08}{Gillon and Hayes, draft, p. 16}\enspace\textperiodcentered\enspace \Go{refIw}{Iwata, p. 236}}
\Gloss{256}{\SA{अर्हत्}}{arhat}{arhat}{One who has put an end to the afflictions that would lead to another birth. The dispute concerns what, if anything, can follow such a person’s last thought.}{\Go{en2-45}{II.45}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 16}\enspace\textperiodcentered\enspace \Go{refEl18}{Eltschinger (2011), p. 53}}
\Gloss{35}{\SA{अलात}}{alāta}{firebrand}{A burning stick spun quickly looks like a circle of fire. Does the mind join several glimpses together, or does the eye already present the circle?}{\Go{en3-135}{III.135}\enspace \Go{en3-140}{III.140}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 128}}
\Gloss{226}{\SA{अवयविन्}\allowbreak\hskip .5em\relax \SA{अवयव}}{avayavin, avayava}{whole, part}{Is a cloth one more thing over and above its threads? This is the sense of “whole” at issue when the threads and the cloth go on the scales.}{\Go{en4-152}{IV.152}\enspace \Go{en4-153}{IV.153}\enspace \Go{en4-154}{IV.154}\enspace\textperiodcentered\enspace \Go{refYo24}{Yokoyama (2024), p. 1085}}
\Gloss{184}{\SA{अविद्या}\allowbreak\hskip .5em\relax \SA{अज्ञान}}{avidyā, ajñāna}{ignorance}{In the argument about the self, ignorance has an object. It consists in taking something the wrong way.}{\Go{en1-222}{I.222}\enspace \Go{en2-189}{II.189}\enspace \Go{en2-213}{II.213}\enspace \Go{en2-214}{II.214}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 3}}
\Gloss{101}{\SA{अविनाभाव}}{avinābhāva}{one cannot occur without the other}{A sign cannot occur without what it indicates. The connection must rest on causation or on the nature of the thing. Seeing two things together cannot by itself give us the rule.}{\Go{en1-1}{I.1}\enspace \Go{en1-2}{I.2}\enspace \Go{en1-31}{I.31}\enspace\textperiodcentered\enspace \Go{refSt09}{Steinkellner (2009), p. 196}}
\Gloss{2}{\SA{अविसंवादिन्}\allowbreak\hskip .5em\relax \SA{अविसंवाद}\allowbreak\hskip .5em\relax \SA{संवादिन्}}{avisaṃvādin, avisaṃvāda, saṃvādin}{not deceiving, bearing out}{In acting on what we have learned, we obtain what the cognition led us to expect. Words can bear us out about what a speaker means even when things stand otherwise.}{\Go{en2-1}{II.1}\enspace \Go{en2-2}{II.2}\enspace \Go{en3-69}{III.69}\enspace \Go{en3-286}{III.286}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 33}}
\Gloss{70}{\SA{असाधारण}\allowbreak\hskip .5em\relax \SA{असाधारणता}}{asādhāraṇa, asādhāraṇatā}{unshared}{A reason is unshared when we cannot point to another case that has it. Whether the disputant will grant an example matters here.}{\Go{en4-114}{IV.114}\enspace \Go{en4-120}{IV.120}\enspace \Go{en4-122}{IV.122}\enspace\textperiodcentered\enspace \Go{refIw}{Iwata, p. 246}}
\Gloss{271}{\SA{असाध्य}}{asādhya}{dissimilar case}{A case lacking the property to be proved. The contrast is with a similar case, in which that property is present.}{\Go{en4-219}{IV.219}\enspace \Go{en4-220}{IV.220}\enspace \Go{en4-222}{IV.222}\enspace\textperiodcentered\enspace \Go{refOno}{Ono (1999), p. 310}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 130}}
\Gloss{232}{\SA{अह्रीक}}{ahrīka}{the shameless ones}{Dharmakīrti uses this taunt for the people he is arguing against. Manorathanandin identifies them as the Digambara Jainas. The example of the camel and the curds gives Dharmakīrti’s account of their claim.}{\Go{en1-181}{I.181}\enspace \Go{en1-182}{I.182}\enspace\textperiodcentered\enspace \Go{refBal}{Balcerowicz, preprint, §1.1}}
\bookmark[dest=g211,level=1]{\unichar{257}   \unichar{257}k\unichar{257}ra}%
\Gloss{211}{\SA{आकार}}{ākāra}{form, aspect}{What form does a thing take in cognition? A different use distinguishes sixteen mistaken aspects superimposed on the four truths from the aspects that accord with them.}{\Go{en2-271}{II.271}\enspace \Go{en3-334}{III.334}\enspace \Go{en3-367}{III.367}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 41}}
\Gloss{192}{\SA{आगम}}{āgama}{scripture, teaching}{What a speaker means and how things are can come apart. A teaching is tested against perception and inference, and the absence of a reason to reject it still leaves limits on what we know.}{\Go{en1-213}{I.213}\enspace \Go{en1-214}{I.214}\enspace \Go{en1-215}{I.215}\enspace \Go{en4-3}{IV.3}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 57}}
\Gloss{93}{\SA{आचार्य}}{ācārya}{teacher, the Master}{At II.186 the teachers who offer a reason for taking desire to cause birth are about to face an objection. Elsewhere “the Master” supplies Dignāga’s name when the Sanskrit leaves the person implicit.}{\Go{en2-186}{II.186}\enspace \Go{en1-15}{I.15}\enspace \Go{en4-28}{IV.28}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 155}}
\Gloss{170}{\SA{आत्मन्}}{ātman}{self, itself, nature}{In the debate over a self, who is supposed to act and enjoy the result? In compounds the word can simply pick out what a thing itself is.}{\Go{en2-191}{II.191}\enspace \Go{en2-217}{II.217}\enspace \Go{en2-219}{II.219}\enspace \Go{en3-329}{III.329}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 160}}
\Gloss{281}{\SA{आत्मभाव}}{ātmabhāva}{living individual}{The word here covers the living person whose breathing, desires and cognitions have just been discussed. It leaves open the very question at issue, whether a separate self is needed to account for them.}{\Go{en4-216}{IV.216}\enspace \Go{en4-217}{IV.217}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 270}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 130}}
\Gloss{173}{\SA{आत्मीय}}{ātmīya}{one’s own, belonging to the self}{When someone gives up a limb to save a life, what has happened to the sense that it is “mine”? The example separates attachment to a particular part from attachment to oneself.}{\Go{en2-227}{II.227}\enspace \Go{en2-255}{II.255}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 218}}
\Gloss{132}{\SA{आधार}}{ādhāra}{support}{What does a bowl do for the fruit it holds? On the account in I.144 it helps produce the next moment of the fruit in the same place.}{\Go{en1-144}{I.144}\enspace \Go{en2-66}{II.66}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 67}}
\Gloss{201}{\SA{आनुपूर्वी}}{ānupūrvī}{order, sequence}{The speaker intends to utter the sounds in a certain order. The hearer hears one, remembers it and hears the next. Can that order be something fixed quite apart from them?}{\Go{en1-259}{I.259}\enspace \Go{en1-268}{I.268}\enspace \Go{en1-304}{I.304}\enspace\textperiodcentered\enspace \Go{refSepL}{Deshpande, §2}}
\Gloss{196}{\SA{आप्त}\allowbreak\hskip .5em\relax \SA{आप्तवाद}}{āpta, āptavāda}{someone we can rely on, that person’s word}{In IV.93 we take speakers, including ourselves, to speak from certainty about what is real. At I.216 the question is how far trust earned in one matter can extend to another.}{\Go{en1-216}{I.216}\enspace \Go{en4-93}{IV.93}\enspace\textperiodcentered\enspace \Go{refSepE}{Phillips and Vaidya, §6}}
\Gloss{216}{\SA{आलम्बन}}{ālambana}{object, what a cognition rests on}{Saying that a cognition is about pain leaves open whether the cognition itself hurts. At III.459 the relation to the object is explained by resemblance.}{\Go{en3-458}{III.458}\enspace \Go{en3-459}{III.459}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 97}}
\Gloss{133}{\SA{आश्रय}}{āśraya}{basis, support}{What does something depend on? If we take the body to be the basis of the mind, how could practice continue when that body dies? This is the objection at II.34.}{\Go{en2-18}{II.18}\enspace \Go{en2-34}{II.34}\enspace \Go{en2-74}{II.74}\enspace\textperiodcentered\enspace \Go{refHay}{Hayes (2004), p. 38}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 71}}
\Gloss{183}{\SA{आस्रव}}{āsrava}{defilement}{Could practice remove a defilement entirely? I.220 asks what might happen in someone who has made the opposing state second nature.}{\Go{en1-220}{I.220}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 10}}
\bookmark[dest=g17,level=1]{i   indriya}%
\Gloss{17}{\SA{इन्द्रिय}\allowbreak\hskip .5em\relax \SA{अक्ष}}{indriya, akṣa}{sense, sense faculty}{What enables us to see, hear and so on. In the example of the five senses, attention can shift even though all five still have their objects before them.}{\Go{en3-125}{III.125}\enspace \Go{en3-136}{III.136}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 75}}
\Gloss{90}{\SA{इष्ट}}{iṣṭa}{intended, wanted, accepted}{A disputant can intend more than the words say. The setting of the debate may tell us what that person takes on.}{\Go{en4-28}{IV.28}\enspace \Go{en4-29}{IV.29}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 155}}
\bookmark[dest=g190,level=1]{\unichar{299}   \unichar{299}\unichar{347}vara}%
\Gloss{190}{\SA{ईश्वर}}{īśvara}{God, lord}{In the argument about the origin of suffering, God is one proposed permanent cause. In IV.46 the force of the same word comes out in “lording it over” a disputant.}{\Go{en2-183}{II.183}\enspace \Go{en4-46}{IV.46}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 76}}
\bookmark[dest=g130,level=1]{u   upak\unichar{257}ra}%
\Gloss{130}{\SA{उपकार}\allowbreak\hskip .5em\relax \SA{उपकारिन्}}{upakāra, upakārin}{help, what helps}{To help a thing is to make some difference to it. What help could something permanent receive, if nothing about it could change?}{\Go{en1-52}{I.52}\enspace \Go{en1-144}{I.144}\enspace \Go{en2-74}{II.74}\enspace\textperiodcentered\enspace \Go{refSt22}{Steinkellner (2022), p. xxxvi}}
\Gloss{34}{\SA{उपप्लव}\allowbreak\hskip .5em\relax \SA{विप्लव}\allowbreak\hskip .5em\relax \SA{उपप्लुत}}{upaplava, viplava, upapluta}{disturbance, distortion}{What makes a cognition present something otherwise than it is. The examples extend from a fright or a dream to the appearance of a division within cognition.}{\Go{en3-212}{III.212}\enspace \Go{en3-218}{III.218}\enspace \Go{en3-282}{III.282}\enspace \Go{en3-361}{III.361}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 27}}
\Gloss{280}{\SA{उपलक्षण}}{upalakṣaṇa}{one example standing for others}{The scale fails to register any extra weight. This one observation stands for a whole set of tests, one for each quality and its corresponding sense.}{\Go{en4-162}{IV.162}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 81}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 19}}
\Gloss{25}{\SA{उपलब्धि}\allowbreak\hskip .5em\relax \SA{उपलम्भ}}{upalabdhi, upalambha}{perceiving, being perceived}{Where something would be evident if present, perceiving it supplies the test of its presence.}{\Go{en4-263}{IV.263}\enspace \Go{en1-4}{I.4}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 98}}
\Gloss{123}{\SA{उपादान}}{upādāna}{material cause}{What an effect continues from. One moment of consciousness may stand in this relation to the next. The word “material” here says nothing about whether the cause is physical.}{\Go{en2-61}{II.61}\enspace \Go{en2-164}{II.164}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 350}}
\Gloss{56}{\SA{उपाधि}\allowbreak\hskip .5em\relax \SA{विशेषण}}{upādhi, viśeṣaṇa}{qualification, qualifier}{The qualifier is the feature by which we pick something out. In “a blue lotus,” blue qualifies the lotus.}{\Go{en1-52}{I.52}\enspace \Go{en3-145}{III.145}\enspace \Go{en4-191}{IV.191}\enspace \Go{en4-192}{IV.192}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 328}}
\Gloss{247}{\SA{उपाय}\allowbreak\hskip .5em\relax \SA{अभ्युपाय}}{upāya, abhyupāya}{means, what one accepts}{Compassion leads someone to seek the means of ending suffering. In a debate, a claim one has accepted can count against another claim one makes.}{\Go{en2-132}{II.132}\enspace \Go{en2-138}{II.138}\enspace \Go{en4-92}{IV.92}\enspace \Go{en4-101}{IV.101}\enspace\textperiodcentered\enspace \Go{refPe}{Pecchia, p. 178}}
\bookmark[dest=g162,level=1]{k   karu\unichar{7751}\unichar{257}}%
\Gloss{162}{\SA{करुणा}\allowbreak\hskip .5em\relax \SA{कृपा}\allowbreak\hskip .5em\relax \SA{दया}}{karuṇā, kṛpā, dayā}{compassion}{The wish to free others from suffering and its cause. The argument asks both how practice can foster compassion and how it can persist without the attachment that gives rise to desire.}{\Go{en2-34}{II.34}\enspace \Go{en2-129}{II.129}\enspace \Go{en2-131}{II.131}\enspace \Go{en2-195}{II.195}\enspace\textperiodcentered\enspace \Go{refPe}{Pecchia, p. 168}}
\Gloss{187}{\SA{कर्मन्}}{karman}{karma, action, object of an action}{An act can bear fruit long after it is done. “Karma” marks that discussion. The analysis of knowing uses the same Sanskrit word first for an action and then for what the action concerns.}{\Go{en2-190}{II.190}\enspace \Go{en2-272}{II.272}\enspace \Go{en3-301}{III.301}\enspace \Go{en3-302}{III.302}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 47}}
\Gloss{36}{\SA{कल्पना}}{kalpanā}{conception}{A cognition counts as conception insofar as it grasps what a word means. Does a baby lack conception because it has yet to learn our conventions? Dharmakīrti puts this view to the test.}{\Go{en3-123}{III.123}\enspace \Go{en3-141}{III.141}\enspace \Go{en3-142}{III.142}\enspace \Go{en3-143}{III.143}\enspace \Go{en3-287}{III.287}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 56}}
\Gloss{219}{\SA{कारक}}{kāraka}{factor in an action}{The person acting, the instrument and what is acted on all have roles in an action. Can we distinguish roles even when we have only one thing?}{\Go{en3-311}{III.311}\enspace \Go{en3-318}{III.318}\enspace \Go{en3-319}{III.319}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 47}}
\Gloss{114}{\SA{कारण}}{kāraṇa}{cause}{From a cause we may infer that an effect can arise. To tell whether it will arise we must consider what else is needed and what might get in the way.}{\Go{en1-2}{I.2}\enspace \Go{en1-7}{I.7}\enspace \Go{en1-8}{I.8}\enspace \Go{en1-31}{I.31}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 84}}
\Gloss{113}{\SA{कार्य}}{kārya}{effect}{An effect tells us about its cause only so far as the effect cannot arise without that feature of the cause. Smoke can show that there is fire without telling us everything about the fire.}{\Go{en1-2}{I.2}\enspace \Go{en1-34}{I.34}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 548}}
\Gloss{265}{\SA{कार्यसम}}{kāryasama}{the same as an effect}{A name for a faulty reply. If every effect has the feature at issue, differences between the things that count as effects do nothing to defeat the inference.}{\Go{en2-14}{II.14}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 80}}
\Gloss{275}{\SA{कृत्य}}{kṛtya}{gerundive ending}{The ending of sādhya gives the sense “to be proved.” Does it tell us whether the speaker must prove it now or later? The verse denies that this ending fixes a time.}{\Go{en4-164}{IV.164}\enspace\textperiodcentered\enspace \Go{refGram}{Vyākaraṇa-praveśaḥ, pp. 169–170}}
\Gloss{32}{\SA{केश}}{keśa}{hairs}{What someone with an eye disorder may seem to see. The example tests the claim that there are just two kinds of objects of knowledge.}{\Go{en3-1}{III.1}\enspace \Go{en3-7}{III.7}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 143}}
\Gloss{138}{\SA{क्रम}}{krama}{order, sequence, one after another}{Speech sounds occur in a certain order. The same word raises a question about perception. Could a series of rapid perceptions make several things seem to appear together?}{\Go{en1-240}{I.240}\enspace \Go{en3-198}{III.198}\enspace \Go{en3-485}{III.485}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 175}}
\Gloss{218}{\SA{क्रिया}\allowbreak\hskip .5em\relax \SA{करण}\allowbreak\hskip .5em\relax \SA{साधकतम}}{kriyā, karaṇa, sādhakatama}{action, instrument, most effective means}{Many factors contribute to an action. Which counts as the instrument? Here the last factor that makes this particular action the one it is takes that role.}{\Go{en3-301}{III.301}\enspace \Go{en3-311}{III.311}\enspace \Go{en3-318}{III.318}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 47}}
\Gloss{181}{\SA{क्लेश}}{kleśa}{affliction}{The faults that bind us are afflictions. In the dispute over austerities, the question is how much suffering one would have to undergo to exhaust the effects of earlier acts.}{\Go{en2-255}{II.255}\enspace \Go{en2-275}{II.275}\enspace \Go{en2-277}{II.277}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 64}}
\Gloss{134}{\SA{क्षण}\allowbreak\hskip .5em\relax \SA{क्षणिक}}{kṣaṇa, kṣaṇika}{moment, momentary}{A momentary thing perishes as soon as it has arisen. How can there be even a moment in which it exists? The objection at IV.284 turns on that question.}{\Go{en1-266}{I.266}\enspace \Go{en2-107}{II.107}\enspace \Go{en4-284}{IV.284}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 26}}
\bookmark[dest=g257,level=1]{kh   kha\unichar{7693}ga}%
\Gloss{257}{\SA{खड्ग}}{khaḍga}{the rhinoceros}{The animal stands here for one who awakens on his own, a pratyekabuddha. The comparison turns on what the great sage does for the sake of others.}{\Go{en2-138}{II.138}\enspace\textperiodcentered\enspace \Go{refPe}{Pecchia, p. 177}}
\bookmark[dest=g240,level=1]{g   gati}%
\Gloss{240}{\SA{गति}\allowbreak\hskip .5em\relax \SA{प्रतीति}\allowbreak\hskip .5em\relax \SA{प्रतिपत्ति}}{gati, pratīti, pratipatti}{going, coming to know, arriving at a conclusion}{Going on to another birth and coming to know an object occur side by side. The same word for going can also describe how we reach a conclusion.}{\Go{en2-262}{II.262}\enspace \Go{en3-55}{III.55}\enspace \Go{en4-10}{IV.10}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 173}}
\Gloss{84}{\SA{गमक}\allowbreak\hskip .5em\relax \SA{गम्य}}{gamaka, gamya}{what makes known, what is made known}{Knowing that something is a particular kind of tree tells us it is a tree. The broader property is what we come to know. Its absence would rule out the narrower one.}{\Go{en1-192}{I.192}\enspace \Go{en3-60}{III.60}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 73}}
\Gloss{230}{\SA{गुरुत्व}\allowbreak\hskip .5em\relax \SA{गौरव}}{gurutva, gaurava}{weight, being cumbersome}{An extra substance with weight ought to make a difference when we weigh a heap. In the discussion of names, giving every individual a separate name would make speaking cumbersome.}{\Go{en4-154}{IV.154}\enspace \Go{en4-157}{IV.157}\enspace \Go{en4-158}{IV.158}\enspace \Go{en1-137}{I.137}\enspace\textperiodcentered\enspace \Go{refYo24}{Yokoyama (2024), p. 1085}\enspace\textperiodcentered\enspace \Go{refYo24}{Yokoyama (2024), p. 1086}}
\Gloss{215}{\SA{ग्रहण}\allowbreak\hskip .5em\relax \SA{ग्रह}}{grahaṇa, graha}{grasping, taking in}{To grasp a thing is to take it in by a cognition. What we grasp at once and what we can then distinguish in it need not coincide.}{\Go{en1-52}{I.52}\enspace \Go{en1-58}{I.58}\enspace \Go{en3-40}{III.40}\enspace \Go{en3-53}{III.53}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 262}}
\Gloss{214}{\SA{ग्राह्य}\allowbreak\hskip .5em\relax \SA{ग्राहक}}{grāhya, grāhaka}{what is grasped, what grasps}{In seeing blue we distinguish the blue from the seeing. Dharmakīrti asks how these can appear as distinct sides of an undivided cognition.}{\Go{en3-212}{III.212}\enspace \Go{en3-215}{III.215}\enspace \Go{en3-331}{III.331}\enspace \Go{en3-353}{III.353}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 40}}
\bookmark[dest=g261,level=1]{gh   gha\unichar{7789}a}%
\Gloss{261}{\SA{घट}}{ghaṭa}{pot}{It matters which features of the example we use. The potter gives clay a shape. An anthill too is made of earth. Who would infer that the potter made it?}{\Go{en2-13}{II.13}\enspace \Go{en3-6}{III.6}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 86}}
\bookmark[dest=g145,level=1]{c   citta}%
\Gloss{145}{\SA{चित्त}\allowbreak\hskip .5em\relax \SA{चेतस्}}{citta, cetas}{mind, thought}{The text can speak of the nature of the mind or of one particular thought. At II.45 the question is whether a last thought at death can give rise to another.}{\Go{en2-45}{II.45}\enspace \Go{en2-208}{II.208}\enspace\textperiodcentered\enspace \Go{refHay}{Hayes (2004), p. 46}}
\Gloss{220}{\SA{चित्र}}{citra}{many-colored, a marvel}{Look at a butterfly. If the colors are many, how can the form be one? At III.200 the same Sanskrit word describes the colors and the wonder of it.}{\Go{en3-200}{III.200}\enspace \Go{en3-208}{III.208}\enspace \Go{en3-221}{III.221}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 257}}
\bookmark[dest=g153,level=1]{j   janman}%
\Gloss{153}{\SA{जन्मन्}\allowbreak\hskip .5em\relax \SA{पुनर्भव}\allowbreak\hskip .5em\relax \SA{भव}}{janman, punarbhava, bhava}{birth, arising, coming back to life, existence}{A new sensation may arise. A living being may be born. The objection about Caitra asks why killing his killer does not bring Caitra back to life.}{\Go{en1-272}{I.272}\enspace \Go{en2-35}{II.35}\enspace \Go{en2-117}{II.117}\enspace \Go{en2-189}{II.189}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 15}}
\Gloss{260}{\SA{जाड्य}\allowbreak\hskip .5em\relax \SA{धान्ध्य}}{jāḍya, dhāndhya}{dullness, dull-witted}{The word has a sting. It can introduce a list of five telltale signs or express exasperation with a claim about absence.}{\Go{en1-340}{I.340}\enspace \Go{en4-35}{IV.35}\enspace \Go{en4-223}{IV.223}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 19}}
\Gloss{208}{\SA{जातिवाद}\allowbreak\hskip .5em\relax \SA{जातिवादावलेप}}{jātivāda, jātivādāvalepa}{boasting of one’s caste}{The compound joins a claim about caste to the pride taken in making that claim. Karṇakagomin’s example is a man who boasts of being a Brahmin whatever his conduct.}{\Go{en1-340}{I.340}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 77}}
\Gloss{147}{\SA{ज्ञान}}{jñāna}{cognition}{An occurrence of knowing, seeing or thinking. We can ask what distinguishes one cognition from another and whether it bears us out.}{\Go{en2-1}{II.1}\enspace \Go{en3-302}{III.302}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 230}}
\bookmark[dest=g15,level=1]{t   tattva}%
\Gloss{15}{\SA{तत्त्व}}{tattva}{how things are, being the same}{The same expression can concern the truth about a thing or its identity with something else, as when we take an individual to be identical with a universal.}{\Go{en2-33}{II.33}\enspace \Go{en3-29}{III.29}\enspace \Go{en3-32}{III.32}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 543}}
\Gloss{106}{\SA{तदुत्पत्ति}\allowbreak\hskip .5em\relax \SA{उत्पत्ति}}{tadutpatti, utpatti}{arising from that, arising}{Smoke arises from fire. At III.323 the question is whether a cognition’s arising from something and resembling it suffice to make that thing the object of awareness.}{\Go{en1-34}{I.34}\enspace \Go{en3-323}{III.323}\enspace\textperiodcentered\enspace \Go{refSt09}{Steinkellner (2009), p. 196}}
\Gloss{189}{\SA{तपस्}}{tapas}{austerity}{Can undergoing hardship exhaust the effects of past actions? If those effects differ so greatly, how could a single kind of pain deal with them all?}{\Go{en2-275}{II.275}\enspace \Go{en2-276}{II.276}\enspace \Go{en2-277}{II.277}\enspace\textperiodcentered\enspace \Go{refDon}{Donaldson and Bajželj, pp. 66–67}}
\Gloss{105}{\SA{तादात्म्य}}{tādātmya}{having that nature}{We may take one thing to be another because they look alike. The judgment concerns what the thing is, even when a resemblance is all we have to go on.}{\Go{en3-329}{III.329}\enspace \Go{en3-360}{III.360}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 354}}
\Gloss{161}{\SA{तायिन्}\allowbreak\hskip .5em\relax \SA{ताय}}{tāyin, tāya}{protector, protecting}{The title “protector” comes from Dignāga. The Buddha protects by explaining the way he has discovered, or, on a second explanation, by bringing the four truths to light.}{\Go{en2-145}{II.145}\enspace \Go{en2-146}{II.146}\enspace \Go{en2-280}{II.280}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 36}}
\Gloss{31}{\SA{तिमिर}\allowbreak\hskip .5em\relax \SA{तैमिरिक}}{timira, taimirika}{timira, a disorder of the eye}{A disorder that can make something appear where there is nothing to see. The example stands for a wider class of impairments.}{\Go{en3-293}{III.293}\enspace \Go{en3-362}{III.362}\enspace \Go{en3-404}{III.404}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 81}}
\Gloss{231}{\SA{तुलानति}}{tulānati}{sinking of the scale}{Look for a further drop of the pan when the parts form a whole. A drop already due to the weight of the parts would prove nothing about the whole.}{\Go{en4-154}{IV.154}\enspace\textperiodcentered\enspace \Go{refYo24}{Yokoyama (2024), p. 1085}}
\Gloss{177}{\SA{तृष्णा}}{tṛṣṇā}{craving}{One of the factors in rebirth. Why single it out when ignorance too is a cause? Craving is what drives the stream on into a new existence.}{\Go{en2-81}{II.81}\enspace \Go{en2-189}{II.189}\enspace \Go{en2-254}{II.254}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 10}}
\bookmark[dest=g24,level=1]{d   dar\unichar{347}ana}%
\Gloss{24}{\SA{दर्शन}\allowbreak\hskip .5em\relax \SA{दृष्टि}}{darśana, dṛṣṭi}{seeing, view}{Seeing blue is one use. Another is holding a view, for instance the inborn view of a living being associated with the thought “I.”}{\Go{en3-335}{III.335}\enspace \Go{en2-201}{II.201}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 122}}
\Gloss{188}{\SA{दीक्षा}}{dīkṣā}{initiation}{A rite held to break the connection with future birth. Dharmakīrti asks what would prevent a fault from continuing to arise from its own seed after the rite.}{\Go{en2-265}{II.265}\enspace \Go{en2-267}{II.267}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 173}}
\Gloss{165}{\SA{दुःख}}{duḥkha}{suffering, pain}{The suffering of the first truth extends even to what now gives pleasure, so far as it depends on conditions. Paired with pleasure as a feeling, the word means pain.}{\Go{en2-147}{II.147}\enspace \Go{en2-252}{II.252}\enspace \Go{en3-457}{III.457}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 60}}
\Gloss{115}{\SA{दृश्य}\allowbreak\hskip .5em\relax \SA{अदृश्य}}{dṛśya, adṛśya}{perceptible, imperceptible}{Failing to see a pot can tell us it is absent only if we would have seen it there. With something beyond our power to perceive, we may at most have to withhold a claim to know that it is there.}{\Go{en1-4}{I.4}\enspace \Go{en4-261}{IV.261}\enspace \Go{en4-276}{IV.276}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 130}\enspace\textperiodcentered\enspace \Go{refOno}{Ono (1999), p. 310}}
\Gloss{85}{\SA{दृष्टान्त}\allowbreak\hskip .5em\relax \SA{उदाहरण}}{dṛṣṭānta, udāharaṇa}{example}{A further case helps someone see how the reason is connected with what it proves. Someone who already understands the connection may need only the reason.}{\Go{en1-27}{I.27}\enspace \Go{en4-96}{IV.96}\enspace \Go{en4-120}{IV.120}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 159}}
\Gloss{149}{\SA{देह}\allowbreak\hskip .5em\relax \SA{शरीर}\allowbreak\hskip .5em\relax \SA{काय}}{deha, śarīra, kāya}{body}{Can wisdom grow without a corresponding change in the body? The question tests how the life of the mind could depend on the body.}{\Go{en2-34}{II.34}\enspace \Go{en2-62}{II.62}\enspace \Go{en2-73}{II.73}\enspace \Go{en2-162}{II.162}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 23}}
\Gloss{152}{\SA{दोष}}{doṣa}{fault, humor}{Attachment and hatred are faults of the mind. In the account of illness the same word belongs to the theory of the bodily humors. A further use is a fault in an argument.}{\Go{en1-222}{I.222}\enspace \Go{en2-54}{II.54}\enspace \Go{en2-148}{II.148}\enspace \Go{en4-149}{IV.149}\enspace\textperiodcentered\enspace \Go{refHay}{Hayes (2004), p. 52}}
\Gloss{282}{\SA{द्रवता}\allowbreak\hskip .5em\relax \SA{द्रवशक्ति}}{dravatā, dravaśakti}{fluidity, capacity of a liquid}{Either milk or water can soften rice. We count the two liquids as alike in this respect, although the rice tastes different according to which we use.}{\Go{en4-253}{IV.253}\enspace \Go{en4-254}{IV.254}\enspace\textperiodcentered\enspace \Go{refSet}{Sethi, §6.2}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 75}}
\Gloss{227}{\SA{द्रव्य}\allowbreak\hskip .5em\relax \SA{गुण}}{dravya, guṇa}{substance, quality, property, good quality}{A quality such as color belongs to a substance in the account under discussion. Elsewhere a property can be any feature, and a good quality is something that attracts us.}{\Go{en4-152}{IV.152}\enspace \Go{en2-68}{II.68}\enspace \Go{en1-45}{I.45}\enspace \Go{en2-222}{II.222}\enspace\textperiodcentered\enspace \Go{refYo24}{Yokoyama (2024), p. 1085}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 270}}
\Gloss{179}{\SA{द्वेष}}{dveṣa}{hatred}{Dividing people into oneself and others has consequences. What one tries to hold on to has a counterpart in what one hates.}{\Go{en1-222}{I.222}\enspace \Go{en2-219}{II.219}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 187}}
\bookmark[dest=g79,level=1]{dh   dharma}%
\Gloss{79}{\SA{धर्म}}{dharma}{property}{What we ascribe to a subject. One property can serve as a reason for establishing another. At II.215 the question concerns a property of living beings.}{\Go{en1-1}{I.1}\enspace \Go{en2-215}{II.215}\enspace \Go{en4-136}{IV.136}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 352}}
\Gloss{78}{\SA{धर्मिन्}}{dharmin}{subject}{Suppose the point at issue is whether sound is permanent. Sound is the subject. Disproving some other claim about sound would leave this one open.}{\Go{en1-188}{I.188}\enspace \Go{en4-136}{IV.136}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 352}}
\Gloss{262}{\SA{धूम}\allowbreak\hskip .5em\relax \SA{अग्नि}}{dhūma, agni}{smoke, fire}{Smoke is an effect from which we can infer fire. The argument asks what would have to be true of any proposed substitute for fire.}{\Go{en1-34}{I.34}\enspace \Go{en1-36}{I.36}\enspace \Go{en4-57}{IV.57}\enspace \Go{en3-395}{III.395}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 345}}
\Gloss{40}{\SA{ध्वनि}}{dhvani}{sound, spoken word}{The sound someone makes in speaking. It can stand for a word when what matters is the purpose of saying it.}{\Go{en1-96}{I.96}\enspace \Go{en3-486}{III.486}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 73}}
\bookmark[dest=g277,level=1]{n   na\unichar{241}artha}%
\Gloss{277}{\SA{नञर्थ}}{nañartha}{the meaning of “not”}{If denial can concern neither what exists nor what does not exist, what can anyone mean by saying “not”? The objection has done away with its own negation.}{\Go{en4-225}{IV.225}\enspace \Go{en4-226}{IV.226}\enspace \Go{en4-227}{IV.227}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 94}\enspace\textperiodcentered\enspace \Go{refOk}{Okada, p. 331}}
\Gloss{136}{\SA{नश्वर}}{naśvara}{perishable}{The argument asks whether a cause can produce a thing that will perish by its very nature. What work would be left for a separate destroyer?}{\Go{en3-43}{III.43}\enspace \Go{en4-281}{IV.281}\enspace\textperiodcentered\enspace \Go{refSa}{Sakai (2011–2012), p. 190}}
\Gloss{102}{\SA{नान्तरीयक}\allowbreak\hskip .5em\relax \SA{नान्तरीयकता}}{nāntarīyaka, nāntarīyakatā}{inseparable from, inseparability}{Smoke cannot occur without fire. Can words establish that something is so? We can speak of something in its absence. What our words indicate is what we have in mind.}{\Go{en1-213}{I.213}\enspace \Go{en4-246}{IV.246}\enspace \Go{en4-258}{IV.258}\enspace\textperiodcentered\enspace \Go{refOno}{Ono (1999), p. 312}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 108}}
\Gloss{135}{\SA{नाश}\allowbreak\hskip .5em\relax \SA{विनाश}}{nāśa, vināśa}{perishing}{Does fire produce the perishing of wood as a further thing? If it did, asks Dharmakīrti, why should the wood itself disappear? He takes perishing to follow from a thing’s own nature.}{\Go{en1-193}{I.193}\enspace \Go{en1-269}{I.269}\enspace \Go{en1-280}{I.280}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 26}}
\Gloss{137}{\SA{नित्य}\allowbreak\hskip .5em\relax \SA{अनित्य}}{nitya, anitya}{permanent, impermanent}{A permanent thing would last unchanged. The further claim that a thing perishes in a single moment calls for an argument of its own.}{\Go{en1-231}{I.231}\enspace \Go{en2-8}{II.8}\enspace \Go{en2-254}{II.254}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 26}}
\Gloss{122}{\SA{निपात}\allowbreak\hskip .5em\relax \SA{एव}}{nipāta, eva}{particle, “only”}{Where the restriction falls matters. Is Caitra an archer at all? Is Pārtha alone such an archer? Can a lotus ever be blue? The speaker’s point can be clear even when the particle is left out.}{\Go{en4-28}{IV.28}\enspace \Go{en4-190}{IV.190}\enspace \Go{en4-191}{IV.191}\enspace \Go{en4-192}{IV.192}\enspace\textperiodcentered\enspace \Go{refSt09}{Steinkellner (2009), p. 198}}
\Gloss{236}{\SA{निमित्त}\allowbreak\hskip .5em\relax \SA{निबन्धन}}{nimitta, nibandhana}{ground, basis, what leads to something}{What accounts for the use of this particular word? A ground can also be something that leads us to make a mistake, such as a likeness in color.}{\Go{en1-44}{I.44}\enspace \Go{en1-67}{I.67}\enspace \Go{en1-158}{I.158}\enspace \Go{en3-2}{III.2}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 527}}
\Gloss{104}{\SA{नियम}\allowbreak\hskip .5em\relax \SA{नियत}}{niyama, niyata}{fixed rule, restriction, restricted}{What limits a reason to the cases in which its conclusion holds? The word also occurs in the question of what directs a particular act of knowing to just this object.}{\Go{en1-1}{I.1}\enspace \Go{en1-31}{I.31}\enspace \Go{en3-244}{III.244}\enspace \Go{en3-304}{III.304}\enspace\textperiodcentered\enspace \Go{refSt09}{Steinkellner (2009), p. 201}}
\Gloss{168}{\SA{निरोध}}{nirodha}{ceasing, checking}{The third truth concerns the ceasing of suffering. In the saying quoted at the close of II, ceasing is a property of whatever arises. The same word can also mean holding a process in check.}{\Go{en2-146}{II.146}\enspace \Go{en2-264}{II.264}\enspace \Go{en2-284}{II.284}\enspace \Go{en2-285}{II.285}\enspace\textperiodcentered\enspace \Go{refHay}{Hayes (2004), p. 37}}
\Gloss{119}{\SA{निवृत्ति}}{nivṛtti}{absence, being set apart}{Saying that a reason is absent from a case differs from saying that its absence is itself absent. At IV.222 the opponent needs both moves.}{\Go{en1-18}{I.18}\enspace \Go{en1-163}{I.163}\enspace \Go{en4-222}{IV.222}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 117}}
\Gloss{9}{\SA{निश्चय}}{niścaya}{certainty, judgment}{In a proof we must be sure of each of the reason’s three features. A particular judgment settles a particular question, such as whether what we see is a rope.}{\Go{en1-15}{I.15}\enspace \Go{en1-49}{I.49}\enspace \Go{en1-50}{I.50}\enspace \Go{en1-57}{I.57}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 56}}
\Gloss{117}{\SA{निषेध}\allowbreak\hskip .5em\relax \SA{प्रतिषेध}}{niṣedha, pratiṣedha}{denial, denying}{What could a denial concern if we could speak only of what exists? Dharmakīrti presses the point by asking where the word “not” would go.}{\Go{en3-85}{III.85}\enspace \Go{en4-225}{IV.225}\enspace \Go{en4-226}{IV.226}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 262}}
\Gloss{223}{\SA{नील}}{nīla}{blue}{Blue can be one color among others in a patterned cloth. When the discussion turns to the experience of blue, the question becomes what has that color.}{\Go{en3-201}{III.201}\enspace \Go{en3-328}{III.328}\enspace \Go{en3-335}{III.335}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 371}}
\Gloss{174}{\SA{नैरात्म्य}}{nairātmya}{there is no self}{The claim under argument is that a self is absent. In II, seeing this can undo attachment. In IV, the question is what signs would have to be absent if there were no self.}{\Go{en2-136}{II.136}\enspace \Go{en2-140}{II.140}\enspace \Go{en4-208}{IV.208}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 1}}
\Gloss{92}{\SA{न्याय}\allowbreak\hskip .5em\relax \SA{युक्ति}}{nyāya, yukti}{reasoning, rule, cultivation}{One can ask for the reasoning behind a denial or state a rule. At II.140 the question is how one overcomes faults. Prajñākaragupta allows the sense “cultivation” there.}{\Go{en1-17}{I.17}\enspace \Go{en1-201}{I.201}\enspace \Go{en2-133}{II.133}\enspace \Go{en2-140}{II.140}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 34}}
\Gloss{254}{\SA{न्यूनता}}{nyūnatā}{incompleteness}{Leaving out the statement of a necessary feature of the reason makes the proof incomplete. Leaving the thesis unstated need not prevent anyone from following the proof.}{\Go{en4-23}{IV.23}\enspace\textperiodcentered\enspace \Go{refWa97}{Watanabe (2020), p. 174}}
\bookmark[dest=g76,level=1]{p   pak\unichar{7779}a}%
\Gloss{76}{\SA{पक्ष}}{pakṣa}{thesis, subject}{A thesis ascribes a property to a subject. In “property of the subject,” the same word picks out just the subject.}{\Go{en1-1}{I.1}\enspace \Go{en4-28}{IV.28}\enspace \Go{en4-149}{IV.149}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 78}}
\Gloss{270}{\SA{पक्षदोष}}{pakṣadoṣa}{fault of the thesis}{A fault of the reason or the example also prevents a proof from succeeding. A fault of the thesis can be found in the statement of the thesis all by itself.}{\Go{en4-149}{IV.149}\enspace \Go{en4-150}{IV.150}\enspace \Go{en4-174}{IV.174}\enspace\textperiodcentered\enspace \Go{refWa97}{Watanabe (2020), p. 174}}
\Gloss{94}{\SA{पक्षधर्म}}{pakṣadharma}{property of the subject}{First see whether the reason holds of the very thing in dispute. Knowing that smoke is a sign of fire won’t tell us about this hill unless the smoke is there.}{\Go{en1-1}{I.1}\enspace \Go{en1-15}{I.15}\enspace\textperiodcentered\enspace \Go{refSt09}{Steinkellner (2009), p. 195}}
\Gloss{199}{\SA{पद}}{pada}{word}{Speech sounds occur in words. The same sound need not have the same effect in each word.}{\Go{en1-240}{I.240}\enspace \Go{en1-305}{I.305}\enspace\textperiodcentered\enspace \Go{refSepL}{Deshpande, §2}}
\Gloss{54}{\SA{परमार्थ}\allowbreak\hskip .5em\relax \SA{परमार्थसत्}}{paramārtha, paramārthasat}{in the highest sense, truly real}{When Dharmakīrti distinguishes what exists in the highest sense from what exists by convention, his test is the capacity for effective action.}{\Go{en3-3}{III.3}\enspace \Go{en1-86}{I.86}\enspace \Go{en4-182}{IV.182}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 560}}
\Gloss{163}{\SA{परार्थ}}{parārtha}{the good of others}{Why should the Buddha keep working once he has achieved his own aim? His continued efforts tell us whose good he is seeking.}{\Go{en2-138}{II.138}\enspace \Go{en2-146}{II.146}\enspace \Go{en2-282}{II.282}\enspace\textperiodcentered\enspace \Go{refPe}{Pecchia, p. 168}}
\Gloss{217}{\SA{परिच्छेद}\allowbreak\hskip .5em\relax \SA{अधिगति}}{pariccheda, adhigati}{determining, coming to know}{In coming to know a particular object, what singles it out? Determining the object is one way of describing the grasping side of cognition.}{\Go{en3-212}{III.212}\enspace \Go{en3-306}{III.306}\enspace \Go{en3-363}{III.363}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 284}}
\Gloss{140}{\SA{परिणाम}}{pariṇāma}{transformation}{A change in the course of a series. At I.8 what changes are the capacities that result from the full set of causes.}{\Go{en1-8}{I.8}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 364}}
\Gloss{238}{\SA{पर्याय}}{paryāya}{synonym, at other times}{If two words concerned a thing in exactly the same respect, one could stand for the other. In the instrumental form at III.73 the point is a change of occasion.}{\Go{en1-51}{I.51}\enspace \Go{en2-95}{II.95}\enspace \Go{en3-73}{III.73}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 242}}
\Gloss{121}{\SA{पर्युदास}}{paryudāsa}{denying by affirming something else}{Showing that something is fire rules out its being anything other than fire. By contrast, “There is no pot here” leaves open what is there.}{\Go{en4-262}{IV.262}\enspace\textperiodcentered\enspace \Go{refOk}{Okada, p. 331}}
\Gloss{195}{\SA{पुरुष}}{puruṣa}{person, human being}{A convention that connects a word with what it means depends on people. At IV.261 a different use concerns the self someone proposes to infer from breathing.}{\Go{en1-224}{I.224}\enspace \Go{en1-226}{I.226}\enspace \Go{en4-261}{IV.261}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 152}}
\Gloss{221}{\SA{प्रकाश}}{prakāśa}{light, shining}{Light illuminates something else and is itself evident in shining. The analogy asks whether cognition needs a further cognition to make it known.}{\Go{en3-329}{III.329}\enspace \Go{en3-480}{III.480}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 373}}
\Gloss{77}{\SA{प्रतिज्ञा}}{pratijñā}{statement of the thesis, thesis}{A statement can tell us what the speaker intends to prove while leaving us in doubt whether it is true. That is why stating the thesis alone proves nothing.}{\Go{en4-16}{IV.16}\enspace \Go{en4-24}{IV.24}\enspace \Go{en4-149}{IV.149}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 155}}
\Gloss{103}{\SA{प्रतिबन्ध}}{pratibandha}{tie, obstacle}{A tie to the thing can make a sign dependable. The same word can mean an obstacle, as when something intervenes before an effect can arise.}{\Go{en1-8}{I.8}\enspace \Go{en2-190}{II.190}\enspace \Go{en3-82}{III.82}\enspace \Go{en4-203}{IV.203}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 258}}
\Gloss{212}{\SA{प्रतिभास}\allowbreak\hskip .5em\relax \SA{अवभास}\allowbreak\hskip .5em\relax \SA{आभास}\allowbreak\hskip .5em\relax \SA{निर्भास}}{pratibhāsa, avabhāsa, ābhāsa, nirbhāsa}{appearance, appearing}{An expanse of blue may appear to us. The word “appearance” by itself leaves open what brings this about, and whether something external answers to it.}{\Go{en3-130}{III.130}\enspace \Go{en3-208}{III.208}\enspace \Go{en3-212}{III.212}\enspace \Go{en3-335}{III.335}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 27}}
\Gloss{268}{\SA{प्रतिवेदन}}{prativedana}{awareness distinct in each case}{The question is what makes this particular experience an experience of this object. Commentators differ about whether to distinguish the experiences by their objects or by whose experiences they are.}{\Go{en3-320}{III.320}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 231}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 570}}
\Gloss{16}{\SA{प्रत्यक्ष}}{pratyakṣa}{perception}{Perception presents a particular without conceptual thought. The chapter treats sense perception, mental perception, self-awareness and the perception of yogins.}{\Go{en3-75}{III.75}\enspace \Go{en3-123}{III.123}\enspace \Go{en3-239}{III.239}\enspace \Go{en3-249}{III.249}\enspace \Go{en3-281}{III.281}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 92}}
\Gloss{33}{\SA{प्रत्यक्षाभ}}{pratyakṣābha}{what looks like perception}{Three kinds involve conceptual thought. A fourth arises from a disturbance and can mislead us even in the absence of conceptual thought.}{\Go{en3-288}{III.288}\enspace \Go{en3-300}{III.300}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 143}}
\Gloss{29}{\SA{प्रत्यभिज्ञान}}{pratyabhijñāna}{recognition}{To recognize something as what we saw before, we connect the present appearance with an earlier one. The question is whether this is perception of a single particular.}{\Go{en3-118}{III.118}\enspace \Go{en3-502}{III.502}\enspace \Go{en3-503}{III.503}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 179}}
\Gloss{125}{\SA{प्रत्यय}}{pratyaya}{condition, cognition}{What makes a cognition possible is a condition for it. A preceding cognition can itself be such a condition. At IV.183 the word refers to the cognition in which a difference is established.}{\Go{en1-58}{I.58}\enspace \Go{en3-217}{III.217}\enspace \Go{en3-243}{III.243}\enspace \Go{en4-183}{IV.183}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 39}}
\Gloss{55}{\SA{प्रत्यवमर्श}}{pratyavamarśa}{judging to be the same}{Different things can give rise to a judgment that treats them as alike. The things can then count as one in respect of this shared effect.}{\Go{en1-73}{I.73}\enspace \Go{en1-109}{I.109}\enspace \Go{en3-162}{III.162}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 90}}
\Gloss{266}{\SA{प्रत्यासत्ति}}{pratyāsatti}{closeness}{What singles out just these things for the use of a word? What ties a particular act of seeing to the thing seen? Closeness names the connection that needs explaining.}{\Go{en1-162}{I.162}\enspace \Go{en3-324}{III.324}\enspace \Go{en3-325}{III.325}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 321}}
\Gloss{222}{\SA{प्रदीप}\allowbreak\hskip .5em\relax \SA{दीप}}{pradīpa, dīpa}{lamp}{Two people run toward a glow, each expecting a jewel. Only one glow comes from a jewel. The other comes from a lamp. The same kind of mistake has different practical results.}{\Go{en3-57}{III.57}\enspace \Go{en3-58}{III.58}\enspace \Go{en3-406}{III.406}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 454}}
\Gloss{191}{\SA{प्रधान}\allowbreak\hskip .5em\relax \SA{प्रकृति}}{pradhāna, prakṛti}{primal matter, chief, nature}{“Chief” can name either the first principle of the Sāṃkhya school or someone preeminent. In the medical discussion, a person’s nature is their constitution.}{\Go{en2-3}{II.3}\enspace \Go{en2-148}{II.148}\enspace \Go{en3-38}{III.38}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 17}}
\Gloss{1}{\SA{प्रमाण}}{pramāṇa}{means of knowledge}{At II.1 the test is whether a cognition bears us out. At II.5 the alternative test is whether it reveals something new. The same word can be applied to someone, as it is to the Buddha in II.7.}{\Go{en2-1}{II.1}\enspace \Go{en2-5}{II.5}\enspace \Go{en2-7}{II.7}\enspace \Go{en3-1}{III.1}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 29}}
\Gloss{6}{\SA{प्रमेय}\allowbreak\hskip .5em\relax \SA{मेय}}{prameya, meya}{what is to be known}{The particular and the general count as two when we distinguish ways of knowing. When the question is what our activity finally reaches, only the particular counts.}{\Go{en3-1}{III.1}\enspace \Go{en3-53}{III.53}\enspace \Go{en3-63}{III.63}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 214}}
\Gloss{272}{\SA{प्रयत्नोत्थता}}{prayatnotthatā}{arising from effort}{Pots are made by effort. A flash of lightning too is impermanent, yet occurs without anyone’s effort. Being impermanent won’t by itself prove that something arises from effort.}{\Go{en4-186}{IV.186}\enspace \Go{en4-195}{IV.195}\enspace \Go{en4-196}{IV.196}\enspace\textperiodcentered\enspace \Go{refIw}{Iwata, p. 243}}
\Gloss{120}{\SA{प्रवृत्ति}}{pravṛtti}{acting, operating, applying}{A judgment operates. We act on it to get something or avoid it. Of a word, the question can be what it applies to.}{\Go{en1-49}{I.49}\enspace \Go{en1-111}{I.111}\enspace \Go{en2-3}{II.3}\enspace \Go{en4-229}{IV.229}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 201}}
\Gloss{91}{\SA{प्रसङ्ग}}{prasaṅga}{unwanted consequence}{Suppose your opponent grants that one claim entails a second. If the second fails, your opponent must give up the first. You need never have accepted the first yourself.}{\Go{en4-12}{IV.12}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 69}}
\Gloss{204}{\SA{प्रसिद्धि}\allowbreak\hskip .5em\relax \SA{प्रसिद्ध}}{prasiddhi, prasiddha}{what is generally accepted, accepted usage}{A meaning may be accepted because people use a word that way. I.321 challenges an interpreter who appeals to that usage while denying that what people say is a means of knowledge.}{\Go{en1-319}{I.319}\enspace \Go{en1-321}{I.321}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 372}}
\Gloss{150}{\SA{प्राण}\allowbreak\hskip .5em\relax \SA{प्राणापान}}{prāṇa, prāṇāpāna}{breath, breathing in and out}{Does the mind govern breathing, or breathing the mind? A second dispute concerns an attempt to prove the existence of a self from breathing and other signs of life.}{\Go{en2-51}{II.51}\enspace \Go{en2-104}{II.104}\enspace \Go{en4-208}{IV.208}\enspace \Go{en4-216}{IV.216}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 118}}
\Gloss{5}{\SA{प्रामाण्य}\allowbreak\hskip .5em\relax \SA{प्रमाणता}}{prāmāṇya, pramāṇatā}{being a means of knowledge}{We find out in ordinary life whether a cognition qualifies. The treatise explains where we go astray.}{\Go{en2-5}{II.5}\enspace \Go{en2-7}{II.7}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 215}}
\bookmark[dest=g7,level=1]{ph   phala}%
\Gloss{7}{\SA{फल}}{phala}{result, fruit}{Knowledge of the object is the result. In III a single cognition can be considered both as the means and as its result. Elsewhere we meet the fruit of an action.}{\Go{en3-307}{III.307}\enspace \Go{en3-332}{III.332}\enspace \Go{en2-278}{II.278}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 8}}
\bookmark[dest=g186,level=1]{b   bandha}%
\Gloss{186}{\SA{बन्ध}}{bandha}{bondage}{The definition at II.202 turns on causing suffering to arise. If the cause never changed, how could the transition from bondage to liberation take place?}{\Go{en2-202}{II.202}\enspace \Go{en2-203}{II.203}\enspace \Go{en2-204}{II.204}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 111}}
\Gloss{88}{\SA{बाधा}\allowbreak\hskip .5em\relax \SA{बाधन}\allowbreak\hskip .5em\relax \SA{बाधक}}{bādhā, bādhana, bādhaka}{refutation, hindrance, what refutes or hinders}{One cognition can overturn a claim. Two opposing mental states can also stand in each other’s way, as when a settled judgment prevents us from attributing the opposite.}{\Go{en1-49}{I.49}\enspace \Go{en2-129}{II.129}\enspace \Go{en4-92}{IV.92}\enspace \Go{en4-98}{IV.98}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 43}}
\Gloss{71}{\SA{बाह्य}}{bāhya}{external}{Does experiencing something tell us how it is apart from our experience of it? The argument can grant an external object for the sake of that question.}{\Go{en3-333}{III.333}\enspace \Go{en3-341}{III.341}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 4}}
\Gloss{249}{\SA{बीज}}{bīja}{seed}{Growth can be the growth of compassion. Here the seed is an earlier state of the same kind. By contrast, the seed to be given up at II.141 is the view that there is a self.}{\Go{en2-37}{II.37}\enspace \Go{en2-126}{II.126}\enspace \Go{en2-141}{II.141}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 147}}
\Gloss{146}{\SA{बुद्धि}\allowbreak\hskip .5em\relax \SA{धी}\allowbreak\hskip .5em\relax \SA{मति}}{buddhi, dhī, mati}{cognition, mind, thought}{The context may pick out an act of knowing, the mind in its dependence on the body, or a particular thought such as “hairs.”}{\Go{en2-34}{II.34}\enspace \Go{en3-2}{III.2}\enspace \Go{en3-8}{III.8}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 372}}
\bookmark[dest=g158,level=1]{bh   bhagavat}%
\Gloss{158}{\SA{भगवत्}}{bhagavat}{the Blessed One}{An honorific for the Buddha. The Sanskrit tradition explains the title by excellences the bearer possesses. At II.7 the title itself leaves open how he came to be a means of knowledge.}{\Go{en2-7}{II.7}\enspace \Go{en2-252}{II.252}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 44}}
\Gloss{59}{\SA{भाव}}{bhāva}{thing, existence, arising}{The plural can pick out the things that differ from one another. Of an effect one can ask when it comes to be.}{\Go{en1-39}{I.39}\enspace \Go{en1-40}{I.40}\enspace \Go{en2-43}{II.43}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 493}}
\Gloss{21}{\SA{भावना}}{bhāvanā}{cultivation, meditation}{Bringing something to mind over and over. A vivid appearance can result whether what one cultivates is real or imagined.}{\Go{en2-253}{II.253}\enspace \Go{en3-281}{III.281}\enspace \Go{en3-285}{III.285}\enspace \Go{en3-286}{III.286}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 153}}
\Gloss{52}{\SA{भिन्न}\allowbreak\hskip .5em\relax \SA{अभिन्न}}{bhinna, abhinna}{different, undivided}{A cognition can present one undivided appearance even when the things it concerns are different.}{\Go{en1-107}{I.107}\enspace \Go{en1-170}{I.170}\enspace\textperiodcentered\enspace \Go{refKe}{Kellner, p. 193}}
\Gloss{151}{\SA{भूत}}{bhūta}{element, what has become, real}{The four elements are earth, water, fire and air. At II.7 the point is that the Buddha became a means of knowledge. At III.285 the contrast is between the real and the unreal.}{\Go{en2-7}{II.7}\enspace \Go{en2-158}{II.158}\enspace \Go{en2-162}{II.162}\enspace \Go{en3-285}{III.285}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 21}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 75}}
\Gloss{51}{\SA{भेद}\allowbreak\hskip .5em\relax \SA{अभेद}}{bheda, abheda}{difference, lack of difference}{A difference can be one we establish in thought. Distinguishing the reason from what it proves need not make them two things.}{\Go{en1-41}{I.41}\enspace \Go{en1-177}{I.177}\enspace \Go{en4-183}{IV.183}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 521}}
\Gloss{11}{\SA{भ्रान्ति}\allowbreak\hskip .5em\relax \SA{भ्रान्त}}{bhrānti, bhrānta}{error, mistaken}{A person may mistake the light of a jewel for the jewel and still come upon the jewel by following the light.}{\Go{en3-55}{III.55}\enspace \Go{en3-57}{III.57}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 55}}
\bookmark[dest=g18,level=1]{m   manas}%
\Gloss{18}{\SA{मनस्}\allowbreak\hskip .5em\relax \SA{मानस}}{manas, mānasa}{mind, mental}{Mental perception takes up an object at the next moment after a sense cognition. The question is what it can add to what the sense already gave us.}{\Go{en3-239}{III.239}\enspace \Go{en3-243}{III.243}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 95}}
\Gloss{197}{\SA{मन्त्र}\allowbreak\hskip .5em\relax \SA{तन्त्र}}{mantra, tantra}{mantra, tantra}{A mantra is a formula used to bring something about. The tantras give rules for such practices. Can the effect be explained by the sounds alone if the same sounds elsewhere lack that power?}{\Go{en1-292}{I.292}\enspace \Go{en1-309}{I.309}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 149}}
\Gloss{182}{\SA{मल}}{mala}{stain}{The image is of a luminous mind to which stains come as visitors. The argument turns on whether they can be removed.}{\Go{en2-208}{II.208}\enspace \Go{en2-213}{II.213}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 10}}
\Gloss{259}{\SA{महामुनि}}{mahāmuni}{great sage}{The Buddha. What sets him apart in this argument is the purpose for which he practices the means of ending suffering.}{\Go{en2-138}{II.138}\enspace\textperiodcentered\enspace \Go{refPe}{Pecchia, p. 177}}
\Gloss{169}{\SA{मार्ग}}{mārga}{way}{The fourth truth concerns a way that one can follow. Explaining the way, practicing it and reaching its end play different parts in the argument.}{\Go{en2-142}{II.142}\enspace \Go{en2-145}{II.145}\enspace \Go{en2-205}{II.205}\enspace\textperiodcentered\enspace \Go{refHay}{Hayes (2004), p. 37}}
\Gloss{237}{\SA{मुख्य}\allowbreak\hskip .5em\relax \SA{गौण}\allowbreak\hskip .5em\relax \SA{उपचार}}{mukhya, gauṇa, upacāra}{in its own sense, in a transferred sense, transferred use}{We call a lion a lion in the ordinary use of the word. Calling a young man a lion carries the name over on the strength of a likeness.}{\Go{en2-94}{II.94}\enspace \Go{en3-36}{III.36}\enspace \Go{en3-159}{III.159}\enspace\textperiodcentered\enspace \Go{refSepL}{Deshpande, §7}}
\Gloss{185}{\SA{मोक्ष}\allowbreak\hskip .5em\relax \SA{मुक्ति}\allowbreak\hskip .5em\relax \SA{निर्मोक्ष}}{mokṣa, mukti, nirmokṣa}{liberation}{What would have to change for someone bound to be free? At II.203 the question concerns the cause of suffering. At II.253 the text asks what seeing emptiness brings about.}{\Go{en2-191}{II.191}\enspace \Go{en2-203}{II.203}\enspace \Go{en2-253}{II.253}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 111}}
\Gloss{13}{\SA{मोह}}{moha}{delusion}{A treatise dispels it. Kindness alone cannot put an end to the faults as long as it leaves delusion untouched.}{\Go{en2-5}{II.5}\enspace \Go{en2-212}{II.212}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 4}}
\bookmark[dest=g20,level=1]{y   yogin}%
\Gloss{20}{\SA{योगिन्}}{yogin}{yogin}{Someone who practices meditation. A vivid appearance alone is no guarantee of knowledge, even after long practice.}{\Go{en3-281}{III.281}\enspace \Go{en3-286}{III.286}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 61}}
\Gloss{129}{\SA{योग्यता}\allowbreak\hskip .5em\relax \SA{योग्य}}{yogyatā, yogya}{fitness, fit, capacity}{Fitness is always fitness for something. A thing can be fit to bear a name before people settle on a name for it.}{\Go{en1-329}{I.329}\enspace \Go{en3-365}{III.365}\enspace \Go{en4-111}{IV.111}\enspace\textperiodcentered\enspace \Go{refPe}{Pecchia, p. 172}}
\bookmark[dest=g178,level=1]{r   r\unichar{257}ga}%
\Gloss{178}{\SA{राग}}{rāga}{desire, passion}{Does the fact that someone speaks prove the presence of desire? The example tests whether the same effect could come about in some other way.}{\Go{en1-11}{I.11}\enspace \Go{en1-12}{I.12}\enspace \Go{en2-131}{II.131}\enspace \Go{en2-152}{II.152}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 12}}
\bookmark[dest=g235,level=1]{l   lak\unichar{7779}a\unichar{7751}a}%
\Gloss{235}{\SA{लक्षण}}{lakṣaṇa}{mark, definition}{A definition may give several marks of one thing. Four expressions in the definition of a thesis set four conditions on what is to be proved.}{\Go{en4-28}{IV.28}\enspace \Go{en4-121}{IV.121}\enspace\textperiodcentered\enspace \Go{refSt09}{Steinkellner (2009), p. 195}}
\Gloss{157}{\SA{लङ्घन}}{laṅghana}{jumping, a jump}{A jump depends on strength and effort. One jump by itself does not produce the next, and there is a limit to how far one can jump.}{\Go{en2-120}{II.120}\enspace \Go{en2-127}{II.127}\enspace\textperiodcentered\enspace \Go{refEl18}{Eltschinger (2011), p. 47}}
\Gloss{83}{\SA{लिङ्ग}}{liṅga}{sign}{What we recognize first and from which we infer something else. Smoke points to fire. The fire can give rise to our awareness of the smoke before we know of the fire.}{\Go{en1-129}{I.129}\enspace \Go{en3-81}{III.81}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 309}}
\Gloss{205}{\SA{लोक}}{loka}{people, the world}{For how people use a word, look to ordinary speech. The extravagant rule imagined at IV.55 goes beyond anything in this world.}{\Go{en1-319}{I.319}\enspace \Go{en4-55}{IV.55}\enspace \Go{en4-122}{IV.122}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 49}}
\bookmark[dest=g198,level=1]{v   var\unichar{7751}a}%
\Gloss{198}{\SA{वर्ण}}{varṇa}{speech sound}{A sound that can recur in different words. The example of two short vowels tests whether we hear a long sound in parts.}{\Go{en1-240}{I.240}\enspace \Go{en1-247}{I.247}\enspace \Go{en3-485}{III.485}\enspace \Go{en3-492}{III.492}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 261}}
\Gloss{58}{\SA{वस्तु}\allowbreak\hskip .5em\relax \SA{अवस्तु}}{vastu, avastu}{real thing, what is unreal}{One test of reality is whether anything can come of the thing in question. Even producing a cognition would count.}{\Go{en1-46}{I.46}\enspace \Go{en1-166}{I.166}\enspace \Go{en3-50}{III.50}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 134}}
\Gloss{200}{\SA{वाक्य}}{vākya}{sentence}{Can a sentence be something over and above its sounds? A separate question is what a speaker rules out by uttering a sentence.}{\Go{en1-247}{I.247}\enspace \Go{en1-259}{I.259}\enspace \Go{en4-192}{IV.192}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 53}}
\Gloss{42}{\SA{वाचक}\allowbreak\hskip .5em\relax \SA{वाच्य}}{vācaka, vācya}{expressing, what words express}{The word “cook” can pick out many people who cook. At II.102 the second form has a different use. It tells us what else needs explaining.}{\Go{en1-157}{I.157}\enspace \Go{en1-185}{I.185}\enspace \Go{en3-117}{III.117}\enspace \Go{en2-102}{II.102}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 44}}
\Gloss{252}{\SA{वाद}\allowbreak\hskip .5em\relax \SA{वादिन्}}{vāda, vādin}{doctrine, debater}{One form names a position someone puts forward, the other the person defending it. A conflict with a treatise need not be a fault in what that person said.}{\Go{en1-184}{I.184}\enspace \Go{en4-60}{IV.60}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 368}}
\Gloss{143}{\SA{वासना}}{vāsanā}{latent trace}{An earlier experience can leave a capacity for another to arise. What stirs that capacity into activity helps determine which cognition comes next.}{\Go{en1-205}{I.205}\enspace \Go{en3-336}{III.336}\enspace \Go{en3-395}{III.395}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 27}}
\Gloss{37}{\SA{विकल्प}}{vikalpa}{conceptual thought, alternative}{It takes conceptual thought to grasp what is general. In a dilemma the same word can mean an alternative to be considered.}{\Go{en3-75}{III.75}\enspace \Go{en4-276}{IV.276}\enspace \Go{en1-277}{I.277}\enspace \Go{en1-278}{I.278}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 68}}
\Gloss{246}{\SA{विचार}\allowbreak\hskip .5em\relax \SA{विचारण}\allowbreak\hskip .5em\relax \SA{चिन्ता}}{vicāra, vicāraṇa, cintā}{examination, inquiry, thought}{Asking what causes a cognition takes us beyond agreeing on what appears in it. The same vocabulary can describe ordinary thought, as when someone puts all thoughts aside.}{\Go{en2-6}{II.6}\enspace \Go{en3-54}{III.54}\enspace \Go{en3-124}{III.124}\enspace \Go{en3-334}{III.334}\enspace \Go{en4-101}{IV.101}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 36}}
\Gloss{50}{\SA{विच्छेद}}{viccheda}{separation, exclusion}{To speak of the horn of a cow we need only see no separation between horn and cow. When a word indicates one exclusion, it may leave another open. At IV.220 the issue is exclusion from dissimilar cases.}{\Go{en1-131}{I.131}\enspace \Go{en3-150}{III.150}\enspace \Go{en3-153}{III.153}\enspace \Go{en4-220}{IV.220}\enspace\textperiodcentered\enspace \Go{refIw}{Iwata, p. 236}}
\Gloss{67}{\SA{विजाति}\allowbreak\hskip .5em\relax \SA{विजातीय}\allowbreak\hskip .5em\relax \SA{स्वजाति}}{vijāti, vijātīya, svajāti}{of another kind, of the same kind}{The colors we see at once in a painting need not be of one kind. A cognition can also be said to arise from another of its own kind.}{\Go{en3-205}{III.205}\enspace \Go{en3-520}{III.520}\enspace \Go{en4-216}{IV.216}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 262}}
\Gloss{148}{\SA{विज्ञान}}{vijñāna}{cognition, consciousness}{What grasps an object. When one such act is said to cause another, “cognition” lets us count them. In speaking of a feature of all such acts, “consciousness” can serve.}{\Go{en2-112}{II.112}\enspace \Go{en2-206}{II.206}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 47}}
\Gloss{118}{\SA{विधि}\allowbreak\hskip .5em\relax \SA{विधान}}{vidhi, vidhāna}{affirmation, affirming}{To affirm a property is to say that the subject has it. Saying that a pot is blue can leave all its other properties out of consideration.}{\Go{en4-225}{IV.225}\enspace \Go{en4-232}{IV.232}\enspace \Go{en4-221}{IV.221}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 94}}
\Gloss{96}{\SA{विपक्ष}}{vipakṣa}{dissimilar case, opposing state}{A dissimilar case lacks the property to be proved. The point of comparison can change. In the account of compassion the word refers to a state that hinders it.}{\Go{en1-12}{I.12}\enspace \Go{en2-129}{II.129}\enspace \Go{en4-238}{IV.238}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 119}}
\Gloss{242}{\SA{विपर्यय}\allowbreak\hskip .5em\relax \SA{विपरीत}}{viparyaya, viparīta}{the opposite, the reverse}{A reason can prove the opposite of the intended conclusion. An order can also be reversed, as when we ask which we must perceive first, a universal or what bears it.}{\Go{en1-15}{I.15}\enspace \Go{en1-156}{I.156}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 157}}
\Gloss{110}{\SA{विरुद्ध}}{viruddha}{contradictory, incompatible}{A contradictory reason establishes the opposite of the intended conclusion. In another use, finding one thing can rule out the presence of something incompatible with it, as fire can rule out cold.}{\Go{en1-4}{I.4}\enspace \Go{en1-191}{I.191}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 80}}
\Gloss{111}{\SA{विरुद्धाव्यभिचारिन्}}{viruddhāvyabhicārin}{leading unfailingly to the opposite conclusion}{Could two reasons each unfailingly prove the opposite of what the other proves? At IV.117 Dharmakīrti rules this out where inference can settle the matter.}{\Go{en4-65}{IV.65}\enspace \Go{en4-117}{IV.117}\enspace\textperiodcentered\enspace \Go{refMo14}{Moriyama (2014), p. 126}}
\Gloss{112}{\SA{विरोध}}{virodha}{conflict}{Difference alone need not put two things in conflict. A state of mind that can coexist with delusion cannot by itself put an end to the faults rooted in it.}{\Go{en2-212}{II.212}\enspace \Go{en2-214}{II.214}\enspace \Go{en2-215}{II.215}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 5}}
\Gloss{45}{\SA{विवक्षा}}{vivakṣā}{what the speaker means to say}{What we can learn from the words alone. Whether things are as the speaker says is a further question.}{\Go{en1-213}{I.213}\enspace \Go{en1-327}{I.327}\enspace \Go{en2-2}{II.2}\enspace \Go{en2-16}{II.16}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 97}}
\Gloss{241}{\SA{विवेक}\allowbreak\hskip .5em\relax \SA{विवेकिन्}}{viveka, vivekin}{being separate, separate, being free of}{We can distinguish the colors of a cloth. Can we separate the color we experience from the experience of it? In the argument about judgment, what drops away is a mistaken attribution.}{\Go{en3-222}{III.222}\enspace \Go{en3-389}{III.389}\enspace \Go{en1-49}{I.49}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 258}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 349}}
\Gloss{69}{\SA{विशेष}}{viśeṣa}{distinction, particular}{What perception takes in at once may have no parts, yet we can make several different judgments about it. The word can pick out the thing or the respect in which we distinguish it.}{\Go{en1-58}{I.58}\enspace \Go{en1-170}{I.170}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 167}}
\Gloss{57}{\SA{विशेष्य}}{viśeṣya}{what is qualified}{In “a blue lotus,” the lotus is what the word “blue” qualifies. Moving a restrictive particle from one member to the other changes the claim.}{\Go{en3-145}{III.145}\enspace \Go{en4-191}{IV.191}\enspace \Go{en4-192}{IV.192}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 191}}
\Gloss{209}{\SA{विषय}\allowbreak\hskip .5em\relax \SA{गोचर}}{viṣaya, gocara}{object, range}{What does a cognition concern? What falls within the reach of a sense? Something in the eye’s range is something we could see.}{\Go{en3-9}{III.9}\enspace \Go{en3-148}{III.148}\enspace \Go{en3-196}{III.196}\enspace \Go{en3-314}{III.314}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 97}}
\Gloss{3}{\SA{विसंवाद}}{visaṃvāda}{deceiving, being wrong}{A cognition can be free of conceptual thought and still deceive us. The converse test applies to a teaching at I.215.}{\Go{en3-300}{III.300}\enspace \Go{en1-215}{I.215}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 142}}
\Gloss{193}{\SA{वेद}}{veda}{Veda}{Who knows what the Veda means? I.317 plays on the name and on related words for knowing and making known.}{\Go{en1-317}{I.317}\enspace \Go{en1-340}{I.340}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 33}}
\Gloss{267}{\SA{वेद्य}\allowbreak\hskip .5em\relax \SA{वेदक}}{vedya, vedaka}{what one is aware of, what is aware}{These two expressions give the object and subject of awareness. Can cognition itself have both forms if the thing it knows lies outside it?}{\Go{en3-330}{III.330}\enspace \Go{en3-331}{III.331}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 572}}
\Gloss{180}{\SA{वैराग्य}\allowbreak\hskip .5em\relax \SA{विराग}\allowbreak\hskip .5em\relax \SA{विरक्त}}{vairāgya, virāga, virakta}{freedom from desire, free from desire}{Could someone free from desire still take birth? Another test concerns the person who longs to be rid of pain. Wanting a different state can still be a form of attachment.}{\Go{en2-186}{II.186}\enspace \Go{en2-237}{II.237}\enspace \Go{en2-250}{II.250}\enspace \Go{en2-252}{II.252}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 187}}
\Gloss{68}{\SA{व्यक्ति}}{vyakti}{individual, manifestation}{An individual is one member of a kind. In the debate about speech the question is how a sound held to exist all along could become audible.}{\Go{en1-71}{I.71}\enspace \Go{en1-150}{I.150}\enspace \Go{en1-261}{I.261}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 346}}
\Gloss{203}{\SA{व्यञ्जक}\allowbreak\hskip .5em\relax \SA{व्यङ्ग्य}}{vyañjaka, vyaṅgya}{what makes manifest, what is made manifest}{A lamp makes a pot visible. What if we had to see the pot before we could recognize the lamp? The order in which the two become known matters to the example.}{\Go{en1-156}{I.156}\enspace \Go{en3-477}{III.477}\enspace\textperiodcentered\enspace \Go{refMo14}{Moriyama (2014), p. 136}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 372}}
\Gloss{98}{\SA{व्यतिरेक}\allowbreak\hskip .5em\relax \SA{व्यतिरेकिता}}{vyatireka, vyatirekitā}{co-absence, being separate}{Wherever the property to be proved is absent, the reason is absent. Simply failing to find a counterexample leaves room for doubt. At II.63 the issue is whether two things are distinct.}{\Go{en1-14}{I.14}\enspace \Go{en1-290}{I.290}\enspace \Go{en2-63}{II.63}\enspace \Go{en4-206}{IV.206}\enspace \Go{en4-207}{IV.207}\enspace\textperiodcentered\enspace \Go{refIw}{Iwata, p. 236}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 130}}
\Gloss{274}{\SA{व्यतिरेकिन्}}{vyatirekin}{a reason resting on co-absence alone}{The proponent offers only cases in which both the reason and what it is supposed to prove are absent. Can breath establish a self on this basis?}{\Go{en4-207}{IV.207}\enspace \Go{en4-218}{IV.218}\enspace \Go{en4-259}{IV.259}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 130}\enspace\textperiodcentered\enspace \Go{refOno}{Ono (1999), p. 312}}
\Gloss{107}{\SA{व्यभिचार}\allowbreak\hskip .5em\relax \SA{अव्यभिचार}}{vyabhicāra, avyabhicāra}{deviate, lead astray}{A reason deviates if it occurs even where the proposed conclusion fails. Finding one grain of rice cooked can leave the question open for the others in the pot.}{\Go{en1-13}{I.13}\enspace \Go{en1-191}{I.191}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 62}}
\Gloss{49}{\SA{व्यवच्छेद}}{vyavaccheda}{ruling out}{What a statement excludes. Where “only” belongs in a sentence makes a difference to what that sentence rules out.}{\Go{en1-96}{I.96}\enspace \Go{en4-190}{IV.190}\enspace \Go{en4-191}{IV.191}\enspace \Go{en4-192}{IV.192}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 535}}
\Gloss{10}{\SA{व्यवसाय}\allowbreak\hskip .5em\relax \SA{अध्यवसाय}\allowbreak\hskip .5em\relax \SA{अवसाय}}{vyavasāya, adhyavasāya, avasāya}{judging, taking for}{The act of taking what appears to be a particular thing. We can make such a judgment in error when two things look alike.}{\Go{en3-122}{III.122}\enspace \Go{en3-360}{III.360}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 259}}
\Gloss{8}{\SA{व्यवहार}}{vyavahāra}{everyday dealings, usage}{What people do in practice, including the conventions they rely on when they speak.}{\Go{en2-5}{II.5}\enspace \Go{en3-160}{III.160}\enspace \Go{en4-184}{IV.184}\enspace\textperiodcentered\enspace \Go{refTa}{Taber, p. 95}}
\Gloss{100}{\SA{व्यापक}\allowbreak\hskip .5em\relax \SA{व्याप्य}}{vyāpaka, vyāpya}{what pervades, what is pervaded}{Being a tree pervades being a śiṃśapā. If there are no trees, that rules out śiṃśapās. The absence of śiṃśapās would tell us nothing about other trees.}{\Go{en1-192}{I.192}\enspace \Go{en3-98}{III.98}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 115}}
\Gloss{243}{\SA{व्यापार}}{vyāpāra}{operation, what a speaker intends to do}{An instrument seems to do something to its object. Is there a further operation over and above the cognition? With speech the question is what the speaker sets out to convey.}{\Go{en3-308}{III.308}\enspace \Go{en2-2}{II.2}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 30}}
\Gloss{99}{\SA{व्याप्ति}\allowbreak\hskip .5em\relax \SA{व्याप्त}}{vyāpti, vyāpta}{pervasion, pervaded}{Fire pervades smoke in the sense that wherever there is smoke there is fire. The argument needs this direction. It does not require smoke wherever there is fire.}{\Go{en1-1}{I.1}\enspace \Go{en1-51}{I.51}\enspace \Go{en1-192}{I.192}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 72}}
\Gloss{48}{\SA{व्यावृत्ति}\allowbreak\hskip .5em\relax \SA{व्यावृत्त}}{vyāvṛtti, vyāvṛtta}{being set apart, set apart}{Each thing differs even from others we count as being of its own kind. Which contrast we attend to determines which of those differences a word brings out.}{\Go{en1-40}{I.40}\enspace \Go{en1-41}{I.41}\enspace \Go{en4-260}{IV.260}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 183}}
\bookmark[dest=g128,level=1]{\unichar{347}   \unichar{347}akti}%
\Gloss{128}{\SA{शक्ति}\allowbreak\hskip .5em\relax \SA{सामर्थ्य}}{śakti, sāmarthya}{capacity, what something can do}{Substances can have different capacities under different conditions. What could it mean for a thing to survive unchanged while its capacity disappeared?}{\Go{en1-11}{I.11}\enspace \Go{en1-21}{I.21}\enspace \Go{en2-161}{II.161}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 183}}
\Gloss{38}{\SA{शब्द}}{śabda}{word, sound}{Sound as something we hear can be the subject of a proof. When we ask what it means, the same term often calls for “word.”}{\Go{en1-59}{I.59}\enspace \Go{en1-213}{I.213}\enspace \Go{en4-175}{IV.175}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 26}}
\Gloss{276}{\SA{शब्दार्थ}}{śabdārtha}{what a word means}{A word can bring something to mind whether or not a thing answering to it exists. That is why we can go on to affirm or deny that there is such a thing.}{\Go{en3-287}{III.287}\enspace \Go{en4-228}{IV.228}\enspace \Go{en4-229}{IV.229}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 519}}
\Gloss{159}{\SA{शास्तृ}\allowbreak\hskip .5em\relax \SA{शासन}}{śāstṛ, śāsana}{teacher, teaching}{Dignāga calls the Buddha a teacher. Dharmakīrti uses the word for teaching even of the practice by which the Buddha came to know the way. He undertook it in order to teach.}{\Go{en2-132}{II.132}\enspace \Go{en2-138}{II.138}\enspace \Go{en2-139}{II.139}\enspace \Go{en2-281}{II.281}\enspace\textperiodcentered\enspace \Go{refTa}{Taber, p. 85}}
\Gloss{14}{\SA{शास्त्र}}{śāstra}{treatise, teaching}{What a debater means to prove need not include everything a treatise says about the subject.}{\Go{en4-42}{IV.42}\enspace \Go{en4-53}{IV.53}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 55}}
\Gloss{175}{\SA{शून्यता}}{śūnyatā}{emptiness}{What is empty of what? In II the issue is the self we take ourselves to have. In III it is the division of a cognition into an act of grasping and something grasped.}{\Go{en2-215}{II.215}\enspace \Go{en2-253}{II.253}\enspace \Go{en3-212}{III.212}\enspace \Go{en3-213}{III.213}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 156}}
\Gloss{109}{\SA{शेषवत्}}{śeṣavat}{leaving something open}{Take the body alone as a reason to infer desire. What if something more is needed? The possibility remains open that the proposed reason could occur without the conclusion holding.}{\Go{en1-11}{I.11}\enspace \Go{en1-14}{I.14}\enspace \Go{en4-146}{IV.146}\enspace\textperiodcentered\enspace \Go{refPe}{Pecchia, p. 183}}
\Gloss{258}{\SA{शैक्ष}\allowbreak\hskip .5em\relax \SA{अशैक्ष}}{śaikṣa, aśaikṣa}{in training, beyond training}{The distinction concerns whether there is still training to complete on the path. Both groups enter the comparison with the Buddha.}{\Go{en2-281}{II.281}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 156}}
\Gloss{273}{\SA{श्रावणत्व}}{śrāvaṇatva}{audibility}{Can we tell whether sound is permanent from the fact that we hear it? There is nothing apart from sound with which to make the comparison.}{\Go{en4-218}{IV.218}\enspace \Go{en4-219}{IV.219}\enspace \Go{en4-259}{IV.259}\enspace\textperiodcentered\enspace \Go{refIw}{Iwata, p. 246}\enspace\textperiodcentered\enspace \Go{refOno}{Ono (1999), p. 304}}
\Gloss{39}{\SA{श्रुति}}{śruti}{word, hearing, Vedic text}{What we hear can be the sound of a word. When the example is an injunction to offer a sacrifice, the source of the injunction is the Veda.}{\Go{en1-91}{I.91}\enspace \Go{en1-137}{I.137}\enspace \Go{en1-318}{I.318}\enspace \Go{en3-135}{III.135}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 44}}
\bookmark[dest=g44,level=1]{s   sa\unichar{7747}keta}%
\Gloss{44}{\SA{संकेत}\allowbreak\hskip .5em\relax \SA{समय}}{saṃketa, samaya}{convention}{What we have learned to use a word for. A convention has to extend beyond the particular thing present when we learn it.}{\Go{en1-92}{I.92}\enspace \Go{en1-110}{I.110}\enspace \Go{en3-249}{III.249}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 87}}
\Gloss{233}{\SA{संख्या}}{saṃkhyā}{number, counting}{We may count the objects before us. Does the number itself also appear to us? In another argument the count is of the means of knowledge.}{\Go{en2-91}{II.91}\enspace \Go{en3-64}{III.64}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 560}\enspace\textperiodcentered\enspace \Go{refSt09}{Steinkellner (2009), p. 195}}
\Gloss{263}{\SA{संनिवेश}\allowbreak\hskip .5em\relax \SA{संस्थान}}{saṃniveśa, saṃsthāna}{shape, arrangement}{An arrangement of parts can sometimes tell us that someone directed the work. How close must the resemblance be before we can carry the inference over to another case?}{\Go{en2-10}{II.10}\enspace \Go{en2-11}{II.11}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 77}\enspace\textperiodcentered\enspace \Go{refMo}{Moriyama (2021), p. 84}}
\Gloss{229}{\SA{संयोग}}{saṃyoga}{contact, coming together}{If we see gold and quicksilver in contact, what would it take to see the contact itself? The argument asks what we can perceive without perceiving the two things in contact.}{\Go{en2-89}{II.89}\enspace \Go{en2-91}{II.91}\enspace \Go{en4-152}{IV.152}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 159}}
\Gloss{53}{\SA{संवृति}\allowbreak\hskip .5em\relax \SA{सांवृत}}{saṃvṛti, sāṃvṛta}{covering, convention}{A thought can cover the differences between things with a single appearance. This is how things that differ come to count as alike. At III.3 the word marks what exists by convention.}{\Go{en1-68}{I.68}\enspace \Go{en1-69}{I.69}\enspace \Go{en3-3}{III.3}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 4}}
\Gloss{22}{\SA{संवेदन}\allowbreak\hskip .5em\relax \SA{संवित्ति}\allowbreak\hskip .5em\relax \SA{संविद्}\allowbreak\hskip .5em\relax \SA{वेदन}}{saṃvedana, saṃvitti, saṃvid, vedana}{awareness}{What we are aware of can be specified by a compound. In III.320 the question is what makes this an awareness of the object.}{\Go{en3-320}{III.320}\enspace \Go{en3-397}{III.397}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 98}}
\Gloss{12}{\SA{संशय}\allowbreak\hskip .5em\relax \SA{सन्देह}}{saṃśaya, sandeha}{doubt}{A reason can leave a question open even when we have never seen it fail.}{\Go{en1-14}{I.14}\enspace \Go{en4-239}{IV.239}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 40}}
\Gloss{142}{\SA{संस्कार}}{saṃskāra}{preparation, trace, what is conditioned}{The ear can be prepared to hear. What we hear can leave a trace. In the account of suffering the same word extends to everything that comes about through conditions.}{\Go{en1-254}{I.254}\enspace \Go{en2-79}{II.79}\enspace \Go{en2-252}{II.252}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 191}}
\Gloss{245}{\SA{संस्थिति}\allowbreak\hskip .5em\relax \SA{व्यवस्था}\allowbreak\hskip .5em\relax \SA{व्यवस्थिति}\allowbreak\hskip .5em\relax \SA{स्थिति}}{saṃsthiti, vyavasthā, vyavasthiti, sthiti}{arrangement, distinguishing roles}{We distinguish an instrument from a result by the roles they play. Two aspects of one cognition can supply those roles.}{\Go{en1-42}{I.42}\enspace \Go{en3-315}{III.315}\enspace \Go{en3-319}{III.319}\enspace \Go{en3-364}{III.364}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 188}}
\Gloss{139}{\SA{सकृत्}\allowbreak\hskip .5em\relax \SA{युगपद्}}{sakṛt, yugapad}{at once, once}{One word can mean “on a single occasion,” the other “at the same time.” In the example of the scattered sesame seeds the question is whether one act of seeing takes them in together.}{\Go{en3-133}{III.133}\enspace \Go{en3-197}{III.197}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 120}}
\Gloss{171}{\SA{सत्कायदर्शन}\allowbreak\hskip .5em\relax \SA{सत्कायदृष्टि}}{satkāyadarśana, satkāyadṛṣṭi}{the view that there is a self}{The view takes what goes to make up a person as “I” or “mine.” Dharmakīrti traces other faults to it and identifies it with delusion.}{\Go{en1-222}{I.222}\enspace \Go{en1-223}{I.223}\enspace \Go{en2-199}{II.199}\enspace \Go{en2-213}{II.213}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 3}}
\Gloss{61}{\SA{सत्ता}\allowbreak\hskip .5em\relax \SA{सत्त्व}}{sattā, sattva}{existence, presence, living being}{“Existence” can itself be proposed as a reason. In a proof one also asks whether the reason is present in the subject. In talk of compassion a living being may be meant.}{\Go{en1-35}{I.35}\enspace \Go{en1-187}{I.187}\enspace \Go{en1-290}{I.290}\enspace \Go{en2-195}{II.195}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 349}}
\Gloss{172}{\SA{सत्त्वदर्शन}\allowbreak\hskip .5em\relax \SA{सत्त्वदृष्टि}}{sattvadarśana, sattvadṛṣṭi}{the view of a living being}{At II.201 it is the very thought “I.” Someone could give up a theory learned from a treatise and still have this inborn view.}{\Go{en2-201}{II.201}\enspace \Go{en2-257}{II.257}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 7}}
\Gloss{251}{\SA{सत्य}\allowbreak\hskip .5em\relax \SA{मिथ्या}}{satya, mithyā}{true, false}{One speaker traces false speech to the faults of a speaker. Another turns the argument around by tracing true speech to a speaker’s good qualities. What follows in either case for words with no speaker?}{\Go{en1-224}{I.224}\enspace \Go{en1-225}{I.225}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 47}}
\Gloss{164}{\SA{सत्यचतुष्टय}\allowbreak\hskip .5em\relax \SA{चतुःसत्य}}{satyacatuṣṭaya, catuḥsatya}{the four truths}{Suffering, its origin, its ceasing and the way to bring it to an end. The discussion of protection in II opens into an account of all four.}{\Go{en2-146}{II.146}\enspace \Go{en2-147}{II.147}\enspace \Go{en2-270}{II.270}\enspace\textperiodcentered\enspace \Go{refHay}{Hayes (2004), p. 37}}
\Gloss{144}{\SA{सन्तान}}{santāna}{stream}{A succession whose earlier moments help bring about later ones. In asking what keeps a mind going, Dharmakīrti asks what sustains this succession.}{\Go{en2-114}{II.114}\enspace \Go{en2-189}{II.189}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 76}}
\Gloss{154}{\SA{सन्धि}\allowbreak\hskip .5em\relax \SA{प्रतिसन्धि}\allowbreak\hskip .5em\relax \SA{प्रतिसन्धान}}{sandhi, pratisandhi, pratisandhāna}{joining on, connecting}{Can the final thought in one life lead on to a thought in another? At III.376 there is a different question about connection. How can speaker and hearer take themselves to be talking about the same thing?}{\Go{en2-36}{II.36}\enspace \Go{en2-45}{II.45}\enspace \Go{en2-197}{II.197}\enspace \Go{en3-376}{III.376}\enspace\textperiodcentered\enspace \Go{refHay}{Hayes (2004), p. 40}}
\Gloss{95}{\SA{सपक्ष}}{sapakṣa}{similar case}{A further case counts as similar in just the respect we are trying to prove. If we want to prove that sound is impermanent, we need a case we already know to be impermanent.}{\Go{en4-238}{IV.238}\enspace \Go{en4-243}{IV.243}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 119}}
\Gloss{126}{\SA{समनन्तर}\allowbreak\hskip .5em\relax \SA{अनन्तरप्रत्यय}}{samanantara, anantarapratyaya}{immediately preceding condition, cognition just before}{One cognition can give rise to the next. Must the later one also be aware of the earlier one? III.323 asks what would follow from a proposed definition.}{\Go{en3-243}{III.243}\enspace \Go{en3-323}{III.323}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 343}}
\Gloss{228}{\SA{समवाय}}{samavāya}{inherence}{The relation meant to hold a quality to its substance, a universal to its bearer or a whole to its parts. Does saying that the cloth is in the threads show that we see such a relation?}{\Go{en2-69}{II.69}\enspace \Go{en3-149}{III.149}\enspace \Go{en4-155}{IV.155}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 428}}
\Gloss{278}{\SA{समवायि कारणम्}}{samavāyi kāraṇam}{cause in which something inheres}{Threads are said to be causes in which the cloth inheres. If a whole were a substance, what could inhere in it? The verse considers qualities and motion.}{\Go{en4-154}{IV.154}\enspace \Go{en4-155}{IV.155}\enspace\textperiodcentered\enspace \Go{refSet}{Sethi, §6.2}}
\Gloss{46}{\SA{समारोप}\allowbreak\hskip .5em\relax \SA{आरोप}\allowbreak\hskip .5em\relax \SA{अध्यारोप}}{samāropa, āropa, adhyāropa}{superimposition}{Taking something to have a feature it lacks. Settling the question about one feature removes a particular superimposition and can leave others untouched.}{\Go{en1-49}{I.49}\enspace \Go{en1-50}{I.50}\enspace \Go{en1-57}{I.57}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 152}}
\Gloss{234}{\SA{सम्बन्ध}\allowbreak\hskip .5em\relax \SA{असम्बन्ध}}{sambandha, asambandha}{relation, absence of a relation}{A word can tell us about a thing because people have agreed to use it that way. What could make that relation permanent if neither of the things related lasts?}{\Go{en1-158}{I.158}\enspace \Go{en1-226}{I.226}\enspace \Go{en1-231}{I.231}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 45}}
\Gloss{124}{\SA{सहकारिन्}}{sahakārin}{helping cause, working together}{A cause can help to bring about an effect without supplying what the effect continues from. Heat can make copper melt.}{\Go{en1-164}{I.164}\enspace \Go{en2-62}{II.62}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 234}}
\Gloss{224}{\SA{सहसंवित्ति}}{sahasaṃvitti}{invariably being aware of both together}{Can we separate an object as it appears from our awareness of it? Blue and yellow can appear apart. Blue as experienced and our experience of it cannot. At III.397 this pairing helps explain the two forms of cognition.}{\Go{en3-387}{III.387}\enspace \Go{en3-388}{III.388}\enspace \Go{en3-389}{III.389}\enspace \Go{en3-397}{III.397}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 387}}
\Gloss{156}{\SA{सात्मीभाव}\allowbreak\hskip .5em\relax \SA{सात्मता}\allowbreak\hskip .5em\relax \SA{सात्म्य}\allowbreak\hskip .5em\relax \SA{सात्मत्व}}{sātmībhāva, sātmatā, sātmya, sātmatva}{becoming second nature}{A capacity cultivated through practice may come to operate on its own. At II.129 the example is compassion when opposing states no longer hinder it.}{\Go{en1-220}{I.220}\enspace \Go{en2-129}{II.129}\enspace \Go{en2-206}{II.206}\enspace \Go{en2-217}{II.217}\enspace\textperiodcentered\enspace \Go{refEl18}{Eltschinger (2011), p. 51}}
\Gloss{81}{\SA{साधन}}{sādhana}{proof, means}{What brings something about. The question in II is what made the Buddha a means of knowledge. In IV the question is what would convince another person.}{\Go{en2-7}{II.7}\enspace \Go{en2-34}{II.34}\enspace \Go{en4-6}{IV.6}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 158}}
\Gloss{80}{\SA{साध्य}}{sādhya}{what is to be proved}{The aim of the argument determines what needs proof. When someone argues that the eyes serve another, that person may mean to prove that they serve a self.}{\Go{en4-28}{IV.28}\enspace \Go{en4-29}{IV.29}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 155}}
\Gloss{127}{\SA{सामग्री}}{sāmagrī}{full set of causes}{Even a single effect calls for several causes. One thing can help bring about different effects by entering into different sets.}{\Go{en1-8}{I.8}\enspace \Go{en3-534}{III.534}\enspace \Go{en4-249}{IV.249}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 163}}
\Gloss{66}{\SA{सामान्य}\allowbreak\hskip .5em\relax \SA{जाति}}{sāmānya, jāti}{universal, kind, birth}{We recognize another cow as a cow. Is there one permanent thing in every individual cow to account for that? In the discussion of rebirth, jāti also means birth.}{\Go{en1-75}{I.75}\enspace \Go{en1-150}{I.150}\enspace \Go{en2-261}{II.261}\enspace \Go{en3-27}{III.27}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 35}}
\Gloss{65}{\SA{सामान्यलक्षण}}{sāmānyalakṣaṇa}{the general}{What we think of as common to different fires can figure in an inference. It will never burn anything.}{\Go{en3-3}{III.3}\enspace \Go{en3-51}{III.51}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 456}}
\Gloss{213}{\SA{सारूप्य}\allowbreak\hskip .5em\relax \SA{ताद्रूप्य}}{sārūpya, tādrūpya}{resemblance, having its form}{A cognition is said to take the form of its object. How far does that let us tell which object it is a cognition of? III.320 tests an answer.}{\Go{en3-305}{III.305}\enspace \Go{en3-320}{III.320}\enspace \Go{en3-442}{III.442}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 229}}
\Gloss{87}{\SA{सिद्ध}\allowbreak\hskip .5em\relax \SA{असिद्ध}}{siddha, asiddha}{established, unestablished}{Saying “because there is smoke” gets us nowhere if the presence of smoke at the place in question is still in doubt. The reason itself has to be established.}{\Go{en1-15}{I.15}\enspace \Go{en1-192}{I.192}\enspace \Go{en4-29}{IV.29}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 346}}
\Gloss{253}{\SA{सिद्धान्त}}{siddhānta}{doctrine of a school}{Do you need to subscribe to a school before you can infer fire from smoke? In the next verse doctrines appear as spirits that possess people.}{\Go{en4-53}{IV.53}\enspace \Go{en4-54}{IV.54}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 242}}
\Gloss{166}{\SA{सुख}}{sukha}{happiness, pleasure}{We seek happiness. In the account of perception the question is what it is to feel pleasure, and whether pleasure itself is an act of awareness.}{\Go{en2-80}{II.80}\enspace \Go{en2-152}{II.152}\enspace \Go{en3-251}{III.251}\enspace \Go{en3-457}{III.457}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 426}}
\Gloss{160}{\SA{सुगत}}{sugata}{the one who has gone well}{Three senses of “well” matter. The going is praiseworthy, admits of no return and leaves nothing unfinished. Near the end of II, “going” is also read as knowing.}{\Go{en2-139}{II.139}\enspace \Go{en2-140}{II.140}\enspace \Go{en2-141}{II.141}\enspace \Go{en2-142}{II.142}\enspace \Go{en2-281}{II.281}\enspace\textperiodcentered\enspace \Go{refPe}{Pecchia, p. 177}}
\Gloss{279}{\SA{सुवर्ण}\allowbreak\hskip .5em\relax \SA{माषक}\allowbreak\hskip .5em\relax \SA{सर्षप}}{suvarṇa, māṣaka, sarṣapa}{suvarṇa, māṣaka, mustard seed}{The first two are units for weighing gold. The argument turns on whether the totals agree when the pieces are weighed separately and together. The mustard seed marks a turning point in the comparison of very small weights.}{\Go{en4-158}{IV.158}\enspace \Go{en4-159}{IV.159}\enspace \Go{en4-160}{IV.160}\enspace \Go{en4-162}{IV.162}\enspace\textperiodcentered\enspace \Go{refBod}{Boddupalli, table 1}\enspace\textperiodcentered\enspace \Go{refYo24}{Yokoyama (2024), p. 1086}}
\Gloss{167}{\SA{स्कन्ध}}{skandha}{aggregate}{Manorathanandin lists five groups under this name. They are form, feeling, recognition, formations and consciousness. These are what the discussion of suffering at II.147 concerns.}{\Go{en2-147}{II.147}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 410}}
\Gloss{73}{\SA{स्थूल}}{sthūla}{extended, extension}{An expanse appears to us. Where could that extension be if each of the things said to give rise to it has none?}{\Go{en3-211}{III.211}\enspace \Go{en3-321}{III.321}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 280}}
\Gloss{207}{\SA{स्नान}}{snāna}{ritual bathing}{Does bathing remove demerit? The claim is set beside a claim about the root of demerit and tested for consistency.}{\Go{en1-340}{I.340}\enspace \Go{en4-107}{IV.107}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 77}}
\Gloss{176}{\SA{स्नेह}}{sneha}{attachment}{When the thought “I” is joined to love of oneself, the further wish for what pleases oneself follows.}{\Go{en1-222}{I.222}\enspace \Go{en2-217}{II.217}\enspace \Go{en2-218}{II.218}\enspace \Go{en2-235}{II.235}\enspace\textperiodcentered\enspace \Go{refER}{Eltschinger and Ratié, p. 187}}
\Gloss{30}{\SA{स्पष्ट}\allowbreak\hskip .5em\relax \SA{स्फुट}}{spaṣṭa, sphuṭa}{vivid, clear}{A vivid appearance can occur in sleep as well as when we are awake. Its vividness alone tells us nothing about the presence of the thing.}{\Go{en3-283}{III.283}\enspace \Go{en3-299}{III.299}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 129}}
\Gloss{202}{\SA{स्फोट}}{sphoṭa}{indivisible unit of speech, sphoṭa}{The sounds reach us one after another. On a view discussed here, they reveal a single undivided bearer of meaning. Dharmakīrti applies his objection to this view to the proposed order of sounds as well.}{\Go{en1-250}{I.250}\enspace \Go{en1-268}{I.268}\enspace\textperiodcentered\enspace \Go{refSepL}{Deshpande, §2}}
\Gloss{28}{\SA{स्मृति}}{smṛti}{memory, recollection}{The argument from memory asks how we could recall having a cognition unless we were aware of it at the time.}{\Go{en3-422}{III.422}\enspace \Go{en3-484}{III.484}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 93}}
\Gloss{62}{\SA{स्वभाव}}{svabhāva}{nature, feature, one’s own kind}{An inference can turn on what a thing is. Once we grant that it is a particular kind of tree, we have already granted that it is a tree. The converse need not hold.}{\Go{en1-2}{I.2}\enspace \Go{en1-40}{I.40}\enspace \Go{en1-167}{I.167}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 46}}
\Gloss{63}{\SA{स्वरूप}\allowbreak\hskip .5em\relax \SA{रूप}}{svarūpa, rūpa}{own form, form, color}{What form a cognition itself takes is one question. Whether the object has that form is another. Among the objects of the senses, form can mean visible color.}{\Go{en1-68}{I.68}\enspace \Go{en3-8}{III.8}\enspace \Go{en3-205}{III.205}\enspace \Go{en3-425}{III.425}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 371}}
\Gloss{206}{\SA{स्वर्ग}}{svarga}{heaven}{What does the person who makes a fire offering hope for? In commenting on the injunction, Śabara takes heaven to be joy, and denies that it is a substance.}{\Go{en1-318}{I.318}\enspace \Go{en1-320}{I.320}\enspace\textperiodcentered\enspace \Go{refEKT}{Eltschinger, Krasser and Taber, p. 70}}
\Gloss{64}{\SA{स्वलक्षण}}{svalakṣaṇa}{the particular}{This flame here can burn. Its presence or absence makes a difference to what appears to us. By the time we put a naming convention to use, that very particular is gone.}{\Go{en1-92}{I.92}\enspace \Go{en3-3}{III.3}\enspace \Go{en3-51}{III.51}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 34}}
\Gloss{19}{\SA{स्वसंवेदन}\allowbreak\hskip .5em\relax \SA{स्वसंवित्ति}\allowbreak\hskip .5em\relax \SA{स्वसंविद्}\allowbreak\hskip .5em\relax \SA{आत्मसंविद्}\allowbreak\hskip .5em\relax \SA{स्वविद्}\allowbreak\hskip .5em\relax \SA{आत्मसंवित्ति}}{svasaṃvedana, svasaṃvitti, svasaṃvid, ātmasaṃvid, svavid, ātmasaṃvitti}{self-awareness}{A cognition makes itself known without the help of a second cognition, as light shines in making other things visible. A pleasure or a pain is also known in experiencing it.}{\Go{en3-249}{III.249}\enspace \Go{en3-329}{III.329}\enspace \Go{en3-332}{III.332}\enspace \Go{en4-271}{IV.271}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 28}}
\Gloss{75}{\SA{स्वार्थ}\allowbreak\hskip .5em\relax \SA{परार्थ}}{svārtha, parārtha}{for oneself, for others, for the good of others}{Two chapter titles distinguish an inference one draws oneself from a proof one sets out for another. In the account of the sage’s compassion the question is whose good he seeks. At III.244 the first word means “its own object.”}{\Go{en2-138}{II.138}\enspace \Go{en3-244}{III.244}\enspace \Go{en4-6}{IV.6}\enspace \Go{en4-200}{IV.200}\enspace\textperiodcentered\enspace \Go{refIw}{Iwata, p. 225}}
\bookmark[dest=g82,level=1]{h   hetu}%
\Gloss{82}{\SA{हेतु}}{hetu}{reason, cause}{In a proof we ask what entitles us to infer something. In an account of how a thing arises we ask what produced it. Sanskrit can use one word for both.}{\Go{en1-1}{I.1}\enspace \Go{en2-24}{II.24}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 39}}
\Gloss{86}{\SA{हेत्वाभास}}{hetvābhāsa}{what only looks like a reason}{An argument may look convincing and yet fail to establish the point it was offered to prove.}{\Go{en1-1}{I.1}\enspace \Go{en4-62}{IV.62}\enspace\textperiodcentered\enspace \Go{refYi}{Yiannopoulos, p. 429}}

\bookmark[dest=earlier,level=0]{Earlier translations}
\PageHead{earlier}{Earlier translations}{Finding the same passage}
\Small{\Go{earlier0}{Opening}\qquad\Go{earlier1}{Chapter I}\qquad\Go{earlier2}{II}\qquad\Go{earlier3}{III}\qquad\Go{earlier4}{IV}\qquad\Go{studies}{Bibliography}}\par
\Para{Start with the names on the following pages. They lead to the \Go{studies}{bibliography}, with links to reading copies where possible. When a book was out of reach, we distinguish what could be learned from its contents, a review or a quotation. A quotation can be enough to compare a line. It cannot tell us how a translator handles a whole argument.}
\Para{A reader can follow large stretches of this work in earlier English translations, often with far more of the commentaries than we can give here. The present translation keeps a single thread through all four chapters. Chapter I opens with a rule. The reason cannot occur without what it proves. In chapter IV we learn what makes this certain. Compare \Go{en1-1}{I.1} with \Go{en4-201}{IV.201–206}.}
\Subhead{An earlier machine translation}
\Para{The library \Go{refIndikeMain}{Pramāṇa} offers an \href{https://indike.org/pramana/in.bauddha.sanskrit.darsana.pramana.dharmakirti.pramanavarttika~en-mt}{English translation} across all four chapters. It identifies this as unrevised work by Google Gemini 3.8 Flash, dated 8 November 2026. An earlier check compared a sample from chapter IV with the separate translation of its closing section. After the first draft of all four chapters we matched the library’s English with the \href{https://indike.org/pramana/in.bauddha.sanskrit.darsana.pramana.dharmakirti.pramanavarttika}{Sanskrit} by passage. The exact wording available to the system at translation time may have differed. The library lists \Go{refIndikeAux}{other machine translations} from Tibetan and from commentaries.}
\Para{For the opening verses see 1.1–2. Our I, II, III and IV correspond to its 3, 1, 2 and 4. In our copies, 220 entries here draw on two library records apiece for comparison. There are gaps at \Go{en1-340}{I.340}, the second half of \Go{en3-428}{III.428}, the middle of \Go{en4-260}{IV.260–261} and \Go{en4-286}{IV.286}. Compare the Sanskrit before deciding whether a difference is one of translation.}
\Subhead{Japanese, Chinese and Hindi editions}
\Para{The four Japanese volumes by \Go{refKhangkarFujinaka}{Tsultrim Kelsang Khangkar and Takashi Fujinaka} follow the chapter order II, III, I, IV with rGyal tshab’s Tibetan commentary. For Chinese see \Go{refFazun81}{Fazun}. We located records of these works. For Hindi we found listings for an edition with translation by \Go{refNyaupane22}{Kashinath Nyaupane} and for \Go{refYogindrananda}{Yogīndrānanda} on Prajñākaragupta. We could not compare their texts.}

\bookmark[dest=earlier1,level=1]{Opening and chapter I}
\PageHead{earlier1}{Earlier translations}{I\enspace Inference for oneself}
\Place{earlier0}
\CompareAt{opening}{\Go{eno1}{Opening verses}}{\Go{refHG}{Richard P. Hayes and Brendan S. Gillon} translate both stanzas on p. 2 and discuss them on pp. 13–15. Their translation of Dharmakīrti’s own commentary begins with I.1. Compare \Go{refHay}{Hayes} on his own, where the stanzas stand at the head of the chapter on the Buddha’s authority. For the opening homage compare also the sample of \Go{refMN64}{Satkari Mookerjee and Hojun Nagasaki}.}
\CompareAt{Ione}{\Go{en1-1}{I.1–38}}{For I.1–10 follow Hayes and Gillon. At \Go{en1-11}{I.11} turn to \Go{refGH08}{Gillon and Hayes}. Our references are to the page numbers in their online copies. For the opening rule compare \Go{refSt09}{Ernst Steinkellner}, especially on why the reason cannot occur without what it proves.}
\CompareAt{Itwo}{\Go{en1-40}{I.40–91}}{Mookerjee and Nagasaki reach I.51. We saw portions of that volume. \Go{refETMR18}{Vincent Eltschinger, John Taber, Michael Torsten Much and Isabelle Ratié} cover I.40–91 with the commentary, according to the publication record. The contents of \Go{refK23}{Gavin Kilty’s translation} of Gorampa identify chapters I and II with a Tibetan commentary.}
\CompareAt{Iextra}{\Go{en1-98}{I.98–109}}{See John Dunne on \Go{refD06}{I.98–99ab} and \Go{refD11}{I.108–109}.}
\CompareAt{Ithree}{\Go{en1-137}{I.137 onwards}}{On exclusion see the appendix to \Go{refD04}{Dunne’s book}, whose contents list I.137–142, the translation listed for \Go{en1-163}{I.163–180} by \Go{refOta81}{Shinkai Ōta}, and \Go{refBal}{Piotr Balcerowicz} on \Go{en1-181}{I.181–185}. For the last of these we compared the preprint. Its sections can be read beside the verses and the author’s commentary.}
\CompareAt{Ifour}{\Go{en1-205}{I.205–268}}{The accessible installment by \Go{refY85ii}{Hideomi Yaita} treats I.205–212. The records of his \Go{refY87}{next} \Go{refY88}{two} give I.213–223. From \Go{en1-213}{I.213} through I.268 we could compare the French of \Go{refEl07}{Eltschinger}, with the commentary.}
\CompareAt{Ifive}{\Go{en1-312}{I.312–340}}{For the sustained argument about the Veda, read \Go{refEKT}{Eltschinger, Helmut Krasser and John Taber}, pp. 33–78. On the last stanza see also \Go{refH16}{Hyoung Seok Ham}, p. 95 nn. 179–180.}
\Subhead{Where a sentence turns}
\Para{In Pramāṇa use 3.1–110 directly. Our \Go{en1-111}{I.111} takes in the start of 3.112. For many subsequent stanzas read across a division. At \Go{en1-231}{I.231–232} see 3.232–234. We take the mental link as the conclusion, then try the supposition that a relation arises with the things themselves. The negative in \emph{nāyam} exempts the mental link from the resulting difficulty. Pramāṇa’s English applies the difficulty to it.}

\bookmark[dest=earlier2,level=1]{Chapter II}
\PageHead{earlier2}{Earlier translations}{II\enspace The Buddha’s authority}
\CompareAt{IIone}{\Go{en2-1}{II.1 onwards}}{Compare \Go{refHay}{Richard P. Hayes}, whose draft runs to II.57. Add two to our numbers. His English at 55 stops short of our II.53cd. His \Go{refHay93}{earlier study} also gives parts of II.29–72. The catalogue for \Go{refN57}{Masatoshi Nagatomi’s translation} calls this chapter Book I.}
\CompareAt{IItwo}{Passages from \Go{en2-1}{II.1–6} and \Go{en2-34}{II.34}}{For the difficulty of translating the stanzas as a particular commentator understands them, see \Go{refF97r}{Eli Franco’s review} of \Go{refJ93}{Roger R. Jackson}, \Go{refJ97}{Jackson’s reply} and \Go{refF97s}{Franco’s response}. We used the exchange for Jackson’s wording. His guide to the argument is rGyal tshab rje. For a different commentary on II.8–10 and II.29–33 see the account of \Go{refMo14b}{Shinya Moriyama’s book} in \Go{refSte17}{Steinkellner’s review}. Compare Moriyama’s own articles at \Go{refMo}{II.11–16}, \Go{refMo22}{II.17–28} and \Go{refMo24}{II.139cd–146c}.}
\CompareAt{IIthree}{\Go{en2-34}{II.34–102}}{For II.34–72 we compared Franco’s 1997 translation with Prajñākaragupta’s commentary in the indexed text of the enlarged 2021 edition of \Go{refF97}{his book on compassion and rebirth}, pp. 159–321. \Go{refER}{Vincent Eltschinger and Isabelle Ratié} translate II.63–72 together on pp. 20–23 n. 83. For the Japanese of Masahiro Inami with Manorathanandin we compared parts \Go{refInami06}{6} to \Go{refInami13}{13}. At \Go{nt2-97}{II.97} do the words name properties or substances? The manuscript of Manorathanandin’s commentary and two editions differ.}
\CompareAt{IIfour}{\Go{en2-120}{II.120–146}}{Compare \Go{refEl18}{Eltschinger on compassion}, translated from French by Raynald Prévèreau, then \Go{refH97}{Hayes} at II.132–142c and \Go{refPe}{Cristina Pecchia} on passages from II.137–146. At \Go{en2-138}{II.138}, why does the compassionate practitioner’s own practice already count as teaching?}
\CompareAt{IIfive}{\Go{en2-179}{II.179 onwards}}{For II.179cd–190ab see \Go{refEl21}{Eltschinger on suffering}. \Go{refPec15}{Pecchia’s book} covers II.190–216. We consulted her earlier article and \Go{refTa}{Taber’s discussion}. Follow \Go{refER}{Eltschinger and Ratié} on the view of a self, especially at \Go{en2-220}{II.220cd–257ab}. Half verses can fall under different numbers.}
\Subhead{When the Sanskrit differs}
\Para{In Pramāṇa add two to our numbers in most of this chapter. At \Go{nt2-90}{II.90} its 1.92 reads \emph{saṃyoga}, contact. Its English makes the association with taste and color figurative. Our \emph{viruddha} brings out the contradiction. On the proposed account a quality cannot itself have qualities. The appeal to a figure of speech is an answer someone offers to this objection.}

\bookmark[dest=earlier3,level=1]{Chapter III}
\PageHead{earlier3}{Earlier translations}{III\enspace Perception}
\CompareAt{IIIone}{\Go{en3-1}{III.1–75}}{For the first 63 verses see \Go{refFN14}{Eli Franco and Miyako Notake}. We used other scholars’ quotations. At III.9cd, for example, \Go{refYi}{Yiannopoulos} (p. 133 n. 112) quotes their supplement, p. 51. For Hiromasa Tosaki’s Japanese see his articles on \Go{refTosaki01}{III.1–24}, \Go{refTosaki02}{III.25–50} and \Go{refTosaki04}{III.64–75}. We know readings in his \Go{refTosakiBook}{later books} from citations.}
\CompareAt{IIIextra}{\Go{en3-92}{III.92–183}}{See \Go{refKa03}{Kei Kataoka} on III.92–94, \Go{refBae21}{Bae} on III.123–132 and \Go{refTosakiS4}{Tosaki} on III.177–183.}
\CompareAt{IIItwo}{\Go{en3-194}{III.194 onwards}}{For III.194–224 see \Go{refD04}{John Dunne} and the passages quoted in \Go{refYi}{Alexander Yiannopoulos’s dissertation}. Yiannopoulos identifies Dunne as joint translator throughout that work. Unless otherwise specified, we cite their joint translations by page in this dissertation. Their appendix translation covers \Go{en3-239}{III.239–248} and \Go{en3-288}{III.288–366}. For a second joint translation of III.288–300 see \Go{refD20}{Dunne} (2020), appendix 2, pp. 585–586. Compare the discussion of the witnesses by \Go{refKe}{Birgit Kellner}, especially at \Go{en3-305}{III.305}, \Go{en3-312}{312} and \Go{en3-327}{327}.}
\CompareAt{IIIthree}{\Go{en3-301}{III.301–366}}{Alongside those translations see Tosaki’s studies beginning with \Go{refTosakiS1}{III.301–309}. At \Go{en3-333}{III.333–335} compare the translation of the Vienna seminar in \Go{refT10}{John Taber}. See also \Go{refM08}{Shinya Moriyama} on III.346–350 and \Go{refMiyo21}{Mai Miyo} at III.363–366.}
\CompareAt{IIIfour}{\Go{en3-367}{III.367–424}}{We compared the indexed Japanese texts of Tosaki, parts \Go{refTosaki18}{18} and \Go{refTosaki19}{19}. Their numbers here are one higher than ours. For the argument about seeing blue compare \Go{refK17}{Kellner’s study of idealism}.}
\CompareAt{IIIfive}{\Go{en3-425}{III.425–484}}{\Go{refLo18}{King Chung Lo}, pp. 191–282, translates this whole passage with selections from the commentaries. Compare \Go{refMo10}{Moriyama} at III.427, 448–450 and 453b–459. The question at \Go{nt3-428}{III.428} is a good test. Does the consequence introduced by “it follows” close what precedes, or begin something new? Compare the next verse.}
\Subhead{Two sounds, one after the other}
\Para{Pramāṇa’s chapter 2 generally follows the \Go{sources}{longer count}. At \Go{en3-535}{III.535–536} its 2.537 groups the first lines of two stanzas, 2.538 their second lines. Its English treats sequence and simultaneity as alternatives. The objection turns on both at once. Two sounds heard in sequence would appear together. Each would also appear twice.}

\bookmark[dest=earlier4,level=1]{Chapter IV}
\PageHead{earlier4}{Earlier translations}{IV\enspace Inference for others}
\CompareAt{IVone}{\Go{en4-1}{IV.1–148}}{\Go{refTi00}{Tom J. F. Tillemans} translates this part in his 2000 volume. We compared his readings through \Go{refER}{Eltschinger and Ratié} at IV.29, 32 and 33 and through \Go{refV21}{Toshikazu Watanabe} at IV.93–94. For earlier translations in Tillemans’s own articles see, for example, \Go{refTi94}{his discussion of the thesis}, with passages from IV.28–77.}
\CompareAt{IVtwo}{\Go{en4-149}{IV.149–163}}{For the opening pair see \Go{refInami20}{Masahiro Inami}. See \Go{refYd23}{Akito Yokoyama’s dissertation}, appendix C, pp. 292–345. For an argument against a whole over and above its parts follow him from the \Go{refY22}{classification of apparent theses} to the \Go{refYo24}{problem of weight} and his \Go{refY26}{edition with translation}. At IV.164–172 compare \Go{refOn88}{Motoi Ono}.}
\CompareAt{IVthree}{\Go{en4-189}{IV.189–224}}{On restriction see \Go{refIn90}{Inami} and on sound \Go{refKd24}{Eiko Kodama}. Read \Go{refK92}{Shōryū Katsura} at \Go{en4-202}{IV.202–206}. At IV.205–206 compare \Go{refOno}{Ono} and \Go{refER}{Eltschinger and Ratié}. On IV.218–224 see \Go{refW23}{Watanabe}.}
\CompareAt{IVfour}{\Go{en4-260}{IV.260–285}}{For non-perception see Inami’s three studies on \Go{refI24}{IV.260–269}, \Go{refI25}{270–275} and \Go{refI26}{276–279}. On why things perish see Masamichi Sakai on \Go{refS21}{IV.280–282} and \Go{refS22}{283–285}. These Japanese studies translate the commentary as well. For the final stanza see \Go{refBal14}{Balcerowicz}, p. 476 and n. 100.}
\Subhead{\Place{excerpt}A previous translation of the closing section}
\Para{The earlier AI edition \href{https://github.com/KokunoYumeto/dharmakirti/tree/a47e2a66a5488a87dd361bf316456e8048e2557a}{\emph{Proofs for Others}} (December 2026) covers \Go{en4-149}{IV.149–286}. Google Gemini 4 Carbon at High effort assembled its Sanskrit, prepared a first vocabulary and translated the verses. Anthropic Claude Opus 5.6 checked and edited both texts and supplied the notes. Its Sanskrit entered the working text of this book. Its English, textual choices and notes were compared separately with the new translation. Some explanations here retain wording from those notes, including the scale at \Go{nt4-154}{IV.154} and the account of impermanence at \Go{nt4-280}{IV.280}. At \Go{nt4-191}{IV.191} “its force” refers back to the unspoken particle. At \Go{nt4-234}{IV.234} a single consonant gives the phrase “without examining.” Both notes give the alternative.}
\Subhead{Which way does the inference go?}
\Para{Pramāṇa generally has the same numbers here. At \Go{nt4-204}{IV.204} its Sanskrit leaves the division after \emph{avinābhāvo} unmarked. Its English takes the next word as positive. With both commentators we take it as negative. Mere contact with smoke cannot make fire a sign of smoke. Fire can occur without it.}

\bookmark[dest=sources,level=0]{Sources of the text}%
\PageHead{sources}{Sources}{Sources of the text}
\Small{\Go{saSearch}{Sanskrit parallels}\qquad\Go{lexica}{Words and usage}\qquad\Go{studies}{Translations and studies}\qquad\Go{method}{Edition}}\par
\Para{The Sanskrit here is a reading text. The starting points are two electronic texts by Motoi Ono. The notes distinguish the words an editor prints beside a commentary from the words the commentator actually explains. An agreement of several electronic texts may go back to a single printed source. Manuscript readings come through the editions and studies cited at the relevant verses.}
\Subhead{Chapters and verse numbers}
\Para{Our order is inference for oneself, establishing a means of knowledge, perception and inference for others. Manorathanandin puts inference for oneself third, just before inference for others. Our chapters I, II, III and IV correspond to his III, I, II and IV. A chapter number on its own can therefore mislead. The \Go{earlier}{guide to translations} gives examples.}
\Para{In the longer count of chapter III the two verses from Prajñākaragupta occur at 342 and 511. They appear here as \Go{en3-P1}{P1} after III.341 and \Go{en3-P2}{P2} after III.509. Thus III.1–341 have the same numbers, III.342–509 correspond to 343–510, and III.510–539 to 512–541. Compare \Go{refKe}{Kellner}, p. 164 n. 11, citing Tosaki. Where a translator uses a different count again, compare the first words.}
\SourceEntry{PVhistory}{Early Sanskrit editions}{Rāhula Sāṅkṛtyāyana published part of the text with Prajñākaragupta in the appendix to the Journal of the Bihar and Orissa Research Society 21 (1935), pp. 1–158, and a separate verse edition in the appendix to 24 (1938). Both additional stanzas were counted in the latter. These are catalogue references. The copies used for this book are specified below.}{\href{https://east.ikga.oeaw.ac.at/data/7/16/}{EAST}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/7/16/190/}{1935}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/7/16/191/}{1938}}
\Subhead{The verses and Dharmakīrti’s own commentary}
\Para{GRETIL, the Göttingen Register of Electronic Texts in Indian Languages, provides these plain texts from its TEI conversion of 31 July 2020. Its electronic texts bear the \href{https://creativecommons.org/licenses/by-nc-sa/4.0/}{CC BY-NC-SA 4.0} notice. The links open the texts, including their accounts of transcription and normalization.}
\SourceEntry{Gnoli}{Opening and I}{Raniero Gnoli, The Pramāṇavārttikam of Dharmakīrti. The First Chapter with the Autocommentary. Text and Critical Notes. Serie Orientale Roma 23, Rome, IsMEO, 1960. Electronic text by Motoi Ono. The prose immediately around a verse is often the best guide to the question the verse answers.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_dharmakIrti-pramANavArttisvavRtti.txt}{Verses and prose}}
\SourceEntry{Miyasaka}{II–IV}{Yūshō Miyasaka, Pramāṇavārttika-kārikā, Acta Indologica 2 (1971–72), 1–206. Electronic text by Motoi Ono with the chapter order adjusted. References to Ono’s electronic Sanskrit text identify this transcription or the preceding one. References to his studies are dated separately. A reading or division given there need not be that of the printed edition.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_dharmakIrti-pramANavArttikakArikA.txt}{Verses}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/7/16/693/}{Record}}
\SourceEntry{DSBC}{I–IV}{Digital Sanskrit Buddhist Canon Input Project (DSBC), Nagarjuna Institute, Nepal, and University of the West, Rosemead. Śāstra 86, Pramāṇavārttika. The print source is unidentified. In particular, the four transcriptions compared for II–IV are Ono, DSBC and the verses printed with Manorathanandin and Prajñākaragupta.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_pramANavArttika.txt}{Verses}}
\bookmark[dest=commentators,level=1]{The commentators and the Tibetan}%
\Reserve{9\baselineskip}\vskip 14pt\Bar\nobreak\vskip 6pt\leavevmode\Place{commentators}{\fontsize{17}{21}\selectfont\color{Ink}The commentators and the Tibetan\par}\nobreak\vskip 5pt
\Para{The links below identify XML files in the snapshot of \href{https://github.com/sarit/SARIT-corpus/tree/1eac9ee0b055c8d11147edac4a75c76008ccc363}{SARIT, 25 May 2024}. The project names Birgit Kellner as principal investigator. Its notices specify \href{https://creativecommons.org/licenses/by-sa/4.0/}{CC BY-SA 4.0} for these four texts. Their headings, page boundaries, notes, corrections and alternative readings help distinguish the several voices on a printed page.}
\SourceEntry{MV}{Manorathanandin, Pramāṇavārttikavṛtti}{Rāhula Sāṅkṛtyāyana, Patna, Journal of the Bihar and Orissa Research Society, appendices to 24 (1938), pp. 1–136, 25 (1939), pp. 137–480, and 26 (1940), pp. 481–531. SARIT identifies the Frauwallner copy in Vienna, S-28/V/21b or S-0132-B. SWIFT Information Technologies, Mumbai, entered the text. Liudmila Olalde prepared the electronic edition (2014).}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/pramanavarttikavrtti.xml}{Commentary}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/36/120/193/}{Record}}
\SourceEntry{VM}{Vibhūticandra}{The scribe of the manuscript used for Manorathanandin also left marginal notes. The numbered notes cited here appear with the commentary, at the page and note numbers given. See also appendix I, pp. 515–531. Sāṅkṛtyāyana assigned the notes to the passages they accompany. Electronic text by SWIFT and Olalde (2014).}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/pramanavarttikavrtti.xml}{Commentary}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/pramanavarttikaparisista-1.xml}{Appendix}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/41/119/194/}{Record}}
\SourceEntry{KV}{Karṇakagomin, Pramāṇavārttikasvavṛttiṭīkā}{On the first chapter. Rāhula Sāṅkṛtyāyana, Ilāhābād, Kitāb Mahal, 1943. SARIT gives the commentary alone. The extensive restoration from Tibetan described in the editor’s preface, digital pp. 12–14, concerns Dharmakīrti’s prose in that edition. Electronic text by Aurorachana, Auroville, and Olalde (2015).}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/pramanavarttikasvavrttitika.xml}{Commentary}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://jainqq.org/booktext/Praman_Varttikam/002370}{Text of the volume}}
\SourceEntry{PA}{Prajñākaragupta, Vārtikālaṅkāra}{On chapters II–IV. Rāhula Sāṅkṛtyāyana, Pramāṇavārtikabhāshyam or Vārtikālaṅkāraḥ, Tibetan Sanskrit Works Series I, Patna, Kashi Prasad Jayaswal Research Institute, 1953. SWIFT entered the text. Patrick McAllister prepared and corrected the electronic edition (2014).}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/pramanavarttikalankarabhasya.xml}{Commentary}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/20/50/198/}{Record}}
\SourceEntry{SB}{Śākyabuddhi, Pramāṇavārttikaṭīkā}{Fragments in GRETIL, input by Klaus Wille after M. Inami, K. Matsuda and T. Tani, A Study of the Pramāṇavārttikaṭīkā by Śākyabuddhi from the National Archives Collection, Kathmandu. Studia Tibetica 23, Tokyo, 1992. For other passages we rely on reports in the studies cited.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_zAkyabuddhi-pramANavArttikaTIkA.txt}{Fragments}}
\SourceEntry{Derge}{Tibetan translation}{Derge Tengyur, tshad ma, ce, vol. 174, D 4210, from 94a1 to the start of D 4211 at 152a1. Sa skya Paṇḍita Kun dga’ rgyal mtshan, Śākyaśrībhadra and others made a new translation or revision in 1208–1213. The preceding version by rṄog Blo ldan śes rab and sKal ldan rgyal po revised that of Subhūtiśrīśānti and rMa dGe ba’i blo gros. See Kellner (2010), p. 177, on the history of the text. Esukhia and Barom Theksum Choling describe their electronic text as a public domain reproduction. We used the file of 20 October 2021.}{\href{https://github.com/Esukhia/derge-tengyur/blob/174653137d62af481f53c6ae3dc842bf8629323e/text/174_\%E0\%BD\%9A\%E0\%BD\%91\%E0\%BC\%8B\%E0\%BD\%98\%E0\%BC\%8D_\%E0\%BD\%85\%E0\%BD\%BA.txt}{Tibetan volume}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/Esukhia/derge-tengyur/blob/174653137d62af481f53c6ae3dc842bf8629323e/README.md}{Source notice}}
\bookmark[dest=saSearch,level=1]{Sanskrit parallels}%
\Reserve{9\baselineskip}\vskip 14pt\Bar\nobreak\vskip 6pt\leavevmode\Place{saSearch}{\fontsize{17}{21}\selectfont\color{Ink}Sanskrit parallels\par}\nobreak\vskip 5pt
\Para{The closing poem gives an example of how a passage can survive elsewhere. In \Go{nt4-286}{IV.286} the water of the ocean has an unexpected property. A discussion of poetry preserves the image, with a different word for what is deep in it.}
\SourceEntry{Dhv}{Ānandavardhana, Dhvanyāloka}{The quotation occurs in the prose on III.40. Rajani Arjun Shankar entered the text from K. Krishnamoorthy’s edition (Delhi, Motilal Banarsidass, 1982). Jan Brzezinski added references and Prakrit passages (2004). The other GRETIL copy, from Sansknet, includes Abhinavagupta’s Locana and Rāmaśāraka’s Bālapriyā. Its print source is unspecified. The Sansknet file is unproofread and takes its kārikās and their references from the Shankar and Brzezinski text.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_Anandavardhana-dhvanyAloka.txt}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_Anandavardhana-dhvanyAloka-comm.txt}{With commentaries}}
\Subhead{Other texts searched for parallels}
\Para{The following links lead to the SARIT texts used in the search. Only some yield close parallels. A note gives the location when a parallel helps with a reading. Unless specified, the electronic editions are by Aurorachana and Liudmila Olalde, with the SARIT notice above. The Ratnakīrti and Tattvavaiśāradī files carry a \href{https://creativecommons.org/licenses/by-sa/3.0/}{CC BY-SA 3.0} notice. Individual headers give further terms and credits.}
\SourceEntry{VN}{Dharmakīrti on debate and inference}{Śāntarakṣita’s Vādanyāyaṭīkā Vipañcitārthā on Dharmakīrti’s Vādanyāya, from the edition by Rāhula Sāṅkṛtyāyana (Patna, 1935–36). Nyāyabindu with Dharmottara’s commentary in Durveka Miśra’s Dharmottarapradīpa, D. Malvania, Patna, second edition, 1971.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/vadanyayatika.xml}{Debate}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/dharmottarapradipa.xml}{Inference}}
\SourceEntry{Ash}{Aśoka and Jitāri}{Aśoka, Avayavinirākaraṇa and Sāmānyadūṣaṇa, Anantalal Thakur, Patna, 1974. For Jitāri see Gudrun Bühnemann, Jitāri, Kleine Texte, Vienna, 1982, pp. 23–43. The five links run in reverse order of the printed pages. The first title is tentative.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/avayavinirakarana.xml}{Avayavinirākaraṇa}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/samanyadusana.xml}{Sāmānyadūṣaṇa}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/jitari-isvaravadimatapariksa.xml}{Īśvaravādimataparīkṣā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/jitari-jatinirakrti.xml}{Jātinirākṛti}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/jitari-nairatmyasiddhi.xml}{Nairātmyasiddhi}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/jitari-sarvajnasiddhi.xml}{Sarvajñasiddhi}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/jitari-vedapramanyasiddhi.xml}{Vedāprāmāṇyasiddhi}}
\SourceEntry{Yaita}{Dharmottaraṭippanaka and Tarkarahasya}{Hideomi Yaita, Three Sanskrit Texts from the Buddhist Pramāṇa-Tradition, Narita, 2005, pp. 128–260 and 261–407. References to the Tarkarahasya use its own pagination, sometimes marked with a star. Thus 42.17 means 42*, line 17. In the SARIT file look for the page number marked “hy.” The second electronic text also credits Jinkyoung Choi.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/dharmottaratippanaka.xml}{Dharmottaraṭippanaka}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/tarkarahasya.xml}{Tarkarahasya}}
\SourceEntry{JN}{Jñānaśrīmitra and Ratnakīrti}{Jñānaśrīmitranibandhāvali and Ratnakīrtinibandhāvali, Anantalal Thakur, Patna, 1959 and 1975 (second edition) respectively. Electronic texts by Aurorachana and Patrick McAllister for the former, Jeson Woo and McAllister for the latter.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/jnanasrimitra-nibandhavali.xml}{Jñānaśrīmitra}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/ratnakirti-nibandhavali.xml}{Ratnakīrti}}
\SourceEntry{TS}{Śāntarakṣita and Kamalaśīla}{Tattvasaṅgraha and Pañjikā, E. Krishnamacharya, Baroda, 1926. Electronic text by SWIFT and Olalde, with corrections entered by Jinkyoung Choi.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/tattvasangrahapanjika.xml}{Text and commentary}}
\SourceEntry{TB}{Mokṣākaragupta and Jitāri}{Tarkabhāṣā and Vādasthāna, H. R. Rangaswami Iyengar, Mysore, 1952. For Pramāṇāntarbhāva see the edition by Satīndra Candra Nyāyācārya, Calcutta, 1969.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/tarkabhasa.xml}{Tarkabhāṣā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/vadasthana.xml}{Vādasthānāni}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/pramanantarbhava.xml}{Pramāṇāntarbhāva}}
\SourceEntry{NM}{Jayantabhaṭṭa and Vācaspati Miśra}{Nyāyamañjarī, K. S. Varadacharya, Mysore, 1969–83. Nyāyavārttikatātparyaṭīkā, Anantalal Thakur, New Delhi, 1996. See also Maṇḍana Miśra’s Vidhiviveka with Vācaspati’s Nyāyakaṇikā, Mahaprabhu Lal Goswami, Benares, 1978.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/nyayamanjari.xml}{Nyāyamañjarī}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/nyayavarttikatatparyatika.xml}{Tātparyaṭīkā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/vidhiviveka-and-nyayakanika.xml}{Vidhiviveka}}
\SourceEntry{Jain}{Jain discussions}{Mallavādi’s Nayacakra with Siṃhasūri, Jambūvijayajī, Bhavnagar, 1966–88. Prabhācandra’s Nyāyakumudacandra on Akalaṅka, Mahendra Kumar, Bombay, 1938–41. Hemacandra’s Pramāṇamīmāṃsā with his commentary, S. Saṅghavi, 1938. Anantavīrya’s Siddhiviniścayaṭīkā, Mahendrakumar Jain, 1959. Charles DiSimone and Jinkyoung Choi entered corrections to the second and third works respectively.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/dvadasara_nayacakra.xml}{Nayacakra}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/nyayakumudacandra.xml}{Nyāyakumudacandra}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/pramanamimamsa-and-vrtti.xml}{Pramāṇamīmāṃsā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/siddhiviniscayatika.xml}{Siddhiviniścayaṭīkā}}
\SourceEntry{Misc}{Further parallels}{Pūjyapāda’s Sarvārthasiddhi, Phūlcandra Śāstrī, Delhi, 1991, electronic text by Jayandra Soni with Himal Trikha and Maximilian Mehner. Sarvadarśanasaṃgraha, V. S. Abhyankar, Poona, 1924, input by Johannes Bronkhorst. Patañjali with Vācaspati Miśra’s Tattvavaiśāradī, K. Ś. Āgāśe, 2004 reprint, input by the Young Buddhist Association, University of Tokyo. The header includes the Association’s notice that its electronic texts are for reference only, exclude commercial use and retain the rights of their original holders.}{\href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/pujyapada-sarvarthasiddhi.xml}{Sarvārthasiddhi}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/sarvadarsanasangraha.xml}{Sarvadarśanasaṃgraha}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://github.com/sarit/SARIT-corpus/blob/1eac9ee0b055c8d11147edac4a75c76008ccc363/vacaspati-tattvavaisaradi.xml}{Tattvavaiśāradī}}
\bookmark[dest=lexica,level=1]{Words and usage}%
\Reserve{9\baselineskip}\vskip 14pt\Bar\nobreak\vskip 6pt\leavevmode\Place{lexica}{\fontsize{17}{21}\selectfont\color{Ink}Words and usage\par}\nobreak\vskip 5pt
\Para{A word may do different work in different arguments. The texts below helped locate examples for the \Go{terms}{glossary}. The references in the glossary itself lead to the uses in these verses and to studies in English. With the exception of the two editions of the Amarakośa, the electronic texts below come from GRETIL.}
\SourceEntry{NB}{Dharmakīrti and his commentators}{Nyāyabindu, input by Motoi Ono after D. Malvania, Patna, 1971. With Vinītadeva and Dharmottara, DSBC after S. Dwarikadas Shastri, Varanasi, 1994. For the Hetubindu distinguish Ernst Steinkellner’s Sanskrit reconstruction (1967), input by Ono, and Arcaṭa’s commentary with Durveka Miśra’s Āloka, DSBC after S. Sanghavi and Jinavijayaji, Baroda, 1949. Milan Shakya proofread both DSBC texts. Klaus Wille supplied pp. 176–177 of the latter.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_dharmakIrti-nyAyabindu.txt}{Nyāyabindu}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_dharmakIrti-nyAyabinduprakaraNa-comm.txt}{With commentaries}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_dharmakIrti-hetubindu-edsteinkellner.txt}{Reconstruction}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_arcaTa-hetubinduTIkA.txt}{Arcaṭa}}
\SourceEntry{AK}{Vasubandhu and Yaśomitra}{Dan Lusthaus obtained an earlier electronic text of the Abhidharmakośabhāṣya of unknown provenance. Paul Hackett, with Lusthaus, corrected it chiefly against P. Pradhan (Patna, 1975), also using S. Dwarikadas Shastri (Varanasi, 1998). Seishi Karashima entered Yaśomitra’s Sphuṭārthā after Unrai Wogihara (Tokyo, 1932–36). Siglinde Dietz proofread pp. 1–440 and Klaus Wille pp. 441–723.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_vasubandhu-abhidharmakozabhASya.txt}{Vasubandhu}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_yazomitra-sphuTArthA-abhidharmakozavyAkhyA.txt}{Yaśomitra}}
\SourceEntry{NS}{Nyāya, Vaiśeṣika and Mīmāṃsā}{Gautama’s Nyāyasūtra with Vātsyāyana’s Nyāyabhāṣya, Indology Student Team, University of Tokyo, after Taranatha Nyaya-Tarkatirtha, Calcutta, 1936–44. Kaṇāda’s Vaiśeṣikasūtra, Nozawa Masanobu. Jaimini’s Mīmāṃsāsūtra I–VII with Śabara’s Bhāṣya, Andreas Pohlus after six editions. His base is the Calcutta edition of Mahesachandra Nyayaratna (1863–89), except for I.1.1–5, which follow Erich Frauwallner (1968). Most identifications of quotations, apart from the Ṛgveda references, come from Ganganatha Jha’s translation.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_gautama-nyAyasUtra-comm.txt}{Gautama}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_kaNAda-vaizeSikasUtra.txt}{Kaṇāda}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_jaimini-mImAMsAsUtra-1-7-comm.txt}{Jaimini}}
\SourceEntry{SK}{Sāṃkhya and Yoga}{Īśvarakṛṣṇa’s Sāṃkhyakārikā with Māṭhara’s commentary, Young Buddhist Association, University of Tokyo, after Visnu Prasada Sarma, Varanasi, 1970. Patañjali’s Yogasūtra with Bhāṣya, Philipp A. Maas after K. Ś. Āgāśe, Pune, 1904.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_IzvarakRSNa-sAMkhyakArikA-comm.txt}{Sāṃkhyakārikā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_pataJjali-yogasUtra-with-bhASya.txt}{Yogasūtra}}
\SourceEntry{Amara}{Amarasiṃha, Amarakośa}{Searchable texts at the Internet Archive, from the Bombay edition enlarged by Raghunath Shastri Talekar (1896) and T. Ganapati Sastri’s volumes of the Nāmaliṅgānuśāsana (1914, 1915 and 1917). The electronic index and automatic recognition of print can suggest passages for comparison. Neither settles a disputed word.}{\href{https://archive.org/details/AmarakoshaWithCommentaryByMaheshwaraIndex394}{Bombay}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://archive.org/details/namalinganusasana}{Sastri}}
\Subhead{Other texts included in the search}
\SourceEntry{PVin}{Dharmakīrti}{Vādanyāya, Motoi Ono after M. T. Much, 1991. Saṃbandhaparīkṣā with Prabhācandra, DSBC after S. Dwarikadas Shastri, 1972. A fragment of the Pramāṇaviniścaya, Klaus Wille after K. Matsuda and E. Steinkellner, 1991.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_dharmakIrti-vAdanyAya.txt}{Vādanyāya}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_dharmakIrti-saMbandhaparIkSA-comm.txt}{Saṃbandhaparīkṣā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_dharmakIrti-pramANavinizcaya-fragment.txt}{Fragment}}
\SourceEntry{Others}{Buddhist treatises}{Vasubandhu’s Viṃśatikā, Takamichi Fukita after S. Lévi (1925) with Hakuju Ui’s correction (1953, pp. 20–21). Triṃśikā with Sthiramati, Fukita and Klaus Wille after Hartmut Buescher (2007), with a correction by Mario D’Amato (2018). Ālambanaparīkṣā with its commentary, DSBC after N. Aiyaswami Shastri, 1942. Nāgārjuna’s Mūlamadhyamakakārikā, input by Douglas Bachman, revised by Richard Mahoney.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_vasubandhu-viMzatikA-vijJaptimAtratAsiddhi.txt}{Viṃśatikā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_vasubandhu-triMzikAvijJaptikArikA-comm.txt}{Triṃśikā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_AlambanaparIkSA-comm.txt}{Ālambanaparīkṣā}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_nAgArjuna-mUlamadhyamakakArikA.txt}{Nāgārjuna}}
\SourceEntry{OtherSchools}{Language}{Kumārila’s Mīmāṃsaślokavārttika with Sucaritamiśra’s Kāśikā, input by Sansknet, unproofread. Bhartṛhari’s Vākyapadīya, input by Yves Ramseier.}{\href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_kumArila-mImAMsazlokavArttika-comm.txt}{Kumārila}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://gretil.sub.uni-goettingen.de/gretil/corpustei/transformations/plaintext/sa_bhartRhari-vAkyapadIya.txt}{Bhartṛhari}}
\bookmark[dest=studies,level=0]{Translations and studies}%
\PageHead{studies}{Sources}{Translations and studies}
\Para{A verse number leads to an example or the beginning of a passage. The links after \emph{Glossary} return to entries that cite this work. For a second headword in the same entry look under the first. The \Go{earlier}{guide to earlier translations} gives the relation between the different numberings.}
\Para{Use \emph{Text} for a reading copy where one was found. Other links may lead to a catalogue, a sample, a publisher or a record of the work. Access may depend on the reader’s library. The page numbers in the notes refer to the copies specified here.}
\par\vskip 7pt\noindent \Go{studiesA}{A}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesB}{B}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesD}{D}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesE}{E}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesF}{F}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesG}{G}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesH}{H}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesI}{I}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesJ}{J}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesK}{K}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesL}{L}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesM}{M}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesN}{N}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesO}{O}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesP}{P}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesR}{R}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesS}{S}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesT}{T}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesV}{V}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesW}{W}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesY}{Y}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{studiesZ}{Z}\par
\bookmark[dest=studiesA,level=1]{A    Arnold}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesA}{\fontsize{15}{17}\selectfont\color{Ochre}A}\par\nobreak
\Study{A08}{Dan Arnold}{\emph{Buddhist Idealism, Epistemic and Otherwise. Thoughts on the Alternating Perspectives of Dharmakīrti}. Sophia 47.1 (2008), 3–28. On pp. 9–21 Arnold often translates the verses together with Manorathanandin’s commentary. See the passages on III.224ab, III.247, III.323–324, III.333–339, and III.352 (his 353). See also his quotations of Manorathanandin on III.348ab and III.349d, numbered 349–350 there (p. 21 n. 52).}{\href{https://www.academia.edu/284726/Buddhist_Idealism_Epistemic_and_Otherwise_Thoughts_on_the_Alternating_Perspectives_of_Dharmak\%C4\%ABrti}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1007/s11841-008-0046-7}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://home.uchicago.edu/~daarnold/cv.html}{Author}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-224}{III.224}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-247}{III.247}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-323}{III.323}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-333}{III.333}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-338}{III.338}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-348}{III.348}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-349}{III.349}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-352}{III.352}}
\bookmark[dest=studiesB,level=1]{B    Bae}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesB}{\fontsize{15}{17}\selectfont\color{Ochre}B}\par\nobreak
\Study{Bae21}{Gyeong-Ah Bae}{\emph{Prajñākaragupta on the Non-conceptual Nature of Direct Perception. A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 123–132}. Prajñākaragupta Studies 1 (2021), 109–137. Japanese translation of III.123–132 on pp. 115–127, including the two readings of the relation between words and concepts at III.123, p. 116, n. 9. See p. 134, n. 65, for the variant at III.132.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/1/0/1_109/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.1.0_109}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-123}{III.123}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-125}{III.125}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-127}{III.127}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-132}{III.132}}
\Study{Bal}{Piotr Balcerowicz}{\emph{Dharmakīrti’s Criticism of the Jaina Doctrine of Multiplexity of Reality (anekānta-vāda)}. Preprint, §1.1. Published in Religion and Logic in Buddhist Philosophical Analysis. Vienna, Austrian Academy of Sciences Press, 2011, 1–31. The comparison of I.181–185 uses the electronic text of the preprint, pp. 1–6, §§181.1–185.2. The wording of the published chapter may differ.}{\href{https://austriaca.at/7000-6inhalt}{Contents}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://bibliografia.icm.edu.pl/g2/main.pl?a=1\&id=104862\&imie=Piotr\&lim=25\&mod=p\&nazwisko=Balcerowicz\&ord=1\&s=8178}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-181}{I.181}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-185}{I.185}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g232}{ahrīka}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Bal14}{Piotr Balcerowicz}{\emph{On the Relative Chronology of Dharmakīrti and Samantabhadra}. Journal of Indian Philosophy 44 (2016), 437–483. First published online 19 December 2014. Balcerowicz translates I.40–41, I.182–184, IV.190–192 and IV.286. He numbers our chapter I as III and also translates passages of the autocommentary.}{\href{https://link.springer.com/content/pdf/10.1007/s10781-014-9270-3.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1007/s10781-014-9270-3}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-40}{I.40}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-42}{I.42}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-181}{I.181}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-182}{I.182}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-184}{I.184}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-190}{IV.190}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-286}{IV.286}}
\Study{VB89}{Vittorio A. van Bijlert}{\emph{Epistemology and Spiritual Authority. The Development of Epistemology and Logic in the Old Nyāya and the Buddhist School of Epistemology with an Annotated Translation of Dharmakīrti’s Pramāṇavārttika II (Pramāṇasiddhi) vv. 1–7}. Wiener Studien zur Tibetologie und Buddhismuskunde 20. Vienna, Arbeitskreis für Tibetische und Buddhistische Studien, Universität Wien, 1989. The volume includes an English translation of II.1–7. For the opening term see the report in Brons, p. 171.}{\href{https://wstb.univie.ac.at/product/wstb-no-20/}{Publisher}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ci.nii.ac.jp/ncid/BA07171865?l=en}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}}
\Study{Bod}{Raghava S. Boddupalli}{\emph{Traditional Use of Legume Seeds for Weighing Gold in India}. Indian Journal of History of Science 55.2 (2020), 173–182. Compare table 1 for the names of weights. The example of weighing the gold is in the commentary on IV.158.}{\href{https://insa.nic.in/writereaddata/UpLoadedFiles/IJHS/Vol55_2_2020__Art06.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.16943/ijhs/2020/v55i2/154677}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-158}{IV.158}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-160}{IV.160}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g279}{suvarṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Br24}{Lajos Brons}{\emph{Concern for Truth}. Symposion 11.2 (2024), 159–180. On p. 171 and n. 22 Brons translates the opening of II.1 through avisaṃvādanam and compares earlier renderings of the first term.}{\href{https://symposion.acadiasi.ro/wp-content/uploads/2024/11/2024.11.2.2.brons_-1.pdf\#page=13}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}}
\bookmark[dest=studiesD,level=1]{D    Deshpande}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesD}{\fontsize{15}{17}\selectfont\color{Ochre}D}\par\nobreak
\Study{SepL}{Madhav Deshpande}{\emph{Language and Testimony in Classical Indian Philosophy}. Stanford Encyclopedia of Philosophy. Revision of 13 June 2020. See §§2 and 7 on the relation between words and what they signify.}{\href{https://plato.stanford.edu/entries/language-india/}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-240}{I.240}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-259}{I.259}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-94}{II.94}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-36}{III.36}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g237}{mukhya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g199}{pada}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g202}{sphoṭa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g201}{ānupūrvī}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Fazun81}{Dharmakīrti}{\emph{Shiliang lun}. [Beijing], Zhongguo Fojiao Xiehui. Preface dated January 1981. 6, 316 pp. Fazun’s Chinese translation appears with his adaptation and translation of Sengcheng’s commentary. The catalogue identifies the volume, whose text was unavailable for comparison.}{\href{https://ci.nii.ac.jp/ncid/BA57764417?l=en}{Record}}
\Study{Yogindrananda}{Dharmakīrti}{\emph{Pramāṇavārttikam. Svāmiyogīndrānandakṛta-Vārttikālaṅkārabhāṣyavyākhyāsahita-Prajñākaraguptaviracita-Vārttikālaṅkārabhāṣyasamalaṅkṛtam}. Vidyābhavana Prācyavidyā Granthamālā 75. Varanasi, Caukhambā Vidyābhavana, 2 vols., 1991 and 1994. The Sanskrit edition includes Prajñākaragupta’s commentary and Swāmī Yogīndrānanda’s Hindi explanation of it. Bibliographic information only.}{\href{https://ci.nii.ac.jp/ncid/BA26666581?l=en}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.jstage.jst.go.jp/article/prajnakaragupta/6/0/6_11/_pdf/-char/en\#page=20}{Bibliography}}
\Study{Nyaupane22}{Dharmakīrti}{\emph{Pramāṇavārttikam of Ācārya Dharmakīrti with His Own Commentary and Commentary of Ācārya Manorathanandi}. Edited and translated by Kashinath Nyaupane. New Delhi, D. K. Printworld, 2022. cli, 1273 pp. ISBN 9788124611463. Booksellers list a Sanskrit edition with Hindi translation by Kashinath Nyaupane. The extent of the translation could not be checked in the volume.}{\href{https://www.nagara-books.co.jp/SouthAsia/nagaraINFO/Cat51buddhism.pdf\#page=20}{Catalogue}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.exoticindiaart.com/book/details/pramanavarttikam-of-acharya-dharmakirti-with-his-own-commentary-of-acharya-manorathanandi-hcc766/}{Details}}
\Study{Don}{Brianne Donaldson and Ana Bajželj}{\emph{Insistent Life. Principles for Bioethics in the Jain Tradition}. Oakland, University of California Press, 2021. Pages 66–67 discuss austerity in connection with the removal of karma.}{\href{https://doi.org/10.1525/luminos.108}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-275}{II.275}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g189}{tapas}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{D04}{John D. Dunne}{\emph{Foundations of Dharmakīrti’s Philosophy}. Boston, Wisdom Publications, 2004. The appendix lists translations on I.34–37, I.68–75, I.137–142, I.214–223, II.1–6, III.1–10 and III.194–224. For quoted passages see Yiannopoulos, p. 247 on III.195–196, and Arnold, pp. 12–20 on III.333–339.}{\href{https://wisdomexperience.org/ebook/foundations-of-dharmakirtis-philosophy/appendix-of-translations/}{Contents}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.johnddunne.net/publications.html}{Author}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-34}{I.34}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-68}{I.68}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-137}{I.137}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-214}{I.214}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-194}{III.194}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-333}{III.333}}
\Study{D06}{John D. Dunne}{\emph{Realizing the Unreal. Dharmakīrti’s Theory of Yogic Perception}. Journal of Indian Philosophy 34 (2006), 497–519. Published online 2 February 2007. See pp. 502–516 for translations of I.98–99ab, II.132–137, III.9cd–10 and III.281–287. The following page gives the parallel from the Pramāṇaviniścaya.}{\href{https://www.dropbox.com/s/kv0ybk6y8d6kmwb/Dunne_J_Realizing_the_unreal.pdf?dl=0}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1007/s10781-006-9008-y}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.johnddunne.net/publications.html}{Author}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-98}{I.98}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-132}{II.132}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-9}{III.9}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-281}{III.281}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-285}{III.285}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-286}{III.286}}
\Study{D11}{John D. Dunne}{\emph{Key Features of Dharmakīrti’s Apoha Theory}. In Mark Siderits, Tom Tillemans and Arindam Chakrabarti, eds., Apoha. Buddhist Nominalism and Human Cognition, 84–108. New York, Columbia University Press, 2011. Dunne translates I.98–99ab, I.108cd–109, III.9cd–10, III.285 and III.287 on pp. 91, 95 and 103–105. Notes 9 and 29 translate parts of the commentary on I.3 and I.167, and nn. 13–14 discuss I.211.}{\href{https://www.dropbox.com/s/s8iycnljzobajqu/Dunne_J_Key_Features_of_Dharmakirtis_Apoha_Theory.pdf?dl=0}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.johnddunne.net/publications.html}{Author}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-98}{I.98}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-108}{I.108}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-9}{III.9}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-285}{III.285}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-287}{III.287}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-3}{I.3}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-167}{I.167}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-211}{I.211}}
\Study{DTs}{John D. Dunne}{\emph{Translating Philosophical Materials B. John Dunne’s Presentation}. Tsadra Foundation, Translation and Transmission Conference, workshop 2, Keystone, Colorado, 4 October 2014. The sample on pp. 2–4 compares readings of I.2 with several commentaries.}{\href{https://conference.tsadra.org/wp-content/uploads/2016/04/Dunne-Sample_translation_from_Pramanavarttika_and_commentaries.pdf}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-2}{I.2}}
\Study{D20}{John D. Dunne}{\emph{Pac-Man to the Rescue? Conceptuality and Non-conceptuality in the Dharmakīrtian Theory of Pseudo-perception}. Philosophy East and West 70.3 (2020), 571–593. John D. Dunne and Alexander Yiannopoulos jointly translate III.288–300 in appendix 2, pp. 585–586. See also pp. 573–574 on III.213, III.353–356 and III.360–362, including Catherine Prueitt’s rendering of III.354–355ab. On p. 576 Dunne translates two passages of the prose on I.142. Appendix 1, pp. 584–585, gives the prose on I.98–99ab and Śākyabuddhi.}{\href{https://www.dropbox.com/s/d9jqy4hnwq5y23f/Dunne_2020_Pac-man_to_the_rescue.pdf?dl=0}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1353/pew.2020.0045}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.johnddunne.net/publications.html}{Author}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-288}{III.288}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-292}{III.292}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-297}{III.297}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-213}{III.213}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-353}{III.353}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-354}{III.354}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-356}{III.356}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-360}{III.360}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-98}{I.98}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-142}{I.142}}
\bookmark[dest=studiesE,level=1]{E    Eltschinger}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesE}{\fontsize{15}{17}\selectfont\color{Ochre}E}\par\nobreak
\Study{El05b}{Vincent Eltschinger}{\emph{Études sur la philosophie religieuse de Dharmakīrti (II). L’āśrayaparivṛtti}. Journal Asiatique 293.1 (2005), 151–211. For II.205cd–209ab see Taber, pp. 85–87. On p. 86 n. 28 he acknowledges his debt to Eltschinger, p. 183, and Pecchia (2015). Dunne (2020, p. 588 n. 9) refers to Eltschinger’s French translation of III.354–357 on pp. 167–168.}{\href{https://doi.org/10.2143/JA.293.1.2002082}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-205}{II.205}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-207}{II.207}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-354}{III.354}}
\Study{El18}{Vincent Eltschinger}{\emph{Studies on Dharmakīrti’s religious philosophy (3). Compassion and its role in the general structure of PV 2}. Translated from the French by Raynald Prévèreau. In Helmut Krasser, Horst Lasic, Eli Franco and Birgit Kellner (eds.), Religion and Logic in Buddhist Philosophical Analysis. Proceedings of the Fourth International Dharmakīrti Conference, Vienna, August 23–27, 2005. Beiträge zur Kultur- und Geistesgeschichte Asiens 69. Vienna, Austrian Academy of Sciences Press, 2011, 43–72. For compassion and practice see the translations of the opening of II.34, of II.120–131ab and of II.132. Other extracts correspond to II.194cd–196ab and II.197cd–199ab in our numbering.}{\href{https://epub.oeaw.ac.at/0xc1aa5576_0x0031d6b7.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/0x0031d6b7}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-34}{II.34}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-120}{II.120}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-124}{II.124}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-129}{II.129}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-132}{II.132}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-194}{II.194}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-197}{II.197}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-221}{I.221}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g155}{abhyāsa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g256}{arhat}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g157}{laṅghana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g156}{sātmībhāva}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{El07}{Vincent Eltschinger}{\emph{Penser l’autorité des Écritures. La polémique de Dharmakīrti contre la notion brahmanique orthodoxe d’un Veda sans auteur. Autour de Pramāṇavārttika I.213–268 et Svavṛtti}. Beiträge zur Kultur- und Geistesgeschichte Asiens 56. Vienna, Austrian Academy of Sciences Press, 2007. Pages 217–385 translate I.213–268 with Dharmakīrti’s commentary into French. Chapter 6 also translates I.146 on p. 192 and I.302–306 on pp. 205–209, followed by prose on I.307.}{\href{https://austriaca.at/0xc1aa5572\%200x0016143d.pdf}{Part1}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://austriaca.at/0xc1aa5572\%200x0016143e.pdf}{Part2}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://epub.oeaw.ac.at/0xc1aa5576_0x0031d728.pdf}{Ch6}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-213}{I.213}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-237}{I.237}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-243}{I.243}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-260}{I.260}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-268}{I.268}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-146}{I.146}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-302}{I.302}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-304}{I.304}}
\Study{EKT}{Vincent Eltschinger, Helmut Krasser and John Taber}{\emph{Can the Veda Speak? Dharmakīrti against Mīmāṃsā Exegetics and Vedic Authority. An Annotated Translation of PVSV 164,24–176,16}. Beiträge zur Kultur- und Geistesgeschichte Asiens 74. Vienna, Austrian Academy of Sciences Press, 2012. Part 1, 31–78. The authors translate I.312–340 with Dharmakīrti’s commentary on pp. 33–78. Their notes also translate I.14 and I.213, and the foreword describes Ernst Steinkellner’s part in the early readings and his later comments.}{\href{https://austriaca.at/0xc1aa5572_0x002cb8d1.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://austriaca.at/0xc1aa5572_0x002cb8ce.pdf}{Foreword}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/0x002c91d1}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-312}{I.312}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-315}{I.315}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-318}{I.318}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-320}{I.320}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-340}{I.340}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-14}{I.14}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-213}{I.213}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g41}{abhidhāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g250}{abhimata}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g244}{abhiprāya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g88}{bādhā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g40}{dhvani}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g84}{gamaka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g208}{jātivāda}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g234}{sambandha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g144}{santāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g251}{satya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g12}{saṃśaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g207}{snāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g206}{svarga}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g193}{veda}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g107}{vyabhicāra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g42}{vācaka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g200}{vākya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g132}{ādhāra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g39}{śruti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g14}{śāstra}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{ER}{Vincent Eltschinger and Isabelle Ratié}{\emph{Self, No-Self, and Salvation. Dharmakīrti’s Critique of the Notions of Self and Person}. Beiträge zur Kultur- und Geistesgeschichte Asiens 75. Vienna, Austrian Academy of Sciences Press, 2013. The authors translate II.63–72 on pp. 20–23 n. 83 and much of II.220–257 on pp. 208–282, with other passages from chapters I, II and IV. See pp. 130–133 on IV.205–212 and pp. 155–164 for quotations from Tillemans on IV.29, 32 and 33.}{\href{https://austriaca.at/SelfNoSelfGesamt.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/978OEAW73038}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-63}{II.63}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-217}{II.217}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-220}{II.220}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-233}{II.233}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-243}{II.243}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-250}{II.250}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-205}{IV.205}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-29}{IV.29}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g264}{adhiṣṭhātṛ}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g97}{anvaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g194}{apauruṣeya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g141}{apekṣā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g256}{arhat}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g271}{asādhya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g184}{avidyā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g2}{avisaṃvādin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g186}{bandha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g158}{bhagavat}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g151}{bhūta}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g149}{deha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g282}{dravatā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g165}{duḥkha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g179}{dveṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g188}{dīkṣā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g115}{dṛśya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g85}{dṛṣṭānta}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g90}{iṣṭa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g153}{janman}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g260}{jāḍya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g138}{krama}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g134}{kṣaṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g205}{loka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g182}{mala}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g13}{moha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g185}{mokṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g174}{nairātmya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g277}{nañartha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g137}{nitya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g119}{nivṛtti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g117}{niṣedha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g92}{nyāya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g102}{nāntarīyaka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g135}{nāśa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g191}{pradhāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g77}{pratijñā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g29}{pratyabhijñāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g120}{pravṛtti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g150}{prāṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g195}{puruṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g178}{rāga}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g95}{sapakṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g171}{satkāyadarśana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g172}{sattvadarśana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g142}{saṃskāra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g53}{saṃvṛti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g176}{sneha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g80}{sādhya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g161}{tāyin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g177}{tṛṣṇā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g25}{upalabdhi}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g280}{upalakṣaṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g180}{vairāgya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g246}{vicāra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g118}{vidhi}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g96}{vipakṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g242}{viparyaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g112}{virodha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g69}{viśeṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g98}{vyatireka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g274}{vyatirekin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g100}{vyāpaka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g93}{ācārya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g183}{āsrava}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g281}{ātmabhāva}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g173}{ātmīya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g38}{śabda}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{ETMR18}{Vincent Eltschinger, John Taber, Michael Torsten Much and Isabelle Ratié}{\emph{Dharmakīrti’s Theory of Exclusion (apoha). Part I. On Concealing. An Annotated Translation of Pramāṇavārttikasvavṛtti 24,16–45,20 (Pramāṇavārttika 1.40–91)}. Studia Philologica Buddhica, Monograph Series 36. Tokyo, International Institute for Buddhist Studies, 2018. The volume translates I.40–91 with the author’s commentary. The project description and publication records establish the scope.}{\href{https://east.ikga.oeaw.ac.at/data/7/16/1373/}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://grei.fr/en/dharmakirti-on-thought-and-language/}{Project}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.icabs.ac.jp/wp/iibs_html/publications.html}{Publisher}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-40}{I.40}}
\Study{El21}{Vincent Eltschinger}{\emph{Dharmakīrti on the Origin of Suffering. An Annotated Translation of PV 2.179–189}. In Vincent Eltschinger, Birgit Kellner, Ethan Mills and Isabelle Ratié, eds., A Road Less Traveled. Felicitation Volume in Honor of John Taber, 95–125. Wiener Studien zur Tibetologie und Buddhismuskunde 100. Vienna, Arbeitskreis für Tibetische und Buddhistische Studien, Universität Wien, 2021. Eltschinger’s II.179–189 corresponds to II.179cd–190ab here (pp. 99–116). He also translates I.35 (pp. 99–101 nn. 18–21), II.80–81 (p. 108 nn. 62–65), II.132–136ab (pp. 117–118) and II.145cd–146 (p. 98 n. 14).}{\href{https://wstb.univie.ac.at/wp-content/uploads/WSTB_100.pdf\#page=118}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/7/16/1602/}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-179}{II.179}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-183}{II.183}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-186}{II.186}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-189}{II.189}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-35}{I.35}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-80}{II.80}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-132}{II.132}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-145}{II.145}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-190}{II.190}}
\bookmark[dest=studiesF,level=1]{F    Franco}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesF}{\fontsize{15}{17}\selectfont\color{Ochre}F}\par\nobreak
\Study{F97}{Eli Franco}{\emph{Dharmakīrti on Compassion and Rebirth}. Wiener Studien zur Tibetologie und Buddhismuskunde 38. Vienna, Arbeitskreis für Tibetische und Buddhistische Studien, Universität Wien, 1997. Second edition with a study of backward causation in Buddhism, New Delhi, Dev Publishers \& Distributors, 2021. We compared II.34–72 against the indexed text of the enlarged second edition (ISBN 9789387496552), pp. 159–321. It retains the earlier translation and adds corrections. The index ends partway through the corrections. The discussion in Prajñākaragupta omitted after II.49 is taken up in part on pp. 398–401. On II.69 see also Lo, p. 158 n. 363. On II.145cd–146 see Pecchia (2009), p. 184 n. 71, quoting Franco, pp. 26 and 32.}{\href{https://wstb.univie.ac.at/product/wstb-no-38/}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://devbooks.in/books/dharmakirti-on-compassion-and-rebirth-with-a-study-of-backward-causation-in-buddhism/}{Edition2}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.academia.edu/50847003/Dharmakirti_on_compassion_and_rebirth_With_a_study_of_backward_causation_in_Buddhism}{Index}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-34}{II.34}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-69}{II.69}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-145}{II.145}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-146}{II.146}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-205}{II.205}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-42}{II.42}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-49}{II.49}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-64}{II.64}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-71}{II.71}}
\Study{F97r}{Eli Franco}{\emph{Distortion as a Price for Comprehensibility? The rGyal tshab-Jackson Interpretation of Dharmakīrti}. Journal of the International Association of Buddhist Studies 20.1 (1997), 109–132. The review quotes Jackson and gives alternative translations for II.1–2, parts of II.4–6 and the opening of II.34. See pp. 113–118, especially n. 10, and pp. 121–125.}{\href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/article/viewFile/8855/2762}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/issue/view/1044}{Issue}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-2}{II.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-4}{II.4}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-5}{II.5}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-6}{II.6}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-34}{II.34}}
\Study{F97s}{Eli Franco}{\emph{A Short Response to Roger Jackson’s Reply}. Journal of the International Association of Buddhist Studies 20.1 (1997), 149–151. At pp. 149–150 Franco considers what can be recovered of II.34–35 from the commentary, with particular attention to svajāti in II.35.}{\href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/article/download/8857/2764/8665}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/issue/view/1044}{Issue}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-34}{II.34}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-35}{II.35}}
\Study{Fr12}{Eli Franco}{\emph{How to Distinguish between Non-existing Entities? Dharmakīrti and Prajñākaragupta on Universals as Objects of Knowledge}. Rocznik Orientalistyczny 65.1 (2012), 51–62. The study includes translations of I.185, III.29 and III.32cd–33. For III.1 see pp. 52–54, especially p. 52 n. 4, and for the comparison of III.51 with I.205–206 see pp. 57–59.}{\href{https://dspace.uni.lodz.pl/xmlui/bitstream/handle/11089/3385/No_1_2012.51-62.pdf?sequence=1\&isAllowed=y}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://hdl.handle.net/11089/3385}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-185}{I.185}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-205}{I.205}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-7}{III.7}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-29}{III.29}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-32}{III.32}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-51}{III.51}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-57}{III.57}}
\Study{FN14}{Eli Franco and Miyako Notake}{\emph{Dharmakīrti on the Duality of the Object. Pramāṇavārttika III 1–63}. Leipziger Studien zu Kultur und Geschichte Süd- und Zentralasiens 5. Berlin and Vienna, LIT Verlag, 2014. The book covers III.1–63. For the opening of III.1 compare Lo, p. 46 n. 129, and Franco and Notake, p. 29.}{\href{https://lit-verlag.de/isbn/978-3-643-90486-7/}{Publisher}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ci.nii.ac.jp/ncid/BB17756476}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}}
\Study{FrancoXu}{Eli Franco}{\emph{Xuanzang’s Silence and Dharmakīrti’s Dates}. Wiener Zeitschrift für die Kunde Südasiens 56–57 (2015–2018), 117–141. See pp. 123–124 on II.30 and p. 136 for the objection in II.120. The second half of I.335 occurs in a translated quotation on p. 134, and p. 121 gives Dunne’s rendering of prose on I.215 through Krasser.}{\href{https://www.austriaca.at/0xc1aa5576_0x003aa073.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/wzks2015-2018s117}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-30}{II.30}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-120}{II.120}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-335}{I.335}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-215}{I.215}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-217}{I.217}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-31}{II.31}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{eno2}{O.2}}
\Study{F17}{Eli Franco}{\emph{Pramāṇasiddhi}. In Karl H. Potter, ed., Encyclopedia of Indian Philosophies, vol. 21, Buddhist Philosophy from 600 to 750 A.D., 297–353. Delhi, Motilal Banarsidass, 2017. Moriyama (2022), p. 160 n. 68, quotes the translation of II.22ab from p. 305.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/2/0/2_139/_pdf/-char/en\#page=22}{Quotation}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://wstb.univie.ac.at/wp-content/uploads/WSTB_104.pdf\#page=42}{Bibliography}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-22}{II.22}}
\Study{Frw32}{Erich Frauwallner}{\emph{Beiträge zur Apohalehre. I. Dharmakīrti. Übersetzung}. Wiener Zeitschrift für die Kunde des Morgenlandes 39 (1932), 247–285. For the examples in the commentary on I.93 compare pp. 275–276, quoted by Eltschinger (2007), pp. 257–258 n. 174.}{\href{https://east.ikga.oeaw.ac.at/data/7/16/187/}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-93}{I.93}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-94}{I.94}}
\Study{Frw33}{Erich Frauwallner}{\emph{Beiträge zur Apohalehre. I. Dharmakīrti. Übersetzung (Fortsetzung)}. Wiener Zeitschrift für die Kunde des Morgenlandes 40 (1933), 51–94. For I.146–147, Eltschinger (2007), p. 192 n. 23, refers to this German translation, p. 72.}{\href{https://www.jstor.org/stable/23866970}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-146}{I.146}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-147}{I.147}}
\Study{Frw57}{Erich Frauwallner}{\emph{Review of Rāhula Sāṅkṛtyāyana’s edition of Pramāṇavārtikabhāshyam or Vārtikālaṅkāraḥ of Prajñākaragupta (Being a Commentary on Dharmakīrti’s Pramāṇavārtikam)}. Journal of the American Oriental Society 77.1 (1957), 58–60. Tillemans (1994, p. 299 n. 12) credits this review for a reading at IV.28. The reference is indirect.}{\href{https://doi.org/10.2307/594884}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-28}{IV.28}}
\bookmark[dest=studiesG,level=1]{G    Gillon}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesG}{\fontsize{15}{17}\selectfont\color{Ochre}G}\par\nobreak
\Study{GH08}{Brendan S. Gillon and Richard P. Hayes}{\emph{Dharmakīrti on the Role of Causation in Inference as Presented in Pramāṇavārttika Svopajñavṛtti 11–38}. Journal of Indian Philosophy 36.3 (2008), 335–404. Citations here follow the authors’ proof dated 23 February 2008. Pages 2–23 translate I.11–38 with Dharmakīrti’s commentary, followed by discussion on pp. 24–70.}{\href{https://www.unm.edu/~rhayes/pvsv11-38_JIP.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1007/s10781-008-9034-z}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-11}{I.11}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-12}{I.12}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-18}{I.18}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-23}{I.23}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-26}{I.26}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-33}{I.33}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-38}{I.38}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g255}{arthāpatti}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{K23}{Gorampa Sönam Sengé}{\emph{Light of Samantabhadra. An Explanation of Dharmakirti’s Commentary on Valid Cognition}. Translated from Tibetan by Gavin Kilty, foreword by the 42nd Sakya Trizin Ratna Vajra. The Khenpo Appey Collection of Sakya Classics 1. Wisdom Publications, 2023. Kilty translates the verses of chapters I and II with Gorampa’s Tibetan commentary. The publisher’s account and the contents establish the scope, with chapter II beginning on p. 285.}{\href{https://wisdomexperience.org/product/light-of-samantabhadra/}{Publisher}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://books.google.com/books/about/Light_of_Samantabhadra.html?id=i1nGEAAAQBAJ}{Contents}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.khenpoappey.org/en/translation-projects}{Project}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-1}{I.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}}
\bookmark[dest=studiesH,level=1]{H    Ham}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesH}{\fontsize{15}{17}\selectfont\color{Ochre}H}\par\nobreak
\Study{H16}{Hyoung Seok Ham}{\emph{Buddhist Critiques of the Veda and Vedic Sacrifice. A Study of Bhāviveka’s Mīmāṃsā Chapter of the Madhyamakahṛdayakārikā and Tarkajvālā}. Doctoral dissertation, University of Michigan, 2016. On p. 95 nn. 179–180 Ham quotes the translation of I.340 by Eltschinger, Krasser and Taber and a separate rendering of the second sign by Kataoka. For I.318 and I.327–329 see pp. 140–142.}{\href{https://deepblue.lib.umich.edu/bitstream/handle/2027.42/120797/hyoungsh_1.pdf\#page=109}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-340}{I.340}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-318}{I.318}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-327}{I.327}}
\Study{Hatano17}{Kisho Hatano}{\emph{A Study of sāmānyalakṣaṇa in Dharmakīrti}. Journal of Indian and Buddhist Studies 66.1 (2017), 433–430. Japanese study with translations of III.1–3 on pp. 433–432. The notes on p. 431 refer to Tosaki’s first volume.}{\href{https://www.jstage.jst.go.jp/article/ibk/66/1/66_433/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.66.1_433}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://asvin.dhii.jp/INBUDS/adm_solr.php?a=\&m=trdd\&usid=171826}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-2}{III.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-3}{III.3}}
\Study{HG}{Richard P. Hayes and Brendan S. Gillon}{\emph{Introduction to Dharmakīrti’s Theory of Inference as Presented in Pramāṇavārttika Svopajñavṛtti 1–10}. Journal of Indian Philosophy 19.1 (1991), 1–73. Pages 2–13 give an English translation of the opening pair, I.1–10 and Dharmakīrti’s commentary. The authors return to the opening on pp. 13–15 and discuss the subject of inference on pp. 24–29.}{\href{https://www.unm.edu/~rhayes/hayes-gillon1991.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1007/BF00158159}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{eno1}{O.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{eno2}{O.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-1}{I.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-2}{I.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-4}{I.4}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-10}{I.10}}
\Study{Hay93}{Richard P. Hayes}{\emph{Dharmakīrti on punarbhava}. In Egaku Maeda (ed.), Studies in Original Buddhism and Mahāyāna Buddhism. In Commemoration of Late Professor Dr. Fumimaro Watanabe, vol. 1. Kyoto, Nagata Bunshodō, 1993, 111–130. On pp. 3–10 of the author’s copy Hayes translates II.29–35ab, II.37–39, II.48bc, II.51cd–52 and II.54. Pages 11–13 give II.63–66ab and II.70–72, numbered 1.65–68ab and 1.72–74 there.}{\href{https://www.unm.edu/~rhayes/rebirth.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/7/16/701/}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-29}{II.29}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-32}{II.32}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-37}{II.37}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-48}{II.48}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-51}{II.51}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-54}{II.54}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-63}{II.63}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-70}{II.70}}
\Study{H97}{Richard P. Hayes}{\emph{Whose Experience Validates What for Dharmakīrti?}. In Purushottama Bilimoria and J. N. Mohanty, eds., Relativism, Suffering and Beyond. Essays in Memory of Bimal K. Matilal, 105–118. Delhi, Oxford University Press, 1997. In the author’s online copy see II.1 (p. 2), II.3 (pp. 7 and 9), II.132–142c (pp. 3–4), II.191cd–192 (p. 8) and III.1–3 (pp. 1–2). He numbers the chapter on perception 2. On p. 9 §3.2 and n. 8 see the example in the commentary on I.58. He translates III.282 on p. 9 under II.182.}{\href{https://www.unm.edu/~rhayes/whose.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.unm.edu/~rhayes/download.html}{Author}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-132}{II.132}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-58}{I.58}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-3}{II.3}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-191}{II.191}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-282}{III.282}}
\Study{Hay}{Richard P. Hayes}{\emph{On the Buddha’s Authority. A Translation of the Pramāṇasiddhi Chapter of Dharmakīrti’s Pramāṇavārttika}. Author’s draft, 2004, 53 pp. The two opening stanzas are vv. 1–2 and II.1–57 are vv. 3–59 in this copy. On p. 51 the English of v. 55 stops before II.53cd.}{\href{https://www.unm.edu/~rhayes/siddhi.pdf}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{eno1}{O.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{eno2}{O.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-29}{II.29}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-32}{II.32}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-37}{II.37}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-53}{II.53}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-57}{II.57}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g145}{citta}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g152}{doṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g169}{mārga}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g168}{nirodha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g154}{sandhi}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g164}{satyacatuṣṭaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g133}{āśraya}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{HT11}{Pascale Hugon and Toru Tomabechi (eds.)}{\emph{Dharmakīrti’s Pramāṇaviniścaya. Chapter 3}. Sanskrit Texts from the Tibetan Autonomous Region 8. Beijing and Vienna, 2011. The references to the Sanskrit of chapter III in Watanabe and Yokoyama follow this edition. The comparisons here are through quotations in the studies cited.}{\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-93}{IV.93}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-269}{IV.269}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-276}{IV.276}}
\bookmark[dest=studiesI,level=1]{I    Inami}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesI}{\fontsize{15}{17}\selectfont\color{Ochre}I}\par\nobreak
\Study{In90}{Masahiro Inami}{\emph{A Reconsideration of the Theory of vyavaccheda}. Journal of Indian and Buddhist Studies 39.1 (1990), 410–407. This discussion of restriction at IV.190–194 includes a Japanese translation of IV.193 on p. 408, §4.}{\href{https://www.jstage.jst.go.jp/article/ibk1952/39/1/39_1_410/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.39.410}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-190}{IV.190}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-193}{IV.193}}
\Study{Inami03}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (3)}. Shimane Kenritsu Kokusai Tanki Daigaku kiyō 1 (March 1994). For the Japanese translation on pp. 23–26 see Moriyama (2021), pp. 84–86, 90 and 97–98. For the issue and date see Inami, part 6, p. 16.}{\href{https://soar-ir.repo.nii.ac.jp/record/2000512/files/prajnakaraguptastudies_75.pdf}{Report}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/record/20286/files/03878929_48_02.pdf}{Series}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-11}{II.11}}
\Study{Inami04}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (4)}. Shimane Kenritsu Kokusai Tanki Daigaku kiyō 2 (March 1995). For Japanese translations from II.17 onward see Moriyama (2022), pp. 146–166, citing pp. 43–50. At II.21 see especially pp. 157–158 nn. 53 and 57 on Inami’s pp. 59–60 n. 27. For the issue and date see Inami, part 6, p. 16.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/2/0/2_139/_pdf/-char/en\#page=8}{Report}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/record/20286/files/03878929_48_02.pdf}{Series}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-17}{II.17}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-21}{II.21}}
\Study{Inami06}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (6)}. Tōkyō Gakugei Daigaku kiyō, Dai 2 bumon 48 (1997), 11–35. Japanese translation of the verses and Manorathanandin’s commentary on II.34–44, pp. 11–15. See pp. 17–34 for the competing readings, including the division of II.35–36.}{\href{https://u-gakugei.repo.nii.ac.jp/record/20286/files/03878929_48_02.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/records/20286}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-34}{II.34}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-35}{II.35}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-36}{II.36}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-38}{II.38}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-41}{II.41}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-44}{II.44}}
\Study{Inami07}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (7)}. Tōkyō Gakugei Daigaku kiyō, Dai 2 bumon 49 (1998), 11–24. Japanese translation of the verses and Manorathanandin’s commentary on II.45–46, pp. 11–12. For the last thought of an arhat see pp. 19–20, n. 8.}{\href{https://u-gakugei.repo.nii.ac.jp/record/20433/files/03878929_49_02.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/records/20433}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-45}{II.45}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-46}{II.46}}
\Study{Inami08}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (8)}. Tōkyō Gakugei Daigaku kiyō, Dai 2 bumon 50 (1999), 9–26. Japanese translation of the verses and Manorathanandin’s commentary on II.47–50, pp. 9–11. The notes extend through pp. 24–25 on II.50.}{\href{https://u-gakugei.repo.nii.ac.jp/record/20445/files/03878929_50_02.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/records/20445}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-47}{II.47}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-48}{II.48}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-49}{II.49}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-50}{II.50}}
\Study{Inami99}{Masahiro Inami}{\emph{On the Determination of Causality}. In Shōryū Katsura, ed., Dharmakīrti’s Thought and Its Impact on Indian and Tibetan Philosophy, 131–154. Vienna, 1999. For the translation on p. 135 see Eltschinger (2021), p. 104 n. 42.}{\href{https://wstb.univie.ac.at/wp-content/uploads/WSTB_100.pdf\#page=118}{Report}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-34}{I.34}}
\Study{Inami09}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (9)}. Tōkyō Gakugei Daigaku kiyō, Dai 2 bumon 52 (2001), 17–35. Japanese translation of the verses and Manorathanandin’s commentary on II.51–62, pp. 17–21. For the end of the argument see pp. 31–34, nn. 34–36.}{\href{https://u-gakugei.repo.nii.ac.jp/record/20037/files/03878929_52_02.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/records/20037}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-51}{II.51}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-55}{II.55}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-56}{II.56}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-59}{II.59}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-62}{II.62}}
\Study{Inami02}{Masahiro Inami, Miyako Notake, Keijin Hayashi and Shinya Moriyama}{\emph{Prajñākaragupta’s View on the Two Kinds of Valid Cognitions and the Two Kinds of Objects}. Nanto Bukkyō 81 (2002), 1–53. Japanese study of Prajñākaragupta’s commentary on III.1–2. The opening of III.1 on p. 6 was consulted through Watanabe (2025), p. 79, n. 1.}{\href{https://asvin.dhii.jp/INBUDS/search.php?m=trdd\&usid=32594\&a=}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://sites.google.com/view/prajnakaragupta/}{Group}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-2}{III.2}}
\Study{Inami10}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (10)}. Tōkyō Gakugei Daigaku kiyō, Dai 2 bumon 54 (2003), 1–30. Japanese translation of the verses and Manorathanandin’s commentary on II.63–79, pp. 1–6. See pp. 27–29, nn. 62–65, on II.79.}{\href{https://u-gakugei.repo.nii.ac.jp/record/20555/files/03878929_54_01.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/records/20555}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-63}{II.63}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-76}{II.76}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-79}{II.79}}
\Study{Inami11}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (11)}. Tōkyō Gakugei Daigaku kiyō, Dai 2 bumon 56 (2005), 125–140. Japanese translation of the verses and Manorathanandin’s commentary on II.80–86ab, pp. 125–127. On where the objection in II.86 begins see pp. 138–139, n. 41.}{\href{https://u-gakugei.repo.nii.ac.jp/record/24112/files/03878929_56_10.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/records/24112}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-80}{II.80}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-83}{II.83}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-85}{II.85}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-86}{II.86}}
\Study{Inami05}{Masahiro Inami, Hisataka Ishida, Miyako Notake and Keijin Hayashi}{\emph{Prajñākaragupta no vyavaccheda ron. Pramāṇavārttikālaṅkāra ad PV IV 189–194 wayaku kenkyū}. Nanto Bukkyō 85 (2005), 1–89. This Japanese study translates Prajñākaragupta’s commentary on IV.189–194. Only the bibliographic records were available.}{\href{https://sites.google.com/view/prajnakaragupta/}{Authors}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://asvin.dhii.jp/INBUDS/search.php?a=\&m=trdd\&usid=80476}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-189}{IV.189}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-190}{IV.190}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-193}{IV.193}}
\Study{Inami12}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (12)}. Tōkyō Gakugei Daigaku kiyō, Jinbun shakai kagakukei II 64 (2013), 89–114. Japanese translation of the verses and Manorathanandin’s commentary on II.86cd–96, pp. 90–94. The discussion of the second half of II.86 begins on p. 94, nn. 1–4. On p. 107 n. 31 he also translates III.158ab.}{\href{https://u-gakugei.repo.nii.ac.jp/record/31023/files/18804322_64_07.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/records/31023}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-86}{II.86}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-87}{II.87}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-96}{II.96}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-158}{III.158}}
\Study{Inami13}{Masahiro Inami}{\emph{A Study of the Pramāṇasiddhi Chapter of Pramāṇavārttika (13)}. Tōkyō Gakugei Daigaku kiyō, Jinbun shakai kagakukei II 65 (2014), 71–94. Japanese translation of the verses and Manorathanandin’s commentary on II.97–102, pp. 71–73. On pp. 85–89 n. 24 Inami also translates I.137–138 and I.141–142 and discusses III.194–196. On p. 92 he translates I.67 and I.66 with excerpts from the commentary. On p. 93 he quotes IV.116a–c in Sanskrit and translates it into Japanese.}{\href{https://u-gakugei.repo.nii.ac.jp/record/31483/files/18804322_65_06.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://u-gakugei.repo.nii.ac.jp/records/31483}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-97}{II.97}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-102}{II.102}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-137}{I.137}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-141}{I.141}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-194}{III.194}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-67}{I.67}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-116}{IV.116}}
\Study{Inami20}{Masahiro Inami}{\emph{Pre-Dharmakīrti Interpretations of Dignāga’s Theory of pakṣābhāsa}. In Shinya Moriyama (ed.), Transmission and Transformation of Buddhist Logic and Epistemology in East Asia. Wiener Studien zur Tibetologie und Buddhismuskunde 97. Vienna, Arbeitskreis für Tibetische und Buddhistische Studien, Universität Wien, 2020, 181–234. Inami translates IV.149–150 on p. 212, item 15, with a reference to IV.82–83. For quotations and discussion of IV.109–115 and 118–122 see pp. 186–193.}{\href{https://wstb.univie.ac.at/wp-content/uploads/WSTB_97.pdf\#page=183}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-149}{IV.149}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-150}{IV.150}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-82}{IV.82}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-109}{IV.109}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-118}{IV.118}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-148}{IV.148}}
\Study{Inami21}{Masahiro Inami}{\emph{Is Cognition Simple or Complex? A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 208–221}. Prajñākaragupta Studies 1 (2021), 139–210. Japanese translation of III.208–221 on pp. 144–171, with alternative readings of III.219 on p. 165, n. 41. Compare III.201ab and 204 on p. 144, III.287 in the discussion on p. 182 and III.353–354 on p. 190, n. 95.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/1/0/1_139/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.1.0_139}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-208}{III.208}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-209}{III.209}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-219}{III.219}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-221}{III.221}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-201}{III.201}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-204}{III.204}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-287}{III.287}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-353}{III.353}}
\Study{I24}{Masahiro Inami}{\emph{Prajñākaragupta on anupalabdhi (I). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 260–269}. Prajñākaragupta Studies 4 (2024), 155–232. A synopsis on pp. 160–162 gives IV.260–269. Pages 191–193 distinguish what can be in doubt at IV.264.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/4/0/4_155/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.4.0_155}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-260}{IV.260}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-264}{IV.264}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-269}{IV.269}}
\Study{I25}{Masahiro Inami}{\emph{Prajñākaragupta on anupalabdhi (II). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 270–275}. Prajñākaragupta Studies 5 (2025), 213–275. For IV.270–275 see the synopsis on pp. 215–216 and the passages from the commentary that follow.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/5/0/5_213/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.5.0_213}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-270}{IV.270}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-274}{IV.274}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-275}{IV.275}}
\Study{I26}{Masahiro Inami}{\emph{Prajñākaragupta on anupalabdhi (III). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 276–279}. Prajñākaragupta Studies 6 (2026), 211–261. For IV.276–279 see pp. 218–219. Compare the readings of IV.277 on pp. 228–229 and 254.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/6/0/6_211/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.6.0_211}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-276}{IV.276}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-277}{IV.277}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-279}{IV.279}}
\Study{Iw}{Takashi Iwata}{\emph{The Pramāṇaviniścaya on the Purpose of the Division of Reasons into Nine Types in the Hetucakra}. Wiener Zeitschrift für die Kunde Südasiens 46 (2002), 225–257. Page 228 n. 7 translates IV.195 as Pramāṇaviniścaya III.34. Page 230 nn. 10–11 gives the Sanskrit of IV.196 and 201 alongside translations of the parallel passages.}{\href{https://www.austriaca.at/0xc1aa5576_0x000291ab.pdf}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-195}{IV.195}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-196}{IV.196}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-201}{IV.201}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-1}{IV.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-65}{IV.65}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-117}{IV.117}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-218}{IV.218}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-259}{IV.259}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-31}{I.31}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g97}{anvaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g255}{arthāpatti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g70}{asādhāraṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g272}{prayatnotthatā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g75}{svārtha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g50}{viccheda}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g98}{vyatireka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g273}{śrāvaṇatva}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Iw24}{Takashi Iwata}{\emph{The significance of the structure of the thesis in Dharmakīrti’s theory of the means of knowledge [in Japanese]}. Hokke bunka kenkyū 50 (2024), 1–29. Pages 25–29 relate the Pramāṇaviniścaya to IV.15–17, 32 and 34. These are parallels to the argument about stating a thesis.}{\href{https://rissho.repo.nii.ac.jp/record/2000418/files/50-5.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://rissho.repo.nii.ac.jp/records/2000418}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-15}{IV.15}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-32}{IV.32}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-34}{IV.34}}
\bookmark[dest=studiesJ,level=1]{J    Jackson}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesJ}{\fontsize{15}{17}\selectfont\color{Ochre}J}\par\nobreak
\Study{J93}{Roger R. Jackson}{\emph{Is Enlightenment Possible? Dharmakīrti and rGyal tshab rje on Knowledge, Rebirth, No-Self and Liberation}. Ithaca, NY, Snow Lion Publications, 1993. Jackson translates rGyal tshab rje’s Tibetan commentary on II and reconstructs the verses as the commentator takes them. The 1997 exchange quotes the passages at II.1–2, II.4d, II.5a and cd, II.6 and II.34abc.}{\href{https://ci.nii.ac.jp/ncid/BA2388087X}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/article/viewFile/8855/2762}{Review}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/article/download/8856/2763/8664}{Reply}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-2}{II.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-4}{II.4}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-5}{II.5}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-6}{II.6}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-34}{II.34}}
\Study{J97}{Roger R. Jackson}{\emph{“The Whole Secret Lies in Arbitrariness.” A Reply to Eli Franco}. Journal of the International Association of Buddhist Studies 20.1 (1997), 133–148. At pp. 138–142 Jackson explains his use of rGyal tshab rje’s commentary, revisits II.1–2 and II.4–6 and discusses the argument of II.34.}{\href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/article/download/8856/2763/8664}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/issue/view/1044}{Issue}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-2}{II.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-4}{II.4}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-5}{II.5}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-6}{II.6}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-34}{II.34}}
\bookmark[dest=studiesK,level=1]{K    Kataoka}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesK}{\fontsize{15}{17}\selectfont\color{Ochre}K}\par\nobreak
\Study{Ka03}{Kei Kataoka}{\emph{Kumārila’s Critique of Omniscience}. Indo Shisōshi Kenkyū (Studies in the History of Indian Thought) 15 (2003), 35–69. The author’s copy, pp. 24–26 nn. 35–36, includes I.12, III.92–94, a few words from I.31 and passages from the commentary on I.4 and I.12. For the journal pagination see Pecchia (2009), pp. 166 n. 6 and 175 n. 38, citing pp. 60–61. The article range follows Kataoka’s bibliography.}{\href{https://www2.lit.kyushu-u.ac.jp/~kkataoka/Kataoka/Kataoka2003d.pdf\#page=24}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www2.lit.kyushu-u.ac.jp/~kkataoka/Kataoka/Kataoka_Kei2007d.pdf\#page=7}{List}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-12}{I.12}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-94}{III.94}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-92}{III.92}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-4}{I.4}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-31}{I.31}}
\Study{Ka09}{Kei Kataoka}{\emph{Reconsidering the unshared inconclusive reason. Why is a kevalavyatirekin not an asādhāraṇānaikāntika? [in Japanese]}. South Asian Classical Studies 4 (2009), 287–330. The discussion on p. 310 bears on the implicit qualification in IV.218. Kataoka does not translate the verse there.}{\href{https://www2.lit.kyushu-u.ac.jp/~kkataoka/Kataoka/Kataoka2009b.pdf\#page=25}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-218}{IV.218}}
\Study{K11}{Kei Kataoka}{\emph{Kumārila on Truth, Omniscience and Killing. Part 1. A Critical Edition of Mīmāṃsā-Ślokavārttika ad 1.1.2 (Codanāsūtra). Part 2. An Annotated Translation of Mīmāṃsā-Ślokavārttika ad 1.1.2 (Codanāsūtra)}. Beiträge zur Kultur- und Geistesgeschichte Asiens 68. Vienna, Austrian Academy of Sciences Press, 2011. For the second sign in I.340, see part 2, p. 25, as quoted in Hyoung Seok Ham, p. 95 n. 180.}{\href{https://www.oeaw.ac.at/ikga/publikationen/reihen/beitraege-zur-kultur-und-geistesgeschichte-asiens-bkga/kumarila-on-truth-omniscience-and-killing/}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://deepblue.lib.umich.edu/bitstream/handle/2027.42/120797/hyoungsh_1.pdf\#page=109}{Quotation}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-340}{I.340}}
\Study{Katsura69}{Shōryū Katsura}{\emph{Darumakīruti ni okeru “jiko ninshiki” no riron}. Nanto Bukkyō 23 (1969), 1–44. Japanese study of Dharmakīrti’s theory of self-awareness. For III.247–248, Kobayashi (2021), p. 212, n. 3, refers to Katsura’s translation on p. 20, known here through that reference.}{\href{https://ndlsearch.ndl.go.jp/books/R000000004-I190600}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://asvin.dhii.jp/INBUDS/search.php?m=trdd\&usid=32278\&a=}{Index}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-247}{III.247}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-248}{III.248}}
\Study{K86}{Shōryū Katsura}{\emph{The Origin and Development of the Concept of Vyāpti in Indian Logic. From the Carakasaṃhitā up to Dharmakīrti}. Hiroshima Daigaku Bungakubu kiyō. Tokushūgō 45.1 (1986), 1–122. Pages 8–12 present IV.190–193 in Sanskrit and Japanese as Pramāṇaviniścaya II.9–12 with explanations. Page 100 translates IV.204c and four pādas of II.285.}{\href{https://hiroshima.repo.nii.ac.jp/record/2034292/files/HiroshimaUniv-StudFacLett-SP_45-1.pdf\#page=10}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.15027/27802}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-190}{IV.190}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-193}{IV.193}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-204}{IV.204}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-285}{II.285}}
\Study{K92}{Shōryū Katsura}{\emph{Pramāṇavārttika IV. 202–206. Towards the Correct Understanding of svabhāvapratibandha}. Journal of Indian and Buddhist Studies 40.2 (1992), 1052–1047. An English translation of IV.202–206 on pp. 1052–1051 precedes the discussion of what grounds the necessary connection.}{\href{https://www.jstage.jst.go.jp/article/ibk1952/40/2/40_2_1052/_pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.40.1052}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-202}{IV.202}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-205}{IV.205}}
\Study{Katsura02}{Shōryū Katsura}{\emph{Sonzai to wa nani ka. Darumakīruti no shiten}. Bukkyō Bunka Kenkyūjo kiyō 41 (2002). Inami, part 13, p. 76 n. 8, refers to p. 269 for a Japanese translation of II.98–102.}{\href{https://u-gakugei.repo.nii.ac.jp/record/31483/files/18804322_65_06.pdf}{Report}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-98}{II.98}}
\Study{Katsura04}{Shōryū Katsura}{\emph{Dharmakīrti’s Theory of Dual Pramāṇas. Manorathanandin’s Elucidation}. In Studies on Indian Philosophy and Buddhist Thoughts. Volume in Honor of Professor Esho Mikogami, edited by Mikogami Eshō Kyōju Shōju Kinen Ronshū Kankōkai. Kyoto, Nagata Bunshōdō, 2004, 219–243. For a Japanese translation of III.1–3 see pp. 220–225, cited by Hatano (2017), p. 431, n. 3. This reference is indirect.}{\href{https://asvin.dhii.jp/INBUDS/adm_solr.php?a=\&m=trdd\&usid=86434}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ci.nii.ac.jp/ncid/BA70796032}{Volume}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-2}{III.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-3}{III.3}}
\Study{Ke}{Birgit Kellner}{\emph{Towards a Critical Edition of Dharmakīrti’s Pramāṇavārttika}. Wiener Zeitschrift für die Kunde Südasiens 52–53 (2009–2010), 161–211. Kellner compares the witnesses and discusses rival readings at III.305, III.312 and III.327. For the attribution of III.P1 and III.P2 to Prajñākaragupta see p. 164 n. 11, citing Tosaki. Cited as Kellner (2010).}{\href{https://austriaca.at/0xc1aa5572_0x002452ab.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/wzks2009-2010s161}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-301}{III.301}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-305}{III.305}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-312}{III.312}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-327}{III.327}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-P1}{III.P1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-349}{III.349}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-434}{III.434}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-P2}{III.P2}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g269}{anubhāvya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g52}{bhinna}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{K17}{Birgit Kellner}{\emph{Proofs of Idealism in Buddhist Epistemology. Dharmakīrti’s Refutation of External Objects}. In Joerg Tuske, ed., The Bloomsbury Research Handbook of Indian Epistemology and Metaphysics, 103–128. New York, Bloomsbury, 2017. Page and note references are to pp. 7–17 and 21–24 of the preprint dated 25 November 2016. Translated passages include III.320cd, III.322ab, both readings of III.327d, III.333, III.335 and parts of III.387–390 and III.434.}{\href{https://www.academia.edu/30086892/Proofs_of_Idealism_in_Buddhist_Epistemology_Dharmak\%C4\%ABrtis_Refutation_of_External_Objects}{Preprint}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ucrisportal.univie.ac.at/en/publications/proofs-of-idealism-in-buddhist-epistemology-dharmak\%C4\%ABrtis-refutati/}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-320}{III.320}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-322}{III.322}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-327}{III.327}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-333}{III.333}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-335}{III.335}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-387}{III.387}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-434}{III.434}}
\Study{KhangkarFujinaka}{Tsultrim Kelsang Khangkar and Takashi Fujinaka}{\emph{Chibetto Bukkyō ronrigaku, ninshikiron no kenkyū. Annotated Japanese translation of the Pramāṇavārttika by Dharmakīrti and its commentary Tshad ma rnam ’grel gyi rnam bshad Thar lam gsal byed by rGyal tshab Dar ma rin chen}. Kyoto, Research Institute for Humanity and Nature. Vol. 1, February 2010. Vol. 2, February 2011. Vol. 3, February 2012. Vol. 4, February 2013. The volumes follow the order II, III, I, IV and include the corresponding chapters of rGyal tshab’s commentary. The catalogue records identify all four volumes, whose text was unavailable for comparison.}{\href{https://ci.nii.ac.jp/author/DA06663099}{Authors}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ci.nii.ac.jp/ncid/BB02195342}{Vol1}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ci.nii.ac.jp/ncid/BB05659869}{Vol2}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-1}{I.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-1}{IV.1}}
\Study{Kimura25}{Kazuki Kimura}{\emph{Prajñākaragupta’s View on Unitary Judgment (ekapratyavamarśa). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 161–162}. Prajñākaragupta Studies 5 (2025), 123–150. Japanese translation of III.161–162 on pp. 132–136. See p. 145, nn. 2–3, for the readings tān and tās at III.161 and atat- at III.162.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/5/0/5_123/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.5.0_123}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-161}{III.161}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-162}{III.162}}
\Study{Kobayashi21}{Hisayasu Kobayashi}{\emph{Prajñākaragupta’s Denial of the Reality of External Objects. A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 320–325}. Prajñākaragupta Studies 1 (2021), 211–249. Japanese translation of III.320–325 on pp. 217–234, with the variant at III.322 on p. 242, n. 32. Compare III.247–248 on p. 212, n. 3, and III.282 on p. 233, n. 79.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/1/0/1_211/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.1.0_211}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-320}{III.320}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-322}{III.322}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-325}{III.325}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-247}{III.247}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-248}{III.248}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-282}{III.282}}
\Study{Kobayashi22}{Hisayasu Kobayashi}{\emph{What Is to Be Perceived Directly? A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 326}. Prajñākaragupta Studies 2 (2022), 193–212. Japanese translation of III.326 on pp. 197–198, with the Sanskrit on p. 207. The introduction also discusses the opening half on p. 193.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/2/0/2_193/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.2.0_193}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-326}{III.326}}
\Study{Kobayashi23}{Hisayasu Kobayashi}{\emph{Prajñākaragupta on the Self-luminosity of a Cognition. A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 327–329}. Prajñākaragupta Studies 3 (2023), 149–171. Japanese translation of III.327–329 on pp. 153–158, with textual alternatives on pp. 165–166. On p. 155, n. 5, Kobayashi considers a possible allusion to III.530d.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/3/0/3_149/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.3.0_149}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-327}{III.327}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-328}{III.328}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-329}{III.329}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-530}{III.530}}
\Study{Kobayashi24}{Hisayasu Kobayashi}{\emph{Prajñākaragupta on the Latent Impression (vāsanā). Part One. A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 330ab}. Prajñākaragupta Studies 4 (2024), 85–100. The introduction gives a Japanese rendering of III.330ab on p. 85. See also Kobayashi’s 2025 treatment of the same half verse.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/4/0/4_85/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.4.0_85}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-330}{III.330}}
\Study{Kobayashi25}{Hisayasu Kobayashi}{\emph{Prajñākaragupta’s Denial of the Imperceptibility of the Cognized Object. A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 330ab}. Prajñākaragupta Studies 5 (2025), 151–176. Japanese translation of III.330ab on p. 154, with the Sanskrit on p. 169. Compare the earlier rendering in the introduction to his 2024 study.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/5/0/5_151/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.5.0_151}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-330}{III.330}}
\Study{Kobayashi26}{Hisayasu Kobayashi}{\emph{Prajñākaragupta on the Latent Impression (vāsanā). Part Two. A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 330ab}. Prajñākaragupta Studies 6 (2026), 133–152. This installment continues the Japanese translation of the commentary on III.330ab. For the verse itself see the studies of 2024 and 2025.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/6/0/6_133/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.6.0_133}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-330}{III.330}}
\Study{Kd24}{Eiko Kodama}{\emph{Prajñākaragupta’s Criticism of ‘Manifestation of Sound’ (I). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 195–197}. Prajñākaragupta Studies 4 (2024), 125–154. For IV.195–197 see pp. 134–150 and the continuation on IV.197 in part II.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/4/0/4_125/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.4.0_125}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-195}{IV.195}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-197}{IV.197}}
\Study{Kd25}{Eiko Kodama}{\emph{Prajñākaragupta’s Criticism of ‘Manifestation of Sound’ (II). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 197}. Prajñākaragupta Studies 5 (2025), 197–212. Returns to IV.197. On pp. 197–198, especially n. 4, Kodama discusses changes in her translation since part I.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/5/0/5_197/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.5.0_197}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-197}{IV.197}}
\Study{Kr12}{Helmut Krasser}{\emph{Bhāviveka, Dharmakīrti and Kumārila}. In François Voegeli, Vincent Eltschinger, Danielle Feller, Maria Piera Candotti, Bogdan Diaconescu and Malhar Kulkarni (eds.), Devadattīyam. Johannes Bronkhorst Felicitation Volume. Worlds of South and Inner Asia 5. Bern, Peter Lang, 2012, 535–594. For Dharmakīrti’s commentary on I.215 see p. 547 n. 29. John Dunne’s translation there is cited here through Franco, “Xuanzang’s Silence,” p. 121.}{\href{https://www.peterlang.com/document/1052398}{Book}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-215}{I.215}}
\bookmark[dest=studiesL,level=1]{L    Learn}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesL}{\fontsize{15}{17}\selectfont\color{Ochre}L}\par\nobreak
\Study{Gram}{Learn Sanskrit Online}{\emph{Vyākaraṇa-praveśaḥ. An Introduction to Traditional Sanskrit Grammar}. Edition of 4 June 2022. See the chapter on kṛtya, pp. 169–170, on forms that can express what one should do.}{\href{https://learnsanskrit.org/static/pdf/vyakarana.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.learnsanskrit.org/vyakarana/krt/krtya/}{Chapter}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-164}{IV.164}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g275}{kṛtya}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Lo18}{King Chung Lo}{\emph{The Establishment of Self-awareness. An Annotated Translation of Pramāṇavārttika 3.425–484}. Doctoral dissertation, Universität Leipzig, 2018. Pages 191–282 translate III.425–484 with selections from the commentaries. Lo translates further passages elsewhere, including III.133, III.140, III.149ab, III.249, III.257ab, III.287 and III.329.}{\href{https://ul.qucosa.de/api/qucosa\%3A21081/attachment/ATT-0/\#page=202}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://nbn-resolving.org/urn:nbn:de:bsz:15-qucosa2-210814}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ul.qucosa.de/id/qucosa\%3A21081}{Leipzig}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-425}{III.425}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-428}{III.428}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-133}{III.133}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-140}{III.140}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-149}{III.149}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-249}{III.249}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-287}{III.287}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-329}{III.329}}
\bookmark[dest=studiesM,level=1]{M    McCrea}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesM}{\fontsize{15}{17}\selectfont\color{Ochre}M}\par\nobreak
\Study{McC11}{Laurence McCrea}{\emph{Prajñākaragupta on the pramāṇas and their objects}. In Helmut Krasser and others, eds., Religion and Logic in Buddhist Philosophical Analysis, 319–328. Vienna, 2011. For p. 321 on III.57 see Franco (2012), p. 58 n. 28.}{\href{https://hdl.handle.net/11089/3385}{Report}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-57}{III.57}}
\Study{McN19}{Daniel McNamara}{\emph{Nihilists and Noble Ones. Ratnākaraśānti’s Engagement with Nāgārjuna, Mādhyamikas, and the Mahāyāna in the Madhyamakālaṃkāravṛtti}. Doctoral dissertation, Emory University, 2019. For pp. 79–80 on III.392–393 see Yiannopoulos, p. 356 n. 132.}{\href{https://philpapers.org/archive/YIATSO.pdf}{Report}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-392}{III.392}}
\Study{Miyo21}{Mai Miyo}{\emph{Prajñākaragupta’s View on the Tripartite Theory of Cognition. A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 363–366}. Prajñākaragupta Studies 1 (2021), 251–269. Japanese translation of III.363–365 on pp. 254–259. For III.366 Miyo supplies Ravigupta’s Tibetan explanation where Prajñākaragupta’s text has a gap, pp. 263–264, n. 48, and p. 266, n. 18.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/1/0/1_251/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.1.0_251}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-363}{III.363}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-364}{III.364}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-365}{III.365}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-366}{III.366}}
\Study{Miyo22}{Mai Miyo}{\emph{Prajñākaragupta’s View on the sākāravijñāna Theory (I). A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 367–370}. Prajñākaragupta Studies 2 (2022), 213–243. Japanese translation of III.367–370 on pp. 222–230. The notes on p. 236 discuss the wording of III.367 and III.369.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/2/0/2_213/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.2.0_213}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-367}{III.367}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-368}{III.368}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-369}{III.369}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-370}{III.370}}
\Study{Miyo24}{Mai Miyo}{\emph{Prajñākaragupta’s View on the sākāravijñāna Theory (II). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 371–377}. Prajñākaragupta Studies 4 (2024), 101–123. Japanese translation of III.371–377 on pp. 103–115. See pp. 108–112 and p. 119 for different ways of construing III.374–375.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/4/0/4_101/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.4.0_101}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-371}{III.371}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-372}{III.372}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-373}{III.373}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-374}{III.374}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-375}{III.375}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-376}{III.376}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-377}{III.377}}
\Study{Miyo26}{Mai Miyo}{\emph{Prajñākaragupta’s View on the sākāravijñāna Theory (III). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 378}. Prajñākaragupta Studies 6 (2026), 153–173. Japanese translation of III.378 on pp. 157–158, with textual variants on p. 168, nn. 2–3. Page 157, n. 1, also discusses Jayanta’s quotations of III.371a and III.374c.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/6/0/6_153/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.6.0_153}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-378}{III.378}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-371}{III.371}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-374}{III.374}}
\Study{MN64}{Satkari Mookerjee and Hojun Nagasaki}{\emph{The Pramāṇavārttikam of Dharmakīrti. An English Translation of the First Chapter with the Autocommentary and with Elaborate Comments (Kārikās I–LI)}. Nava Nālandā Mahāvihāra Research Publication 4. Nalanda, Patna, Nava Nālandā Mahāvihāra, 1964. The book covers I.1–51 with the author’s commentary. The sample includes the opening homage and comments through p. 4, part of the commentary on I.4 and the translation of I.5 on pp. 30–31.}{\href{https://www.exoticindiaart.com/book/details/pramanavarttikam-of-dharmakirti-english-translation-of-first-chapter-with-autocommentary-and-with-elaborate-comments-karikas-i-li-old-and-rare-book-nax660/}{Sample}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ci.nii.ac.jp/ncid/BA01188901}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/7/16/243/}{EAST}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{eno1}{O.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-1}{I.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-4}{I.4}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-5}{I.5}}
\Study{M08}{Shinya Moriyama}{\emph{Sense Data and Ākāra}. In Mihir K. Chakraborti, Benedikt Löwe, Madhabendra Nath Mitra and Sundar Sarukkai, eds., Logic, Navya-Nyāya \& Applications. Homage to Bimal Krishna Matilal, 205–216. Studies in Logic 15. London, College Publications, 2008. Read pp. 208–209 with nn. 9–12 for III.346–350. The introduction also paraphrases III.402.}{\href{https://soar-ir.repo.nii.ac.jp/record/1519/files/moriyama_sense_date_205-216.pdf\#page=4}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://soar-ir.repo.nii.ac.jp/records/1519}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-346}{III.346}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-347}{III.347}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-348}{III.348}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-349}{III.349}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-350}{III.350}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-402}{III.402}}
\Study{Mo10}{Shinya Moriyama}{\emph{On Self-Awareness in the Sautrāntika Epistemology}. Journal of Indian Philosophy 38.3 (2010), 261–277. For III.427 see p. 274 n. 44. On pp. 267–274 Moriyama translates III.448–450 and III.453b–459.}{\href{https://doi.org/10.1007/s10781-010-9092-x}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://dlbs.liberal.ntu.edu.tw/FULLTEXT/JR-NX012/nx012376923.pdf\#page=7}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-448}{III.448}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-427}{III.427}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-453}{III.453}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-458}{III.458}}
\Study{Mo13a}{Shinya Moriyama}{\emph{Ratnākaraśānti’s Criticism of the Madhyamaka Refutation of Causality}. China Tibetology 1 (2013), 53–66. For p. 59 on III.392–393 see Yiannopoulos, p. 356 n. 132.}{\href{https://philpapers.org/archive/YIATSO.pdf}{Report}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-392}{III.392}}
\Study{Mo14}{Shinya Moriyama}{\emph{A Comparison between the Indian and Chinese Interpretations of the Antinomic Reason (Viruddhāvyabhicārin)}. In Chen-kuo Lin and Michael Radich (eds.), A Distant Mirror. Articulating Indic Ideas in Sixth and Seventh Century Chinese Buddhism. Hamburg Buddhist Studies 3. Hamburg, Hamburg University Press, 2014, 121–150. The study of opposed reasons points to IV.65 on p. 127 n. 8. The comparison at IV.117 concerns a related argument in the Nyāyabindu.}{\href{https://www.buddhismuskunde.uni-hamburg.de/pdf/4-publikationen/hamburg-buddhist-studies/hamburgup-hbs03-moriyama-linradich-mirror.pdf}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-65}{IV.65}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-117}{IV.117}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g111}{viruddhāvyabhicārin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g203}{vyañjaka}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Mo14b}{Shinya Moriyama}{\emph{Omniscience and Religious Authority. A Study on Prajñākaragupta’s Pramāṇavārttikālaṅkārabhāṣya ad Pramāṇavārttika II 8–10 and 29–33}. Leipziger Studien zu Kultur und Geschichte Süd- und Zentralasiens 4. Zürich and Berlin, LIT Verlag, 2014. Part II edits and translates Prajñākaragupta’s commentary on II.8–10 and II.29–33. For its scope see Ernst Steinkellner’s review, pp. 213–214.}{\href{https://lit-verlag.de/isbn/978-3-643-90477-5/}{Publisher}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.oeaw.ac.at/fileadmin/Institute/IKGA/PDF/digitales/2017_Rezension_Steinkellner_Omniscience_and_Religious_Authority_Shinya_Moriyama.pdf}{Review}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-8}{II.8}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-29}{II.29}}
\Study{Mo}{Shinya Moriyama}{\emph{Prajñākaragupta’s Criticism of the Proof of God’s Existence (I). A Critical Edition and an Annotated Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika II 11–16}. Prajñākaragupta Studies 1 (2021), 75–108. For two readings of II.9d and the argument at II.10 see pp. 76–77. The English translation of II.11–16 with Prajñākaragupta’s commentary occupies pp. 84–98, followed by the Sanskrit on pp. 99–106. For earlier translations see nn. 5, 10, 19, 33, 65 and 68, including references to Helmut Krasser (1999, pp. 217–218, and 2002, pp. 23–29), listed on p. 108.}{\href{https://soar-ir.repo.nii.ac.jp/record/2000512/files/prajnakaraguptastudies_75.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.1.0_75}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-9}{II.9}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-10}{II.10}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-11}{II.11}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-15}{II.15}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-16}{II.16}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g27}{adarśana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g264}{adhiṣṭhātṛ}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g108}{anaikāntika}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g261}{ghaṭa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g265}{kāryasama}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g76}{pakṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g263}{saṃniveśa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g110}{viruddha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g45}{vivakṣā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g190}{īśvara}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Mo22}{Shinya Moriyama}{\emph{Prajñākaragupta’s Criticism of the Proof of God’s Existence (II). A Critical Edition and an Annotated Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika II 17–28}. Prajñākaragupta Studies 2 (2022), 139–177. The translation on pp. 146–166 covers II.17–28 with Prajñākaragupta’s commentary, which also quotes II.9d and II.16a. The Sanskrit text follows on pp. 167–175.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/2/0/2_139/_pdf/-char/en\#page=8}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.2.0_139}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-17}{II.17}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-9}{II.9}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-16}{II.16}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-20}{II.20}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-22}{II.22}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-26}{II.26}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-27}{II.27}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-28}{II.28}}
\Study{Mo24}{Shinya Moriyama}{\emph{Prajñākaragupta on the Buddha as Sugata and Tāyin. A Critical Edition and Annotated Translation of Pramāṇavārttikālaṅkāra ad Pramāṇavārttika II 139–146a₁}. Prajñākaragupta Studies 4 (2024), 55–84. The translation on pp. 64–76 runs from our II.139cd to tataḥ pramāṇam in II.146c. At p. 73 n. 40 Moriyama follows Pecchia for his II.143, our II.143cd–144ab.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/4/0/4_55/_pdf/-char/en\#page=10}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.4.0_55}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-139}{II.139}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-143}{II.143}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-144}{II.144}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-146}{II.146}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-196}{II.196}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-255}{II.255}}
\bookmark[dest=studiesN,level=1]{N    Nagatomi}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesN}{\fontsize{15}{17}\selectfont\color{Ochre}N}\par\nobreak
\Study{N57}{Masatoshi Nagatomi}{\emph{A Study of Dharmakīrti’s Pramāṇavārttika. An English Translation and Annotation of the Pramāṇavārttika, Book I (Pramāṇasiddhi)}. Doctoral dissertation, Harvard University, 1957. The Pramāṇasiddhi, called Book I here, is chapter II in this edition. The catalogue gives the scope of the translation.}{\href{https://east.ikga.oeaw.ac.at/data/7/16/228/}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ealc.fas.harvard.edu/masatoshi-nagatomi}{Harvard}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}}
\Study{No60}{Kenneth Roy Norman}{\emph{Middle Indo-Aryan Studies (I)}. Journal of the Oriental Institute, Baroda 9 (1960), 268–273. For the sandalwood tree scenting the axe at II.252 compare pp. 270–271. Eltschinger and Ratié discuss the image on pp. 270–271 n. 332, with a reference to Vetter (1990), p. 146 n. 1.}{\href{https://hasp.ub.uni-heidelberg.de/journals/jpts/article/download/27939/27336\#page=2}{Bibliography}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-252}{II.252}}
\bookmark[dest=studiesO,level=1]{O    Okada}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesO}{\fontsize{15}{17}\selectfont\color{Ochre}O}\par\nobreak
\Study{Ok}{Kensho Okada}{\emph{Communication between a Speaker and a Listener as the Seeing of a Double Moon — In Light of the Apoha Theory of Śāntarakṣita and Kamalaśīla}. In Birgit Kellner, Patrick McAllister, Horst Lasic and Sara McClintock (eds.), Reverberations of Dharmakīrti’s Philosophy. Vienna, Austrian Academy of Sciences Press, 2020, 331–342. On p. 331 the distinction between two forms of negation leads to three kinds of exclusion.}{\href{https://www.austriaca.at/0xc1aa5572\%200x003c19ed.pdf}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-225}{IV.225}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-262}{IV.262}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g277}{nañartha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g121}{paryudāsa}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{On85}{Motoi Ono}{\emph{Dharmakīrti’s interpretation of the nine types of reason. Pramāṇavārttika IV.195–204 [in Japanese]}. Hikaku shisō no michi 4 (1985), 81–85. Iwata (2002, p. 228 n. 7) cites a translation of IV.195 on p. 82. The article itself was unavailable for comparison.}{\href{https://forest-of-scholars.sec.tsukuba.ac.jp/unit-members?kid=00272120\&pagenum=2}{Author}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-195}{IV.195}}
\Study{On86}{Motoi Ono}{\emph{On the Definition of pakṣa as Amended by Dharmakīrti}. Journal of Indian and Buddhist Studies 34.2 (1986), 850–847. Ono translates IV.28cd–29ab into Japanese on p. 849. See also the interpretation on p. 848 and the textual note on p. 847 n. 8.}{\href{https://www.jstage.jst.go.jp/article/ibk1952/34/2/34_2_850/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.34.850}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-28}{IV.28}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-29}{IV.29}}
\Study{On88}{Motoi Ono}{\emph{A Criticism by Dharmakīrti of the Definition of pratijñā among the Naiyāyikas}. Journal of Indian and Buddhist Studies 36.2 (1988), 896–893. Ono discusses IV.164–172 on pp. 894–893, rendering IV.164ab and the argument of IV.167 in Japanese. He gives the gist of IV.169.}{\href{https://www.jstage.jst.go.jp/article/ibk1952/36/2/36_2_896/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.36.896}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-164}{IV.164}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-167}{IV.167}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-169}{IV.169}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-170}{IV.170}}
\Study{Ono}{Motoi Ono}{\emph{Dharmakīrti on asādhāraṇānaikāntika}. In Shōryū Katsura (ed.), Dharmakīrti’s Thought and Its Impact on Indian and Tibetan Philosophy. Proceedings of the Third International Dharmakīrti Conference, Hiroshima, November 4–6, 1997. Vienna, Austrian Academy of Sciences Press, 1999, 301–315. Ono translates IV.195, 205–210, 218–221 and 258–259 into English. He also discusses IV.212, 246 and 274.}{\href{https://tsukuba.repo.nii.ac.jp/record/54445/files/Ono\%201999.pdf}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-195}{IV.195}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-205}{IV.205}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-212}{IV.212}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-218}{IV.218}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-246}{IV.246}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-258}{IV.258}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-274}{IV.274}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g271}{asādhya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g115}{dṛśya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g102}{nāntarīyaka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g274}{vyatirekin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g273}{śrāvaṇatva}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Ota81}{Shinkai Ōta}{\emph{Dharmakīrti’s Criticism of Sāṃkhya Theory of Universal. A Translation of Pramāṇavārttika I and Svavṛtti-Verses 163–180}. Kyūshū Ryūkoku Tankidaigaku Kiyō 27 (1981), 1–21. The title identifies I.163–180 with the author’s commentary. Only the record was available.}{\href{https://east.ikga.oeaw.ac.at/data/7/17/253/}{EAST}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-163}{I.163}}
\bookmark[dest=studiesP,level=1]{P    Pecchia}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesP}{\fontsize{15}{17}\selectfont\color{Ochre}P}\par\nobreak
\Study{Pe}{Cristina Pecchia}{\emph{Is the Buddha Like “a Man in the Street”? Dharmakīrti’s Answer}. Wiener Zeitschrift für die Kunde Südasiens 51 (2007–2008), 163–192. Published online in 2009. Translations include I.12, II.30–32, II.124, parts of II.137–146 and II.194–199, and III.92–94. The readings here at II.197 and III.94 draw on pp. 174–175, especially nn. 26 and 36–37. Cited as Pecchia (2009).}{\href{https://austriaca.at/0xc1aa5572_0x001e1d25.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/wzksLIs163}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-12}{I.12}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-30}{II.30}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-124}{II.124}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-137}{II.137}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-142}{II.142}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-194}{II.194}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-197}{II.197}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-94}{III.94}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g162}{karuṇā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g257}{khaḍga}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g259}{mahāmuni}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g163}{parārtha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g160}{sugata}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g247}{upāya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g129}{yogyatā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g109}{śeṣavat}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Pec15}{Cristina Pecchia}{\emph{Dharmakīrti on the Cessation of Suffering. A Critical Edition with Translation and Comments of Manorathanandin’s Vṛtti and Vibhūticandra’s Glosses on Pramāṇavārttika II.190–216}. With the assistance of Philip Pierce. Brill’s Indological Library 47. Leiden and Boston, Brill, 2015. The book treats II.190–216 with the commentaries. For the readings at II.205 and II.207 see John Taber’s discussion, pp. 86–87 nn. 28 and 31.}{\href{https://doi.org/10.1163/9789004298262}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ci.nii.ac.jp/ncid/BB19864210}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://univie.academia.edu/CristinaPecchia/Books}{Author}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-190}{II.190}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-205}{II.205}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-207}{II.207}}
\Study{SepE}{Stephen Phillips and Anand Vaidya}{\emph{Epistemology in Classical Indian Philosophy}. Stanford Encyclopedia of Philosophy. Revision of 13 March 2024. Section 6 discusses testimony and the standing of the speaker.}{\href{https://plato.stanford.edu/entries/epistemology-india/}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-216}{I.216}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-93}{IV.93}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g196}{āpta}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{IndikeAux}{Pramāṇa, Indike}{\emph{Pramāṇavārttika. English machine translations of the Tibetan verses and the Sanskrit commentaries}. Pramāṇa digital library, 2026. English AI translations by Gemini 3.8 Flash. Alongside its translation from Sanskrit, the library lists versions from Tibetan and from the commentaries of Dharmakīrti, Manorathanandin and Prajñākaragupta. The machine translations are unrevised.}{\href{https://indike.org/pramana/in.bauddha.sanskrit.darsana.pramana.dharmakirti.pramanavarttika}{Library}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://indike.org/pramana/in.bauddha.sanskrit.darsana.pramana.dharmakirti.pramanavarttika\%2Abo}{Tibetan}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://indike.org/pramana/in.bauddha.sanskrit.darsana.pramana.dharmakirti.pramanavarttika\%21svavrtti}{Commentary}}
\Study{IndikeMain}{Pramāṇa, Indike}{\emph{Pramāṇavārttika. Sanskrit text and machine translation into English}. Pramāṇa digital library, 2026. English AI translation by Google Gemini 3.8 Flash, 8 November 2026. For the opening verses see 1.1–2. Our I.1, II.1, III.1 and IV.1 correspond to 3.1, 1.3, 2.1 and 4.1. The translation record names Sāṅkṛtyāyana as its source. We compared the Sanskrit and English under matching record numbers in the copies of 31 December 2026.}{\href{https://indike.org/pramana/in.bauddha.sanskrit.darsana.pramana.dharmakirti.pramanavarttika~en-mt}{English}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://indike.org/pramana/in.bauddha.sanskrit.darsana.pramana.dharmakirti.pramanavarttika}{Sanskrit}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{eno1}{O.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-1}{I.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-1}{II.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-1}{IV.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-204}{IV.204}}
\Study{Pr17}{Catherine Prueitt}{\emph{Shifting Concepts. The Realignment of Dharmakīrti on Concepts and the Error of Subject/Object Duality in Pratyabhijñā Śaiva Thought}. Journal of Indian Philosophy 45.1 (2017), 21–47. Published online 2 April 2016. Parts I and II with nn. 3–41 include translations at I.58, II.208cd, III.208–215 and several passages on error in III.353–362. Dunne (2020), p. 573, also quotes her translation of III.354–355ab.}{\href{https://www.academia.edu/24070809/Shifting_Concepts_The_Realignment_of_Dharmak\%C4\%ABrti_on_Concepts_and_the_Error_of_Subject_Object_Duality_in_Pratyabhij\%C3\%B1\%C4\%81_\%C5\%9Aaiva_Thought}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1007/s10781-016-9297-8}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-58}{I.58}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-208}{II.208}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-208}{III.208}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-330}{III.330}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-333}{III.333}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-353}{III.353}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-354}{III.354}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-360}{III.360}}
\bookmark[dest=studiesR,level=1]{R    Ratie}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesR}{\fontsize{15}{17}\selectfont\color{Ochre}R}\par\nobreak
\Study{Rat14}{Isabelle Ratié}{\emph{On the Distinction Between Epistemic and Metaphysical Buddhist Idealisms. A Śaiva Perspective}. Journal of Indian Philosophy 42 (2014), 353–375. Published online 5 September 2013. On III.334–336 and Manorathanandin, Prueitt, n. 5, refers to p. 358 n. 19 of this article.}{\href{https://doi.org/10.1007/s10781-013-9191-6}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.academia.edu/12663174/On_the_distinction_between_epistemic_and_metaphysical_Buddhist_idealisms_a_Saiva_perspective}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-334}{III.334}}
\bookmark[dest=studiesS,level=1]{S    Sakai}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesS}{\fontsize{15}{17}\selectfont\color{Ochre}S}\par\nobreak
\Study{Sa}{Masamichi Sakai}{\emph{Dharmakīrti’s Interpretation of the Causelessness of Destruction}. Wiener Zeitschrift für die Kunde Südasiens 54 (2011–2012), 187–202. Sakai translates I.35 and I.274 and gives shorter extracts from I.193 and I.269. For the prose on I.195 see pp. 188–189 and 196–198.}{\href{https://austriaca.at/0xc1aa5572_0x002d8fd8.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/wzks2011-2012s187}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-35}{I.35}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-193}{I.193}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-195}{I.195}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-269}{I.269}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-274}{I.274}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g60}{abhāva}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g239}{arthāntara}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g136}{naśvara}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{S21}{Masamichi Sakai}{\emph{Prajñākaragupta’s Proof of Causeless Cessation. A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 280–282}. Prajñākaragupta Studies 1 (2021), 293–323. For IV.280–282 see the argument against the need for a cause of cessation, pp. 298–300 and 315.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/1/0/1_293/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.1.0_293}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-280}{IV.280}}
\Study{S22}{Masamichi Sakai}{\emph{Prajñākaragupta’s Proof of Momentariness. A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 283–285}. Prajñākaragupta Studies 2 (2022), 265–294. For IV.283–285 compare pp. 272–275 and the alternative readings on pp. 286 and 288.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/2/0/2_265/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.2.0_265}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-283}{IV.283}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-285}{IV.285}}
\Study{Set}{Satya Sunder Sethi}{\emph{Vaiśeṣika Philosophy}. Indira Gandhi National Open University, 2024, unit 6. Compare §6.2 on the relation between cloth and its threads and on fluidity as a quality.}{\href{https://www.egyankosh.ac.in/bitstream/123456789/109582/1/Unit-6.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.egyankosh.ac.in/handle/123456789/109582}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-154}{IV.154}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-253}{IV.253}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g282}{dravatā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g278}{samavāyi kāraṇam}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{St71}{Ernst Steinkellner}{\emph{Wirklichkeit und Begriff bei Dharmakīrti}. Wiener Zeitschrift für die Kunde Südasiens 15 (1971), 179–211. On I.185 and I.205 see Franco (2012), pp. 58–60 nn. 24, 30 and 33. He refers to Steinkellner’s translation of I.205 on p. 189 n. 43 and discusses his readings on pp. 195–197.}{\href{https://www.oeaw.ac.at/fileadmin/mitglieder/publikationen/Publ_Ernst_Steinkellner.pdf\#page=5}{Bibliography}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-185}{I.185}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-205}{I.205}}
\Study{St97Iw}{Ernst Steinkellner}{\emph{Kumārila, Īśvarasena, and Dharmakīrti in Dialogue. A New Interpretation of Pramāṇavārttika I 33}. In Petra Kieffer-Pülz and Jens-Uwe Hartmann, eds., Bauddhavidyāsudhākaraḥ. Studies in Honour of Heinz Bechert on the Occasion of His 65th Birthday, 625–646. Indica et Tibetica 30. Swisttal-Odendorf, 1997. The passage invoked by Iwata (2002), pp. 244 n. 42 and 257, concerns our I.31. We cite the interpretation through Iwata.}{\href{https://www.austriaca.at/0xc1aa5576_0x000291ab.pdf}{Report}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-31}{I.31}}
\Study{St09}{Ernst Steinkellner}{\emph{Further Remarks on the Compound avinābhāvaniyama in the Early Dharmakīrti}. Wiener Zeitschrift für die Kunde Südasiens 51 (2007–2008), 193–205. Published online in 2009. See p. 195 for the translation of I.1 and pp. 196–201 for the interpretation of the compound, with comparisons to I.2 and to the prose after I.10. See p. 197 n. 16 for I.31–32.}{\href{https://austriaca.at/0xc1aa5572_0x001e1d26.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/wzksLIs193}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-1}{I.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-2}{I.2}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-10}{I.10}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-31}{I.31}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g101}{avinābhāva}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g235}{lakṣaṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g122}{nipāta}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g104}{niyama}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g94}{pakṣadharma}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g233}{saṃkhyā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g106}{tadutpatti}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{St07}{Ernst Steinkellner (ed.)}{\emph{Dharmakīrti’s Pramāṇaviniścaya. Chapters 1 and 2}. Sanskrit Texts from the Tibetan Autonomous Region 2. Beijing and Vienna, China Tibetology Publishing House and Austrian Academy of Sciences Press, 2007. Cited through Kellner (2010), pp. 188, 194 and 197, and Kobayashi (2023), pp. 153 n. 2 and 165 n. 3.}{\href{https://austriaca.at/0xc1aa5572_0x002452ab.pdf}{Report}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-306}{III.306}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-312}{III.312}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-327}{III.327}}
\Study{Ste17}{Ernst Steinkellner}{\emph{Review of Shinya Moriyama, Omniscience and Religious Authority}. South Asia. Journal of South Asian Studies 40.1 (2017), 213–215. On pp. 213–214 the review identifies the two passages of the commentary translated by Moriyama, on II.8–10 and II.29–33.}{\href{https://www.oeaw.ac.at/fileadmin/Institute/IKGA/PDF/digitales/2017_Rezension_Steinkellner_Omniscience_and_Religious_Authority_Shinya_Moriyama.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1080/00856401.2017.1279730}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-8}{II.8}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-29}{II.29}}
\Study{St22}{Ernst Steinkellner (ed.)}{\emph{Dharmakīrti’s Sambandhaparīkṣā and Devendrabuddhi’s Sambandhaparīkṣāvṛtti}. Sanskrit Texts from the Tibetan Autonomous Region 23. Beijing and Vienna, China Tibetology Publishing House and Austrian Academy of Sciences Press, 2022. The introduction translates passages of Dharmakīrti’s prose commentary on I.28, I.227 and I.231. See pp. xx–xxi n. 34 and p. xviii n. 29.}{\href{https://austriaca.at/0xc1aa5576_0x003d64e1.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/978oeaw88407}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-28}{I.28}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-227}{I.227}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-231}{I.231}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g225}{anavasthā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g130}{upakāra}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\bookmark[dest=studiesT,level=1]{T    Taber}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesT}{\fontsize{15}{17}\selectfont\color{Ochre}T}\par\nobreak
\Study{T10}{John Taber}{\emph{Kumārila’s Buddhist}. Journal of Indian Philosophy 38 (2010), 279–296. On p. 291 n. 42 Taber credits the translation of III.333–335 to his Vienna seminar, especially Birgit Kellner, with contributions by Shinya Moriyama, Yasutaka Muroya and Cristina Pecchia. His verse 390 on p. 292 n. 46 is III.389 here.}{\href{https://dlbs.liberal.ntu.edu.tw/FULLTEXT/JR-NX012/nx012376924.pdf\#page=13}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1007/s10781-010-9093-9}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-333}{III.333}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-334}{III.334}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-335}{III.335}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-389}{III.389}}
\Study{Ta}{John Taber}{\emph{Dharmakīrti, svataḥ prāmāṇyam, and Awakening}. Wiener Zeitschrift für die Kunde Südasiens 56–57 (2015–2018), 77–98. Translations include I.222, I.284, I.287–289ab and parts of II.4–5. On pp. 85–87 Taber’s II.205–208 corresponds to II.205cd–209ab here, with his debts to Eltschinger and Pecchia given on p. 86 n. 28.}{\href{https://austriaca.at/0xc1aa5572_0x003aa06d.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.1553/wzks2015-2018s77}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-222}{I.222}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-284}{I.284}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-287}{I.287}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-4}{II.4}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-5}{II.5}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-205}{II.205}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-207}{II.207}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g8}{vyavahāra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g159}{śāstṛ}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{TaberPe}{John Taber}{\emph{Did the Buddha Have Desires?}. Listed as forthcoming by Pecchia, “Is the Buddha Like ‘a Man in the Street’?”, p. 192. For his reading of I.12 we rely on her account, p. 166 n. 6.}{\href{https://austriaca.at/0xc1aa5572_0x001e1d25.pdf}{Report}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-12}{I.12}}
\Study{Ti84}{Tom J. F. Tillemans}{\emph{Sur le parārthānumāna en logique bouddhique}. Asiatische Studien / Études Asiatiques 38.2 (1984), 73–99. A French study of inference for others, the subject of chapter IV. Only the bibliographic record was available.}{\href{https://doi.org/10.5169/seals-146700}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-1}{IV.1}}
\Study{Ti86}{Tom J. F. Tillemans}{\emph{Pramāṇavārttika IV (1)}. Wiener Zeitschrift für die Kunde Südasiens 30 (1986), 143–162. The first instalment of Tillemans’s edition and translation of chapter IV. The article is known here through catalogue records.}{\href{https://east.ikga.oeaw.ac.at/data/7/16/214/}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://dlbs.liberal.ntu.edu.tw/en/search/search_detail.jsp?seq=275085}{Library}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-1}{IV.1}}
\Study{Ti87}{Tom J. F. Tillemans}{\emph{Pramāṇavārttika IV (2)}. Wiener Zeitschrift für die Kunde Südasiens 31 (1987), 141–161. In his 1994 article, p. 297, Tillemans refers to his translation here of IV.27 and Manorathanandin’s commentary. The reference is indirect.}{\href{https://dlbs.liberal.ntu.edu.tw/en/search/search_detail.jsp?seq=275086}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-27}{IV.27}}
\Study{Ti91}{Tom J. F. Tillemans}{\emph{More on Parārthānumāna. Theses and Syllogisms}. Asiatische Studien / Études Asiatiques 45.1 (1991), 133–148. A related study of the place of the thesis in inference for others. Only the bibliographic record was available.}{\href{https://doi.org/10.5169/seals-146915}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-1}{IV.1}}
\Study{Ti94}{Tom J. F. Tillemans}{\emph{Pre-Dharmakīrti Commentators on Dignāga’s Definition of a Thesis (pakṣalakṣaṇa)}. In Tadeusz Skorupski and Ulrich Pagel (eds.), The Buddhist Forum III (1991–1993). London, School of Oriental and African Studies, University of London, 1994, 295–305. For English translations of IV.28–29, 48, 69 and 76–77 see p. 299 n. 12, p. 303 n. 17, p. 301 with nn. 14–15 and p. 304 n. 19 respectively.}{\href{https://www.shin-ibs.edu/documents/bForum/v3/15Tillemans.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.shin-ibs.edu/research/archived-publications-and-research-projects/the-buddhist-forum/the-buddhist-forum-volume-iii/}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-28}{IV.28}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-48}{IV.48}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-69}{IV.69}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-72}{IV.72}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-76}{IV.76}}
\Study{Ti92}{Tom J. F. Tillemans}{\emph{Pramāṇavārttika IV (3)}. Asiatische Studien / Études Asiatiques 46.1 (1992), 437–467. For IV.28–29 Tillemans refers readers to this instalment in his 1994 article, p. 299 n. 12. The reference is indirect.}{\href{https://doi.org/10.5169/seals-146967}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://dlbs.liberal.ntu.edu.tw/en/search/search_detail.jsp?seq=332677}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-28}{IV.28}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-29}{IV.29}}
\Study{Ti93}{Tom J. F. Tillemans}{\emph{Pramāṇavārttika IV (4)}. Wiener Zeitschrift für die Kunde Südasiens 37 (1993), 135–164. Tillemans’s 1994 article, p. 303 n. 17, refers to his translations of IV.48 and 50 in this instalment. The reference is indirect.}{\href{https://luczanits.net/pdf/Luczanits\%201993\%20Twelve\%20Deeds.pdf\#page=11}{Contents}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-48}{IV.48}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-50}{IV.50}}
\Study{Ti95}{Tom J. F. Tillemans}{\emph{Pramāṇavārttika IV (5)}. Wiener Zeitschrift für die Kunde Südasiens 39 (1995), 103–150. The fifth instalment of the study of chapter IV. Only the bibliographic record was available.}{\href{https://east.ikga.oeaw.ac.at/data/7/16/1710/}{Record}}
\Study{Ti98}{Tom J. F. Tillemans}{\emph{A Note on Pramāṇavārttika, Pramāṇasamuccaya and Nyāyamukha. What is the svadharmin in Buddhist logic?}. Journal of the International Association of Buddhist Studies 21.1 (1998), 111–124. For English translations of IV.140–142 see p. 113 n. 4 and p. 119. The discussion of IV.143–146 follows on pp. 120–122. He translates I.205–206 on pp. 117–118, nn. 13–14.}{\href{https://journals.ub.uni-heidelberg.de/index.php/jiabs/article/download/8872/2779/8680}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.2143/JIABS.21.1.3285927}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-140}{IV.140}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-141}{IV.141}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-143}{IV.143}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-205}{I.205}}
\Study{Ti00}{Tom J. F. Tillemans}{\emph{Dharmakīrti’s Pramāṇavārttika. An Annotated Translation of the Fourth Chapter (Parārthānumāna)}. Vol. 1, kārikās 1–148. Vienna, Austrian Academy of Sciences Press, 2000. This English translation covers IV.1–148. The comparisons here are indirect, through Eltschinger and Ratié at IV.29cd, 32 and 33 and through Watanabe at IV.93–94.}{\href{https://doi.org/10.1553/3-7001-2885-1}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/7/16/703/}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-1}{IV.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-29}{IV.29}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-32}{IV.32}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-33}{IV.33}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-93}{IV.93}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-94}{IV.94}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-148}{IV.148}}
\Study{TT26}{Tom Tillemans}{\emph{Dharmakīrti}. Stanford Encyclopedia of Philosophy. First published 19 August 2011, revised 7 April 2026. See §§1.1 and 2.2 with nn. 7 and 35 for I.152 and I.62, numbered I.61 there. Notes 24 and 38 concern passages of the commentary, and n. 41 gives III.53 with Devendrabuddhi.}{\href{https://plato.stanford.edu/entries/dharmakiirti/}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://plato.stanford.edu/entries/dharmakiirti/notes.html}{Notes}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-62}{I.62}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-152}{I.152}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-1}{I.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-34}{I.34}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-125}{I.125}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-53}{III.53}}
\Study{Tosaki01}{Hiromasa Tosaki}{\emph{Dharmakīrti’s Pramāṇavārttika, the Chapter of Pratyakṣa. An Annotated Translation (1)}. Tetsugaku nenpō 24 (1962), 137–172. Annotated Japanese translation of III.1–24, consulted through the indexed text. See also p. 144 on III.53d and 54cd, p. 164 on III.29 and p. 165 on III.224.}{\href{https://doi.org/10.15017/2543238}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://cir.nii.ac.jp/crid/1390572174803637888}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-24}{III.24}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-29}{III.29}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-53}{III.53}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-54}{III.54}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-224}{III.224}}
\Study{TosakiS1}{Hiromasa Tosaki}{\emph{Dignāga, Dharmakīrti and Sautrāntika, with Reference to the Theory of Identity of Pramāṇa and Pramāṇaphala}. Journal of Indian and Buddhist Studies 11.1 (1963), 187–190. Japanese study with translations of III.301–309 on pp. 188–189. On the antecedent of sā in III.307 see p. 190, n. 9.}{\href{https://www.jstage.jst.go.jp/article/ibk1952/11/1/11_1_187/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.11.187}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-301}{III.301}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-307}{III.307}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-309}{III.309}}
\Study{Tosaki02}{Hiromasa Tosaki}{\emph{Dharmakīrti’s Pramāṇavārttika, the Chapter of Pratyakṣa. An Annotated Translation (2)}. Tetsugaku nenpō 25 (1964), 73–105. Annotated Japanese translation of III.25–50, consulted through the indexed text. Also III.51ab on p. 90, III.224 on p. 100 and extracts from I.134abc and I.269ab on pp. 82 and 98.}{\href{https://doi.org/10.15017/2328760}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://cir.nii.ac.jp/crid/1390290699826906112}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-25}{III.25}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-29}{III.29}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-50}{III.50}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-51}{III.51}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-224}{III.224}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-134}{I.134}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-269}{I.269}}
\Study{TosakiS2}{Hiromasa Tosaki}{\emph{Pramāṇavārttika and Sautrāntika, with Reference to manovijñāna}. Journal of Indian and Buddhist Studies 12.1 (1964), 186–189. Japanese study with translations of III.239–248. See p. 188 on the two causal sequences in III.245–246 and p. 189, n. 10, on quotations of III.247.}{\href{https://www.jstage.jst.go.jp/article/ibk1952/12/1/12_1_186/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.12.186}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-239}{III.239}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-245}{III.245}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-247}{III.247}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-248}{III.248}}
\Study{Tosaki04}{Hiromasa Tosaki}{\emph{Dharmakīrti’s Pramāṇavārttika, the Chapter of Pratyakṣa. An Annotated Translation (4)}. Mikkyō bunka (Journal of Esoteric Buddhism) 71–72 (1965), L149–L139. Japanese translation of III.64–75, with III.53d and 54cd on p. 148. Compare the prose on I.1 on p. 143, n. 16, and I.4 with extracts from the commentary on pp. 142–141.}{\href{https://www.jstage.jst.go.jp/article/jeb1947/1965/71-72/1965_71-72_L149/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.11168/jeb1947.1965.L149}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-64}{III.64}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-75}{III.75}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-53}{III.53}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-54}{III.54}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-1}{I.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-4}{I.4}}
\Study{TosakiS3}{Hiromasa Tosaki}{\emph{Pramāṇavārttika and Sautrāntika, with Reference to the Object of Perception}. Journal of Indian and Buddhist Studies 13.2 (1965), 630–633. Japanese translations and discussion of III.194–196, 212–213, 218ab, 219 and 223–224. See pp. 631–632 on causes acting together and on those who have seen the truth.}{\href{https://www.jstage.jst.go.jp/article/ibk1952/13/2/13_2_630/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.13.630}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-194}{III.194}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-212}{III.212}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-218}{III.218}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-219}{III.219}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-223}{III.223}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-224}{III.224}}
\Study{TosakiS4}{Hiromasa Tosaki}{\emph{Pramāṇavārttika and Sautrāntika (4)}. Journal of Indian and Buddhist Studies 15.2 (1967), 739–741. Japanese translations and paraphrases of III.177–183. Page 740 quotes the opening of III.484, numbered 485 by Tosaki.}{\href{https://www.jstage.jst.go.jp/article/ibk1952/15/2/15_2_739/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.15.739}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-177}{III.177}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-181}{III.181}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-183}{III.183}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-484}{III.484}}
\Study{TosakiS5}{Hiromasa Tosaki}{\emph{The Pramāṇavārttika and the Sautrāntika School, with Reference to svasaṃvedana as pramāṇaphala (5)}. Journal of Indian and Buddhist Studies 17.1 (1968), 70–73. Japanese study of self-awareness as the result, with III.341abc and III.345–352 (his 346–353). Page 73, n. 5, discusses the absence of commentary on III.P1 (his 342).}{\href{https://www.jstage.jst.go.jp/article/ibk1952/17/1/17_1_70/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.17.70}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-341}{III.341}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-P1}{III.P1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-345}{III.345}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-347}{III.347}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-350}{III.350}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-352}{III.352}}
\Study{TosakiBook}{Hiromasa Tosaki}{\emph{Bukkyō ninshikiron no kenkyū. Hosshō cho “Pramāṇavārttika” no genryōron}. Tokyo, Daitō Shuppansha. Vol. I, January 1979. Vol. II, February 1985. This Japanese translation of chapter III, with vol. I ending at III.319, was consulted through later citations. See especially vol. I, pp. 58–61 on III.1–3 and p. 378 on III.282, and vol. II, pp. 14–15 on III.330, p. 20 on III.336 and p. 22 on III.338.}{\href{https://ci.nii.ac.jp/ncid/BN01316399?l=en}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://www.daitopb.co.jp/3969.html}{Publisher}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://ndlsearch.ndl.go.jp/books/R100000002-I000001809821}{Vol2}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-194}{III.194}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-239}{III.239}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-282}{III.282}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-330}{III.330}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-336}{III.336}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-338}{III.338}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-431}{III.431}}
\Study{Tosaki18}{Hiromasa Tosaki}{\emph{Dharmakīrti’s Pramāṇavārttika, the Chapter of Pratyakṣa. An Annotated Translation (18)}. Tetsugaku nenpō 40 (1981), 83–109. Annotated Japanese translation of III.367–397, numbered 368–398 by Tosaki, pp. 85–109. Consulted through the indexed text.}{\href{https://doi.org/10.15017/2328612}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://cir.nii.ac.jp/crid/1390853649780291456}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-367}{III.367}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-378}{III.378}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-397}{III.397}}
\Study{Tosaki19}{Hiromasa Tosaki}{\emph{Dharmakīrti’s Pramāṇavārttika, the Chapter of Pratyakṣa. An Annotated Translation (19)}. Tetsugaku nenpō 41 (1982), 1–24. Annotated Japanese translation of III.398–424, numbered 399–425 by Tosaki, pp. 2–24. Consulted through the indexed text.}{\href{https://doi.org/10.15017/2328595}{DOI}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://cir.nii.ac.jp/crid/1390572174803581824}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-398}{III.398}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-424}{III.424}}
\bookmark[dest=studiesV,level=1]{V    Vetter}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesV}{\fontsize{15}{17}\selectfont\color{Ochre}V}\par\nobreak
\Study{Ve64}{Tilmann Vetter}{\emph{Erkenntnisprobleme bei Dharmakīrti}. Veröffentlichungen der Kommission für Sprachen und Kulturen Süd- und Ostasiens 1. Vienna, Hermann Böhlaus Nachf., 1964. For I.146–147 see p. 103, cited by Eltschinger (2007), p. 192 n. 23. On p. 266 n. 209 Eltschinger also quotes Vetter, p. 107, on the prose after I.151. Tosaki, nos. 18–19, refers to pp. 72–75 for parts of III.367–411, including III.398–407ab and III.410–411 (no. 19, p. 2 n. 2).}{\href{https://east.ikga.oeaw.ac.at/data/7/16/226/}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-146}{I.146}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-147}{I.147}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-151}{I.151}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-367}{III.367}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-398}{III.398}}
\Study{Ve90}{Tilmann Vetter}{\emph{Der Buddha und seine Lehre in Dharmakīrtis Pramāṇavārttika. Der Abschnitt über den Buddha und die vier edlen Wahrheiten im Pramāṇasiddhi-Kapitel}. Second, revised edition. Wiener Studien zur Tibetologie und Buddhismuskunde 12. Vienna, Arbeitskreis für Tibetische und Buddhistische Studien, Universität Wien, 1990. Eltschinger and Ratié follow Vetter’s edition and numbering for II.131cd–285. For the image of the axe and sandalwood at II.252 see Vetter, p. 146 n. 1, cited by them on pp. 270–271 n. 332.}{\href{https://ci.nii.ac.jp/ncid/BA18184938}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-131}{II.131}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-146}{II.146}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en2-252}{II.252}}
\Study{VO79}{Pradyumna Vora and Shinkai Ōta}{\emph{A Translation of Pramāṇavārttika I and Svavṛtti (1)}. Saga Ryūkoku Tanki Daigaku Kiyō 25 (1979), 71–90. First installment of a partial English translation of chapter I with the author’s commentary. Only the record was available.}{\href{https://east.ikga.oeaw.ac.at/data/7/17/251/}{EAST}}
\Study{VO80}{Pradyumna Vora and Shinkai Ōta}{\emph{A Translation of Pramāṇavārttika I and Svavṛtti (2)}. Saga Ryūkoku Tanki Daigaku Kiyō 26 (1980), 1–19. Second installment on chapter I and the author’s commentary. The catalogue gives no precise verse range. Inami, part 13, p. 85 n. 24, cites this translation in connection with I.137–138 and I.141–142.}{\href{https://east.ikga.oeaw.ac.at/data/7/17/1195/}{EAST}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-137}{I.137}}
\Study{VO82}{Pradyumna Vora and Shinkai Ōta}{\emph{A Translation of Pramāṇavārttika I and Svavṛtti (3)}. Saga Ryūkoku Tanki Daigaku Kiyō 28 (1982), 1–22. Third installment on chapter I and the author’s commentary. The catalogue gives no precise verse range. Eltschinger (2007), pp. 257–258 n. 174, cites pp. 16–19 on the prose after I.93.}{\href{https://east.ikga.oeaw.ac.at/data/7/17/1196/}{EAST}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-94}{I.94}}
\bookmark[dest=studiesW,level=1]{W    Watanabe}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesW}{\fontsize{15}{17}\selectfont\color{Ochre}W}\par\nobreak
\Study{Wa76}{Shigeaki Watanabe}{\emph{Shōrimonron chūshakusha. PV 4.27 shiyaku}. In Okuda Jiō sensei kiju kinen ronbunshū kankōkai (ed.), Bukkyō shisō ronshū. Okuda Jiō sensei kiju kinen. Kyoto, Heirakuji Shoten, 1976, 973–985. Inami (2020, pp. 233–234) lists this trial Japanese translation of IV.27. Only the reference was available.}{\href{https://ndlsearch.ndl.go.jp/books/R100000039-I12286727}{Volume}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-27}{IV.27}}
\Study{Wa97}{Toshikazu Watanabe}{\emph{On the Concept of nyūna in Dignāga’s Theory of Fallacy}. In Shinya Moriyama (ed.), Transmission and Transformation of Buddhist Logic and Epistemology in East Asia. Wiener Studien zur Tibetologie und Buddhismuskunde 97. Vienna, Arbeitskreis für Tibetische und Buddhistische Studien, Universität Wien, 2020, 151–179. Page 162 n. 16 quotes a close prose parallel to IV.23 in the Pramāṇaviniścaya. The discussion concerns what an incomplete proof leaves unsaid.}{\href{https://wstb.univie.ac.at/wp-content/uploads/WSTB_97.pdf\#page=153}{Text}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-23}{IV.23}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g254}{nyūnatā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g270}{pakṣadoṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{V21}{Toshikazu Watanabe}{\emph{On the Statement of “sarvaṃ mithyā bravīmi” and a Precondition for an Utterance. A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 92–94}. Prajñākaragupta Studies 1 (2021), 271–291. In addition to the translation on IV.92–94, see p. 278 n. 1 for IV.91 and p. 274 for the discussion of IV.98–99.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/1/0/1_271/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.1.0_271}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-91}{IV.91}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-92}{IV.92}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-93}{IV.93}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-94}{IV.94}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-98}{IV.98}}
\Study{W23}{Toshikazu Watanabe}{\emph{Prajñākaragupta’s Criticism of vyatirekin. A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 218–224}. Prajñākaragupta Studies 3 (2023), 215–247. The discussion of IV.218–224 concerns reasons supported by absence in dissimilar cases. See p. 242 n. 20 on IV.223.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/3/0/3_215/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.3.0_215}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-218}{IV.218}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-223}{IV.223}}
\Study{Watanabe25}{Toshikazu Watanabe}{\emph{Prajñākaragupta on the Classification of Cognitive Objects (I). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 7–9ab}. Prajñākaragupta Studies 5 (2025), 75–100. Japanese translation of III.7–9ab on pp. 79–90. Compare the quotation from Inami and colleagues on III.1 on p. 79, n. 1, and Yamāri on III.2bc on p. 83, n. 11.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/5/0/5_75/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.5.0_75}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-7}{III.7}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-8}{III.8}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-9}{III.9}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-1}{III.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-2}{III.2}}
\Study{Watanabe26}{Toshikazu Watanabe}{\emph{Prajñākaragupta on the Classification of Cognitive Objects (II). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika III 9cd–10}. Prajñākaragupta Studies 6 (2026), 93–107. Japanese translation of III.9cd–10 on pp. 96–99, with the Sanskrit on pp. 104–105. On the two reasons in III.10 see p. 99, n. 13.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/6/0/6_93/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.6.0_93}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-9}{III.9}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-10}{III.10}}
\bookmark[dest=studiesY,level=1]{Y    Yaita}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesY}{\fontsize{15}{17}\selectfont\color{Ochre}Y}\par\nobreak
\Study{Y85i}{Hideomi Yaita}{\emph{On Anupalabdhi. Annotated Translation of Dharmakīrti’s Pramāṇavārttikasvavṛtti}. Taishō Daigaku Daigakuin Kenkyū Ronshū 9 (1985), 216–199. Yaita’s next installment (pp. A6–A7) identifies this as the translation of pp. 101–105 of the Sanskrit commentary, on nonperception before I.205. Eltschinger, Krasser and Taber, p. 75 n. 162, point to pp. 215–214 for I.199.}{\href{https://east.ikga.oeaw.ac.at/data/7/17/255/}{EAST}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-198}{I.198}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-199}{I.199}}
\Study{Y85ii}{Hideomi Yaita}{\emph{On anupalabdhi, annotated translation of Dharmakīrti’s Pramāṇavārttikasvavṛtti (II)}. Chisan Gakuho 34 (1985), A1–A14. The English translation of I.205–212 and the accompanying commentary begins with the prose just before I.205 (pp. A1–A5). See p. A14 n. 37 on I.212. Yaita thanks Tilmann Vetter for the readings and checks and Wolf Ondracek for correcting the English (pp. A6–A7).}{\href{https://www.jstage.jst.go.jp/article/chisangakuho/34/0/34_KJ00009355677/_pdf/-char/ja}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.18963/chisangakuho.34.0_A1}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-205}{I.205}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-206}{I.206}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-207}{I.207}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-208}{I.208}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-209}{I.209}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-210}{I.210}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-211}{I.211}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-212}{I.212}}
\Study{Y87}{Hideomi Yaita}{\emph{Dharmakīrti on the Authority of Buddhist Scriptures (Āgama). An Annotated Translation of the Pramāṇavārttika-Svavṛttiḥ ad v. 213–217}. Nihon Bukkyō 58 (1987), 1–17. The title identifies I.213–217 and the author’s commentary. Only the catalogue entry was available. Eltschinger, Krasser and Taber refer to pp. 5–8 for I.213–215 (pp. 75 n. 162, 70 n. 145 and 64 n. 130).}{\href{https://east.ikga.oeaw.ac.at/data/7/17/257/}{EAST}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-213}{I.213}}
\Study{Y88}{Hideomi Yaita}{\emph{Dharmakīrti on the Person Free from Faults. Annotated Translation of the Pramāṇavārttikasvavṛttiḥ, ad v. 218–223}. Naritasan Bukkyō Kenkyūjo Kiyō 11 (1988), 433–445. The title identifies I.218–223 and the author’s commentary. Only the catalogue entry was available. Eltschinger, Krasser and Taber, pp. 75–76 n. 164, refer to pp. 434–435 for I.218–219.}{\href{https://east.ikga.oeaw.ac.at/data/7/17/259/}{EAST}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en1-218}{I.218}}
\Study{Yi}{Alexander Yiannopoulos}{\emph{The Structure of Dharmakīrti’s Philosophy. A Study of Object-Cognition in the Perception Chapter (pratyakṣapariccheda) of the Pramāṇasamuccaya, the Pramāṇavārttika, and Their Earliest Commentaries}. Doctoral dissertation, Graduate Division of Religion, Emory University, 2020. Yiannopoulos credits John Dunne as coauthor of the translations throughout the dissertation. Appendix C, pp. 563–579, translates III.239–248 and III.288–366, with many further excerpts in the main text. The translation of Jinendrabuddhi in appendix B is provisional (p. 505). Unless another work is specified, references to Yiannopoulos and Dunne give pages in this dissertation.}{\href{https://philpapers.org/archive/YIATSO.pdf}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://philpapers.org/rec/YIATSO}{Record}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-239}{III.239}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-288}{III.288}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-301}{III.301}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-325}{III.325}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-349}{III.349}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-366}{III.366}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en3-387}{III.387}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{eno1}{O.1}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-192}{IV.192}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g43}{abhilāpa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g89}{abhyupagama}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g35}{alāta}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g23}{anubhava}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g269}{anubhāvya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g74}{anumāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g26}{anupalabdhi}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g47}{apoha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g210}{artha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g4}{arthakriyā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g131}{atiśaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g116}{atīndriya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g248}{aṃśa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g72}{aṇu}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g51}{bheda}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g11}{bhrānti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g59}{bhāva}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g21}{bhāvanā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g146}{buddhi}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g71}{bāhya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g249}{bīja}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g220}{citra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g24}{darśana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g79}{dharma}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g78}{dharmin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g262}{dhūma}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g227}{dravya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g240}{gati}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g215}{grahaṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g214}{grāhya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g82}{hetu}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g86}{hetvābhāsa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g17}{indriya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g147}{jñāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g36}{kalpanā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g187}{karman}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g32}{keśa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g181}{kleśa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g218}{kriyā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g219}{kāraka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g114}{kāraṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g113}{kārya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g83}{liṅga}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g18}{manas}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g197}{mantra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g236}{nimitta}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g9}{niścaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g223}{nīla}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g54}{paramārtha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g217}{pariccheda}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g140}{pariṇāma}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g238}{paryāya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g7}{phala}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g222}{pradīpa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g221}{prakāśa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g6}{prameya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g1}{pramāṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g91}{prasaṅga}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g204}{prasiddhi}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g103}{pratibandha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g212}{pratibhāsa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g268}{prativedana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g16}{pratyakṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g33}{pratyakṣābha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g55}{pratyavamarśa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g125}{pratyaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g266}{pratyāsatti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g5}{prāmāṇya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g124}{sahakārin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g224}{sahasaṃvitti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g139}{sakṛt}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g126}{samanantara}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g228}{samavāya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g46}{samāropa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g61}{sattā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g44}{saṃketa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g233}{saṃkhyā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g245}{saṃsthiti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g22}{saṃvedana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g229}{saṃyoga}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g87}{siddha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g253}{siddhānta}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g167}{skandha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g28}{smṛti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g30}{spaṣṭa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g73}{sthūla}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g166}{sukha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g62}{svabhāva}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g64}{svalakṣaṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g63}{svarūpa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g19}{svasaṃvedana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g81}{sādhana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g127}{sāmagrī}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g66}{sāmānya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g65}{sāmānyalakṣaṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g213}{sārūpya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g15}{tattva}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g31}{timira}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g105}{tādātmya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g280}{upalakṣaṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g34}{upaplava}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g56}{upādhi}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g123}{upādāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g198}{varṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g58}{vastu}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g267}{vedya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g148}{vijñāna}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g67}{vijāti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g37}{vikalpa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g3}{visaṃvāda}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g241}{viveka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g57}{viśeṣya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g209}{viṣaya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g68}{vyakti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g49}{vyavaccheda}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g10}{vyavasāya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g203}{vyañjaka}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g99}{vyāpti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g243}{vyāpāra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g48}{vyāvṛtti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g252}{vāda}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g143}{vāsanā}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g20}{yogin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g192}{āgama}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g211}{ākāra}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g216}{ālambana}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g170}{ātman}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g133}{āśraya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g276}{śabdārtha}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g258}{śaikṣa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g128}{śakti}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g175}{śūnyatā}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Y22}{Akito Yokoyama}{\emph{Prajñākaragupta’s Analysis of the Classification of pakṣābhāsa. A Critical Sanskrit Edition and an Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 149–150}. Prajñākaragupta Studies 2 (2022), 245–264. See pp. 254, 259 and 261–262 for the proposed classes of apparent theses at IV.149–150.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/2/0/2_245/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.2.0_245}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-149}{IV.149}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-150}{IV.150}}
\Study{Y23}{Akito Yokoyama}{\emph{Prajñākaragupta on the Classification of pakṣābhāsa by svarūpa and viśeṣa (I). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 151–153ab}. Prajñākaragupta Studies 3 (2023), 173–213. The first study in the series reaches the first half of IV.153. See pp. 179–185 and 205–206.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/3/0/3_173/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.3.0_173}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-151}{IV.151}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-153}{IV.153}}
\Study{Yd23}{Akito Yokoyama}{\emph{The Buddhist logicians’ critique of realism. A study of Prajñākaragupta’s critique of the theory of the whole (avayavin) [in Japanese]}. Doctoral dissertation, University of Tsukuba, 2023. Repository edition, 2024. Appendix C, pp. 292–345, gives Japanese translations of IV.149–163 with the commentary. Page 297 also includes IV.82–83 as quoted by Prajñākaragupta.}{\href{https://tsukuba.repo.nii.ac.jp/record/2009310/files/DA10940.pdf\#page=297}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.15068/0002009310}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-82}{IV.82}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-149}{IV.149}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-151}{IV.151}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-153}{IV.153}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-156}{IV.156}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-159}{IV.159}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-163}{IV.163}}
\Study{Yo24}{Akito Yokoyama}{\emph{Prajñākaragupta’s Criticism of the Weight of avayavin}. Journal of Indian and Buddhist Studies 72.3 (2024), 1085–1089. An English account of the argument about the weight of a whole. See especially pp. 1086–1087 on Prajñākaragupta’s commentary at IV.156cd–158ab.}{\href{https://www.jstage.jst.go.jp/article/ibk/72/3/72_1085/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.4259/ibk.72.3_1085}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-152}{IV.152}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-153}{IV.153}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-156}{IV.156}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-158}{IV.158}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-160}{IV.160}}
\par\nobreak\begingroup\fontsize{9.25}{12.5}\selectfont\RaggedRight\color{Dim}\emph{Glossary}\allowbreak\hskip .64em plus .06em minus .04em\relax \mbox{\Go{g226}{avayavin}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g227}{dravya}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g230}{gurutva}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g279}{suvarṇa}}\allowbreak\hskip .64em plus .06em minus .04em\relax %
\mbox{\Go{g231}{tulānati}}\allowbreak\hskip .64em plus .06em minus .04em\relax \par\endgroup
\Study{Y25}{Akito Yokoyama}{\emph{Prajñākaragupta on the Classification of pakṣābhāsa by svarūpa and viśeṣa (II). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 153cd–156ab}. Prajñākaragupta Studies 5 (2025), 177–196. This part begins in the second half of IV.153 and runs through the first half of IV.156. See pp. 183–192.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/5/0/5_177/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.5.0_177}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-153}{IV.153}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-154}{IV.154}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-156}{IV.156}}
\Study{Y26}{Akito Yokoyama}{\emph{Prajñākaragupta on the Classification of pakṣābhāsa by svarūpa and viśeṣa (III). A Critical Sanskrit Edition and Annotated Japanese Translation of the Pramāṇavārttikālaṅkāra ad Pramāṇavārttika IV 156cd–163}. Prajñākaragupta Studies 6 (2026), 175–209. The translation resumes halfway through IV.156. For the comparison of weights in IV.159–160 see pp. 192 and 204.}{\href{https://www.jstage.jst.go.jp/article/prajnakaragupta/6/0/6_175/_pdf/-char/en}{Text}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://doi.org/10.50869/prajnakaragupta.6.0_175}{DOI}\enspace\textperiodcentered\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-156}{IV.156}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-157}{IV.157}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-159}{IV.159}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-160}{IV.160}\allowbreak\hskip .64em plus .06em minus .04em\relax \Go{en4-163}{IV.163}}
\bookmark[dest=studiesZ,level=1]{Z    Zwilling}%
\Reserve{9\baselineskip}\vskip 6pt\Bar\nobreak\vskip 5pt\leavevmode\Place{studiesZ}{\fontsize{15}{17}\selectfont\color{Ochre}Z}\par\nobreak
\Study{Zw76}{Leonard Zwilling}{\emph{Dharmakīrti on Apoha. The Ontology, Epistemology and Semantics of Negation in the Svārthānumānapariccheda of the Pramāṇavārttikam}. Doctoral dissertation, University of Wisconsin–Madison, 1976. The catalogue identifies a study and partial translation on exclusion in chapter I. The exact span of the translations remains unverified.}{\href{https://ci.nii.ac.jp/ncid/BA82831017}{Record}\allowbreak\hskip .64em plus .06em minus .04em\relax \href{https://east.ikga.oeaw.ac.at/data/7/17/249/}{EAST}}

\bookmark[dest=method,level=0]{About this edition}
\PageHead{method}{Edition}{What the text includes}
\Para{This book gives the two opening stanzas of the \emph{Pramāṇavārttika} and the verses of its four chapters in Sanskrit and English. We number 340, 285, 539 and 286 stanzas respectively. With the opening pair that makes 1,452. We also print and translate two stanzas attributed to Prajñākaragupta, \Go{en3-P1}{P1} and \Go{en3-P2}{P2}, at the places where one encounters them in the longer count. We have kept disputed lines in view even where their authorship cannot be settled.}
\Para{Dharmakīrti’s own prose commentary on I and the other commentaries inform the translation and notes. For their texts see \Go{sources}{Sources}. The notes give selected readings that matter for understanding the argument. They also point to alternative ways to construe the same words.}
\Subhead{What a missing line means}
\Para{A gap in one transcription need have no counterpart in the tradition. At \Go{nt2-78}{II.78}, \Go{nt3-352}{III.352}, \Go{nt3-487}{III.487} and \Go{nt4-179}{IV.179} a line absent from Ono’s electronic text survives in other copies. At \Go{nt3-366}{III.366} the distinction goes the other way. A stanza printed with Prajñākaragupta’s commentary is missing from the two Sanskrit witnesses to it examined by Kellner and from the Tibetan translation of the commentary.}
\Para{The notes describe additional Tibetan lines before \Go{nt2-21}{II.21}, within \Go{nt2-150}{II.150} and at \Go{nt4-125}{IV.125}, as well as a difference at the \Go{nt4-286}{close}. The second of these has a close Sanskrit parallel in the commentary. A Tibetan rendering can decide between senses without allowing us to recover a precise Sanskrit form. At \Go{nt2-216}{II.216} a conjecture turns on the length of one vowel.}
\Subhead{How to read the notation}
\Para{Devanagari and the International Alphabet of Sanskrit Transliteration give the same reading. In Devanagari the single and double strokes mark a division within a stanza and its close. The apostrophe represents the loss of an initial \emph{a}. Spaces help to show the analysis where the joined sounds allow it. In a note, a hyphen can mark the edge of a compound member. Lowercase \emph{a, b, c, d} after a number identify quarters of a regular stanza. A sentence may run across any of these divisions.}
\Para{The short headings and verse numbers are editorial. In the English the number leads to the Sanskrit and a small \emph{n}, where present, leads to a note. In the Sanskrit the number leads to the English and \SA{टीका} to a note. P1 and P2 appear there as \SA{प्र१} and \SA{प्र२}. Beside a note, S takes you to the Sanskrit and the number back to the translation.}

\bookmark[dest=saReadings,level=1]{Where our Sanskrit comes from}
\Reserve{9\baselineskip}\vskip 16pt\Bar\nobreak\vskip 7pt\leavevmode\Place{saReadings}{\fontsize{17}{21}\selectfont\color{Ink}Where our Sanskrit comes from\par}\nobreak\vskip 5pt
\Para{Apart from spelling and the joining of words, 2,594 of the 2,912 half verses have the letters of the two electronic texts by Motoi Ono. The other 318 leave them. In 269 of these our line stands letter for letter in another complete text, the Digital Sanskrit Buddhist Canon, the verses printed with Manorathanandin or Prajñākaragupta, or the commentaries on chapter I. Five more are quoted so in later Sanskrit works. The remaining 44 are put together from several sources. The file \href{https://github.com/KokunoYumeto/dharmakirti/blob/main/readings.tsv}{readings.tsv} lists all 318 with the source of each. The notes discuss the readings that matter for the sense.}
\Para{At twelve places a word comes to us through a modern scholar. Manuscript readings that we have not seen ourselves are reported by Masahiro Inami at \Go{nt2-78}{II.78} and \Go{nt2-83}{II.83}, Birgit Kellner at \Go{nt3-327}{III.327}, King Chung Lo at \Go{nt3-428}{III.428}, Toshikazu Watanabe at \Go{nt4-93}{IV.93} and \Go{nt4-223}{IV.223}, Akito Yokoyama at \Go{nt4-160}{IV.160} and Masamichi Sakai at \Go{nt4-285}{IV.285}. At \Go{nt3-524}{III.524} the reading stands in a note by Rāhula Sāṅkṛtyāyana to his edition. At \Go{nt2-197}{II.197} we print a word as Cristina Pecchia prints it. At \Go{nt3-94}{III.94} we take from her a reading of Hiromasa Tosaki that an old quotation supports, and at \Go{nt2-233}{II.233} one for which Vincent Eltschinger and Isabelle Ratié have given the reasons.}
\Para{Seven readings are conjectures of this edition, at \Go{nt2-154}{II.154}, \Go{nt2-214}{II.214}, \Go{nt2-216}{II.216}, \Go{nt3-222}{III.222}, \Go{nt3-486}{III.486}, \Go{nt3-514}{III.514} and \Go{nt4-10}{IV.10}. Each changes no more than a letter or two, and the note gives the reason.}

\bookmark[dest=translation,level=1]{Translation and checks}
\Reserve{9\baselineskip}\vskip 16pt\Bar\nobreak\vskip 7pt\leavevmode\Place{translation}{\fontsize{17}{21}\selectfont\color{Ink}How the translation was made\par}\nobreak\vskip 5pt
\Para{The aim is to let readers hear a disputation. In a few syllables a speaker can grant a point, take it up as an objection and turn it against the other party. English often has to name the thing under discussion or supply a verb. We have tried to say what the sentence needs, keeping illustrations and more debatable steps in the notes. At \Go{en3-352}{III.352} does \emph{satyam} mean “True” in answer to the question, or “honestly” as the speaker admits he has no answer either?}
\Subhead{The Sanskrit text and the English draft}
\Para{Anthropic Claude Opus 5.6 at Max effort assembled the working text from the \Go{sources}{electronic editions} and the \Go{excerpt}{earlier selection} and supplied a vocabulary of 269 entries. Twelve readings by Claude Opus 5.6 at High effort compared the Sanskrit with the Derge translation. Claude assessed these readings at Max effort. The vocabulary drew on Sanskrit explanations and examples of use as well as established English terminology. Earlier scholarship also informed the choice of readings.}
\Para{Google Gemini 4 Carbon at High effort translated all four chapters and the opening pair on 31 December 2026. The 36 parts supplied the Sanskrit, suggestions for dividing words, the Tibetan where available, passages from Manorathanandin and, for chapter I, Dharmakīrti’s own commentary. The instructions gave his own explanations priority. The instructions asked for connected English prose, a separate identification of the speaker and the step in the argument, and a record of uncertain readings, supplied words and plays on words. Gemini worked from those materials and the vocabulary. We compared the complete draft with earlier translations in a separate stage. For the earlier work on the last 138 verses see \Go{earlier4}{chapter IV}.}
\Subhead{Reading the result against the sources}
\Para{OpenAI Codex, GPT-6.3 Astra at Ultra effort, checked the Sanskrit, worded the English of every verse anew and produced the reader’s notes, guide, expanded glossary and typesetting. Separate readings considered the wording of each entry, the voices in the connected argument and the evidence of the commentators. Earlier translations sometimes suggested a change. The notes explain consequential choices, including those for which more than one interpretation remains possible.}
\Para{We altered three meanings in a copy of each part. Readers knew of the test but had neither the original English nor the key. They found all 108 changes, some as conspicuous as a reversed negative. This tests attention to those changes, not accuracy on ambiguous passages. We considered their proposals against the intact draft. These readings by the same AI model can share errors.}
\Subhead{A last reading by another model}
\Para{In January 2027 twelve separate readings by Claude Opus 5.6 at High effort compared the finished English and the notes with the Sanskrit, with Dharmakīrti’s own commentary and with Manorathanandin. Three meanings had been altered in each of the twelve copies, and all 36 changes were found. The readers named fifteen other places. Claude Opus 5.6 at Max effort looked at each with the commentary and corrected it, decided what the earlier checks had left open, and tested the joints between words and the meter of every line of the Sanskrit by program.}
\Para{Corrections are welcome in the \href{https://github.com/KokunoYumeto/dharmakirti/issues}{issues of the repository}, which also has the text as data and a record of how this edition was made.}

\bookmark[dest=translate,level=1]{Using the editable text}
\Reserve{9\baselineskip}\vskip 16pt\Bar\nobreak\vskip 7pt\leavevmode\Place{translate}{\fontsize{17}{21}\selectfont\color{Ink}Translating from the source files\par}\nobreak\vskip 5pt
\Para{Start with an exchange that runs through several stanzas. Read the Sanskrit, decide who speaks at each turn and put the exchange into natural prose in the new language. Check the names, examples and shifts of voice against the notes. Try reading it aloud without the numbers. If an objection has lost the claim it attacks, look again at the end of the preceding verse.}
\Subhead{An example}
\Para{In \Go{en2-215}{II.215–217} note who must defend the return of a fault. Copper hardens again when it cools. That example works only if what opposes the fault can go away as heat does. The words at the end of II.216 name what opposes the faults. The beginning of II.217 tells us why it stays. Put the subject and verb where they make sense in the new language. Keep the two numbers as close as possible to the corresponding words.}
\Subhead{Finding and setting the passages}
\Para{The files \texttt{sanskrit0.tex} and \texttt{english0.tex} give the opening verses. Files 1 to 4 contain the chapters. In the three files for chapter II, search for \texttt{2-216} to find the Sanskrit, translation and note. Keep the arguments of \texttt{\string\ENum} in place and translate the prose that follows. Translate the headings both where they occur and in \texttt{contents.tex}. The files for the notes use \texttt{\string\Note}, with the text in the third argument.}
\Para{In \texttt{terms.tex} keep the Sanskrit words and verse references. Reconsider the equivalents and explanations in light of actual usage in the new translation. Retain the translators’ names, the sources and the distinction between the verses and the editor’s explanations. Translate the other reading aids and adjust the language labels, running heads, bookmarks, typefaces and credits.}
\Para{Compile \texttt{main.tex} with pdfLaTeX until the page numbers settle. The Devanagari is ordinary Unicode text in the source. Its letter shapes stand in \texttt{sa-glyphs.tex}, one for each syllable, because many installations of TeX have no font for it. If you change the Sanskrit and TeX reports a syllable without an outline, run the program \texttt{deva\_tex.py} in the repository again. The Latin text uses XCharter and Latin Modern. Check the paired links after reflow and test the text in both scripts by copying it from the PDF.}
\Subhead{Rights}
\Para{Dharmakīrti and Prajñākaragupta lived more than a thousand years ago. Manorathanandin, Karṇakagomin, Vibhūticandra and the translators into Tibetan, whose words we quote, have been dead for seven hundred years and more. Their words are in the public domain. In the European Union the first printing of an old work is protected for 25 years, and some of its countries protect a critical edition for up to 30 (Directive 2006/116/EC, articles 4 and 5). For the editions of 1935 to 1943, 1953, 1960 and 1971–72, which the electronic texts name as their source, those years are over. In the United States a print gives its editor rights only in what the editor added (17 U.S.C. 103(b)). What the editors wrote themselves, their introductions, notes, headings and lists of variants, is not reproduced here. Single readings are given with the names of those who found them.}
\Para{The electronic texts carry the licenses named under \Go{sources}{Sources}. A license can cover what the makers of a file added to the old words, such as headers, markup, marks of division and notes. None of this is reproduced, and we claim no rights in it. The outlines of the Devanagari letters in \texttt{sa-glyphs.tex} come from the typeface Shobhika of the Indian Institute of Technology Bombay. They stay under the SIL Open Font License 1.1, whose text stands at the top of that file.}
\Para{Where we hold rights in the AI-produced editing, translation, notes, corrections and typesetting, we dedicate them to the public domain under \href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0}. This is an educational, noncommercial edition.}

\end{document}